\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{xcolor}
\usepackage{tcolorbox}
\usepackage{booktabs}
\usepackage{enumitem}
\usepackage{tikz}%
\usetikzlibrary{arrows.meta}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black]{hyperref}
\usepackage[capitalise]{cleveref}
\hypersetup{pdftitle={Fully Homomorphic Encryption from Circular Variants of DCR and LPN, or of Group-Action Diffie-Hellman},pdfauthor={Aparna Gupte, Seyoon Ragavan, Vinod Vaikuntanathan}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{mainthm}{Theorem}%
\crefname{mainthm}{Theorem}{Theorems}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{claim}[theorem]{Claim}
\newtheorem{assumption}[theorem]{Assumption}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{construction}[theorem]{Construction}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\crefname{assumption}{Assumption}{Assumptions}
\crefname{construction}{Construction}{Constructions}
\crefname{claim}{Claim}{Claims}

\definecolor{leangreen}{RGB}{0,110,70}
\definecolor{leanbg}{RGB}{226,242,234}

\makeatletter
\newcommand{\leanentry}[5]{\@namedef{lean@entry@#1}{\@nameuse{lean@badge@#5}{#2}{#3}{#4}}}
\newcommand{\lean@arrow}{\ensuremath{\nearrow}}
\newcommand{\lean@box}[1]{\pretolerance=-1\relax\hfil\penalty5000\hfilneg\colorbox{leanbg}{\normalfont\scriptsize\ttfamily\frenchspacing\color{leangreen}#1}\hspace{0.4em}}
\newcommand{\lean@link}[2]{\href{#1}{\textcolor{leangreen}{#2~\lean@arrow}}}
\@namedef{lean@badge@full}#1#2#3{\lean@box{\lean@link{#2}{Lean:~#1}~$\cdot$~\lean@link{#3}{proof}}}
\@namedef{lean@badge@partial}#1#2#3{\lean@box{\lean@link{#2}{Lean,~partial:~#1}~$\cdot$~\lean@link{#3}{proof}}}
\@namedef{lean@badge@def}#1#2#3{\lean@box{\lean@link{#2}{Lean:~#1}}}
\@namedef{lean@badge@defvariant}#1#2#3{\lean@box{\lean@link{#2}{Lean,~variant:~#1}}}
\newcommand{\leanextra}[4]{\@ifundefined{lean@extra@#1}{\@namedef{lean@extra@#1}{}}{}\expandafter\g@addto@macro\csname lean@extra@#1\endcsname{\lean@box{\lean@link{#3}{Lean:~#2}~$\cdot$~\lean@link{#4}{proof}}}}
\newcommand{\leanref}[1]{\ifcsname lean@entry@#1\endcsname\@nameuse{lean@entry@#1}\fi\ifcsname lean@extra@#1\endcsname\@nameuse{lean@extra@#1}\fi\ignorespaces}
\makeatother
\providecommand{\leanextra}[4]{}

\leanentry{cl:g-tagged}{cl\_g\_tagged}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Statements/cl_g_tagged.lean\#L12-L51}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Proofs/cl_g_tagged.lean\#L156-L166}{full}
\leanentry{lem:adder}{lem\_adder}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Statements/lem_adder.lean\#L11-L34}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Proofs/lem_adder.lean\#L14-L19}{full}
\leanentry{lem:admissible}{lem\_admissible}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Statements/lem_admissible.lean\#L11-L23}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Proofs/lem_admissible.lean\#L62-L151}{full}
\leanentry{lem:amplification}{lem\_amplification}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Statements/lem_amplification.lean\#L33-L91}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Proofs/lem_amplification.lean\#L21-L40}{partial}
\leanentry{lem:amplifier-size}{lem\_amplifier\_size}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Statements/lem_amplifier_size.lean\#L31-L71}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Proofs/lem_amplifier_size.lean\#L70-L154}{partial}
\leanentry{lem:batch-reuse}{lem\_batch\_reuse}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Statements/lem_batch_reuse.lean\#L26-L45}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Proofs/lem_batch_reuse.lean\#L17-L34}{full}
\leanentry{lem:bounded-lift}{lem\_bounded\_lift}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Statements/lem_bounded_lift.lean\#L11-L25}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Proofs/lem_bounded_lift.lean\#L17-L25}{full}
\leanentry{lem:chain}{lem\_chain}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Statements/lem_chain.lean\#L20-L43}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Proofs/lem_chain.lean\#L12-L15}{partial}
\leanentry{lem:chain-step}{lem\_chain\_step}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Statements/lem_chain_step.lean\#L15-L80}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Proofs/lem_chain_step.lean\#L18-L215}{full}
\leanentry{lem:checksum}{lem\_checksum}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Statements/lem_checksum.lean\#L11-L24}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Proofs/lem_checksum.lean\#L30-L60}{full}
\leanentry{lem:chernoff}{lem\_chernoff}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Statements/lem_chernoff.lean\#L21-L43}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Proofs/lem_chernoff.lean\#L14-L71}{full}
\leanentry{lem:closed-correct}{lem\_closed\_correct}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Statements/lem_closed_correct.lean\#L12-L29}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Proofs/lem_closed_correct.lean\#L14-L19}{full}
\leanentry{lem:closed-efficiency}{lem\_closed\_efficiency}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Statements/lem_closed_efficiency.lean\#L13-L59}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Proofs/lem_closed_efficiency.lean\#L94-L145}{full}
\leanentry{lem:closed-lane}{lem\_closed\_lane}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Statements/lem_closed_lane.lean\#L12-L34}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Proofs/lem_closed_lane.lean\#L94-L256}{full}
\leanentry{lem:column-test}{lem\_column\_test}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Statements/lem_column_test.lean\#L22-L40}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Proofs/lem_column_test.lean\#L13-L14}{full}
\leanentry{lem:compression-variance}{lem\_compression\_variance}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Statements/lem_compression_variance.lean\#L25-L39}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Proofs/lem_compression_variance.lean\#L21-L56}{full}
\leanentry{lem:crt-identity}{lem\_crt\_identity}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Statements/lem_crt_identity.lean\#L11-L21}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Proofs/lem_crt_identity.lean\#L14-L79}{full}
\leanentry{lem:cycle-game}{lem\_cycle\_game}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Statements/lem_cycle_game.lean\#L12-L41}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Proofs/lem_cycle_game.lean\#L15-L25}{full}
\leanentry{lem:dec-circuit}{lem\_dec\_circuit}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Statements/lem_dec_circuit.lean\#L11-L25}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Proofs/lem_dec_circuit.lean\#L19-L33}{full}
\leanentry{lem:decode-dq}{lem\_decode\_dq}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Statements/lem_decode_dq.lean\#L11-L28}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Proofs/lem_decode_dq.lean\#L69-L147}{full}
\leanentry{lem:decoder}{lem\_decoder}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Statements/lem_decoder.lean\#L11-L23}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Proofs/lem_decoder.lean\#L18-L29}{full}
\leanentry{lem:derived-bits}{lem\_derived\_bits}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Statements/lem_derived_bits.lean\#L12-L41}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Proofs/lem_derived_bits.lean\#L319-L332}{full}
\leanentry{lem:dictionary-count}{lem\_dictionary\_count}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Statements/lem_dictionary_count.lean\#L11-L19}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Proofs/lem_dictionary_count.lean\#L258-L264}{full}
\leanentry{lem:dyadic-primes}{lem\_dyadic\_primes}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Statements/lem_dyadic_primes.lean\#L10-L16}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Proofs/lem_dyadic_primes.lean\#L14-L120}{full}
\leanentry{lem:efficiency}{lem\_efficiency}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Statements/lem_efficiency.lean\#L12-L35}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Proofs/lem_efficiency.lean\#L35-L68}{partial}
\leanentry{lem:exact-draws}{lem\_exact\_draws}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Statements/lem_exact_draws.lean\#L15-L32}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Proofs/lem_exact_draws.lean\#L59-L103}{full}
\leanentry{lem:g-accumulator}{lem\_g\_accumulator}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Statements/lem_g_accumulator.lean\#L13-L60}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Proofs/lem_g_accumulator.lean\#L14-L48}{full}
\leanentry{lem:g-binary}{lem\_g\_binary}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Statements/lem_g_binary.lean\#L11-L22}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Proofs/lem_g_binary.lean\#L75-L113}{full}
\leanentry{lem:g-closed-correct}{lem\_g\_closed\_correct}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Statements/lem_g_closed_correct.lean\#L11-L27}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Proofs/lem_g_closed_correct.lean\#L29-L33}{full}
\leanentry{lem:g-closed-efficiency}{lem\_g\_closed\_efficiency}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Statements/lem_g_closed_efficiency.lean\#L11-L36}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Proofs/lem_g_closed_efficiency.lean\#L100-L109}{partial}
\leanentry{lem:g-closed-good}{lem\_g\_closed\_good}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Statements/lem_g_closed_good.lean\#L11-L25}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Proofs/lem_g_closed_good.lean\#L13-L20}{full}
\leanentry{lem:g-closed-lane}{lem\_g\_closed\_lane}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Statements/lem_g_closed_lane.lean\#L12-L45}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Proofs/lem_g_closed_lane.lean\#L61-L65}{full}
\leanentry{lem:g-cnot}{lem\_g\_cnot}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Statements/lem_g_cnot.lean\#L11-L22}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Proofs/lem_g_cnot.lean\#L12-L21}{full}
\leanentry{lem:g-correct}{lem\_g\_correct}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Statements/lem_g_correct.lean\#L12-L33}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Proofs/lem_g_correct.lean\#L11-L19}{full}
\leanentry{lem:g-cycle-game}{lem\_g\_cycle\_game}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Statements/lem_g_cycle_game.lean\#L13-L64}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Proofs/lem_g_cycle_game.lean\#L155-L178}{full}
\leanentry{lem:g-efficiency}{lem\_g\_efficiency}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Statements/lem_g_efficiency.lean\#L11-L26}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Proofs/lem_g_efficiency.lean\#L115-L117}{partial}
\leanentry{lem:g-estimate}{lem\_g\_estimate}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Statements/lem_g_estimate.lean\#L11-L20}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Proofs/lem_g_estimate.lean\#L10-L10}{full}
\leanentry{lem:g-expand}{lem\_g\_expand}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Statements/lem_g_expand.lean\#L12-L48}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Proofs/lem_g_expand.lean\#L11-L12}{full}
\leanentry{lem:g-gate}{lem\_g\_gate}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Statements/lem_g_gate.lean\#L12-L34}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Proofs/lem_g_gate.lean\#L11-L14}{full}
\leanentry{lem:g-hybrid}{lem\_g\_hybrid}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Statements/lem_g_hybrid.lean\#L12-L42}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Proofs/lem_g_hybrid.lean\#L43-L61}{full}
\leanentry{lem:g-implement}{lem\_g\_implement}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Statements/lem_g_implement.lean\#L12-L36}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Proofs/lem_g_implement.lean\#L10-L15}{full}
\leanentry{lem:g-label}{lem\_g\_label}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Statements/lem_g_label.lean\#L12-L38}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Proofs/lem_g_label.lean\#L26-L37}{full}
\leanentry{lem:g-lane}{lem\_g\_lane}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Statements/lem_g_lane.lean\#L13-L56}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Proofs/lem_g_lane.lean\#L78-L142}{full}
\leanentry{lem:g-multihop}{lem\_g\_multihop}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Statements/lem_g_multihop.lean\#L11-L29}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Proofs/lem_g_multihop.lean\#L14-L29}{full}
\leanentry{lem:g-node}{lem\_g\_node}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Statements/lem_g_node.lean\#L14-L37}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Proofs/lem_g_node.lean\#L35-L92}{full}
\leanentry{lem:g-params}{lem\_g\_params}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Statements/lem_g_params.lean\#L13-L38}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Proofs/lem_g_params.lean\#L14-L19}{full}
\leanentry{lem:g-phase}{lem\_g\_phase}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Statements/lem_g_phase.lean\#L13-L66}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Proofs/lem_g_phase.lean\#L110-L135}{full}
\leanentry{lem:g-predicate}{lem\_g\_predicate}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Statements/lem_g_predicate.lean\#L11-L24}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Proofs/lem_g_predicate.lean\#L65-L110}{full}
\leanentry{lem:g-secure}{lem\_g\_secure}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Statements/lem_g_secure.lean\#L12-L41}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Proofs/lem_g_secure.lean\#L109-L121}{partial}
\leanentry{lem:g-sizes}{lem\_g\_sizes}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Statements/lem_g_sizes.lean\#L12-L45}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Proofs/lem_g_sizes.lean\#L12-L28}{full}
\leanentry{lem:hardwire}{lem\_hardwire}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Statements/lem_hardwire.lean\#L13-L27}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Proofs/lem_hardwire.lean\#L14-L37}{full}
\leanentry{lem:hoeffding}{lem\_hoeffding}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Statements/lem_hoeffding.lean\#L15-L43}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Proofs/lem_hoeffding.lean\#L17-L76}{full}
\leanentry{lem:interval-failure}{lem\_interval\_failure}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Statements/lem_interval_failure.lean\#L12-L37}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Proofs/lem_interval_failure.lean\#L17-L24}{full}
\leanentry{lem:lane-cost}{lem\_lane\_cost}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Statements/lem_lane_cost.lean\#L12-L40}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Proofs/lem_lane_cost.lean\#L147-L170}{partial}
\leanentry{lem:lane-votes-generic}{lem\_lane\_votes\_generic}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Statements/lem_lane_votes_generic.lean\#L17-L68}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Proofs/lem_lane_votes_generic.lean\#L218-L235}{full}
\leanentry{lem:lanes}{lem\_lanes}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Statements/lem_lanes.lean\#L13-L80}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Proofs/lem_lanes.lean\#L22-L63}{full}
\leanentry{lem:levelize}{lem\_levelize}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Statements/lem_levelize.lean\#L11-L26}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Proofs/lem_levelize.lean\#L12-L15}{full}
\leanentry{lem:majority}{lem\_majority}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Statements/lem_majority.lean\#L11-L16}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Proofs/lem_majority.lean\#L13-L13}{full}
\leanentry{lem:majority-selections}{lem\_majority\_selections}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Statements/lem_majority_selections.lean\#L14-L29}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Proofs/lem_majority_selections.lean\#L14-L80}{full}
\leanentry{lem:mask-hybrid}{lem\_mask\_hybrid}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Statements/lem_mask_hybrid.lean\#L26-L68}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Proofs/lem_mask_hybrid.lean\#L19-L84}{full}
\leanentry{lem:masked-read}{lem\_masked\_read}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Statements/lem_masked_read.lean\#L13-L26}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Proofs/lem_masked_read.lean\#L13-L50}{full}
\leanentry{lem:multihop}{lem\_multihop}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Statements/lem_multihop.lean\#L12-L27}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Proofs/lem_multihop.lean\#L141-L176}{full}
\leanentry{lem:multiplier}{lem\_multiplier}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Statements/lem_multiplier.lean\#L11-L24}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Proofs/lem_multiplier.lean\#L13-L13}{full}
\leanentry{lem:one-lane}{lem\_one\_lane}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Statements/lem_one_lane.lean\#L12-L42}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Proofs/lem_one_lane.lean\#L22-L104}{full}
\leanentry{lem:one-slot}{lem\_one\_slot}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Statements/lem_one_slot.lean\#L11-L46}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Proofs/lem_one_slot.lean\#L15-L25}{full}
\leanentry{lem:paillier}{lem\_paillier}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Statements/lem_paillier.lean\#L11-L48}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Proofs/lem_paillier.lean\#L15-L35}{full}
\leanentry{lem:paillier-hybrid}{lem\_paillier\_hybrid}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Statements/lem_paillier_hybrid.lean\#L36-L62}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Proofs/lem_paillier_hybrid.lean\#L14-L25}{partial}
\leanentry{lem:param-asymptotics}{lem\_param\_asymptotics}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Statements/lem_param_asymptotics.lean\#L13-L59}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Proofs/lem_param_asymptotics.lean\#L17-L49}{full}
\leanentry{lem:param-cost}{lem\_param\_cost}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Statements/lem_param_cost.lean\#L12-L31}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Proofs/lem_param_cost.lean\#L80-L120}{full}
\leanentry{lem:poly}{lem\_poly}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Statements/lem_poly.lean\#L11-L44}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Proofs/lem_poly.lean\#L23-L32}{full}
\leanentry{lem:prefix}{lem\_prefix}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Statements/lem_prefix.lean\#L32-L54}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Proofs/lem_prefix.lean\#L22-L109}{full}
\leanentry{lem:prime-counts}{lem\_prime\_counts}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Statements/lem_prime_counts.lean\#L11-L30}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Proofs/lem_prime_counts.lean\#L15-L37}{full}
\leanentry{lem:primorial}{lem\_primorial}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Statements/lem_primorial.lean\#L10-L13}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Proofs/lem_primorial.lean\#L11-L36}{full}
\leanentry{lem:recurrence}{lem\_recurrence}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Statements/lem_recurrence.lean\#L11-L38}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Proofs/lem_recurrence.lean\#L14-L15}{full}
\leanentry{lem:rep}{lem\_rep}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Statements/lem_rep.lean\#L11-L36}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Proofs/lem_rep.lean\#L89-L147}{full}
\leanentry{lem:residue-poly}{lem\_residue\_poly}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Statements/lem_residue_poly.lean\#L13-L50}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Proofs/lem_residue_poly.lean\#L17-L42}{full}
\leanentry{lem:samplers}{lem\_samplers}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Statements/lem_samplers.lean\#L14-L112}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Proofs/lem_samplers.lean\#L21-L40}{full}
\leanentry{lem:samples-to-mask}{lem\_samples\_to\_mask}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Statements/lem_samples_to_mask.lean\#L15-L49}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Proofs/lem_samples_to_mask.lean\#L260-L299}{full}
\leanentry{lem:slot-bits}{lem\_slot\_bits}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Statements/lem_slot_bits.lean\#L13-L50}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Proofs/lem_slot_bits.lean\#L357-L394}{full}
\leanentry{lem:slot-cost}{lem\_slot\_cost}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Statements/lem_slot_cost.lean\#L12-L41}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Proofs/lem_slot_cost.lean\#L21-L54}{full}
\leanentry{lem:support-test}{lem\_support\_test}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Statements/lem_support_test.lean\#L25-L39}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Proofs/lem_support_test.lean\#L28-L105}{full}
\leanentry{lem:syndrome}{lem\_syndrome}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Statements/lem_syndrome.lean\#L30-L65}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Proofs/lem_syndrome.lean\#L33-L75}{full}
\leanentry{lem:validation}{lem\_validation}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Statements/lem_validation.lean\#L29-L39}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Proofs/lem_validation.lean\#L13-L14}{full}
\leanentry{lem:weight-cap}{lem\_weight\_cap}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Statements/lem_weight_cap.lean\#L12-L29}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Proofs/lem_weight_cap.lean\#L14-L17}{full}
\leanentry{lem:window}{lem\_window}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Statements/lem_window.lean\#L11-L21}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Proofs/lem_window.lean\#L13-L62}{full}
\leanentry{prop:g-acyclic-part}{prop\_g\_acyclic\_part}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Statements/prop_g_acyclic_part.lean\#L11-L35}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Proofs/prop_g_acyclic_part.lean\#L17-L59}{full}
\leanentry{rem:acyclic-part}{rem\_acyclic\_part}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Statements/rem_acyclic_part.lean\#L18-L77}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Proofs/rem_acyclic_part.lean\#L42-L70}{full}
\leanentry{rem:g-published-pp}{rem\_g\_published\_pp}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Statements/rem_g_published_pp.lean\#L13-L30}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Proofs/rem_g_published_pp.lean\#L94-L99}{full}
\leanentry{rem:implies-kdm}{rem\_implies\_kdm}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Statements/rem_implies_kdm.lean\#L12-L81}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Proofs/rem_implies_kdm.lean\#L33-L93}{partial}
\leanentry{thm:g-fhe}{thm\_g\_fhe}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Statements/thm_g_fhe.lean\#L13-L38}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Proofs/thm_g_fhe.lean\#L43-L71}{partial}
\leanentry{thm:g-levelled}{thm\_g\_levelled}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Statements/thm_g_levelled.lean\#L15-L40}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Proofs/thm_g_levelled.lean\#L69-L98}{partial}
\leanentry{thm:levelled-correct}{thm\_levelled\_correct}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Statements/thm_levelled_correct.lean\#L17-L75}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Proofs/thm_levelled_correct.lean\#L20-L41}{partial}
\leanentry{thm:levelled-secure}{thm\_levelled\_secure}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Statements/thm_levelled_secure.lean\#L20-L43}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Proofs/thm_levelled_secure.lean\#L228-L239}{full}
\leanentry{thm:p1-fhe}{thm\_p1\_fhe}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Statements/thm_p1_fhe.lean\#L13-L29}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Proofs/thm_p1_fhe.lean\#L38-L94}{full}
\leanentry{thm:p1-levelled}{thm\_p1\_levelled}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Statements/thm_p1_levelled.lean\#L12-L33}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Proofs/thm_p1_levelled.lean\#L21-L44}{full}
\leanentry{def:lhe}{IsLevelledHE}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Defs/HE.lean\#L61-L155}{}{defvariant}
\leanentry{def:fhe}{IsFHE}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Defs/FHE.lean\#L21-L57}{}{defvariant}
\leanentry{def:multihop}{MultiHopCorrect}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Defs/FHE.lean\#L59-L154}{}{def}
\leanentry{def:qlhe}{QuantumScheme}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Defs/G/Scheme.lean\#L90-L188}{}{defvariant}
\leanentry{def:qfhe}{QuantumFHEScheme}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Defs/G/Scheme.lean\#L104-L105}{}{defvariant}
\leanentry{asm:dcr}{DCRAssumption}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Defs/Assumptions.lean\#L55-L115}{}{defvariant}
\leanentry{asm:lpn}{LPNAssumption}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Defs/Assumptions.lean\#L125-L182}{}{defvariant}
\leanentry{def:replacement-noise}{replacementNoise}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Defs/Assumptions.lean\#L132-L144}{}{def}
\leanentry{def:g-action}{ActionFamily}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Defs/G/Family.lean\#L17-L109}{}{def}
\leanentry{asm:g-ddh}{DDHAssumption}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Defs/G/DDH.lean\#L14-L62}{}{def}
\leanentry{def:transition-params}{TransitionParams}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Defs/Transition.lean\#L46-L65}{}{def}
\leanentry{def:dictionary}{dictionary}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Defs/Transition.lean\#L122-L243}{}{def}
\leanentry{def:transition-key}{TransitionKey}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Defs/Transition.lean\#L245-L301}{}{def}
\leanentry{def:decryption-poly}{decPoly}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Defs/Transition.lean\#L440-L462}{}{def}
\leanentry{def:slot}{SlotGate}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Defs/Gates.lean\#L22-L112}{}{def}
\leanentry{def:params}{params}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Defs/Params.lean\#L25-L131}{}{def}
\leanentry{def:setup-tests}{SetupTests}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Defs/Params.lean\#L133-L167}{}{def}
\leanentry{cons:levelled}{LevelledSetup}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Defs/Levelled.lean\#L47-L509}{}{def}
\leanentry{def:closed-key}{TransitionKey.IsClosed}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Defs/Closed.lean\#L23-L26}{}{def}
\leanentry{cons:closed}{ClosedKeys}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Defs/Closed.lean\#L28-L215}{}{def}
\leanentry{asm:cycle}{KeyCycleAssumption}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Defs/Cycle.lean\#L24-L77}{}{def}
\leanentry{def:g-params}{params}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Defs/G/Params.lean\#L37-L114}{}{def}
\leanentry{def:g-pairs}{PairTable}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Defs/G/Pairs.lean\#L15-L43}{}{def}
\leanentry{cons:g-trial}{rawTrialProgram}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Defs/G/Trial.lean\#L35-L144}{}{def}
\leanentry{cons:g-phase}{phaseProcedure}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Defs/G/Transition.lean\#L13-L86}{}{def}
\leanentry{def:g-lane}{Lane}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Defs/G/Lane.lean\#L49-L162}{}{def}
\leanentry{cons:g-levelled}{levelledScheme}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Defs/G/LevelledEval.lean\#L27-L121}{}{defvariant}
\leanentry{def:g-closed-key}{ClosedKey}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Defs/G/ClosedKeys.lean\#L38-L54}{}{def}
\leanentry{cons:g-closed}{closedKeyGen}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Defs/G/ClosedKeys.lean\#L173-L237}{}{def}
\leanentry{asm:g-cycle}{KeyCycleAssumption}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Defs/G/ClosedCycle.lean\#L27-L63}{}{def}
\leanentry{cons:amplifier}{amplifier}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Defs/Amplifier.lean\#L90-L269}{}{defvariant}
\leanentry{asm:se-ddh}{SEDDHAssumption}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Defs/SE/Assumptions.lean\#L86-L104}{}{defvariant}
\leanentry{thm:se-levelled}{thm\_se\_levelled}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Statements/thm_se_levelled.lean\#L13-L31}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Proofs/thm_se_levelled.lean\#L18-L44}{full}
\leanentry{asm:se-cycle}{SE.KeyCycleAssumption}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Defs/SE/Cycle.lean\#L76-L104}{}{def}
\leanentry{thm:se-fhe}{thm\_se\_fhe}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Statements/thm_se_fhe.lean\#L12-L48}{https://github.com/sragavan99/fhe-dcr-lpn-groupactions/blob/9dffb5f78180e92c05823b665bf60f8eba02a972/lean/LevelledHE/Proofs/thm_se_fhe.lean\#L19-L43}{full}

\newcommand{\F}{\mathbb{F}}
\newcommand{\Z}{\mathbb{Z}}

\newcommand{\R}{\mathbb{R}}
\newcommand{\poly}{\mathrm{poly}}
\newcommand{\polylog}{\mathrm{polylog}}
\newcommand{\negl}{\mathrm{negl}}
\newcommand{\KeyGen}{\mathsf{KeyGen}}
\newcommand{\Enc}{\mathsf{Enc}}
\newcommand{\Eval}{\mathsf{Eval}}
\newcommand{\Dec}{\mathsf{Dec}}
\newcommand{\pk}{\mathit{pk}}
\newcommand{\sk}{\mathit{sk}}
\newcommand{\evk}{\mathit{evk}}
\newcommand{\NAND}{\mathsf{NAND}}
\newcommand{\Adv}{\mathrm{Adv}}
\newcommand{\res}[2]{[#1]_{#2}}%
\newcommand{\circdist}[1]{\|#1\|_{\R/\Z}}%
\newcommand{\round}[1]{\lfloor #1 \rceil}
\newcommand{\bA}{\mathbf{A}}
\newcommand{\bs}{\mathbf{s}}
\newcommand{\be}{\mathbf{e}}
\newcommand{\bu}{\mathbf{u}}
\newcommand{\bx}{\mathbf{x}}
\newcommand{\bff}{\mathbf{f}}
\newcommand{\by}{\mathbf{y}}
\newcommand{\bz}{\mathbf{z}}
\newcommand{\bomega}{\boldsymbol{\omega}}
\newcommand{\bG}{\mathbf{G}}
\newcommand{\bB}{\mathbf{B}}
\newcommand{\bM}{\mathbf{M}}
\newcommand{\Drep}{\mathcal{D}}%
\newcommand{\Pset}{\mathcal{P}}%
\newcommand{\Rset}{\mathcal{R}}%

\newcommand{\wt}{\mathrm{wt}}

\newcommand{\epsD}{\epsilon}
\newcommand{\epsL}{\epsilon'}

\newcommand{\repourl}{\url{https://github.com/sragavan99/fhe-dcr-lpn-groupactions}}
\providecommand{\leanref}[1]{\ignorespaces}

\providecommand{\epsA}{\epsilon}
\providecommand{\ket}[1]{|#1\rangle}
\providecommand{\bra}[1]{\langle#1|}
\newif\ifseupdate
\seupdatetrue

\title{Fully Homomorphic Encryption from Circular Variants of DCR and LPN, or of Group-Action Diffie--Hellman}
\author{Aparna Gupte\\ MIT\\ \href{mailto:agupte@mit.edu}{\texttt{agupte@mit.edu}}
\and Seyoon Ragavan\\ MIT\\ \href{mailto:sragavan@mit.edu}{\texttt{sragavan@mit.edu}}
\and Vinod Vaikuntanathan\\ MIT \& RESI\\ \href{mailto:vinodv@mit.edu}{\texttt{vinodv@mit.edu}}}
\date{\today}

\begin{document}
\pagenumbering{roman}
\maketitle
\begin{abstract}
{\itshape\textbf{Update 2026/12/17:} With a short secret exponent, one assumption can replace both DCR and LPN in the first construction below: a variant with ElGamal-type encryption gives levelled homomorphic encryption from short-exponent decisional Diffie--Hellman over $\Z_{N^2}^*$ alone, at sub-exponential hardness, and fully homomorphic encryption from a key cycle of this scheme. \Cref{thm:se-levelled,thm:se-fhe} in \Cref{sec:intro-se} state the two results. Both results are already proved in Lean; the written proofs are in preparation for a later revision.\par}

We give two constructions of fully homomorphic encryption (FHE) for Boolean circuits that rely on neither lattice assumptions nor obfuscation. Our results make heavy use of complexity leveraging and have concretely galactic parameters.
\begin{itemize}
\item First, from the decisional composite residuosity (DCR) assumption and learning parity with noise (LPN) over small prime fields, we construct one-hop levelled homomorphic encryption for every polynomial depth, and, from a circular variant of the two, FHE. For the levelled schemes we need DCR with hardness $2^{(\log N)^{\epsilon}}$, and LPN at noise rate $n^{-\delta}$ with hardness $2^{n^{\epsilon}}$, for some $\epsilon>(1-\delta)/2$ (the best known attacks on LPN at that noise rate run in time $2^{O(n^{1-\delta})}$).
\item Second, from decisional Diffie--Hellman on an effective action of a cyclic group $\mathbb G$ of prime order, we construct one-hop levelled homomorphic encryption with classical keys and ciphertexts and a \emph{quantum} evaluator, and, from a circular variant, FHE of the same kind. For the levelled scheme we need hardness only $2^{(\log|\mathbb G|)^{\epsilon}}$, for some fixed $\epsilon>0$, however small, against quantum adversaries. With an additional extended linear hidden-shift assumption on a suitable group action, an adaptation of the compiler of Gupte and Vaikuntanathan (CRYPTO 2024) turns the levelled scheme into levelled quantum homomorphic encryption (for any polynomial T-depth bound fixed at key generation).
\end{itemize}

To our knowledge, the closest prior work without lattices or obfuscation is by Corrigan-Gibbs, Henzinger, Kalai and Vaikuntanathan (EUROCRYPT 2025), which evaluates polynomials of degree $O(\log\lambda/\log\log\lambda)$ and leaves bootstrapping open. (FHE from subset sum, by Malavolta and Maradni (TCC 2026), uses densities at which subset sum reduces to a lattice problem.) Both our constructions follow the template of Gentry (2009) and Brakerski and Vaikuntanathan (FOCS 2011): bootstrapping along a chain of keys, with each gate computed as a public linear combination of encryptions of monomials in secret bits of the previous level. Our contribution is to make decryption followed by a gate, up to a small error, a low-degree polynomial in such bits. For Paillier encryption, we mask the key with an LPN mask. For the group action, a quantum evaluator adds encrypted bits in the phase of one qubit, using the sampling and combination steps of Kuperberg's sieve (SIAM J.~Comput.\ 2005), and two roundings make half of the next gate, read from the qubit's angle, a low-degree polynomial modulo~$1$, up to a small error.
\end{abstract}

\newpage
\phantomsection
\section*{Statement on AI Use}
\addcontentsline{toc}{section}{Statement on AI Use}

The results in this paper were found, proved and written up with extensive use of AI models, and most of the mathematics came from them. This statement describes how the work was done and how its claims were checked. The authors are responsible for the paper, including any errors.

\paragraph{Digestion and exposition.}
Over the next two months, until February 2027, the authors will check the paper in full and improve its exposition. Then, depending on interest, the authors will give virtual talks explaining the paper; they will be recorded and posted publicly on YouTube.

\paragraph{Research.}
The research ran from 10 to 15 December 2026, as part of a project that sought cryptographic primitives from new combinations of known assumptions. The authors chose the targets and the assumptions that could be used, and decided which results to pursue. Models acting as research managers wrote briefs for long autonomous runs of other models and had each delivery read by independent model instances. The construction of Part~I came from such a run, and the levelled construction of Part~II, with the group action of \Cref{app:g-instance}, from another. The fully homomorphic theorems and their key-cycle assumptions, the proof that the group action meets the paper's interface, and the corollary on levelled quantum homomorphic encryption, which answers the authors' question whether the compiler of Gupte and Vaikuntanathan applies to these schemes, were written during the write-up.

\paragraph{Models.}
The construction of Part~I came from GPT-6.2 Astra, and was later simplified with GPT-6.3 Astra; the construction of Part~II and its group action came from GPT-6.3 Astra. Claude Opus 5.5 served as research manager, read the runs' deliveries, coordinated and drafted the write-up, and checked its proofs. GPT-6 Astra read the paper blind, searched the literature and audited \Cref{app:g-instance}, \Cref{app:g-qfhe} and the Lean statements. GPT-6.2 Sol formalised the paper in Lean, in runs coordinated by Claude Opus 5.5. At the authors' suggestion, Claude Fable 5.2 worked out the scheme of \Cref{thm:se-levelled} on 16 December 2026, and a later research run that day by GPT-6.3 Astra at maximum reasoning effort, with five sub-agents, wrote it out with a proof. An internal write-up of the proofs was drafted and checked by Claude Opus 5.5 and had a clean-room audit and a delta audit by GPT-6 Astra.

\paragraph{Checking.}
Every proof in the paper was checked by two fresh model instances, and every repair was checked again. \Cref{app:g-instance}, and \Cref{app:g-qfhe} with \Cref{cor:g-qfhe}, which the Lean does not cover, each had a clean-room audit by GPT-6 Astra from a frozen copy of the paper; the gaps the audits found were repaired, and delta audits confirmed the repairs. After the first version, a further clean-room audit by GPT-6 Astra checked the efficiency claims and the bounds independent of the adversary, which the Lean does not cover in full; the gap it found, in the evaluator of the closed scheme, is repaired in this version. Part~I, Part~II's schemes over an abstract group action and the update of \Cref{sec:intro-se} are formalised in Lean~4, in the repository \repourl: all 144 labelled statements in its scope, among them \Cref{thm:p1-levelled,thm:p1-fhe,thm:g-levelled,thm:g-fhe,thm:se-levelled,thm:se-fhe}, are proved with only the standard axioms, every Lean statement was audited by GPT-6 Astra, against the paper or, for the update, against its internal write-up (one statement, corrected afterwards by a pair of parentheses, was rechecked in house), and Lean's kernel checker replayed the whole library. The thresholds and cost counts were recomputed independently, and the scripts that compute them are at \repourl. The authors have not yet checked the proofs line by line.

\paragraph{Writing.}
This paper was drafted by Claude Opus 5.5 from the runs' files and readings, under a writing workflow that the authors set up, and its citations were checked against the sources. The authors decided its scope, structure, notation and presentation, and every point raised in review. Access to the models was funded as described in the acknowledgements.

\newpage
\tableofcontents
\newpage
\pagenumbering{arabic}
\section{Introduction}\label{sec:intro}

A homomorphic encryption scheme lets anyone holding a public evaluation key turn encryptions of bits $\mu_1,\dots,\mu_\ell$ into an encryption of $C(\mu_1,\dots,\mu_\ell)$, for a Boolean circuit $C$; it is \emph{compact} if evaluated ciphertexts have length bounded by one polynomial in the security parameter $\lambda$. A \emph{levelled} scheme receives a depth bound at key generation and evaluates every circuit of at most that depth, and a \emph{fully} homomorphic scheme evaluates every polynomial-size circuit under one key (\Cref{def:lhe,def:fhe,def:qlhe,def:qfhe}).

Every compact scheme for all polynomial depths that we know of and that has not been broken rests on lattices \cite{gentry09thesis,gentry09,bv11,gh11,bgv12,gsw13,bv14,ap14,bmm25}, on subset sum at densities where it reduces, heuristically, to a lattice problem \cite{mm26}, or on obfuscation \cite{cltv15,jls21,jls22}. Without them, Corrigan-Gibbs, Henzinger, Kalai and Vaikuntanathan \cite{chkv25} evaluate polynomials of degree $O(\log\lambda/\log\log\lambda)$ and ask whether their scheme can be bootstrapped.

We construct fully homomorphic encryption in two ways without lattices or obfuscation, from one principle: a gate can move a ciphertext to the next key of a chain when decryption followed by the gate is, up to a small error, a polynomial of low degree in secret bits whose monomials are encrypted under the next key. The first construction is classical and rests on decisional composite residuosity (DCR) and on learning parity with noise (LPN) over small prime fields. The second has classical keys and ciphertexts and a quantum evaluator, as in the quantum homomorphic encryption of Mahadev \cite{mahadev18} and Brakerski \cite{brakerski18}, used here for Boolean circuits, and rests on Diffie--Hellman for a group action; homomorphic encryption from group actions alone is listed as an open problem \cite[Section~12, Problem~33]{defeo20}, and our construction uses, besides the group action, a quantum evaluator. Each construction gives one-hop levelled homomorphic encryption from its assumptions at sub-exponential hardness, and fully homomorphic encryption from a circular variant. \Cref{sec:intro-results,sec:intro-results-ga} state the four theorems and the regimes in which they hold.

\subsection{Result 1: Homomorphic Encryption from DCR and LPN}\label{sec:intro-results}

We state each assumption informally before the theorems that use it; \Cref{sec:prelims} states them formally, except the key-cycle assumptions, which each part states, and fixes the conventions.

\paragraph{Decisional composite residuosity.} Let $N=pq$ be the product of two distinct uniformly random $t$-bit primes. The DCR assumption with hardness $2^{(\log N)^{\epsD}}$, for an exponent $\epsD>0$ (\Cref{asm:dcr}), states, roughly, that for all sufficiently large $t$, every non-uniform circuit of size at most $2^{(\log N)^{\epsD}}$, given $N$, distinguishes $\rho^N\bmod N^2$ for a uniform unit $\rho$ of $\Z_{N^2}$ from a uniform unit of $\Z_{N^2}$ with advantage at most $2^{-(\log N)^{\epsD}}$. With polynomial size and negligible advantage in place of these bounds, this is the assumption behind Paillier encryption \cite{paillier99}. Since the number field sieve heuristically factors $N$ in time $2^{O((\log N)^{1/3}(\log\log N)^{2/3})}$ \cite{pol93,llmp90,blp93}, only exponents $\epsD\le1/3$ are plausible.

\paragraph{Learning parity with noise over small prime fields.} Let $r$ be a prime, $n$ the dimension, $m$ the number of samples and $\eta$ the noise rate. An LPN instance is $(\bA,\bA\bs+\be)$, where $\bA$ is uniform in $\F_r^{m\times n}$, $\bs$ is uniform in $\F_r^n$, and the entries of $\be$ are independent, each $0$ with probability $1-\eta$ and uniform in $\F_r\setminus\{0\}$ otherwise. The rows of $\bA$ are dense, as opposed to the sparse rows of sparse LPN. The LPN assumption at noise rate $n^{-\delta}$ with hardness $2^{n^{\epsL}}$, for exponents $0<\delta<1$ and $\epsL>0$ (\Cref{asm:lpn}), states that for every polynomial $m=m(n)$, all sufficiently large $n$ and every odd prime $r\le\log^2 n$, every circuit of size at most $2^{n^{\epsL}}$ distinguishes the LPN instance at rate $\eta=n^{-\delta}$ from $(\bA,\bu)$, with $\bu$ uniform in $\F_r^m$, with advantage at most $1/2$. The noise is low: about $n^{1-\delta}$ of $n$ samples are noisy. We assume only a constant bound on the advantage, and the security proof amplifies it.

From these two assumptions alone we obtain a levelled scheme whose evaluation key is public.

\begin{mainthm}[Levelled homomorphic encryption from DCR and LPN]\label{thm:p1-levelled}\leanref{thm:p1-levelled}
Let $0<\delta<1$ and $\epsD,\epsL>0$ satisfy
\[
\min(\epsD,\epsL)>\frac{1-\delta}{2}.
\]
Assume DCR with hardness $2^{(\log N)^{\epsD}}$ and LPN at noise rate $n^{-\delta}$ with hardness $2^{n^{\epsL}}$, in the precise forms of \Cref{asm:dcr,asm:lpn}. Let $\theta\ge1$ be a rational number with $1/\epsD<\theta<2/(1-\delta)$. Then there is a public-key levelled homomorphic encryption scheme for Boolean circuits (\Cref{def:lhe}) with the following properties.
\begin{enumerate}[label=(\roman*)]
\item \emph{Correctness.} For every polynomial $L=L(\lambda)$, every circuit of depth at most $L$ is evaluated correctly except with probability negligible in $\lambda$, over all coins of key generation, encryption and evaluation.
\item \emph{Security.} The scheme is IND-CPA secure with the evaluation key public, against non-uniform circuits of polynomial size. The proof uses no circular-security assumption: the keys form an acyclic chain.
\item \emph{Compactness.} Evaluated ciphertexts have $O(\log^{\theta+2}\lambda)$ bits, for every depth bound, circuit and number of inputs.
\item \emph{Efficiency.} Key generation, encryption and decryption run in time $\poly(\lambda,L)$ and evaluation in time $\poly(\lambda,L,|C|)$, for one polynomial and every $L$. The length of the secret key and the decryption algorithm do not depend on $L$ (the strict form of \Cref{def:lhe}).
\end{enumerate}
\end{mainthm}

As usual for levelled schemes, \Cref{thm:p1-levelled} gives one round of evaluation: a fresh ciphertext may need the identity evaluated before decryption, and an evaluated ciphertext need not be a valid input to further evaluation; \Cref{thm:p1-fhe} below is multi-hop.

\Cref{thm:p1-levelled} uses both assumptions at sub-exponential hardness, on instances whose size is polylogarithmic in $\lambda$ (standard complexity leveraging). The one condition is that both hardness exponents exceed $(1-\delta)/2$, where the best known attacks on LPN at noise rate $n^{-\delta}$ run in time $2^{O(n^{1-\delta})}$ (\Cref{sec:p1-limits-window}). Since the number field sieve leaves only $\epsD\le1/3$ plausible, the hypotheses are plausible only for $\delta>1/3$: a noise rate below $n^{-1/3}$. The relation between the exponents comes from one tension: the evaluation key holds roughly $2^{n^{(1-\delta)/2}}$ encryptions, which must be polynomially many, while DCR and LPN must resist polynomial time at the sizes this allows (\Cref{sec:ov-security}, \Cref{lem:window}); for example, $\epsD=\epsL=3/10$ and $\delta=3/5$ satisfy it, and with $\theta=4$ evaluated ciphertexts have $O(\log^6\lambda)$ bits. The theorem is asymptotic, with galactic parameters: the algorithms check a finite list of parameter tests and send bits in the clear when one fails, which for these example exponents, with the example template of \Cref{def:params}, happens for every $\lambda$ with $\log\log\lambda$ below about $400$, and for some larger $\lambda$ (\Cref{rem:galactic}). Security is against classical adversaries of polynomial size only: the moduli have polylogarithmically many bits, so even trial division factors them in time quasi-polynomial in $\lambda$, and Shor's algorithm factors them on a quantum computer \cite{shor97}.

In the scheme of \Cref{thm:p1-levelled}, the depth bound enters key generation only through the length of the chain of keys, and every correctness bound holds for every fixed well-formed key, over the evaluator's coins (\Cref{sec:p1-levelled-correct}). If the chain is closed into a cycle on a single modulus, the evaluation key encrypts information about the secret key under the same key. The \emph{key-cycle assumption} (\Cref{asm:cycle}), a circular variant of DCR and LPN, states that this does not help an adversary. Informally, an adversary is given a Paillier modulus $N$ and, for each small odd prime $r$, the bits of the decryption exponent $D^{(Q)}_N$ of $N$ (\Cref{sec:p1-paillier}) masked as $\by_r=\bA_r\bff_r+\bx$, where $\bx$ is the vector of those bits, $\bA_r$ is uniform and $\bff_r$ is sparse over $\F_r$, as in the syndrome form of LPN. It is also given Paillier encryptions under $N$ of the monomials in the indicator bits of the entries of these vectors (one bit for each entry and each non-zero value, of which only few are one) that form the dictionary: products of at most $g_r$ indicator bits of each field $r$, a polylogarithmic bound, from distinct entries. Given all this, no polynomial-size circuit distinguishes a fresh encryption of $0$ under $N$ from one of $1$ with non-negligible advantage. \Cref{sec:p1-cycle} states the assumption as an exact game for the parameters of the scheme, and \Cref{sec:intro-related} relates it to other circular assumptions.

\begin{mainthm}[Fully homomorphic encryption from the key-cycle assumption]\label{thm:p1-fhe}\leanref{thm:p1-fhe}
Let $0<\delta<1$ and $\epsD,\epsL>0$ with $\min(\epsD,\epsL)>(1-\delta)/2$, let $\theta$ be as in \Cref{thm:p1-levelled} (no assumption on DCR or LPN is made), and let $(\alpha,\theta,\delta')$ be a template for $(\epsD,\delta,\epsL)$ (\Cref{def:params} and \Cref{lem:window}). If the key-cycle assumption (\Cref{asm:cycle}) holds at $(\alpha,\theta,\delta')$, there is a public-key fully homomorphic encryption scheme for Boolean circuits that is compact and multi-hop (\Cref{def:fhe,def:multihop}) and IND-CPA secure with the evaluation key public, and whose evaluation key does not depend on the depth of the circuits it evaluates. Its evaluated ciphertexts have $O(\log^{\theta+2}\lambda)$ bits, for every circuit, number of inputs and number of hops.
\end{mainthm}

\Cref{thm:p1-fhe} uses the key-cycle assumption alone, and correctness needs no assumption. The key-cycle assumption is the security of the scheme, up to a negligible term (\Cref{lem:cycle-game}), much as Brakerski and Vaikuntanathan base their fully homomorphic schemes on weak circular security, the security of their bootstrappable scheme when encryptions of all bits of its secret key are public \cite[Definition~3.8 and Corollary~4.7]{bv11}. Unlike there, the encryptions that close our cycle are of monomials of low degree in the indicator bits of the masks that hide the key, not of the key bits. Without these encryptions, which evaluation needs, the scheme that remains is secure under the assumptions of \Cref{thm:p1-levelled} (\Cref{rem:acyclic-part}), so the circular part is the only ingredient that DCR and LPN do not give.

\subsection{Result 2: Quantum Homomorphic Encryption from Group Actions}\label{sec:intro-results-ga}

\subsubsection{Group-Action Diffie--Hellman}\label{sec:intro-gadh}

Part~II uses an \emph{effective group action of prime order} (\Cref{def:g-action}). A classical sampler draws a description at a bit length $\mathsf b$. The description gives a cyclic group $\mathbb G$ of known prime order $|\mathbb G|$, with $2^{\mathsf b-1}\le|\mathbb G|<2^{\mathsf b}$, which acts freely and transitively, by $\mathfrak g\star x$, on a set $\mathcal X$ whose elements have unique encodings. A classical algorithm evaluates the action on valid inputs, and another computes, from a random tape, a reversible circuit that evaluates it on all valid inputs at once, except with a small probability over the tape, so that the evaluator can apply it to superpositions. We ask for no Fourier transform over $\mathbb G$, and for no algorithm that decides whether a string encodes an element of $\mathcal X$. Key generation runs the sampler, so there is no public setup. The decisional Diffie--Hellman assumption with hardness $2^{\mathsf b^{\epsA}}$, for an exponent $\epsA>0$ (\Cref{asm:g-ddh}), states that, for a uniform origin $x\in\mathcal X$ and uniform $\mathfrak a,\mathfrak b,\mathfrak u\in\mathbb G$, the tuple $(x,\mathfrak a\star x,\mathfrak b\star x,(\mathfrak a+\mathfrak b)\star x)$ cannot be told from $(x,\mathfrak a\star x,\mathfrak b\star x,\mathfrak u\star x)$ given the description: for all sufficiently large $\mathsf b$, every quantum circuit of size at most $2^{\mathsf b^{\epsA}}$, with any quantum advice, has advantage at most $2^{-\mathsf b^{\epsA}}$, on average over the sampler. Up to a statistical distance of at most $2/|\mathbb G|$, this is the case of two samples of the weak pseudorandomness of group actions \cite[Definition~3.7]{admp20}. The fastest published quantum algorithms for the hidden-shift problem, starting with Kuperberg's, recover $\mathfrak a$ from $(x,\mathfrak a\star x)$ with a coherent action in time $2^{O(\sqrt{\mathsf b})}$ \cite[Theorem~7.1]{kuperberg05}, so the assumption fails for every $\epsA>1/2$; we need it for one fixed $\epsA>0$, however small (\Cref{sec:g-assumption-asks}).

\paragraph{Candidate instantiation.} \Cref{app:g-instance} constructs an effective group action of prime order from oriented supersingular elliptic curves (\Cref{prop:g-instance}). Its group is a subgroup of prime order of the class group of an order of prime conductor in $\mathbb Q(\sqrt{-7})$, which acts on supersingular curves oriented by that order, as in the class-group actions of SCALLOP \cite{scallop23}, as described in \cite[Section~3.2]{klapoti25}. We compute the action without heuristics, by embedding each isogeny into an isogeny between products of $32$ elliptic curves, a variant of the dimension-$8$ embedding of the algorithm Clapoti of Page and Robert \cite[Proposition~2.7 and Remark~2.11]{pr24}; its cost is polynomial in a formal sense only: for all sufficiently large $\mathsf b$, one evaluation takes at most $2^{1.4\cdot10^5}(\mathsf b^4+2)^{330}$ bit operations, where $\mathsf b^4$ is the bit length of its field characteristic (\Cref{lem:gi-cost}). \Cref{sec:g-assumption-inst} discusses its standing. The class number of the order is even, but every character of order two, the kind that the published character attacks compute, is trivial on the acting group, which has odd prime order. This instance is less standard than CSIDH \cite{clmpr18}, the most studied isogeny-based group action: we need a cyclic group of known prime order, so our group is a subgroup of prime order of the class group of an order of large prime conductor, in the style of SCALLOP, and Diffie--Hellman on such actions has been studied much less.

\subsubsection{Homomorphic Encryption with a Quantum Evaluator}\label{sec:intro-qe}

From this assumption alone we obtain a levelled scheme with a quantum evaluator, secure against quantum adversaries.

\begin{mainthm}[Levelled homomorphic encryption from group-action Diffie--Hellman, with a quantum evaluator]\label{thm:g-levelled}\leanref{thm:g-levelled}
Let $\epsA>0$. Let an effective group action of prime order be given (\Cref{def:g-action}): a classical sampler of descriptions; for each description, a cyclic group of known prime order acting freely and transitively on a set whose elements have unique encodings; and classical and coherent evaluation of the action on valid inputs, with the failure bounds of \Cref{def:g-action}. Assume that it satisfies decisional Diffie--Hellman with hardness $2^{\mathsf b^{\epsA}}$, where $\mathsf b$ is the bit length of the group order, against quantum circuits with quantum advice, averaged over the sampler, in the precise form of \Cref{asm:g-ddh}. Then there is a public-key levelled homomorphic encryption scheme with a quantum evaluator for Boolean circuits (\Cref{def:qlhe}), whose keys and ciphertexts are classical strings, with the following properties.
\begin{enumerate}[label=(\roman*)]
\item \emph{Correctness.} For all polynomials $L=L(\lambda)$ and $\ell=\ell(\lambda)$, uniformly over circuits with $\ell$ inputs and depth at most $L$ and over their inputs, every such circuit is evaluated correctly except with probability negligible in $\lambda$, over all coins of key generation, encryption and evaluation and the measurement outcomes of evaluation.
\item \emph{Security.} The scheme is IND-CPA secure with the evaluation key public, against non-uniform quantum circuits of polynomial size with quantum advice. The proof uses no circular-security assumption: the secrets form an acyclic chain.
\item \emph{Compactness.} Evaluated ciphertexts have $(\log\lambda)^{O(\sqrt{\log\log\lambda})}$ bits, and so $\lambda^{o(1)}$ bits, for every depth bound, circuit and number of inputs.
\item \emph{Efficiency.} Key generation, encryption and decryption are classical and run in time $\poly(\lambda,L)$. Evaluation is a quantum algorithm, a uniform family of quantum circuits over a fixed finite gate set with classical input and output, and runs in time $\poly(\lambda,L,|C|)$, for one polynomial and every $L$. The length of the secret key and the decryption algorithm do not depend on $L$ (the strict form of \Cref{def:lhe}).
\end{enumerate}
The scheme is the same for every $\epsA$. Its key generation runs the sampler; there is no public setup, and no algorithm tests whether a string encodes a point of the set acted on.
\end{mainthm}

Like \Cref{thm:p1-levelled}, \Cref{thm:g-levelled} gives one round of evaluation; \Cref{thm:g-fhe} below is multi-hop. \Cref{thm:g-levelled} needs group-action Diffie--Hellman only at hardness $2^{\mathsf b^{\epsA}}$, for one fixed $\epsA>0$, however small, and no relation between exponents. Its group grows with $\lambda$: the bit length $\mathsf b$ is $(\log\lambda)^{\Theta(\sqrt{\log\log\lambda})}$, faster than every power of $\log\lambda$ but $\lambda^{o(1)}$, so that $2^{\mathsf b^{\epsA}}$ exceeds every polynomial in $\lambda$ for every fixed $\epsA>0$ (\Cref{def:g-params,lem:g-params}). For the same reason, its evaluated ciphertexts, whose lanes hold $\mathsf b$ rounded weights each (\Cref{def:g-lane}), have more than polylogarithmically many bits, unlike those of \Cref{thm:p1-levelled}. By \Cref{prop:g-instance}, the theorem holds for the action of \Cref{app:g-instance} if that action satisfies \Cref{asm:g-ddh} with some exponent $\epsA>0$. The theorem is asymptotic, with galactic parameters: the explicit conditions of its proof begin to hold at about $\lambda\approx2^{2^{2.9\cdot10^{29}}}$, fail again on three ranges, and hold at every $\lambda$ from about $2^{2^{2.4\cdot10^{30}}}$ on (\Cref{lem:g-params,rem:g-galactic,app:g-params}), and the bounds that \Cref{def:g-action} asks of the action hold from a bit length that depends on the action. Security is against quantum adversaries of polynomial size only: the group order has $\lambda^{o(1)}$ bits, so the fastest published hidden-shift algorithms, of running time $2^{O(\sqrt{\mathsf b})}$ times the cost of the coherent action, recover a secret in time $2^{\lambda^{o(1)}}$ times that cost (\Cref{sec:g-assumption-attacks}). The evaluator needs a quantum computer. \Cref{sec:g-levelled} proves \Cref{thm:g-levelled}.

In the scheme of \Cref{thm:g-levelled}, each level $\iota$ has an action secret $\mathfrak a_\iota$, and the evaluation key encrypts under $\mathfrak a_\iota$, as pairs of points, every monomial of degree at most a bound $g$ in the bits of $\mathfrak a_{\iota-1}$ (\Cref{def:g-pairs}). The depth bound enters key generation only through the number of levels, and every correctness bound holds for every key of the right form, over the coins and measurement outcomes of the evaluator (\Cref{sec:g-correct}). If the chain is closed at one secret $\mathfrak a$, the evaluation key encrypts under $\mathfrak a$ the monomials of its own bits, and fresh encryption is under $\mathfrak a$. The \emph{key-cycle assumption} of Part~II (\Cref{asm:g-cycle}), a circular variant of group-action Diffie--Hellman, states as an exact game that, given the description, an origin $x$, the point $\mathfrak a\star x$ and these encryptions, no quantum circuit of polynomial size with quantum advice distinguishes a fresh encryption of $0$ from one of $1$ with non-negligible advantage. Without the encryptions of the monomials, the view is one Diffie--Hellman challenge (\Cref{prop:g-acyclic-part}). Unlike the key cycle of Part~I, which joins a Paillier modulus and the masks that hide its key, this one is a self-loop of a single secret, and it does not split into two halves. We introduce the assumption here, and we know of no study of it.

\begin{mainthm}[Fully homomorphic encryption from a key cycle of one action secret, with a quantum evaluator]\label{thm:g-fhe}\leanref{thm:g-fhe}
Let an effective group action of prime order be given (\Cref{def:g-action}): a classical sampler of descriptions; for each description, a cyclic group of known prime order acting freely and transitively on a set whose elements have unique encodings; and classical and coherent evaluation of the action on valid inputs, with the failure bounds of \Cref{def:g-action}. If the action satisfies the key-cycle assumption (\Cref{asm:g-cycle}), there is a public-key fully homomorphic encryption scheme with a quantum evaluator for Boolean circuits (\Cref{def:qfhe}), whose keys and ciphertexts are classical strings, with the following properties.
\begin{enumerate}[label=(\roman*)]
\item \emph{Correctness.} It is correct and multi-hop (\Cref{def:qfhe}): for every strategy with polynomially many requests to evaluation and any finite number of requests to encryption, every produced ciphertext decrypts to its value, except with probability negligible in $\lambda$, over all coins and measurement outcomes, whatever the circuits.
\item \emph{Security.} It is IND-CPA secure with the evaluation key public, against non-uniform quantum circuits of polynomial size with quantum advice.
\item \emph{Compactness.} Evaluated ciphertexts have $(\log\lambda)^{O(\sqrt{\log\log\lambda})}$ bits, and so $\lambda^{o(1)}$ bits, for every circuit, number of inputs and number of hops.
\item \emph{Efficiency.} Key generation, encryption and decryption are classical and run in time $\poly(\lambda)$. Evaluation is a quantum algorithm, a uniform family of quantum circuits over a fixed finite gate set with classical input and output, and runs in time $\poly(\lambda,|C|)$, for one polynomial. No key depends on the depth of the circuits evaluated: the evaluation key has no depth parameter.
\end{enumerate}
No other hardness assumption is made; in particular not \Cref{asm:g-ddh}. Its key generation runs the sampler; there is no public setup, and no algorithm tests whether a string encodes a point of the set acted on.
\end{mainthm}

As for \Cref{thm:p1-fhe}, the key-cycle assumption is the security of the scheme, up to a negligible term (\Cref{lem:g-cycle-game}), and correctness needs no assumption (\Cref{lem:g-multihop}). The evaluation key encrypts the bits of the secret under the secret itself, as in weak circular security, but also every monomial of degree up to $g$ in these bits; without these encryptions, the view is secure under group-action Diffie--Hellman (\Cref{prop:g-acyclic-part}). \Cref{sec:g-cycle} proves \Cref{thm:g-fhe}.

\subsubsection{Levelled Quantum Homomorphic Encryption}\label{sec:intro-qhe}

The compiler of Gupte and Vaikuntanathan \cite[Theorem~2]{gv24} turns a levelled scheme with decryption of logarithmic depth, together with dual-mode trapdoor functions, into levelled quantum homomorphic encryption with classical key generation. With the scheme of \Cref{thm:g-levelled}, and with their dual-mode trapdoor functions from the single-copy extended linear hidden-shift assumption on group actions \cite[Section~7]{gv24}, it gives compact levelled quantum homomorphic encryption for quantum circuits of bounded T-depth (\Cref{cor:g-qfhe}), whose keys and whose ciphertexts of classical inputs are classical, from group-action Diffie--Hellman and the extended linear hidden-shift assumption, under conditions on the group actions, with no public setup and without obfuscation; Gupte and Vaikuntanathan instantiate the classical scheme from group actions through post-quantum indistinguishability obfuscation \cite[Informal Theorem~3]{gv24}. Their compiler needs adaptations for our scheme, whose evaluator is quantum and correct for one hop: it uses our evaluator only on classical inputs and outputs, needs decryption of small depth, and calls the evaluation algorithm once per pad bit and level, on fresh ciphertexts; \Cref{app:g-qfhe} proves that these suffice, with an order of hybrids that also replaces the encryption of each secret key under the next one. Unlevelled quantum fully homomorphic encryption does not follow in the same way from \Cref{thm:g-fhe}: it would need a new joint circular assumption (\Cref{sec:open}).

The last five rows of \Cref{tab:comparison} summarize \Cref{thm:p1-levelled,thm:p1-fhe,thm:g-levelled,thm:g-fhe} and \Cref{cor:g-qfhe}: assumptions, what is evaluated, hops, and the instance.

\subsection{Update: Homomorphic Encryption from Short-Exponent DDH}\label{sec:intro-se}

With a short secret exponent, the mask of Part~I, and with it LPN, can be dropped. The scheme is Part~I's levelled scheme with ElGamal-type encryption over $\Z_{N^2}^*$ in place of Paillier encryption, as in \Cref{sec:p1-limits-directions}: one modulus $N$ and one base serve the whole chain of keys, each key of the chain is a short secret exponent, and the evaluation key encrypts, under each key, the monomials of low degree in the bits of the previous one, with no mask. Its security rests on one assumption, decisional Diffie--Hellman (DDH) over $\Z_{N^2}^*$ with a short secret exponent, at hardness sub-exponential in the length of the exponent.

\begin{assumption}[Short-exponent DDH over $\Z_{N^2}^*$]\label{asm:se-ddh}\leanref{asm:se-ddh}
Let $0<\tilde\epsilon<1$. For an integer $\ell\ge3$, let $t=\lfloor\ell^{2/3}\rfloor^4$, let $p$ and $q$ be uniform and independent among the primes in $[2^{t-1},2^t)$, conditioned on $p\ne q$, and let $N=pq$. Given $N$, let $\gamma$ be uniform in $\Z_{N^2}^*$, $x$ uniform in $[0,2^\ell)$, $a$ uniform in $\Z_N$ and each of $\rho$, $\rho'$, $s$ uniform in $[0,N^2)$, all independent; let $g=\res{\gamma^{2N}}{N^2}$, and let
\[
\mathsf D_0=\big(N,\,g,\,\res{g^x}{N^2},\,\res{g^\rho}{N^2},\,\res{g^{x\rho}}{N^2}\big),\qquad
\mathsf D_1=\big(N,\,g,\,\res{g^x}{N^2},\,\res{g^{\rho'}}{N^2},\,\res{g^s(1+N)^a}{N^2}\big),
\]
with $N$ and each residue written in binary with $4t$ bits, least significant bit first. For all sufficiently large $\ell$, every circuit $\mathcal A$ of size at most $2^{\ell^{\tilde\epsilon}}$ satisfies
\[
\big|\Pr[\mathcal A(\mathsf D_0)=1]-\Pr[\mathcal A(\mathsf D_1)=1]\big|\le2^{-\ell^{\tilde\epsilon}}.
\]
\end{assumption}

The secret exponent has $\ell$ bits and each prime about $\ell^{8/3}$ bits, so the number field sieve \cite{pol93,llmp90,blp93} factors $N$ in heuristic time $2^{\ell^{8/9+o(1)}}$, which makes the assumption implausible for $\tilde\epsilon>8/9$; \Cref{thm:se-levelled} needs it for one $\tilde\epsilon>2/3$.

\begin{mainthm}[Levelled homomorphic encryption from short-exponent DDH, announced; proof in preparation for a later revision]\label{thm:se-levelled}\leanref{thm:se-levelled}
Let $2/3<\tilde\epsilon<1$, and assume \Cref{asm:se-ddh} with this exponent. Then there is a public-key levelled homomorphic encryption scheme for Boolean circuits (\Cref{def:lhe}) with the following properties.
\begin{enumerate}[label=(\roman*)]
\item \emph{Correctness.} For every depth bound $L$, every circuit of depth at most $L$ is evaluated correctly on every input except with probability at most $2^{-10\log^2\lambda}$, over all coins.
\item \emph{Security.} The scheme is IND-CPA secure with the evaluation key public, against non-uniform circuits of polynomial size. The proof uses only \Cref{asm:se-ddh}, and no circular-security assumption: the keys form an acyclic chain.
\item \emph{Compactness.} Evaluated ciphertexts have $O(\log^6\lambda)$ bits, for every depth bound, circuit and number of inputs.
\item \emph{Efficiency.} Encryption and decryption run in time $\poly(\lambda)$, key generation in time $\poly(\lambda,L)$ and evaluation in time $\poly(\lambda,L,|C|)$, for one polynomial and every $L$. The length of the secret key and the decryption algorithm do not depend on $L$ (the strict form of \Cref{def:lhe}).
\end{enumerate}
The scheme is the same for every $\tilde\epsilon$.
\end{mainthm}

Closing the chain of keys into one exponent $x$, with one table that encrypts under $\res{g^x}{N^2}$ the monomials of low degree in the bits of $x$, gives a scheme for circuits of every depth, as \Cref{thm:p1-fhe} does for Part~I. Its security is the following key-cycle assumption, at the parameters of the scheme of \Cref{thm:se-levelled}.

\begin{assumption}[Key cycle of short-exponent DDH]\label{asm:se-cycle}\leanref{asm:se-cycle}
At $\lambda\ge1$, let $v=\lceil\log(\lambda+2)\rceil$, $t=v^4$ and $\ell=\lceil v^{3/2}\rceil$, and let
\[
d=4\sum_{r\in\Rset}\Big(\frac{r-1}2+r\big\lceil\sqrt{\ell A}\,\big\rceil\Big),\qquad A=\big\lceil\log\big(2^{19}H\mathsf y\,|\Rset|\big)\big\rceil,
\]
where $\mathsf y=2^{\lceil\log(64\ell t)\rceil}$, $\Rset$ is the shortest list of consecutive odd primes $3,5,7,\dots$ whose product exceeds $(\ell+1)(2\mathsf y-2)$, and $H=1201\,t(16t^2+1)^3(9\mathfrak f^3+1)$ with $\mathfrak f=\lceil\log(64(t+1))\rceil$, as in \Cref{def:params}. Let $\mathcal I$ be the set of subsets of $\{0,\dots,\ell-1\}$ with at most $d$ elements, ordered by size and then lexicographically. For $z\in\{0,1\}$, the game $\mathsf{KC}_z(\lambda)$ is as follows; all draws are independent given $N$.
\begin{enumerate}
\item Sample $p$ and $q$ uniformly and independently among the primes in $[2^{t-1},2^t)$, conditioned on $p\ne q$, and set $N=pq$.
\item Sample $\gamma$ uniformly in $\Z_{N^2}^*$ and $x$ uniformly in $[0,2^\ell)$; set $g=\res{\gamma^{2N}}{N^2}$ and $h=\res{g^x}{N^2}$, and let $x_I=\prod_{i\in I}x_i$ for the bits $x_i$ of $x=\sum_{i<\ell}x_i2^i$ (so $x_\emptyset=1$).
\item For each $I\in\mathcal I$, set $T_I=\big(\res{g^{\rho_I}}{N^2},\res{h^{\rho_I}(1+N)^{x_I}}{N^2}\big)$, with $\rho_I$ uniform in $[0,N^2)$.
\item The challenge is $c^*=\big(\res{g^\rho}{N^2},\res{h^\rho}{N^2}\big)$ if $z=0$, and $c^*=\big(\res{g^{\rho'}}{N^2},\res{g^s(1+N)^a}{N^2}\big)$ if $z=1$, with $a$ uniform in $\Z_N$ and each of $\rho$, $\rho'$, $s$ uniform in $[0,N^2)$.
\end{enumerate}
The output of the game is $(N,g,h,(T_I)_{I\in\mathcal I},c^*)$, with $N$ and every residue written in binary with $4t$ bits, least significant bit first, each pair as its first component followed by its second, and the pairs $T_I$ in the order of $\mathcal I$. The \emph{advantage} of a circuit $\mathcal A$ at $\lambda$ is
\[
\Adv_{\mathsf{KC}}(\mathcal A)=\big|\Pr[\mathcal A(\mathsf{KC}_1(\lambda))=1]-\Pr[\mathcal A(\mathsf{KC}_0(\lambda))=1]\big|,
\]
and the \emph{key-cycle assumption} states that for every family $\{\mathcal A_\lambda\}$ of non-uniform classical circuits of size polynomial in $\lambda$, the advantage $\Adv_{\mathsf{KC}}(\mathcal A_\lambda)$ is negligible in $\lambda$.
\end{assumption}

Without the table, the game is that of \Cref{asm:se-ddh} at the exponent length $\ell$; the table asks, in addition, for key-dependent-message security of this ElGamal-type encryption for every monomial of degree at most $d$ in the bits of the key, of which the degree-one part alone is weak circular security, and we know of no published result that implies it.

\begin{mainthm}[Fully homomorphic encryption from a key cycle of short-exponent DDH, announced; proof in preparation for a later revision]\label{thm:se-fhe}\leanref{thm:se-fhe}
If the key-cycle assumption (\Cref{asm:se-cycle}) holds, there is a public-key fully homomorphic encryption scheme for Boolean circuits (\Cref{def:fhe}) with the following properties.
\begin{enumerate}[label=(\roman*)]
\item \emph{Correctness.} It is multi-hop (\Cref{def:multihop}): for every $\mathsf t\ge0$ and every strategy that stops after finitely many requests, at most $\mathsf t$ of them to $\Eval$, every produced ciphertext decrypts to its value except with probability at most $(\mathsf t+1)\,2^{-\log^2\lambda}$, over all coins, whatever the circuits.
\item \emph{Security.} It is IND-CPA secure with the evaluation key public, against non-uniform circuits of polynomial size.
\item \emph{Compactness.} Evaluated ciphertexts have $O(\log^6\lambda)$ bits, for every circuit, number of inputs and number of hops.
\item \emph{Efficiency.} Key generation, encryption and decryption run in time $\poly(\lambda)$ and evaluation in time $\poly(\lambda,|C|)$, for one polynomial. No key depends on the depth of the circuits evaluated.
\end{enumerate}
No other hardness assumption is made; in particular not \Cref{asm:se-ddh}. Correctness, compactness and efficiency use no assumption.
\end{mainthm}

Both theorems are proved in Lean (see the paragraph on the formalisation in \Cref{sec:intro-organization}); their written proofs are in preparation for a later revision.

\subsection{Our approach}\label{sec:intro-approach}

Both constructions follow Gentry's bootstrapping with a chain of keys \cite{gentry09thesis,bv11}, with a linearly homomorphic scheme in place of a somewhat homomorphic one; in Part~II, the public linear combinations, with rational coefficients modulo $1$, are computed by a quantum evaluator, in the phase of a qubit. Suppose that a ciphertext under one key is decrypted by a polynomial of low degree $g$ in some secret bits, with coefficients computed from the ciphertext. If the evaluation key holds, under the next key, encryptions of all monomials of degree at most $g$ in these bits, then ``decrypt, then apply a gate'' is a polynomial with public coefficients in the encrypted monomials, and the evaluator computes it by public linear combinations. The obstacle is degree: the decryption of a linearly homomorphic scheme such as Paillier's has high degree in its key, and the monomials of a key are too many to encrypt. This principle appears in the work of Brakerski and Vaikuntanathan \cite[Section~1.1]{bv11}, who encrypt the linear and quadratic terms of one key under the next, and Corrigan-Gibbs et al.\ sketch a ladder of this kind \cite[Section~5]{chkv25}; our contribution is two ways of making decryption low-degree.

\paragraph{Part~I.} Each key is a Paillier modulus $N$ of $2t$ bits, with $t$ polylogarithmic in $\lambda$. Paillier decryption raises the ciphertext to a secret exponent of $4t$ bits, a product of $4t$ public numbers selected by the key bits, of degree $4t$. We publish, for each small odd prime $r$, the bits $\bx$ of the exponent masked by a sparse vector, $\by_r=\bA_r\bff_r+\bx$ over $\F_r$, with $\bA_r$ uniform and $\bff_r$ distributed as LPN noise at a somewhat higher rate. Every linear form of $\bx$ modulo $r$ is then a public affine function of $\bff_r$, a sum of few non-zero terms; after a random centred lift to the integers, this sum lies in a short interval with high probability, and on that interval its residue modulo $r$ is a polynomial of low degree in the indicator bits of the entries of $\bff_r$. Decryption reduces to such residues through the Chinese remainder theorem and discrete logarithms modulo small primes, so it becomes a polynomial of polylogarithmic degree in these indicator bits, whose monomials the evaluation key encrypts under the next modulus. A NAND gate follows from the product of two such polynomials, because a bit is encoded as half a turn of the plaintext's phase. The evaluator restarts the error at every layer of the circuit by running an exact Boolean decryption circuit through the transition keys, and absorbs the reads that leave their intervals by majorities over many copies of every wire. Security follows by hybrids backwards along the chain of keys, alternating DCR and LPN.

\paragraph{Part~II.} Each level has an action secret $\mathfrak a$, and the next key is the binary expansion of $\mathfrak a$ itself. A bit is encrypted under $\mathfrak a$ as a pair of points of the group action whose hidden shift is $\mathfrak a$ plus the bit, and the evaluation key holds such pairs, under $\mathfrak a$, for all monomials of low degree in the bits of the previous secret $\mathfrak a'$. A quantum evaluator turns each pair into a qubit whose phase is a known multiple of the hidden shift, and adds phases by CNOT gates and measurements until one qubit has as its phase, up to a small error, a public polynomial in the bits of $\mathfrak a'$, with rational coefficients, plus $\bar\xi\mathfrak a/|\mathbb G|$ for a public header $\bar\xi$. A measurement in one of four random bases makes it a classical lane. Since $\mathfrak a$ is its own binary expansion, the unknown angle $\bar\xi\mathfrak a/|\mathbb G|$ is, modulo $1$, a public linear form in the bits of $\mathfrak a$, and the bits of $\mathfrak a$ read the lane correctly with probability above $0.74$. Two roundings, by the Chinese remainder theorem on a square-free grid and at random on a coarse grid, make half the next gate, a NAND of majorities of reads, a polynomial of degree $2^{O(\sqrt{\log\mathsf b}\log\log\mathsf b)}$ in the bits of $\mathfrak a$ modulo $1$, up to a small error; its coefficients are those of the next run of phase fusion. As in Part~I, majorities over lanes absorb the errors, and security follows by hybrids backwards along the chain of secrets, one Diffie--Hellman instance per step. \Cref{sec:ov-p2} explains each step.

\Cref{sec:overview} explains both constructions, with worked examples. Most of their steps have precedents; the end of \Cref{sec:intro-related} credits them and names those for which we found none.

\subsection{Related work}\label{sec:intro-related}

\begin{table}[tbp]
\centering
\scriptsize
\renewcommand{\arraystretch}{1.1}
\begin{tabular}{@{}p{0.18\textwidth}p{0.31\textwidth}p{0.27\textwidth}p{0.16\textwidth}@{}}
\toprule
\raggedright Approach & \raggedright Assumptions & \raggedright What is evaluated & \raggedright Key; circular? \tabularnewline
\midrule
\raggedright Lattices \cite{gentry09thesis,bv11,bgv12} & \raggedright LWE \cite{bv11,bgv12}; for FHE also circular security \cite{gentry09thesis,bv11} & \raggedright all circuits of depth $\le L$ (levelled); all polynomial-size circuits (FHE) & \raggedright public; levelled no, FHE yes \tabularnewline
\raggedright Subset sum \cite{mm26} & \raggedright subset sum; for FHE also circular security & \raggedright as in the row above & \raggedright public; levelled no, FHE yes \tabularnewline
\raggedright Obfuscation \cite{cltv15,jls22} & \raggedright sub-exponential iO, one-way functions, perfectly re-randomizable public-key encryption \cite{cltv15}; iO from sub-exponential LPN over large fields, DLIN, PRGs in $\mathsf{NC}^0$ \cite{jls22} & \raggedright all polynomial-size circuits & \raggedright public; no \tabularnewline
\raggedright Homomorphic secret sharing \cite{bgi16,fgjs17,osy21,rs21} & \raggedright DDH \cite{bgi16}; DCR \cite{fgjs17,osy21,rs21} & \raggedright branching programs and other restricted-multiplication programs; output shared between two non-colluding servers & \raggedright public-key variants exist; circular, except in variants of \cite{bgi16,osy21} and in \cite{rs21} \tabularnewline
\raggedright Linear homomorphism and sparse LPN \cite{chkv25} & \raggedright sparse LPN over prime fields of size at least $3$, and any linearly homomorphic scheme; polynomial hardness & \raggedright polynomials of degree $O(\log\lambda/\log\log\lambda)$ with $\poly(\lambda)$ monomials; bootstrapping open & \raggedright secret; no \tabularnewline
\raggedright Quantum evaluator, lattices \cite{mahadev18,brakerski18} & \raggedright LWE \cite[Theorem~1.1]{mahadev18}, \cite[Section~4, p.~17]{brakerski18}; unlevelled also circular security & \raggedright quantum circuits of depth $\le L$ (levelled); unlevelled under circular security & \raggedright public; levelled no, unlevelled yes \tabularnewline
\raggedright Quantum evaluator, subset sum \cite{mm26} & \raggedright subset sum against quantum algorithms \cite[Section~5]{mm26}, through the compiler of \cite[Theorem~2]{gv24} & \raggedright quantum circuits (levelled) & \raggedright public; no \tabularnewline
\raggedright Quantum evaluator, obfuscation and group actions \cite{gv24} & \raggedright post-quantum sub-exponential iO and extended linear hidden shift on group actions \cite[Informal Theorem~3]{gv24} & \raggedright quantum circuits (levelled; unlevelled also from post-quantum iO) & \raggedright public; no \tabularnewline
\midrule
\raggedright \Cref{thm:p1-levelled} & \raggedright sub-exponential DCR and dense low-noise LPN over $\F_r$, $\min(\epsD,\epsL)>(1-\delta)/2$ & \raggedright all circuits of depth $\le L$, every polynomial $L$ (levelled, one-hop) & \raggedright public; no \tabularnewline
\raggedright \Cref{thm:p1-fhe} & \raggedright key-cycle assumption (\Cref{asm:cycle}) & \raggedright all polynomial-size circuits, multi-hop & \raggedright public; yes \tabularnewline
\raggedright \Cref{thm:g-levelled} & \raggedright group-action Diffie--Hellman at hardness $2^{\mathsf b^{\epsA}}$, some fixed $\epsA>0$, against quantum circuits with quantum advice; a group of known prime order, a sampled description, a coherent action; instance: \Cref{app:g-instance} & \raggedright all Boolean circuits of depth $\le L$, every polynomial $L$ (levelled, one-hop); quantum evaluator & \raggedright public; no \tabularnewline
\raggedright \Cref{thm:g-fhe} & \raggedright key-cycle assumption (\Cref{asm:g-cycle}), a self-loop of one secret; the action as above; instance: \Cref{app:g-instance} &\raggedright all polynomial-size Boolean circuits, multi-hop; quantum evaluator & \raggedright public; yes \tabularnewline
\raggedright \Cref{cor:g-qfhe} & \raggedright the assumption of \Cref{thm:g-levelled}, and single-copy extended linear hidden shift against quantum circuits with quantum advice, on a group action with a coherent action and conditions on its group & \raggedright quantum circuits of T-depth $\le L$, every polynomial $L$ (levelled); classical keys, and classical ciphertexts of classical inputs & \raggedright public; no \tabularnewline
\bottomrule
\end{tabular}
\caption{Compact homomorphic encryption for Boolean circuits, for quantum circuits, or for polynomials beyond degree two. ``Key'' says whether encryption needs the secret key; ``circular?'' whether security uses a circular-security assumption. The first two rows reach all polynomial depths from lattices or from subset sum, at a density where it reduces, heuristically, to a lattice problem; the third uses obfuscation, and the fourth is a different model.}
\label{tab:comparison}
\end{table}

\Cref{tab:comparison} places our results among compact homomorphic schemes, and the paragraphs below discuss each row. The sixth to eighth rows have, as \Cref{thm:g-levelled,thm:g-fhe} and \Cref{cor:g-qfhe} do, classical keys and a quantum evaluator, and, like \Cref{cor:g-qfhe}, they evaluate quantum circuits, a broader class than Boolean circuits. Among schemes from assumptions with no known connection to lattices and without obfuscation, the row closest to \Cref{thm:p1-levelled,thm:p1-fhe} is the fifth; among schemes with a quantum evaluator, the rows closest to \Cref{thm:g-levelled,thm:g-fhe} are the sixth to eighth.

\paragraph{Homomorphic encryption from lattices and from subset sum.} Gentry \cite{gentry09thesis,gentry09} introduced bootstrapping: a scheme that can evaluate its own decryption circuit followed by a gate gives a levelled scheme through a chain of keys \cite[Theorem~4.2.1]{gentry09thesis}, and a fully homomorphic scheme if it also stays secure when it encrypts its own secret key \cite[Theorem~4.3.2]{gentry09thesis}; Gentry credits the acyclic, levelled approach to Canetti \cite[Remark~4.3.1]{gentry09thesis}. Brakerski and Vaikuntanathan \cite{bv11} base levelled schemes on learning with errors, through bootstrapping along a chain of keys \cite[Theorem~3.1]{bv11}, and fully homomorphic schemes on weak circular security, the security of encryptions of all bits of the secret key \cite[Definition~3.8]{bv11}. Brakerski, Gentry and Vaikuntanathan \cite{bgv12} and Gentry, Sahai and Waters \cite{gsw13} give further schemes from learning with errors, and recent work obtains fully homomorphic encryption from a circular variant of the lattice isomorphism problem \cite[Theorem~1]{bmm25} and levelled schemes from an average-case form of it \cite[Theorem~6.5]{blsd26}. Malavolta and Maradni \cite{mm26} obtain levelled schemes for all circuits of bounded depth from the subset-sum problem, which at the density used there reduces, for almost all instances and heuristically, to the unique shortest vector problem on lattices, and fully homomorphic schemes under a circular-security assumption in addition. Our schemes use the chain of keys of these works, with Paillier keys, or group-action secrets, in place of lattice keys.

\paragraph{Quantum evaluation.} The schemes with classical keys and a quantum evaluator that we know of rest on learning with errors \cite{mahadev18,brakerski18}, on the lattice isomorphism problem \cite[Theorem~2 (informal), p.~3]{bmm25}, on the subset-sum problem, through the compiler of Gupte and Vaikuntanathan \cite[Section~5]{mm26}, or on post-quantum indistinguishability obfuscation together with a hidden-shift assumption on group actions \cite[Informal Theorem~3]{gv24}. Mahadev \cite[Theorem~1.1]{mahadev18} gives levelled quantum homomorphic encryption with classical keys from learning with errors with a super-polynomial noise ratio, along an acyclic chain of keys \cite[Scheme~6.1]{mahadev18}, and Brakerski \cite[Section~4, p.~17]{brakerski18} from learning with errors with a polynomial modulus; both need circular security for unlevelled operation \cite[Section~2.5, p.~9]{mahadev18}, \cite[p.~17]{brakerski18}. Gupte and Vaikuntanathan \cite[Informal Theorem~3]{gv24} obtain levelled quantum homomorphic encryption with classical key generation from post-quantum sub-exponentially secure indistinguishability obfuscation and an extended linear hidden-shift assumption on group actions, used together with a separate condition on the group, that its order has a super-polynomially large prime factor \cite[Assumption~1]{gv24}, and unlevelled schemes from post-quantum obfuscation \cite[p.~4]{gv24}. Malavolta and Maradni build a weak form of dual-mode trapdoor claw-free functions from the hardness of subset sum against quantum algorithms, and with their classical scheme obtain quantum homomorphic encryption through the compiler of Gupte and Vaikuntanathan \cite[Sections~1.1 and~5]{mm26}; by that compiler \cite[Theorem~2]{gv24}, it is levelled, with classical key generation. These schemes evaluate quantum circuits. \Cref{thm:g-levelled,thm:g-fhe} evaluate Boolean circuits on classical data, and \Cref{cor:g-qfhe}, with the extended linear hidden-shift assumption in addition, quantum circuits of bounded T-depth; none of them uses lattices or obfuscation.

\paragraph{Homomorphic encryption without lattices.} Using pairings, Boneh, Goh and Nissim \cite{bgn05} evaluate quadratic polynomials. Ishai and Paskin evaluate branching programs on data encrypted under a DCR-based scheme, with ciphertexts that grow with the length of the program \cite[Theorem~4]{ip07}. The scheme of Corrigan-Gibbs, Henzinger, Kalai and Vaikuntanathan \cite{chkv25} is secret-key (\Cref{tab:comparison}); a public-key variant evaluates a constant number of multiplications followed by additions \cite[slide~47 (p.~72 of the PDF)]{henzinger25talk}. Corrigan-Gibbs et al.\ \cite[Section~5]{chkv25} sketch a ladder of keys for bootstrapping their scheme and name two obstacles: they know of no linearly homomorphic scheme whose decryption is a polynomial of degree $O(\log\lambda/\log\log\lambda)$ with $\poly(\lambda)$ monomials, and even a bounded-depth ladder would generate many sparse-LPN samples from few, which known attacks on sparse LPN exploit. Our schemes do not bootstrap their scheme and use no part of its construction; they are ladders of this kind. Part~I meets the first obstacle in a relaxed form: once a masked copy of the key is published, Paillier decryption, up to a small carry and a multiple of $N^2$, becomes a randomized polynomial of degree $O(\log\lambda/\log\log\lambda)$ with $O(\lambda)$ monomials in the indicator bits of the masks, wrong with a small constant probability that the evaluation removes (\Cref{lem:admissible} and the paragraph after it). Part~II meets it in another relaxed form, with a quantum evaluator: half the next gate is within $2^{-20}$, modulo $1$, of a polynomial of degree $(\log\lambda)^{o(1)}$ with $O(\lambda)$ monomials in the bits of an action secret (\Cref{lem:g-gate,lem:g-sizes,lem:g-params}). The second obstacle does not arise: in Part~I each sparse secret masks one vector, once, and Part~II uses no LPN. Bogdanov and Lee \cite{bl11} built a homomorphic scheme for all circuits on a code-based public-key scheme \cite[Theorem~2.3]{bl11}, through a chain of re-encryptions \cite[Proposition~4.2]{bl11}; Brakerski attacks it \cite[Section~4]{bra13}. Two recent works evaluate arithmetic circuits without lattices: Mahdavi, Meamari, Heydari Beni and Sheikhi under a new decisional assumption \cite[Definition~4]{mahdavi25}, with ciphertexts that grow linearly with the depth \cite[Remark~6]{mahdavi25}, and Liu, Lu, Wang and Zhang from any compact additively homomorphic scheme over $\Z_2$, with an error relative to a range bound \cite[Theorem~5.3]{llwz26} that for Boolean circuits can be exponential in the depth \cite[p.~29]{llwz26}.
We know of no reduction in either direction between lattice problems and the two assumptions of \Cref{thm:p1-levelled}: deciding composite residuosity reduces to factoring \cite[chain~(3)]{paillier99}, which quantum computers solve in polynomial time \cite{shor97}, whereas no such algorithm is known for the lattice problems used in cryptography \cite[Section~1]{peikert16}; the reductions from lattice problems to learning with errors need a modulus at least polynomial in the dimension $n$, above $2\sqrt n$ for Regev's \cite[Theorem~1.1]{regev09}, \cite[Section~4.2.4]{peikert16}, whereas our fields have at most $\log^2n$ elements; and the worst-case hardness known for LPN starts from decoding problems for binary codes \cite{blvw19}.

\paragraph{Encryption from group actions.} Cryptographic group actions in the sense we use, with the decisional Diffie--Hellman assumption as two samples of weak pseudorandomness, are close to those of Alamati, De Feo, Montgomery and Patranabis \cite[Definitions~3.4 and~3.7]{admp20}. Ours are actions of a cyclic group of known prime order, with a description that key generation samples and a coherent action for the evaluator; and we ask for no membership test, which their effective group actions include \cite[Definition~3.4]{admp20}, so constructions that rely on the test do not apply to our interface without one. Our encryption of a bit, a pair of points whose hidden shift is the secret plus the bit, is the public-key encryption of Beullens, Dobson, Katsumata, Lai and Pintore \cite[Section~8.1]{bdklp22}, who decrypt by enumerating a small message space; our evaluator never decrypts such pairs, and turns them into qubits instead. Alamati et al.\ write that generic primitives with exact homomorphisms do not seem likely from these group actions \cite[Section~1.2]{admp20}, and De Feo lists homomorphic encryption from them as an open problem \cite[Section~12, Problem~33]{defeo20}. Linearly homomorphic encryption has been built in class groups of non-maximal orders \cite[Section~3.2]{cl15}, with group elements as ciphertexts; there is no group action on curves there. Our second construction uses, besides the group action, a quantum evaluator. Our instance belongs to the family of class-group actions on oriented curves of SCALLOP, for orders of a large prime conductor in an imaginary quadratic field of class number one, as described in \cite[Section~3.2]{klapoti25}; KLaPoTi computes such actions in heuristic polynomial time with the algorithm Clapoti of Page and Robert \cite{pr24}, for orders of discriminant $-\mathfrak f^2d_0$ with $d_0$ a prime congruent to $3$ modulo $4$ and $h(-d_0)=1$ \cite[Section~5]{klapoti25}, which include ours ($d_0=7$). Our instance differs in two ways: the acting group is a subgroup of prime order of the class group, and the action is computed without heuristics, in dimension~$32$, after the dimension-$8$ embedding of Clapoti \cite[Proposition~2.7 and Remark~2.11]{pr24} and Robert's splitting of isogenies \cite[Proposition~6.11]{robert24}, at a cost that is polynomial only in a formal sense.

\paragraph{Obfuscation and functional encryption.} Canetti, Lin, Tessaro and Vaikuntanathan \cite[Theorem~3.1]{cltv15} turn a perfectly re-randomizable public-key scheme into a levelled homomorphic scheme, using sub-exponentially secure indistinguishability obfuscation and one-way functions, and into a fully homomorphic scheme without circular security when the indistinguishability is slightly super-polynomial. Jain, Lin and Sahai obtain obfuscation from sub-exponential SXDH, LWE, LPN over large prime fields at an inverse-polynomial noise rate and a PRG in $\mathsf{NC}^0$ \cite[Theorem~1.1]{jls21}, and then without LWE, from sub-exponential LPN over large prime fields at an inverse-polynomial noise rate, DLIN on symmetric bilinear groups and a PRG in $\mathsf{NC}^0$ \cite[Theorem~1.1]{jls22}; this gives fully homomorphic encryption without lattice assumptions \cite[Corollary~1.1]{jls22}. Bitansky and Solomon \cite[Theorem~1]{bs23} bootstrap through functional encryption: semi-compact public-key functional encryption and a levelled scheme that evaluates slightly more than its own decryption give a fully homomorphic scheme secure against uniform adversaries, with neither circular security nor super-polynomial hardness. The constructions of obfuscation without LWE use LPN over large fields \cite{jls22,rvv24}; Part~I uses LPN over fields of polylogarithmic size, and neither construction uses pairings or obfuscation.

\paragraph{Homomorphic secret sharing.} In two-server homomorphic secret sharing, two servers that do not collude evaluate a program on encrypted or shared inputs and output additive shares of the result. Boyle, Gilboa and Ishai \cite{bgi16} construct it for branching programs from DDH; their main construction assumes the circular security of ElGamal encryption, and a variant built on the scheme of Boneh, Halevi, Hamburg and Ostrovsky \cite{bhho08} needs DDH alone. Fazio, Gennaro, Jafarikhah and Skeith \cite[Theorem~1]{fgjs17} base it on Paillier encryption, under the circular security of Paillier encryption for ciphertexts that involve the bits of the decryption exponent. Orlandi, Scholl and Yakoubov \cite{osy21} reach negligible error, under a key-dependent message assumption for Paillier encryption \cite[Theorem~4.3]{osy21}, or under DCR alone in a variant built on the scheme of Brakerski and Goldwasser \cite{bg10}. Roy and Singh \cite[Theorem~20]{rs21} base it on DCR alone. Part~I shares with these works the algebra of Paillier decryption, but not their distributed discrete logarithm: our evaluator is a single party. Dao, Ishai, Jain and Lin \cite[Theorem~1.1]{dijl23} give multi-party homomorphic secret sharing for polynomials of degree $O(\log\lambda/\log\log\lambda)$ from sparse LPN. DCR and LPN have been combined before, for other tasks: in a pseudorandom correlation generator of Orlandi, Scholl and Yakoubov \cite{osy21}, and in multi-party homomorphic secret sharing of Couteau and Kumar \cite[Corollary~17]{ck24}.

\paragraph{Low-noise LPN.} LPN over large fields at an inverse-polynomial noise rate is among the assumptions behind obfuscation \cite{jls21,jls22}, and binary LPN at low noise and sub-exponential hardness has been used for pseudorandom functions \cite{ys16} and for collision-resistant hashing \cite{yzwgl19}. Our noise convention over the small odd fields, uniform non-zero noise with probability $n^{-\delta}$, is that of Corrigan-Gibbs et al.\ \cite{chkv25}. Liu, Wang, Yang and Yu \cite{lwyy24} study LPN over arbitrary rings and fields; \Cref{sec:p1-limits-window} compares the known attacks \cite{lwyy24,ekm17,bkw03,ag11} with our parameters. Part~I uses LPN through its syndrome form: $(\bA_r,\bA_r\bff_r)$ with $\bff_r$ distributed as the noise, at a somewhat higher rate. The equivalence of the two forms is classical (see \cite{mm11}); since we assume only a constant bound on the advantage there, we use an amplification lemma that works with one batch of samples (\Cref{app:amplification}), whose sources we discuss below.

\paragraph{Circular security.} Key-dependent message security is known for affine functions of the key under DDH \cite[Theorem~1]{bhho08}, under subgroup indistinguishability assumptions that include DCR \cite{bg10}, under LWE \cite[Theorem~2]{acps09} and, for a symmetric scheme, LPN \cite[Theorem~8]{acps09}, and under low-noise LPN \cite{dottling15}; under DCR it is also known for polynomials of bounded degree in a key that is a discrete logarithm \cite[Theorem~4]{mty11}, and circular security yields key-dependent message security for circuits of bounded size \cite{km20}. For sparse LPN over fields with more than two elements it is proved by Dao, Ishai, Jain and Lin \cite[Lemma~4.1]{dijl23}. For group actions it is known for symmetric encryption under the linear hidden-shift assumption \cite[Section~5.1]{admp20}, \cite[Theorems~4.3 and~5.7]{ap22}, and, in a preprint, for public-key encryption of affine functions under an isogeny assumption \cite[Corollary~2]{abp26}. Unlevelled quantum fully homomorphic encryption from learning with errors assumes circular security \cite[Section~2.5, p.~9]{mahadev18}, \cite[p.~17]{brakerski18}. Cycles between two different schemes appear in a conjecture of Micciancio, that every public-key scheme stays secure in a cycle with a suitable second scheme \cite[Conjecture~2]{mic25}, and in assumptions made, for instance, for bootstrapping and for obfuscation. For bootstrapping, circular security is assumed for an evaluation key that forms a cycle between a somewhat homomorphic scheme and ElGamal encryption once the chain of keys is closed \cite[p.~1 and Sections~1.2 and~3.3]{gh11}, between LWE and Ring-GSW encryption \cite[p.~620 and Sections~4.2 and~5.1]{dm15}, and between a fully homomorphic and a linearly homomorphic scheme \cite[full version, Section~4.5]{bdgm19}. For obfuscation, Brakerski, Döttling, Garg and Malavolta use circular security between a fully homomorphic scheme based on LWE and Damgård--Jurik encryption as one of the heuristics that instantiate their oracle \cite[Section~4.2]{bdgm20}, and assume, in \cite[Theorem~1 and Definition~7]{bdgm22}, that GSW encryption keeps its security against leakage of shielded randomness in a key-randomness cycle with a packed dual-Regev scheme; the assumption of Gay and Pass \cite[Theorems~1.1 and~1.2]{gp21} is circular security with leakage of shielded randomness for GSW encryption paired with Damgård--Jurik or packed Regev encryption, and Hopkins, Jain and Lin \cite[Theorem~1]{hjl21} show that this leakage form fails for GSW encryption of large enough depth paired with any scheme of smaller decryption depth. Counterexamples show that semantically secure schemes need not be circular secure, already for cycles of length two under SXDH \cite[Theorem~4.6]{abbc10}; under the same assumption, a cycle of length two can even reveal both secret keys \cite[Theorems~4.3 and~4.4]{cgh12}. Further counterexamples exist under assumptions on pairings or multilinear maps \cite{rothblum13,bhw15}, under obfuscation \cite{krw15,mo14} and under learning with errors \cite{bhw15,ap16,gkw17,wz17}; for symmetric encryption, one-way functions suffice, for cycles of every length \cite[Theorem~3.2]{cgh12}. We refer to the survey \cite{mv24}.
The key-cycle assumption of Part~I is an instance of the conjecture of Micciancio: the first scheme is Paillier encryption under $N$, the second hides the key bits by the sparse masks, and its key enters through the monomials of its indicator bits. In the other direction, the key-cycle assumption implies, for the decryption exponent $D^{(Q)}_N$ that our scheme uses, a form of the circular security of Paillier encryption for the bits of a decryption exponent that two Paillier-based constructions of homomorphic secret sharing assume for their own exponent \cite{fgjs17,osy21}: a game of the same kind, not their game (\Cref{rem:implies-kdm}). \Cref{sec:p1-cycle-evidence} explains why none of the positive results on DCR, LPN, DDH and LWE above implies the key-cycle assumption of Part~I, and how the counterexamples, which are schemes built for that purpose, differ from it.

\paragraph{Barriers.} Brakerski \cite{bra13} shows that a scheme that can evaluate the majority function homomorphically cannot have a weakly learnable decryption function, for example a linear one, even with a large decryption error \cite[Theorem~3.4]{bra13}; he also gives two attacks on the scheme of Bogdanov and Lee \cite[Section~4]{bra13}. Corrigan-Gibbs et al.\ \cite[Section~1.3]{chkv25} get around this result with a second assumption. The decryption function of Part~I is Paillier decryption followed by a majority, and what the evaluator computes from the masked key is an affine function of the mask, not of the ciphertext; we know of no way to apply the theorem to that scheme. In Part~II, the read of one lane at a key is its measurement outcome plus the top bit of a sum, modulo a power of two, of a constant and of table entries selected by the residues of a linear form in the bits of the key (\Cref{def:g-lane}); the decryption of an evaluated ciphertext is a majority over its lanes, each of which reads correctly only with probability above a constant (\Cref{lem:g-lane,lem:g-correct}), and we know of no way to apply the theorem to Part~II either.

\paragraph{Sources of our techniques.} Most steps of our constructions have precedents, and we credit them also where they are used. In Part~I, a power written as a product of public powers selected by the bits of the exponent appears for secret-shared exponent bits in \cite[Section~7.2]{dfknt06}; Gentry and Halevi \cite[Section~1.2]{gh11} evaluate ElGamal decryption this way under a second scheme during bootstrapping, using that scheme's multiplication, which Paillier encryption lacks. For Paillier decryption, as a product of the public powers $c^{2^i}$ selected by the bits of the exponent, it is done for homomorphic secret sharing in \cite[Section~6.2]{scooby22} and \cite[Section~4.1]{ck24}. The normalized exponent, $D\equiv0\pmod{\varphi(N)}$ and $D\equiv1\pmod N$, is that of Damgård and Jurik \cite[Section~3.1]{dj01}, in the form of \cite[Section~2.2]{osy21}. Decryption with our exponent $D^{(Q)}_N$ multiplies the plaintext by $Q$; it is a Paillier analogue, without noise, of the decrypt-and-multiply operation of Brakerski, Döttling, Garg and Malavolta \cite[Definition~9]{bdgm19}, which they credit to Micciancio.

Computing an iterated product through discrete-logarithm tables modulo small primes and the Chinese remainder theorem goes back to Beame, Cook and Hoover \cite{bch86}, who credit the products modulo small primes to McKenzie and Cook \cite{mc87} \cite[Section~4]{bch86}, and is used in this form by Allender and Barrington \cite{ab00} and by Hesse, Allender and Barrington \cite{hab02}. Chevignard, Fouque and Schrottenloher use it for the modular exponentiation of Shor's algorithm with few qubits, with residues that are a generator raised to sums of discrete logarithms \cite[Section~4.1 and Lemma~7]{cfs25}, and compute the multiple of the product of the primes that the recombination adds \cite[Lemma~5]{cfs25}. Gentry and Halevi add encrypted discrete logarithms modulo one small prime under an additively homomorphic scheme \cite[Section~1.3]{gh11}. Leaving uncorrected the multiple of the modulus that the recombination adds, which gives our bounded lift, is the approximate basis conversion of Bajard, Eynard, Hasan and Zucca \cite[Section~3.1]{behz16} (see also \cite[Section~3]{ab00}). Gidney also leaves such a multiple uncorrected, and makes it small modulo the number $N$ to be factored, by choosing the primes so that their product is close to a multiple of $N$ \cite[Section~2.1, equation~(17) and Assumption~1]{gidney25}; we make it small through the factor $Q$ that our exponent puts on the plaintext. Factors divisible by one of the primes are set aside by Chevignard et al.\ \cite[proof of Lemma~7]{cfs25} and ruled out by the choice of the primes by Gidney \cite[Section~2.4]{gidney25}; we change the representatives instead (\Cref{lem:rep}).

The algebra of our evaluation of linear forms of the key, a masked input $\bA\bff+\bx$ together with all low-degree monomials of the mask, which makes a polynomial of $\bx$ a linear function of the monomials, is that of \cite[Protocol~3]{cky25} and \cite[Section~4.4.2]{bcgiks19}, where the monomials are secret-shared over one field. Encryptions of monomials of a secret under the next key are published by Brakerski and Vaikuntanathan for products of two key entries \cite[Section~1.1]{bv11}, appear as precomputed tensor powers of a secret in the construction of Jain, Lin and Sahai \cite[Section~4]{jls21}, and are the ladder that Corrigan-Gibbs et al.\ sketch \cite[Section~5]{chkv25}. Pseudorandomness from the hardness of syndrome decoding goes back to Fischer and Stern \cite{fs96}, and a Paillier key next to a dual-LPN syndrome appears in \cite{osy21}, for another purpose. The half-turn identity behind our NAND gate is Brakerski's \cite[Section~1.2]{bra12}. Bits encoded as noisy half turns in a Paillier-type plaintext appear in the fully homomorphic time-lock puzzles of \cite[Section~1.3 (pp.~415--416) and Section~5, instantiated in Section~5.2 (p.~434)]{bdgm19}.

Majorities between the layers of a chain of re-encryptions are the boosters of Bogdanov and Lee \cite[Definition~5.3 and Proposition~5.4]{bl11}, after the restoring organs of von Neumann \cite{vn56}; a single final majority over parallel instances appears in \cite[Remark~3.4]{chkv25}. The chain of keys and the hybrid along it are Gentry's \cite[Theorems~4.2.1 and~4.2.3]{gentry09thesis}. For the amplification lemma, testing one coordinate by replacing it with random values goes back to Blum, Furst, Kearns and Lipton \cite{bfkl93}, and related reductions preserve or reuse samples: Applebaum, Ishai and Kushilevitz \cite[Lemma~4.4]{aik09}, Katz, Shin and Smith \cite{kss10}, and Micciancio and Mol \cite[Remark~4.11]{mm11}, who also re-randomize a kernel basis. These are related but different: as far as we found, none of them turns an inverse-polynomial gap into a constant advantage from one batch of samples. Using sub-exponential assumptions at polylogarithmic sizes is standard complexity leveraging; Boyle, Couteau and Meyer \cite[Section~6.2]{bcm23} shrink a DCR modulus in this way. For quantum circuits, \Cref{cor:g-qfhe} applies the compiler of Gupte and Vaikuntanathan \cite[Theorem~2]{gv24}, whose evaluator prepares, from classical keys, the teleportation gadgets of Dulek, Schaffner and Speelman \cite[Sections~3 and~5.1]{dss16}.

In Part~II, the action pairs are the ciphertexts of \cite[Section~8.1]{bdklp22}. Two-point hidden-shift sampling, which turns a pair of points into a qubit with a known frequency, is the first step of the algorithms of Regev \cite[Section~2.2]{regev04} and Kuperberg \cite{kuperberg05}, and of Childs, Jao and Soukharev for isogenies \cite[Section~5 and Appendix~A]{cjs14}; these read the frequency by a Fourier transform, and we read it instead by Hadamard tests of translations, following Kitaev's eigenvalue estimation \cite[equations~(16)--(19) and Lemmas~8--10]{kitaev95}. Combining two phases by a CNOT gate and a measurement is the combination step of Kuperberg's algorithm \cite[Section~3]{kuperberg05}. The equatorial measurement in a uniformly random one of four bases follows the blind computation of Broadbent, Fitzsimons and Kashefi \cite[Protocol~1]{bfk09}, where a random rotation hides the angle from the server; here it makes the outcome correlated with the plaintext, whatever the unknown angle. The read splits a rounded phase by the Chinese remainder theorem, as Part~I splits its products; its second grid rounds stochastically, as FHEW does when it switches moduli \cite[Section~3]{dm15}; and the top bit of a sum of rounded values is the decryption of van Dijk, Gentry, Halevi and Vaikuntanathan after squashing \cite[Section~6]{dghv10}, where the binary digits of a Hamming weight are written as elementary symmetric polynomials \cite[Lemma~6.3]{dghv10}. Multiplying a polynomial by modular predicates, through prime-power amplification and the rounding of coefficients, follows Osaki and Mori \cite[Lemmas~10 and~11]{osakimori26}, with the modulus-amplifying polynomial of Beigel and Tarui, as described there \cite[the remark before Lemma~10]{osakimori26}.

We see three contributions in the techniques. (1) The evaluation of Paillier decryption by a polynomial of low degree in the indicator bits of a one-time sparse mask: the centred random lift, the interpolation into a polynomial with integer coefficients, and Paillier encryptions under the next key of all monomials of the mask. The lift subtracts from each coefficient $r$ times an unbiased randomized rounding of its ratio to $r$, as FHEW rounds when it switches moduli \cite[Section~3]{dm15}; we found no earlier use of such a lift to build a probabilistic polynomial. Probabilistic polynomials whose degree is governed by a bound on the number of ones of the input rather than by its length are known for symmetric functions, through random sampling \cite[Corollary~20]{stv19}; theirs are correct on every input, and over fields of characteristic zero their degree bound carries factors polylogarithmic in the length, while ours, correct only on the inputs with a bounded number of ones, has a degree over the integers that does not depend on the length. Integer interpolation in the binomial basis is classical (see \cite[Lemma~3.1]{aw15}), and random shifts for weighted modular tests appear in \cite[Lemma~13]{sri13}. To our knowledge, no earlier work publishes encryptions of the monomials of a sparse one-time mask in a public evaluation key. (2) The amplification lemma (\Cref{lem:amplification}), which turns a distinguisher with an inverse-polynomial gap for the syndrome form into one with constant advantage against LPN, from one batch of samples; we found no earlier statement of it. (3) The evaluation of a public linear combination, with rational coefficients modulo $1$, of encrypted monomials by a quantum evaluator on group-action ciphertexts, through hidden-shift sampling and phase fusion, with the binary expansion of the next action secret as the next key; and the read of the measured angle by two roundings, a split by the Chinese remainder theorem on a square-free grid and a stochastic rounding of the prime contributions on a coarse grid, which makes half the next gate, up to an error of at most $2^{-20}$, a polynomial modulo $1$ of degree $2^{O(\sqrt{\log\mathsf b}\log\log\mathsf b)}$ in the bits of the key. Apart from the claw states that quantum homomorphic encryption with a classical client prepares for its gadgets \cite{mahadev18,gv24}, the hidden-shift steps we found are used to recover the shift, not to compute on encrypted data; and we found no read of this kind.

\subsection{Organization}\label{sec:intro-organization}

\Cref{sec:overview} explains both constructions and their proofs informally, with a worked example for each; a first reading can stop there. \Cref{sec:open} lists the open questions, those common to both parts and those of each part. \Cref{sec:prelims} gives the definitions, the conventions and the assumptions of both parts other than the key-cycle assumptions and the extended linear hidden-shift assumption of \Cref{cor:g-qfhe}, which \Cref{sec:g-qfhe} states; it also gives a lemma on lanes and bundles that both parts use (\Cref{lem:lane-votes-generic}) and one that Part~I uses (\Cref{lem:majority-selections}). The two parts can be read independently of each other: each uses the other only through \Cref{sec:prelims}, except that \Cref{app:g-instance} uses a count of primes from \Cref{app:primes} (\Cref{lem:dyadic-primes}) and \Cref{app:g-qfhe} uses the gadget circuits of \Cref{app:circuit}. A reader of one part reads the overview, \Cref{sec:prelims}, and that part; \Cref{fig:dependencies} shows the dependencies. \Cref{sec:intro-se} announces \Cref{thm:se-levelled,thm:se-fhe}, on a variant of the construction of Part~I that rests on one assumption in place of DCR and LPN and on its closure under a key cycle; both are proved in Lean, and their written proofs are in preparation for a later revision.

\emph{Part~I} proves \Cref{thm:p1-levelled,thm:p1-fhe}. \Cref{sec:p1-setup,sec:p1-read,sec:p1-gates} contain the main technical step: \Cref{sec:p1-setup} recalls Paillier encryption and reduces decryption to residues of checksums, \Cref{sec:p1-read} writes these residues as polynomials of low degree in the indicator bits of a mask, for one transition key from a modulus $N$ to the next modulus $N'$, and \Cref{sec:p1-gates} builds a NAND gate on them and bounds the growth of the error. \Cref{sec:p1-levelled} assembles the levelled scheme and proves correctness, and \Cref{sec:p1-security} proves security; together they prove \Cref{thm:p1-levelled}. \Cref{sec:p1-cycle} proves \Cref{thm:p1-fhe}, and \Cref{sec:p1-limits} compares the hypotheses of Part~I with known attacks and describes variants of its construction, without claims except for the update that announces \Cref{thm:se-levelled,thm:se-fhe}. Its appendices can be taken as black boxes: \Cref{app:primes} counts primes and analyses the samplers, \Cref{app:circuit} counts the Boolean decryption circuit, \Cref{app:params} computes the parameters and parameter tests and bounds the running time, \Cref{app:amplification} shows that LPN with constant advantage suffices, and \Cref{app:kdm} proves an implication of the key-cycle assumption that the theorems do not use. For a reader who continues into Part~I, we suggest keeping two things from the overview in mind: the target of the construction, a bounded lift of the plaintext, and one complete layer of the evaluation (\Cref{fig:layer}).

\emph{Part~II} proves \Cref{thm:g-levelled,thm:g-fhe}. \Cref{sec:g-setup} fixes the notation, what we use of the group action, the quantum operations and the parameters; \Cref{sec:g-transition} analyses one transition between keys (action pairs, labels, phase sampling and fusion); \Cref{sec:g-read} defines lanes and their reads, with the two grids, and builds the gate polynomial; \Cref{sec:g-levelled} builds the levelled scheme and proves \Cref{thm:g-levelled}; \Cref{sec:g-qfhe} states the extended linear hidden-shift assumption and \Cref{cor:g-qfhe} on quantum circuits, which \Cref{app:g-qfhe} proves; \Cref{sec:g-cycle} proves \Cref{thm:g-fhe}; and \Cref{sec:g-assumption} discusses the group-action assumption and the instance. \Cref{app:g-instance} constructs the instance and proves \Cref{prop:g-instance}, on which no theorem depends, and \Cref{app:g-params} proves the parameter lemma of Part~II and computes from which security parameter on its explicit conditions hold. A reader who wants only \Cref{thm:g-levelled,thm:g-fhe} can skip \Cref{sec:g-qfhe,sec:g-assumption} and \Cref{app:g-instance,app:g-qfhe}, and take \Cref{app:g-params} as a black box. For a reader who continues into Part~II, \Cref{fig:ov-g-lane} shows the lane that \Cref{sec:g-transition,sec:g-read} analyse.

\begin{figure}[t]
\centering
\begin{tikzpicture}[
  part/.style={draw, rounded corners=2pt, align=center, font=\footnotesize, text width=2.45cm, minimum height=0.95cm, inner sep=2pt},
  dep/.style={-{Stealth[length=2mm]}, semithick},
  x=3.0cm, y=1.35cm]
\node[part] (pre) at (0,0) {\Cref{sec:prelims}\\ Preliminaries};
\node[part] (p1s) at (1,1.3) {\Cref{sec:p1-setup,sec:p1-read}\\ Checksums, reads};
\node[part] (p1g) at (2,1.3) {\Cref{sec:p1-gates}\\ Gates};
\node[part] (p1l) at (3,1.3) {\Cref{sec:p1-levelled}\\ Levelled scheme};
\node[part] (p1x) at (4,1.3) {\Cref{sec:p1-security}\\ Security; \Cref{thm:p1-levelled}};
\node[part] (apA) at (1.5,2.75) {\Cref{app:primes}\\ Primes, samplers};
\node[part] (apB) at (2.5,2.75) {\Cref{app:circuit}\\ Decryption circuit};
\node[part] (apC) at (3.5,2.75) {\Cref{app:params}\\ Parameters};
\node[part] (apD) at (4.5,2.75) {\Cref{app:amplification}\\ Amplification};
\node[part] (p1c) at (3,0) {\Cref{sec:p1-cycle}\\ Key cycle; \Cref{thm:p1-fhe}};
\node[part] (apE) at (4,0) {\Cref{app:kdm}\\ Exponent-bit circularity};
\node[part] (p2s) at (1,-1.3) {\Cref{sec:g-setup}\\ Group action, parameters};
\node[part] (p2t) at (2,-1.3) {\Cref{sec:g-transition}\\ One transition};
\node[part] (p2r) at (3,-1.3) {\Cref{sec:g-read}\\ Read and gate};
\node[part] (p2l) at (4,-1.3) {\Cref{sec:g-levelled}\\ Levelled scheme; \Cref{thm:g-levelled}};
\node[part] (p2c) at (4,-2.65) {\Cref{sec:g-cycle}\\ Key cycle; \Cref{thm:g-fhe}};
\node[part] (apH) at (1,-2.65) {\Cref{app:g-params}\\ Parameters of Part~II};
\draw[dep] (pre) -- (p1s);
\draw[dep] (pre) -- (p2s);
\draw[dep] (p1s) -- (p1g);
\draw[dep] (p1g) -- (p1l);
\draw[dep] (p1l) -- (p1x);
\draw[dep] (p1l) -- (p1c);
\draw[dep] (p1x) -- (p1c);
\draw[dep] (p1c) -- (apE);
\draw[dep] (apA.south) -- (p1l.north west);
\draw[dep] (apB.south) -- (p1l.north);
\draw[dep] (apC.south) -- (p1l.north east);
\draw[dep] (apD.south) -- (p1x.north);
\draw[dep] (p2s) -- (p2t);
\draw[dep] (p2t) -- (p2r);
\draw[dep] (p2r) -- (p2l);
\draw[dep] (p2l) -- (p2c);
\draw[dep] (apH) -- (p2s);
\end{tikzpicture}
\caption{Dependencies between the sections: an arrow from one section to another means that the second uses statements of the first. Arrows implied by a path of arrows are omitted. The two parts depend on each other only through the preliminaries, except that \Cref{app:g-instance} uses a count of primes from \Cref{app:primes} and \Cref{app:g-qfhe} the gadget circuits of \Cref{app:circuit}. \Cref{app:amplification} also uses the setup of \Cref{sec:p1-security}, \Cref{app:params} proves the running-time lemmas of \Cref{sec:p1-levelled,sec:p1-cycle}, and \Cref{app:g-params} proves the parameter lemma of \Cref{sec:g-setup}, using \Cref{sec:g-read}. The overview (\Cref{sec:overview}), the open questions (\Cref{sec:open}), the discussions \Cref{sec:p1-limits,sec:g-assumption}, \Cref{app:g-instance}, and \Cref{app:g-qfhe}, which uses \Cref{sec:g-levelled} and \Cref{app:circuit}, are left out. The appendices can be taken as black boxes.}
\label{fig:dependencies}
\end{figure}

\paragraph{Formalisation in Lean.} Part~I, Part~II's schemes and theorems over an abstract effective group action, and the results announced in \Cref{sec:intro-se} are formalised in Lean~4, in the repository \repourl, and Lean's kernel checks every proof using only the standard axioms; Lean's independent kernel checker has also replayed the whole library. Each formalised definition and result carries a tag after its heading, as \Cref{thm:p1-levelled} does; the tag links to the Lean statement and, for a result, to its Lean proof, at a fixed commit of the repository. A plain tag means that the Lean states the item as the paper does, up to notation and declared conventions; a tag marked ``partial'' means that the Lean states part of the result, or a weaker form of it; a tag marked ``variant'' means that the Lean definition differs from the paper's in a way that a reader should know. In Part~I, the Lean states \Cref{asm:dcr,asm:lpn} for machines with advice at a fixed exponent rather than for circuits, and the efficiency in \Cref{def:lhe,def:fhe} is polynomial in the whole input rather than in the parameters. \Cref{thm:p1-levelled,thm:p1-fhe} follow from their Lean statements by routine arguments that are not formalised: the paper's assumptions imply the Lean ones at any smaller exponent, and a wrapper that reads a bounded prefix of each ciphertext gives the paper's efficiency. The exact bound of \Cref{lem:paillier-hybrid} and the overheads of \Cref{lem:amplifier-size,lem:amplification,rem:implies-kdm}, which the paper takes independent of the adversary, are formalised only in weaker forms, and \Cref{cons:amplifier} is formalised by its ideal law rather than by its capped draws. In the Lean, $\mathcal A$ also receives a size parameter in unary, and the Lean form of \Cref{lem:amplifier-size} assumes that the size of $\mathcal A$ is at least this parameter. Running times are stated for machines that read their inputs from tapes rather than for the word RAM of \Cref{sec:prelims-conv} (\Cref{lem:efficiency,lem:lane-cost,thm:levelled-correct}), and the claim of \Cref{lem:chain} about where each secret is used is not stated; the security proof uses the simulators of \Cref{thm:levelled-secure} instead. In Part~II, adversaries are quantum circuits with advice, as in the paper. The compilation of the quantum evaluator into the fixed gate set is not formalised, and the efficiency in \Cref{def:qlhe,def:qfhe} is, as in Part~I, polynomial in the whole input rather than in the parameters, and does not charge the implementation of the group action (\Cref{lem:g-efficiency,lem:g-closed-efficiency,thm:g-levelled,thm:g-fhe}). In \Cref{lem:g-efficiency,lem:g-closed-efficiency}, the running time of $\Eval$ is bounded in the parameters only for evaluation keys output by key generation and input ciphertexts of the prescribed number and length, and the key generation time of \Cref{lem:g-efficiency} is polynomial in $(L+1)(\lambda+1)$ rather than of the form $(L+1)\pi(\lambda)$ for a polynomial $\pi$. \Cref{lem:g-secure} is formalised under a form of \Cref{asm:g-ddh} that the paper's assumption implies only at a smaller exponent, so its exact bound is not formalised as stated, and the evaluator of \Cref{cons:g-levelled} also rejects keys whose description is malformed. For the update of \Cref{sec:intro-se}, the Lean states \Cref{asm:se-ddh,asm:se-cycle} for any polynomial-time prime sampler whose bounds on failure and on the probability of each prime hold at every sufficiently large fourth power, and proves \Cref{thm:se-levelled,thm:se-fhe} in a general form, with explicit bounds in these two probabilities; the uniform primes of the two assumptions give such a sampler, at which these bounds are those stated here, so the statements here follow. As in Part~I, the Lean states \Cref{asm:se-ddh} for machines with advice at a fixed exponent and \Cref{asm:se-cycle} for machines with advice, rather than for circuits, forms that the paper's assumptions imply (\Cref{asm:se-ddh} at any smaller exponent), so \Cref{thm:se-levelled}, which allows every exponent strictly between $2/3$ and $1$, and \Cref{thm:se-fhe} follow from their Lean statements; the Lean defines the game of \Cref{asm:se-cycle} only at the $\lambda$ at which parameter tests like those of \Cref{def:setup-tests} pass, and these include every sufficiently large $\lambda$; elsewhere the advantage is $0$, which does not change the assumption. Running times are stated for machines that read their inputs from tapes, and the strict form of \Cref{def:lhe} is obtained through a wrapper. The lemmas behind \Cref{thm:se-levelled,thm:se-fhe} are formalised too, and the written proofs of both theorems are in preparation for a later revision of the paper; a reduction of \Cref{asm:se-ddh} to DCR, DDH in the quadratic residues modulo $N$ and the hardness of discrete logarithms with short exponents, which we expect (\Cref{sec:p1-limits}), is not formalised. Not formalised are \Cref{app:g-instance}; \Cref{app:g-qfhe} with \Cref{cor:g-qfhe,def:g-ega,asm:g-elhs}; the discussions of attacks in \Cref{sec:p1-limits,sec:g-assumption}; \Cref{asm:lpn-strong} and \Cref{cl:kdm-rerandomize}; and the remarks other than \Cref{rem:acyclic-part,rem:implies-kdm,rem:g-published-pp}. The file \texttt{lean/CORRESPONDENCE.md} in the repository lists every place where a Lean statement reads the paper in a way that a reader should confirm, or proves more than the paper states.

\subsection{Acknowledgements}\label{sec:intro-ack}

The authors thank Henry Corrigan-Gibbs, Alexandra Henzinger, and Yael Tauman Kalai for useful discussions and collaborations prior to this work.

The authors' access to ChatGPT (Pro subscription and API tokens) was supported by RESI, the UK AISI alignment project, and the Simons Institute for the Theory of Computing; and to Claude (Ultra subscription and API tokens) by RESI and Jane Street. All three authors were supported by NSF CNS-2534400, and SR was supported in part by Jane Street.

\providecommand{\msb}{\mathrm{msb}}
\providecommand{\rd}{\mathrm{rd}}
\providecommand{\Maj}{\mathrm{Maj}}
\section{Technical overview}\label{sec:overview}

Both constructions follow one principle. Let a linearly homomorphic scheme encrypt bits under a chain of keys. If the decryption of a ciphertext under one key, followed by a gate, is a polynomial of low degree in some secret bits, up to a small error, then encryptions under the next key of all monomials of that degree in those bits let anyone move the ciphertext to the next key, and apply the gate on the way, by a public linear combination. In \Cref{sec:ov-principle} we state the principle and why it is hard to use. \Cref{sec:ov-p1} makes Paillier decryption a polynomial of low degree in the indicator bits of a sparse mask, and \Cref{sec:ov-p2} reads a group-action ciphertext with a quantum evaluator, at low degree in the bits of the next action secret. \Cref{sec:ov-security} explains security along the chain of keys for both parts, and \Cref{sec:ov-cycle} closes the chain into a cycle. The overview simplifies; where it does, it says so, and it points to the statements in the body.

\subsection{The principle, and why it is hard to use}\label{sec:ov-principle}

\paragraph{The ladder.} Fix a linearly homomorphic scheme: from encryptions of values $z_I$ and public integers $\psi_I$, anyone computes an encryption of $\sum_I\psi_Iz_I$. Suppose that a ciphertext $c$ under one key is decrypted by a polynomial $\Phi_c$ in some secret bits, with coefficients computed from $c$, and that the evaluation key holds, under the next key, encryptions of all monomials $z_I$ of degree at most $g$ in these bits. Given ciphertexts $c_1,c_2$ of bits $b_1,b_2$, suppose that a polynomial $\Psi$ of degree at most $g$, built from $\Phi_{c_1}$ and $\Phi_{c_2}$, has a value that encodes $\NAND(b_1,b_2)$. Written as $\sum_I\psi_Iz_I$, it has public coefficients, so the matching combination of the published encryptions is an encryption of $\NAND(b_1,b_2)$ under the next key. Repeating this along the chain evaluates a circuit. This is Gentry's bootstrapping with a chain of keys \cite[Theorem~4.2.1]{gentry09thesis}, with encrypted monomials in place of a somewhat homomorphic scheme, as in the encryptions of quadratic terms of the key of Brakerski and Vaikuntanathan \cite[Section~1.1]{bv11} and the ladder that Corrigan-Gibbs, Henzinger, Kalai and Vaikuntanathan sketch for bootstrapping their scheme \cite[Section~5]{chkv25}.

\paragraph{The obstacle.} Since $\Psi$ depends on the ciphertexts, the evaluation key must hold every monomial that some $\Psi$ may use: with $V$ secret bits, about $V^g$ of them, which is polynomial in $\lambda$ only for $g$ up to about $\log\lambda/\log V$. The decryption of a linearly homomorphic scheme such as Paillier's has much higher degree in its key. Paillier decryption raises the ciphertext to a secret exponent of $4t$ bits; as a function of these bits it is a product of $4t$ public numbers selected by them, of degree $4t$. In a group action, a bit is hidden in the shift between two points, and the classical operations we know on such pairs shift the plaintext by known amounts; they do not even add two encrypted bits. Sub-exponential hardness lets keys be short, of polylogarithmic length in Part~I and of length $\lambda^{o(1)}$ in Part~II (\Cref{sec:ov-security}), but a key of $V$ bits still allows degree only about $\log\lambda/\log V$, far below the degree of decryption in the key. So each part makes decryption a polynomial of low degree in some secret bits: Part~I in the indicator bits of a sparse mask that hides the Paillier key, and Part~II in the bits of the next action secret itself, through a quantum measurement and two roundings, with a quantum evaluator in place of the linear homomorphism. In both, each step is right only with a constant probability (in Part~I the polynomial, with probability close to $1$; in Part~II a lane, with probability above $0.73$), and majorities over many copies absorb the failures.

\subsection{Part I: Paillier decryption at low degree}\label{sec:ov-p1}

\paragraph{Paillier encryption and half turns.} Let $N=pq$ for distinct $t$-bit primes. A plaintext $\mu\in\Z_N$ is encrypted as $(1+N)^\mu\rho^N\bmod N^2$ for a uniform unit $\rho$; multiplying ciphertexts adds plaintexts, and a public power scales the plaintext. A bit $b$ is encrypted as the plaintext $\lfloor N/2\rfloor b$, and we look at a plaintext through its phase $\mu/N$ modulo $1$: the bit is half a turn, and evaluated ciphertexts have phases near $b/2$, with an error that we track. The exponent $D^{(Q)}_N\equiv0\pmod{\varphi(N)}$ with $D^{(Q)}_N\equiv Q\pmod N$, for an integer $Q$ fixed below, decrypts: $c^{D^{(Q)}_N}\equiv1+N\res{Q\mu}{N}\pmod{N^2}$; for $Q=1$ it is the usual exponent $D_N$. It has $4t$ bits $\bx$, and with $c_i=c^{2^i}\bmod N^2$, decryption is the subset product $\prod_ic_i^{x_i}\bmod N^2$, as in \cite[Section~6.2]{scooby22} and \cite[Section~4.1]{ck24} (\Cref{sec:p1-paillier}).

\paragraph{A subset product in residues, stitched by the Chinese remainder theorem.} We make the subset product arithmetic. First, we replace each $c_i$ by a representative, congruent to it modulo $N^2$, that none of a set of CRT primes $P$ of $O(\log t)$ bits divides (\Cref{lem:rep}), and let $X$ be the product of the selected representatives, over the integers; it is smaller than the product $Q$ of the CRT primes. Modulo each $P$, discrete logarithms turn the product into a sum: $X\bmod P$ is determined, through a public table, by the \emph{checksum} $S_P=\bomega_P^\top\bx$, a linear form of the key bits whose coefficients are the discrete logarithms of the representatives modulo $P$; it lies between $0$ and $\poly(t)$ (\Cref{lem:checksum}). Second, we recombine. The Chinese remainder sum of the residues $X\bmod P$ is $X+kQ$, for a carry $k$ smaller than the number of CRT primes, which we never compute (\Cref{lem:crt-identity}). Because the exponent multiplies the plaintext by $Q$, dividing this sum by $Q$ modulo $N^2$ gives $Q^{-1}+N\mu+k$: the factor $Q$ cancels, and the multiple $kQ$ becomes the small term $k$. So the target, for a ciphertext $c$ with plaintext $\mu$, is a polynomial $\Phi_c$ whose value, when the reads below succeed, is
\[
\Phi_c=N\mu+k+lN^2,
\]
with a small carry $k$ and a bounded winding $l$; we call it a \emph{bounded lift} of $\mu$ (\Cref{lem:bounded-lift}). For each CRT prime $P$ it needs one function of one linear form $S_P$ of the key bits, and for that it suffices to know $S_P\bmod r$ for a few small odd primes $r$ whose product exceeds the range of $S_P$. Iterated products through discrete logarithms modulo small primes and the Chinese remainder theorem go back to Beame, Cook and Hoover and to McKenzie and Cook \cite{bch86,mc87}. Chevignard, Fouque and Schrottenloher compute a modular exponentiation in this way, for Shor's algorithm with few qubits: a product of public powers selected by the bits of the exponent, taken over the integers, is held through its residues modulo small primes, each a generator raised to a sum of discrete logarithms, and recombined by the Chinese remainder theorem \cite[Section~4.1 and Lemma~7]{cfs25}; they compute the multiple of the product of the primes that the recombination adds \cite[Lemma~5]{cfs25}. Leaving that multiple uncorrected is the approximate basis conversion of \cite[Section~3.1]{behz16}.

\paragraph{Each checksum by a probabilistic polynomial.} The predicate that a linear form $\bomega^\top\bx$ has a given residue modulo $r$ has high degree in $\bx$ as an exact polynomial. We randomize instead. Each coefficient $\omega_i\in\{0,\dots,r-1\}$ is replaced by a random integer of mean zero with the same residue, $\omega_i-r$ with probability $\omega_i/r$ and $\omega_i$ otherwise. The resulting integer $Y$ is congruent to $\bomega^\top\bx$, and by Hoeffding's inequality $|Y|$ is about $r\sqrt{\wt(\bx)}$ at most, times a factor that sets the failure probability, where $\wt(\bx)$ is the number of ones in $\bx$. On an interval of that length the residue predicate is a polynomial of the same degree in $Y$, by interpolation, and so in $\bx$. This is a probabilistic polynomial in the sense of Srinivasan and of Alman and Williams \cite[Lemma~13]{sri13}, \cite[Theorems~1.1 and~1.2]{aw15}, on the inputs with a bounded number of ones, and its degree depends on that bound, not on the length; Srinivasan, Tripathi and Venkitesh obtain such degrees for symmetric functions that are constant on the inputs with at least a given number of ones, by random sampling (over fields of positive characteristic; up to factors polylogarithmic in the length over characteristic zero) \cite[Corollary~20]{stv19}, while ours comes from one lift and one interpolation. The coins of the lift are public: the evaluator chooses them.

\paragraph{Why this alone fails.} This paragraph is heuristic motivation; its conclusion rests on the heuristic running time of the number field sieve. Here the input is the key itself, with $\wt(\bx)\approx2t$, so the degree is about $\sqrt t$ and there are $2^{\Omega(\sqrt t)}$ monomials, polynomially many only if $t$ is at most about $\log^2\lambda$. At that size the number field sieve factors $N$ in time $\lambda^{o(1)}$; DCR at moduli of $2t$ bits can resist polynomial time only for $t$ of order at least about $\log^3\lambda$. Only one quantity is wrong: the lifted sum has about $2t$ active terms.

\paragraph{LPN decouples the key length from the weight.} For each small prime $r$, the evaluation key publishes the key bits masked by a sparse vector over $\F_r$,
\[
\by_r=\bA_r\bff_r+\bx,
\]
where $\bA_r$ is uniform and the mask $\bff_r$ is distributed as LPN noise at a low rate, with about $n^{1-\delta}$ non-zero entries in dimension about $4n$. The pair $(\bA_r,\bA_r\bff_r)$ is LPN in its syndrome form, so $\by_r$ hides $\bx$ (\Cref{sec:ov-security}). For every public $\bomega$,
\begin{equation}\label{eq:ov-read}
\bomega^\top\bx=\bomega^\top\by_r-(\bA_r^\top\bomega)^\top\bff_r\qquad\text{in }\F_r
\end{equation}
(\Cref{lem:masked-read}): a public constant plus a linear form in the \emph{indicator bits} $z_{r,j,a}=[f_{r,j}=a]$ of the mask, for $a\ne0$, with public coefficients, of which at most $\wt(\bff_r)$ are one. The probabilistic polynomial now runs on the indicator bits, with about $n^{1-\delta}$ active terms, and its degree is about $r\sqrt{n^{1-\delta}}$ up to logarithmic factors, whatever $t$ is (\Cref{lem:residue-poly,lem:interval-failure}). The key length $t$ is set by DCR, and the weight of the mask by the noise rate of LPN. The evaluation key encrypts, under the next modulus, the monomials of low degree in the indicator bits that can be non-zero at a sparse mask (\Cref{def:dictionary}). A masked input together with the low-degree monomials of the mask is the algebra of \cite[Protocol~3]{cky25} and \cite[Section~4.4.2]{bcgiks19}, where the monomials are secret-shared over one field; in the work of Jain, Lin and Sahai, LPN noise of low weight also keeps a computation at low degree, by leaving few erroneous outputs to correct \cite[Section~4]{jls21}; here the mask is the secret itself, and its weight bounds the range of an integer sum.

For example, take $r=3$, four key bits $\bx=(1,0,1,1)^\top$, the mask $\bff=(0,2,0,1,0)^\top$ of weight $2$, and
\[
\bA=\begin{pmatrix}1&1&0&1&2\\1&1&1&1&1\\2&0&2&0&1\\0&0&2&1&2\end{pmatrix},\qquad\by=\bA\bff+\bx=(1,0,1,2)^\top\quad\text{over }\F_3 .
\]
For $\bomega=(2,2,2,1)^\top$, $\bomega^\top\bx\equiv2\pmod3$, and the read uses only public data and $\bff$: $\bomega^\top\by=0$ and $\bA^\top\bomega=(2,1,2,2,1)^\top$, so $\bomega^\top\by-(\bA^\top\bomega)^\top\bff=-(1\cdot2+2\cdot1)\equiv2$. Of the ten indicator bits, only $z_{3,2,2}$ and $z_{3,4,1}$ are one, both with coefficient $1$. The lift sends a coefficient $1$ to $-2$ with probability $1/3$ and to $1$ otherwise, so the lifted sum $Y$ is $2$ or $-1$, each with probability $4/9$, or $-4$ with probability $1/9$, all congruent to $2$. On the toy interval $[-2,2]$, the polynomial that is $1$ exactly at the residue $2$ is $-\tfrac34Y+\tfrac58Y^2+\tfrac14Y^3-\tfrac18Y^4$; it gives the right answer $1$ at $Y=2$ and $Y=-1$, with probability $8/9$, and $-35$ at $Y=-4$. For every choice of the lifting coins, it is a polynomial with integer coefficients and degree at most $4$ in the ten indicator bits.

\paragraph{From residues to a NAND gate.} For each CRT prime $P$, products over $r$ of residue polynomials select the table entry of $S_P$, and the sum over $P$, minus the public number $Q^{-1}\bmod N^2$, is the bounded lift $\Phi_c$ whenever every lifted sum lies in its interval; $\Phi_c$ has degree about $r\sqrt{n^{1-\delta}}$ in the indicator bits of each field $r$ (\Cref{def:decryption-poly,lem:bounded-lift}). Divided by $N^2$, it is the phase of $c$ up to an integer: if $c_1,c_2$ encrypt $b_1,b_2$, then $\Phi_{c_1}/N^2=l_1+b_1/2+\text{small}$ and $\Phi_{c_2}/N^2=l_2+b_2/2+\text{small}$ for integers $l_1,l_2$. Let
\[
\Psi=\frac12-\frac{2\,\Phi_{c_1}\Phi_{c_2}}{N^4} .
\]
Since $2(l_1+b_1/2)(l_2+b_2/2)=2l_1l_2+l_1b_2+l_2b_1+b_1b_2/2$, the unknown integers drop out modulo $1$, and $\Psi\equiv(1-b_1b_2)/2=\NAND(b_1,b_2)/2$ up to a small error: the bits are half turns and the product is doubled. This is the identity of Brakerski \cite[Section~1.2]{bra12}, there for inner products of LWE ciphertexts with the key. With its coefficients $\psi_I$ rounded to multiples of $1/N'$, the gate outputs $\prod_I\Enc_{N'}(z_I)^{\round{N'\psi_I}}$ under the next modulus $N'$, an encryption of $\NAND(b_1,b_2)$ (\Cref{def:slot,lem:one-slot}). The phase error grows by a factor of about four times the number of CRT primes at each gate, and our bound keeps it small for polylogarithmically many levels of gates (\Cref{lem:recurrence}). The evaluator does not apply $\Psi$ to the operands of the gates of the evaluated circuit $C$ directly: each gate of $C$ runs, through such gates, the exact Boolean decryption circuit of its operands' modulus, which restarts the error (next paragraph); that circuit reads the bits of the usual exponent $D_N$, whereas the transition keys mask the bits of $D^{(Q)}_N$.

\paragraph{Depth: restarting the error, and lanes.} We evaluate the circuit $C$ layer by layer. For each gate, the evaluator runs homomorphically a Boolean circuit that decrypts the operand ciphertexts exactly, from the bits of the decryption exponent $D_{M_\iota}$ of the current modulus $M_\iota$, and applies the gate. Its only secret inputs are these bits, which the evaluation key encrypts afresh for every layer; the operand ciphertexts enter it as public constants, so their errors do not matter. The circuit has polylogarithmically many levels in $t$ (\Cref{lem:dec-circuit}), and we run it level by level, one level per transition key, each gate of the level a \emph{slot}. So the error restarts at every layer, as in Gentry's bootstrapping. A lifted sum leaves its interval with small probability, so one run fails with a small constant probability (\Cref{lem:one-lane}). This is not negligible, so we absorb failures instead of avoiding them. Each wire is a \emph{bundle} of \emph{lanes}, ciphertexts of the same bit, and each output lane of a gate runs the decryption circuit on $33$ random lanes of each operand bundle, takes a majority for each operand, and applies the gate, as with the boosters of Bogdanov and Lee \cite[Definition~5.3]{bl11}. If at least $7/8$ of the lanes of each operand are correct, so are $7/8$ of the output lanes, except with probability exponentially small in their number; only the gates on which the output depends count, so $O(L+\log^2\lambda)$ lanes inside the circuit and $O(\log^2\lambda)$ at the output suffice (\Cref{lem:lane-votes-generic,lem:lanes}). An evaluated ciphertext is the output bundle, of $O(\log^{\theta+2}\lambda)$ bits for $t\approx\log^\theta\lambda$, whatever the depth. \Cref{fig:layer} shows one layer.

\begin{figure}[t]
\centering
\begin{tikzpicture}[
  box/.style={draw, rounded corners=2pt, align=center, font=\footnotesize, inner sep=3pt},
  flow/.style={-{Stealth[length=2mm]}, semithick},
  lab/.style={font=\footnotesize, align=center}]
\node[box, text width=3.0cm] (ops) at (0,0) {bundles of the operands of a gate of $C$, under $M_\iota$};
\node[box, text width=3.0cm] (sel) at (4.7,0) {$33$ random lanes of each operand, as public constants};
\node[box, text width=3.0cm] (key) at (0,-2.2) {encryptions of the bits of $D_{M_\iota}$, under $N_{\iota,0}$ (in $\evk$)};
\node[box] (n0) at (3.7,-2.2) {$N_{\iota,0}$};
\node[box] (n1) at (5.5,-2.2) {$N_{\iota,1}$};
\node[lab] (dd) at (7.0,-2.2) {$\cdots$};
\node[box] (nG) at (8.8,-2.2) {$N_{\iota,\Gamma}=M_{\iota+1}$};
\node[box, text width=3.0cm] (out) at (12.6,-2.2) {one output lane, a unit modulo $M_{\iota+1}^2$};
\node[box, text width=3.4cm, anchor=south] (bun) at (12.6,-0.6) {output bundle under $M_{\iota+1}$, at least $7/8$ of its lanes correct except with exponentially small probability (\Cref{lem:lanes})};
\draw[dashed, rounded corners=3pt] (2.7,-1.55) rectangle (10.45,-3.45);
\node[lab, font=\scriptsize, text width=7.2cm] at (6.6,-3.0) {in each lane, the phase error stays small at every level (\Cref{lem:recurrence})};
\node[lab, text width=9.6cm, anchor=north] at (6.6,-3.6) {Boolean circuit of $\Gamma$ levels, run slot by slot: it decodes the selected lanes, takes one majority per operand and applies the gate of $C$};
\draw[flow] (ops) -- node[lab, above] {select} (sel);
\draw[flow] (sel.south) -- (4.7,-1.55);
\draw[flow] (key) -- (n0);
\draw[flow] (n0) -- node[lab, above] {slots} (n1);
\draw[flow] (n1) -- (dd);
\draw[flow] (dd) -- (nG);
\draw[flow] (nG) -- (out);
\draw[flow] (out) -- node[lab, left, text width=1.9cm] {for every lane, fresh selections} (bun);
\end{tikzpicture}
\caption{One layer of the evaluation in Part~I, for one gate of $C$ at layer $\iota+1$, from the modulus $M_\iota$ to $M_{\iota+1}$ through $\Gamma$ transition keys. For each output lane, random lanes of each operand bundle enter the Boolean decryption circuit as public constants; its only secret inputs are the encrypted bits of the decryption exponent $D_{M_\iota}$. The circuit runs slot by slot, one level per transition key, and inside one lane \Cref{lem:recurrence} keeps the phase error small. Repeating this with fresh selections gives the output bundle, and \Cref{lem:lanes} bounds its wrong lanes. All gates of $C$ at layer $\iota+1$ use the same transition keys, those of layer $\iota$. Step by step: the selected lanes, under $M_\iota$, enter only as public constants, so their phase errors do not matter; the circuit starts from the bits of $D_{M_\iota}$ encrypted under $N_{\iota,0}$; each slot, from $N_{\iota,h}$ to $N_{\iota,h+1}$, computes an encryption of one wire of the circuit, whose phase error stays small as long as every lifted read stays in its interval (\Cref{lem:recurrence}); and the output lane, under $M_{\iota+1}$, decodes to the value of the gate, when the operand bundles are good, except with a small constant probability (\Cref{lem:lanes}), and passes on, in the output bundle, to the next layer.}
\label{fig:layer}
\end{figure}

\subsection{Part II: a group action, read by a quantum evaluator}\label{sec:ov-p2}

We know of no classical operation on group-action ciphertexts that adds two encrypted bits; a quantum evaluator can. From a ciphertext, it prepares a qubit whose phase is a known multiple of the hidden shift, the secret plus the bit, divided by the order of the group. By choosing which qubits to combine, it adds their phases: the result is one qubit whose phase is a public combination of encrypted bits, with rational coefficients and up to a small error, plus an unknown angle, a known multiple of the secret divided by the order of the group. When the combination encodes a bit as a half turn, a measurement in a random basis gives that bit with probability at least $3/4$ to whoever knows on which side of the measured axis this unknown angle lies. So the next key must compute that side. Since the next key is the binary expansion of the next secret, the angle is, modulo $1$, a public linear form in the key bits, and the side is a threshold of this form. Two roundings, a split by the Chinese remainder theorem into residues modulo $O(\log\mathsf b)$ small primes and a random rounding of each residue's contribution on a grid of $O(\sqrt{\log\mathsf b})$ points, make each term of the next gate a product of $O(\sqrt{\log\mathsf b})$ predicates of residues. Lifting these predicates modulo prime powers makes half the next gate, up to a small error, a polynomial modulo $1$ of degree $2^{O(\sqrt{\log\mathsf b}\log\log\mathsf b)}$ in the key bits, low enough that the group can grow faster than every power of $\log\lambda$.

\paragraph{Action pairs.} An effective group action of prime order (\Cref{def:g-action}) has a cyclic group $\mathbb G$ of known prime order, whose elements we write as integers of $\mathsf b$ bits, acting freely and transitively, by $\star$, on a set $\mathcal X$ of points with unique encodings. Key generation samples its description, so there is no public setup, and a quantum computer can evaluate the action coherently. \Cref{app:g-instance} gives such an action, from oriented supersingular elliptic curves; \Cref{sec:g-assumption} discusses what is known about Diffie--Hellman for it. Fix an origin $x$ and a secret $\mathfrak a\in\mathbb G$, and let $y=\mathfrak a\star x$. A bit $\beta$ is encrypted, with a uniform actor $\mathfrak b$, as the pair of points
\[
\big(\mathfrak b\star x,\ (\mathfrak b+\beta)\star y\big),
\]
whose \emph{hidden shift}, the element that maps the first point to the second, is $\mathfrak a+\beta$. This is the public-key encryption of Beullens, Dobson, Katsumata, Lai and Pintore \cite[Section~8.1]{bdklp22}; decisional Diffie--Hellman for the group action (\Cref{asm:g-ddh}) makes it secure. Part~II keeps a chain of action secrets $\mathfrak a_0,\dots,\mathfrak a_L$ and no other key: lanes of one level are read at the bits of its secret. The transition from a secret $\mathfrak a'$ to the next secret $\mathfrak a$ publishes the \emph{action pairs} of $\mathfrak a'$ under $\mathfrak a$, at a fresh origin: for every set $I$ of at most $g$ bit positions, the pair of $I$ encrypts the monomial $\mathfrak a'[I]=\prod_{i\in I}\mathfrak a'[i]$ in the bits $\mathfrak a'[i]$ of $\mathfrak a'$, so its hidden shift is $\mathfrak a+\mathfrak a'[I]$ (\Cref{def:g-pairs}). A gate must turn a public combination $\sum_I\psi_I\,\mathfrak a'[I]$, with rational coefficients and taken modulo $1$, into a classical lane read at the bits of $\mathfrak a$.

\paragraph{Labels, phase sampling and phase fusion.} A quantum computer that evaluates the action coherently turns a pair of points with hidden shift $\mathfrak c$ into one qubit: it superposes the two points, applies the action of a uniform superposition of group elements, and measures the resulting point. What remains, given a uniform \emph{label} $\xi\in\mathbb G$ that the group register still holds, is a qubit in the state
\[
\ket{+_{\xi\mathfrak c/|\mathbb G|}}=\big(\ket0+\mathrm e^{2\pi\mathrm i\,\xi\mathfrak c/|\mathbb G|}\ket1\big)/\sqrt2
\]
(\Cref{lem:g-label}). This is the first step of the hidden-shift algorithms of Kuperberg and Regev \cite{kuperberg05}, \cite[Section~2.2]{regev04}, also for isogenies \cite[Section~5 and Appendix~A]{cjs14}; there the qubits serve to find the shift, here to compute with it. Those algorithms read the label by a Fourier transform over $\mathbb G$. We read it instead by Hadamard tests of the translations by $2^i$ on the group register, which estimate the cosine and the sine of $2\pi\cdot2^i\xi/|\mathbb G|$ for $i=0,\dots,\mathsf b$, and we recover $\xi$ from these doublings one bit at a time, as in Kitaev's eigenvalue estimation \cite{kitaev95}, except with a tiny probability. For the pair of a monomial $I$, the phase is $\xi\mathfrak a/|\mathbb G|+\xi\,\mathfrak a'[I]/|\mathbb G|$: a known multiple of the secret angle $\mathfrak a/|\mathbb G|$, plus the monomial times $\xi/|\mathbb G|$. To give the monomial its coefficient $\psi_I$, the evaluator keeps only qubits whose labels move a running sum $\varsigma$ of labels towards $|\mathbb G|\psi_I$, and adds their phases to an accumulator qubit. A CNOT gate from the accumulator to a kept qubit, followed by a measurement of that qubit, leaves the accumulator with the sum or the difference of the two phases, with the sign given by the outcome; this is the combination step of Kuperberg's algorithm \cite[Section~3]{kuperberg05}. A sum ends the term, with $\varsigma/|\mathbb G|$ close to $\psi_I$, within a small constant divided by the number $J$ of monomials; a difference moves the running sum, and the next kept qubit aims at the remaining distance. After all monomials, the accumulator is
\[
\ket{+_{\bar\xi\mathfrak a/|\mathbb G|+\sum_I\psi_I\mathfrak a'[I]+\zeta}},
\]
where the \emph{header} $\bar\xi$, the signed sum of the kept labels, is known to the evaluator, and $|\zeta|$ is at most a small constant plus $J/|\mathbb G|$; the procedure fails with a small constant probability (\Cref{lem:g-phase}). So the quantum evaluator computes a public linear combination of encrypted monomials, as the principle asks, in the phase of one qubit, offset by the unknown angle $\bar\xi\mathfrak a/|\mathbb G|$.

\paragraph{A lane: one measurement and two grids.} The unknown angle is a linear form in the bits of the key. As $\mathfrak a=\sum_i2^i\mathfrak a[i]$,
\[
\frac{\bar\xi\mathfrak a}{|\mathbb G|}\equiv\sum_{i<\mathsf b}\frac{\bar\xi_i}{|\mathbb G|}\,\mathfrak a[i]\pmod1,\qquad\bar\xi_i=\res{2^i\bar\xi}{|\mathbb G|},
\]
with public weights. Suppose that the coefficients make $\sum_I\psi_I\mathfrak a'[I]$ close to $\beta/2$, for a bit $\beta$. The evaluator measures the accumulator in one of four equatorial bases, at a uniform quarter turn $\vartheta/4$ with $\vartheta\in\{0,1,2,3\}$, and gets a bit $\hat\beta$. It is correlated with $\beta$, with a sign that depends on which side of the measured axis the angle lies: whoever knows that side guesses $\beta$ correctly with probability at least $3/4$ on average over $\vartheta$, a measurement in a random basis as in the blind computation of Broadbent, Fitzsimons and Kashefi \cite[Protocol~1]{bfk09}. The side is a threshold of the linear form, which as a function of the bits has high degree. Two roundings prepare it for the next gate.
\begin{itemize}
\item \emph{A square-free grid.} Let $Q=\varpi_1\cdots\varpi_{\mathsf r}$ be the product of the first $\mathsf r$ primes, the least such product above a large constant times $\mathsf b$, so that $\mathsf r=O(\log\mathsf b)$. With the rounded weights $\gamma_i=\res{\round{Q\bar\xi_i/|\mathbb G|}}{Q}$ and the integer form $S(\mathfrak a)=\sum_i\gamma_i\mathfrak a[i]$, the fraction $S(\mathfrak a)/Q$ is within a small constant of the angle modulo $1$, and the Chinese remainder theorem splits it into one contribution for each prime, a function of one residue:
\[
\frac{S(\mathfrak a)}Q\equiv\sum_{k\le\mathsf r}\frac{\hat Q_k\res{S(\mathfrak a)}{\varpi_k}}{\varpi_k}\pmod1,\qquad\hat Q_k=\res{(Q/\varpi_k)^{-1}}{\varpi_k}.
\]
\item \emph{A coarse grid, rounded at random.} Let $U$ be the least power of two above a large constant times $\sqrt{\mathsf r}$. For each $k$ and each residue $y$, the lane stores the table entry $R_k(y)$, the number $U\hat Q_ky/\varpi_k$ rounded up with probability equal to its fractional part and down otherwise, with fresh coins, taken modulo $U$. The rounding errors have mean zero and are independent, so their sum over the $\mathsf r$ entries that a read uses is of order $\sqrt{\mathsf r}$, and it moves the angle by at most a small constant fraction of a turn on average.
\end{itemize}
The lane is $\vartheta$, $\hat\beta$, the weights $\gamma_i$ and the tables $R_k$ (\Cref{def:g-lane}); the weights depend on the header, the tables only on fresh coins. Its read at the key $\mathfrak a$ is
\[
\rd(\mathfrak a)=\hat\beta\oplus\msb_U\Big((1-\vartheta)\frac U4+\sum_{k\le\mathsf r}R_k\big(\res{S(\mathfrak a)}{\varpi_k}\big)\Big),
\]
where $\msb_U$ is the top bit of a residue modulo $U$: the sum is $U$ times an estimate of the angle, shifted by the axis. The read equals $\beta$ with probability above $0.74$, for every key and every header (\Cref{lem:g-lane}).

For example, take the toy sizes $|\mathbb G|=61$, so that $\mathsf b=6$, the secret $\mathfrak a=23$, whose bits from $\mathfrak a[0]$ on are $(1,1,1,0,1,0)$, and the header $\bar\xi=45$. The weights $\bar\xi_i$ are $(45,29,58,55,49,37)$, and the angle $\bar\xi\mathfrak a/|\mathbb G|\equiv59/61\approx0.967$ is $(45+29+58+49)/61$ modulo $1$. With $Q=2\cdot3\cdot5\cdot7=210$, the rounded weights are $(155,100,200,189,169,127)$, so $S(\mathfrak a)=624$ and $S(\mathfrak a)/Q\equiv34/35\approx0.971$. The residues of $624$ modulo $2$, $3$, $5$ and $7$ are $0$, $0$, $4$ and $1$, with $\hat Q_k=1$, $1$, $3$ and $4$, and indeed $34/35\equiv0+0+2/5+4/7\pmod1$. With $U=8$, the two non-zero contributions, $8\cdot2/5=3.2$ and $8\cdot4/7\approx4.57$, are rounded to $3$ or $4$ and to $4$ or $5$, and their sum modulo $8$ is $7$, $0$ or $1$, with probabilities about $0.34$, $0.54$ and $0.11$, against $8\cdot59/61\approx7.74$. With exact fusion, the read equals $\beta$ with probability about $0.73$, for either value of $\beta$; these toy grids are much coarser than those of the body, whose read loses less.

\paragraph{The gate as a polynomial modulo $1$.} A gate of the next level reads $\mathsf c=201$ lanes of each operand bundle, takes the majority of each $201$ reads, and applies NAND; as a function $F_{\mathrm{gate}}$ of the key, it must become a polynomial in the bits whose coefficients are those of the next run of phase fusion. This takes two steps.
\begin{itemize}
\item \emph{The top bit over $\F_2$.} Over $\F_2$, $(1+Z)^{2^t}=1+Z^{2^t}$, so a bit of weight $2^t$ in a table entry contributes the factor $1+(\text{bit})\cdot Z^{2^t}=(1+Z)^{2^t\cdot\text{bit}}$, and the product of these factors over the entries of a read, with $(1+Z)^{\res{(1-\vartheta)U/4}{U}}$, is a power of $1+Z$ whose exponent is the sum in the read. Its coefficient of $Z^{U/2}$ is the top bit we want, a polynomial of degree at most $U/2$ in the bits of the entries (\Cref{lem:g-binary}); for bits of weight one, this is the fact that the binary digits of a Hamming weight are elementary symmetric polynomials \cite[Lemma~6.3]{dghv10}. Each bit of an entry $R_k(\res{S(\mathfrak a)}{\varpi_k})$ is a \emph{predicate} of one residue of a linear form in the bits of $\mathfrak a$. So $F_{\mathrm{gate}}(\mathfrak a)/2$ is, modulo $1$, a sum of halves of products of at most $\mathsf cU=O(\sqrt{\log\mathsf b})$ predicates (\Cref{lem:g-expand}).
\item \emph{Predicates modulo prime powers.} By Fermat's little theorem, a predicate $\mathsf q(\res{S(\mathfrak a)}{\varpi})$ is congruent modulo $\varpi$ to $\sum_{y:\,\mathsf q(y)=1}\big(1-(S(\mathfrak a)-y)^{\varpi-1}\big)$, a polynomial of degree $\varpi-1$ in the bits; an amplifying polynomial of degree $2\kappa-1$ lifts this congruence to one modulo $\varpi^\kappa$; and multiplying, by the lift, a polynomial whose coefficients are rounded to multiples of $\varpi^{-\kappa}$ multiplies its values by the predicate, modulo $1$, up to an error of $\varpi^{-\kappa}/2$ for each monomial (\Cref{lem:g-predicate}). This follows Osaki and Mori's treatment of modular tests by prime-power amplification and coefficient rounding, with the amplifying polynomial of Beigel and Tarui \cite[Lemmas~10 and~11]{osakimori26}.
\end{itemize}
Multiplying out each product one predicate at a time, with precisions $\kappa$ that grow by a factor polylogarithmic in $\mathsf b$ at each step, gives the \emph{gate polynomial} $\mathcal P(\mathfrak a)=\sum_{I}\psi_I\,\mathfrak a[I]$, with rational coefficients in $[0,1)$ and degree at most $g=2^{O(\sqrt{\log\mathsf b}\log\log\mathsf b)}$, such that $\circdist{\mathcal P(\mathfrak a)-F_{\mathrm{gate}}(\mathfrak a)/2}$ is at most a small constant at every key $\mathfrak a$ (\Cref{lem:g-gate,lem:g-sizes}). The degree is low because each product has only $O(\sqrt{\log\mathsf b})$ factors. The coefficients $\psi_I$ are the coefficients of phase fusion on the action pairs of the next transition, which encrypt under the next secret the monomials of the bits of $\mathfrak a$; that run, a measurement and the two grids give a lane read at the next secret. So each gate of the circuit uses one transition, and the phase error does not accumulate along the circuit: every lane starts from fresh samples of the pairs in the evaluation key, and an operand lane enters it only through its read. \Cref{fig:ov-g-lane} shows one lane.

\begin{figure}[t]
\centering
\begin{tikzpicture}[
  box/.style={draw, rounded corners=2pt, align=center, font=\footnotesize, inner sep=3pt},
  flow/.style={-{Stealth[length=2mm]}, semithick},
  lab/.style={font=\footnotesize, align=center}]
\node[box, text width=3.2cm] (ops) at (0,0) {$201$ random lanes of each operand bundle, read at the bits of $\mathfrak a'$};
\node[box, text width=3.4cm] (F) at (4.6,0) {gate polynomial $\mathcal P$, of degree $\le g$, within a small constant of half the NAND of two majorities, modulo $1$};
\node[box, text width=3.2cm] (pairs) at (9.2,0) {action pairs, $I\in\mathcal I$, with hidden shifts $\mathfrak a+\mathfrak a'[I]$ (in $\evk$)};
\node[box, text width=3.9cm] (acc) at (9.2,-2.4) {labels, phase sampling and fusion: one qubit of phase $\bar\xi\mathfrak a/|\mathbb G|+\mathcal P(\mathfrak a')+\zeta$, header $\bar\xi$ known};
\node[box, text width=3.7cm, align=flush center] (meas) at (4.6,-2.4) {quarter-turn measurement at a uniform $\vartheta$: outcome $\hat\beta$};
\node[box, text width=3.4cm] (grid) at (9.2,-4.8) {two grids: weights $\gamma_i$ from $\bar\xi$ on $Q$; tables $R_k$ rounded at random on $U$};
\node[box, text width=3.4cm] (lane) at (0,-2.4) {lane $(\vartheta,\hat\beta,(\gamma_i),(R_k))$, read at the bits of $\mathfrak a$};
\draw[flow] (ops) -- (F);
\draw[flow] (F) -- node[lab, above] {$\psi_I$} (pairs);
\draw[flow] (pairs) -- (acc);
\draw[flow] (acc) -- (meas);
\draw[flow] (acc) -- node[lab, right] {header $\bar\xi$} (grid);
\draw[flow] (meas.west) -- (lane.east);
\draw[flow] (grid.west) -- (lane.south east);
\end{tikzpicture}
\caption{One lane of a gate in Part~II, from lanes read at the bits of an action secret $\mathfrak a'$ to a lane read at the bits of the next secret $\mathfrak a$. The selected operand lanes define, through their reads, the gate polynomial $\mathcal P$, of degree at most $g$, whose coefficients are those of phase sampling and fusion on the action pairs; the phase of the accumulator is $\mathcal P(\mathfrak a')$ plus a known multiple $\bar\xi$ of the secret angle $\mathfrak a/|\mathbb G|$. The quarter-turn measurement gives the bit $\hat\beta$, and the weights and tables of the two grids let the bits of $\mathfrak a$ compute on which side of the measured axis the angle $\bar\xi\mathfrak a/|\mathbb G|$ lies. If the operand bundles are good, the read at $\mathfrak a$ is the value of the gate with probability above $0.73$ (\Cref{lem:g-node}). Step by step: the operand lanes are read at the bits of $\mathfrak a'$, and in a good bundle at least $7/10$ of them read correctly; $\mathcal P(\mathfrak a')$ is within a small constant of half the NAND of the two majorities of reads, modulo $1$ (\Cref{lem:g-gate}); phase sampling and fusion on the pairs, which encrypt under $\mathfrak a$, add an error $\zeta$ of at most a small constant plus $J/|\mathbb G|$ and fail with a small constant probability (\Cref{lem:g-phase}); and the measurement and the two grids pass on to the next gate a classical lane, read at the bits of $\mathfrak a$.}
\label{fig:ov-g-lane}
\end{figure}

\paragraph{Lanes, and the sizes.} For every key and every header, a lane reads correctly with probability above $0.74$ (\Cref{lem:g-lane}); what it loses below $3/4$ comes from the error of the gate polynomial and the fusion residual, from the two roundings, and from the rare failures of phase sampling and of the draws. As in Part~I, each wire is a bundle of lanes, good when $7/10$ of its lanes read correctly; with the majorities of $201$ reads, a lane of a gate whose operand bundles are good is correct with probability above $0.73$ (\Cref{lem:g-node}), and the lemma from lanes to bundles keeps the bundles good, with $O(\log^2\lambda+\log\sigma)$ lanes inside a circuit of $\sigma$ nodes and $O(\log^2\lambda)$ at the output (\Cref{lem:g-correct}). In both parts the invariant is the same: fix a key of the right form and the whole history; each new lane must still succeed with its own randomness (in Part~I fresh selections and lifts, and fresh derivations of the key bits once the chain is closed; in Part~II fresh selections, fresh runs of the phase procedure and fresh random roundings). Keys, ciphertexts and the evaluated ciphertext are classical, and only the evaluator needs a quantum computer; the evaluation key is used only to prepare fresh states, so it serves any number of evaluations. A fresh ciphertext is a pair with hidden shift $\mathfrak a_0+\mu$, under the first secret, which the evaluator turns into lanes by phase sampling with the coefficient $1/2$.

The sizes are set by the number of monomials. The evaluation key holds a pair for every set of at most $g$ bit positions of a secret of $\mathsf b$ bits, so $\log J\le g\log(\mathsf b+1)$, and $J$ must stay polynomial in $\lambda$. Since $g=2^{O(\sqrt{\log\mathsf b}\log\log\mathsf b)}$ grows more slowly than every power of $\mathsf b$, the bit length can grow faster than every power of $\log\lambda$: we take $\log\mathsf b$ of order $(\log\log\lambda)^{3/2}$, that is $\mathsf b=(\log\lambda)^{\Theta(\sqrt{\log\log\lambda})}$; then $g\log(\mathsf b+1)$ is $(\log\lambda)^{o(1)}$, and $J=O(\lambda)$ (\Cref{def:g-params,lem:g-sizes,lem:g-params}). At this bit length $2^{\mathsf b^{\epsA}}$ exceeds every polynomial in $\lambda$ for every fixed $\epsA>0$, so \Cref{asm:g-ddh} covers every adversary of polynomial size, however small $\epsA$ is (\Cref{lem:g-params}(b)). An evaluated ciphertext, $O(\log^2\lambda)$ lanes of $O(\mathsf b\log\mathsf b)$ bits each, has $(\log\lambda)^{O(\sqrt{\log\log\lambda})}$ bits (\Cref{lem:g-efficiency}).

Through the compiler of Gupte and Vaikuntanathan \cite{gv24}, the levelled scheme also gives levelled quantum homomorphic encryption for quantum circuits of bounded T-depth (\Cref{cor:g-qfhe}): the qubits are encrypted by a quantum one-time pad whose bits are encrypted under a chain of our keys, and the evaluator corrects each $\mathsf T$ gate with a teleportation gadget that it prepares from dual-mode trapdoor functions, built from an extended linear hidden-shift assumption on group actions whose groups meet conditions (\Cref{cor:g-qfhe}); our scheme fits the compiler once each pad bit is computed by one homomorphic evaluation per level, on fresh ciphertexts (\Cref{app:g-qfhe}).

\subsection{Security along an acyclic chain}\label{sec:ov-security}

\paragraph{The chain of secrets.} In both levelled schemes the secrets form a chain without cycles: the evaluation key publishes information about each secret, hidden by the next secret of the chain, and uses each secret nowhere else. The adversary sees the public key, the evaluation key and an encryption of the challenge bit. We replace published values by random ones backwards from the end of the chain, as in Gentry's hybrid argument \cite[Theorem~4.2.3]{gentry09thesis}. The last secret, the secret key, is used only to hide information about the secret before it, so its assumption replaces that information by random values; then that secret is used only to hide information about its own predecessor, and so on, until the challenge ciphertext no longer depends on the bit. The assumptions are used at sizes far below $\lambda$: moduli and dimensions polylogarithmic in $\lambda$ in Part~I, and a group order of $(\log\lambda)^{\Theta(\sqrt{\log\log\lambda})}$ bits in Part~II. So each step uses its assumption against circuits of polynomial size, which sub-exponential hardness covers, and for every polynomial depth $L$ there are polynomially many steps.

\paragraph{Part~I.} The secrets are the keys of the moduli and the masks. DCR at the last modulus replaces every encryption under it by a uniform unit, one at a time (\Cref{lem:paillier-hybrid}). Then the masks of the last transition key appear only in $\by_r=\bA_r\bff_r+\bx$, and LPN, through its syndrome form \cite[Lemma~4.8]{mm11}, replaces $\bA_r\bff_r$ by a uniform vector, so that $\by_r$ no longer depends on $\bx$ (\Cref{lem:mask-hybrid}). The key of the modulus before is now used only by the encryptions under it, and we continue. Our LPN assumption bounds the advantage of sub-exponential circuits only by $1/2$, while a hybrid gives an inverse-polynomial gap; \Cref{app:amplification} turns the gap into a constant advantage from one batch of samples, by testing which coordinates of the noise a distinguisher notices, an idea that goes back to Blum, Furst, Kearns and Lipton \cite{bfkl93}.

\paragraph{Part~II.} The plaintext is hidden by $\mathfrak a_0$, and the bits of each secret $\mathfrak a_\iota$, through the action pairs of the next transition, by $\mathfrak a_{\iota+1}$, up to the secret key $\mathfrak a_L$. Group-action Diffie--Hellman replaces the pairs one at a time, from the last transition back to the first, and then the challenge. Given $x$, $\mathfrak a\star x$, $\mathfrak b\star x$ and a fourth point that is either $(\mathfrak a+\mathfrak b)\star x$ or uniform, the reduction takes $x$ as the origin and $\mathfrak a\star x$ as the translate of the secret being removed, draws the previous secret itself, uses $\mathfrak b\star x$ and the fourth point moved by the known monomial as the pair being replaced, and forms the later pairs of that transition from $\mathfrak a\star x$ with fresh actors (\Cref{lem:g-hybrid}). The adversaries are quantum circuits with quantum advice, which cannot be copied, and every reduction runs the adversary once (\Cref{lem:g-secure}).

\paragraph{Why sub-exponential hardness, and the exponents.} In Part~I, write $t\approx\log^\theta\lambda$ for the length of the Paillier primes and $n\approx\log^\alpha\lambda$ for the LPN dimension. DCR must resist time $2^{O(\log\lambda)}$ at moduli of $2t$ bits, so $\theta\epsD>1$; LPN must resist the same time in dimension $n$, so $\alpha\epsL>1$; the $4t$ key bits must fit under a mask of dimension about $4n$, so $t$ is at most about $n$; and the read has degree about $\sqrt{n^{1-\delta'}}$, for the rational noise exponent $\delta'\le\delta$ of the masks (one may take $\delta'=\delta$ when $\delta$ is rational), so the evaluation key holds about $2^{n^{(1-\delta')/2}}$ encryptions, up to factors polynomial in $\log\log\lambda$ in the exponent, which must be polynomial in $\lambda$, so $\alpha(1-\delta')<2$. Together with two milder conditions (\Cref{def:params}), these are compatible exactly when $\min(\epsD,\epsL)>(1-\delta)/2$ (\Cref{lem:window}). In Part~II, the assumption must cover reductions of polynomial size at the bit length $\mathsf b$, and the number $J$ of monomials must stay polynomial; as explained above, the low degree of the gates lets $\mathsf b$ grow faster than every power of $\log\lambda$, so that $2^{\mathsf b^{\epsA}}$ exceeds every polynomial in $\lambda$ for every fixed $\epsA>0$ (\Cref{lem:g-params}). So Part~II needs no relation between exponents, and one fixed exponent $\epsA>0$, however small, suffices.

\subsection{Closing the cycle}\label{sec:ov-cycle}

In both levelled schemes, every correctness bound holds for each fixed key, outside an event of negligible probability in key generation, over the evaluator's coins, and none uses that the keys along the chain are different. The depth enters key generation only through the length of the chain. So a single key that points to itself gives a scheme for circuits of every depth, under an assumption about the cycle.

\paragraph{Part~I.} Take one modulus $N$ and one transition key from $N$ to itself: the masked exponents of the key of $N$, and the encryptions under $N$ of the monomials of the mask. The decryption circuit needs encryptions of the key bits, and each lane of the closed scheme derives its own from the read: for $\bomega$ the $i$-th unit vector, \eqref{eq:ov-read} gives $x_i\bmod3$, which determines $x_i$, as a polynomial in the indicator bits, and its public combination of the monomial encryptions is an encryption of $x_i$, exact except with an inverse-polylogarithmic probability that the read leaves its interval, a failure that costs only that lane (\Cref{lem:derived-bits,rem:per-lane}). Each call to $\Eval$ outputs a good bundle except with probability $2^{-\log^2\lambda}$, so outputs can be evaluated again, and the failure probabilities add over hops (\Cref{lem:closed-correct,lem:multihop}). Security is the key-cycle assumption (\Cref{asm:cycle}), a circular variant of DCR and LPN: the monomials of the masks are encrypted under the key that the masks hide. Without the monomial encryptions, DCR and LPN suffice (\Cref{rem:acyclic-part}).

\paragraph{Part~II.} Take one action secret $\mathfrak a$, an origin $x$ and $y=\mathfrak a\star x$, and the action pairs of $\mathfrak a$ under $\mathfrak a$ itself: the pair of $I$ has hidden shift $\mathfrak a+\mathfrak a[I]$, so the evaluation key encrypts under $\mathfrak a$ the monomials of degree at most $g$ in its own bits, and fresh encryption is under $\mathfrak a$ (\Cref{def:g-closed-key}). Phase sampling and fusion, the lane and the gate polynomial put no condition on the key, so a gate maps lanes read at $\mathfrak a$ to lanes read at $\mathfrak a$; the evaluator processes the gates in any topological order, without levels, chooses the number of lanes from the number of gates, and takes outputs of earlier calls as operands like any other bundle (\Cref{cons:g-closed,lem:g-closed-correct,lem:g-multihop}). Key generation also publishes one tape of the coherent action; when it is good, which it is except with negligible probability, encryption and decryption compute the action with it exactly, so that unboundedly many encryptions add no error, and decryption reads a fresh ciphertext directly (\Cref{cons:g-closed,lem:g-closed-good}). Security is the key-cycle assumption of \Cref{asm:g-cycle}, a circular variant of group-action Diffie--Hellman in which one secret encrypts the monomials of its own bits. Without the pairs, the view is one Diffie--Hellman challenge (\Cref{prop:g-acyclic-part}); unlike the cycle of Part~I, this self-loop has no two halves to separate.

\section{Open questions}\label{sec:open}

We list first the questions that concern both constructions (\Cref{sec:open-both}), then those of Part~I (\Cref{sec:open-part1}) and those of Part~II (\Cref{sec:open-part2}).

\subsection{Both constructions}\label{sec:open-both}

\paragraph{Unbounded depth without a circular assumption.} Can either construction evaluate circuits of every polynomial depth, with an evaluation key that does not depend on the depth, without a circular assumption? The known ways to avoid circular security use indistinguishability obfuscation \cite[Theorem~3.1]{cltv15}, or semi-compact public-key functional encryption together with a levelled scheme that evaluates slightly more than its own decryption, against uniform adversaries \cite[Theorem~1]{bs23}; we know of neither primitive from the assumptions of \Cref{thm:p1-levelled} or \Cref{thm:g-levelled}.

\paragraph{The standing of the key-cycle assumptions.} Both key-cycle assumptions are introduced in this paper, and in both the view without the encrypted monomials is secure under the assumptions of the levelled theorem (\Cref{rem:acyclic-part,prop:g-acyclic-part}). The first joins two sources of hardness, a Paillier modulus and the sparse masks that hide its key (\Cref{asm:cycle}). Does any part of it that involves both, for instance the cycle restricted to monomials of degree one, follow from standard assumptions, as the linear part of circular LWE follows from LWE \cite[Theorem~2]{acps09}? Conversely, is there an attack that uses the two together? \Cref{sec:p1-cycle-evidence} records what we know. The second is a self-loop: one action secret encrypts the monomials of degree at most $g$ in its own bits (\Cref{asm:g-cycle}). Does its degree-one part, the encryptions of $1$ and of the bits of the secret under the secret itself, follow from group-action Diffie--Hellman? The key-dependent-message results for group actions that we know of concern other schemes (\Cref{sec:g-cycle-security}). Conversely, is there an attack that uses the encryptions of monomials of higher degree?

\paragraph{A classical ladder after quantum computers.} Part~I uses Paillier encryption as a linearly homomorphic scheme whose decryption can be read at low degree after its key is masked; we expect, but do not prove, that other such schemes would do, and Paillier encryption falls to quantum factoring \cite{shor97}. Part~II is secure against quantum adversaries, but its evaluator is quantum, because we know no classical way to add the plaintexts of action pairs. A linearly homomorphic scheme that is plausibly secure against quantum adversaries, does not rest on lattices, and has a decryption that can be read at low degree, would make the ladder classical and post-quantum. Corrigan-Gibbs et al.\ note the analogous consequence for their scheme \cite[p.~18]{chkv25}.

\paragraph{Concrete parameters.} Both constructions are asymptotic, with galactic parameters: at the example exponents and template of Part~I, its parameter tests pass only when $\log\log\lambda$ exceeds about $400$, and the conditions of Part~II hold from about $\lambda\approx2^{2^{2.4\cdot10^{30}}}$ on (\Cref{rem:galactic,rem:g-galactic}). Schemes from these assumptions, or from assumptions of the same kind, at parameters that could be run remain open.

\subsection{Part I}\label{sec:open-part1}

\paragraph{The lower edge of the LPN window.} \Cref{thm:p1-levelled} needs $\epsL>(1-\delta)/2$, half the exponent of the best attacks we know on LPN at noise rate $n^{-\delta}$, which take time $2^{\Theta(n^{1-\delta})}$ over $\F_2$, and at most $2^{O(n^{1-\delta})}$ over the small odd fields (\Cref{sec:p1-limits-window}). An algorithm for LPN over the small odd fields at this noise rate that runs in time $2^{n^{(1-\delta)/2+o(1)}}$ would remove the region of plausible exponents at that $\delta$. One over $\F_2$ would do so only through a reduction between the fields, which we do not know; one running in time $2^{\tilde O(\sqrt{\eta n})}$ at every noise rate $\eta$ would refute the hypotheses of \Cref{thm:p1-levelled} at every $\delta$. We know of nothing that suggests such an algorithm. But the factor $1/2$ has a source: the read of Part~I is a polynomial of degree about the square root of the weight of its sparse mask, up to logarithmic factors, set against attacks whose cost is exponential in that weight, and savings of a square root are what polynomial approximation sometimes gives; for instance, the OR of many bits has approximate degree of order the square root of their number \cite{ns94}. This is where we would look first: whether the read, or an approximate version of it, gives a linearization or polynomial-method attack on LPN. One attempt at an exact linearization failed, because a single wrong equation spoils an exact linear system; that is an argument, not a proof. The only precedent we know for an assumption of this shape is binary LPN at noise rate $n^{-1/2}$ against time $2^{n^{1/4+\epsilon_{\mathrm Y}}}$ for a constant $\epsilon_{\mathrm Y}>0$ (with advantage $2^{-n^{1/4+\epsilon_{\mathrm Y}}}$ and $2^{n^{1/4}}$ samples), assumed for a hash function in a model with a random function \cite[Corollary~3.2]{yzwgl19}; it too is half the exponent of the known attacks, which take time $2^{O(\sqrt n)}$ at that noise rate \cite[Section~1.1]{yzwgl19}.

\paragraph{Small odd fields and the binary field.} Part~I assumes LPN over the odd prime fields of size up to $\log^2n$ at low noise (\Cref{asm:lpn}); binary LPN at low noise and sub-exponential hardness has been used before \cite{ys16,yzwgl19}. A reduction between LPN over $\F_2$ and over the small odd fields at the same noise rate would base \Cref{asm:lpn} on binary low-noise LPN, or show that the fields differ. Ball, Erabelli, Wang and Wang reduce LPN over a prime field and LPN over the extension fields of that field to each other \cite[Theorems~2 and~3]{beww26}; their reductions stay within one characteristic, so they do not relate $\F_2$ to the odd prime fields. A smaller task is to analyse the algorithm of Blum, Kalai and Wasserman over the small odd fields at low noise, which we found analysed only over $\F_2$ \cite[Theorem~1]{ekm17}, and other variants of linearization (\Cref{sec:p1-limits-window}).

\subsection{Part II}\label{sec:open-part2}

\paragraph{A read of lower degree.} The gate polynomial, which reads two majorities of $201$ lanes each and applies a gate to them, has degree $g=2^{O(\sqrt{\log\mathsf b}\log\log\mathsf b)}$ in the bits of an action secret (\Cref{lem:g-gate,lem:g-sizes}), and through the number of monomials, at most $(\mathsf b+1)^g$, this degree bounds the bit length of the group: the evaluation key stays polynomial in $\lambda$ for $\mathsf b=(\log\lambda)^{\Theta(\sqrt{\log\log\lambda})}$ (\Cref{def:g-params,lem:g-params}). A read whose gates have lower degree would allow a larger group for the same number of monomials, and with it a weaker requirement on the group action. At the extreme, Diffie--Hellman at polynomial hardness in $\mathsf b$ covers the reductions of the security proof, of size polynomial in $\lambda$, only if $\mathsf b$ is at least a fixed power of $\lambda$; as the evaluation key holds at least $(\mathsf b/g)^g$ pairs (\Cref{app:g-params}), this would need gates of constant degree.

\paragraph{Classical evaluation.} Can the evaluator of Part~II be classical, still from decisional Diffie--Hellman for group actions? It is quantum only to turn action pairs into phases, by trials and Hadamard tests, and to fuse and measure them (\Cref{sec:g-labels,sec:g-fusion,def:g-lane}). We do not know a classical way to add the plaintexts of action pairs with classical keys and ciphertexts as in Part~II; the question of a classical, post-quantum ladder (\Cref{sec:open-both}) is related.

\paragraph{Unlevelled quantum fully homomorphic encryption.} \Cref{cor:g-qfhe} is levelled in the T-depth. With one key, the gadget keys of the compiler of Gupte and Vaikuntanathan encode the secret key in the modes of dual-mode trapdoor functions whose trapdoors are encrypted under the same key; an unlevelled scheme obtained in this way would need a new joint circular assumption that covers the key cycle of \Cref{asm:g-cycle} together with these gadget keys and encrypted trapdoors, as the lattice-based schemes need a circular assumption different from the one for classical fully homomorphic encryption \cite[footnote~1, p.~3]{gv24}. A family of dual-mode trapdoor functions with the properties that the compiler needs, from group-action Diffie--Hellman alone, would remove the extended linear hidden-shift assumption from \Cref{cor:g-qfhe}.

\section{Preliminaries}\label{sec:prelims}

This section collects what both parts use. We fix conventions in \Cref{sec:prelims-conv}, including the quantum circuits of Part~II, and define homomorphic encryption with a classical and with a quantum evaluator in \Cref{sec:prelims-he}. \Cref{sec:prelims-assumptions} states the assumptions of both parts except two kinds: the key-cycle assumptions, which each part defines because each is a statement about that part's key distribution (\Cref{asm:cycle,asm:g-cycle}), and the extended linear hidden-shift assumption of \Cref{cor:g-qfhe}, stated in \Cref{sec:g-qfhe} (\Cref{asm:g-elhs}). \Cref{sec:prelims-concentration} states the two concentration bounds of the paper, and \Cref{sec:prelims-lanes} a lemma that turns a bound on one lane into bounds on bundles, which both parts use. A reader of Part~I can skip the paragraph on quantum circuits, \Cref{def:qlhe,def:qfhe} and the assumptions of Part~II.

\subsection{Conventions}\label{sec:prelims-conv}

\paragraph{Logarithms and asymptotics.} Logarithms are to base~$2$; $\ln$ is the natural logarithm and $\mathrm e$ is Euler's number. The security parameter is $\lambda$. A statement holds \emph{for all sufficiently large} $\lambda$ if there is a $\lambda_0$ such that it holds for every $\lambda\ge\lambda_0$; we use the same phrase for other parameters. $O$, $\Omega$ and $o$ refer to $\lambda\to\infty$ unless a subscript says otherwise, and a bound that uses them holds for all sufficiently large $\lambda$, never for every $\lambda$; constants are absolute unless a subscript, or the statement, names what they depend on; in Parts~I and~II they may depend on the exponents and the template that the statement fixes. A function of $\lambda$ is \emph{negligible} if it is $\lambda^{-\omega(1)}$, and $\negl(\lambda)$ stands for a negligible function. A quantity is \emph{polylogarithmic} in $\lambda$ if it is at most $\log^{O(1)}\lambda$.

\paragraph{Letters.} A letter or a term that appears in this section, in the overview, in a theorem or in an assumption has one meaning in the whole paper. Every other letter belongs to one part, which lists its letters at its start (\Cref{tab:p1-notation} for Part~I, \Cref{tab:g-notation,tab:g-notation-2} for Part~II), and has one meaning inside that part. An appendix may declare letters local to it, in its first paragraph. Bound variables are local to the formula, statement or proof that binds them, and so are the random variables of \Cref{lem:hoeffding,lem:chernoff}. Single sans-serif and Fraktur letters in this section are local to the statement, or the paragraph, in which they appear, except those of \Cref{def:g-action,asm:g-ddh}: apart from their bound variables, these keep their meaning in Part~II.

\paragraph{Numbers.} For a positive integer $\mathfrak m$, $\res{\cdot}{\mathfrak m}$ maps an integer to its residue modulo $\mathfrak m$ in $\{0,\dots,\mathfrak m-1\}$, and $\res{\cdot^{-1}}{\mathfrak m}$ maps an integer coprime to $\mathfrak m$ to its inverse modulo $\mathfrak m$ in the same range. $\Z_{\mathfrak m}$ is the ring of residues modulo $\mathfrak m$ and $\Z_{\mathfrak m}^*$ its group of units; $\varphi$ is Euler's function. For a real number, $\circdist{\cdot}$ is its distance to the nearest integer, and $\round{\cdot}$ is the nearest integer, with ties rounded down. A statement in square brackets stands for $1$ if it holds and $0$ otherwise; for instance $[2\mid6]=1$. For every integer $\mathfrak v$ and integer $i\ge0$, $\binom{\mathfrak v}i=\mathfrak v(\mathfrak v-1)\cdots(\mathfrak v-i+1)/i!$; it is an integer, also for negative $\mathfrak v$, since then $\binom{\mathfrak v}i=(-1)^i\binom{i-\mathfrak v-1}{i}$.

\paragraph{Fields and vectors.} For a prime $r$, $\F_r$ is the field with $r$ elements, identified with $\{0,\dots,r-1\}$; a bit is read in $\F_r$ as $0$ or $1$. Vectors are columns and are written in bold, matrices in bold capitals; $\bA^\top$ is the transpose of $\bA$, and $\wt(\bff)$ is the number of non-zero coordinates of a vector $\bff$.

\paragraph{Circuits and classical adversaries.} A \emph{circuit} with $\ell$ inputs is a Boolean circuit with $\ell$ input wires, gates of fan-in two from the complete basis $\{\NAND\}$, unbounded fan-out and one output. Its \emph{depth} is the largest number of gates on a path from an input to the output, and its \emph{size} $|C|$ is its number of input wires and gates. The adversaries of Part~I are classical and non-uniform: an adversary is a family $\mathcal A=(\mathcal A_\lambda)_\lambda$ of Boolean circuits (over any fixed complete basis), and it has polynomial size if the size of $\mathcal A_\lambda$ is at most a polynomial in $\lambda$. The assumptions of Part~I bound the size of one circuit at a time. The auxiliary circuits of reductions whose outputs are tuples, such as the circuits $\mathsf{Sim}_\lambda$ of \Cref{lem:mask-hybrid,lem:paillier-hybrid}, are the exception: such a circuit has a list of output wires, which share its input and its random coins, and each component of the tuple is written in binary on some of them. Composed with a circuit of one output, as in the reductions, it gives a circuit of one output, of size at most the sum of the two sizes.

\paragraph{Quantum circuits and quantum adversaries.} Part~II uses quantum circuits, for its evaluator and for its adversaries; everything else in the paper is classical. We fix one finite set of gates that is universal for quantum computation: the Hadamard gate, the $\pi/8$ gate $\mathrm{diag}(1,\mathrm e^{\mathrm i\pi/4})$ and the controlled-NOT gate \cite[Section~3]{bmprv00}. A gate of another finite universal set can be approximated in operator norm, up to a global phase, to any accuracy by a number of our gates polylogarithmic in the inverse of the accuracy, by the Solovay--Kitaev theorem \cite[Definition~1 and Theorem~1]{dawson-nielsen} (our set gives the inverses that the theorem needs exactly: the inverse of the $\pi/8$ gate is its seventh power); we fix the set so that the sizes in the assumptions are exact. A \emph{quantum circuit} acts on qubits that start in the state $\lvert0\rangle$, except its input qubits and its advice qubits (below). Its operations are our gates and measurements of one qubit in the computational basis. An operation other than an output measurement may be conditioned on the outcome of one earlier measurement: it is applied if that outcome is $1$. Further classical processing of outcomes is done by gates on the measured qubits, which are then in basis states, and counts in the size; to condition an operation on a function of several outcomes, a circuit computes the function into a fresh qubit by gates and measures that qubit. Its \emph{size} is its number of qubits plus its number of operations. On a classical input $\mathfrak w$ it starts with $\lvert {\mathfrak w}\rangle$ on its input qubits, and it outputs the outcomes of the measurements that it designates as output measurements, which are not conditioned.

A \emph{quantum algorithm} with classical input and output is given by a classical deterministic algorithm that, on input $\mathfrak w$, outputs the description of a quantum circuit $\mathcal Q_{\mathfrak w}$ without input qubits. On input $\mathfrak w$, the quantum algorithm runs $\mathcal Q_{\mathfrak w}$ and returns its output; its coins are the outcomes of the measurements of $\mathcal Q_{\mathfrak w}$, and its running time on $\mathfrak w$ is the running time of the classical algorithm on $\mathfrak w$ plus the size of $\mathcal Q_{\mathfrak w}$. Such an algorithm is a uniform family of quantum circuits over our gate set, with classical input and classical output.

The adversaries of Part~II are non-uniform quantum circuits with quantum advice. Such an adversary is a family $\mathcal A=(\mathcal A_\lambda,\varrho_\lambda)_\lambda$, where $\mathcal A_\lambda$ is a quantum circuit with one output measurement and $\varrho_\lambda$, the \emph{advice}, is a quantum state, pure or mixed, of its advice qubits. On a classical input $\mathfrak w$, $\mathcal A_\lambda$ starts with $\lvert {\mathfrak w}\rangle$ on its input qubits and $\varrho_\lambda$ on its advice qubits, and $\Pr[\mathcal A_\lambda(\mathfrak w)=1]$ is the probability that its output is $1$. The adversary has polynomial size if the size of $\mathcal A_\lambda$, which counts its advice qubits, is at most a polynomial in $\lambda$. The assumptions of Part~II bound one circuit with its advice at a time, and they fix the circuit and its advice before the instance is drawn. Since a quantum state cannot be copied in general, a reduction that holds the advice of an adversary as its own advice need not be able to run the adversary more than once on it. Every reduction of Part~II runs it once: it holds the advice of the adversary as its own advice and runs the adversary once on it, on a classical input, without copying a quantum state and without rewinding.

\paragraph{Running time.} Classical algorithms run on a word RAM with words of length logarithmic in the input length, with addition, subtraction, multiplication, integer division, comparisons and bitwise operations at unit cost, and with fair coins, which an algorithm reads from a tape of independent fair bits one word at a time, at unit cost per word (so a uniform index into a list whose length is a power of two and polynomial in the input length costs a bounded number of steps); one algorithm serves all $\lambda$ and $L$, and every algorithm receives $1^\lambda$ (\Cref{def:lhe}). We time each algorithm on its whole input, including reading the circuit and the evaluation key. The input is given in words, a circuit as the list of its gates, each with the indices of the wires it reads; so a circuit $C$, whose encoding has $O(|C|\log|C|)$ bits, is read in $O(|C|)$ steps. A list of bit strings, such as the input ciphertexts of $\Eval$, is given with the length of each string, so that an algorithm can read a prefix of a string without reading the rest. Bounds of the form $\poly(\lambda,L,|C|)$ also hold on any model that simulates the word RAM with polynomial overhead, such as a multi-tape Turing machine, on inputs whose strings have length polynomial in $\lambda$, $L$ and $|C|$ (a Turing machine must move past the rest of a long string). The exact shapes of the running times in \Cref{lem:efficiency}, linear or quadratic in $L$ and linear in $|C|$, are word-RAM bounds: such a simulation keeps them polynomial but need not keep their shape. Where an argument is about a circuit itself, we count its gates and depth instead, in the basis that its definition fixes. This applies to the circuits that $\Eval$ takes as input; to the circuits that the schemes evaluate homomorphically, above all the Boolean decryption circuit of \Cref{lem:dec-circuit}, whose levels and gates (\Cref{def:slot}) decide whether the scheme can evaluate it; and to the adversaries, which are non-uniform circuits. The evaluator of Part~II is a quantum algorithm, timed as such; the other algorithms of Part~II are classical.

\subsection{Homomorphic encryption}\label{sec:prelims-he}

The definitions are those of Brakerski and Vaikuntanathan \cite[Definitions 3.3--3.6]{bv11}, Gentry \cite[Definition 2.1.5]{gentry09thesis} and Brakerski, Gentry and Vaikuntanathan \cite[Definition 1]{bgv12}, for one-bit messages and with the evaluation key public.

\begin{definition}[Levelled homomorphic encryption]\label{def:lhe}\leanref{def:lhe}
A \emph{levelled homomorphic encryption scheme} consists of four probabilistic algorithms.
\begin{itemize}
\item $\KeyGen(1^\lambda,1^L)$, given the security parameter $\lambda$ and a depth bound $L$ in unary, outputs a public key $\pk$, an evaluation key $\evk$ and a secret key $\sk$.
\item $\Enc(\pk,\mu)$ outputs a ciphertext of one bit $\mu\in\{0,1\}$.
\item $\Eval(\evk,C,c_1,\dots,c_\ell)$, for a circuit $C$ with $\ell$ inputs and depth at most $L$, outputs a ciphertext.
\item $\Dec(\sk,c')$ outputs a bit.
\end{itemize}
Every algorithm also receives $1^\lambda$. It must satisfy the following four conditions; in each, $(\pk,\evk,\sk)$ is an output of $\KeyGen(1^\lambda,1^L)$.
\begin{enumerate}[label=(\roman*)]
\item \emph{Correctness.} For every polynomial $L=L(\lambda)$, every polynomial $\ell=\ell(\lambda)$, every family of circuits $C=C_\lambda$ with $\ell$ inputs and depth at most $L$, and all bits $\mu_1,\dots,\mu_\ell$,
\[
\Pr\big[\Dec\big(\sk,\Eval(\evk,C,\Enc(\pk,\mu_1),\dots,\Enc(\pk,\mu_\ell))\big)\ne C(\mu_1,\dots,\mu_\ell)\big]\le\negl(\lambda),
\]
over all the coins of the four algorithms.
\item \emph{Compactness.} There is one polynomial $\pi_5$ such that, for every $L$, every circuit $C$ and every $\ell$, every output of $\Eval$ has at most $\pi_5(\lambda)$ bits.
\item \emph{Efficiency.} $\KeyGen$, $\Enc$ and $\Dec$ run in time $\poly(\lambda,L)$, and $\Eval$ in time $\poly(\lambda,L,|C|)$, with one polynomial for all $L$.
\item \emph{Security} (IND-CPA with the evaluation key public). For every polynomial $L$ and every adversary $\mathcal A$ of polynomial size,
\[
\Adv_{\mathcal A}(\lambda)=\big|\Pr[\mathcal A(\pk,\evk,\Enc(\pk,0))=1]-\Pr[\mathcal A(\pk,\evk,\Enc(\pk,1))=1]\big|
\]
is negligible.
\end{enumerate}
The scheme has the \emph{strict form} if, in addition, $\Dec$ is one algorithm for all $L$ and the length of $\sk$ does not depend on $L$.
\end{definition}

A fresh ciphertext need not be decryptable as it stands (one may evaluate the identity first), and an output of $\Eval$ need not be a valid input to $\Eval$: the definition asks for one hop. Security for several challenge ciphertexts follows by a hybrid argument, since $\Enc$ uses only $\pk$.

\paragraph{Circular security.} In each of our schemes, built from a chain of keys, the evaluation key publishes information about each secret (a key or a mask) that another secret hides, by encryption or by masking. We say that a security proof \emph{uses no circular assumption} if it derives security from the stated assumptions alone. In this paper this happens through a hybrid argument along the graph that has an edge from one secret to another whenever the evaluation key publishes information about the first that the second hides; in both levelled schemes this graph has no cycle (\Cref{sec:p1-security,sec:g-levelled}). Closing the chain into a cycle requires an assumption about the cycle itself, as in the ``weak circular security'' of \cite[Definition~3.8]{bv11}; \Cref{asm:cycle,asm:g-cycle} state the ones we use.

\begin{definition}[Fully homomorphic encryption]\label{def:fhe}\leanref{def:fhe}
A \emph{fully homomorphic encryption scheme} has the syntax of \Cref{def:lhe} without the depth bound: $\KeyGen(1^\lambda)$ outputs $(\pk,\evk,\sk)$, and $\Eval(\evk,C,c_1,\dots,c_\ell)$ accepts every circuit $C$. It must satisfy:
\begin{enumerate}[label=(\roman*)]
\item \emph{Correctness.} For every family of circuits $C=C_\lambda$ of polynomial size and all inputs, the probability in \Cref{def:lhe}(i) is negligible.
\item \emph{Compactness.} There is a polynomial $\pi_5$ such that every output of $\Eval$ has at most $\pi_5(\lambda)$ bits, for every circuit and every number of inputs.
\item \emph{Efficiency.} $\KeyGen$, $\Enc$ and $\Dec$ run in time $\poly(\lambda)$ and $\Eval$ in time $\poly(\lambda,|C|)$.
\item \emph{Security.} For every adversary $\mathcal A$ of polynomial size, the advantage of \Cref{def:lhe}(iv) is negligible.
\end{enumerate}
\end{definition}

In particular, no key and no running time other than that of $\Eval$ may depend on the depth of the circuits evaluated. Fully homomorphic schemes built by bootstrapping can evaluate their own outputs again; the next definition makes this precise. The notion is that of Gentry, Halevi and Vaikuntanathan \cite[Definitions~1 and~4]{ghv10}; we use the following adaptive form.

\begin{definition}[Multi-hop correctness]\label{def:multihop}\leanref{def:multihop}
Let a scheme have the syntax of \Cref{def:fhe}, and let $(\pk,\evk,\sk)$ be an output of $\KeyGen(1^\lambda)$. A \emph{strategy} $\mathcal W$ is any function, not necessarily efficient and allowed to see $\sk$, that receives $1^\lambda$, the keys and all ciphertexts produced so far and either stops or makes one request: $\Enc(\pk,\mu)$ for a bit $\mu$, or $\Eval(\evk,C,c_1,\dots,c_\ell)$ for a circuit $C$ and ciphertexts $c_1,\dots,c_\ell$ produced earlier, with repetitions allowed. Each request is executed with fresh coins, and its output is a produced ciphertext. Produced ciphertexts are counted by occurrence: the outputs of two requests are two produced ciphertexts even if they are equal strings, and each has its own value. The \emph{value} of a produced ciphertext is $\mu$ for $\Enc(\pk,\mu)$, and $C$ applied to the values of $c_1,\dots,c_\ell$ for an output of $\Eval$. When the strategy stops, $\Dec(\sk,c)$ is run once on every produced ciphertext $c$, with fresh coins for each run. The scheme is \emph{multi-hop} if, for every strategy that stops after finitely many requests, of which at most polynomially many in $\lambda$ are $\Eval$ requests,
\[
\Pr\big[\Dec(\sk,c)\text{ differs from the value of }c\text{ for some produced ciphertext }c\big]\le\negl(\lambda),
\]
over the coins of $\KeyGen$, of all requests and of all runs of $\Dec$.
\end{definition}

Applied to strategies that, given $1^\lambda$, request $\Enc(\pk,\mu_1),\dots,\Enc(\pk,\mu_\ell)$ and then one $\Eval$ on these ciphertexts, for a circuit and inputs chosen as functions of $\lambda$, multi-hop correctness implies the correctness of \Cref{def:fhe}; it asks more, since fresh ciphertexts must also decrypt correctly and the circuit may depend on the keys.

\paragraph{Quantum evaluators.} The schemes of Part~II have classical keys and ciphertexts and a quantum evaluator, and Part~II states its assumptions and its security against quantum adversaries. (Quantum circuits factor the Paillier modulus \cite{shor97}, so Part~I gives no security against them.)

\begin{definition}[Levelled homomorphic encryption with a quantum evaluator]\label{def:qlhe}\leanref{def:qlhe}
A \emph{levelled homomorphic encryption scheme with a quantum evaluator} has the syntax of \Cref{def:lhe}, with these differences: $\Eval$ is a quantum algorithm with classical input and output (\Cref{sec:prelims-conv}); $\KeyGen$, $\Enc$ and $\Dec$ are classical; and all keys and ciphertexts are classical strings. It must satisfy conditions (i)--(iv) of \Cref{def:lhe}, read as follows: in~(i) the probability is also over the measurement outcomes of $\Eval$; in~(iii) the running time of $\Eval$ is its running time as a quantum algorithm; and in~(iv) the adversaries are non-uniform quantum circuits with quantum advice, of polynomial size (\Cref{sec:prelims-conv}). The strict form is defined as in \Cref{def:lhe}.
\end{definition}

In particular the evaluation key is a classical string, which can be published, copied and used for any number of evaluations; only the evaluator needs a quantum computer. The schemes of Part~II have no public setup: their key generation samples the description of a group action itself (\Cref{def:g-action}), and the keys contain it.

\begin{definition}[Fully homomorphic encryption with a quantum evaluator]\label{def:qfhe}\leanref{def:qfhe}
A \emph{fully homomorphic encryption scheme with a quantum evaluator} has the syntax of \Cref{def:fhe} with the differences of \Cref{def:qlhe}, and must satisfy conditions (i)--(iv) of \Cref{def:fhe}, read as in \Cref{def:qlhe}. It is \emph{multi-hop} if it satisfies \Cref{def:multihop} with two changes: every request to $\Eval$ runs the quantum algorithm afresh, and the probability there is also over the measurement outcomes of all requests; and after each request to $\Eval$, the strategy also receives the outcomes of all measurements made in it.
\end{definition}

\subsection{Assumptions}\label{sec:prelims-assumptions}

All assumptions of this section are sub-exponential: they bound adversaries whose size is exponential in a power of the size of the instance (for \Cref{asm:g-ddh}, of the bit length of the group order). Our schemes use them against adversaries of polynomial size. Part~I uses \Cref{asm:dcr,asm:lpn} against classical circuits, at instances of size polylogarithmic in $\lambda$, and \Cref{asm:lpn-strong} to present one proof. Part~II uses \Cref{asm:g-ddh}, for an effective group action as in \Cref{def:g-action}, against quantum circuits with quantum advice, at a group order whose bit length grows faster than every power of $\log\lambda$ but is $\lambda^{o(1)}$ (\Cref{lem:g-params}).

\paragraph{Assumptions of Part~I.} The first is the decisional composite residuosity (DCR) assumption at sub-exponential hardness.

\begin{assumption}[DCR with exponent $\epsD$]\label{asm:dcr}\leanref{asm:dcr}
Let $\epsD>0$. For an integer $t\ge3$, let $p$ and $q$ be uniform and independent among the primes in $[2^{t-1},2^t)$, conditioned on $p\ne q$; let $N=pq$, and let $\rho,\rho'$ be uniform in $\Z_{N^2}^*$ given $N$, and independent of each other given $N$. For all sufficiently large $t$, every circuit $\mathcal A$ of size at most $2^{(2t-2)^{\epsD}}$ satisfies
\[
\big|\Pr[\mathcal A(N,\res{\rho^N}{N^2})=1]-\Pr[\mathcal A(N,\rho')=1]\big|\le2^{-(2t-2)^{\epsD}}.
\]
\end{assumption}

Since $2^{2t-2}\le N<2^{2t}$, a circuit of size at most $2^{(2t-2)^{\epsD}}$ has size at most $2^{(\log N)^{\epsD}}$, and $2^{-(\log N)^{\epsD}}\le2^{-(2t-2)^{\epsD}}$; so the form with $\log N$ in place of $2t-2$ implies \Cref{asm:dcr}, whose bounds do not depend on the sample. With polynomial size and negligible advantage in place of these bounds, it is the decisional composite residuosity assumption of Paillier \cite[Conjecture~1]{paillier99}.

\begin{assumption}[Dense low-noise LPN over small prime fields]\label{asm:lpn}\leanref{asm:lpn}
Let $\epsL>0$ and $0<\delta<1$. For a prime $r$, a dimension $n$, a number of samples $m$ and the noise rate $\eta=n^{-\delta}$, let $\bA$ be uniform in $\F_r^{m\times n}$, $\bs$ uniform in $\F_r^n$ and $\bu$ uniform in $\F_r^m$, and let $\be\in\F_r^m$ have independent entries, each $0$ with probability $1-\eta$ and uniform in $\F_r\setminus\{0\}$ otherwise; all of them are independent. For every polynomial $m=m(n)$ and all sufficiently large $n$, for every odd prime $r\le\log^2n$, every circuit $\mathcal A$ of size at most $2^{n^{\epsL}}$ satisfies
\[
\big|\Pr[\mathcal A(\bA,\bA\bs+\be)=1]-\Pr[\mathcal A(\bA,\bu)=1]\big|\le\tfrac12 .
\]
\end{assumption}

We call $\epsL$ the time exponent and $\delta$ the noise exponent. The rows of $\bA$ are dense, that is, uniform in $\F_r^n$, as opposed to the sparse rows of sparse LPN. The assumption bounds the advantage only by a constant. \Cref{app:amplification} shows that this suffices for Part~I; to present the security proof of Part~I in the main text, we also state the stronger form, which \Cref{thm:p1-levelled} does not assume.

\begin{assumption}[Dense low-noise LPN, strong form]\label{asm:lpn-strong}\leanref{asm:lpn-strong}
Let $\epsL>0$ and $0<\delta<1$, and let $\bA$, $\bs$, $\bu$ and $\be$ be distributed as in \Cref{asm:lpn}. For every polynomial $m=m(n)$ and all sufficiently large $n$, for every odd prime $r\le\log^2n$, every circuit $\mathcal A$ of size at most $2^{n^{\epsL}}$ satisfies
\[
\big|\Pr[\mathcal A(\bA,\bA\bs+\be)=1]-\Pr[\mathcal A(\bA,\bu)=1]\big|\le2^{-n^{\epsL}} .
\]
\end{assumption}

Since $2^{-n^{\epsL}}\le1/2$, \Cref{asm:lpn-strong} implies \Cref{asm:lpn} with the same exponents. Our sparse secrets and the security proof use noise in the following equivalent form.

\begin{definition}[Replacement noise]\label{def:replacement-noise}\leanref{def:replacement-noise}
For a prime $r$ and $0\le\tau\le1$, $\Drep_\tau$ is the law on $\F_r$ that is $0$ with probability $1-\tau$ and uniform in $\F_r$ (zero included) otherwise; $\Drep_\tau^d$ is the law of a vector in $\F_r^d$ with independent coordinates of law $\Drep_\tau$.
\end{definition}

A coordinate of law $\Drep_\tau$ is non-zero with probability $\tau(1-1/r)$ and, given that it is non-zero, uniform in $\F_r\setminus\{0\}$. So, whenever $\eta\le1-1/r$ (for instance for all $n\ge(3/2)^{1/\delta}$), the noise of \Cref{asm:lpn} has law $\Drep_\tau^m$ with $\tau=r\eta/(r-1)\le1$.

\begin{remark}[One prime per dimension]\label{rem:lpn-forms}\leanref{rem:lpn-forms}
At every $\lambda$ at which the parameter tests pass, the parameters of \Cref{def:params} use each dimension $n$ with one prime $r$, determined by $n$. So \Cref{asm:lpn} restricted to these pairs $(n,r)$, which form one computable sequence, suffices for \Cref{thm:p1-levelled}.
\end{remark}

\paragraph{Assumptions of Part~II.} Of the assumptions of this section, Part~II uses one, decisional Diffie--Hellman for a group action, stated against quantum circuits with quantum advice that receive classical inputs. Its group actions are actions of a cyclic group of known prime order, free and transitive, on a set whose elements have unique encodings, as in the class-group actions of isogeny-based cryptography (\Cref{sec:g-assumption}). We write the group additively and its action as $\mathfrak g\star x$. The next definition lists what Part~II uses of such an action: a classical algorithm that samples its description, a classical algorithm that evaluates it, and, for the quantum evaluator, a reversible circuit for the action, drawn with a classical random tape, that is correct on all valid inputs at once and so can be applied to superpositions.

\begin{definition}[Effective group action of prime order]\label{def:g-action}\leanref{def:g-action}
An \emph{effective group action of prime order} consists of three classical algorithms $\mathsf{Setup}$, $\mathsf{Act}$ and $\mathsf{Coh}$ with the following properties, for every integer $\mathsf b\ge1$; the polynomials below are fixed by the action.
\begin{enumerate}[label=(\alph*)]
\item \emph{Sampler.} $\mathsf{Setup}(1^{\mathsf b})$ runs in time polynomial in $\mathsf b$ and outputs a bit string $\mathsf{pp}$, the \emph{description}, of a length that depends only on $\mathsf b$, or the symbol $\bot$. For all sufficiently large $\mathsf b$, it outputs $\bot$ with probability at most $2^{-\sqrt{\mathsf b}}$. A \emph{valid} description is an output of $\mathsf{Setup}(1^{\mathsf b})$ other than $\bot$.
\item \emph{The group, of known prime order.} A valid description $\mathsf{pp}$ contains a prime $|\mathbb G|$ with $2^{\mathsf b-1}\le|\mathbb G|<2^{\mathsf b}$, and it fixes a cyclic group $\mathbb G$ of order $|\mathbb G|$ and a generator of $\mathbb G$, and so an isomorphism of $\mathbb G$ with $\Z_{|\mathbb G|}$, through which an element of $\mathbb G$ is an integer in $[0,|\mathbb G|)$, written with $\mathsf b$ bits. The order $|\mathbb G|$ is computed from $\mathsf{pp}$ in time polynomial in $\mathsf b$.
\item \emph{The set and the action.} $\mathsf{pp}$ fixes a finite set $\mathcal X$, each element of which has exactly one \emph{encoding}, a bit string of a length that depends only on $\mathsf b$ and is at most polynomial in $\mathsf b$, and distinct elements have distinct encodings; a base point $\tilde x\in\mathcal X$, whose encoding is part of $\mathsf{pp}$ (the encoding of $\tilde x$ and the length of an encoding are computed from $\mathsf{pp}$ in time polynomial in $\mathsf b$); and a map $\star\colon\mathbb G\times\mathcal X\to\mathcal X$ with $0\star x=x$ and $\mathfrak g\star(\mathfrak g'\star x)=(\mathfrak g+\mathfrak g')\star x$ for all $\mathfrak g,\mathfrak g'\in\mathbb G$ and $x\in\mathcal X$, which is free and transitive: for every $x\in\mathcal X$, the map $\mathfrak g\mapsto\mathfrak g\star x$ is a bijection from $\mathbb G$ to $\mathcal X$.
\item \emph{Classical action.} On input $\mathsf{pp}$, a string of $\mathsf b$ bits and a string of the length of an encoding, $\mathsf{Act}$ stops within a time polynomial in $\mathsf b$, for all such inputs and all coins. For all sufficiently large $\mathsf b$, every valid $\mathsf{pp}$, every $\mathfrak g\in\mathbb G$ and every $x\in\mathcal X$, given by its encoding, $\mathsf{Act}(\mathsf{pp},\mathfrak g,x)$ outputs the encoding of $\mathfrak g\star x$, except with probability at most $2^{-\mathsf b^2}$ over its coins.
\item \emph{Coherent action.} On input $\mathsf{pp}$ and a string $\mathfrak r$ of fair coins, the \emph{tape}, of a length that depends only on $\mathsf b$, is at most polynomial in $\mathsf b$ and is computed from $\mathsf{pp}$ in time polynomial in $\mathsf b$, the deterministic algorithm $\mathsf{Coh}$ outputs within a time polynomial in $\mathsf b$ a reversible circuit $\mathsf V_{\mathfrak r}$ of NOT, CNOT and Toffoli gates on four registers of bits: a \emph{group register} of $\mathsf b$ bits, a \emph{point register} and a \emph{target register} of the length of an encoding, and work bits. For all sufficiently large $\mathsf b$ and every valid $\mathsf{pp}$, the tape is \emph{good} except with probability at most $2^{-\mathsf b^2}$, where a good tape is one for which $\mathsf V_{\mathfrak r}$ maps $(\mathfrak g,x,\mathfrak w,0)$ to $(\mathfrak g,x,\mathfrak w\oplus(\mathfrak g\star x),0)$ for every $\mathfrak g\in\mathbb G$, every $x\in\mathcal X$ and every string $\mathfrak w$ of the length of an encoding; here points stand for their encodings, $0$ for the all-zero work bits, and $\oplus$ is bitwise addition modulo~$2$.
\end{enumerate}
\end{definition}

The algorithms $\mathsf{Act}$ and $\mathsf{Coh}$ need be correct only on \emph{valid inputs}, that is, on elements of $\mathbb G$ and encodings of elements of $\mathcal X$. The definition asks for no algorithm that decides whether a string encodes an element of $\mathcal X$, and for no Fourier transform over $\mathbb G$. Uniform sampling follows from (b), (c) and (d): a uniform element of $\mathbb G$ is drawn by rejection from $\mathsf b$ fair bits, each attempt succeeding with probability $|\mathbb G|/2^{\mathsf b}\ge1/2$, and $\mathfrak g\star\tilde x$ is uniform in $\mathcal X$ for a uniform $\mathfrak g\in\mathbb G$. We fix the failure probabilities in (a), (d) and (e) for definiteness: Part~II uses the action at a bit length $\mathsf b$ that grows faster than every power of $\log\lambda$, so all three are negligible in $\lambda$ there (\Cref{lem:g-params}). In (e), one classical tape serves all valid inputs at once, so the evaluator can apply the action to a superposition (\Cref{lem:g-implement}). \Cref{app:g-instance} gives an action with these properties.

\begin{assumption}[Decisional group-action Diffie--Hellman with exponent $\epsA$]\label{asm:g-ddh}\leanref{asm:g-ddh}
Fix an effective group action of prime order and a real number $\epsA>0$. The action satisfies the assumption with exponent $\epsA$ if the following holds for all sufficiently large $\mathsf b$. Let $\mathsf{pp}$ be the output of $\mathsf{Setup}(1^{\mathsf b})$ conditioned on $\mathsf{pp}\ne\bot$, with group $\mathbb G$ and set $\mathcal X$; given $\mathsf{pp}$, let $x$ be uniform in $\mathcal X$, and let $\mathfrak a$, $\mathfrak b$ and $\mathfrak u$ be uniform in $\mathbb G$, all independent. Then every quantum circuit $\mathcal A$ of size at most $2^{\mathsf b^{\epsA}}$, with any quantum advice (counted in its size), satisfies
\[
\big|\Pr[\mathcal A(\mathsf{pp},x,\mathfrak a\star x,\mathfrak b\star x,(\mathfrak a+\mathfrak b)\star x)=1]-\Pr[\mathcal A(\mathsf{pp},x,\mathfrak a\star x,\mathfrak b\star x,\mathfrak u\star x)=1]\big|\le2^{-\mathsf b^{\epsA}},
\]
where the probabilities are over $\mathsf{pp}$, $x$, $\mathfrak a$, $\mathfrak b$, $\mathfrak u$ and the measurements of $\mathcal A$, and every element of $\mathcal X$ is given by its encoding.
\end{assumption}

Here $\mathsf b$ is the bit length of $|\mathbb G|$, so $\mathsf b-1\le\log|\mathbb G|<\mathsf b$, and one threshold on $\mathsf b$ serves all circuits of the given size. The circuit and its advice are fixed before the description is drawn: the assumption is averaged over the sampler, conditioned on success (\Cref{rem:g-published-pp} discusses a form for each fixed description). The origin $x$ is uniform in $\mathcal X$, not the base point. Since $(\mathfrak a+\mathfrak b)\star x=\mathfrak a\star(\mathfrak b\star x)$, the assumption says that two independent uniform points of $\mathcal X$, together with their images under one secret element, cannot be told apart from four independent uniform elements of $\mathcal X$: it is the decisional Diffie--Hellman assumption for group actions, which up to a statistical distance of at most $2/|\mathbb G|$ is the case of two samples of the weak pseudorandomness of \cite[Definition~3.7]{admp20}, here with bounds $2^{\mathsf b^{\epsA}}$ against quantum circuits with quantum advice. The fastest published quantum algorithms for the hidden-shift problem, starting with Kuperberg's, recover $\mathfrak a$ from $(x,\mathfrak a\star x)$ with a coherent action in time $2^{O(\sqrt{\mathsf b})}$ \cite[Theorem~7.1]{kuperberg05} (see also \cite[Section~3]{admp20}); for $\epsA<1/2$, the hardness that the assumption asks for lies below this. \Cref{thm:g-levelled} assumes an effective group action of prime order that satisfies the assumption with some fixed exponent $\epsA>0$, and its scheme does not depend on $\epsA$ (\Cref{def:g-params}); \Cref{thm:g-fhe} replaces the assumption by a key-cycle assumption (\Cref{asm:g-cycle}). Besides the action, the evaluator of Part~II uses only gates of our set and one-qubit measurements (\Cref{sec:g-quantum}). \Cref{sec:g-assumption} discusses the instance of \Cref{app:g-instance} and the published attacks we know of.

\subsection{Concentration bounds}\label{sec:prelims-concentration}

Two concentration bounds recur. Hoeffding's inequality bounds the lifted reads of Part~I (\Cref{sec:p1-read}), the votes over lanes (\Cref{sec:prelims-lanes}) and empirical frequencies in both parts; the multiplicative Chernoff bound bounds the weight of the sparse masks of Part~I and of the noise of one batch (\Cref{app:amplification}).

\begin{lemma}[Hoeffding's inequality {\cite[Theorem~2]{hoeffding63}}]\label{lem:hoeffding}\leanref{lem:hoeffding}
Let $\mathsf k\ge1$ and $\mathsf L>0$, let $Z_1,\dots,Z_{\mathsf k}$ be independent random variables, each taking values in an interval of length at most $\mathsf L$, and let $\mathsf S=Z_1+\dots+Z_{\mathsf k}$. Then for every $\mathfrak d>0$,
\[
\Pr[\mathsf S-\mathbb E\mathsf S\ge\mathfrak d]\le\exp\Big(-\frac{2\mathfrak d^2}{\mathsf k\mathsf L^2}\Big)\qquad\text{and}\qquad\Pr\big[|\mathsf S-\mathbb E\mathsf S|\ge\mathfrak d\big]\le2\exp\Big(-\frac{2\mathfrak d^2}{\mathsf k\mathsf L^2}\Big).
\]
\end{lemma}

The first bound is \cite[Theorem~2]{hoeffding63} (see also \cite[Theorem~2.2.6]{vershynin18}); the second follows by applying it also to $-Z_1,\dots,-Z_{\mathsf k}$.

\begin{lemma}[Chernoff bounds {\cite[Theorem~4.4 and Corollary~4.6]{mu05}}]\label{lem:chernoff}\leanref{lem:chernoff}
Let $Z_1,\dots,Z_{\mathsf k}$ be independent random variables with values in $\{0,1\}$, and let $\mathsf S=Z_1+\dots+Z_{\mathsf k}$.
\begin{enumerate}[label=(\alph*)]
\item For every real $\mathfrak d>0$ with $\mathfrak d\ge\mathbb E\mathsf S$, $\Pr[\mathsf S\ge\mathfrak d]\le\mathrm e^{-\mathbb E\mathsf S}(\mathrm e\,\mathbb E\mathsf S/\mathfrak d)^{\mathfrak d}$. Since the right-hand side increases with $\mathbb E\mathsf S$ on $[0,\mathfrak d]$, any upper bound on $\mathbb E\mathsf S$ that is at most $\mathfrak d$ may replace $\mathbb E\mathsf S$.
\item For every real $\mathfrak d$ with $0<\mathfrak d<\mathbb E\mathsf S$, $\Pr\big[|\mathsf S-\mathbb E\mathsf S|\ge\mathfrak d\big]\le2\exp\big(-\mathfrak d^2/(3\,\mathbb E\mathsf S)\big)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) This is \cite[Theorem~4.4(1)]{mu05} (see also \cite[Theorem~2.3.1]{vershynin18}), with its deviation parameter equal to $\mathfrak d/\mathbb E\mathsf S-1$; we include the short argument. If $\mathbb E\mathsf S=0$, then $\mathsf S=0$ and both sides are $0$. Otherwise let $\mathfrak s=\ln(\mathfrak d/\mathbb E\mathsf S)\ge0$. By Markov's inequality for $\mathrm e^{\mathfrak s\mathsf S}$, independence, and $1+\mathfrak x\le\mathrm e^{\mathfrak x}$,
\[
\Pr[\mathsf S\ge\mathfrak d]\le\mathrm e^{-\mathfrak s\mathfrak d}\prod_{i=1}^{\mathsf k}\big(1+\Pr[Z_i=1](\mathrm e^{\mathfrak s}-1)\big)\le\mathrm e^{-\mathfrak s\mathfrak d+(\mathrm e^{\mathfrak s}-1)\mathbb E\mathsf S}=\Big(\frac{\mathbb E\mathsf S}{\mathfrak d}\Big)^{\mathfrak d}\mathrm e^{\mathfrak d-\mathbb E\mathsf S},
\]
which is the claimed bound. The logarithm of the right-hand side, $-\mathbb E\mathsf S+\mathfrak d+\mathfrak d\ln(\mathbb E\mathsf S/\mathfrak d)$, has derivative $\mathfrak d/\mathbb E\mathsf S-1\ge0$ in $\mathbb E\mathsf S$ on $(0,\mathfrak d]$. (b) is \cite[Corollary~4.6]{mu05} (see also \cite[Corollary~5]{goemans15}) with the deviation parameter $\mathfrak d/\mathbb E\mathsf S\in(0,1)$.
\end{proof}

\subsection{From lanes to bundles}\label{sec:prelims-lanes}

Both parts evaluate a circuit gate by gate and hold each wire as a \emph{bundle}, a list of \emph{lanes}. A lane is computed by a procedure that fails with a small constant probability, and majorities over lanes absorb the failures, as with the boosters of Bogdanov and Lee \cite[Definition~5.3]{bl11}. The analysis of both parts keeps one invariant: fix a key of the kind the analysis allows (well-formed or closed in Part~I; well-formed, or closed and good, in Part~II, with any action secrets) and the whole history; each new lane must still succeed with its own randomness (fresh selections and reads in Part~I, with fresh derivations of the key bits in its closed scheme; in Part~II fresh selections, fresh runs of the phase procedure and fresh random roundings). The next lemma turns a bound for one lane into bounds for bundles; we state it once, and each part proves its hypothesis for its own lanes. Part~(a) says that a gate whose operands are good gives a good bundle, except with probability exponentially small in its number of lanes. Part~(b) bounds the probability that some gate on which the output depends is bad, by looking at the first such gate, and part~(c) counts these gates for a circuit of bounded depth.

\paragraph{Setting.} Each part fixes, for every lane and every bit, whether the lane is \emph{correct} for that bit (in Part~I, whether it is a unit whose decoded bit is that bit). Fix a real $\mathsf a$ with $1/2<\mathsf a<1$. A bundle is \emph{good} for a bit if at least a fraction $\mathsf a$ of its lanes are correct for that bit. Fix a circuit whose gates have operands among its input wires, its constant wires and its other gates, and bits on its input wires; so every wire has a \emph{value}, the bit it carries on these inputs. A \emph{path} is a sequence of gates in which each is an operand of the next. List the gates in an order in which the operands of each gate precede it. Consider a random process that computes, for the gates in this order, a bundle of $\mathsf n_u\ge1$ lanes for each gate $u$ from the bundles of its operands, where the bundles of the input and constant wires are given at the start and are good for their values. The lane counts $\mathsf n_u$ are fixed in advance, and the process makes finitely many random choices, each from a finite set (such as fair coins and measurement outcomes), so that each history below takes finitely many values. The \emph{history} $\mathcal T_u$ of a gate $u$ is everything that the process has computed before gate $u$, including the given bundles.

\begin{lemma}[From lanes to bundles]\label{lem:lane-votes-generic}\leanref{lem:lane-votes-generic}
In this setting, let $0\le\mathsf p<1-\mathsf a$, and suppose that, for every gate $u$, conditional on any value of $\mathcal T_u$ of positive probability at which the operand bundles of $u$ are good for their values, each lane of $u$ is correct for the value of $u$ with probability at least $1-\mathsf p$, independently across the lanes of $u$. Then the following hold.
\begin{enumerate}[label=(\alph*)]
\item \emph{A bundle stays good.} For every gate $u$, conditional on any such value of $\mathcal T_u$, the bundle of $u$ is not good for the value of $u$ with probability at most $\exp(-2\mathsf n_u(1-\mathsf a-\mathsf p)^2)$, and at most half of its lanes are correct for that value with probability at most $\exp(-2\mathsf n_u(1/2-\mathsf p)^2)$.
\item \emph{The output cone.} Let $u_{\mathrm{out}}$ be a gate, and let its \emph{output cone} $\mathrm{cone}(u_{\mathrm{out}})$ consist of $u_{\mathrm{out}}$ and the gates from which a path leads to $u_{\mathrm{out}}$. Then the probability that the bundle of some gate of $\mathrm{cone}(u_{\mathrm{out}})$ is not good for its value is at most
\[
\sum_{u\in\mathrm{cone}(u_{\mathrm{out}})}\exp\big(-2\mathsf n_u(1-\mathsf a-\mathsf p)^2\big).
\]
\item If every gate has at most two operands and every path that ends at $u_{\mathrm{out}}$ has at most $L$ gates, then $\mathrm{cone}(u_{\mathrm{out}})$ has at most $2^L-1$ gates.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{(a)} Condition on such a value of $\mathcal T_u$. The number of lanes of $u$ that are not correct for the value of $u$ is a sum of $\mathsf n_u$ independent indicators, each with mean at most $\mathsf p$, so its mean is at most $\mathsf p\mathsf n_u$. The bundle is not good if more than $(1-\mathsf a)\mathsf n_u$ lanes are not correct; then the sum exceeds its mean by at least $(1-\mathsf a-\mathsf p)\mathsf n_u>0$, which by \Cref{lem:hoeffding} (with $\mathsf k=\mathsf n_u$ and $\mathsf L=1$) has probability at most $\exp(-2\mathsf n_u(1-\mathsf a-\mathsf p)^2)$. Likewise, if at most half of the lanes are correct, the sum exceeds its mean by at least $(1/2-\mathsf p)\mathsf n_u>0$, as $\mathsf p<1-\mathsf a<1/2$.

\emph{(b)} Call a gate \emph{bad} if its bundle is not good for its value, and let $\mathcal U_u$ be the event that the operand bundles of $u$ are good for their values; it is determined by $\mathcal T_u$. Suppose that some gate of the cone is bad, and let $u$ be the first bad gate of the cone in the order of the process. Every operand of $u$ is an input or constant wire, whose bundle is good, or a gate that precedes $u$ and lies in the cone, since a path leads from it through $u$ to $u_{\mathrm{out}}$; that gate is good, by the choice of $u$. So $\mathcal U_u$ holds and $u$ is bad. By (a), for each gate $u$ of the cone,
\[
\Pr[\mathcal U_u\text{ and }u\text{ is bad}]=\mathbb E\big[[\mathcal U_u]\Pr[u\text{ is bad}\mid\mathcal T_u]\big]\le\exp\big(-2\mathsf n_u(1-\mathsf a-\mathsf p)^2\big),
\]
and a union bound over the gates of the cone gives the claim.

\emph{(c)} Start at $u_{\mathrm{out}}$ and repeatedly replace each gate by its operands that are gates. Since a gate has at most two operands, at most $2^i$ gates are reached in exactly $i$ steps. Every gate of the cone is reached in at most $L-1$ steps, along a path to $u_{\mathrm{out}}$, which has at most $L$ gates. So the cone has at most $\sum_{i=0}^{L-1}2^i=2^L-1$ gates.
\end{proof}

If every gate of the cone other than $u_{\mathrm{out}}$ has at least $\mathsf n$ lanes and $u_{\mathrm{out}}$ has at least $\mathsf n'$, the bound of (b) is at most $(|\mathrm{cone}(u_{\mathrm{out}})|-1)\exp(-2\mathsf n(1-\mathsf a-\mathsf p)^2)+\exp(-2\mathsf n'(1-\mathsf a-\mathsf p)^2)$. Only the gates of the cone enter it, so the bound does not depend on the size of the circuit; for depth at most $L$, (c) bounds the first term by $2^L\exp(-2\mathsf n(1-\mathsf a-\mathsf p)^2)$, and the key-cycle schemes, which have no depth bound, use the number of gates instead, as does the levelled scheme of Part~II. This is why the levelled scheme of Part~I gives its internal bundles $\Theta(L+\log^2\lambda)$ lanes, the levelled scheme of Part~II gives them a number that grows with the logarithm of the size of the circuit, $\Theta(\log^2\lambda+\log|C|)$ lanes for a circuit $C$ of polynomial depth (\Cref{def:g-params}), and both give the output bundle, the only one that an evaluated ciphertext keeps, $\Theta(\log^2\lambda)$ lanes. Since $\mathsf a>1/2$, more than half of the lanes of a good bundle are correct for its value, and both parts decrypt a bundle by a majority over its lanes. Part~I uses the lemma with $\mathsf a=7/8$ (\Cref{lem:lanes,lem:closed-correct}), and Part~II with $\mathsf a=0.70$ and $\mathsf p=0.27$ (\Cref{sec:g-levelled}).

In Part~I a lane reads each operand through the majority of lanes selected from its bundle, uniformly and independently, with replacement. The next lemma bounds the probability that such a majority is wrong when the bundle is good; Part~I uses it to prove the hypothesis of \Cref{lem:lane-votes-generic} (\Cref{lem:lanes,lem:closed-correct}), and Part~II bounds its votes directly (\Cref{lem:g-node}).

\begin{lemma}[Majority of selections]\label{lem:majority-selections}\leanref{lem:majority-selections}
Let $1/2<\mathsf a\le1$ and $\mathsf k\ge1$, and let a bundle have at least a fraction $\mathsf a$ of its lanes correct for a bit $b$ (for $\mathsf a$ as in the setting, it is good for $b$). Select $\mathsf k$ of its lanes uniformly and independently, with replacement. Then at most $\lfloor\mathsf k/2\rfloor$ of the selected lanes are correct for $b$ with probability at most
\[
\exp\Big(-\frac{2(\mathsf a\mathsf k-\lfloor\mathsf k/2\rfloor)^2}{\mathsf k}\Big)\le\exp\big(-2\mathsf k(\mathsf a-1/2)^2\big);
\]
otherwise more than half of the selected lanes are correct for $b$.
\end{lemma}

\begin{proof}
Each of the $\mathsf k$ selections is, independently, a lane that is not correct for $b$ with probability at most $1-\mathsf a$. So the number $\mathsf S$ of selected lanes that are not correct is a sum of $\mathsf k$ independent indicators, with $\mathbb E\mathsf S\le(1-\mathsf a)\mathsf k$. At most $\lfloor\mathsf k/2\rfloor$ of the selected lanes are correct exactly when $\mathsf S\ge\mathsf k-\lfloor\mathsf k/2\rfloor$; then $\mathsf S-\mathbb E\mathsf S\ge\mathsf a\mathsf k-\lfloor\mathsf k/2\rfloor$, which is positive as $\mathsf a>1/2$. By \Cref{lem:hoeffding} (with $\mathsf L=1$), this has probability at most the first bound, and the second follows from $\lfloor\mathsf k/2\rfloor\le\mathsf k/2$. Otherwise at least $\lfloor\mathsf k/2\rfloor+1>\mathsf k/2$ of the selected lanes are correct.
\end{proof}

\part{Levelled and fully homomorphic encryption from DCR and LPN}\label{part:dcr}
\section{Paillier encryption, representatives and checksums}\label{sec:p1-setup}

Part~I proves \Cref{thm:p1-levelled,thm:p1-fhe}. Its first three sections build one gate. This section recalls Paillier encryption, fixes the parameters of one transition, and reduces decryption to residues of linear forms of the key bits modulo small primes. \Cref{sec:p1-read} writes these residues as polynomials of low degree in the indicator bits of a sparse mask, and \Cref{sec:p1-gates} turns them into a NAND gate and follows its error along a circuit. \Cref{sec:p1-levelled} assembles the levelled scheme, \Cref{sec:p1-security} proves its security, \Cref{sec:p1-cycle} closes the chain of keys into a cycle, and \Cref{sec:p1-limits} discusses limits and extensions. \Cref{sec:p1-notation} lists the notation of Part~I.

\subsection{Notation}\label{sec:p1-notation}

\Cref{tab:p1-notation} lists the letters of Part~I; the letters of the preliminaries keep their meaning.

\begin{table}[htp]
\centering
\small
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}p{0.26\textwidth}p{0.5\textwidth}p{0.2\textwidth}@{}}
\toprule
Symbol & Meaning & Where\\
\midrule
$t$; $N=pq$; $N_*=2^{2t-2}$ & bits per prime; modulus; lower bound on $N$ & \Cref{sec:p1-paillier}\\
$\Enc_N$; $D^{(Q)}_N$, $D_N$ & Paillier encryption; decryption exponents & \Cref{sec:p1-paillier}\\
$\Pset$, $P$; $K$, $Q$; $K_*$ & CRT primes; their number and product; bound on them & \Cref{def:transition-params}\\
$\Rset$, $r$; $T$ & small odd primes; bound on the checksums & \Cref{def:transition-params}\\
$d_r$, $w_r$, $W_r$, $g_r$ & mask width, weight cap, read half-width, degree bound & \Cref{def:transition-params}\\
$c_i$; $R_i=c_i+\mathsf h_iN^2$; $X$ & public powers; their representatives; selected product & \Cref{lem:rep}\\
$\bomega_P$, $S_P$, $\mathrm{tab}_P$; $s$ & checksum coefficients, checksum, table; a value of a checksum & \Cref{sec:p1-checksums}\\
$\bx$; $\bA_r$, $\bff_r$, $\by_r$ & bits of $D^{(Q)}_N$; matrix, mask, masked exponent & \Cref{def:transition-key}\\
$z_{r,j,a}$, $V$; $z_I$, $I_r$; $\bz(\bff)$ & indicator variables, their number; monomials, variables of field $r$ in $I$; true point & \Cref{sec:p1-read-keys}\\
$\mathfrak F$, $\hat{\mathfrak F}(I)$ & function on $\{0,1\}^V$; its coefficient at $I$ & \Cref{sec:p1-read-keys}\\
$\mathcal I$, $J=|\mathcal I|$ & dictionary of encrypted monomials, its size & \Cref{def:dictionary}\\
$\kappa_{j,a}$, $\tilde\kappa_{j,a}$; $Y$, $Y_{P,r}$ & coefficients of a read, their lifts; lifted reads & \Cref{sec:p1-read-reads}\\
$\chi_{r,s}$; $\chi_P$, $\Phi_c$; $k$, $l$ & residue and decryption polynomials; carry, winding & \Cref{sec:p1-read-reads,sec:p1-read-decpoly}\\
$\Psi$, $\psi_I$; $E$, $E_h$, $B_0$, $\Gamma'$ & slot polynomial, coefficients; phase errors; levels & \Cref{sec:p1-gates}\\
$(\alpha,\theta,\delta')$; $\tau_r$, $n_r$, $n_*$ & template; noise rate and LPN dimension of the field $r$ & \Cref{def:params}\\
$v$; $\mathsf y$, $\mathsf y'$ & $\lceil\log(\lambda+2)\rceil$; ranges of the CRT primes and small primes & \Cref{def:params}\\
$\mathfrak f$, $\Lambda$, $\Gamma$, $H$, $\Xi$ & decryption circuit and read parameters & \Cref{def:params}\\
$\nu_L$, $\nu$; $\iota$, $M_\iota$, $N_{\iota,h}$ & internal and output lanes; layer, boundary and inner moduli & \Cref{cons:levelled}\\
$\mathbf c$, $\mathrm{dec}_{N,\mathbf c}$; $\mathcal L$ & public numbers, their decoder; circuit of a lane & \Cref{lem:dec-circuit}\\
$C'$; $\hat c_{\iota,i}$, $\bx^{(\iota)}$ & levelization; encrypted key bits, bits of $D_{M_\iota}$ & \Cref{cons:levelled}\\
$\mathcal F_1$, $\mathcal F_2$; $\Delta_{\mathrm{cor}}$ & failures inside one lane; correctness bound & \Cref{lem:one-lane,thm:levelled-correct}\\
$n$, $d$, $\tau$, $\bar\tau$ & $n_r$, $d_r$, $\tau_r$, $(1-1/r)\tau_r$ for a fixed $r$ & \Cref{sec:p1-sec-setup}\\
$\widetilde\bA$, $\bG$; $\mathsf r$, $\mathsf r'$ & samples, basis of a syndrome; dimensions of matrices & \Cref{lem:syndrome}\\
$\mathsf{Syn}$; $\tau_\eta$ & map from LPN samples to a masked exponent; replacement rate of the LPN noise & \Cref{lem:samples-to-mask}\\
$\mathsf{Sim}_\lambda$, $\mathsf{aux}$ & simulator of a hybrid step, its auxiliary output & \Cref{lem:mask-hybrid}\\
$\mathsf{View}_b$, $\mathsf{Hyb}^b_{\mathfrak h}$, $\Delta^b_{\mathfrak h}$ & view; hybrids; differences of their acceptance & \Cref{sec:p1-sec-hybrids}\\
$\sigma$, $\varsigma$, $L_\sigma$; $\mathbf c_i$, $\bar c_b$ & gates of $\Eval$, a gate, $\lceil\log(\sigma+1)\rceil$; bundles (a subscripted $\mathbf c_i$ is a bundle, unlike the list $\mathbf c$ of \Cref{lem:dec-circuit}) & \Cref{cons:closed}\\
$c'$, $c'_i$ & raised operand and its powers & \Cref{cons:closed}\\
$\hat c_i$ & derived encryption of a key bit & \Cref{lem:derived-bits}\\
$\mathsf t$ & number of requests to $\Eval$ & \Cref{lem:multihop}\\
$\mathsf{CYC}_b$, $c^*$ & key-cycle game, challenge & \Cref{asm:cycle}\\
$\Delta_{\mathrm{smp}}$ & cost of the capped samplers & \Cref{lem:cycle-game}\\
\bottomrule
\end{tabular}
\caption{Notation of Part~I. Every letter keeps one meaning within Part~I.}\label{tab:p1-notation}
\end{table}

\subsection{Paillier encryption}\label{sec:p1-paillier}

Fix an integer $t\ge3$. A \emph{modulus} is a product $N=pq$ of two distinct primes $p,q\in[2^{t-1},2^t)$; then $N_*\le N<2^{2t}$, where $N_*=2^{2t-2}$. We use Paillier's scheme \cite[Scheme~1]{paillier99} with the base $1+N$: a plaintext $\mu\in\Z_N$ is encrypted as
\[
\Enc_N(\mu)=\res{(1+N)^{\res{\mu}{N}}\rho^N}{N^2}\qquad\text{for a uniform }\rho\in\Z_{N^2}^*.
\]
By \Cref{lem:paillier}(b) below, every unit $c\in\Z_{N^2}^*$ is congruent to $(1+N)^\mu\rho^N$ for exactly one $\mu\in\Z_N$ and some unit $\rho$; we call $\mu$ the \emph{plaintext} of $c$. The decryption exponents are, for an integer $Q$,
\[
D^{(Q)}_N=\varphi(N)\cdot\res{Q\,\varphi(N)^{-1}}{N},\qquad D_N=D^{(1)}_N ,
\]
so that $D^{(Q)}_N\equiv0\pmod{\varphi(N)}$ and $D^{(Q)}_N\equiv Q\pmod N$. The exponent $D_N$ is the decryption exponent of Damgård and Jurik \cite[Section~3.1]{dj01}, in the form used in \cite[Section~2.2]{osy21}.

\paragraph{Bits as half turns.} We look at a plaintext $\mu$ through its \emph{phase} $\mu/N$, read modulo~$1$. A unit $c$ with plaintext $\mu$ \emph{encrypts the bit $b$ with phase error at most $E$} if $\circdist{\mu/N-b/2}\le E$. The \emph{clean bit encryption} of $b$ is $\Enc_N(\lfloor N/2\rfloor b)$. The \emph{decoded bit} of $c$ is $1$ if $\lceil N/4\rceil\le\mu\le\lfloor3N/4\rfloor$ and $0$ otherwise.

\begin{lemma}[Paillier encryption]\label{lem:paillier}\leanref{lem:paillier}
Let $N=pq$ be a modulus.
\begin{enumerate}[label=(\alph*)]
\item $\gcd(N,\varphi(N))=1$.
\item Every unit $c\in\Z^*_{N^2}$ is congruent modulo $N^2$ to $(1+N)^\mu\rho^N$ for some unit $\rho$ and exactly one $\mu\in\Z_N$.
\item Let $c$ be a unit with plaintext $\mu$. For every integer $D$ divisible by $\varphi(N)$, $c^D\equiv1+N\res{D\mu}{N}\pmod{N^2}$. In particular $c^{D^{(Q)}_N}\equiv1+N\res{Q\mu}{N}\pmod{N^2}$ for every integer $Q$, and $\res{c^{D_N}}{N^2}=1+N\mu$. Moreover $0\le D^{(Q)}_N<N^2<2^{4t}$.
\item Let $c,\hat c$ be units with plaintexts $\mu,\hat\mu$, and let $\psi$ be an integer. Then $c\hat c$ and $c^\psi$ are units with plaintexts $\res{\mu+\hat\mu}{N}$ and $\res{\psi\mu}{N}$, and $c^{\res{\psi}{N}}$ has the same plaintext as $c^\psi$. In particular, $\Enc_N(\mu)$ has plaintext $\res{\mu}{N}$.
\item Every unit with plaintext $\lfloor N/2\rfloor b$, such as the clean bit encryption of $b$, encrypts $b$ with phase error $b/(2N)\le1/(2N_*)$. A unit that encrypts $b$ with phase error less than $1/4$ has decoded bit $b$.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{(a)} Since $N=pq$ and $\varphi(N)=(p-1)(q-1)$, it suffices that $p\nmid q-1$ and $q\nmid p-1$. If $p\mid q-1$, then $q-1$ is a positive multiple of $p$ below $2^t\le2p$, so $q=p+1$. This is impossible, because $p,q\ge2^{t-1}\ge4$ are both odd. The other case is symmetric.

\emph{(b)--(d)} Since $1+N$ has order $N$ and $\gcd(N,\varphi(N))=1$ by (a), (b) is \cite[Lemma~1]{paillier99} for the base $1+N$, stated there for randomizers in $\Z_N^*$ (\cite[Proposition~2.3]{osy21} states the special case of the moduli of its Section~2); this suffices, since $\res{\rho^N}{N^2}$ depends only on $\rho$ modulo $N$ (by the binomial theorem), so a unit $\rho$ modulo $N^2$ may be replaced by its residue modulo $N$. Next, (d) is the homomorphism of \cite[Lemma~2]{paillier99}, under which an $N$-th power such as $c^{\psi-\res{\psi}{N}}$ has plaintext $0$. For (c), $c^D=(1+N)^{\mu D}\rho^{ND}\equiv1+N\res{D\mu}{N}\pmod{N^2}$ when $\varphi(N)\mid D$, since then $\rho^{ND}\equiv1$, as $\varphi(N^2)=N\varphi(N)$ divides $ND$, and $(1+N)^{\mu D}\equiv1+N\mu D$ by the binomial theorem (for $D<0$ together with $(1+N)^{-1}\equiv1-N$) (\cite[Section~2.2]{osy21} makes this calculation in the special case $D=D_N$, for its moduli); the rest of (c) follows from $D^{(Q)}_N\equiv Q$ and $D_N\equiv1\pmod N$, $1+N\mu<N^2$ and $0\le D^{(Q)}_N\le\varphi(N)(N-1)<N^2<2^{4t}$.

\emph{(e)} As $N$ is odd, $\lfloor N/2\rfloor b=(N-1)b/2$, whose phase is $b/2-b/(2N)$. Let $c$ have plaintext $\mu$ and phase error less than $1/4$ for $b$. If $b=1$, then $N/4<\mu<3N/4$, so $\lceil N/4\rceil\le\mu\le\lfloor3N/4\rfloor$. If $b=0$, then $\mu<N/4\le\lceil N/4\rceil$ or $\mu>3N/4\ge\lfloor3N/4\rfloor$. In both cases the decoded bit is $b$.
\end{proof}

\subsection{Parameters}\label{sec:p1-params}

The lemmas of this section and of \Cref{sec:p1-read,sec:p1-gates} hold for every choice of parameters with the properties below. \Cref{def:params} fixes the parameters as functions of $\lambda$, and whenever the parameter tests of \Cref{def:setup-tests} pass, they have these properties (\Cref{lem:admissible}).

\begin{definition}[Admissible parameters]\label{def:transition-params}\leanref{def:transition-params}
The parameters are integers $t$, $K_*$ and $T$; a set $\Pset$ of $K$ primes with product $Q$; a set $\Rset$ of odd primes; and integers $d_r$, $w_r$ and $W_r$ for each $r\in\Rset$. They are \emph{admissible} if
\begin{enumerate}[label=(\alph*)]
\item $t\ge64$;
\item $\Pset$ is not empty, $K<\min\Pset$, $\max\Pset\le K_*<2^{t-1}$, and $Q>2^{4t(4t+\lceil\log(K_*+1)\rceil)}$;
\item $T\ge4t(\max\Pset-2)$, and $\prod_{r\in\Rset}r>T$;
\item $d_r\ge1$, $w_r\ge1$ and $W_r\ge(r-1)/2$ for every $r\in\Rset$.
\end{enumerate}
For each $r\in\Rset$, the \emph{degree bound} of $r$ is $g_r=\min(4W_r,w_r,d_r)$.
\end{definition}

From now on the parameters are admissible. Moduli are as in \Cref{sec:p1-paillier}, for this $t$, so every modulus $N=pq$ satisfies $N_*\le N<2^{2t}$ with $N_*=2^{2t-2}$. Three consequences are used repeatedly. First, $K<\min\Pset\le\max\Pset\le K_*$. Second, every $P\in\Pset$ is smaller than $2^{t-1}\le p,q$; so $P\nmid N$, and $Q$ and every $P\in\Pset$ are invertible modulo $N^2$. Third, $2^{16t^2}<Q<(2^{t-1})^K$, so $K>16t$; in particular $K_*>K\ge4$, and $K<K_*<2^{t-1}<N^2$. Since $r\ge3$, also $W_r\ge1$ and $g_r\ge1$ for every $r\in\Rset$.

\subsection{Representatives and checksums}\label{sec:p1-checksums}

Let $c\in\Z^*_{N^2}$ be a unit and $c_i=\res{c^{2^i}}{N^2}$ for $0\le i<4t$. Decrypting $c$ amounts to knowing the integer $\prod_{i<4t}c_i^{x_i}$ modulo $N^2$, where $x_i$ are the bits of the decryption exponent: a product of public powers selected by the key bits (as in \cite[Section~6.2]{scooby22} and \cite[Section~4.1]{ck24}). We replace each $c_i$ by a representative $R_i\equiv c_i\pmod{N^2}$ that no CRT prime divides (\Cref{lem:rep}). The product $X$ of the selected representatives is then a positive integer below $Q$, and its residue modulo each $P\in\Pset$ is determined by one integer linear form $S_P$ of the key bits, through discrete logarithms modulo $P$ (as in \cite{bch86,mc87,ab00}). We recombine the residues by the Chinese remainder theorem, with an explicit bound on the multiple of $Q$ that the recombination adds (\Cref{lem:crt-identity}).

\begin{lemma}[Integer representatives]\label{lem:rep}\leanref{lem:rep}
Let $N$ be a modulus and let $c_0,\dots,c_{4t-1}$ be units of $\Z^*_{N^2}$, written as integers in $[1,N^2)$. For each $i$, let $\mathsf h_i$ be the least $\mathsf h\in\{0,\dots,K\}$ such that $c_i+\mathsf hN^2$ is not divisible by any $P\in\Pset$, and let $R_i=c_i+\mathsf h_iN^2$.
\begin{enumerate}[label=(\alph*)]
\item Each $\mathsf h_i$ exists, and testing $\mathsf h=0,1,\dots$ in turn finds it with at most $K(K+1)$ divisibility tests.
\item $1\le R_i<(K+1)N^2$ and $R_i\equiv c_i\pmod{N^2}$ for every $i$.
\item For every $\bx\in\{0,1\}^{4t}$, the integer $X=\prod_{i<4t}R_i^{x_i}$ satisfies $0<X<Q$ and $X\equiv\prod_{i<4t}c_i^{x_i}\pmod{N^2}$, and no $P\in\Pset$ divides $X$.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{(a)} Fix $i$ and $P\in\Pset$. Since $P\nmid N$, $N^2$ is invertible modulo $P$, so $c_i+\mathsf hN^2\equiv0\pmod P$ holds for exactly one residue class of $\mathsf h$ modulo $P$. The $K+1$ candidates $0,\dots,K$ are distinct modulo $P$, because $K<\min\Pset\le P$; so $P$ excludes at most one of them. The $K$ primes of $\Pset$ together exclude at most $K$ candidates, and at least one remains. Each candidate is tested against the $K$ primes.

\emph{(b)} The congruence is clear, $R_i\ge c_i\ge1$, and $R_i\le N^2-1+KN^2<(K+1)N^2$.

\emph{(c)} By (b), $1\le X<((K+1)N^2)^{4t}$. Since $K+1\le K_*$ and $N^2<2^{4t}$, we have $(K+1)N^2<(K_*+1)2^{4t}\le2^{4t+\lceil\log(K_*+1)\rceil}$, so $X<2^{4t(4t+\lceil\log(K_*+1)\rceil)}<Q$ by admissibility (also when no factor is selected, as then $X=1$). The congruence follows factor by factor from (b). Each $P\in\Pset$ is prime and divides no $R_i$, so it does not divide $X$.
\end{proof}

\paragraph{Checksums and tables.} For each $P\in\Pset$, fix a generator of the cyclic group $\F_P^*$ (say the least one), and let $\mathrm{dlog}_P$ map an element of $\F_P^*$ to its discrete logarithm to this base, in $\{0,\dots,P-2\}$. For a unit $c\in\Z^*_{N^2}$, let $c_i=\res{c^{2^i}}{N^2}$ for $0\le i<4t$, and let $R_0,\dots,R_{4t-1}$ be their representatives (\Cref{lem:rep}). The \emph{checksum coefficients} of $c$ at $P$ form the integer vector $\bomega_P\in\Z^{4t}$ with
\[
\omega_{P,i}=\mathrm{dlog}_P\big(\res{R_i}{P}\big),
\]
and the \emph{checksum} is $S_P=\bomega_P^\top\bx$. For an integer $s$, let $\hat X_P(s)$ be the element of $\F_P^*$ whose discrete logarithm is $\res{s}{P-1}$. The public \emph{table} is, for $s\in\{0,\dots,T\}$,
\[
\mathrm{tab}_P(s)=\Big[\res{\hat X_P(s)\,(Q/P)^{-1}}{P}\cdot P^{-1}\Big]_{N^2},
\]
where $(Q/P)^{-1}$ is an inverse modulo $P$ and $P^{-1}$ an inverse modulo $N^2$. The coefficients and the table depend on $c$, $N$ and $\Pset$ only, so the evaluator can compute them.

\begin{lemma}[Checksums]\label{lem:checksum}\leanref{lem:checksum}
Let $c\in\Z^*_{N^2}$ be a unit, $P\in\Pset$ and $\bx\in\{0,1\}^{4t}$, and let $X=\prod_{i<4t}R_i^{x_i}$ over the integers, for the representatives $R_i$ of the powers $c_i$. Then $0\le S_P\le T$, $\hat X_P(S_P)\equiv X\pmod P$, and
\[
\mathrm{tab}_P(S_P)=\Big[\res{X(Q/P)^{-1}}{P}\cdot P^{-1}\Big]_{N^2}.
\]
\end{lemma}

\begin{proof}
Every coefficient $\omega_{P,i}$ lies in $\{0,\dots,P-2\}$, so $0\le S_P\le4t(P-2)\le4t(\max\Pset-2)\le T$ by admissibility. No $R_i$ is divisible by $P$ (\Cref{lem:rep}), so $\res{R_i}{P}\in\F_P^*$ is the generator raised to $\omega_{P,i}$. Hence $X$ is congruent modulo $P$ to the generator raised to $\sum_i\omega_{P,i}x_i=S_P$; as the generator has order $P-1$, this is $\hat X_P(S_P)$. The formula for $\mathrm{tab}_P(S_P)$ follows, since $\res{\hat X_P(S_P)(Q/P)^{-1}}{P}$ depends only on $\hat X_P(S_P)$ modulo $P$.
\end{proof}

Compared with a direct use of the powers $c_i$, which a prime of $\Pset$ may divide, the representatives make every selected factor a unit modulo every $P\in\Pset$, so one checksum per prime suffices. The recombination uses the Chinese remainder theorem in the following form, which bounds the multiple of $Q$ that it adds; as in the approximate basis conversion of \cite[Section~3.1]{behz16} (see also \cite[Section~3]{ab00}), we leave this multiple uncorrected.

\begin{lemma}[The Chinese remainder theorem with a bound]\label{lem:crt-identity}\leanref{lem:crt-identity}
Let $\Pset$ be a non-empty set of $K$ distinct primes with product $Q$, and let $X$ be an integer with $0\le X<Q$. Then
\[
\sum_{P\in\Pset}\frac QP\res{X(Q/P)^{-1}}{P}=X+kQ\qquad\text{for an integer }k\text{ with }0\le k<K .
\]
\end{lemma}

\begin{proof}
This is the bound for the fast base conversion of \cite[Section~3.1, eq.~(2)]{behz16}, with $Q$, the primes of $\Pset$ and $K$ in place of the modulus, its prime factors and their number there. Directly: the sum is congruent to $X$ modulo every $P\in\Pset$, hence modulo $Q$, and lies in $[0,KQ)$, as each of its $K$ terms lies in $[0,Q)$; since $0\le X<Q$, it is $X+kQ$ with $0\le k<K$.
\end{proof}

\section{Reading a masked exponent by a low-degree polynomial}\label{sec:p1-read}

This section writes Paillier decryption under a modulus $N$ as a polynomial of low degree in the indicator bits of sparse masks, whose monomials the transition key encrypts under the next modulus $N'$. The target of this read is not yet a bit but a bounded integer lift $\Phi_c(\bz(\bff))=N\mu+k+lN^2$ of the plaintext $\mu$ of a unit $c$, with a small carry $k$ and a bounded winding $l$ (\Cref{lem:bounded-lift}), from which \Cref{sec:p1-gates} computes a gate; and the read uses the bits of $D^{(Q)}_N$ rather than those of $D_N$ because the factor $Q$ that this exponent puts on the plaintext cancels the factor $Q^{-1}$ that the recombination by the Chinese remainder theorem introduces. Every statement holds for every fixed transition key; the only randomness is that of the public coins with which the evaluator lifts residues to integers.

In \Cref{sec:p1-read-keys} we define the indicator variables, the dictionary of monomials that a transition key encrypts (\Cref{def:dictionary}), and transition keys (\Cref{def:transition-key}); only monomials that can be non-zero on a sparse mask are encrypted (\Cref{lem:poly}). \Cref{sec:p1-read-reads} writes every linear form of the masked key bits modulo $r$ as an affine function of the indicator bits (\Cref{lem:masked-read}) and, after a random centred lift, its residue as a polynomial of low degree in them (\Cref{lem:residue-poly}); \Cref{lem:interval-failure} bounds the probability that a lift leaves the interval on which this holds. \Cref{sec:p1-read-decpoly} combines the residues of the checksums of \Cref{sec:p1-checksums} into the decryption polynomial $\Phi_c$, a bounded lift of the plaintext (\Cref{lem:bounded-lift}).

\subsection{Masks, the dictionary and transition keys}\label{sec:p1-read-keys}

\paragraph{Indicator variables.} For $r\in\Rset$, $1\le j\le d_r$ and $a\in\F_r\setminus\{0\}$ there is an \emph{indicator variable} $z_{r,j,a}$, of \emph{field} $r$ and \emph{coordinate} $j$; there are $V=\sum_{r\in\Rset}d_r(r-1)$ of them. For a set $I$ of indicator variables, the monomial $z_I$ is their product, $z_\emptyset=1$, and $I_r$ is the set of variables of field $r$ in $I$. A \emph{mask} is a family $\bff=(\bff_r)_{r\in\Rset}$ of vectors $\bff_r\in\F_r^{d_r}$; it is \emph{admissible} if $\wt(\bff_r)\le w_r$ for every $r\in\Rset$. The \emph{true point} $\bz(\bff)\in\{0,1\}^V$ of a mask has the coordinates $z_{r,j,a}(\bff)=[f_{r,j}=a]$, where $f_{r,j}$ is the $j$-th coordinate of $\bff_r$; we write $z_{r,j,a}(\bff)$ and $z_I(\bff)$ for the values of $z_{r,j,a}$ and $z_I$ at $\bz(\bff)$.

\paragraph{Multilinear polynomials.} The evaluation key encrypts only monomials $z_I$, products of distinct variables, so we work with multilinear polynomials, in which no variable occurs squared. Every function $\mathfrak F$ on $\{0,1\}^V$ is given by exactly one multilinear polynomial, $\mathfrak F=\sum_I\hat{\mathfrak F}(I)\,z_I$ with
\[
\hat{\mathfrak F}(I)=\sum_{I'\subseteq I}(-1)^{|I\setminus I'|}\mathfrak F(\mathbf 1_{I'}),
\]
where $\mathbf 1_{I'}$ is the point with ones exactly on $I'$. (This is Möbius inversion: substituting $\mathfrak F(\mathbf 1_{I'})=\sum_{I''\subseteq I'}\hat{\mathfrak F}(I'')$ and exchanging the sums leaves only the term $I''=I$.) We call $\hat{\mathfrak F}(I)$ the \emph{coefficient} of $\mathfrak F$ at $I$. In particular, if $\mathfrak F$ takes integer values, its multilinear polynomial has integer coefficients. Replacing every positive power of a variable by the variable itself turns a polynomial into the multilinear polynomial of the same function on $\{0,1\}^V$, and does not raise the degree in the variables of any field. All polynomials in the indicator variables below are multilinear, reduced in this way after every product.

\paragraph{The dictionary.} At the true point of an admissible mask, at most one variable of each coordinate is $1$, and at most $w_r$ variables of field $r$ are $1$. So a monomial with two variables of one coordinate, or with more than $w_r$ variables of field $r$, is $0$ at every admissible mask, and the transition key need not encrypt it.

\begin{definition}[Dictionary]\label{def:dictionary}\leanref{def:dictionary}
The \emph{dictionary} $\mathcal I$ is the set of sets $I$ of indicator variables such that, for every $r\in\Rset$, $I_r$ has at most $g_r$ variables and no two variables of $I_r$ have the same coordinate. Its size is $J=|\mathcal I|$. We order $\mathcal I$ by size, and sets of the same size lexicographically, comparing their variables listed in increasing order, where $z_{r,j,a}$ precedes $z_{r',j',a'}$ if $(r,j,a)$ precedes $(r',j',a')$ lexicographically.
\end{definition}

Every subset of a set in $\mathcal I$ is in $\mathcal I$; in particular $\emptyset\in\mathcal I$. Call a set $I$ of indicator variables \emph{vanishing} if $z_I(\bff)=0$ for every admissible mask $\bff$. The next lemma says that a polynomial whose degree in the variables of each field $r$ is at most $4W_r$, such as the polynomial of a NAND gate in \Cref{sec:p1-gates}, agrees at every admissible mask with its terms in the dictionary, and that these terms can be computed from the terms in the dictionary of its factors.

\begin{lemma}[Polynomial representation]\label{lem:poly}\leanref{lem:poly}
\leavevmode
\begin{enumerate}[label=(\alph*)]
\item A set $I$ of indicator variables is vanishing if and only if, for some $r\in\Rset$, two variables of $I_r$ have the same coordinate or $I_r$ has more than $w_r$ variables. Every set that contains a vanishing set is vanishing. A set $I$ with $|I_r|\le4W_r$ for every $r\in\Rset$ is in $\mathcal I$ if and only if it is not vanishing.
\item Let $\mathfrak F$ be a function on $\{0,1\}^V$ with rational values whose multilinear polynomial has degree at most $4W_r$ in the variables of each field $r\in\Rset$. Then for every admissible mask $\bff$,
\[
\mathfrak F(\bz(\bff))=\sum_{I\in\mathcal I}\hat{\mathfrak F}(I)\,z_I(\bff).
\]
\item For functions $\mathfrak F_1,\mathfrak F_2$ on $\{0,1\}^V$ and every set $I$, the coefficient of $\mathfrak F_1\mathfrak F_2$ at $I$ is $\sum\hat{\mathfrak F}_1(I_1)\hat{\mathfrak F}_2(I_2)$ over the pairs of sets with $I_1\cup I_2=I$. If $I$ is not vanishing, neither is any set in this sum.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{(a)} If two variables $z_{r,j,a}$, $z_{r,j,a'}$ with $a\ne a'$ lie in $I$, then $z_I(\bff)=0$, since $f_{r,j}$ cannot equal both $a$ and $a'$. If the variables of $I_r$ have distinct coordinates and there are more than $w_r$ of them, then $z_I(\bff)=1$ forces more than $w_r$ non-zero coordinates of $\bff_r$, which an admissible mask does not have. Conversely, if neither holds for any $r$, let $\bff_r$ have the coordinate $f_{r,j}=a$ for every $z_{r,j,a}\in I_r$ and $0$ elsewhere; this mask is admissible and $z_I(\bff)=1$. The two conditions are inherited by every larger set. Finally, let $|I_r|\le4W_r$ for every $r$. If two variables of some $I_r$ share a coordinate, then $I$ is vanishing and not in $\mathcal I$. Otherwise $|I_r|\le d_r$ for every $r$, so $|I_r|\le g_r=\min(4W_r,w_r,d_r)$ holds exactly when $|I_r|\le w_r$; hence $I\in\mathcal I$ exactly when $I$ is not vanishing.

\emph{(b)} The multilinear polynomial gives $\mathfrak F(\bz(\bff))=\sum_I\hat{\mathfrak F}(I)z_I(\bff)$, over all sets $I$. If $\hat{\mathfrak F}(I)\ne0$, then $|I_r|\le4W_r$ for every $r$, so by (a) either $I\in\mathcal I$ or $I$ is vanishing, and then $z_I(\bff)=0$.

\emph{(c)} On $\{0,1\}^V$, $z_{I_1}z_{I_2}=z_{I_1\cup I_2}$, so $\sum_{I_1,I_2}\hat{\mathfrak F}_1(I_1)\hat{\mathfrak F}_2(I_2)z_{I_1\cup I_2}$ is a multilinear polynomial of $\mathfrak F_1\mathfrak F_2$; by uniqueness its coefficients are those of $\mathfrak F_1\mathfrak F_2$. If $I_1$ or $I_2$ were vanishing, so would be $I_1\cup I_2=I$, by (a).
\end{proof}

Since every subset of a set in $\mathcal I$ is in $\mathcal I$, (c) shows that the coefficients of a product at the sets in $\mathcal I$ depend only on the coefficients of its factors at sets in $\mathcal I$. So a product can be computed with all other terms discarded after every multiplication; by the last sentence of (c), the same holds if only the vanishing sets are discarded. The dictionary is smaller than the set of all monomials of low degree, since each field has its own degree bound and each coordinate contributes at most one variable.

\begin{lemma}[Size of the dictionary]\label{lem:dictionary-count}\leanref{lem:dictionary-count}
\[
J=\prod_{r\in\Rset}\ \sum_{j=0}^{g_r}\binom{d_r}{j}(r-1)^j .
\]
\end{lemma}

\begin{proof}
A set $I\in\mathcal I$ is determined by the sets $I_r$, $r\in\Rset$, which can be chosen independently. For each $r$, a set $I_r$ of $j\le g_r$ variables with distinct coordinates is given by $j$ of the $d_r$ coordinates and a non-zero element of $\F_r$ for each of them, in $\binom{d_r}{j}(r-1)^j$ ways ($g_r\le d_r$).
\end{proof}

\begin{definition}[Transition key]\label{def:transition-key}\leanref{def:transition-key}
Let $N$ and $N'$ be moduli; $N'=N$ is allowed. Let $\bx\in\{0,1\}^{4t}$ be the bits of $D^{(Q)}_N$, that is, $D^{(Q)}_N=\sum_{i<4t}x_i2^i$ (\Cref{lem:paillier}(c)). A \emph{transition key from $N$ to $N'$} with an admissible \emph{mask} $\bff=(\bff_r)_{r\in\Rset}$ consists of
\begin{enumerate}[label=(\roman*)]
\item for each $r\in\Rset$, a matrix $\bA_r\in\F_r^{4t\times d_r}$ and the \emph{masked exponent} $\by_r=\bA_r\bff_r+\bx\in\F_r^{4t}$, with the bits of $\bx$ read in $\F_r$; and
\item for each $I\in\mathcal I$, a unit of $\Z^*_{N'^2}$ whose plaintext is $z_I(\bff)$, the value of $z_I$ at the true point; we write $\Enc_{N'}(z_I)$ for this unit.
\end{enumerate}
Its public part is $N$, $N'$, the pairs $(\bA_r,\by_r)$ and the $J$ units $\Enc_{N'}(z_I)$, in the order of $\mathcal I$. The mask is secret.
\end{definition}

A statement holds \emph{for every fixed transition key} if it holds for all values of $N$, $N'$, the admissible mask $\bff$, the matrices $\bA_r$ and the units $\Enc_{N'}(z_I)$ allowed by \Cref{def:transition-key}. The schemes sample these values: key generation (\Cref{cons:levelled,cons:closed}) draws $\bA_r$ uniformly, draws $\bff_r$ from $\Drep_{\tau_r}^{d_r}$ and replaces it by $\mathbf 0$ if its weight exceeds $w_r$, and encrypts the monomials with fresh coins. No lemma of this section or of \Cref{sec:p1-gates} uses these distributions, the randomizers of the units $\Enc_{N'}(z_I)$, or any relation between $N$ and $N'$. This is why the closed scheme of \Cref{sec:p1-cycle}, which uses one transition key from $N$ to $N$, can cite them unchanged.

\subsection{Reads and their residues}\label{sec:p1-read-reads}

Fix a transition key and $r\in\Rset$. A \emph{read} at $r$ takes a public vector $\bomega\in\F_r^{4t}$ and expresses $\bomega^\top\bx$ through public data and the mask.

\begin{lemma}[The read]\label{lem:masked-read}\leanref{lem:masked-read}
For every matrix $\bA_r\in\F_r^{4t\times d_r}$, all vectors $\bff_r\in\F_r^{d_r}$ and $\bx\in\F_r^{4t}$ with $\by_r=\bA_r\bff_r+\bx$, and every $\bomega\in\F_r^{4t}$,
\[
\bomega^\top\bx=\bomega^\top\by_r-(\bA_r^\top\bomega)^\top\bff_r\qquad\text{in }\F_r .
\]
Moreover, with $\kappa_{j,a}=\res{-a\,(\bA_r^\top\bomega)_j}{r}$ for $1\le j\le d_r$ and $a\in\F_r\setminus\{0\}$,
\[
\bomega^\top\bx\equiv\res{\bomega^\top\by_r}{r}+\sum_{j=1}^{d_r}\sum_{a\ne0}\kappa_{j,a}\,z_{r,j,a}(\bff)\pmod r .
\]
\end{lemma}

\begin{proof}
The first identity holds because $\bomega^\top\by_r=\bomega^\top\bA_r\bff_r+\bomega^\top\bx$ and $(\bA_r^\top\bomega)^\top\bff_r=\bomega^\top\bA_r\bff_r$. For the second, every coordinate satisfies $f_{r,j}=\sum_{a\ne0}a\,z_{r,j,a}(\bff)$ in $\F_r$, since exactly one indicator of a non-zero coordinate is $1$ and none of a zero coordinate. Hence $-(\bA_r^\top\bomega)^\top\bff_r=\sum_j\sum_{a\ne0}\big(-a(\bA_r^\top\bomega)_j\big)z_{r,j,a}(\bff)$ in $\F_r$.
\end{proof}

The identity uses no property of $\bff_r$; it holds for a mask that key generation replaced by $\mathbf 0$ as well. (It is the algebra of a masked input in \cite[Protocol~3]{cky25} and \cite[Section~4.4.2]{bcgiks19}, where the monomials of the mask are secret-shared over one field instead of encrypted.)

\paragraph{Lifted reads.} \Cref{lem:masked-read} gives $\bomega^\top\bx$ as a residue modulo $r$ of a sum with at most $\wt(\bff_r)\le w_r$ non-zero terms. To turn it into an integer that is small with high probability, we lift each coefficient to an integer of mean zero, and the constant to its centred residue: for an integer $\mathfrak u$, $\res{\mathfrak u}{r}^{\mathrm{cen}}$ is the integer congruent to $\mathfrak u$ modulo $r$ in $\{-(r-1)/2,\dots,(r-1)/2\}$. The \emph{lifted read} of $\bomega$ at $r$ draws, for every $j\le d_r$ and $a\ne0$, a uniform element of $\{0,\dots,r-1\}$ with fresh coins, and sets $\tilde\kappa_{j,a}=\kappa_{j,a}-r$ if that element is less than $\kappa_{j,a}$, and $\tilde\kappa_{j,a}=\kappa_{j,a}$ otherwise. So $\tilde\kappa_{j,a}$ equals $\kappa_{j,a}-r$ with probability $\kappa_{j,a}/r$, and $|\tilde\kappa_{j,a}|\le r-1$, since $\kappa_{j,a}=0$ gives $\tilde\kappa_{j,a}=0$. It returns the integer affine form
\[
Y=\res{\bomega^\top\by_r}{r}^{\mathrm{cen}}+\sum_{j=1}^{d_r}\sum_{a\ne0}\tilde\kappa_{j,a}\,z_{r,j,a}
\]
in the indicator variables of $r$. Its \emph{interval event} is $|Y(\bz(\bff))|\le W_r$. The vector $\bomega$, the coefficients $\kappa_{j,a}$ and the coins are public, and the evaluator chooses the coins. (Centring the constant as well as the coefficients lowers the half-width $W_r$ that the reads need.)

\paragraph{Residue polynomials.} On an interval of $2W_r+1$ consecutive integers, the predicate $[Y\equiv s\pmod r]$ agrees with a polynomial in $Y$ of degree at most $2W_r$, which Newton's interpolation formula gives with integer coefficients in the basis of binomial coefficients. For $s\in\{0,\dots,r-1\}$ let
\[
\chi_{r,s}(Y)=\sum_{i=0}^{2W_r}\bigg(\sum_{i'=0}^{i}(-1)^{i-i'}\binom{i}{i'}\big[i'-W_r\equiv s\ (\mathrm{mod}\ r)\big]\bigg)\binom{Y+W_r}{i}.
\]
For a lifted read $Y$, we write $\chi_{r,s}(Y)$ also for the multilinear polynomial in the indicator variables of $r$ that agrees with $\chi_{r,s}(Y(\bz))$ at every $\bz\in\{0,1\}^V$.

\begin{lemma}[Lifted reads and residue polynomials]\label{lem:residue-poly}\leanref{lem:residue-poly}
Fix a transition key, $r\in\Rset$, $\bomega\in\F_r^{4t}$ and $s\in\{0,\dots,r-1\}$, and let $Y$ be the lifted read of $\bomega$ at $r$.
\begin{enumerate}[label=(\alph*)]
\item Every $\tilde\kappa_{j,a}$ lies in $\{\kappa_{j,a}-r,\kappa_{j,a}\}$, is congruent to $\kappa_{j,a}$ modulo $r$, and has mean $0$. For every choice of the coins, $Y(\bz(\bff))\equiv\bomega^\top\bx\pmod r$.
\item For every choice of the coins, the multilinear polynomial $\chi_{r,s}(Y)$ has integer coefficients, involves only variables of field $r$ and has degree at most $2W_r$, and at every $\bz\in\{0,1\}^V$ with $|Y(\bz)|\le W_r$ its value is $[Y(\bz)\equiv s\pmod r]$.
\item On the interval event, the value of $\chi_{r,s}(Y)$ at the true point is $[\bomega^\top\bx\equiv s\pmod r]$.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{(a)} The range and the residue hold by definition, and the mean is $(\kappa-r)\cdot\kappa/r+\kappa\cdot(1-\kappa/r)=0$ for $\kappa=\kappa_{j,a}$. Since $\tilde\kappa_{j,a}\equiv\kappa_{j,a}$ and $\res{\bomega^\top\by_r}{r}^{\mathrm{cen}}\equiv\res{\bomega^\top\by_r}{r}\pmod r$, the congruence for $Y(\bz(\bff))$ is the second statement of \Cref{lem:masked-read}.

\emph{(b)} We first claim that $\chi_{r,s}$ maps every integer $\mathfrak v$ to an integer, as its coefficients and $\binom{\mathfrak v+W_r}{i}$ are integers, and that $\chi_{r,s}(\mathfrak v)=[\mathfrak v\equiv s\pmod r]$ when $|\mathfrak v|\le W_r$, by Newton's forward-difference formula: the inner sum is the $i$-th forward difference at $0$ of $\mathfrak u\mapsto[\mathfrak u-W_r\equiv s\pmod r]$.

Now $\chi_{r,s}(Y(\bz))$ is a polynomial of degree at most $2W_r$ in the variables of field $r$, and in no others, because $\chi_{r,s}$ has degree at most $2W_r$ and $Y$ is affine in these variables; so its multilinear polynomial has the same property. At every Boolean point its value is $\chi_{r,s}$ of the integer $Y(\bz)$, an integer, so by Möbius inversion its coefficients are integers. The value on the interval is the claim above with $\mathfrak v=Y(\bz)$.

\emph{(c)} On the interval event, (b) at $\bz=\bz(\bff)$ gives $[Y(\bz(\bff))\equiv s\pmod r]$, which is $[\bomega^\top\bx\equiv s\pmod r]$ by (a).
\end{proof}

The coefficients of $\chi_{r,s}(Y)$ can be computed by Möbius inversion: the coefficient at a set $I$ needs the $2^{|I|}$ values of $\chi_{r,s}$ at $Y(\mathbf 1_{I'})$ for $I'\subseteq I$. By \Cref{lem:poly}(c), the slots of \Cref{sec:p1-gates} need the coefficients at sets in $\mathcal I$ only; every subset of such a set is in $\mathcal I$, so $2^{|I|}\le J$, and all these coefficients take at most $J^2$ evaluations. The values are taken at integers $\mathfrak v$ with $|\mathfrak v|\le(r-1)(1+d_r(r-1))$, since every $|\tilde\kappa_{j,a}|\le r-1$, and $|\chi_{r,s}(\mathfrak v)|\le(2W_r+1)\,2^{2W_r}(|\mathfrak v|+3W_r)^{2W_r}$, since the inner sums are at most $2^{2W_r}$ in absolute value. So every coefficient has bit length polynomial in $W_r$, $r$ and $d_r$.

\paragraph{Interval failures.} \Cref{lem:residue-poly}(c) needs the interval event. The next lemma bounds the probability that a read fails, over its own coins only and conditional on everything computed before it, and then over a whole computation. Only the weight of the mask enters: at the true point, a lifted read is the centred constant plus a sum of at most $w_r$ independent centred terms.

\begin{lemma}[Interval failures]\label{lem:interval-failure}\leanref{lem:interval-failure}
Fix a transition key and $r\in\Rset$. Consider a lifted read at $r$ whose vector $\bomega$ may depend on everything computed before the read, and whose coins are fresh: uniform, and independent of $\bomega$ and of everything computed before the read. Then, conditional on everything computed before the read,
\[
\Pr\big[|Y(\bz(\bff))|>W_r\big]\le2\exp\Big(-\frac{2(W_r-(r-1)/2)^2}{w_rr^2}\Big).
\]
Consequently, for a computation that makes lifted reads at one or more fixed transition keys, every read with fresh coins, the probability that some read violates its interval event is at most $\max_{r\in\Rset}2\exp(-2(W_r-(r-1)/2)^2/(w_rr^2))$ times the largest number of lifted reads the computation can make.
\end{lemma}

\begin{proof}
Condition on everything computed before the read; then $\bomega$ and the coefficients $\kappa_{j,a}$ are fixed, and the coins are uniform. At the true point the only indicators equal to $1$ are $z_{r,j,f_{r,j}}$ with $f_{r,j}\ne0$, so
\[
Y(\bz(\bff))=\res{\bomega^\top\by_r}{r}^{\mathrm{cen}}+\sum_{j:\,f_{r,j}\ne0}\tilde\kappa_{j,f_{r,j}} .
\]
The sum has at most $\wt(\bff_r)\le w_r$ terms, which are independent (they use the coins of distinct pairs $(j,a)$), have mean $0$ and take values in intervals of length $r$ (\Cref{lem:residue-poly}(a)). Since $|\res{\bomega^\top\by_r}{r}^{\mathrm{cen}}|\le(r-1)/2$, the event $|Y(\bz(\bff))|>W_r$ forces the sum to have absolute value greater than $W_r-(r-1)/2$. If the sum has no terms, the event is impossible, as $W_r\ge(r-1)/2$; if $W_r=(r-1)/2$, the bound is at least $2$. Otherwise \Cref{lem:hoeffding} with $\mathfrak d=W_r-(r-1)/2$, $\mathsf L=r$ and at most $w_r$ terms bounds the probability by $2\exp(-2(W_r-(r-1)/2)^2/(w_rr^2))$.

The second statement follows by a union bound over the reads, taken in the order in which the computation makes them, each bounded by the first statement conditional on everything computed before it.
\end{proof}

The lifts above use exact uniform coins. The algorithms of \Cref{sec:p1-levelled,sec:p1-cycle} draw them with capped samplers, which agree with exact coins except with a small probability (\Cref{lem:samplers}); the analyses there add this probability.

\subsection{The decryption polynomial}\label{sec:p1-read-decpoly}

We now combine the residue polynomials of the checksums into one polynomial. For each $P\in\Pset$, the residues of the checksum $S_P$ (\Cref{sec:p1-checksums}) modulo the primes $r\in\Rset$ determine $S_P$, because $0\le S_P\le T<\prod_rr$; so a sum over all candidate checksums $s$, each weighted by a product of residue polynomials, selects $\mathrm{tab}_P(S_P)$.

Four objects appear in this subsection, and only one of them is approximate. The plaintext $\mu$ of $c$ is an element of $\Z_N$. The residues are exact: at the true point a lifted read $Y_{P,r}$ is congruent to $S_P$ modulo $r$ for every choice of coins, on its interval event the residue polynomials give the indicators $[S_P\equiv s\pmod r]$ exactly (\Cref{lem:residue-poly}), and $S_P$ determines the residue of $X$ modulo $P$ (\Cref{lem:checksum}). The coefficients of $\Phi_c$ are integers, neither reduced nor rounded (\Cref{lem:bounded-lift}(a)); the evaluator computes those at the sets of the dictionary, which give the value of $\Phi_c$ at every admissible mask (\Cref{lem:poly}(b)), and rounding enters only in the slots of \Cref{sec:p1-gates}, which turn the coefficients $\psi_I$ of a polynomial in decryption polynomials into exponents $\round{N'\psi_I}$ modulo $N'$. The approximate object is the bounded lift $\Phi_c(\bz(\bff))$. The recombination of the residues modulo the primes $P\in\Pset$ is exact modulo $Q$, but as an integer it is $X+kQ$ for an unknown $k$ with $0\le k<K$ (\Cref{lem:crt-identity}), and multiplying by $Q^{-1}$ modulo $N^2$ turns this multiple into the carry $k$. So, if every read satisfies its interval event, $\Phi_c(\bz(\bff))$ is $N\mu+k$ modulo $N^2$, and $\Phi_c(\bz(\bff))/N^2$ is the phase $\mu/N$ plus $k/N^2$, modulo $1$. It is not reduced modulo $N^2$: its winding $l$ is bounded but unknown.

\begin{definition}[Decryption polynomial]\label{def:decryption-poly}\leanref{def:decryption-poly}
Fix a transition key from $N$ and a unit $c\in\Z^*_{N^2}$. For each $P\in\Pset$ and $r\in\Rset$, let $Y_{P,r}$ be the lifted read at $r$ of the reduction of the checksum coefficients $\bomega_P$ of $c$ modulo $r$; the $K|\Rset|$ lifted reads use independent fresh coins. Let
\[
\chi_P=\sum_{s=0}^{T}\mathrm{tab}_P(s)\prod_{r\in\Rset}\chi_{r,\res{s}{r}}(Y_{P,r})\qquad\text{and}\qquad\Phi_c=\sum_{P\in\Pset}\chi_P-\res{Q^{-1}}{N^2},
\]
as multilinear polynomials in the indicator variables. We call $\Phi_c$ the \emph{decryption polynomial} of $c$. It depends on $c$, on the public part of the transition key and on the coins of the reads.
\end{definition}

\begin{lemma}[Decryption as a bounded lift]\label{lem:bounded-lift}\leanref{lem:bounded-lift}
Fix a transition key from $N$, a unit $c\in\Z^*_{N^2}$ with plaintext $\mu$, and the coins of $\Phi_c$.
\begin{enumerate}[label=(\alph*)]
\item $\Phi_c$ has integer coefficients and, for every $r\in\Rset$, degree at most $2W_r$ in the variables of field $r$.
\item If every read $Y_{P,r}$ satisfies its interval event, then
\[
\Phi_c(\bz(\bff))=N\mu+k+lN^2\qquad\text{for integers }k,l\text{ with }0\le k<K\text{ and }|l|\le K+2 .
\]
\end{enumerate}
\end{lemma}

We call an integer of this form a \emph{bounded lift} of $\mu$: modulo $N^2$ it is $N\mu$ plus a small \emph{carry} $k$, and its \emph{winding} $l$ is bounded.

\begin{proof}
\emph{(a)} For each $r$, $\chi_{r,s}(Y_{P,r})$ has integer coefficients and degree at most $2W_r$, and involves only variables of field $r$ (\Cref{lem:residue-poly}(b)). Factors for distinct $r$ involve disjoint sets of variables, so their product is multilinear, with integer coefficients and degree at most $2W_r$ in the variables of each field $r$. The table values and $\res{Q^{-1}}{N^2}$ are integers, and sums do not raise the degree in any field.

\emph{(b)} We evaluate at the true point. Let $\bx$ be the bits of $D^{(Q)}_N$ and $X=\prod_iR_i^{x_i}$, for the representatives $R_i$ of the powers $c_i=\res{c^{2^i}}{N^2}$ (\Cref{lem:rep}). The reduction of $\bomega_P$ modulo $r$ has inner product $S_P\bmod r$ with $\bx$, so by \Cref{lem:residue-poly}(c) the factor of $r$ in the term of $s$ takes the value $[S_P\equiv s\pmod r]$. The product over $r$ is therefore $[S_P\equiv s\pmod{\prod_rr}]$, which is $[S_P=s]$, because $0\le s,S_P\le T<\prod_rr$ (\Cref{lem:checksum}, admissibility). So $\chi_P$ takes the value $\mathrm{tab}_P(S_P)=[\res{X(Q/P)^{-1}}{P}P^{-1}]_{N^2}$ (\Cref{lem:checksum}).

We claim that $\Phi_c(\bz(\bff))\equiv N\mu+k\pmod{N^2}$ with $0\le k<K$. By \Cref{lem:rep}(c), $0<X<Q$, so \Cref{lem:crt-identity} gives $\sum_P(Q/P)\res{X(Q/P)^{-1}}{P}=X+kQ$ with $0\le k<K$. Multiplying by $Q^{-1}$ modulo $N^2$, and using $Q^{-1}(Q/P)\equiv P^{-1}$,
\[
\sum_P\chi_P(\bz(\bff))\equiv Q^{-1}(X+kQ)=Q^{-1}X+k\pmod{N^2}.
\]
By \Cref{lem:rep}(c) and $c_i\equiv c^{2^i}$, we have $X\equiv\prod_ic_i^{x_i}\equiv c^{D^{(Q)}_N}\equiv1+N\res{Q\mu}{N}\pmod{N^2}$ by \Cref{lem:paillier}(c). As $Q^{-1}\res{Q\mu}{N}\equiv\mu\pmod N$ and $N$ times an integer is determined modulo $N^2$ by that integer modulo $N$, we get $Q^{-1}X\equiv Q^{-1}+N\mu\pmod{N^2}$. Subtracting $\res{Q^{-1}}{N^2}$ proves the claim.

It remains to bound $l=(\Phi_c(\bz(\bff))-N\mu-k)/N^2$. The value $\Phi_c(\bz(\bff))$ is a sum of $K$ residues modulo $N^2$ minus one such residue, so it lies in $[-(N^2-1),K(N^2-1)]$, while $0\le N\mu+k\le N(N-1)+K-1$. Hence $lN^2<KN^2$, and $lN^2\ge-2N^2+N+2-K>-3N^2$ because $K<N^2$. So $-2\le l\le K-1$, and in particular $|l|\le K+2$.
\end{proof}

The exponent is $D^{(Q)}_N$ rather than $D_N$ because it multiplies the plaintext by $Q$, which cancels the factor $Q^{-1}$ that the scaled recombination introduces; the unknown multiple $kQ$ then becomes the small carry $k$.

\section{Gates and the error recurrence}\label{sec:p1-gates}

This section turns the decryption polynomial of \Cref{sec:p1-read} into a NAND gate. Because a bit is encrypted as a half turn of the phase, the product $2\Phi_{c_1}\Phi_{c_2}/N^4$ has the phase of $b_1b_2/2$ up to a small error: the terms of the unknown windings that contain no error are integers (\Cref{sec:overview}; the identity is Brakerski's \cite[Section~1.2]{bra12}), and the mixed terms of windings and errors are part of the small error, which \Cref{lem:one-slot} bounds. The evaluator never applies this gate to the operands of a gate of the evaluated circuit: for each such gate, it runs the exact Boolean decryption circuit of the previous key through these approximate gates, one slot per gate of that circuit, which restarts the phase error (\Cref{sec:p1-levelled}).

In \Cref{sec:p1-gates-slot} we define the slot, which moves one gate from $N$ to $N'$ through one transition key (\Cref{def:slot}), and bound the phase error of its output (\Cref{lem:one-slot}). \Cref{sec:p1-gates-recurrence} then runs a circuit slot by slot along a chain of transition keys and shows that the phase error stays below $1/32$ for $\Gamma'$ levels when the moduli are long enough (\Cref{lem:recurrence}). Throughout, the parameters are admissible (\Cref{def:transition-params}), and every statement holds for every fixed transition key.

\subsection{Slots}\label{sec:p1-gates-slot}

\begin{definition}[Slot]\label{def:slot}\leanref{def:slot}
Fix a transition key from $N$ to $N'$. A \emph{slot} computes a unit of $\Z^*_{N'^2}$ through a rational polynomial $\Psi$ in the indicator variables, in one of three ways:
\begin{itemize}
\item a \emph{NAND slot} on units $c_1,c_2\in\Z^*_{N^2}$, which may be equal, draws $\Phi_{c_1}$ and $\Phi_{c_2}$ with independent fresh coins and takes $\Psi=\frac12-2\Phi_{c_1}\Phi_{c_2}/N^4$;
\item an \emph{identity slot} on a unit $c\in\Z^*_{N^2}$ takes $\Psi=\Phi_c/N^2$;
\item a \emph{constant slot} for a bit $b$ takes $\Psi=b/2$.
\end{itemize}
For $I\in\mathcal I$, let $\psi_I=\hat\Psi(I)$ be the coefficient of the multilinear polynomial of $\Psi$ at $I$. The slot outputs
\[
c'=\Big[\prod_{I\in\mathcal I}\Enc_{N'}(z_I)^{\res{\round{N'\psi_I}}{N'}}\Big]_{N'^2}.
\]
A \emph{circuit with $\Gamma'$ levels} has wires at levels $0,\dots,\Gamma'$: the wires at level $0$ are its inputs, and each wire at level $h+1$ is the NAND of two wires at level $h$, the identity of one wire at level $h$, or a constant bit; its output wire is the only wire at level $\Gamma'$. To run it \emph{slot by slot} along transition keys from $N_h$ to $N_{h+1}$ for $0\le h<\Gamma'$ (the moduli $N_h$ need not be distinct), given units of $\Z^*_{N_0^2}$ for its inputs, compute every wire at level $h+1$ by the slot of its gate with the transition key from $N_h$ to $N_{h+1}$, with fresh coins for every slot.
\end{definition}

The multilinear polynomial of $\Psi$ has degree at most $4W_r$ in the variables of each field $r$: by \Cref{lem:bounded-lift}(a) each decryption polynomial has degree at most $2W_r$ there, and by \Cref{lem:poly}(c) the coefficient of a product at $I$ is non-zero only if $I=I_1\cup I_2$ for sets $I_1,I_2$ at which the factors have non-zero coefficients. So, by \Cref{lem:poly}(b), $\sum_{I\in\mathcal I}\psi_Iz_I$ agrees with $\Psi$ at the true point of every admissible mask, and the slot needs only the monomials that the transition key encrypts. By \Cref{lem:poly}(c), the coefficients $\psi_I$ can be computed with every term outside $\mathcal I$ discarded after each product. Reducing the exponents modulo $N'$ keeps them below $N'$ and, by \Cref{lem:paillier}(d), does not change the plaintext of the output.

\begin{lemma}[One slot]\label{lem:one-slot}\leanref{lem:one-slot}
Fix a transition key from $N$ to $N'$ and a slot, with output $c'$.
\begin{enumerate}[label=(\alph*)]
\item For every choice of coins, $c'$ is a unit of $\Z^*_{N'^2}$, and its plaintext $\mu'$ satisfies
\[
\circdist{\mu'/N'-\Psi(\bz(\bff))}\le J/(2N_*).
\]
\item Let the operands encrypt bits $b_1$ (and $b_2$) with phase error at most $E\le1/8$, and suppose every lifted read of the slot satisfies its interval event. Then the output of a NAND slot encrypts $\NAND(b_1,b_2)$ with phase error at most
\[
4(K+4)\Big(E+\frac K{N_*^2}\Big)+2\Big(E+\frac K{N_*^2}\Big)^2+\frac J{2N_*},
\]
and the output of an identity slot encrypts $b_1$ with phase error at most $E+K/N_*^2+J/(2N_*)$.
\item The output of a constant slot for $b$ has plaintext $\lfloor N'/2\rfloor b$, so it encrypts $b$ with phase error at most $1/(2N_*)$.
\end{enumerate}
\end{lemma}

The operands may be any units, for instance outputs of earlier slots, and a NAND slot may take the same unit twice.

\begin{proof}
\emph{(a)} By \Cref{def:transition-key}(ii) and \Cref{lem:paillier}(d), $c'$ is a unit, and its plaintext is
\[
\mu'=\Big[\sum_{I\in\mathcal I}\round{N'\psi_I}z_I(\bff)\Big]_{N'}.
\]
The mask $\bff$ of the transition key is admissible, so $\sum_{I\in\mathcal I}\psi_Iz_I(\bff)=\Psi(\bz(\bff))$ by \Cref{lem:poly}(b) and the degree bound above. Dividing by $N'$,
\[
\frac{\mu'}{N'}\equiv\Psi(\bz(\bff))+\sum_{I\in\mathcal I}\Big(\frac{\round{N'\psi_I}}{N'}-\psi_I\Big)z_I(\bff)\pmod 1 .
\]
The last sum has at most $J$ non-zero terms, each of absolute value at most $1/(2N')\le1/(2N_*)$.

\emph{(b)} Let $c$ be an operand, with plaintext $\mu$ and bit $b$, and write $E'=E+K/N_*^2$. We claim that
\[
\Phi_c(\bz(\bff))/N^2=\mathsf M+b/2+\mathsf e\qquad\text{with an integer }\mathsf M,\ |\mathsf M|\le K+3,\ \text{and}\ |\mathsf e|\le E'.
\]
Since $\mu/N\in[0,1)$ and $\circdist{\mu/N-b/2}\le E\le1/8$, there is $\mathsf M'\in\{0,1\}$ with $|\mu/N-b/2-\mathsf M'|\le E$ ($\mathsf M'=1$ only if $b=0$ and $\mu/N\ge7/8$). By \Cref{lem:bounded-lift}(b), $\Phi_c(\bz(\bff))/N^2=l+\mu/N+k/N^2$ with $0\le k<K$ and $|l|\le K+2$. Take $\mathsf M=l+\mathsf M'$ and $\mathsf e=\mu/N-b/2-\mathsf M'+k/N^2$; then $|\mathsf M|\le K+3$ and $|\mathsf e|\le E+K/N^2\le E'$.

For a NAND slot, write the claim for both operands, with $\mathsf M_1,\mathsf e_1$ and $\mathsf M_2,\mathsf e_2$. Then
\[
2\frac{\Phi_{c_1}\Phi_{c_2}}{N^4}(\bz(\bff))=\underbrace{2\mathsf M_1\mathsf M_2+\mathsf M_1b_2+\mathsf M_2b_1}_{\in\Z}+\frac{b_1b_2}2+2\Big(\mathsf M_1+\frac{b_1}2\Big)\mathsf e_2+2\Big(\mathsf M_2+\frac{b_2}2\Big)\mathsf e_1+2\mathsf e_1\mathsf e_2 .
\]
The last three terms have absolute value at most $4(K+\tfrac72)E'+2E'^2\le4(K+4)E'+2E'^2$, as $|\mathsf M_1+b_1/2|$ and $|\mathsf M_2+b_2/2|$ are at most $K+\tfrac72$. Hence $\Psi(\bz(\bff))=\frac12-2\Phi_{c_1}\Phi_{c_2}/N^4$ is within this bound of $(1-b_1b_2)/2=\NAND(b_1,b_2)/2$ modulo~$1$, and (a) adds $J/(2N_*)$. For an identity slot, $\Psi(\bz(\bff))=\mathsf M+b_1/2+\mathsf e\equiv b_1/2+\mathsf e\pmod1$, and (a) adds $J/(2N_*)$.

\emph{(c)} Here $\Psi=\frac b2z_\emptyset$, so $\psi_\emptyset=b/2$ and $\psi_I=0$ for every other $I\in\mathcal I$; and $\round{N'b/2}=\lfloor N'/2\rfloor b$ because $N'$ is odd and ties are rounded down. The unit $\Enc_{N'}(z_\emptyset)$ has plaintext $1$, so $c'$ has plaintext $\lfloor N'/2\rfloor b$, and \Cref{lem:paillier}(e) gives the phase error $b/(2N')\le1/(2N_*)$.
\end{proof}

So the gate needs no information about the windings.

\subsection{The error recurrence}\label{sec:p1-gates-recurrence}

A NAND slot multiplies the phase error by about $4K$ and adds about $J/N_*$. The next lemma follows this along $\Gamma'$ levels. The levelled scheme (\Cref{sec:p1-levelled}) and the closed scheme (\Cref{sec:p1-cycle}) both start every circuit they run slot by slot from units with phase error at most $1/(2N_*)$, so the bound restarts with each such circuit. Let
\[
B_0=16(K_*+4)\qquad\text{and}\qquad E_h=(B_0+1)^{h+1}\,\frac{J+K_*^2+2}{N_*}\quad\text{for }h\ge0 .
\]
For the number of levels $\Gamma$ of \Cref{def:params}, the condition $E_\Gamma\le1/32$ is equivalent to
\[
(\Gamma+1)\log(B_0+1)+\log(J+K_*^2+2)+5\le2t-2 ,
\]
because $\log N_*=2t-2$; test (9) of \Cref{def:setup-tests}, with its ceilings and $+6$, implies it.

\begin{lemma}[Error recurrence]\label{lem:recurrence}\leanref{lem:recurrence}
Let $\Gamma'\ge0$ be an integer with $E_{\Gamma'}\le1/32$. Run a circuit with $\Gamma'$ levels slot by slot along transition keys from $N_h$ to $N_{h+1}$ ($0\le h<\Gamma'$), on input units under $N_0$ that encrypt the input bits with phase error at most $1/(2N_*)$. Suppose every lifted read of the run satisfies its interval event. Then for every $h\le\Gamma'$, every wire at level $h$ is a unit of $\Z^*_{N_h^2}$ that encrypts its value in the circuit with phase error at most $E_h\le1/32$; in particular, its decoded bit is that value.
\end{lemma}

By \Cref{lem:paillier}(e), the input units may be clean bit encryptions, or any units whose plaintexts are $\lfloor N_0/2\rfloor$ times the input bits, such as those that the closed scheme derives (\Cref{sec:p1-cycle}).

\begin{proof}
By \Cref{lem:one-slot}(a), every wire at level $h\ge1$ is a unit of $\Z^*_{N_h^2}$. We prove the error bound by induction on $h$, and write $E_{-1}=(J+K_*^2+2)/N_*$, so that $E_h=(B_0+1)^{h+1}E_{-1}$. At level $0$ the error is at most $1/(2N_*)\le E_{-1}\le E_0$.

Suppose every wire at level $h<\Gamma'$ has phase error at most $E_h$, and note $E_h\le E_{\Gamma'}\le1/32$. We claim that every wire at level $h+1$ has phase error at most $B_0E_h+E_{-1}$. Let $E'=E_h+K/N_*^2$. Since $K<2^{t-1}$ and $N_*^2=2^{4t-4}$, we have $K/N_*^2<1/8$ and so $E'<1/32+1/8<1/4$, which gives $2E'^2\le E'/2$. Since $E_h\le1/8$, \Cref{lem:one-slot}(b) applies to a NAND slot:
\begin{align*}
4(K+4)E'+2E'^2+\frac J{2N_*}
&\le\big(4(K+4)+\tfrac12\big)E'+\frac J{2N_*} &&(2E'^2\le E'/2)\\
&\le B_0E_h+\frac{B_0K_*}{N_*^2}+\frac J{2N_*} &&(K\le K_*,\ 4(K+4)+\tfrac12\le B_0)\\
&\le B_0E_h+\frac{K_*^2}{N_*}+\frac J{2N_*}\le B_0E_h+E_{-1} . &&(B_0\le32K_*,\ N_*\ge32)
\end{align*}
In the third line, $B_0=16(K_*+4)\le32K_*$ because $K_*\ge4$, so $B_0K_*/N_*^2\le32K_*^2/N_*^2\le K_*^2/N_*$, because $N_*=2^{2t-2}\ge32$. An identity slot gives at most $E_h+K/N_*^2+J/(2N_*)\le B_0E_h+E_{-1}$, and a constant slot at most $1/(2N_*)\le E_{-1}$ (\Cref{lem:one-slot}(c)). This proves the claim. Hence the error at level $h+1$ is at most $B_0(B_0+1)^{h+1}E_{-1}+E_{-1}\le(B_0+1)^{h+2}E_{-1}=E_{h+1}$, which completes the induction. The decoded bit is the value by \Cref{lem:paillier}(e), since $E_h\le1/32<1/4$.
\end{proof}

The recurrence does not need the error to shrink at a NAND slot; it only needs $N_*$ to absorb $\Gamma'$ factors $B_0+1$ and the $J$ rounding terms. The lemma is deterministic given the interval events; \Cref{lem:interval-failure} bounds their probability.

\section{The levelled scheme}\label{sec:p1-levelled}

This section assembles the levelled scheme and proves that it is correct, compact and efficient (\Cref{thm:levelled-correct}); \Cref{sec:p1-security} proves that it is secure. The slot polynomials of \Cref{sec:p1-gates} are not applied to the operands directly: to compute a gate, the evaluator runs through $\Gamma$ transition keys a Boolean circuit that decrypts the operands exactly and applies the gate, so the phase error restarts at every layer, as in Gentry's bootstrapping \cite[Theorem~4.2.1]{gentry09thesis}; majorities over lanes absorb the reads that leave their intervals, as the boosters of Bogdanov and Lee \cite[Definition~5.3]{bl11} do. Two decryption exponents appear: the transition keys mask the bits of $D^{(Q)}_N$, which the reads of \Cref{sec:p1-read} need, while the decryption circuit takes as its inputs encryptions of the bits of the ordinary exponent $D_{M_\iota}$ of a boundary modulus (\Cref{lem:dec-circuit}), which the evaluation key publishes once per layer (the closed scheme of \Cref{sec:p1-cycle} uses the bits of $D^{(Q)}_N$ for both).

In \Cref{sec:p1-levelled-params} we fix the parameters and the parameter tests, and show for which exponents they exist (\Cref{lem:window}) and that the tests fail for only finitely many $\lambda$ (\Cref{lem:param-asymptotics}). \Cref{sec:p1-levelled-scheme} gives the Boolean decryption circuit (\Cref{lem:dec-circuit}) and the scheme (\Cref{cons:levelled}). \Cref{sec:p1-levelled-correct} proves correctness for one lane (\Cref{lem:one-lane}), for a whole evaluation (\Cref{lem:lanes}) and over key generation (\Cref{thm:levelled-correct}), and counts the running time (\Cref{lem:efficiency}).

\subsection{Parameters and parameter tests}\label{sec:p1-levelled-params}

All sizes are functions of $\lambda$, through the integer $v=\lceil\log(\lambda+2)\rceil$, and of three exponents: $\theta$ sets the length of the Paillier primes, $\alpha$ the dimension of LPN, and $\delta'$ the replacement rate of the masks. \Cref{tab:p1-requirements} says what each requirement on the template and the parameters is for.

\begin{table}[htp]
\centering
\small
\begin{tabular}{@{}p{0.16\textwidth}p{0.33\textwidth}p{0.45\textwidth}@{}}
\toprule
Requirement & Parameters & Purpose\\
\midrule
Dictionary size & $\alpha(1-\delta')<2$; degree bound $g_r$; test~(7) & the read of a mask of weight at most $w_r$ has degree $O(\sqrt{w_r}(\log\log\lambda)^{3/2})$, so $J\le2^v<2(\lambda+2)$: a transition key holds $J$ encryptions, and a slot computes $J$ coefficients (\Cref{lem:admissible}, \Cref{lem:param-asymptotics})\\
Hardness margin & $\theta\epsD>1$; $\alpha\epsL>1$ & $(2t-2)^{\epsD}$ and $n_r^{\epsL}$ grow faster than $\log\lambda$, so DCR and LPN apply to the reductions, of polynomial size (\Cref{lem:param-asymptotics}(c), \Cref{lem:paillier-hybrid,lem:mask-hybrid})\\
Security of the masks & $\alpha\ge\theta$ and test~(5); $\delta'\le\delta$, the power of two $\tau_r$ and test~(6); $\alpha(1-\delta)>1$; test~(4) & the $4t$ rows of $\bA_r$ fit into one syndrome; the masks are at least as noisy as the LPN noise and samplable from fair coins; their expected weight grows faster than $\log\lambda$, so the weight cap fails with negligible probability; each dimension is used with one prime (\Cref{lem:mask-hybrid}, \Cref{rem:lpn-forms}, \Cref{app:amplification})\\
Read failure & half-width $W_r$; test~(10) & a lifted read leaves its interval with probability below $2/\Xi$, and the lift coins of a lane are exact except with probability below $1/4096$; so one lane fails with probability below $1/2048$ (\Cref{lem:interval-failure,lem:one-lane})\\
Rounding error & $\theta\ge1$; $\Gamma$ and $B_0$; test~(9) & the moduli are long enough that the phase error, which the rounding in each slot starts and each NAND slot multiplies by about $4K$, stays at most $1/32$ for $\Gamma$ levels (\Cref{lem:recurrence})\\
Amplification & $33$ selections per operand; lane counts $\nu_L$ and $\nu$ & majorities keep the bundles good, with $\Theta(L+\log^2\lambda)$ lanes inside the circuit and $\Theta(\log^2\lambda)$ at the output, so that, for a well-formed key, an evaluation fails with probability $2^{-\Omega(\log^2\lambda)}$ (\Cref{lem:lanes}, \Cref{thm:levelled-correct})\\
\bottomrule
\end{tabular}
\caption{What the requirements on the template and the parameters of Part~I are for (\Cref{def:params,def:setup-tests}). The paragraph after \Cref{def:setup-tests} gives the role of each test.}
\label{tab:p1-requirements}
\end{table}

\begin{definition}[Parameters]\label{def:params}\leanref{def:params}
Let $0<\delta<1$ and $\epsD,\epsL>0$. A \emph{template} for $(\epsD,\delta,\epsL)$ is a triple $(\alpha,\theta,\delta')$ of rational numbers that satisfies the \emph{exponent conditions}
\[
\theta\ge1,\qquad\theta\epsD>1,\qquad\alpha\ge\theta,\qquad\alpha\epsL>1,\qquad0<\delta'\le\delta,\qquad\alpha(1-\delta)>1,\qquad\alpha(1-\delta')<2 .
\]
The parameters at a template and at $\lambda\ge0$ are the following, where $v=\lceil\log(\lambda+2)\rceil$.
\begin{enumerate}[label=(\arabic*)]
\item \emph{Moduli.} $t=\lceil v^{\theta}\rceil$. Moduli are products of two distinct primes in $[2^{t-1},2^t)$ (\Cref{sec:p1-setup}), and $N_*=2^{2t-2}$.
\item \emph{CRT primes.} $K_*=2^{14}t^2$ and $\mathsf y=2^{\lceil\log(4096t^2)\rceil}$. The set $\Pset$ consists of the primes in $[\mathsf y,2\mathsf y)$, taken in increasing order until their product exceeds $2^{4t(4t+\lceil\log(K_*+1)\rceil)}$ (all of them if it never does); $K=|\Pset|$ and $Q=\prod_{P\in\Pset}P$.
\item \emph{Small primes.} $T=4t(2\mathsf y-2)$ and $\mathsf y'=2^{\lceil\log(128(64+\lceil\log(T+2)\rceil)^2)\rceil}$. The set $\Rset$ consists of the odd primes $3,5,7,\dots$ below $2\mathsf y'$, taken in increasing order until their product exceeds $T$ (all of them if it never does).
\item \emph{Dimensions and masks.} $n_*=2^{\lceil\log(2\lceil v^{\alpha}\rceil)\rceil}$. For the prime $r\in\Rset$ that is the $i$-th smallest element of $\Rset$, counting from $i=0$ ($\Rset$ always contains $3$, so that $r=3$ has $i=0$): the LPN dimension $n_r=n_*+i$, the mask width $d_r=4n_r+1$, the replacement rate $\tau_r$, the least integral power of two that is at least $\frac r{r-1}n_r^{-\delta'}$, and the weight cap $w_r=\lceil2d_r\tau_r(1-1/r)\rceil$. Masks are drawn with the replacement-noise law $\Drep_{\tau_r}$ (\Cref{def:replacement-noise}). The indicator variables of the masks and their number $V=\sum_{r\in\Rset}d_r(r-1)$ are those of \Cref{sec:p1-read}.
\item \emph{Lane circuits.} $\mathfrak f=\lceil\log(64(t+1))\rceil$, $\Lambda=16t^2+1$, $\Gamma=9\mathfrak f^3+1$ and $H=1201\,t\Lambda^3\Gamma$; $B_0=16(K_*+4)$.
\item \emph{Reads.} Let $\Xi=2^{14}HK_*|\Rset|$. For $r\in\Rset$, the half-width is
\[
W_r=\frac{r-1}2+r\bigg\lceil\sqrt{\tfrac7{20}\,w_r\lceil\log\Xi\rceil}\,\bigg\rceil ,
\]
and the degree bound is $g_r=\min(4W_r,w_r,d_r)$. The dictionary $\mathcal I$ is that of \Cref{def:dictionary} for these $d_r$, $w_r$ and $g_r$, and $J=|\mathcal I|$.
\item \emph{Lanes.} For a depth bound $L$, the number of internal lanes is $\nu_L=2^{\lceil\log(4096(L+v^2+1))\rceil}$, and the number of delivered lanes is $\nu=2^{\lceil\log(4096(v^2+1))\rceil}$.
\end{enumerate}
\end{definition}

Every parameter except $\nu_L$ is a function of $\lambda$ alone, through $v$; none depends on a circuit. The transition keys of \Cref{def:transition-key} use $d_r$, $w_r$, $g_r$ and the dictionary as above. By the choice of $W_r$, $2(W_r-(r-1)/2)^2/(w_rr^2)\ge\frac7{10}\lceil\log\Xi\rceil$, so a lifted read with fresh coins violates its interval event with probability at most $2\mathrm e^{-\frac7{10}\lceil\log\Xi\rceil}<2\Xi^{-1}$ (\Cref{lem:interval-failure}; $\mathrm e^{7/10}>2$). Some choices need a reason. (The dimensions $n_r$ differ from prime to prime so that each dimension is used with exactly one prime: by test (4) below, $n_r<2n_*$, so $n_r$ determines $i$ and hence $r$; this is the form of the LPN assumption in \Cref{rem:lpn-forms}. The factor $2$ in $n_*$ gives $4t\le2n_r+1$ even when $\alpha=\theta$. The factor $r/(r-1)$ in $\tau_r$ makes $\tau_r$ at least the replacement rate $rn_r^{-\delta}/(r-1)$ of the noise of \Cref{asm:lpn}, as $\delta'\le\delta$; and $w_r$ is twice the expected weight $(1-1/r)d_r\tau_r$ of a mask before the cap, rounded up, which a Chernoff bound turns into a negligible probability of exceeding it (\Cref{lem:mask-hybrid}). The power of two makes $\Drep_{\tau_r}$ samplable from fair coins.) When $\delta$ is rational one may take $\delta'=\delta$; a rational $\delta'<\delta$ is needed only when $\delta$ is irrational. For example, $(\alpha,\theta,\delta')=(9/2,4,3/5)$ is a template for $(\epsD,\delta,\epsL)=(3/10,3/5,3/10)$: here $\theta\epsD=6/5$, $\alpha\epsL=27/20$ and $\alpha(1-\delta)=9/5$. We call it the \emph{example template}.

\begin{definition}[Parameter tests]\label{def:setup-tests}\leanref{def:setup-tests}
The \emph{parameter tests} at $\lambda$ are the following ten inequalities between the parameters of \Cref{def:params}.
\begin{enumerate}[label=(\arabic*)]
\item $t\ge64$.
\item $K_*<2^{t-1}$.
\item The product of the primes of $\Pset$ exceeds $2^{4t(4t+\lceil\log(K_*+1)\rceil)}$, and the product of the primes of $\Rset$ exceeds $T$.
\item $|\Rset|<n_*$.
\item $4t\le2n_r+1$ for every $r\in\Rset$.
\item $\tau_r<1/8$ for every $r\in\Rset$.
\item $\sum_{r\in\Rset}g_r\big\lceil\log\big(3d_r(r-1)/g_r\big)\big\rceil\le\lceil\log(\lambda+2)\rceil$.
\item $K_*/N_*^2<1/8$.
\item $K_*<N_*$ and $(\Gamma+1)\lceil\log(B_0+1)\rceil+\lceil\log(J+K_*^2+2)\rceil+6\le2t-2$.
\item $3HK_*V\,2^{-t^2}<1/4096$.
\end{enumerate}
\end{definition}

The tests depend on $\lambda$ and the template, and not on a depth bound; the algorithms compute them before anything else, in this order, and stop at the first that fails (\Cref{lem:efficiency}). Tests (1)-(3) make the parameters admissible for \Cref{sec:p1-setup,sec:p1-read,sec:p1-gates} (\Cref{lem:admissible}); test (3) in fact follows from test (1) (\Cref{lem:prime-counts}). Tests (4)-(6) serve the security proof: (4) for the one-prime-per-dimension form above, (5) to fit the $4t$ rows of $\bA_r$ into the first $2n_r+1$ rows of a syndrome, and (6) to sample $\Drep_{\tau_r}$ and to bound the noise in the amplification. Test (7) bounds the number $J$ of monomials (\Cref{lem:admissible}); test (9) is the precision condition of the error recurrence (\Cref{lem:recurrence}); test (8), which follows from test (2), records the bound $K/N_*^2<1/8$ used in its proof; and test (10) bounds the capped samplers of one lane (\Cref{lem:one-lane}), with room for the additional reads of the closed lane (\Cref{sec:p1-cycle}). The tests fail for only finitely many $\lambda$ (\Cref{lem:param-asymptotics}), but these are not few.

\begin{remark}[Galactic parameters]\label{rem:galactic}\leanref{rem:galactic}
At the example template, test (7) fails, and the scheme therefore sends bits in the clear, at every $\lambda$ with $\lceil\log(\lambda+2)\rceil<v_1$, where $\log v_1=400.17\ldots$ (roughly, for $\log\log\lambda<400$), and all ten tests pass at $\lceil\log(\lambda+2)\rceil=v_1$; above $v_1$ they fail again on some intervals, since $n_*$ and the rates $\tau_r$ are rounded to powers of two (we determined, for every integer value of $\lceil\log(\lambda+2)\rceil$ up to $2^{420}$, whether the tests pass, by the method below, with exact integer arithmetic, and tests (3), (9) and (10) through \Cref{lem:prime-counts}, the bound on $J$ of \Cref{lem:admissible} and bit lengths). The method is interval bisection with monotone bounds: on an interval of values of $\lceil\log(\lambda+2)\rceil$ on which $n_*$ is constant, each side of each test is bounded by monotone functions of $\lceil\log(\lambda+2)\rceil$ evaluated at the two ends. An interval is decided as a whole if these bounds show that all ten tests pass throughout it, or that test (7) fails throughout it; any other interval is halved, down to single values, which are decided exactly. The value $v_1$ and the intervals above it on which a test fails, up to $2^{420}$, were computed by the script \texttt{v2\_threshold\_p1.py} in the repository \repourl.
\end{remark}

\begin{lemma}[Admissibility]\label{lem:admissible}\leanref{lem:admissible}
For every $\lambda$, $J\le2^{\sum_{r\in\Rset}g_r\lceil\log(3d_r(r-1)/g_r)\rceil}$. If the parameter tests pass at $\lambda$, then the parameters of \Cref{def:params} are admissible (\Cref{def:transition-params}), every prime of $\Pset$ is less than $K_*$, and $J\le2^{\lceil\log(\lambda+2)\rceil}<2(\lambda+2)$.
\end{lemma}

\begin{proof}
For the bound on $J$, fix $r\in\Rset$ and write $V_r=d_r(r-1)$ and $g=g_r$. Then $1\le g\le d_r\le {V_r}$, since $d_r\ge1$, $W_r\ge1$ and $w_r\ge1$ (as $\tau_r>0$). Choosing $j$ distinct coordinates of a vector in $\F_r^{d_r}$ and a non-zero element of $\F_r$ for each is one way of choosing $j$ of the $V_r$ indicator variables of $r$, so
\begin{align*}
\sum_{j=0}^{g}\binom{d_r}j(r-1)^j\le\sum_{j=0}^{g}\binom {V_r}j
&\le\sum_{j=0}^{V_r}\binom {V_r}j\Big(\frac g{V_r}\Big)^{j-g} &&\big((g/V_r)^{j-g}\ge1\text{ for }j\le g\big)\\
&=\Big(\frac {V_r}g\Big)^g\Big(1+\frac g{V_r}\Big)^{V_r}\le\Big(\frac{\mathrm eV_r}g\Big)^g &&(1+g/V_r\le\mathrm e^{g/V_r})\\
&\le2^{g\lceil\log(3V_r/g)\rceil} . &&(\mathrm e<3)
\end{align*}
By \Cref{lem:dictionary-count}, $J$ is the product over $r\in\Rset$ of the left-hand sides, which proves the first claim.

Now let the parameter tests pass; we check the conditions (a)-(d) of \Cref{def:transition-params}. Condition (a) is test (1). For (b), $\mathsf y$ is a power of two with $4096t^2\le\mathsf y<8192t^2$, so every $P\in\Pset$ is less than $2\mathsf y<2^{14}t^2=K_*$; at most $\mathsf y/2$ of the integers in $[\mathsf y,2\mathsf y)$ are odd, so $K\le\mathsf y/2<\min\Pset$; $\Pset$ is non-empty and $Q>2^{4t(4t+\lceil\log(K_*+1)\rceil)}$ by test (3), and $K_*<2^{t-1}$ is test (2). For (c), $T=4t(2\mathsf y-2)\ge4t(\max\Pset-1)$, and $\prod_{r\in\Rset}r>T$ is test (3). For (d), $d_r\ge1$, $w_r\ge1$ and $W_r\ge(r-1)/2$ by definition, and the degree bound of \Cref{def:transition-params} is the $g_r$ of \Cref{def:params}. Finally, the first claim and test (7) give $J\le2^{\lceil\log(\lambda+2)\rceil}<2^{\log(\lambda+2)+1}=2(\lambda+2)$.
\end{proof}

In particular, whenever the parameter tests pass, every polynomial supported on the dictionary has at most $J<2(\lambda+2)$ monomials, and degree at most $\sum_{r\in\Rset}g_r$. The decryption polynomials and the polynomials $\Psi$ of the slots (\Cref{def:decryption-poly,def:slot}) need not be supported on the dictionary, but at every admissible mask each of them, say $\mathfrak F$, agrees with its restriction $\sum_{I\in\mathcal I}\hat{\mathfrak F}(I)z_I$ to the dictionary (\Cref{lem:poly}(b)), and these restrictions are all that the evaluator computes. The degree bound is $O(\log\lambda/\log\log\lambda)$, with a constant that depends on the template. Indeed, $2d_r\tau_r(1-1/r)\ge2d_rn_r^{-\delta'}\ge1$, so $g_r\le w_r\le4d_r\tau_r(1-1/r)$; and $\tau_r<\frac{2r}{r-1}n_r^{-\delta'}$; so $3d_r(r-1)/g_r\ge3r/(4\tau_r)>\frac38(r-1)n_r^{\delta'}\ge\frac34n_*^{\delta'}$. Each logarithm in test (7) is therefore greater than $\delta'\log n_*-1\ge\alpha\delta'\log\log\lambda-1$ (as $n_*\ge2\lceil\log(\lambda+2)\rceil^\alpha$), and test (7) gives $\sum_rg_r\le\lceil\log(\lambda+2)\rceil/(\alpha\delta'\log\log\lambda-1)$ once the denominator is positive.

The next lemma says for which exponents a template exists; it is the source of the condition $\min(\epsD,\epsL)>(1-\delta)/2$ in \Cref{thm:p1-levelled}. The equivalence concerns templates as in \Cref{def:params}, whose sizes are powers of $\log\lambda$; we make no claim about other ways of choosing the parameters.

\begin{lemma}[The exponent window]\label{lem:window}\leanref{lem:window}
Let $0<\delta<1$ and $\epsD,\epsL>0$. A template for $(\epsD,\delta,\epsL)$ exists if and only if $\min(\epsD,\epsL)>(1-\delta)/2$. Moreover, if $\min(\epsD,\epsL)>(1-\delta)/2$, then rational numbers $\theta\ge1$ with $1/\epsD<\theta<2/(1-\delta)$ exist, and for each of them there are rational numbers $\alpha$ and $\delta'$ such that $(\alpha,\theta,\delta')$ is a template.
\end{lemma}

\begin{proof}
Suppose first that $(\alpha,\theta,\delta')$ is a template. Since $\delta'\le\delta$, we have $\alpha(1-\delta)\le\alpha(1-\delta')<2$, that is, $1/\alpha>(1-\delta)/2$. The conditions $\alpha\epsL>1$ and $\theta\epsD>1$ with $\alpha\ge\theta$ give $\epsL>1/\alpha$ and $\epsD>1/\theta\ge1/\alpha$. Hence $\min(\epsD,\epsL)>(1-\delta)/2$.

Conversely, suppose that $\min(\epsD,\epsL)>(1-\delta)/2$. Then $1/\epsD<2/(1-\delta)$ and $1<2/(1-\delta)$, so the rational numbers $\theta\ge1$ with $1/\epsD<\theta<2/(1-\delta)$ form the rational points of a non-empty interval. Fix one. Each of $\theta$, $1/(1-\delta)$ and $1/\epsL$ is less than $2/(1-\delta)$ (the last because $\epsL>(1-\delta)/2$), so there is a rational $\alpha$ with $\max(\theta,1/(1-\delta),1/\epsL)<\alpha<2/(1-\delta)$. Then $\alpha\ge\theta$, $\alpha\epsL>1$ and $1<\alpha(1-\delta)<2$. The last inequality gives $1-2/\alpha<\delta$, so there is a rational $\delta'$ with $\max(0,1-2/\alpha)<\delta'\le\delta$ (take $\delta'=\delta$ if $\delta$ is rational); it satisfies $\alpha(1-\delta')<2$. With $\theta\ge1$ and $\theta\epsD>1$, all exponent conditions hold.
\end{proof}

The next lemma gives the orders of the parameters and shows that the tests fail for only finitely many $\lambda$. Part (c) lists what the security proof needs: the four numerators grow faster than $\log\lambda$, and the small primes are within the range of \Cref{asm:lpn}. We prove it in \Cref{app:params}.

\begin{lemma}[Asymptotics of the parameters]\label{lem:param-asymptotics}\leanref{lem:param-asymptotics}
Let $(\alpha,\theta,\delta')$ be a template for $(\epsD,\delta,\epsL)$. As $\lambda\to\infty$, uniformly in $r\in\Rset$ (the constants implicit in (a) depend on the template, but not on $\lambda$ or $r$):
\begin{enumerate}[label=(\alph*)]
\item $t=\Theta(\log^\theta\lambda)$; $r=O(\log\log\lambda)$ and $|\Rset|=O(\log\log\lambda)$; $n_r=\Theta(\log^\alpha\lambda)$; $d_r\tau_r$ and $w_r$ are $\Theta(\log^{\alpha(1-\delta')}\lambda)$; $V=O(\log^\alpha\lambda\cdot(\log\log\lambda)^2)$; $W_r$ and $g_r$ are $O(\log^{\alpha(1-\delta')/2}\lambda\cdot(\log\log\lambda)^{3/2})$; and $\Gamma\log(B_0+1)=O((\log\log\lambda)^4)$.
\item Test (5) passes for every $\lambda$, test (3) for every $\lambda$ at which test (1) passes, and all ten parameter tests pass for all sufficiently large $\lambda$.
\item $(2t-2)^{\epsD}/\log\lambda$, $n_r/\log\lambda$, $n_r^{\epsL}/\log\lambda$ and $d_r\tau_r/\log\lambda$ tend to infinity, and $r\le\log^2n_r$ for all sufficiently large $\lambda$.
\end{enumerate}
\end{lemma}

\subsection{The scheme}\label{sec:p1-levelled-scheme}

\paragraph{Setup.} The Boolean circuits that the scheme evaluates homomorphically are circuits with $\Gamma$ levels in the sense of \Cref{def:slot}: every gate at level $h+1$ is a NAND or an identity of wires at level $h$, or a constant, so that it can be computed by one slot through one transition key. Such a circuit is run slot by slot along a chain of $\Gamma$ transition keys (\Cref{def:slot}). Its \emph{gate count} is its number of gates, not counting the input wires; it is the number of slots of a run.

\paragraph{The decryption circuit.} The circuit that a lane runs decrypts every selected operand exactly. Decryption under $N$ selects, by the bits of the exponent, some of the public numbers $c_i=\res{c^{2^i}}{N^2}$ and tests their product. We state the circuit for arbitrary public numbers $c_i$, since \Cref{sec:p1-cycle} uses it with other ones.

\begin{lemma}[The decryption circuit]\label{lem:dec-circuit}\leanref{lem:dec-circuit}
Let $t\ge64$, and let $\Gamma$ and $H$ be as in \Cref{def:params}. Let $N$ be a modulus. For a list $\mathbf c=(c_0,\dots,c_{4t-1})$ of integers in $[0,N^2)$ and $\bx\in\{0,1\}^{4t}$, let $\mathrm{dec}_{N,\mathbf c}(\bx)=1$ if
\[
1+N\lceil N/4\rceil\le\Big[\prod_{i<4t}c_i^{x_i}\Big]_{N^2}\le1+N\lfloor3N/4\rfloor ,
\]
and $\mathrm{dec}_{N,\mathbf c}(\bx)=0$ otherwise.
\begin{enumerate}[label=(\alph*)]
\item If $c$ is a unit modulo $N^2$, $c_i=\res{c^{2^i}}{N^2}$ for $i<4t$, and $\bx$ is the vector of bits of $D_N$, then $\mathrm{dec}_{N,\mathbf c}(\bx)$ is the decoded bit of $c$.
\item For all lists $\mathbf c^{(1)},\dots,\mathbf c^{(66)}$ as above, there is a circuit with $\Gamma$ levels (\Cref{def:slot}), $4t$ inputs and gate count at most $H$ that computes
\[
\bx\mapsto\NAND\Big(\mathrm{Maj}_{1\le\mathfrak l\le33}\,\mathrm{dec}_{N,\mathbf c^{(\mathfrak l)}}(\bx),\ \mathrm{Maj}_{34\le\mathfrak l\le66}\,\mathrm{dec}_{N,\mathbf c^{(\mathfrak l)}}(\bx)\Big),
\]
where $\mathrm{Maj}$ is the majority of $33$ bits, and one with the same bounds that computes $\bx\mapsto\mathrm{Maj}_{1\le\mathfrak l\le33}\,\mathrm{dec}_{N,\mathbf c^{(\mathfrak l)}}(\bx)$. Both can be computed from $N$ and the lists in time polynomial in $t$.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{(a)} Let $\mu$ be the plaintext of $c$. Since $D_N=\sum_ix_i2^i$ and $c_i\equiv c^{2^i}$, \Cref{lem:paillier}(c) gives $\prod_ic_i^{x_i}\equiv c^{D_N}\equiv1+N\mu\pmod{N^2}$, and $0<1+N\mu<N^2$. So $\res{\prod_ic_i^{x_i}}{N^2}=1+N\mu$, which lies between $1+N\lceil N/4\rceil$ and $1+N\lfloor3N/4\rfloor$ exactly when $\lceil N/4\rceil\le\mu\le\lfloor3N/4\rfloor$, that is, when the decoded bit of $c$ is $1$. Part (b) is proved in \Cref{app:circuit}: the circuit is built from schoolbook products, carry-lookahead additions and comparisons with public constants, and \Cref{app:circuit} counts each component.
\end{proof}

\paragraph{The scheme.} A \emph{bundle} under a modulus $N$ is a list of integers in $[0,N^2)$, its \emph{lanes}; every bundle that the scheme produces has $1$, $\nu_L$ or $\nu$ lanes, all powers of two. An integer in $[0,N^2)$ is written with $4t$ bits, since $N^2<2^{4t}$.

\begin{construction}[The levelled scheme]\label{cons:levelled}\leanref{cons:levelled}
Fix a template and the parameters of \Cref{def:params}. Every algorithm receives $1^\lambda$, and first computes every parameter at $\lambda$ other than $\nu_L$, which depends on $L$, and the dictionary $\mathcal I$ (which $\KeyGen$ and $\Eval$ enumerate once the tests pass), and the parameter tests (\Cref{def:setup-tests}), as in \Cref{lem:efficiency}. Only $\Eval$ also computes $\nu_L$, and only after two tests, in this order: if a parameter test fails, it outputs as on the clear branch below; if its evaluation key is the dummy $\evk=0$ of step~1 of $\KeyGen$, it outputs as specified there. On any other evaluation key, that of a well-formed key (\Cref{sec:p1-levelled-correct}), it then reads $L$ from the key and computes $\nu_L$.

\textbf{Clear branch.} If a parameter test fails, bits are sent and circuits evaluated in the clear: $\KeyGen$ outputs empty keys, $\Enc(\pk,b)=b$, $\Dec(\sk,b)=b$, and $\Eval$ on a circuit $C$ and words $b_1,\dots,b_\ell$ outputs $C$ applied to their first bits (the first bit of an empty word read as $0$). Otherwise, on the \emph{ordinary branch}, the algorithms are as follows; they draw all randomness with the samplers of \Cref{lem:samplers}, and every coin is fresh; a draw described below as uniform is uniform up to the caps of these samplers.

\textbf{KeyGen.} On input $1^\lambda$ and $1^L$:
\begin{enumerate}
\item Sample independent moduli with the prime sampler: the \emph{boundary moduli} $M_0,\dots,M_L$ and, for each \emph{layer} $\iota<L$, the \emph{inner moduli} $N_{\iota,0},\dots,N_{\iota,\Gamma-1}$; put $N_{\iota,\Gamma}=M_{\iota+1}$. If a prime sampler is exhausted, output a \emph{dummy key}: $\pk=0$, $\evk=0$ and, as $\sk$, $2t$ zero bits. With a dummy key, $\Enc$ and $\Eval$ output $4t$ and $4t\nu$ zeros, and $\Dec$ outputs $0$.
\item For each layer $\iota<L$, let $\bx^{(\iota)}\in\{0,1\}^{4t}$ be the bits of $D_{M_\iota}$, and compute the \emph{encrypted key bits} $\hat c_{\iota,i}=\Enc_{N_{\iota,0}}(\lfloor N_{\iota,0}/2\rfloor x^{(\iota)}_i)$ for $i<4t$.
\item For each layer $\iota<L$ and each $h<\Gamma$, sample a transition key from $N_{\iota,h}$ to $N_{\iota,h+1}$ (\Cref{def:transition-key}) with fresh coins, so that, given the moduli, the transition keys are independent, as follows. Let $\bx$ be the vector of bits of $D^{(Q)}_{N_{\iota,h}}$. For each $r\in\Rset$, draw $\bA_r$ uniform in $\F_r^{4t\times d_r}$ and $\bff_r$ with independent coordinates of law $\Drep_{\tau_r}$, replace $\bff_r$ by $\mathbf 0$ if $\wt(\bff_r)>w_r$, and set $\by_r=\bA_r\bff_r+\bx$. Then compute $\Enc_{N_{\iota,h+1}}(z_I(\bff))$ for every $I\in\mathcal I$, in the order of \Cref{def:dictionary}.
\item Output $\pk=M_0$; $\evk$, consisting of all moduli, the encrypted key bits and the public parts of the transition keys; and $\sk=(p,q)$, the factors of $M_L$.
\end{enumerate}

\textbf{Enc.} On input $\pk=M_0$ and a bit $b$, output the unit $\Enc_{M_0}(\lfloor M_0/2\rfloor b)$.

\textbf{Eval.} On input $\evk$, other than the dummy $\evk=0$, from which it reads $L$ as the number of boundary moduli minus one, a circuit $C$ with $\ell$ inputs and depth at most $L$, and words $c_1,\dots,c_\ell$, it first replaces each $c_i$ by $\res{\tilde c_i}{M_0^2}$, where $\tilde c_i$ is the integer written by the first $4t$ bits of $c_i$ (a shorter word padded with zeros); an output of $\Enc$ is unchanged. Then:
\begin{enumerate}
\item \emph{Levelize.} Delete every gate from which there is no path to the output of $C$. Give every input wire of $C$ the layer $0$ and every remaining gate the largest number of gates on a path from an input wire to it, a layer between $1$ and $L$. Form the circuit $C'$ with layers $0,\dots,L$: its nodes are the input wires and the remaining gates of $C$, now called NAND nodes, and identity nodes. For every node $u$ that has a consumer more than one layer above it, add one chain of identity nodes from $u$, with one node at each layer strictly between $u$ and its highest consumer, and let each consumer read the node one layer below it on the chain that starts at $u$ (this is $u$ itself for a consumer one layer above $u$). Extend the output of $C$ by a chain of identity nodes up to layer $L$; the top of the chain is the \emph{output node} $u_{\mathrm{out}}$. In $C'$, every node at a layer $\iota+1\ge1$ is a NAND or identity node whose operands lie at layer $\iota$.
\item \emph{Bundles.} The bundle of the input wire $i$ is the single lane $c_i$. For $\iota=0,\dots,L-1$ and every node $u$ at layer $\iota+1$, the bundle of $u$ has $\nu$ lanes if $u=u_{\mathrm{out}}$ and $\nu_L$ lanes otherwise; each lane is an independent run of the procedure \textbf{Lane} below on the type of $u$ and the bundles of its operands, all under $M_\iota$.
\item \emph{Output} the bundle of $u_{\mathrm{out}}$, a list of $\nu$ integers in $[0,M_L^2)$. If $L=0$, output $\nu$ copies of $\res{c_i}{M_0^2}$, where $c_i$ is the input that is the output of $C$.
\end{enumerate}

\textbf{Lane} (at layer $\iota+1$; a type, NAND or identity, and one or two operand bundles under $M_\iota$):
\begin{enumerate}
\item From each operand bundle, select $33$ lanes uniformly and independently, with replacement.
\item For every selected lane $c$, compute $c_i=\res{c^{2^i}}{M_\iota^2}$ for $i<4t$. Form the circuit $\mathcal L$ of \Cref{lem:dec-circuit}(b) for $N=M_\iota$, the type, and these lists.
\item Run $\mathcal L$ slot by slot (\Cref{def:slot}) along the transition keys of layer $\iota$, from $N_{\iota,0}$ to $N_{\iota,\Gamma}=M_{\iota+1}$, with the encrypted key bits $\hat c_{\iota,0},\dots,\hat c_{\iota,4t-1}$ as its input units and fresh coins at every read. Output the unit modulo $M_{\iota+1}^2$ of its output wire.
\end{enumerate}

\textbf{Dec.} On input $\sk=(p,q)$ and a list of $\nu$ integers in $[0,N^2)$, where $N=pq$: compute the decoded bit of every entry that is a unit modulo $N^2$, from $\res{c^{D_N}}{N^2}=1+N\mu$ (\Cref{lem:paillier}(c)), count every other entry as $0$, and output the majority of these $\nu$ bits, with ties going to $0$.
\end{construction}

\paragraph{One gate, step by step.} We follow one NAND node $u$ of $C'$ at layer $\iota+1$ through \Cref{cons:levelled}, on the ordinary branch and with a key that is not a dummy key; \Cref{fig:layer} shows the same steps. The operands of $u$ are bundles under the boundary modulus $M_\iota$, and each of the $\nu_L$ lanes of $u$ ($\nu$ if $u=u_{\mathrm{out}}$) is an independent run of \textbf{Lane}. A lane selects $33$ lanes of each operand bundle and forms from their powers the circuit $\mathcal L$ of \Cref{lem:dec-circuit}(b), which decodes each selected lane at the bits of the ordinary exponent $D_{M_\iota}$, takes one majority of $33$ per operand and applies NAND. The selected lanes are constants of $\mathcal L$; its only inputs are the bits $\bx^{(\iota)}$ of $D_{M_\iota}$, given as the encrypted key bits $\hat c_{\iota,i}$ under the first inner modulus $N_{\iota,0}$. The lane runs $\mathcal L$ slot by slot, computing level $h+1$ through the transition key from $N_{\iota,h}$ to $N_{\iota,h+1}$. In a slot of this level, each operand of the slot is a wire of $\mathcal L$, a unit under $N_{\iota,h}$; its decryption polynomial, read through the masked exponents $\by_r$ of the bits of $D^{(Q)}_{N_{\iota,h}}$, gives a bounded lift of its plaintext (\Cref{lem:bounded-lift}), if its reads satisfy their interval events, and the slot outputs a unit under $N_{\iota,h+1}$ (\Cref{def:slot}). So the transition keys mask the exponents $D^{(Q)}_N$ of the inner moduli $N=N_{\iota,h}$, $h<\Gamma$, and the evaluation key encrypts the bits of the ordinary exponents $D_{M_\iota}$ of the boundary moduli, $\iota<L$. After $\Gamma$ levels the output wire is a unit modulo $M_{\iota+1}^2$, as $N_{\iota,\Gamma}=M_{\iota+1}$: this is one lane of $u$. Along the lane, the phase error is at most $1/(2N_*)$ at the inputs $\hat c_{\iota,i}$, and at most $1/32$ at every level if every read satisfies its interval event (\Cref{lem:recurrence}). Given its selections, the lane has the decoded bit $\mathcal L(\bx^{(\iota)})$ except with probability below $1/2048$ (\Cref{lem:one-lane}); if at least $7/8$ of the lanes of each operand bundle have the operand's value as their decoded bit, it has the value of $u$ as its decoded bit except with probability at most $1/100$ (\Cref{lem:lanes}(a)), and the majorities over lanes absorb these failures (\Cref{lem:lanes}(b)). An identity node is the same with one operand bundle and the majority circuit of \Cref{lem:dec-circuit}(b). All nodes at layer $\iota+1$ use the same $\Gamma$ transition keys of layer $\iota$, with fresh coins. In the two other cases no gate is evaluated homomorphically: if a parameter test fails, $\Eval$ applies $C$ to the bits in the clear, and with a dummy key, which $\KeyGen$ outputs when a prime sampler is exhausted, it outputs $4t\nu$ zeros.

For a well-formed key (\Cref{sec:p1-levelled-correct}), each secret is used in one place of the evaluation key, and these uses form an acyclic chain from $M_0$ to $M_L$ (\Cref{lem:chain}), along which \Cref{sec:p1-security} runs its hybrids; and an output of $\Eval$ consists of $\nu$ integers in $[0,M_L^2)$, written in exactly $4t\nu$ bits, for every depth bound, circuit, number of inputs and input words. With a dummy key it is $4t\nu$ zeros, and on the clear branch it is one bit.

\subsection{Correctness, compactness and efficiency}\label{sec:p1-levelled-correct}

The correctness proof has three tiers. Inside one lane, the run of the decryption circuit returns its value except with probability below $1/2048$ (\Cref{lem:one-lane}), by the lemmas of \Cref{sec:p1-read,sec:p1-gates}. Across the lanes of a node and the nodes of a circuit, $33$-sample majorities and the lanes-to-bundles lemma (\Cref{lem:lane-votes-generic}) make the evaluation correct except with probability $2^{-\Omega(\log^2\lambda)}$ (\Cref{lem:lanes}). Both hold for every fixed well-formed key (defined below), over the coins of $\Eval$. \Cref{thm:levelled-correct} adds the failures of the prime sampler.

\paragraph{Well-formed keys.} Throughout, a \emph{well-formed key} is an output of $\KeyGen(1^\lambda,1^L)$ at a $\lambda$ at which the parameter tests pass, other than a dummy key. Let the key be well formed, whatever the capped samplers returned. Then every $M_\iota$ and $N_{\iota,h}$ is a modulus, and each $\hat c_{\iota,i}$ is a unit that encrypts $x^{(\iota)}_i$ with phase error at most $1/(2N_*)$ (\Cref{lem:paillier}(e)). Each transition key satisfies \Cref{def:transition-key}: the cap gives $\wt(\bff_r)\le w_r$, an exhausted field sampler returns $0$, which can only lower the weight of $\bff_r$, and an exhausted unit sampler returns $1$, which leaves the plaintext of an encryption unchanged (\Cref{lem:samplers}).

\begin{lemma}[One lane]\label{lem:one-lane}\leanref{lem:one-lane}
Suppose the parameter tests pass at $\lambda$. Let $N_0,\dots,N_\Gamma$ be moduli and, for each $h<\Gamma$, fix a transition key from $N_h$ to $N_{h+1}$. Let $\mathcal L$ be a circuit with $\Gamma$ levels, $4t$ inputs and gate count at most $H$, let $\bx\in\{0,1\}^{4t}$, and let $\hat c_0,\dots,\hat c_{4t-1}$ be units modulo $N_0^2$ such that $\hat c_i$ encrypts $x_i$ with phase error at most $1/(2N_*)$. Run $\mathcal L$ slot by slot along the transition keys on the input units $\hat c_0,\dots,\hat c_{4t-1}$, with lift coins drawn by the capped sampler of \Cref{lem:samplers}. Then, except with probability less than $1/2048$ over these coins, the unit of its output wire has decoded bit $\mathcal L(\bx)$.
\end{lemma}

\begin{proof}
The parameters are admissible (\Cref{lem:admissible}), so the lemmas of \Cref{sec:p1-read,sec:p1-gates} apply to every transition key of the chain. Let $\mathcal F_1$ be the event that some lifted read of the run violates its interval event, and $\mathcal F_2$ the event that some capped draw of a lift coin is exhausted. We claim that $\Pr[\mathcal F_1\cup\mathcal F_2]<2^{-11}$, and that outside $\mathcal F_1\cup\mathcal F_2$ the conclusion holds.

\emph{Reads.} A NAND slot computes two decryption polynomials, an identity slot one and a constant slot none (\Cref{def:slot}), and each decryption polynomial makes $K|\Rset|$ lifted reads (\Cref{def:decryption-poly}). So the run makes at most $2HK|\Rset|\le2HK_*|\Rset|$ reads. For every $r$, $2(W_r-(r-1)/2)^2/(w_rr^2)\ge\frac7{10}\lceil\log\Xi\rceil$ (the paragraph after \Cref{def:params}). If the lift coins were exact, \Cref{lem:interval-failure} would bound the probability of $\mathcal F_1$ by
\begin{align*}
2HK_*|\Rset|\cdot2\mathrm e^{-\frac7{10}\lceil\log\Xi\rceil}
&<4HK_*|\Rset|\cdot2^{-\lceil\log\Xi\rceil} &&(\mathrm e^{-7/10}<1/2)\\
&\le4HK_*|\Rset|\cdot\Xi^{-1}=2^{-12} . &&(\Xi=2^{14}HK_*|\Rset|)
\end{align*}

\emph{Capped draws.} A read at $r$ draws $d_r(r-1)$ lift coins, so a decryption polynomial draws $K\sum_rd_r(r-1)=KV$ of them, and the run at most $2HKV\le2HK_*V$. Each is exhausted with probability less than $2^{-t^2}$ by \Cref{lem:samplers}(c), which applies at every $r\in\Rset$, since $t\ge64$ by test (1) and so $r<2^t$; so $\Pr[\mathcal F_2]<2HK_*V\cdot2^{-t^2}<2^{-12}$ by test (10). Couple every capped draw with an exact one as in \Cref{lem:samplers}; outside $\mathcal F_2$ the run is the run with exact coins, so $\Pr[\mathcal F_1\setminus\mathcal F_2]<2^{-12}$ by the previous paragraph, and $\Pr[\mathcal F_1\cup\mathcal F_2]<2^{-11}$.

\emph{Outside $\mathcal F_1\cup\mathcal F_2$.} Every read satisfies its interval event. Test (9) gives $E_\Gamma\le1/32$ for the bound $E_\Gamma=(B_0+1)^{\Gamma+1}(J+K_*^2+2)/N_*$ of \Cref{lem:recurrence}, since $\log E_\Gamma\le(\Gamma+1)\lceil\log(B_0+1)\rceil+\lceil\log(J+K_*^2+2)\rceil-(2t-2)\le-6$. The input units encrypt their bits with phase error at most $1/(2N_*)$. So \Cref{lem:recurrence} shows that the unit of the output wire encrypts $\mathcal L(\bx)$ with phase error at most $1/32$, and that its decoded bit is $\mathcal L(\bx)$.
\end{proof}

For the lanes we fix the following setting. The parameter tests pass at $\lambda$; $L\ge0$; a well-formed key is fixed; $C$ is a circuit with $\ell$ inputs and depth at most $L$, and $C'$ its levelization in $\Eval$; $\boldsymbol\mu\in\{0,1\}^\ell$; and $c_1,\dots,c_\ell$ are outputs of $\Enc(\pk,\mu_1),\dots,\Enc(\pk,\mu_\ell)$. The \emph{value} $b_u$ of a node $u$ of $C'$ is the bit that $u$ computes on the input $\boldsymbol\mu$. A bundle under $N$ is \emph{good} for a bit $b$ if at least $7/8$ of its lanes are units modulo $N^2$ whose decoded bit is $b$. The input bundles are good for their values, since $c_i$ is a unit that encrypts $\mu_i$ with phase error at most $1/(2N_*)$ (\Cref{lem:paillier}(e)).

\begin{lemma}[Lanes and votes]\label{lem:lanes}\leanref{lem:lanes}
In this setting, the following hold over the coins of $\Eval$.
\begin{enumerate}[label=(\alph*)]
\item Let $u$ be a node of $C'$ at layer $\iota+1$, and condition on the bundles of all nodes at layers at most $\iota$, such that the bundles of the operands of $u$ are good for their values. Then the lanes of $u$ are independent, and each is a unit modulo $M_{\iota+1}^2$ whose decoded bit is $b_u$, except with probability at most $1/100$.
\item Under the same conditioning, if $u$ has $\nu_u$ lanes, then its bundle is not good for $b_u$ with probability at most $\mathrm e^{-\nu_u/50}$, and the majority of the decoded bits of its lanes, with ties going to $0$, differs from $b_u$ with probability at most $\mathrm e^{-\nu_u/4}$.
\item $\Dec(\sk,\Eval(\evk,C,c_1,\dots,c_\ell))\ne C(\boldsymbol\mu)$ with probability at most $2^L\mathrm e^{-\nu_L/50}+\mathrm e^{-\nu/4}$.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{(a)} A lane of $u$ is a function of the key, of the operand bundles, which the conditioning fixes, and of its own coins: its selections and its lift coins. These coins are fresh and disjoint from those of the other lanes, so the lanes are independent. We claim that a lane fails with probability at most $1/100$. Consider an operand whose bundle is good for $b$. By \Cref{lem:majority-selections} (with $\mathsf a=7/8$, $\mathsf k=33$, and the units with decoded bit $b$ as the correct lanes), except with probability at most $\exp(-2\cdot33(1/2-1/8)^2)<10^{-3}$, at least $17$ of its $33$ selected lanes are units with decoded bit $b$, and by \Cref{lem:dec-circuit}(a) their decoders take the value $b$ at the bits $\bx^{(\iota)}$ of $D_{M_\iota}$; so the majority in the circuit $\mathcal L$ of the lane is $b$. Hence, outside an event of probability at most $2\cdot10^{-3}$, $\mathcal L(\bx^{(\iota)})=b_u$. The lane runs $\mathcal L$, a circuit with $\Gamma$ levels and gate count at most $H$ (\Cref{lem:dec-circuit}), slot by slot along the transition keys of layer $\iota$ on the units $\hat c_{\iota,i}$, which encrypt $x^{(\iota)}_i$ with phase error at most $1/(2N_*)$. Conditional on the selections, \Cref{lem:one-lane} shows that the output is a unit with decoded bit $\mathcal L(\bx^{(\iota)})$ except with probability less than $1/2048$. So a lane fails with probability at most $2\cdot10^{-3}+1/2048<1/100$.

\emph{(b)} By (a), the process of $\Eval$ that computes the bundles of the nodes of $C'$, layer by layer, satisfies the hypothesis of \Cref{lem:lane-votes-generic} with $\mathsf a=7/8$ and $\mathsf p=1/100$, a lane being correct for a bit if it is a unit whose decoded bit is that bit (the lanes of the other nodes at layer $\iota+1$ use other coins, so conditioning on them as well changes nothing); the bundles of the input wires are good. By \Cref{lem:lane-votes-generic}(a), the bundle of $u$ is not good for $b_u$ with probability at most $\exp(-2\nu_u(1-7/8-1/100)^2)\le\mathrm e^{-\nu_u/50}$, and at most half of its lanes are units with decoded bit $b_u$, which a wrong majority needs, with probability at most $\exp(-2\nu_u(1/2-1/100)^2)\le\mathrm e^{-\nu_u/4}$.

\emph{(c)} If $L=0$, the output consists of $\nu$ copies of a unit that encrypts $C(\boldsymbol\mu)$ with phase error at most $1/(2N_*)$, and $\Dec$ returns $C(\boldsymbol\mu)$. Let $L\ge1$, and let $\mathcal U$ be the event that the bundles of the operands of $u_{\mathrm{out}}$ are good for their values. An operand of $u_{\mathrm{out}}$ is an input wire, whose bundle is good, or a node $u$ at layer $L-1\ge1$. Every node has at most two operands, and every path of nodes that ends at $u$ has at most $L-1$ nodes, so the output cone of $u$ has at most $2^{L-1}-1$ nodes (\Cref{lem:lane-votes-generic}(c)), each with $\nu_L$ lanes; by \Cref{lem:lane-votes-generic}(b) and the bound of (b), some node of this cone has a bundle that is not good for its value with probability at most $(2^{L-1}-1)\mathrm e^{-\nu_L/50}$. With at most two operands, $\mathcal U$ fails with probability less than $2^L\mathrm e^{-\nu_L/50}$. On $\mathcal U$, conditional on the bundles of the lower layers, more than half of the $\nu$ lanes of $u_{\mathrm{out}}$ are units with decoded bit $b_{u_{\mathrm{out}}}=C(\boldsymbol\mu)$, except with probability at most $\mathrm e^{-\nu/4}$ by (b); and then $\Dec$, which outputs the majority of the decoded bits and counts every other entry as $0$, returns $C(\boldsymbol\mu)$.
\end{proof}

No bound in this proof depends on the size of $C$ or on its number of inputs: only the nodes of the output cones of the operands of $u_{\mathrm{out}}$ enter the union bound, and there are fewer than $2^L$ of them, whatever the circuit.

\begin{lemma}[Cost of one slot]\label{lem:slot-cost}\leanref{lem:slot-cost}
If the parameter tests pass at $\lambda$, each of the following can be computed in time $\poly(\lambda)$, for a polynomial that depends only on the template, with the lift coins drawn by the capped field sampler of \Cref{lem:samplers}(c) or given: the coefficients at the sets of $\mathcal I$ of the residue polynomials of one lifted read; the coefficients at the sets of $\mathcal I$ of one decryption polynomial; and the coefficients $\psi_I$, $I\in\mathcal I$, and the output unit of one slot (\Cref{def:slot}).
\end{lemma}

\begin{lemma}[Efficiency]\label{lem:efficiency}\leanref{lem:efficiency}
Fix a template. There is a polynomial $\pi_3$ such that, for all $\lambda$, $L$ and every circuit $C$: given $1^{\lceil\log(\lambda+2)\rceil}$, the parameter tests and every parameter except $\nu_L$ and the dictionary $\mathcal I$ itself (but not its size $J$, which is computed) can be computed in time $\pi_3(\log(\lambda+2))$, which is polylogarithmic in $\lambda$ with an exponent that depends on the template; $\KeyGen$ runs in time $(L+1)\pi_3(\lambda)$ and outputs an evaluation key of at most $(L+1)\pi_3(\lambda)$ bits; $\Enc$ and $\Dec$ run in time $\pi_3(\lambda)$; and $\Eval$ runs in time $(L+1)^2|C|\,\pi_3(\lambda)$, reading at most the first $4t$ bits of each input word (\Cref{sec:prelims}). These running times are word-RAM bounds (\Cref{sec:prelims}); on a model that simulates the word RAM with polynomial overhead, they give bounds of the form $\poly(\lambda,L,|C|)$, but not necessarily of these shapes.
\end{lemma}

We prove \Cref{lem:slot-cost,lem:efficiency} in \Cref{app:params}; they count operations on integers of bit length polynomial in $\log\lambda$.

\begin{theorem}[Correctness, compactness and efficiency]\label{thm:levelled-correct}\leanref{thm:levelled-correct}
Fix a template $(\alpha,\theta,\delta')$. The scheme of \Cref{cons:levelled} satisfies conditions (i)-(iii) of \Cref{def:lhe}, in the strict form. More precisely, for every $L$, every circuit $C$ with $\ell$ inputs and depth at most $L$, and all $\boldsymbol\mu\in\{0,1\}^\ell$:
\begin{enumerate}[label=(\roman*)]
\item over all coins, $\Pr\big[\Dec\big(\sk,\Eval(\evk,C,\Enc(\pk,\mu_1),\dots,\Enc(\pk,\mu_\ell))\big)\ne C(\boldsymbol\mu)\big]$ is at most $(L+1)\,\Delta_{\mathrm{cor}}(\lambda)$, and $0$ on the clear branch. Here $\Delta_{\mathrm{cor}}(\lambda)=2^{-\Omega(\log^2\lambda)}$ is a function of $\lambda$ that depends only on the template, not on $L$, $C$, $\ell$ or $\boldsymbol\mu$; the bound $(L+1)\,\Delta_{\mathrm{cor}}(\lambda)$ itself depends on $L$, through the factor $L+1$;
\item every output of $\Eval$ has exactly $4t\nu$ bits, or one bit on the clear branch;
\item the running times are those of \Cref{lem:efficiency}.
\end{enumerate}
The bound in (i) is negligible in $\lambda$ for every polynomial $L$, $4t\nu=O(\log^{\theta+2}\lambda)$, and by \Cref{lem:param-asymptotics} the clear branch occurs for only finitely many $\lambda$.
\end{theorem}

\begin{proof}
On the clear branch the algorithms compute $C(\boldsymbol\mu)$ in the clear, so the error is $0$ and the output is one bit. Fix a $\lambda$ at which the parameter tests pass.

\emph{Correctness.} $\KeyGen$ samples at most $(L+1)(\Gamma+1)$ moduli, so a prime sampler is exhausted with probability at most $2(L+1)(\Gamma+1)\mathrm e^{-8v^2}$ (\Cref{lem:samplers}). Otherwise the key is well formed, and \Cref{lem:lanes}(c) bounds the error by $2^L\mathrm e^{-\nu_L/50}+\mathrm e^{-\nu/4}$. Since $\nu_L\ge4096(L+v^2+1)$ and $\nu\ge4096(v^2+1)$, we have $2^L\mathrm e^{-\nu_L/50}\le2^L\mathrm e^{-81(L+v^2)}\le\mathrm e^{-81v^2}$ and $\mathrm e^{-\nu/4}\le\mathrm e^{-1024v^2}$. So the error is at most
\[
2(L+1)(\Gamma+1)\mathrm e^{-8v^2}+\mathrm e^{-81v^2}+\mathrm e^{-1024v^2}\le(L+1)(2\Gamma+4)\,\mathrm e^{-8v^2}.
\]
This is $(L+1)\Delta_{\mathrm{cor}}(\lambda)$ with $\Delta_{\mathrm{cor}}(\lambda)=(2\Gamma+4)\mathrm e^{-8v^2}$, which depends on $\lambda$ and the template alone. As $v\ge\log(\lambda+2)$ and $\Gamma=O((\log\log\lambda)^4)$ (\Cref{lem:param-asymptotics}(a), as $\log(B_0+1)\ge1$), $\Delta_{\mathrm{cor}}(\lambda)=2^{-\Omega(\log^2\lambda)}$, so the error is negligible for every polynomial $L$.

\emph{Compactness.} On the ordinary branch, $\Eval$ outputs $\nu$ integers in $[0,M_L^2)$ with $4t$ bits each, or $4t\nu$ zeros on a dummy key. Since $t\le v^\theta+1$ and $\nu<8192(v^2+1)$, $4t\nu=O(\log^{\theta+2}\lambda)$, which is at most a polynomial $\pi_5(\lambda)$ that does not depend on $L$, $C$ or $\ell$.

\emph{Efficiency} is \Cref{lem:efficiency}. \emph{Strict form.} $\Dec$ uses only $1^\lambda$, $\sk$ and $\nu$, which depends on $\lambda$ alone, so it is one algorithm for all $L$; and $\sk$, the factors $(p,q)$ of $M_L$ or the $2t$ zero bits of a dummy key, has $2t$ bits for every $L$. On the clear branch, $\sk$ is empty and $\Dec$ is the identity on bits, for every $L$.
\end{proof}

\providecommand{\acc}{\mathrm{acc}}

\section{Security}\label{sec:p1-security}

In this section we prove that the levelled scheme is IND-CPA secure with its evaluation key public (\Cref{thm:levelled-secure}), and complete the proof of \Cref{thm:p1-levelled}. The proof is a hybrid argument backwards along the chain of keys, as in \cite[Theorem~4.2.3]{gentry09thesis}: each step replaces one Paillier ciphertext by a uniform unit, by DCR (\Cref{lem:paillier-hybrid}), or one masked exponent by a uniform vector, by LPN (\Cref{lem:mask-hybrid}). We prove the LPN step here under the stronger form \Cref{asm:lpn-strong} of LPN, where it is the standard reduction from LPN to its syndrome form together with the weight cap. \Cref{asm:lpn} bounds the advantage only by the constant $1/2$; under it, an inverse-polynomial gap has to be amplified to a constant advantage from a single batch of samples, and \Cref{app:amplification} does this. The theorem is stated under \Cref{asm:lpn}.

\Cref{sec:p1-sec-setup} fixes notation and proves the two parts of the LPN step that need no assumption (\Cref{lem:weight-cap,lem:samples-to-mask}). \Cref{sec:p1-sec-hybrids} proves the two kinds of hybrid step and \Cref{thm:levelled-secure}, and \Cref{sec:p1-sec-main} proves \Cref{thm:p1-levelled}.

\subsection{Setup}\label{sec:p1-sec-setup}

\paragraph{Parameters.} Throughout, $\epsD$ is the exponent of \Cref{asm:dcr}, $\epsL$ and $\delta$ are the time and noise exponents of \Cref{asm:lpn} (and of \Cref{asm:lpn-strong}), and the parameters are those of \Cref{def:params} at a template $(\alpha,\theta,\delta')$ for $(\epsD,\delta,\epsL)$, that is, at rational numbers that satisfy the exponent conditions of \Cref{def:params}. For $r\in\Rset$, the LPN dimension $n_r$, the mask width $d_r=4n_r+1$, the replacement rate $\tau_r$ and the weight cap $w_r$ are as there. We use the parameters through four facts, each of which holds for all sufficiently large $\lambda$ and every $r\in\Rset$:
\begin{enumerate}[label=(F\arabic*)]
\item\label{it:sec-tests} all parameter tests of \Cref{def:setup-tests} pass (\Cref{lem:param-asymptotics}(b));
\item\label{it:sec-sizes} $\log^\theta\lambda\le t\le O(\log^\theta\lambda)$ and $2\log^\alpha\lambda\le n_r\le O(\log^\alpha\lambda)$ (\Cref{def:params}, \Cref{lem:param-asymptotics}(a));
\item\label{it:sec-tau} $\frac r{r-1}n_r^{-\delta'}\le\tau_r<1/8$ (\Cref{def:params}, and the parameter test $\tau_r<1/8$);
\item\label{it:sec-ratios} $n_r/\log\lambda$, $n_r^{\epsL}/\log\lambda$ and $d_r\tau_r/\log\lambda$ tend to infinity, and $r\le\log^2n_r$ (\Cref{lem:param-asymptotics}(c)).
\end{enumerate}
The constants implicit in \ref{it:sec-sizes} depend on the template, as in \Cref{lem:param-asymptotics}(a). At a $\lambda$ at which a parameter test fails, $\tau_r$ can exceed $1$, and then $\Drep_{\tau_r}$ is not defined; so the statements below about the parameters of \Cref{def:params} concern the $\lambda$ at which the parameter tests pass, which by \ref{it:sec-tests} include all sufficiently large $\lambda$. When we fix one prime $r$, we drop the index $r$ and write $n$, $d=4n+1$ and $\tau$, with $0\le\tau\le1$. Vectors and matrices are over $\F_r$.

\paragraph{Replacement noise.} We use the laws $\Drep_\tau$ of \Cref{def:replacement-noise}, and write $\bar\tau=(1-1/r)\tau$ for the probability that a coordinate of law $\Drep_\tau$ is non-zero; given that it is non-zero, it is uniform in $\F_r\setminus\{0\}$. So the noise of \Cref{asm:lpn} at rate $\eta\le1-1/r$ has law $\Drep_{r\eta/(r-1)}$; here $\eta=n^{-\delta}\le1/2$ for all sufficiently large $\lambda$. If $Z$ and $Z'$ are independent with laws $\Drep_{\tau'}$ and $\Drep_{\tau''}$, then $Z+Z'$ has law $\Drep_{1-(1-\tau')(1-\tau'')}$: the sum is $0$ if neither is replaced by a uniform element, and uniform otherwise. In particular, adding independent noise of law $\Drep_{(\tau-\tau')/(1-\tau')}$ turns noise of law $\Drep_{\tau'}$, for $\tau'\le\tau<1$, into noise of law $\Drep_\tau$, and keeps a uniform element uniform.

\paragraph{The syndrome form.} The reductions to LPN turn $d$ samples $(\widetilde\bA,\widetilde\bA\bs+\bff)$ into a syndrome $(\bG,\bG\bff)$ of their noise $\bff$, in which the secret $\bs$ no longer appears, by the transformation of Micciancio and Mol \cite[Lemma~4.8]{mm11}.

\begin{lemma}[Syndrome form]\label{lem:syndrome}\leanref{lem:syndrome}
Let $r$ be a prime and $n\ge1$, with $d=4n+1$. Let $\widetilde\bA$ be uniform in $\F_r^{d\times n}$, and let $\bs\in\F_r^n$ and $\bff\in\F_r^d$ be fixed.
\begin{enumerate}[label=(\alph*)]
\item $\Pr[\mathrm{rank}\,\widetilde\bA<n]\le r^{-3n}$.
\item Conditional on $\mathrm{rank}\,\widetilde\bA=n$, let $\bG\in\F_r^{(3n+1)\times d}$ be a uniformly random ordered basis of the left kernel $\{\mathbf q\in\F_r^{1\times d}:\mathbf q\widetilde\bA=\mathbf 0\}$. Then $\bG$ is uniform among the $(3n+1)\times d$ matrices of rank $3n+1$, and $\bG(\widetilde\bA\bs+\bff)=\bG\bff$.
\item For $\mathsf r\le d$, a uniform $\mathsf r\times d$ matrix of rank $\mathsf r$ is within statistical distance $r^{\mathsf r-d}/(r-1)$ of a uniform $\mathsf r\times d$ matrix.
\item For positive integers $\mathsf r\le\mathsf r'$, $\mathsf r$ independent uniform vectors in $\F_r^{\mathsf r'}$ are linearly dependent with probability at most $r^{\mathsf r-\mathsf r'}/(r-1)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(d), (a) and (c). The $i$-th of $\mathsf r$ independent uniform vectors in $\F_r^{\mathsf r'}$ lies in the span of the previous ones with probability at most $r^{i-1-\mathsf r'}$, so they are dependent with probability at most $\sum_{i\le\mathsf r}r^{i-1-\mathsf r'}\le r^{\mathsf r-\mathsf r'}/(r-1)$, which is (d). For the $n$ columns of $\widetilde\bA$ ($\mathsf r'=d$) this is $r^{-3n-1}/(r-1)\le r^{-3n}$, which is (a). For the $\mathsf r$ rows of a uniform $\mathsf r\times d$ matrix ($\mathsf r'=d$) it is the probability that the matrix has rank below $\mathsf r$; a uniform matrix of rank $\mathsf r$ is a uniform matrix conditioned on the complement of this event, which gives (c).

(b) This is the transformation in the proof sketch of \cite[Lemma~4.8]{mm11}, with $r$ and $d$ in place of the modulus and the number of samples there: a uniformly random ordered basis of the left kernel of a uniform matrix of rank $n$ is uniform among the matrices of rank $d-n=3n+1$, and $\bG\widetilde\bA=\mathbf 0$ gives $\bG(\widetilde\bA\bs+\bff)=\bG\bff$. Directly: multiplying $\widetilde\bA$ on the left by an invertible matrix moves its left kernel by the inverse action, which is transitive on subspaces of dimension $3n+1$, so the kernel is uniform, and a uniform ordered basis of it is uniform among matrices of rank $3n+1$.
\end{proof}

Reductions draw uniform elements and invertible matrices from fair bits by capped rejection sampling, and biased coins by comparison with a hardwired cutoff; \Cref{app:sampling} gives the implementation and bounds its effect on a reduction $\mathcal C$ by $2|\mathcal C|2^{-n}$.

\paragraph{Masks and syndromes.} The next two lemmas are the two parts of the LPN step below that need no assumption: the cap on the weight of a mask, which \Cref{app:amplification} also uses, and the map that turns LPN samples into a masked exponent.

\begin{lemma}[Weight cap]\label{lem:weight-cap}\leanref{lem:weight-cap}
Let $(\alpha,\theta,\delta')$ be a template for $(\epsD,\delta,\epsL)$. For each $\lambda$ at which the parameter tests pass, let $r=r_\lambda\in\Rset$, and let $\bff$ have law $\Drep_{\tau_r}^{d_r}$. Then $\Pr[\wt(\bff)>w_r]\le(\mathrm e/4)^{(1-1/r)d_r\tau_r}$ at every such $\lambda$, and this bound, defined as $0$ at every $\lambda$ at which a parameter test fails, is negligible in $\lambda$.
\end{lemma}

\begin{proof}
Write $d=d_r$, $\tau=\tau_r$ and $\bar\tau=(1-1/r)\tau$. The weight of $\bff$ is a sum of $d$ independent indicators with mean $\bar\tau d$, and $w_r\ge2\bar\tau d$; so by \Cref{lem:chernoff}(a) with the threshold $2\bar\tau d$, $\Pr[\wt(\bff)>w_r]\le\mathrm e^{-\bar\tau d}(\mathrm e/2)^{2\bar\tau d}=(\mathrm e/4)^{\bar\tau d}$. Since $\bar\tau\ge2\tau/3$ and $d\tau/\log\lambda\to\infty$ by \ref{it:sec-ratios}, $(\mathrm e/4)^{\bar\tau d}=2^{-\bar\tau d\log(4/\mathrm e)}$ is negligible.
\end{proof}

\begin{lemma}[From LPN samples to a masked exponent]\label{lem:samples-to-mask}\leanref{lem:samples-to-mask}
Let $(\alpha,\theta,\delta')$ be a template for $(\epsD,\delta,\epsL)$, let the parameter tests pass at $\lambda$, let $r\in\Rset$, write $n=n_r$, $d=d_r$ and $\tau=\tau_r$, and let $\tau_\eta=rn^{-\delta}/(r-1)$. Let $\mathsf{Syn}$ be the following randomized map on $(\widetilde\bA,\tilde{\mathbf o})\in\F_r^{d\times n}\times\F_r^d$. It adds to every entry of $\tilde{\mathbf o}$ independent noise of law $\Drep_{(\tau-\tau_\eta)/(1-\tau_\eta)}$, which gives $\tilde{\mathbf o}'$. If $\mathrm{rank}\,\widetilde\bA<n$, it outputs $\bot$. Otherwise it computes a basis of the left kernel of $\widetilde\bA$ by Gaussian elimination and multiplies it on the left by a uniform invertible $(3n+1)\times(3n+1)$ matrix, which gives a uniformly random ordered basis $\bG$, and it outputs the first $4t$ rows $\bA$ and $\mathbf o$ of $\bG$ and of $\bG\tilde{\mathbf o}'$ (by test (5), $4t\le2n+1<3n+1$). Then $\tau_\eta\le\tau<1/8$, and, with exact draws:
\begin{enumerate}[label=(\alph*)]
\item on $d$ samples $(\widetilde\bA,\widetilde\bA\bs+\be)$ of \Cref{asm:lpn-strong} in dimension $n$ over $\F_r$, the output of $\mathsf{Syn}$ is within statistical distance $r^{-2n}$ of $(\bA_r,\bA_r\bff)$, where $\bA_r$ is uniform in $\F_r^{4t\times d}$ and $\bff$, of law $\Drep_\tau^d$, is independent of it;
\item on uniform samples, the output of $\mathsf{Syn}$ is within statistical distance $r^{-2n}$ of $(\bA_r,\bu)$, where $\bu$ is uniform in $\F_r^{4t}$ and independent of $\bA_r$.
\end{enumerate}
\end{lemma}

\begin{proof}
By \ref{it:sec-tau} and $\delta'\le\delta$, $\tau_\eta\le\tau<1/8$, so $n^{-\delta}\le1-1/r$ and the noise of \Cref{asm:lpn-strong} has law $\Drep_{\tau_\eta}$ (\Cref{def:replacement-noise} and the remark after it). The rank is below $n$ with probability at most $r^{-3n}$ (\Cref{lem:syndrome}(a)); condition on rank $n$. Then $\bG$ is uniform among the matrices of rank $3n+1$ (\Cref{lem:syndrome}(b)), so $\bA$ is uniform among the $4t\times d$ matrices of rank $4t$, as each of these has the same number of completions to a matrix of rank $3n+1$; by \Cref{lem:syndrome}(c) it is within $r^{4t-d}/(r-1)\le r^{-2n}/2$ of uniform. For samples of \Cref{asm:lpn-strong}, $\tilde{\mathbf o}'=\widetilde\bA\bs+\be'$, where $\be'$ has law $\Drep_\tau^d$ and is independent of $\widetilde\bA$, hence of $\bG$ (\Cref{sec:p1-sec-setup}); so $\mathbf o=\bA\be'$ by \Cref{lem:syndrome}(b). For uniform samples, $\tilde{\mathbf o}'$ is uniform and independent of $\widetilde\bA$, so $\bG\tilde{\mathbf o}'$ is uniform and independent of $\bG$, as $\bG$ maps $\F_r^d$ onto $\F_r^{3n+1}$; hence $\mathbf o$ is uniform and independent of $\bA$. The claim follows, as $r^{-3n}+r^{-2n}/2\le r^{-2n}$.
\end{proof}

\subsection{The hybrid steps}\label{sec:p1-sec-hybrids}

The two lemmas \Cref{lem:mask-hybrid,lem:paillier-hybrid} below are the two kinds of hybrid step. In each, $\mathsf{aux}$ stands for the rest of the adversary's view, sampled by a circuit together with the secret information that the step needs; the closed scheme uses the same two lemmas (\Cref{rem:acyclic-part}).

\begin{lemma}[One mask hybrid]\label{lem:mask-hybrid}\leanref{lem:mask-hybrid}
Let $(\alpha,\theta,\delta')$ be a template for $(\epsD,\delta,\epsL)$, and assume \Cref{asm:lpn} with time exponent $\epsL$ and noise exponent $\delta$. For each $\lambda$ at which the parameter tests pass, let $r=r_\lambda\in\Rset$, and let $\mathsf{Sim}_\lambda$ be a circuit with random coins, of size polynomial in $\lambda$, whose output is a pair $(\mathsf{aux},\bx)$ with $\bx\in\F_r^{4t}$. Let $\bA_r$ be uniform in $\F_r^{4t\times d_r}$ and $\bu$ uniform in $\F_r^{4t}$; let $\bff_r$ have law $\Drep_{\tau_r}^{d_r}$, replaced by $\mathbf 0$ if $\wt(\bff_r)>w_r$; all of them independent of each other and of the output of $\mathsf{Sim}_\lambda$. Then for every family of circuits $\mathcal A_\lambda$ of size polynomial in $\lambda$, the difference
\[
\big|\Pr[\mathcal A_\lambda(\mathsf{aux},\bA_r,\bA_r\bff_r+\bx)=1]-\Pr[\mathcal A_\lambda(\mathsf{aux},\bA_r,\bu)=1]\big|,
\]
defined as $0$ at every $\lambda$ at which a parameter test fails, is negligible in $\lambda$. Moreover, for $\bff$ of law $\Drep_{\tau_r}^{d_r}$, $\Pr[\wt(\bff)>w_r]\le(\mathrm e/4)^{(1-1/r)d_r\tau_r}$ at every such $\lambda$, and this bound, defined as $0$ at every $\lambda$ at which a parameter test fails, is negligible in $\lambda$.
\end{lemma}

\Cref{asm:lpn-strong} implies \Cref{asm:lpn}, since $2^{-n^{\epsL}}\le1/2$. We prove \Cref{lem:mask-hybrid} here under \Cref{asm:lpn-strong}, and in \Cref{app:amplification} under \Cref{asm:lpn} as stated. The reduction below is the decision form of the transformation of \Cref{lem:syndrome} (see the remark after \cite[Lemma~4.9]{mm11}): it turns $d$ samples of LPN into the first $4t$ rows of a syndrome, which have the law of a masked exponent.

\begin{proof}[Proof under \Cref{asm:lpn-strong}]
Let the parameter tests pass at $\lambda$ (elsewhere the difference is $0$). Write $n=n_r$, $d=d_r$, $\tau=\tau_r$ and $\bar\tau=(1-1/r)\tau$, and let $\bff$ have law $\Drep_\tau^d$, so that $\bff_r=\bff$ unless $\wt(\bff)>w_r$.

\emph{The weight cap.} By \Cref{lem:weight-cap}, $\Pr[\wt(\bff)>w_r]\le(\mathrm e/4)^{\bar\tau d}$, and this bound is negligible; this is the last claim of the lemma. Replacing $\bff_r$ by $\bff$ changes each probability in the lemma by at most this amount.

\emph{The reduction.} By tests (1) and (5), $2n+1\ge4t\ge256$, so $n\ge128$; in particular $n\ge16$, as \Cref{app:sampling} requires. Let $\mathcal C_\lambda$ be the following circuit with random coins. On input $(\widetilde\bA,\tilde{\mathbf o})\in\F_r^{d\times n}\times\F_r^d$, it computes the map $\mathsf{Syn}$ of \Cref{lem:samples-to-mask} (each noise coin with a hardwired integer cutoff and, if it comes up $1$, a uniform element of $\F_r$), and outputs $0$ if $\mathsf{Syn}$ outputs $\bot$. Otherwise it runs $\mathsf{Sim}_\lambda$ to get $(\mathsf{aux},\bx)$ and outputs $\mathcal A_\lambda(\mathsf{aux},\bA,\mathbf o+\bx)$, where $(\bA,\mathbf o)$ is the output of $\mathsf{Syn}$.

We claim that, with exact draws and coins, the acceptance probability of $\mathcal C_\lambda$ on samples of \Cref{asm:lpn-strong} is within $r^{-2n}$ of $\Pr[\mathcal A_\lambda(\mathsf{aux},\bA_r,\bA_r\bff+\bx)=1]$, and on uniform samples within $r^{-2n}$ of $\Pr[\mathcal A_\lambda(\mathsf{aux},\bA_r,\bu)=1]$. Indeed $(\mathsf{aux},\bx)$ is independent of the output of $\mathsf{Syn}$, so this follows from \Cref{lem:samples-to-mask}; for uniform samples, $\bu+\bx$ is uniform and independent of $(\mathsf{aux},\bA_r)$.

\emph{Conclusion.} Besides $\mathcal A_\lambda$ and $\mathsf{Sim}_\lambda$, the circuit $\mathcal C_\lambda$ makes $d$ coins and at most $d$ scalar draws, one draw of an invertible matrix (\Cref{app:sampling}), a rank test and a kernel basis by Gaussian elimination on a $d\times n$ matrix, the products $\bG$ and $\bG\tilde{\mathbf o}'$, and $4t$ additions in $\F_r$; each takes a number of gates polynomial in $n$, since field elements have $\lceil\log r\rceil\le\log n+1$ bits ($r\le\log^2n\le n$ by \ref{it:sec-ratios}). So $\mathcal C_\lambda$ has size at most $|\mathcal A_\lambda|+|\mathsf{Sim}_\lambda|+\pi(n)$ for a polynomial $\pi$, which is polynomial in $\lambda$ by \ref{it:sec-sizes}; its implemented draws and coins change each acceptance probability by at most $2|\mathcal C_\lambda|2^{-n}$, and fixing its coins gives a deterministic circuit of at most three more gates whose advantage on $d$ samples of \Cref{asm:lpn-strong} in dimension $n$ over $\F_r$ is at least
\[
\Delta_\lambda-(\mathrm e/4)^{\bar\tau d}-2r^{-2n}-4|\mathcal C_\lambda|2^{-n},
\]
where $\Delta_\lambda$ is the difference in the lemma. By \ref{it:sec-ratios}, $n$ grows with $\lambda$, $r\le\log^2n$, and $n^{\epsL}/\log\lambda\to\infty$, so this circuit has size at most $2^{n^{\epsL}}$ for all sufficiently large $\lambda$, and \Cref{asm:lpn-strong}, for the polynomial number $m(n)=4n+1$ of samples, bounds its advantage by $2^{-n^{\epsL}}$. Hence $\Delta_\lambda\le2^{-n^{\epsL}}+(\mathrm e/4)^{\bar\tau d}+2r^{-2n}+4|\mathcal C_\lambda|2^{-n}$, and each term is negligible, since $n^{\epsL}$, $n$ and $\bar\tau d$ grow faster than $\log\lambda$ (\ref{it:sec-ratios}) and $|\mathcal C_\lambda|$ is polynomial in $\lambda$.
\end{proof}

\begin{lemma}[One Paillier hybrid]\label{lem:paillier-hybrid}\leanref{lem:paillier-hybrid}
Assume \Cref{asm:dcr} with exponent $\epsD$, and let $\theta\epsD>1$. For each $\lambda$ at which the parameter $t$ of \Cref{def:params} is at least $3$, let $N=pq$ with $p,q$ as in \Cref{asm:dcr} for this $t$, and let $\mathsf{Sim}_\lambda$ be a circuit with random coins, of size polynomial in $\lambda$, that on input $N$ outputs a pair $(\mathsf{aux},\mu)$ with $\mu\in\Z_N$. Let $\rho$ and $\upsilon$ be uniform in $\Z_{N^2}^*$ given $N$, and independent of each other and of the coins of $\mathsf{Sim}_\lambda$ given $N$; let $\Enc_N(\mu)=\res{(1+N)^\mu\rho^N}{N^2}$ be the encryption of $\mu$ with the fresh randomness $\rho$. Then for every family of circuits $\mathcal A_\lambda$ of size polynomial in $\lambda$ and all sufficiently large $\lambda$,
\[
\big|\Pr[\mathcal A_\lambda(N,\mathsf{aux},\Enc_N(\mu))=1]-\Pr[\mathcal A_\lambda(N,\mathsf{aux},\upsilon)=1]\big|\le2^{-(2t-2)^{\epsD}}.
\]
\end{lemma}

\begin{proof}
We use the reduction in the proof of \cite[Theorem~5]{paillier99}, with the auxiliary input. Let $\mathcal C_\lambda$ be the circuit that, on input $N$ and a unit $c\in\Z_{N^2}^*$, runs $\mathsf{Sim}_\lambda(N)$ with its own coins to get $(\mathsf{aux},\mu)$ and outputs $\mathcal A_\lambda(N,\mathsf{aux},\res{(1+N)^\mu c}{N^2})$. In the experiment of \Cref{asm:dcr}, $c$ is $\res{\rho^N}{N^2}$ or $\rho'$, with $\rho$ and $\rho'$ uniform in $\Z_{N^2}^*$ given $N$ and independent of the coins of $\mathcal C_\lambda$.

We claim that the two acceptance probabilities of $\mathcal C_\lambda$ are those of $\mathcal A_\lambda$ in the lemma. Condition on $N$ and on the coins of $\mathsf{Sim}_\lambda$, and hence on $(\mathsf{aux},\mu)$; then $\rho$ and $\rho'$ are still uniform in $\Z_{N^2}^*$. For $c=\res{\rho^N}{N^2}$, the unit given to $\mathcal A_\lambda$ is $\Enc_N(\mu)$ with the randomness $\rho$, as in the lemma. For $c=\rho'$, it is uniform in $\Z_{N^2}^*$, as $\upsilon$ is, since multiplication by the unit $(1+N)^\mu$ permutes $\Z_{N^2}^*$. Averaging over the conditioning proves the claim.

Fixing the coins of $\mathcal C_\lambda$ (\Cref{app:sampling}) gives a deterministic circuit of size at most $\pi(\lambda)$, for a polynomial $\pi$, whose acceptance probabilities differ by at least the difference in the lemma. By \ref{it:sec-sizes}, $2t-2\ge t\ge\log^\theta\lambda$, so $(2t-2)^{\epsD}\ge\log^{\theta\epsD}\lambda$ with $\theta\epsD>1$, and $\pi(\lambda)\le2^{(2t-2)^{\epsD}}$ for all sufficiently large $\lambda$. As $t$ tends to infinity with $\lambda$, \Cref{asm:dcr} applies to this circuit for all sufficiently large $\lambda$ and gives the bound.
\end{proof}

The hybrids follow the chain of secrets of the scheme.

\begin{lemma}[The chain of secrets]\label{lem:chain}\leanref{lem:chain}
Let the parameter tests pass at $\lambda$. Consider a run, with capped or with exact draws (\Cref{lem:samplers}(f)), of the key generation $\KeyGen(1^\lambda,1^L)$ of \Cref{cons:levelled} that outputs a well-formed key (\Cref{sec:p1-levelled-correct}; that is, not a dummy key), followed by $\Enc(\pk,b)$. A \emph{secret} is a random variable of this run named by the place where it is sampled: the pair of factors of the modulus $M_\iota$ or $N_{\iota,h}$, or the mask $\bff_r$ of the transition key from $N_{\iota,h}$ to $N_{\iota,h+1}$, for each $\iota$, $h$ and $r$. Secrets sampled at different places are different secrets, even when their values coincide. List the Paillier ciphertexts and masked exponents of the view $(\pk,\evk,\Enc(\pk,b))$ in the following groups. In this \emph{chain order}, the challenge comes first; then, for $\iota=0,\dots,L-1$, come the $4t$ encryptions under $N_{\iota,0}$ of the bits of $D_{M_\iota}$, followed, for $h=0,\dots,\Gamma-1$, by the masked exponents $\by_r$, $r\in\Rset$, of the transition key from $N_{\iota,h}$ to $N_{\iota,h+1}$ and then by its $J$ encryptions $\Enc_{N_{\iota,h+1}}(z_I)$, $I\in\mathcal I$. Say that the factors of a modulus \emph{hide} the ciphertexts under it, and that the mask $\bff_r$ hides $\by_r$. Then every secret that hides a value of a group is used in the view, apart from the modulus that the factors of a modulus form, only by the values of that group that it hides, and otherwise only to form the next group in the chain order, as the plaintexts of its ciphertexts or as the vector $\bx$ of its masked exponents. The factors of $M_L$ are used in the view only by the values that they hide.
\end{lemma}

\begin{proof}
By inspection of \Cref{cons:levelled}, place by place; since the key is not a dummy key, every modulus, encrypted key bit and transition key of the construction is sampled and appears in the view. Apart from randomizers, moduli and the matrices $\bA_r$, the factors of $M_\iota$ enter the view only as the plaintexts of the encryptions under $N_{\iota,0}$, those of $N_{\iota,h}$ ($h<\Gamma$) only as the vector $\bx$ of the masked exponents leaving $N_{\iota,h}$, and a mask $\bff_r$ only in $\by_r$ and as the plaintexts $z_I(\bff)$ of its own transition key, in each case the next group in the chain order; no transition key leaves $M_L$, and $\sk$ is not in the view.
\end{proof}

So draw an edge from each secret to the secrets that hide the values of the next group that it is used to form, as their plaintexts or as their vector $\bx$; its role as the secret that hides values of its own group gives no edge. Then every edge goes from a secret that hides values of one group to one that hides values of the next group in the chain order, and we get an acyclic graph: a path from the factors of $M_0$ to those of $M_L$, in which the masks of each transition key form $|\Rset|$ parallel nodes. The proof below therefore uses no circular-security assumption. Which monomials the dictionary contains does not matter here: only the pattern of the chain does.

\paragraph{Hybrids.} Fix a polynomial $L=L(\lambda)$, let the parameter tests pass at $\lambda$, and write $\mathsf{View}_b$ for the view $(\pk,\evk,\Enc(\pk,b))$. With exact draws (uniform distinct $t$-bit primes, uniform units, uniform field elements), the key is not a dummy key, and \Cref{lem:chain} applies, with secrets named by the places where they are sampled. List the values of $\mathsf{View}_b$ with exact draws as $\mathsf v_1,\dots,\mathsf v_{\mathfrak h_{\max}}$ in the chain order of \Cref{lem:chain}, with $\mathfrak h_{\max}=1+L(4t+\Gamma(|\Rset|+J))$, and let $\mathsf{Hyb}^b_{\mathfrak h}$ be $\mathsf{View}_b$ with exact draws and with $\mathsf v_{\mathfrak h+1},\dots,\mathsf v_{\mathfrak h_{\max}}$ replaced by independent uniform elements of their ranges ($\Z_{N'^2}^*$ for a ciphertext under $N'$, $\F_r^{4t}$ for $\by_r$). Then $\mathsf{Hyb}^b_{\mathfrak h_{\max}}$ is $\mathsf{View}_b$ with exact draws, and $\mathsf{Hyb}^b_0$ does not depend on $b$, since only the challenge $\mathsf v_1$ does. For an adversary $\mathcal A$, $\Delta^b_{\mathfrak h}$ is the absolute difference of the acceptance probabilities of $\mathcal A$ on $\mathsf{Hyb}^b_{\mathfrak h}$ and on $\mathsf{Hyb}^b_{\mathfrak h-1}$, which differ only in $\mathsf v_{\mathfrak h}$. The next two lemmas show that the capped samplers do not matter and reduce each step to one of the two hybrid lemmas.

\begin{lemma}[Exact draws suffice]\label{lem:exact-draws}\leanref{lem:exact-draws}
Let $L=L(\lambda)$ be a polynomial, and consider the $\lambda$ at which the parameter tests pass.
\begin{enumerate}[label=(\alph*)]
\item The statistical distance between $\mathsf{View}_b$ and $\mathsf{View}_b$ with exact draws is negligible in $\lambda$.
\item For each such $\lambda$, let $\mathsf{Sim}_\lambda$ be a circuit that makes, with the capped samplers of \Cref{lem:samplers}, at most $2(L+1)(\Gamma+1)$ runs of the prime sampler and at most $\pi(\lambda)$ unit and field draws, for a polynomial $\pi$, whatever it outputs when one of its samplers is exhausted. Then the statistical distance between its output and the output of its run with exact draws is negligible in $\lambda$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) By \Cref{lem:samplers}, each capped draw of $\KeyGen$ and $\Enc$ is exhausted with negligible probability, and they make $\poly(\lambda)$ draws; outside this event the capped draws coincide with exact ones (\Cref{lem:samplers}(f)). (b) Each run of the prime sampler is exhausted with probability at most $\mathrm e^{-8\lceil\log(\lambda+2)\rceil^2}$ given what precedes it, and each unit and field draw with negligible probability given what precedes it (\Cref{lem:samplers}); outside these events the output of $\mathsf{Sim}_\lambda$ is that of its run with exact draws (\Cref{lem:samplers}(f)).
\end{proof}

\begin{lemma}[One step of the chain]\label{lem:chain-step}\leanref{lem:chain-step}
Let $L=L(\lambda)$ be a polynomial, and consider the $\lambda$ at which the parameter tests pass. For each such $\lambda$, let $1\le\mathfrak h\le\mathfrak h_{\max}$ and $b\in\{0,1\}$.
\begin{enumerate}[label=(\alph*)]
\item If $\mathsf v_{\mathfrak h}$ is a ciphertext under a modulus $N$ with plaintext $\mu$, there is a circuit $\mathsf{Sim}_\lambda$ as in \Cref{lem:paillier-hybrid} such that $\mathsf{Hyb}^b_{\mathfrak h}$ and $\mathsf{Hyb}^b_{\mathfrak h-1}$ are, up to the order of the components and a negligible statistical distance, $(N,\mathsf{aux},\Enc_N(\mu))$ and $(N,\mathsf{aux},\upsilon)$ of that lemma.
\item If $\mathsf v_{\mathfrak h}$ is a masked exponent $\by_r$, there is a circuit $\mathsf{Sim}_\lambda$ as in \Cref{lem:mask-hybrid}, for $r_\lambda=r$, such that $\mathsf{Hyb}^b_{\mathfrak h}$ and $\mathsf{Hyb}^b_{\mathfrak h-1}$ are, up to the order of the components and a negligible statistical distance, $(\mathsf{aux},\bA_r,\bA_r\bff_r+\bx)$ and $(\mathsf{aux},\bA_r,\bu)$ of that lemma.
\end{enumerate}
The polynomial that bounds the size of $\mathsf{Sim}_\lambda$ and the negligible function depend on $L$, but not on $\mathfrak h$ or $b$.
\end{lemma}

\begin{proof}
In both hybrids the values after $\mathsf v_{\mathfrak h}$ are uniform. So by \Cref{lem:chain}, the secret that hides $\mathsf v_{\mathfrak h}$ is used only by $\mathsf v_{\mathfrak h}$ and by earlier values of its group that it hides. The circuits $\mathsf{Sim}_\lambda$ below use the capped samplers. If one of their prime samplers is exhausted, which leaves a modulus without factors, a circuit $\mathsf{Sim}_\lambda$ outputs fixed auxiliary values of the prescribed length, together with $\mu=0$ or $\bx=\mathbf 0$ as its step requires, which is a legal output for every input modulus and every field; detecting the exhaustion takes polynomially many gates. Otherwise it outputs what is described below. It samples at most the values of one view, with at most $2(L+1)(\Gamma+1)$ runs of the prime sampler and at most as many unit and field draws as $\KeyGen$, $\Enc$ and the uniform values $\mathsf v_{\mathfrak h+1},\dots,\mathsf v_{\mathfrak h_{\max}}$ need together. So one polynomial, which depends on $L$ but not on $\mathfrak h$ or $b$, bounds its size and its number of draws; by \Cref{lem:exact-draws}(b), applied with this polynomial, its output is then within negligible statistical distance, with one negligible function for all $\mathfrak h$ and $b$, of the output of its run with exact draws, which we describe.

(a) Let $\mathsf{Sim}_\lambda(N)$ sample, at every other place, the moduli with their factors, the masks and the matrices, and the values $\mathsf v_1,\dots,\mathsf v_{\mathfrak h-1}$ (those under $N$ as fresh encryptions of their plaintexts, which depend only on secrets that $\mathsf{Sim}_\lambda$ sampled), and uniform $\mathsf v_{\mathfrak h+1},\dots,\mathsf v_{\mathfrak h_{\max}}$. In $\mathsf{Hyb}^b_{\mathfrak h}$ the value $\mathsf v_{\mathfrak h}$ is $\Enc_N(\mu)$ with a randomizer sampled at its own place, and in $\mathsf{Hyb}^b_{\mathfrak h-1}$ it is a uniform unit sampled at its own place; given $N$, this randomizer and this unit are uniform and independent of everything that $\mathsf{Sim}_\lambda$ samples, as \Cref{lem:paillier-hybrid} requires.

(b) Let $\mathsf v_{\mathfrak h}$ be $\by_r$ in the transition key leaving $N_{\iota,h}$, and let $\mathsf{Sim}_\lambda$ sample everything except the pair $(\bA_r,\bff_r)$ sampled at the place of $\mathsf v_{\mathfrak h}$, including the factors of $N_{\iota,h}$ and hence $\bx$; then $\mathsf{Hyb}^b_{\mathfrak h}$ and $\mathsf{Hyb}^b_{\mathfrak h-1}$ are $(\mathsf{aux},\bA_r,\bA_r\bff_r+\bx)$ and $(\mathsf{aux},\bA_r,\bu)$, up to the order of the components.
\end{proof}

\begin{theorem}[Security of the levelled scheme]\label{thm:levelled-secure}\leanref{thm:levelled-secure}
Let $(\alpha,\theta,\delta')$ be a template for $(\epsD,\delta,\epsL)$, and assume \Cref{asm:dcr} with exponent $\epsD$ and \Cref{asm:lpn} with time exponent $\epsL$ and noise exponent $\delta$. Then the levelled scheme of \Cref{cons:levelled} is IND-CPA secure with the evaluation key public: for every polynomial $L=L(\lambda)$ and every non-uniform adversary $\mathcal A$ of polynomial size,
\[
\big|\Pr[\mathcal A(\pk,\evk,\Enc(\pk,0))=1]-\Pr[\mathcal A(\pk,\evk,\Enc(\pk,1))=1]\big|\le\negl(\lambda),
\]
where $(\pk,\evk,\sk)\gets\KeyGen(1^\lambda,1^L)$. The proof uses \Cref{asm:dcr,asm:lpn} only, along the chain of \Cref{lem:chain}.
\end{theorem}

\begin{proof}
Fix $L$ and $\mathcal A$. For all sufficiently large $\lambda$ the scheme is on its ordinary branch, by \ref{it:sec-tests}, and we consider only such $\lambda$. By \Cref{lem:exact-draws}(a), changing $\mathsf{View}_b$ by negligible statistical distance, we may assume exact draws. Then $\mathsf{Hyb}^b_{\mathfrak h_{\max}}$ is the view, and $\mathsf{Hyb}^b_0$ does not depend on $b$; so the advantage of $\mathcal A$ is at most $\sum_b\sum_{\mathfrak h}\Delta^b_{\mathfrak h}$. For a ciphertext $\mathsf v_{\mathfrak h}$, \Cref{lem:chain-step}(a) and \Cref{lem:paillier-hybrid} give $\Delta^b_{\mathfrak h}\le2^{-(2t-2)^{\epsD}}+\negl(\lambda)$; for a masked exponent, \Cref{lem:chain-step}(b) reduces $\Delta^b_{\mathfrak h}$ to the difference of \Cref{lem:mask-hybrid}, which applies (under \Cref{asm:lpn}, by \Cref{app:amplification}).

\emph{Counting.} Since $\mathfrak h_{\max}$ is polynomial in $\lambda$ (\Cref{lem:param-asymptotics}(a), $J<2(\lambda+2)$), an advantage at least $1/\pi_2(\lambda)$ for infinitely many $\lambda$ gives, as the passage to exact draws costs only a negligible amount, an advantage at least $1/(2\pi_2(\lambda))$ on the views with exact draws for infinitely many $\lambda$, and hence, for infinitely many $\lambda$, a step $\mathfrak h_\lambda$ of one fixed kind with $\Delta^{b_\lambda}_{\mathfrak h_\lambda}\ge1/(4\mathfrak h_{\max}\pi_2(\lambda))$, contradicting \Cref{lem:paillier-hybrid} for a ciphertext and \Cref{lem:mask-hybrid}, with the circuits $\mathsf{Sim}_\lambda$ of \Cref{lem:chain-step} for $\mathfrak h_\lambda$, completed arbitrarily at the other $\lambda$, for a masked exponent.
\end{proof}

\subsection{Proof of \texorpdfstring{\Cref{thm:p1-levelled}}{the levelled theorem of Part I}}\label{sec:p1-sec-main}

\begin{proof}[Proof of \Cref{thm:p1-levelled}]
Let $\epsD,\epsL,\delta$ and $\theta$ be as in \Cref{thm:p1-levelled}: $\min(\epsD,\epsL)>(1-\delta)/2$, and $\theta\ge1$ is rational with $1/\epsD<\theta<2/(1-\delta)$. By \Cref{lem:window} there are rational numbers $\alpha$ and $\delta'$ such that $(\alpha,\theta,\delta')$ is a template for $(\epsD,\delta,\epsL)$; explicitly, any rational $\alpha$ with $\max(\theta,1/\epsL,1/(1-\delta))<\alpha<2/(1-\delta)$ and any rational $\delta'$ with $\max(0,1-2/\alpha)<\delta'\le\delta$ will do. (At $\epsD=\epsL=3/10$, $\delta=3/5$ and $\theta=4$, this allows $\alpha=9/2$ and $\delta'=3/5$, the example template of \Cref{def:params}.)

Consider the scheme of \Cref{cons:levelled} with the parameters of \Cref{def:params} at this template. It is a public-key levelled homomorphic encryption scheme for Boolean circuits, and by \Cref{thm:levelled-correct} it has properties (i), (iii) and (iv) of \Cref{thm:p1-levelled}. By \Cref{thm:levelled-secure}, under \Cref{asm:dcr,asm:lpn} it has property (ii); its proof uses only these two assumptions, through hybrids along the acyclic chain of secrets of \Cref{lem:chain}.
\end{proof}

\section{Unbounded depth from a key cycle of DCR and LPN}\label{sec:p1-cycle}

In the levelled scheme the depth bound enters key generation only through the length of the chain of keys. In this section we close the chain into a cycle on a single modulus $N$, with one transition key from $N$ to itself, and prove \Cref{thm:p1-fhe}. The lemmas of \Cref{sec:p1-setup,sec:p1-read,sec:p1-gates} hold for every fixed transition key and allow $N'=N$, so we apply them unchanged and prove only what is specific to the closed scheme.

In \Cref{sec:p1-cycle-setup} we fix the parameters and define closed keys. \Cref{sec:p1-cycle-scheme} defines the scheme, in which every lane derives its own encryptions of the key bits. \Cref{sec:p1-cycle-correct} proves correctness for one lane (\Cref{lem:closed-lane}), for one evaluation (\Cref{lem:closed-correct}) and over many hops (\Cref{lem:multihop}). \Cref{sec:p1-cycle-security} states the key-cycle assumption, a circular variant of DCR and LPN, proves \Cref{thm:p1-fhe}, and shows that the part of the assumption without the monomial encryptions follows from DCR and LPN. \Cref{sec:p1-cycle-evidence} summarizes what we know about the assumption, and \Cref{app:kdm} proves an implication to exponent-bit circular security that the theorem does not use.

\subsection{Setup}\label{sec:p1-cycle-setup}

\paragraph{Parameters.} Throughout this section we fix $\epsD,\epsL,\delta$ and $\theta$ as in \Cref{thm:p1-levelled}, a template $(\alpha,\theta,\delta')$ that satisfies the exponent conditions of \Cref{def:params} for them (it exists by \Cref{lem:window}), and all parameters of \Cref{def:params} at that template. This is the parameter set of \Cref{thm:p1-levelled}, and \Cref{thm:p1-fhe} is stated for it. We keep all the parameter tests of \Cref{def:setup-tests}. None of them involves a depth bound, and they fail for only finitely many $\lambda$ (\Cref{lem:param-asymptotics}). We write $d_r$, $\tau_r$ and $w_r$ for the mask width, the replacement rate and the weight cap that \Cref{def:params} assigns to the prime $r\in\Rset$, and $\Xi=2^{14}HK_*|\Rset|$ as there.

\paragraph{Interval failures.} The correctness bounds below use one bound for every lifted read. By the choice of $W_r$ in \Cref{def:params}, $W_r-(r-1)/2\ge r\sqrt{(7/20)\,w_r\lceil\log\Xi\rceil}$ for every $r\in\Rset$. So, by \Cref{lem:interval-failure}, a lifted read at $r$ whose coins are fresh and uniform violates its interval event, conditional on everything computed before it, with probability at most
\begin{equation}\label{eq:p1-cycle-read}
2\exp\Big(-\frac{2(W_r-(r-1)/2)^2}{w_rr^2}\Big)\le2\exp\Big(-\frac7{10}\lceil\log\Xi\rceil\Big)<\frac2\Xi\qquad\Big(\text{as }\tfrac7{10}\log\mathrm e>1\Big).
\end{equation}

\paragraph{Monomials.} We use the indicator variables $z_{r,j,a}$, the monomials $z_I$, the true point $\bz(\bff)$ of a mask $\bff$, and the dictionary $\mathcal I$ of \Cref{def:dictionary}, with $J=|\mathcal I|$. For definiteness we order the indicator variables lexicographically by $(r,j,a)$, and $\mathcal I$ first by size and then lexicographically; any fixed public order would do. As in \Cref{def:transition-key}, $\bx\in\{0,1\}^{4t}$ always denotes the bits of $D^{(Q)}_N$, so that $D^{(Q)}_N=\sum_{i<4t}x_i2^i$, where $Q$ is the product of the CRT primes.

\begin{definition}[Closed key]\label{def:closed-key}\leanref{def:closed-key}
A \emph{closed key} is a transition key from a modulus $N$ to the same modulus $N$, in the sense of \Cref{def:transition-key}: for each $r\in\Rset$ a matrix $\bA_r\in\F_r^{4t\times d_r}$ and the masked exponent $\by_r=\bA_r\bff_r+\bx$, where $\wt(\bff_r)\le w_r$, and for each $I\in\mathcal I$ a unit $\Enc_N(z_I)$ modulo $N^2$ whose plaintext is $z_I(\bff)$.
\end{definition}

\subsection{The closed scheme}\label{sec:p1-cycle-scheme}

The scheme has one modulus $N$, and its evaluation key is one transition key from $N$ to itself. $\Eval$ runs the decryption circuit of the levelled scheme lane by lane as in \Cref{cons:levelled}, with every slot going through this transition key. It uses the lane counts $\nu_L$ and $\nu$ of \Cref{def:params}. A bundle of $\mathsf n$ lanes is written as a word of $4t\mathsf n$ bits, each lane an integer in $[0,N^2)$ written with $4t$ bits; a fresh ciphertext has one lane, and an output of $\Eval$ has $\nu$.

\begin{construction}[The closed scheme]\label{cons:closed}\leanref{cons:closed}
The parameters are those fixed at the start of this section. Every algorithm receives $1^\lambda$ and first computes the parameters and the parameter tests at $\lambda$, other than the dictionary $\mathcal I$, which $\KeyGen$ and $\Eval$ enumerate once the tests pass. If a parameter test of \Cref{def:setup-tests} fails at $\lambda$, all four algorithms are those of the clear branch of \Cref{cons:levelled}: bits are sent, and circuits evaluated, in the clear, and $\Dec$ and $\Eval$ read only the first bit of each input word (an empty word is read as $0$). Otherwise the algorithms are as follows. Every sampler is the corresponding capped sampler of \Cref{lem:samplers}, and every coin is fresh.

\textbf{KeyGen.} On input $1^\lambda$:
\begin{enumerate}
\item Sample distinct $t$-bit primes $p,q$ and set $N=pq$. If the prime sampler is exhausted, output dummy keys, with which $\Enc$ and $\Eval$ output $4t$ and $4t\nu$ zeros and $\Dec$ outputs $0$, as in \Cref{cons:levelled}.
\item Let $\bx$ be the bits of $D^{(Q)}_N$. For each $r\in\Rset$, sample $\bA_r$ uniformly in $\F_r^{4t\times d_r}$ and $\bff_r$ with independent coordinates of law $\Drep_{\tau_r}$; if $\wt(\bff_r)>w_r$, replace $\bff_r$ by $\mathbf 0$; set $\by_r=\bA_r\bff_r+\bx$.
\item For each $I\in\mathcal I$, compute $\Enc_N(z_I)=\Enc_N(z_I(\bff))$ with a fresh randomizer.
\item Output $\pk=N$, $\evk=(N,(\bA_r,\by_r)_{r\in\Rset},(\Enc_N(z_I))_{I\in\mathcal I})$, written as in \Cref{asm:cycle}, and $\sk=(p,q)$.
\end{enumerate}
\textbf{Enc.} On input $\pk$ and a bit $b$, output the bundle with the single lane $\Enc_N(\lfloor N/2\rfloor b)$.

\textbf{Dec.} On input $\sk$ and a word, read at most its first $4t\nu+1$ bits. If the word has $4t$ or $4t\nu$ bits, cut it into $1$ or $\nu$ integers of $4t$ bits, compute the decoded bit of every entry that is less than $N^2$ and a unit modulo $N^2$, count every other entry as $0$, and output the majority of these bits, with ties going to $0$. On a word of any other length, output $0$.

\textbf{Eval.} On input $\evk$, a circuit $C$ with $\ell$ inputs (\Cref{sec:prelims}; we also allow gates with a constant output), and bundles $\mathbf c_1,\dots,\mathbf c_\ell$:
\begin{enumerate}
\item Read at most the first $4t\nu+1$ bits of each input word $\mathbf c_i$. If the word has $4t$ or $4t\nu$ bits and each of its blocks of $4t$ bits is an integer less than $N^2$, it is the bundle of input $i$, with $1$ or $\nu$ lanes; otherwise replace it by $(\bar c_0)$, where $\bar c_b=(1+N)^{\lfloor N/2\rfloor b}\bmod N^2$. A constant gate $b$ is read as the bundle $(\bar c_b)$.
\item Append an identity gate to the output wire of $C$, which may also be an input wire or a constant gate. Number the NAND and identity gates on which the new output depends $1,\dots,\sigma$ in a topological order, so that gate $\sigma$ is the appended one; then $1\le\sigma\le|C|+1$. Let $L_\sigma=\lceil\log(\sigma+1)\rceil$.
\item For $\varsigma=1,\dots,\sigma$, compute the bundle of gate $\varsigma$. It has $\nu_{L_\sigma}$ lanes if $\varsigma<\sigma$ and $\nu$ lanes if $\varsigma=\sigma$, and each lane is an independent run of the closed lane below on the operand bundles of gate $\varsigma$: input bundles, constant bundles or bundles of earlier gates.
\item Output the bundle of gate $\sigma$.
\end{enumerate}
\textbf{Closed lane.} On a gate type (NAND or identity) and its operand bundles:
\begin{enumerate}
\item From each operand bundle, select $33$ lanes uniformly and independently, with replacement.
\item For each selected lane $c$, compute $c'=\res{c^{\res{Q^{-1}}{N}}}{N^2}$ and $c'_i=\res{c'^{2^i}}{N^2}$ for $i<4t$. Form the circuit $\mathcal L$ of \Cref{lem:dec-circuit}(b) for this gate and these selected lanes, with the public constants $c'_i$ in place of $\res{c^{2^i}}{N^2}$.
\item For each $i<4t$, compute a derived encryption $\hat c_i$ of $x_i$ (\Cref{lem:derived-bits}), with fresh coins for every $i$.
\item Evaluate $\mathcal L$ slot by slot as in \Cref{cons:levelled}, with $\hat c_0,\dots,\hat c_{4t-1}$ as its private inputs, every slot (\Cref{def:slot}) going through the transition key from $N$ to $N$ in $\evk$, with fresh coins at every read. Output the ciphertext of the output wire.
\end{enumerate}
\end{construction}

Compared with \Cref{cons:levelled}, the closed scheme has one modulus and one transition key, read at every slot of every lane, of every gate and of every call to $\Eval$. It publishes no encryption of a bit of $D_N$ or of $D^{(Q)}_N$; every lane derives its own. Operands are raised to the power $\res{Q^{-1}}{N}$ before they are decoded. The circuit $C$ is not levelized: every bundle is under the same modulus, so the gates can be processed in any topological order. The number of internal lanes depends on the number $\sigma$ of gates, not on a depth. Finally, $\Eval$ treats fresh ciphertexts, constants and outputs of earlier calls alike: an operand lane enters a closed lane only through the public constants $c'_i$.

\subsection{Correctness}\label{sec:p1-cycle-correct}

The correctness proof has three tiers. Inside one lane, the derived encryptions of the key bits are exact except with a small probability (\Cref{lem:derived-bits}), the decryption circuit decodes with the bits of $D^{(Q)}_N$ (\Cref{lem:decode-dq}), and with the lemmas of \Cref{sec:p1-gates} the lane outputs the value of its decryption circuit at $\bx$ except with probability below $1/1024$ (\Cref{lem:closed-lane}). Across the lanes of a gate, the lanes are independent given the history, so majorities make one call to $\Eval$ correct except with probability $2^{-\log^2\lambda}$ (\Cref{lem:lane-votes-generic,lem:closed-correct}). Across calls, the errors add (\Cref{lem:multihop}). Every bound in this subsection holds for every closed key, over the coins of $\Eval$ (in \Cref{lem:multihop}, also of $\KeyGen$ and $\Enc$); no computational assumption is used.

\begin{lemma}[Derived encryptions of the key bits]\label{lem:derived-bits}\leanref{lem:derived-bits}
Fix a closed key (\Cref{def:closed-key}) and $i<4t$. Let $Y$ be the lifted read at the prime $3$ of the $i$-th unit vector $\mathbf 1_{\{i\}}\in\F_3^{4t}$, with fresh coins (\Cref{sec:p1-read}). Let $\psi_I$, for $I\in\mathcal I$, be the coefficients that \Cref{lem:poly} gives for the residue polynomial $\chi_{3,1}(Y)$, and let
\[
\hat c_i=\prod_{I\in\mathcal I}\Enc_N(z_I)^{\res{\lfloor N/2\rfloor\psi_I}{N}}\bmod N^2 .
\]
\begin{enumerate}[label=(\alph*)]
\item For every value of the coins, the coefficients $\psi_I$ are integers, and $\hat c_i$ is a unit whose plaintext is $\res{\lfloor N/2\rfloor\,\chi_{3,1}(Y)(\bz(\bff))}{N}$.
\item On the interval event $|Y(\bz(\bff))|\le W_3$, $\hat c_i$ has the plaintext $\lfloor N/2\rfloor x_i$ of a clean bit encryption of $x_i$, and its phase error is $x_i/(2N)\le1/(2N_*)$.
\item If the coins are uniform, then, conditional on everything computed before they are drawn, the interval event fails with probability at most $2\exp(-2(W_3-1)^2/(9w_3))$, which is less than $2/\Xi$.
\end{enumerate}
\end{lemma}

We call $\hat c_i$ a \emph{derived encryption} of $x_i$. (We use the prime $3$ because it is the smallest in $\Rset$; any $r\in\Rset$ would do, since a residue modulo $r\ge3$ determines a bit.)

\begin{proof}\emergencystretch=1em%
We use the lifted read, the residue polynomial and the interval bound of \Cref{sec:p1-read}, with $\bomega=\mathbf 1_{\{i\}}$ and $r=3$.

(a) $\chi_{3,1}(Y)$ is a multilinear polynomial with integer coefficients and degree at most $2W_3$ in the indicator variables of the prime $3$, and it has no other variables (\Cref{lem:residue-poly}(b)). Its degree is within the bound $4W_3$ of \Cref{lem:poly}, which gives integer coefficients $\psi_I$, $I\in\mathcal I$, such that $\sum_{I\in\mathcal I}\psi_Iz_I(\bff)=\chi_{3,1}(Y)(\bz(\bff))$ for every mask with $\wt(\bff_r)\le w_r$ for all $r$, in particular for the mask of the closed key. Every $\Enc_N(z_I)$ with $I\in\mathcal I$ is a unit of the key with plaintext $z_I(\bff)$, so \Cref{lem:paillier}(d) gives the plaintext $\res{\sum_{I}\lfloor N/2\rfloor\psi_Iz_I(\bff)}{N}=\res{\lfloor N/2\rfloor\,\chi_{3,1}(Y)(\bz(\bff))}{N}$.

(b) The inner product of $\mathbf 1_{\{i\}}$ with $\bx$ is $x_i$, so on the interval event \Cref{lem:residue-poly}(c) gives
\[
\chi_{3,1}(Y)(\bz(\bff))=[x_i\equiv1\pmod 3]=x_i\qquad(x_i\in\{0,1\}\text{ and }0\not\equiv1\pmod3).
\]
By (a) the plaintext is $\lfloor N/2\rfloor x_i<N$. This is the plaintext of the clean bit encryption of $x_i$, so the phase error is $x_i/(2N)\le1/(2N_*)$ by \Cref{lem:paillier}(e).

(c) This is \Cref{lem:interval-failure} for this read, at the prime $r=3$, where $(r-1)/2=1$; the last bound is \eqref{eq:p1-cycle-read}.
\end{proof}

\begin{remark}[Why every lane derives its own key bits]\label{rem:per-lane}\leanref{rem:per-lane}
By \Cref{lem:derived-bits}(c), a derivation fails with probability less than $2/\Xi$. This is small, but $\Xi$ is polynomial in $t$, so the bound is only $1/\polylog(\lambda)$, not negligible: a derived encryption cannot be treated as an exact encryption of a key bit. If one derived encryption were shared by all lanes of a gate, this bound alone would not justify the amplification over the lanes, since it would bound the failure of a read common to all of them only by $2/\Xi$. With a fresh derivation in every lane, each lane is a function of the history and of its own coins, so the lanes of a gate are independent given the history, and a failed derivation costs one lane (\Cref{lem:closed-correct}). Sharing derivations across gates, but not across the lanes of a gate, would keep the lanes of one gate independent but would correlate different gates; we do not analyse it. The cost of fresh derivations is $4t$ further reads per lane, which fit into the budget behind $W_r$ (\Cref{lem:closed-lane}).
\end{remark}

\begin{lemma}[Decoding with the bits of $D^{(Q)}_N$]\label{lem:decode-dq}\leanref{lem:decode-dq}
Let $\lambda$ be such that all parameter tests pass, and let $N$ be the modulus of a closed key. For a unit $c$ modulo $N^2$ with plaintext $\mu$, let $c'=\res{c^{\res{Q^{-1}}{N}}}{N^2}$ and $c'_i=\res{c'^{2^i}}{N^2}$ for $i<4t$. Then the integer $X'=\prod_{i<4t}(c'_i)^{x_i}$ satisfies
\[
0<X'<2^{16t^2}\qquad\text{and}\qquad X'\equiv1+N\mu\pmod{N^2}.
\]
Consequently, for the list $\mathbf c'=(c'_0,\dots,c'_{4t-1})$, $\mathrm{dec}_{N,\mathbf c'}(\bx)$ (\Cref{lem:dec-circuit}) is the decoded bit of $c$: a circuit of \Cref{lem:dec-circuit}(b) that has the public constants $c'_i$ in place of $\res{c^{2^i}}{N^2}$ as one of its lists, run on the private input $\bx$ in place of the bits of $D_N$, takes the decoded bit of $c$ as the argument of its majority for that list.
\end{lemma}

\begin{proof}
We first check that $\res{Q^{-1}}{N}$ exists: every CRT prime is at most $K_*<2^{t-1}\le\min(p,q)$ (\Cref{def:transition-params}), so $\gcd(Q,N)=1$. By \Cref{lem:paillier}(d), $c'$ is a unit with plaintext $\res{\res{Q^{-1}}{N}\mu}{N}$, and by \Cref{lem:paillier}(c)
\[
X'\equiv c'^{\sum_ix_i2^i}=c'^{D^{(Q)}_N}\equiv1+N\res{Q\res{Q^{-1}}{N}\mu}{N}=1+N\mu\pmod{N^2}.
\]
Every $c'_i$ is a unit, hence an integer in $[1,N^2)$, so $0<X'\le(N^2-1)^{4t}<2^{16t^2}$ because $N<2^{2t}$.

By definition (\Cref{lem:dec-circuit}), for the list $\mathbf c'=(c'_0,\dots,c'_{4t-1})$ of integers in $[0,N^2)$, $\mathrm{dec}_{N,\mathbf c'}(\bx)=1$ exactly when $1+N\lceil N/4\rceil\le\res{X'}{N^2}\le1+N\lfloor3N/4\rfloor$. As $0<1+N\mu<N^2$, $\res{X'}{N^2}=1+N\mu$, so this holds exactly when $\lceil N/4\rceil\le\mu\le\lfloor3N/4\rfloor$, and $\mathrm{dec}_{N,\mathbf c'}(\bx)$ is the decoded bit of $c$. \Cref{lem:dec-circuit}(b) holds for all lists of integers in $[0,N^2)$, so it applies with $\mathbf c'$ as one of its lists: on the input $\bx$, the circuit it gives computes the function of \Cref{lem:dec-circuit}(b) in which the argument $\mathrm{dec}_{N,\mathbf c'}(\bx)$ of the majority for this list is the decoded bit of $c$.
\end{proof}

The raise to $\res{Q^{-1}}{N}$ is necessary: without it, the same product is congruent to $1+N\res{Q\mu}{N}$, which can decode a wrong plaintext (it does not for $\mu=0$). It is computed in the clear, outside the circuit, so the circuit of \Cref{lem:dec-circuit} is used unchanged, with its depth $\Gamma$ and its bound $H$ on slot invocations.

\begin{lemma}[One closed lane]\label{lem:closed-lane}\leanref{lem:closed-lane}
Fix a $\lambda$ at which all parameter tests pass, a closed key, the operand bundles of a gate, and the selections of one closed lane; this fixes the lane's circuit $\mathcal L$. Over the remaining coins of the lane, its output is a unit whose decoded bit is $\mathcal L(\bx)$, except with probability less than $1/1024$.
\end{lemma}

\begin{proof}
The parameters are admissible (\Cref{lem:admissible}), so the lemmas of \Cref{sec:p1-setup,sec:p1-read,sec:p1-gates} apply to the closed key. Besides the selections, the lane consists of $4t$ derivations and a run of $\mathcal L$, a circuit with $\Gamma$ levels, $4t$ inputs and gate count at most $H$ (\Cref{lem:dec-circuit}(b)), slot by slot through the closed key. Let $\mathcal F_1$ be the event that some lifted read of the lane violates its interval event, and $\mathcal F_2$ the event that some capped draw of a lift coin of the lane is exhausted. We claim that $\Pr[\mathcal F_1\cup\mathcal F_2]<5/8192$, which is less than $1/1024$, and that outside $\mathcal F_1\cup\mathcal F_2$ the conclusion holds.

\emph{Reads.} A slot makes at most $2K|\Rset|$ lifted reads (\Cref{def:slot,def:decryption-poly}), so the lane makes at most $2HK|\Rset|+4t\le3HK_*|\Rset|=3\cdot2^{-14}\Xi$ of them, as $K\le K_*$ and $4t\le K_*=2^{14}t^2$. With exact lift coins, each violates its interval event with probability less than $2/\Xi$, conditional on everything computed before it (\eqref{eq:p1-cycle-read}; for a derived read, \Cref{lem:derived-bits}(c)). So, with exact coins, some read violates its interval event with probability less than $6\cdot2^{-14}=3/8192$.

\emph{Capped draws.} A read at $r$ draws $d_r(r-1)$ lift coins, so a slot draws at most $2KV$ of them and a derivation $2d_3\le V$; the lane draws at most $2HKV+4tV\le3HK_*V$. Each is exhausted with probability less than $2^{-t^2}$ (\Cref{lem:samplers}(c)), so $\Pr[\mathcal F_2]<3HK_*V\cdot2^{-t^2}<1/4096$ by test (10). Couple every capped draw with an exact one (\Cref{lem:samplers}(f)); outside $\mathcal F_2$ the lane is its run with exact coins, so $\Pr[\mathcal F_1\setminus\mathcal F_2]<3/8192$, and $\Pr[\mathcal F_1\cup\mathcal F_2]<2/8192+3/8192=5/8192$.

\emph{Outside $\mathcal F_1\cup\mathcal F_2$.} Every derived read satisfies its interval event, so each $\hat c_i$ is a unit with plaintext $\lfloor N/2\rfloor x_i$, which encrypts $x_i$ with phase error at most $1/(2N_*)$ (\Cref{lem:derived-bits}(b)). Every read of the run of $\mathcal L$ satisfies its interval event, and test (9) gives $E_\Gamma\le1/32$ (\Cref{sec:p1-gates}). So \Cref{lem:recurrence}, with every modulus of the chain equal to $N$, shows that the output is a unit that encrypts $\mathcal L(\bx)$ with phase error at most $1/32$, and that its decoded bit is $\mathcal L(\bx)$.
\end{proof}

A bundle under a modulus $M$ is \emph{good} for a bit $b$ if at least $7/8$ of its lanes are units modulo $M^2$ whose decoded bit is $b$; a lane that is not such a unit is \emph{wrong} for $b$. This is the notion of \Cref{lem:lanes}, where every lane is a unit; here a lane that is not a unit counts as wrong. Fresh ciphertexts $\Enc_N(\lfloor N/2\rfloor b)$ and the constants $(\bar c_b)$ are good singletons for $b$, since their phase error is at most $1/(2N)$, and $\Dec$ returns $b$ on every bundle that is good for $b$, since $7/8>1/2$. For a closed key, every ciphertext that $\Enc$ or $\Eval$ produces is a unit.

\Cref{lem:lane-votes-generic} turns a bound on single lanes into a bound for a whole evaluation, by charging a failure to the first gate whose bundle is not good. The next lemma checks its hypotheses for the closed scheme.

\begin{lemma}[Correctness of one evaluation]\label{lem:closed-correct}\leanref{lem:closed-correct}
Fix a closed key, a $\lambda$ at which all parameter tests pass, a circuit $C$ with $\ell$ inputs, and bundles $\mathbf c_1,\dots,\mathbf c_\ell$ of $1$ or $\nu$ lanes that are good for bits $\mu_1,\dots,\mu_\ell$. Let $\sigma$ be the number of gates that $\Eval$ processes. Then, over the coins of $\Eval$,
\[
\Pr\big[\Eval(\evk,C,\mathbf c_1,\dots,\mathbf c_\ell)\text{ is not good for }C(\mu_1,\dots,\mu_\ell)\big]\le2^{-\log^2\lambda}.
\]
The bound holds for every circuit, whatever its size, its depth and its number of inputs.
\end{lemma}

\begin{proof}
Number the gates $1,\dots,\sigma$ as in $\Eval$; the last is the appended identity gate, so $\sigma\ge1$, and its value on $\boldsymbol\mu=(\mu_1,\dots,\mu_\ell)$ is $C(\boldsymbol\mu)$. We apply \Cref{lem:lane-votes-generic} to the computation of the bundles of gates $1,\dots,\sigma$ under $N$, for the circuit formed by the inputs, the constant gates and these gates, which has the same values; a lane of gate $\varsigma$ is correct if it is not wrong for the value of gate $\varsigma$. The bundles of $\Eval$ have $\nu_{L_\sigma}$ lanes for $\varsigma<\sigma$ and $\nu$ for $\varsigma=\sigma$, and every operand of a gate is an input bundle, good by hypothesis, a constant bundle $(\bar c_b)$, which is good, or the bundle of an earlier gate. It remains to check the hypothesis on the lanes. Fix $\varsigma$, let $\mathcal T_\varsigma$ consist of everything computed before gate $\varsigma$ (the inputs, and the coins and outputs of gates $1,\dots,\varsigma-1$), and condition on $\mathcal T_\varsigma$ such that the operand bundles of gate $\varsigma$ are good for their values.

\emph{Independence.} Each lane of gate $\varsigma$ is a function of the key, of the operand bundles, which $\mathcal T_\varsigma$ fixes, and of its own coins: its selections, the coins of its $4t$ derived reads, and the coins of all reads in its slots. These blocks of coins are disjoint for different lanes, independent of each other and independent of $\mathcal T_\varsigma$. So, given $\mathcal T_\varsigma$, the lanes of gate $\varsigma$ are independent. (This is where the fresh derivations of \Cref{rem:per-lane} are needed.)

\emph{One lane.} Consider an operand of gate $\varsigma$ whose bundle is good for its value $b$. By \Cref{lem:majority-selections}, with $\mathsf a=7/8$ and $\mathsf k=33$, at least $17$ of the $33$ selections from it are wrong for $b$ with probability at most $\exp(-2\cdot33(1/2-1/8)^2)<10^{-3}$. Otherwise at least $17$ selected lanes are units with decoded bit $b$, and by \Cref{lem:decode-dq} their decoders in the lane's circuit $\mathcal L$ take the value $b$ at $\bx$; so the majority for that operand is $b$. Hence, outside an event of probability at most $2\cdot10^{-3}$, $\mathcal L(\bx)$ is the value of gate $\varsigma$. Conditional on the selections, \Cref{lem:closed-lane} shows that the output of the lane is a unit with decoded bit $\mathcal L(\bx)$ except with probability less than $1/1024$. So each lane is wrong with probability at most $2\cdot10^{-3}+1/1024<1/100$.

\emph{The numbers.} With lanes that are correct with probability at least $99/100$ and bundles that are good when at least $7/8$ of their lanes are correct, \Cref{lem:lane-votes-generic} bounds the probability that the bundle of gate $\sigma$ is not good for its value by
\[
(\sigma-1)\,\mathrm e^{-2\nu_{L_\sigma}(99/100-7/8)^2}+\mathrm e^{-2\nu(99/100-7/8)^2}\le(\sigma-1)\,\mathrm e^{-\nu_{L_\sigma}/38}+\mathrm e^{-\nu/38},
\]
since $2(0.115)^2=0.02645\ge1/38$. By definition $\nu_{L_\sigma}\ge4096(L_\sigma+v^2+1)$ and $\nu\ge4096(v^2+1)$, and $4096/38>107$. Since $\ln(\sigma-1)<L_\sigma$ (the term vanishes for $\sigma=1$), we get $(\sigma-1)\mathrm e^{-\nu_{L_\sigma}/38}\le\mathrm e^{L_\sigma-107(L_\sigma+v^2+1)}\le\mathrm e^{-107(v^2+1)}$, and likewise $\mathrm e^{-\nu/38}\le\mathrm e^{-107(v^2+1)}$. Finally $2\mathrm e^{-107(v^2+1)}\le2^{-v^2}\le2^{-\log^2\lambda}$.
\end{proof}

The number of internal lanes grows with $\log\sigma$ so that the bound is uniform in the circuit: a fixed number of lanes would give a bound growing linearly in $\sigma$, still negligible for every polynomial $\sigma$ but not uniformly. We now let evaluated ciphertexts be evaluated again, with the strategies and values of \Cref{def:multihop}: a strategy may be unbounded, may see $\sk$, and chooses each request to $\Enc$ or $\Eval$ adaptively, on ciphertexts produced earlier.

\begin{lemma}[Multi-hop correctness]\label{lem:multihop}\leanref{lem:multihop}
Let $\lambda$ be such that all parameter tests pass, and let $\mathsf t\ge0$. For every strategy (\Cref{def:multihop}) that stops after finitely many requests, at most $\mathsf t$ of them to $\Eval$, the probability over the coins of $\KeyGen$, $\Enc$ and $\Eval$ that some produced ciphertext is not good for its value is at most $(\mathsf t+1)\,2^{-\log^2\lambda}$. In particular, $\Dec$ returns the value of every produced ciphertext, except with this probability. The bound does not depend on the circuits, their depths, or the order of the requests.
\end{lemma}

\begin{proof}
By \Cref{lem:samplers}, $\KeyGen$ outputs dummy keys with probability at most $2\mathrm e^{-8v^2}\le2^{-v^2}$. Otherwise its output is a closed key, whatever its capped samplers return: an exhausted field sampler returns $0$, which keeps $\wt(\bff_r)\le w_r$, and an exhausted unit sampler returns the unit $1$. Fix a closed key. A ciphertext produced by $\Enc(\pk,\mu)$ is a good singleton for $\mu$. Suppose that some produced ciphertext is not good for its value, and consider the first one. It is the output of a request to $\Eval$ all of whose inputs are good for their values. Conditional on everything before that request, which fixes the request, its coins are fresh, so by \Cref{lem:closed-correct} its output is not good with conditional probability at most $2^{-\log^2\lambda}$. Summing over the at most $\mathsf t$ requests to $\Eval$, by a union bound over the requests, each conditioned on the history before it, and adding the probability of dummy keys gives at most $2^{-v^2}+\mathsf t\,2^{-\log^2\lambda}\le(\mathsf t+1)2^{-\log^2\lambda}$. Finally, $\Dec$ returns $b$ on every bundle that is good for $b$.
\end{proof}

Only the bound on the failure probability accumulates over hops, linearly in the number of calls to $\Eval$. The phase error does not: every lane starts again from derived encryptions with phase error at most $1/(2N_*)$, and an operand lane enters it only as public constants, which the circuit decodes exactly whatever the phase of the operand.

\subsection{The key-cycle assumption, and the proof of \texorpdfstring{\Cref{thm:p1-fhe}}{Theorem 2}}\label{sec:p1-cycle-security}

In the IND-CPA game of the closed scheme the adversary sees $N$, the transition key from $N$ to itself and a clean bit encryption of the challenge bit under $N$; every key is used, so the hybrids of \Cref{sec:p1-security} cannot start. The key-cycle assumption says that this view hides the challenge bit. We state it with exact samplers, as a game for the parameters fixed at the start of this section; \Cref{lem:cycle-game} shows that the capped samplers of the scheme change the adversary's advantage by a negligible amount only.

\begin{assumption}[Key cycle]\label{asm:cycle}\leanref{asm:cycle}
The assumption has the template $(\alpha,\theta,\delta')$ as a parameter, and it uses the parameters of \Cref{def:params} at that template. For $b\in\{0,1\}$ and every $\lambda$ at which the parameter tests of \Cref{def:setup-tests} pass, the game $\mathsf{CYC}_b(\lambda)$ is as follows.
\begin{enumerate}
\item Sample $(p,q)$ uniformly among the ordered pairs of distinct primes in $[2^{t-1},2^t)$, and set $N=pq$. Let $\bx\in\{0,1\}^{4t}$ be the bits of $D^{(Q)}_N=\varphi(N)\res{Q\varphi(N)^{-1}}{N}$, where $Q$ is the product of the CRT primes, so that $D^{(Q)}_N=\sum_{i<4t}x_i2^i$.
\item For each $r\in\Rset$, independently: sample $\bA_r$ uniformly in $\F_r^{4t\times d_r}$, and $\bff_r\in\F_r^{d_r}$ with independent coordinates of law $\Drep_{\tau_r}$; if $\wt(\bff_r)>w_r$, set $\bff_r=\mathbf 0$; set $\by_r=\bA_r\bff_r+\bx\in\F_r^{4t}$.
\item For each $I\in\mathcal I$, set $\Enc_N(z_I)=(1+N)^{z_I(\bff)}\rho_I^N\bmod N^2$, with $\rho_I$ uniform in $\Z_{N^2}^*$, all independent.
\item Set $c^*=(1+N)^{\lfloor N/2\rfloor b}\rho^N\bmod N^2$, with $\rho$ uniform in $\Z_{N^2}^*$ and independent.
\end{enumerate}
The output of the game is $(N,(\bA_r,\by_r)_{r\in\Rset},(\Enc_N(z_I))_{I\in\mathcal I},c^*)$, where $N$ and the units are written as integers in $[0,N^2)$ with $4t$ bits, elements of $\F_r$ as integers in $[0,r)$ with $\lceil\log r\rceil$ bits, matrices row by row, the pairs $(\bA_r,\by_r)$ in increasing order of $r$, and the units $\Enc_N(z_I)$ in the order of $\mathcal I$. The \emph{advantage} of a circuit $\mathcal A$ at $\lambda$ is
\[
\Adv_{\mathsf{CYC}}(\mathcal A)=\big|\Pr[\mathcal A(\mathsf{CYC}_1(\lambda))=1]-\Pr[\mathcal A(\mathsf{CYC}_0(\lambda))=1]\big|
\]
at every $\lambda$ at which the parameter tests pass, and $0$ at every $\lambda$ at which a parameter test fails. The \emph{key-cycle assumption} at the template $(\alpha,\theta,\delta')$ states that for every family $\{\mathcal A_\lambda\}$ of non-uniform classical circuits of size polynomial in $\lambda$, the advantage $\Adv_{\mathsf{CYC}}(\mathcal A_\lambda)$ is negligible in $\lambda$.
\end{assumption}

The game is defined for all but finitely many $\lambda$ (\Cref{lem:param-asymptotics}), and the advantage is $0$ at the others, which does not affect negligibility. The output contains no encryption of a bit of $D_N$ or of $D^{(Q)}_N$. It consists of $J+2|\Rset|+2$ objects of $\polylog(\lambda)$ bits each, with $J<2(\lambda+2)$ by the parameter tests, and the adversary has size $\poly(\lambda)=2^{O(\log\lambda)}$, that is, $2^{O(t^{1/\theta})}$ in terms of the length $t=\Theta(\log^\theta\lambda)$ of the primes (\Cref{lem:param-asymptotics}). As an assumption about keys of $\polylog(\lambda)$ bits, it is therefore of sub-exponential strength when $\theta>1$, like the forms of DCR and LPN in \Cref{thm:p1-levelled}; at $\theta=1$ the adversary may have size exponential in $t$.

The key-cycle assumption implies, for the exponent $D^{(Q)}_N$, a form of the circular security of Paillier encryption for the bits of a decryption exponent, of the kind that two Paillier-based constructions of homomorphic secret sharing assume \cite[Theorem~1]{fgjs17}, \cite[Theorem~4.3]{osy21}; \Cref{rem:implies-kdm} in \Cref{app:kdm} states this with explicit losses and proves it.

\begin{lemma}[The key-cycle game and the IND-CPA experiment]\label{lem:cycle-game}\leanref{lem:cycle-game}
For every adversary $\mathcal A$, of any size, and every $\lambda$ at which the parameter tests pass, the advantage of $\mathcal A$ in the IND-CPA experiment of \Cref{cons:closed} with the evaluation key public and the advantage in the game of \Cref{asm:cycle} of $\mathcal A$ composed with the map that writes the game output in the format of that experiment (it writes $N$ twice) differ by at most $2\Delta_{\mathrm{smp}}(\lambda)$, where $\Delta_{\mathrm{smp}}(\lambda)\le2^{-(\log^2\lambda)/2}$ for all sufficiently large $\lambda$. In particular, \Cref{cons:closed} is IND-CPA secure with the evaluation key public, against non-uniform polynomial-size adversaries, if and only if the key-cycle assumption holds at its template.
\end{lemma}

\begin{proof}
In the IND-CPA experiment the adversary receives $(\pk,\evk,\Enc(\pk,b))$. This is the output $(N,(\bA_r,\by_r)_r,(\Enc_N(z_I))_I,c^*)$ of the game, with $N$ written twice, except that $\KeyGen$ and $\Enc$ use the capped samplers of \Cref{lem:samplers}. We couple the two processes as in \Cref{lem:samplers}(f), letting each capped draw use the same attempts as an exact draw. The noise branches of $\Drep_{\tau_r}$ are drawn exactly in both, from fair bits: $\tau_r$ is a power of two, and it is at most $1$ by the parameter test $\tau_r<1/8$. All other values are the same functions of the draws in both processes, so the two outputs differ only if some draw is exhausted. There are three kinds of draw:
\begin{itemize}
\item the prime sampler, exhausted for one of the two primes with probability at most $2\mathrm e^{-8v^2}$; when it is not exhausted, it outputs a uniform ordered pair of distinct $t$-bit primes, as the game does;
\item at most $\sum_{r}(4t+1)d_r\le(4t+1)V$ draws of field elements in step 2, each exhausted with probability below $2^{-t^2}$;
\item $J+1$ draws of units in steps 3 and 4, each exhausted with probability at most $\mathrm e^{-2t^2}$.
\end{itemize}
So, by \Cref{lem:samplers}(f) for each kind, for each $b$ the two outputs are within statistical distance $\Delta_{\mathrm{smp}}=2\mathrm e^{-8v^2}+(4t+1)V\cdot2^{-t^2}+(J+1)\mathrm e^{-2t^2}$, and the two advantages differ by at most $2\Delta_{\mathrm{smp}}$.

For the size of $\Delta_{\mathrm{smp}}$: $2\mathrm e^{-8v^2}\le2^{-v^2}$; \Cref{lem:admissible} gives $J\le2^{v}$, and $t\ge v$, so $(J+1)\mathrm e^{-2t^2}\le2^{v+1-2v^2\log\mathrm e}\le2^{-v^2}$; and $V$ is polynomial in $v\le t$, so $(4t+1)V\cdot2^{-t^2}\le2^{-v^2/2}/4$ for all sufficiently large $\lambda$. Hence $\Delta_{\mathrm{smp}}\le2^{-v^2/2}\le2^{-(\log^2\lambda)/2}$ for all sufficiently large $\lambda$, which is negligible.

\emph{The last sentence.} Let $\phi$ be the format map; it writes $N$ twice, and the challenge unit, written with $4t$ bits, is the word of a bundle with one lane. Deleting the second copy of $N$ is a left inverse $\bar\phi$ of $\phi$, that is, $\bar\phi\circ\phi$ is the identity on game outputs; both maps are wiring and add no gate. (A view of another length, such as the view under a dummy key, is padded with zeros to the length of the ordinary view; the term $2\Delta_{\mathrm{smp}}$ covers it.) If the key-cycle assumption holds, then every IND-CPA adversary $\mathcal A$ of polynomial size has advantage at most $\Adv_{\mathsf{CYC}}(\mathcal A\circ\phi)+2\Delta_{\mathrm{smp}}(\lambda)$ at every $\lambda$ at which the tests pass, and $\mathcal A\circ\phi$ has size at most $|\mathcal A|$; this is negligible. Conversely, if the scheme is IND-CPA secure, then for every game adversary $\mathcal B$ of polynomial size, $\mathcal A=\mathcal B\circ{\bar\phi}$ has size at most $|\mathcal B|+4t$ (its $4t$ extra input wires, for the second copy of $N$, are not used) and $\mathcal A\circ\phi=\mathcal B$, so $\Adv_{\mathsf{CYC}}(\mathcal B)$ is at most the IND-CPA advantage of $\mathcal A$ plus $2\Delta_{\mathrm{smp}}(\lambda)$, which is negligible. Finitely many $\lambda$, at which a test fails, do not affect either statement.
\end{proof}

The running times of the closed scheme are counted as those of the levelled scheme; we prove the next lemma in \Cref{app:params}, with \Cref{lem:slot-cost,lem:efficiency}.

\begin{lemma}[Efficiency of the closed scheme]\label{lem:closed-efficiency}\leanref{lem:closed-efficiency}
At every $\lambda$, each algorithm of \Cref{cons:closed} computes the parameters and the parameter tests, other than $\nu_{L_\sigma}$ and the dictionary $\mathcal I$, in time polynomial in $v$. $\KeyGen$, $\Enc$ and $\Dec$ run in time $\poly(\lambda)$; the evaluation key has $\poly(\lambda)$ bits and depends on no circuit and no depth; and $\Eval$ runs in time $\poly(\lambda,|C|)$, for one polynomial, where $|C|$ counts the gates and the input wires of $C$.
\end{lemma}

\begin{proof}[Proof of \Cref{thm:p1-fhe}]
We claim that \Cref{cons:closed}, with the parameters fixed at the start of this section, has the properties stated in \Cref{thm:p1-fhe}. The parameter tests pass for all but finitely many $\lambda$ (\Cref{lem:param-asymptotics}); at the other $\lambda$ the scheme sends bits in the clear, which is correct and compact (an output of $\Eval$ is one bit) and does not affect asymptotic statements. Fix a $\lambda$ at which the tests pass.

\emph{Syntax.} $\KeyGen$ takes only $1^\lambda$, $\Enc$ encrypts one bit, and $\Eval$ accepts every circuit of fan-in-two NAND gates and constants, a complete basis, with one output and any number of inputs (\Cref{def:fhe}). $\Enc$ uses only $\pk$, and no common string or oracle is used.

\emph{Correctness and multi-hop correctness.} For a circuit applied to fresh encryptions, \Cref{lem:multihop} with $\mathsf t=1$ bounds the probability of a wrong output by $2\cdot2^{-\log^2\lambda}$, which is negligible. For every polynomial number $\mathsf t(\lambda)$ of evaluations, each applied to earlier outputs chosen adaptively, it gives $(\mathsf t+1)2^{-\log^2\lambda}$, also negligible. This is the multi-hop correctness of \Cref{def:multihop}.

\emph{Compactness.} If $\KeyGen$ did not output dummy keys, every output of $\Eval$ consists of exactly $\nu$ integers in $[0,N^2)$, each written with $4t$ bits; with dummy keys, it consists of $4t\nu$ zeros (\Cref{cons:closed}). Either way it has $4t\nu=O(\log^{\theta+2}\lambda)$ bits, since $t=O(\log^\theta\lambda)$ (\Cref{def:params}) and $\nu<8192(\lceil\log(\lambda+2)\rceil^2+1)$. This length does not depend on the circuit, its depth, its number of inputs, or the number of earlier hops.

\emph{Efficiency} is \Cref{lem:closed-efficiency}.

\emph{Security.} By \Cref{lem:cycle-game}, under \Cref{asm:cycle} the scheme is IND-CPA secure with the evaluation key public, against non-uniform polynomial-size adversaries.
\end{proof}

\Cref{thm:p1-fhe} uses the key-cycle assumption alone; DCR and LPN enter only as evidence, through the next proposition. It shows that the monomials of the masks, encrypted under the key that the masks hide, are the only part of the assumption that DCR and LPN do not give.

\begin{proposition}[The scheme without the monomial encryptions]\label{rem:acyclic-part}\leanref{rem:acyclic-part}
\Cref{thm:p1-fhe} uses the key-cycle assumption alone: correctness, compactness and efficiency hold for every closed key without any assumption (\Cref{cons:closed,lem:closed-correct,lem:multihop,lem:closed-efficiency}), and security is the assumption itself, up to a negligible term (\Cref{lem:cycle-game}). DCR and LPN enter only as evidence, as follows. Remove the units $\Enc_N(z_I)$ from the output of the game, keeping $(N,(\bA_r,\by_r)_{r\in\Rset},c^*)$. Under \Cref{asm:dcr,asm:lpn} at the exponents of \Cref{thm:p1-levelled}, no non-uniform polynomial-size circuit distinguishes this view for $b=0$ from the view for $b=1$ with non-negligible advantage. Indeed, the mask $\bff_r$ now appears only in $\by_r$, so \Cref{lem:mask-hybrid}, applied once for each $r\in\Rset$, replaces each $\by_r$ by a uniform vector independent of $\bx$; after that, the factors of $N$ enter the view only through $c^*$, and \Cref{lem:paillier-hybrid} replaces $c^*$ by a uniform unit. These are $|\Rset|+1$ hybrid steps for each bit; we give the details after the proposition. So the closed scheme without the monomial encryptions is a public-key encryption scheme that is secure under DCR and LPN, and the key-cycle assumption adds to it exactly the encryptions under $N$ of the monomials of the masks that hide the key of $N$.
\end{proposition}

The hybrids of the proof draw their values exactly, for instance matrices over the other primes of $\Rset$, which a circuit with fair coins cannot do. So the circuits $\mathsf{Sim}_\lambda$ of the proof have a fixed value of the auxiliary data built in, instead of sampling it, by the following averaging argument.

\begin{lemma}[Hardwired auxiliary data]\label{lem:hardwire}\leanref{lem:hardwire}
Let $\mathsf Z$, $\mathsf W$ and $\mathsf W'$ be random variables with finitely many values, with $\mathsf Z$ independent of $\mathsf W$ and of $\mathsf W'$. Let $\mathcal A$ be a circuit with random coins, and let $\mathsf g$ and $\mathsf g'$ map a value of $\mathsf Z$ and a value of $\mathsf W$, respectively of $\mathsf W'$, to an input of $\mathcal A$. For a value $\mathsf z$ of $\mathsf Z$, let $\Delta(\mathsf z)$ be the signed difference of the acceptance probabilities of $\mathcal A$ on $\mathsf g(\mathsf z,\mathsf W)$ and on $\mathsf g'(\mathsf z,\mathsf W')$. Then the absolute difference of the acceptance probabilities of $\mathcal A$ on $\mathsf g(\mathsf Z,\mathsf W)$ and on $\mathsf g'(\mathsf Z,\mathsf W')$ is $|\mathbb E\,\Delta(\mathsf Z)|\le\max_{\mathsf z}|\Delta(\mathsf z)|$.
\end{lemma}

\begin{proof}
Since $\mathsf Z$ is independent of $\mathsf W$, conditioning on $\mathsf Z=\mathsf z$ leaves the law of $\mathsf W$ unchanged; so the acceptance probability on $\mathsf g(\mathsf Z,\mathsf W)$ is the average over $\mathsf Z$ of the acceptance probability on $\mathsf g(\mathsf z,\mathsf W)$, and likewise for $\mathsf W'$. The difference of the two averages is $\mathbb E\,\Delta(\mathsf Z)$, whose absolute value is at most $\max_{\mathsf z}|\Delta(\mathsf z)|$.
\end{proof}

\begin{proof}[Proof of \Cref{rem:acyclic-part}]
Fix circuits $\mathcal A_\lambda$ of polynomial size, consider the $\lambda$ at which the parameter tests pass, and let $r_1<\dots<r_{|\Rset|}$ be the primes of $\Rset$. Let $\mathsf{Hyb}^b_0$ be the view of the proposition in $\mathsf{CYC}_b$; for $1\le\mathfrak h\le|\Rset|$, let $\mathsf{Hyb}^b_{\mathfrak h}$ be $\mathsf{Hyb}^b_{\mathfrak h-1}$ with $\by_{r_{\mathfrak h}}$ replaced by an independent uniform $\bu_{r_{\mathfrak h}}\in\F_{r_{\mathfrak h}}^{4t}$; and let $\mathsf{Hyb}^b_{|\Rset|+1}$ be $\mathsf{Hyb}^b_{|\Rset|}$ with $c^*$ replaced by a unit $\upsilon$ uniform in $\Z^*_{N^2}$ given $N$, which does not depend on $b$. With $\Delta^b_{\mathfrak h}$ the absolute difference of the acceptance probabilities of $\mathcal A_\lambda$ on $\mathsf{Hyb}^b_{\mathfrak h-1}$ and on $\mathsf{Hyb}^b_{\mathfrak h}$, the advantage of $\mathcal A_\lambda$ is at most $\sum_b\sum_{\mathfrak h}\Delta^b_{\mathfrak h}$.

\emph{Mask steps.} Let $\mathfrak h\le|\Rset|$ and $r=r_{\mathfrak h}$; let $\mathsf{aux}$ consist of $N$, $c^*$ and the pairs of the view at the primes other than $r$, and $\bx$ of the bits of $D^{(Q)}_N$. Then $(\mathsf{aux},\bx)$ has the same law in $\mathsf{Hyb}^b_{\mathfrak h-1}$ and $\mathsf{Hyb}^b_{\mathfrak h}$, and $\bA_r$, the capped mask $\bff_r$ and $\bu_r$ are independent of it and of each other; up to the order of the components, the two hybrids are $(\mathsf{aux},\bA_r,\bA_r\bff_r+\bx)$ and $(\mathsf{aux},\bA_r,\bu_r)$. By \Cref{lem:hardwire} with $\mathsf Z=(\mathsf{aux},\bx)$, $\Delta^b_{\mathfrak h}\le\max_{\mathsf V,\boldsymbol\xi}|\Delta^b_{\mathfrak h}(\mathsf V,\boldsymbol\xi)|$, where $\Delta^b_{\mathfrak h}(\mathsf V,\boldsymbol\xi)$ is the signed difference of the acceptance probabilities of $\mathcal A_\lambda$ on $(\mathsf V,\bA_r,\bA_r\bff_r+\boldsymbol\xi)$ and on $(\mathsf V,\bA_r,\bu_r)$. For each $\lambda$, choose $b$, $\mathfrak h\le|\Rset|$ and $(\mathsf V,\boldsymbol\xi)$ at which $|\Delta^b_{\mathfrak h}(\mathsf V,\boldsymbol\xi)|$ takes its largest value $\Delta^*_\lambda$; let $r_\lambda=r_{\mathfrak h}$, and let $\mathsf{Sim}_\lambda$ be the circuit that outputs this $(\mathsf V,\boldsymbol\xi)$, of polynomial size (both arbitrary at the other $\lambda$). \Cref{lem:mask-hybrid} (under \Cref{asm:lpn}, by its proof in \Cref{app:amplification}), for these primes and circuits and for $\mathcal A_\lambda$ with its inputs reordered, shows that $\Delta^*_\lambda$ is negligible; and $\Delta^b_{\mathfrak h}\le\Delta^*_\lambda$ for both $b$ and every $\mathfrak h\le|\Rset|$.

\emph{Paillier step.} In $\mathsf{Hyb}^b_{|\Rset|}$ and $\mathsf{Hyb}^b_{|\Rset|+1}$, the pairs $(\bA_r,\bu_r)_{r\in\Rset}$ are independent of $N$, $c^*$ and $\upsilon$. By \Cref{lem:hardwire}, with the pairs as $\mathsf Z$, $\Delta^b_{|\Rset|+1}$ is at most the absolute difference, over $N$, $c^*$ and $\upsilon$, for a value of the pairs that maximizes it. Let $\mathsf{Sim}_\lambda$, on input $N$, output this value and $\lfloor N/2\rfloor b$; it has polynomial size, $N$ has the law of \Cref{asm:dcr}, and $c^*=\Enc_N(\lfloor N/2\rfloor b)$ with its own randomizer $\rho$, uniform and independent given $N$. As $\theta\epsD>1$, \Cref{lem:paillier-hybrid} gives $\Delta^b_{|\Rset|+1}\le2^{-(2t-2)^{\epsD}}$ for all sufficiently large $\lambda$.

\emph{Total.} For all sufficiently large $\lambda$, the advantage of $\mathcal A_\lambda$ is at most $2(|\Rset|\Delta^*_\lambda+2^{-(2t-2)^{\epsD}})$, which is negligible since $|\Rset|=O(\log\log\lambda)$ and $(2t-2)^{\epsD}/\log\lambda\to\infty$ (\Cref{lem:param-asymptotics}).

\emph{The scheme.} Its $\KeyGen$ is that of \Cref{cons:closed} without step~3, with public key $N$ and the pairs $(\bA_r,\by_r)$, and its $\Enc$ and $\Dec$ are those of \Cref{cons:closed}. The monomial encryptions are drawn after the other values and do not affect them, so projecting the coupling in the proof of \Cref{lem:cycle-game} onto $(N,(\bA_r,\by_r)_r,c^*)$ puts the view of this scheme within statistical distance $\Delta_{\mathrm{smp}}(\lambda)$ of the view of the proposition in $\mathsf{CYC}_b$, for each $b$; this changes the advantage by at most $2\Delta_{\mathrm{smp}}(\lambda)$, which is negligible. On a key that is not a dummy key, $\Dec$ returns $b$ on $\Enc(\pk,b)$ (\Cref{lem:paillier}(e)), and dummy keys have probability at most $2\mathrm e^{-8v^2}$ (\Cref{lem:samplers}(a)).
\end{proof}

\begin{remark}[Key sizes at which the assumption can hold]\label{rem:cycle-range}\leanref{rem:cycle-range}
\Cref{thm:p1-fhe} holds at every parameter set of \Cref{thm:p1-levelled}, but \Cref{asm:cycle} can hold only if $N$ cannot be factored in polynomial time, since the factors of $N$ decrypt $c^*$. The modulus lies in $[2^{2t-2},2^{2t})$, so it has $2t+O(1)$ bits, where $t=\Theta(\log^\theta\lambda)$ (\Cref{lem:param-asymptotics}). At $\theta=1$, $t=\lceil\log(\lambda+2)\rceil$, so $\sqrt N<2^t<2(\lambda+2)$, and trial division factors $N$ in time $\poly(\lambda)$. For every $\theta<2$, the randomized algorithm of Lenstra and Pomerance \cite{lp92} has, on every input $N$, a rigorously proved expected running time of at most $\exp((1+o(1))\sqrt{\ln N\ln\ln N})$, which is $2^{O(\log^{\theta/2}\lambda\sqrt{\log\log\lambda})}=\lambda^{o(1)}$ for all moduli at $\lambda$. Stopped after twice an upper bound on this expected time that is common to all moduli at $\lambda$, it fails on each modulus with probability at most $1/2$; with its coins fixed non-uniformly to their best value, it gives polynomial-size circuits that factor $N$ with probability at least $1/2$ over the law of $N$ in step~1 of \Cref{asm:cycle}. Heuristically, the number field sieve does the same for every $\theta<3$ \cite{pol93,llmp90,blp93}. So the assumption can hold only for $\theta\ge2$, and, by the heuristic, only for $\theta\ge3$; at smaller $\theta$, \Cref{thm:p1-fhe} remains true but says nothing. This costs nothing at the parameter sets that are plausible for \Cref{thm:p1-levelled} itself: it requires $\theta>1/\epsD$, so $\theta>3$ whenever $\epsD\le1/3$, and $\epsD\le1/3$ are the only DCR exponents that the number field sieve leaves plausible (\Cref{sec:p1-limits}).
\end{remark}

\Cref{cons:closed} is the shortest closure, with one modulus and one mask; we do not study others, such as a long cycle through one layer of the levelled scheme, or one modulus with a self-loop that also publishes encryptions of the bits of $D_N$, whose key-cycle assumption implies \Cref{asm:cycle} because its game outputs everything that ours does.

\subsection{What we know about the key-cycle assumption}\label{sec:p1-cycle-evidence}

This subsection summarizes what we know about the key-cycle assumption; the analysis is heuristic, and we know of no study of the assumption elsewhere.

\paragraph{What the assumption says.} Let $\Pi$ be the closed scheme without the monomial encryptions, with $\bff$ as its secret key (it decrypts through $\bx=\by_3-\bA_3\bff_3$ and \Cref{lem:decode-dq}); $\Pi$ is IND-CPA secure under DCR and LPN (\Cref{rem:acyclic-part}). The key-cycle assumption states that $\Pi$ stays IND-CPA secure when the adversary also receives Paillier encryptions under $N$ of the monomials $z_I$, $I\in\mathcal I$, in the indicators of its own secret key: key-dependent message security for these monomials, which contains the weak circular security of \cite[Definition~3.8]{bv11} (degree one). As a cycle of keys it has length two, and our construction forces it: the read needs the key bits masked by a sparse secret, and the gates need the monomials of that secret under a linearly homomorphic key.

\paragraph{A cycle between two schemes.} The key-cycle assumption is an instance of a conjecture of Micciancio on cycles between two encryption schemes \cite[Conjecture~2]{mic25}, in the private-key variant listed after it \cite[p.~20]{mic25}, with keys given through an encoding as in \cite[Definition~3 and the paragraph after it]{mic25}. Here the first scheme is Paillier encryption under $N$. The second has the key $(\bA_r,\bff_r)_{r\in\Rset}$, drawn as in step~2 of \Cref{asm:cycle}, and encrypts a single vector $\bx\in\{0,1\}^{4t}$, once, as $(\bA_r,\bA_r\bff_r+\bx)_{r\in\Rset}$; the conjecture asks nothing of the second scheme beyond the security of the cycle, and in its private-key variant the adversary sees a single ciphertext of that scheme, so a scheme secure for one encryption is admitted; in the cycle, $\bx$ encodes the key of the first scheme, and the key of the second enters through the encryptions of its monomials, an encoding of the kind that Micciancio's definitions allow. One mask for one vector is essential: one known vector reveals the pad $\bA_r\bff_r$, and with it every other vector encrypted under the same key. Assumptions on cycles between two different schemes also appear, for instance, for bootstrapping \cite[p.~1 and Sections~1.2 and~3.3]{gh11} (once the chain of keys is closed), \cite[p.~620 and Sections~4.2 and~5.1]{dm15}, \cite[full version, Section~4.5]{bdgm19}, and for obfuscation, between a fully homomorphic scheme based on LWE and Damgård--Jurik encryption \cite[Section~4.2]{bdgm20}, in the assumption of Gay and Pass \cite{gp21}, and as a key-randomness cycle \cite[Definition~7]{bdgm22}. In all three works for obfuscation, the security game also gives the adversary decryption hints \cite[Definition~11]{bdgm20} or leakage on the randomness \cite[Definitions~2.9 and~3.3]{gp21}, \cite[Definition~7]{bdgm22} of homomorphic evaluations that depend on its choices; our game has no leakage and no evaluation chosen by the adversary. The key-cycle assumption is introduced in this paper, and no part of it that involves the monomial encryptions is known to follow from published results (\Cref{rem:acyclic-part} proves the rest from DCR and LPN). In the other direction it implies, for the exponent $D^{(Q)}_N$, a form of the circular security of Paillier encryption for the bits of a decryption exponent (\Cref{rem:implies-kdm}), which \cite[Theorem~1]{fgjs17} and \cite[Theorem~4.3]{osy21} assume and whose analysis Fazio et al.\ list as an open problem \cite[Section~6]{fgjs17}.

\paragraph{Published results, and public products of ciphertexts.} Known results on key-dependent messages under DCR \cite[Theorem~B.2]{bg10}, \cite[Theorem~4]{mty11}, LPN \cite[Theorem~8]{acps09}, \cite{dottling15}, sparse LPN (\cite[Lemma~4.1]{dijl23}, as restated in \cite[Lemma~2.4]{chkv25}) or DDH \cite{bhho08} concern affine or bounded-degree functions of the key of one scheme, and those on cycles \cite[Theorem~B.3]{bg10}, \cite[Theorem~8]{acps09} concern keys of one scheme; none covers monomials of a sparse mask encrypted under Paillier, and, unlike for circular LWE, whose linear part follows from LWE \cite[Theorem~2]{acps09}, \cite[Theorem~2]{mv24}, not even the degree-one part is known to follow from the base assumptions. Some public products of published ciphertexts encrypt plaintexts that are known or lie in a known set of polynomial size, such as the key bits $x_i$ (\Cref{lem:derived-bits}, on the interval events of the reads) or the carry of a decryption polynomial (\Cref{lem:bounded-lift}), as is typical of schemes that evaluate their own decryption; using one against the challenge seems to require deciding whether a unit that depends on the key is an $N$-th residue, which DCR does not cover. We found no test that does not already break DCR, and no attack; this was a short search.

\paragraph{Lattices and counterexamples.} The closest lattice analogue we know is a circular LWE assumption with key-dependent messages of degree two \cite[Section~3]{mv24}. Ours has super-constant degree, with up to $J<2(\lambda+2)$ key-dependent ciphertexts under a key of $\polylog(\lambda)$ bits, combines two sources of hardness, and has a factoring trapdoor inside the cycle; circular variants of LWE formulated for obfuscation were broken soon after they were proposed \cite[p.~293]{mv24}, which is the relevant caution. The published counterexamples to circular security are schemes built for that purpose \cite{abbc10,cgh12,rothblum13,bhw15,krw15,mo14,ap16,gkw17,wz17}. The nearest in shape to ours, cycles of length two under SXDH \cite[Theorem~4.6]{abbc10}, \cite[Theorems~4.3 and~4.4]{cgh12}, apply a pairing to the two halves of the cycle and obtain a value in the clear; in our scheme the map that combines the two halves, the homomorphic read, outputs only ciphertexts.

\section{Limits and extensions}\label{sec:p1-limits}

This section collects what limits \Cref{thm:p1-levelled,thm:p1-fhe}. In \Cref{sec:p1-limits-window} we compare the hypotheses with the attacks we know, heuristically, and \Cref{sec:p1-limits-directions} describes three variants of the construction, without claims\ifx\ifseupdate\iftrue\ except for an update to one of them, which announces \Cref{thm:se-levelled,thm:se-fhe}\fi. The open questions of this part are in \Cref{sec:open}.

\subsection{Attacks and the exponent window}\label{sec:p1-limits-window}

\paragraph{The exponent window.} \Cref{thm:p1-levelled} assumes DCR and LPN at sub-exponential strength with $\min(\epsD,\epsL)>(1-\delta)/2$. The following comparison with known attacks is heuristic: the costs below are those of the attacks we know, and for the small odd fields only upper bounds on them are stated at a source \cite{lwyy24}. The number field sieve factors $N$ in heuristic time $\exp(O((\log N)^{1/3}(\log\log N)^{2/3}))$ \cite{pol93,llmp90,blp93}, which leaves $\epsD\le1/3$ (the value $1/3$ itself only through the factor $(\log\log N)^{2/3}$). The batch number field sieve and Coppersmith's factorization factory, which precomputes one table for all $N$ of a given size, change only the constant: each of their costs, the precomputation included, is heuristically $\exp(\Theta((\log N)^{1/3}(\log\log N)^{2/3}))$ \cite[Sections~2.5 and~2.6 and Table~1.4]{bl14}. So they leave $\epsD\le1/3$ also for circuits, which may contain such tables, and for our chain of moduli of one size. Methods that need special primes do not help. The primes of \Cref{asm:dcr} are uniform among the primes in $[2^{t-1},2^t)$; so the elliptic curve method, with heuristic time $\exp(\Theta(\sqrt{\log p\log\log p}))$, up to a factor polynomial in $\log N$, for the smallest prime factor $p$ of $N$ \cite[Section~10.6]{suth25}, is slower here than the sieve, and $p-1$ smooth enough for Pollard's $p-1$ method \cite[Section~10.5]{suth25} to beat the sieve, $|p-q|$ small enough for Fermat's method, or a prime shared by two of our moduli each has negligible probability (our evaluation, heuristic for smoothness).

\paragraph{LPN.} At noise rate $n^{-\delta}$, the attacks we know cost $2^{\Theta(n^{1-\delta})}$ over $\F_2$, which is a binary-field estimate; over the small odd fields, $2^{O(n^{1-\delta})}$ is an upper bound stated at a source, and that they cost no less there is our extrapolation from $\F_2$. Concrete estimates in which LPN over a finite field becomes harder to attack as the field grows \cite[Section~1.1 and p.~19]{lwyy24} support it, without proving it. In detail: Gaussian elimination on samples that happen to be noiseless takes time $\mathrm e^{(1+o(1))n^{1-\delta}}$ over $\F_2$ \cite[Corollary~1]{ekm17}, and at most this over every field, by an argument that does not depend on the field \cite[Appendix~B.1]{lwyy24}; over $\F_2$ every known variant of information-set decoding has the same leading cost at sub-linear weight \cite{cts16} (see also \cite[Section~1.1]{cdmt22}), a binary-field estimate, and for every field Liu, Wang, Yang and Yu state the upper bound $2^{O(n^{1-\delta})}$ \cite[p.~19]{lwyy24}; the algorithm of Blum, Kalai and Wasserman is slower at this noise rate over $\F_2$ \cite[Theorem~1 and Section~4.1]{ekm17}, and is reported slower or to need sub-exponentially many samples over other fields \cite[Appendix~B]{lwyy24}. Statistical decoding by reduction to LPN heuristically beats information-set decoding for binary codes of rate below $0.3$ at the Gilbert--Varshamov distance \cite[Section~1.3]{cdmt22}, but not at noise rate $n^{-\delta}$, as Liu, Wang, Yang and Yu observe \cite[p.~19]{lwyy24}. Over non-binary fields, working in projective space speeds up decoding by a factor of about the field size \cite{cht23} (see \cite[Section~3.4]{es25}), at most $\log^2n$ here (our evaluation); the meet-in-the-middle decoder of Elbro and Santini is asymptotically slower than the best earlier one, at the Gilbert--Varshamov distance and fixed field size \cite[Sections~1.1 and~6.2]{es25}; and at linear weight and positive rate, the exponent of every information-set decoder of \cite[Section~3]{ew25} tends to that of Prange's algorithm as the field grows \cite[Theorem~2]{ew25}, in the direction of our extrapolation. Over $\F_2$, Chen, Shu and Zhou learn a secret of weight $k<\eta n$, sparse like our masks, in time $O(\eta n/k)^k$ at noise rate $\eta$ \cite[Theorem~5, and p.~4 for the exact running time]{csz25}; at $\eta=n^{-\delta}$ and $k=c\eta n$ for a constant $c<1$ (a secret drawn like the noise has weight about $\eta n$), this is again $2^{\Theta(n^{1-\delta})}$ (our evaluation). The upper bounds rule out every $\epsL>1-\delta$, over every field. This leaves $\epsL<1-\delta$: over $\F_2$ by the binary-field estimates, and over the small odd fields by the extrapolation. At $\epsL=1-\delta$ itself the comparison depends on the constants in the exponents, and we leave that value out. Linearization in the style of Arora and Ge needs the noise to lie in a known set with fewer elements than the field \cite[Section~3]{ag11}; our noise takes every value of $\F_r$, so it does not apply directly (on noise confined to a known set of fewer than $r$ values it would succeed, with a number of unknowns about $n$ raised to the size of that set), and we have not ruled out other variants.

\paragraph{The region.} Together with the relation, this leaves the region, whose upper ends for $\epsD$ and $\epsL$ are the heuristic estimate of the number field sieve and the extrapolated estimate for LPN,
\[
\tfrac13<\delta<1,\qquad\tfrac{1-\delta}2<\epsD\le\tfrac13,\qquad\tfrac{1-\delta}2<\epsL<1-\delta .
\]
At the exponents $\epsD=\epsL=3/10$, $\delta=3/5$, the DCR exponent is $1/10$ above its lower bound and $1/30$ below the exponent of the number field sieve, and the LPN exponent is $1/10$ away from either end.

\paragraph{How much room there is.} On the DCR side there is room: as $\delta$ tends to $1$, every $\epsD>0$ is allowed. For example, $(\epsD,\delta,\epsL)=(1/5,4/5,3/20)$ satisfies the relation, with $\theta=6$ and $\alpha=8$ in the template. The cost is longer ciphertexts, of $O(\log^{\theta+2}\lambda)$ bits. So the hypotheses of \Cref{thm:p1-levelled} would remain plausible, for suitable exponents, even if factoring took time $2^{(\log N)^{\epsilon_{\mathrm f}}}$ for a constant $\epsilon_{\mathrm f}>0$. On the LPN side there is no such room: for every $\delta$, the relation and the attacks above together need $\epsL/(1-\delta)$ to lie strictly between $1/2$ and $1$. An algorithm for LPN over the small odd fields at noise rate $n^{-\delta}$ running in time $2^{n^{(1-\delta)/2+o(1)}}$, with the exponent $(1-\delta)/2$ in place of the $1-\delta$ of the attacks above, would remove the region at that $\delta$ (\Cref{sec:open}). One whose exponent lies strictly between $(1-\delta)/2$ and $1-\delta$ would leave the region at that $\delta$, but only with $\epsL$ between $(1-\delta)/2$ and that exponent.

\paragraph{Other limits.} The theorems of this part are asymptotic, with galactic parameters (\Cref{sec:p1-levelled}), and the key-cycle assumption can hold only for $\theta\ge2$, heuristically only for $\theta\ge3$ (\Cref{rem:cycle-range}). Neither scheme of this part is secure against quantum adversaries: Shor's algorithm factors $N$ in quantum polynomial time \cite{shor97}. The schemes of \Cref{part:ga} rest on assumptions stated against quantum circuits.

\subsection{Directions}\label{sec:p1-limits-directions}

We mention three variants of the construction, each changing one ingredient. \ifx\ifseupdate\iftrue Except for the update to the second, which announces \Cref{thm:se-levelled,thm:se-fhe}, we have not proved that they work, and we make no claim about them.\else We have not proved that they work, and we make no claim about them.\fi

\paragraph{One large field at square-root noise.} The key bits can be masked over a single prime field of $n^{\Omega(1)}$ bits instead of the small fields, with noise rate $\Theta(n^{-1/2})$. This is the form of LPN over large fields that appears in constructions of indistinguishability obfuscation \cite{jls22}, here needed at sub-exponential hardness in the form that bounds both the size and the advantage of a distinguisher. The read changes in one place: a residue polynomial at a prime $r$ has degree $2W_r$, which grows linearly with $r$, so over a large field a Fourier approximation replaces the interpolation, with the table of the checksum written as a finite Fourier series in the checksum and each character evaluated through a centred lift of a read and a truncated Taylor series of the exponential.

\paragraph{ElGamal encryption over the units modulo $N^2$.} Paillier encryption can be replaced by ElGamal-type encryption over $\Z_{N^2}^*$ with messages in the subgroup generated by $1+N$ \cite{cs03,bcp03,bg10}, with the base taken among the $N$-th residues, so that the intended assumption is DCR alone. Its secret key is an exponent, not the factorization of $N$, so one modulus could serve the whole chain of keys. With a short secret exponent, under an assumption about short exponents that is not standard, the region might widen to $\min(\tilde\epsilon,\epsL)>(1-\delta)/2$, where $\tilde\epsilon$ measures hardness in the length of the secret exponent, with every DCR exponent $\epsD>0$ allowed. \ifx\ifseupdate\iftrue\emph{Update.} With a short secret exponent, the mask, and with it LPN, can be dropped altogether. Under decisional Diffie--Hellman (DDH) over $\Z_{N^2}^*$ with a short secret exponent, at a hardness exponent $\tilde\epsilon$ with $2/3<\tilde\epsilon<1$ (\Cref{asm:se-ddh}), the variant without a mask is a levelled homomorphic encryption scheme, as \Cref{thm:se-levelled} states, and a key cycle of it (\Cref{asm:se-cycle}) gives fully homomorphic encryption, as \Cref{thm:se-fhe} states and as in \Cref{thm:p1-fhe}. We also expect \Cref{asm:se-ddh} to follow from DCR, DDH in the quadratic residues modulo $N$ and the hardness of discrete logarithms with short exponents together, at suitable sub-exponential strengths. Both theorems are proved in Lean; their written proofs are in preparation for a later revision.\fi

\paragraph{Subset products.} LPN can also be replaced by a subset-product assumption, a sub-exponential, short-secret form of the decision linear hidden shift problem \cite[Definition~5.2]{admp20}, in which each key bit $x_i$ is hidden as a fixed generator raised to the power $x_i$, times a product of public elements selected by one short secret binary vector, in a subgroup of prime order of the multiplicative group of a prime field whose characteristic has polylogarithmically many bits.

\part{Levelled and fully homomorphic encryption from group-action Diffie--Hellman, with a quantum evaluator}\label{part:ga}
\providecommand{\msb}{\mathrm{msb}}
\providecommand{\rd}{\mathrm{rd}}
\providecommand{\Maj}{\mathrm{Maj}}

\section{Setup}\label{sec:g-setup}

This part builds, from decisional Diffie--Hellman for an effective group action of prime order alone (\Cref{def:g-action,asm:g-ddh}), a levelled scheme whose keys and ciphertexts are classical strings and whose evaluator uses a quantum computer; \Cref{sec:ov-p2} explains how it works. As in Part~I, each transition between keys turns lanes read at one secret into a lane read at the next, and half the gate applied on the way is, up to a small error, a polynomial of low degree modulo $1$ in the bits of the old secret.

In \Cref{sec:g-notation} we fix the notation of Part~II. \Cref{sec:g-action-use} says what we use of the group action, \Cref{sec:g-quantum} states the quantum operations of the evaluator, and \Cref{sec:g-params} fixes the parameters and shows that the conditions of the proofs hold for all sufficiently large $\lambda$ (\Cref{lem:g-params}). \Cref{sec:g-transition} analyses one transition between keys, \Cref{sec:g-read} the read of a lane and the gate polynomial, and \Cref{sec:g-levelled} builds the scheme and proves \Cref{thm:g-levelled}.

\subsection{Notation}\label{sec:g-notation}

Part~II uses the letters of the preliminaries with their meanings there, among them $\lambda$, $L$, $C$, $\ell$ and $\mu$ (security parameter, depth bound, circuit, number of inputs, plaintext bits); the algorithms $\mathsf{Setup}$, $\mathsf{Act}$ and $\mathsf{Coh}$, the bit length $\mathsf b$, the description $\mathsf{pp}$, the group $\mathbb G$, the set $\mathcal X$, the action $\star$, the base point $\tilde x$ and the tape $\mathfrak r$ (\Cref{def:g-action}); and the exponent $\epsA$ (\Cref{asm:g-ddh}). As in Part~I, $v=\lceil\log(\lambda+2)\rceil$, $\mathcal I$ is the dictionary of monomials, $J=|\mathcal I|$, $g$ the degree bound, $Q$ the product of the primes of a Chinese remainder grid, $\iota$ a level, $\nu_{\mathrm{in}}$ and $\nu$ the numbers of lanes, and a \emph{bundle} is a list of \emph{lanes}. \Cref{tab:g-notation,tab:g-notation-2} list the letters that are local to Part~II; each keeps one meaning throughout the part.

\begin{table}[htp]
\centering
\small
\begin{tabular}{@{}p{0.2\textwidth}p{0.55\textwidth}p{0.19\textwidth}@{}}
\toprule
Symbol & Meaning & Where\\
\midrule
$G$ & $\lceil\log v\rceil$ & \raggedright Def.~\ref{def:g-params}\tabularnewline
$\mathfrak a[i]$, $\mathfrak a[I]$ & $i$-th binary digit of an integer $0\le\mathfrak a<2^{\mathsf b}$; the monomial $\prod_{i\in I}\mathfrak a[i]$ & \raggedright \S\ref{sec:g-action-use}\tabularnewline
$\mathfrak a_\iota$; $x_\iota$, $y_\iota$ & action secret of level $\iota$; its origin, and the translate $y_\iota=\mathfrak a_\iota\star x_\iota$ & \raggedright Cons.~\ref{cons:g-levelled}\tabularnewline
$\mathfrak b$, $\mathfrak b^*$; $\mathfrak c$ & actor of a pair of points or of a ciphertext, of the challenge in the key-cycle game; hidden shift of a pair & \raggedright Def.~\ref{def:g-pairs}, Asm.~\ref{asm:g-cycle}, \S\ref{sec:g-action-use}\tabularnewline
$(x_I,x'_I)$ & action pair of the monomial $I$ & \raggedright Def.~\ref{def:g-pairs}\tabularnewline
$U_\star$, $\mathsf V_{\mathfrak r}$ & coherent action; the reversible circuit of a tape $\mathfrak r$ & \raggedright Lem.~\ref{lem:g-implement}\tabularnewline
$\varrho$ (any decoration) & a quantum state & \raggedright \S\ref{sec:prelims-conv}, Lem.~\ref{lem:g-implement}\tabularnewline
$\ket{\pm_\phi}$ & $(\ket0\pm\mathrm e^{2\pi\mathrm i\phi}\ket1)/\sqrt2$, with $\phi$ in turns & \raggedright \S\ref{sec:g-quantum}\tabularnewline
$\mathsf H$, $\mathsf S$, $\mathsf T$; $\vartheta$, $\hat\beta$ & the Hadamard gate, $\mathrm{diag}(1,\mathrm i)$, the $\pi/8$ gate; index of the quarter-turn measurement of a lane, its outcome & \raggedright \S\ref{sec:g-quantum}, Def.~\ref{def:g-lane}\tabularnewline
$\xi$, $\hat\xi$; $\phi_i$, $\tilde\phi_i$, $\hat\phi_i$ & label of a trial, its estimate; turns $2^i\xi/|\mathbb G|$, their axes and estimates & \raggedright Cons.~\ref{cons:g-trial}\tabularnewline
$\hat c_i$, $\hat s_i$ & means of the scores of the $\cos$ and $\sin$ tests & \raggedright Cons.~\ref{cons:g-trial}\tabularnewline
$\mathfrak h$ & residue tested by the filter of a run of \textbf{Phase} & \raggedright \S\ref{sec:g-fusion}\tabularnewline
$\bar\xi$, $\bar\xi_i$ & header of a run of \textbf{Phase}; $\res{2^i\bar\xi}{|\mathbb G|}$ & \raggedright Cons.~\ref{cons:g-phase}, Def.~\ref{def:g-lane}\tabularnewline
$\mathsf m$ & number of pairs in a run of \textbf{Phase} & \raggedright Cons.~\ref{cons:g-phase}\tabularnewline
$\psi_k$, $\psi_I$; $\beta_k$, $\beta$ & rational coefficients in $[0,1)$; bits & \raggedright Cons.~\ref{cons:g-phase}, Lem.~\ref{lem:g-gate}\tabularnewline
$\varsigma$; $\mathsf z$; $\zeta$ & running sum of a term; outcome of a fusion; phase error & \raggedright Cons.~\ref{cons:g-phase}, Lem.~\ref{lem:g-accumulator}\tabularnewline
$\varpi_k$, $\mathsf r$, $\hat Q_k$; $U$ & primes of the first grid, their number, the CRT coefficients; the second grid & \raggedright Def.~\ref{def:g-params}\tabularnewline
$\mathfrak l$; $\gamma_i$, $R_k$, $S_{\mathfrak l}$; $\rd_{\mathfrak l}$ & a lane; its weights, tables and form; its read & \raggedright Def.~\ref{def:g-lane}\tabularnewline
$\msb_U$, $\Maj$ & top bit of a residue modulo $U$; majority of an odd number of bits & \raggedright Def.~\ref{def:g-lane}, Lem.~\ref{lem:g-gate}\tabularnewline
$\chi$; $\mathsf q$ & a predicate of one residue of a form; its map from residues to bits & \raggedright \S\ref{sec:g-gate}\tabularnewline
$Y_{k,t}$, $\mathcal J$; $Y_{j,k,t}$, $\mathcal G$ & indeterminates over $\F_2$, and the top bit as a polynomial in them; the bits of the table entries in a gate, and the gate as a polynomial in them & \raggedright Lem.~\ref{lem:g-binary}, \ref{lem:g-expand}\tabularnewline
$X_i$, $X_I$; $\mathrm{Amp}_\kappa$; $\mathcal Z$ & indeterminates for the key bits, and their monomials; the amplifying polynomial; a polynomial congruent to a predicate modulo its prime & \raggedright \S\ref{sec:g-gate}, Lem.~\ref{lem:g-predicate}\tabularnewline
$\mathsf c$, $W$, $E$, $\kappa_i$, $g_i$ & votes per majority, formal bits of a gate, precision, prime-power exponents, degrees & \raggedright Def.~\ref{def:g-params}\tabularnewline
$F$, $F_{\mathrm{gate}}$, $\mathcal P$ & a gate of fan-in at most two; the function it computes on reads; the gate polynomial & \raggedright Lem.~\ref{lem:g-gate}\tabularnewline
$\sigma$; $u$; $\nu_{\mathrm{in}}(\sigma)$ & number of nodes, or gates, of the circuit that an evaluation computes; a gate; internal lanes & \raggedright Def.~\ref{def:g-params}, Cons.~\ref{cons:g-closed}\tabularnewline
$\mathsf j$; $H$ & $\lceil\log(\mathsf b+1)\rceil$; $1+2\varpi_{\mathsf r}\mathsf j$ & \raggedright Lem.~\ref{lem:g-sizes}\tabularnewline
\bottomrule
\end{tabular}
\caption{Letters local to Part~II, continued in \Cref{tab:g-notation-2}. The letters of the preliminaries, and $v$, $\mathcal I$, $J$, $g$, $Q$, $\iota$, $\nu_{\mathrm{in}}$, $\nu$ in the roles they have in Part~I, are not listed; the sans-serif and Fraktur letters of the preliminaries are local to their statements there, except those of \Cref{def:g-action,asm:g-ddh}: apart from their bound variables, these keep their meaning in Part~II. Bound variables are local to the formula, statement or proof that binds them, and so are the random variables of \Cref{lem:hoeffding,lem:chernoff}. The last column gives the definition, lemma, construction or subsection where each is introduced.}
\label{tab:g-notation}
\end{table}

\begin{table}[htp]
\centering
\small
\begin{tabular}{@{}p{0.2\textwidth}p{0.55\textwidth}p{0.19\textwidth}@{}}
\toprule
Symbol & Meaning & Where\\
\midrule
$C'$; $u_{\mathrm{out}}$ & the levelization of a circuit; its output node & \raggedright Cons.~\ref{cons:g-levelled}\tabularnewline
$K$; $\Xi$; $\Delta_{\mathrm{smp}}$ & number of hybrid steps; bound on the draws and calls of $\mathsf{Act}$; the statistical distance from their failures & \raggedright \S\ref{sec:g-security}\tabularnewline
$\mathsf{View}_\mu$, $\overline{\mathsf{View}}_\mu$; $\mathsf{Hyb}^\mu_k$ & the view of the adversary, and the view with exact draws and actions; the hybrids & \raggedright \S\ref{sec:g-security}\tabularnewline
$\mathbb H$, $\mathcal Y$, $\tilde y$, $\diamond$ & group, set, base point and action of an effective group-action family & \raggedright Def.~\ref{def:g-ega}\tabularnewline
$\mathsf b_{\mathbb H}$, $n_{\mathbb H}$; $\mathbf W$, $\mathbf h$, $\mathbf t$, $\mathbf k$; $\mathbf p_0$, $\mathbf p'_0$, $\mathbf p_1$, $\mathbf p'_1$ & bit lengths and dimension of ELHS; its matrix, vectors and binary secret; its vectors of points & \raggedright Asm.~\ref{asm:g-elhs}\tabularnewline
$\mathsf f$; tag & probability that $\mathsf{Setup}(1^{\mathsf b})$ outputs $\bot$; first bit of a ciphertext of the closed scheme & \raggedright \S\ref{sec:g-cycle-scheme}\tabularnewline
$w$, $w'$ & points acted on with the tape of a closed key; a fresh ciphertext $(w,w')$ & \raggedright \S\ref{sec:g-cycle-scheme}\tabularnewline
$\mathsf t$ & bound on the number of requests to $\Eval$ & \raggedright Lem.~\ref{lem:g-multihop}\tabularnewline
$\mathsf{GCYC}_\mu$, $\Adv_{\mathsf{GCYC}}$; $c^*$ & the key-cycle game and its advantage; the challenge of the game & \raggedright Asm.~\ref{asm:g-cycle}\tabularnewline
$\varepsilon_{\mathrm{key}}$, $\varepsilon_{\mathrm{cyc}}$ & failure bound of closed key generation; coupling bound of the key-cycle game & \raggedright Lem.~\ref{lem:g-closed-good}, \ref{lem:g-cycle-game}\tabularnewline
$\Pi$, $\Pi'$; $\mathfrak A$; $\mathsf W_\mu$ & formatting maps between the key-cycle game and the IND-CPA experiment; the advantage given a valid description; the views in the proofs of Lem.~\ref{lem:g-cycle-game} and Prop.~\ref{prop:g-acyclic-part} &\raggedright Lem.~\ref{lem:g-cycle-game}, Prop.~\ref{prop:g-acyclic-part}\tabularnewline
\bottomrule
\end{tabular}
\caption{Letters local to Part~II, continued from \Cref{tab:g-notation}, with its conventions.}
\label{tab:g-notation-2}
\end{table}

\subsection{The group action}\label{sec:g-action-use}

The scheme is built on an effective group action of prime order (\Cref{def:g-action}), used at the bit length $\mathsf b$ of \Cref{def:g-params}. Key generation runs $\mathsf{Setup}(1^{\mathsf b})$ itself and puts the description into the keys, so there is no public setup; security rests on \Cref{asm:g-ddh}, which is averaged over the sampler in the same way. A valid description fixes the group $\mathbb G=\Z_{|\mathbb G|}$, written additively, the set $\mathcal X$ with its encodings, and the base point $\tilde x$.

\paragraph{Bits and monomials.} For an integer $0\le\mathfrak a<2^{\mathsf b}$, and in particular for $\mathfrak a\in\mathbb G$, we write $\mathfrak a[i]\in\{0,1\}$ for its $i$-th binary digit, so that $\mathfrak a=\sum_{i<\mathsf b}2^i\mathfrak a[i]$, and $\mathfrak a[I]=\prod_{i\in I}\mathfrak a[i]$ for $I\subseteq\{0,\dots,\mathsf b-1\}$, with $\mathfrak a[\emptyset]=1$. Every function of $\mathsf b$ bits, such as a polynomial in $\mathsf b$ variables, is evaluated at $\mathfrak a$ through its digits; so a statement ``for every $0\le\mathfrak a<2^{\mathsf b}$'' is a statement about every bit vector. Where a bit is added to an element of $\mathbb G$, it is read as $0$ or $1$ in $\Z_{|\mathbb G|}$.

\paragraph{Hidden shifts and draws.} Since the action is free and transitive, for $x,x'\in\mathcal X$ there is exactly one $\mathfrak c\in\mathbb G$ with $x'=\mathfrak c\star x$, the \emph{hidden shift} of the pair $(x,x')$. Our algorithms draw a uniform element of $\mathbb G$ by rejection from $\mathsf b$ fair bits, with at most $\mathsf b^2$ attempts; each attempt succeeds with probability $|\mathbb G|/2^{\mathsf b}\ge1/2$, so the draw is \emph{exhausted} with probability at most $2^{-\mathsf b^2}$, and otherwise it is exactly uniform. A uniform point of $\mathcal X$ is $\mathfrak g\star\tilde x$ for a uniform $\mathfrak g\in\mathbb G$, computed with $\mathsf{Act}$, or with the circuit of a tape run on bits (\Cref{sec:g-cycle}). The algorithms $\mathsf{Act}$ and $\mathsf{Coh}$ are correct only on valid inputs (\Cref{def:g-action}); the scheme never tests whether a string encodes a point, and its analysis only applies them to points that it has computed itself or that it received from key generation and encryption.

\begin{proposition}[A published description]\label{rem:g-published-pp}\leanref{rem:g-published-pp}
Our schemes sample the description in key generation, and \Cref{asm:g-ddh} is averaged over the sampler. Suppose instead that an action satisfies the \emph{pointwise} form of \Cref{asm:g-ddh}: the same bound holds conditioned on each valid description, for all sufficiently large $\mathsf b$, for every circuit of the given size, which may then depend on the description. The pointwise form implies \Cref{asm:g-ddh}. Under the pointwise form one may draw one description at each bit length, publish it once as a public setup, and give it to all algorithms and all adversaries as an additional input, in place of running $\mathsf{Setup}$ in key generation; the security proof of \Cref{sec:g-levelled} applies with the description fixed.
\end{proposition}

\begin{proof}
Averaging over the sampler shows that the pointwise form implies \Cref{asm:g-ddh}. The security proof of \Cref{sec:g-levelled} applies with the description fixed, since each of its reductions receives one Diffie--Hellman instance with the same description as the keys.
\end{proof}

\subsection{Quantum operations}\label{sec:g-quantum}

The evaluator of Part~II applies gates of our set (\Cref{sec:prelims-conv}) and computational-basis measurements of one qubit to fresh qubits, under classical control, and one further operation, the coherent action. All of them are exact except the coherent action, whose implementation fails with a small probability over its tape (\Cref{lem:g-implement}).

\paragraph{Conventions.} Phases are measured in turns: a real number $\phi$ stands for $\mathrm e^{2\pi\mathrm i\phi}$, so only $\phi$ modulo $1$ matters, and $\circdist\phi$ is its distance to the nearest integer. For $\phi\in\R$, the \emph{equatorial} states are $\ket{\pm_\phi}=(\ket0\pm\mathrm e^{2\pi\mathrm i\phi}\ket1)/\sqrt2$, and $\ket+=\ket{+_0}$. A \emph{group register} is a register of $\mathsf b$ qubits; it holds an integer $0\le\mathfrak g<2^{\mathsf b}$ as the basis state $\ket{\mathfrak g}$ of its binary representation, and the states $\ket{\mathfrak g}$ with $\mathfrak g\in\mathbb G$ span its \emph{group subspace}. A \emph{point register} holds a string of the length of an encoding; the encodings of points span its \emph{point subspace}.

\paragraph{Exact gates and reversible circuits.} Our gate set gives the following gates exactly. With $\mathsf T=\mathrm{diag}(1,\mathrm e^{\mathrm i\pi/4})$ the $\pi/8$ gate and $\mathsf H$ the Hadamard gate, $\mathsf S=\mathrm{diag}(1,\mathrm i)=\mathsf T^2$ and $\mathsf S^{-1}=\mathsf T^6$; the NOT gate is $\mathsf H\mathsf T^4\mathsf H$; and the Toffoli gate has an exact circuit over the Hadamard, $\pi/8$, inverse $\pi/8$ and CNOT gates \cite[Figure~13]{ammr13}, where $\mathsf T^{-1}=\mathsf T^7$. So a reversible circuit of NOT, CNOT and Toffoli gates, which permutes bit strings, becomes a quantum circuit over our gate set that applies the same permutation to basis states. Every classical computation that the evaluator applies to a register in superposition is of this kind: a Boolean circuit for it is computed gate by gate into fresh bits with Toffoli, CNOT and NOT gates, its result is copied out by CNOT gates, and the gates are undone in reverse order, which returns the fresh bits to $0$; and a permutation $\mathsf P$ of strings for which circuits compute $\mathsf P$ and $\mathsf P^{-1}$ replaces its input by its output, by computing $\mathsf P(\mathfrak w)$ into a fresh register and then adding $\mathsf P^{-1}(\mathsf P(\mathfrak w))=\mathfrak w$ to the input register, which clears it. Such circuits have size polynomial in the size of the Boolean circuits.

\paragraph{The operations.} The evaluator uses four kinds of operation.
\begin{enumerate}[label=(\roman*)]
\item \emph{Uniform actor.} Apply $\mathsf H$ to each qubit of a group register in the state $\ket0$, compute the bit $[\mathfrak g<|\mathbb G|]$ into a fresh qubit by a reversible comparison, and measure that qubit. On outcome $1$, the register is in the state $|\mathbb G|^{-1/2}\sum_{\mathfrak g\in\mathbb G}\ket{\mathfrak g}$, since the projection of the uniform superposition of all $2^{\mathsf b}$ basis states onto the group subspace is uniform on it. On outcome $0$, discard the register and start again, with at most $\mathsf b^2$ attempts; each attempt succeeds with probability $|\mathbb G|/2^{\mathsf b}\ge1/2$, so the preparation is \emph{exhausted} with probability at most $2^{-\mathsf b^2}$.
\item \emph{Coherent action.} The unitary $U_\star\ket{\mathfrak g}\ket x\ket{\mathfrak w}=\ket{\mathfrak g}\ket x\ket{\mathfrak w\oplus(\mathfrak g\star x)}$ on a group register, a point register and a third register of the length of an encoding, for $\mathfrak g\in\mathbb G$ and $x\in\mathcal X$ (\Cref{lem:g-implement}).
\item \emph{Hadamard tests.} For $\mathfrak c\in\mathbb G$, the \emph{controlled translation by $-\mathfrak c$} acts on a control qubit and a group register; it maps $\ket1\ket{\mathfrak g}$ to $\ket1\ket{\res{\mathfrak g-\mathfrak c}{|\mathbb G|}}$ for $\mathfrak g\in\mathbb G$, and fixes all other basis states. It is a permutation of basis states, applied exactly by a reversible circuit as above. A \emph{test} of type $\cos$ (respectively $\sin$) with constant $\mathfrak c$ prepares a control qubit in $\ket+$, applies the controlled translation by $-\mathfrak c$, applies nothing (respectively $\mathsf S^{-1}$) to the control, then $\mathsf H$, and measures the control; it \emph{scores} $+1$ on outcome $0$ and $-1$ on outcome~$1$. If the group register is in an eigenvector of the translation by $-\mathfrak c$ with eigenvalue $\mathrm e^{2\pi\mathrm i\phi}$, the controlled translation puts the control into $\ket{+_\phi}$ and leaves the register unchanged; $\mathsf S^{-1}$ turns $\ket{+_\phi}$ into $\ket{+_{\phi-1/4}}$; and $\mathsf H\ket{+_\phi}$ gives outcome $0$ with probability $|1+\mathrm e^{2\pi\mathrm i\phi}|^2/4=(1+\cos2\pi\phi)/2$. So the score has mean $\cos2\pi\phi$ (respectively $\cos2\pi(\phi-1/4)=\sin2\pi\phi$), and the register keeps its state.
\item \emph{Quarter-turn measurement.} For $\vartheta\in\{0,1,2,3\}$, the \emph{quarter-turn measurement at $\vartheta$} applies $\mathsf S^{-\vartheta}$, then $\mathsf H$, to a qubit and measures it, as in the blind computation of \cite[Protocol~1]{bfk09}. Since $\mathsf S^{-\vartheta}\ket{+_\phi}=\ket{+_{\phi-\vartheta/4}}$, on the state $\ket{+_\phi}$ it gives
\[
\text{the outcome }0\quad\text{with probability}\quad\frac{1+\cos2\pi(\phi-\vartheta/4)}2 .
\]
\end{enumerate}
The tests replace the Fourier transform over $\mathbb G$ that two-point hidden-shift sampling usually ends with: the eigenvalues of the translations, which the tests estimate, are what a Fourier transform would measure (\Cref{lem:g-label}).

The coherent action comes from \Cref{def:g-action}(e). The next lemma says that its implementation by the circuit of a fresh tape changes the outcomes of a procedure only with a small probability, and that this probability enters as one term of a convex combination, which is the form the later lemmas use.

\begin{lemma}[The coherent action]\label{lem:g-implement}\leanref{lem:g-implement}
Let $\mathsf{pp}$ be a valid description at a bit length $\mathsf b$ at which the bound of \Cref{def:g-action}(e) holds.
\begin{enumerate}[label=(\alph*)]
\item For a good tape $\mathfrak r$, the circuit $\mathsf V_{\mathfrak r}$, with each NOT and Toffoli gate replaced by its exact circuit over our gate set, maps $\ket{\mathfrak g}\ket x\ket{\mathfrak w}\ket0$ to $(U_\star\ket{\mathfrak g}\ket x\ket{\mathfrak w})\ket0$ for every $\mathfrak g\in\mathbb G$, $x\in\mathcal X$ and string $\mathfrak w$ of the length of an encoding, where the last register holds the work bits.
\item Consider a procedure that, on a classical input, applies to fresh qubits gates of our set, computational-basis measurements of one qubit and $U_\star$, each chosen as a function of the input and of the earlier outcomes. Suppose that every run of it applies $U_\star$ at most $\mathsf M$ times, and that, when every application is exact, each application of $U_\star$ receives a state supported, jointly with all other registers, on the span of the states $\ket{\mathfrak g}\ket x\ket{\mathfrak w}$ of (a). If every application of $U_\star$ is replaced by $\mathsf V_{\mathfrak r}$ for a fresh uniform tape $\mathfrak r$, with fresh work qubits, then the joint state of all outcomes other than the tapes and of all remaining registers at the end is $(1-\mathsf p)\varrho+\mathsf p\varrho'$, where $\varrho$ is that state when every application is exact, $\varrho'$ is some state and $\mathsf p\le\mathsf M\cdot2^{-\mathsf b^2}$.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{(a)} By \Cref{def:g-action}(e), $\mathsf V_{\mathfrak r}$ permutes bit strings and maps the string $(\mathfrak g,x,\mathfrak w,0)$ to $(\mathfrak g,x,\mathfrak w\oplus(\mathfrak g\star x),0)$; with the exact circuits for its gates, it applies this permutation to basis states.

\emph{(b)} Draw in advance $\mathsf M$ independent uniform tapes $\mathfrak r_1,\dots,\mathfrak r_{\mathsf M}$, and let the $j$-th application in a run use $\mathfrak r_j$; each application then uses a fresh uniform tape, as required. The tapes are independent of everything else, and by \Cref{def:g-action}(e) and a union bound, all of them are good except with probability $\mathsf p\le\mathsf M\cdot2^{-\mathsf b^2}$. Fix good tapes. We claim that the procedure with these tapes produces exactly the state $\varrho$. Indeed, before the first application the two runs agree; if they agree up to the $j$-th application, then the state that it receives is the one of the exact run, which is supported on the span of (a), so by (a) and linearity $\mathsf V_{\mathfrak r_j}$ acts on it as $U_\star$ and returns its work qubits to $\ket0$, which are then discarded; and the operations after it are the same in both runs. So the final state, averaged over the tapes, is $(1-\mathsf p)\varrho+\mathsf p\varrho'$, where $\varrho'$ is the final state averaged over the tuples of tapes that contain a bad tape.
\end{proof}

\subsection{Parameters}\label{sec:g-params}

All parameters are functions of $\lambda$ through $v=\lceil\log(\lambda+2)\rceil$, except the number of internal lanes, which also depends on the number of nodes of the circuit to be evaluated. None depends on $\epsA$ or on the depth bound. \Cref{tab:g-requirements} says what each requirement on the parameters is for.

\begin{table}[htp]
\centering
\small
\begin{tabular}{@{}p{0.16\textwidth}p{0.2\textwidth}p{0.58\textwidth}@{}}
\toprule
Requirement & Parameters & Purpose\\
\midrule
Rounding error & \raggedright first grid $Q\ge2^{14}\mathsf b$ & \raggedright $Q$ is square-free, so the Chinese remainder theorem splits a residue modulo $Q$ into $\mathsf r=O(\log\mathsf b)$ residues modulo small primes; rounding a weight to it moves a sum of $\mathsf b$ weights by at most $2^{-15}$ of a turn (\Cref{lem:g-lane}) \tabularnewline
Rounding error & \raggedright second grid $U\ge4096\sqrt{\mathsf r}$ & \raggedright keeps the sum of $\mathsf r$ independent stochastic roundings within $2^{-13}$ of a turn on average (\Cref{lem:g-lane}) \tabularnewline
Amplification & \raggedright $\mathsf c=201$ & \raggedright the number of votes per majority: a gate takes the majority of $\mathsf c$ reads of each operand (\Cref{cons:g-levelled}) \tabularnewline
Gate error & \raggedright $W$, $E$ and $\kappa_i$ & \raggedright a gate depends on $W$ formal bits, so its polynomial has at most $2^W$ terms, each a product of at most $\mathsf cU$ predicates; each multiplication by a predicate errs by at most $2^{-E-2}$, so the whole gate errs by at most $2^{-20}$; and $\kappa_i$ is the exponent of the prime power that absorbs the rounding of the coefficients at the $i$-th multiplication (\Cref{lem:g-gate}) \tabularnewline
\raggedright Hardness margin; dictionary size & \raggedright bit length $\mathsf b$ & \raggedright $\mathsf b$ grows faster than every power of $v$, so $2^{\mathsf b^{\epsA}}$ exceeds every polynomial in $\lambda$ for every $\epsA>0$; and it grows slowly enough that $\log J\le v$: the degree bound is $g=2^{O(\sqrt{\log\mathsf b}\,\log\log\mathsf b)}$, and $\log\mathsf b=\Theta((\log v)^{3/2})$, so $\log J\le g\lceil\log(\mathsf b+1)\rceil=v^{o(1)}$ (\Cref{lem:g-sizes}) \tabularnewline
Amplification & \raggedright internal lanes $\nu_{\mathrm{in}}(\sigma)$ & \raggedright internal bundles have $\nu_{\mathrm{in}}(\sigma)$ lanes, so that a union bound over all nodes of the circuit stays small (\Cref{sec:g-levelled}) \tabularnewline
\bottomrule
\end{tabular}
\caption{What the requirements on the parameters of Part~II are for (\Cref{def:g-params}). The powers of two make the draws from fair coins exact.}
\label{tab:g-requirements}
\end{table}

\begin{definition}[Parameters of Part~II]\label{def:g-params}\leanref{def:g-params}
The parameters at $\lambda\ge0$ are the following.
\begin{enumerate}[label=(\arabic*)]
\item \emph{Bit length.} $v=\lceil\log(\lambda+2)\rceil$, $G=\lceil\log v\rceil$, and
\[
\mathsf b=2^{G\max(4,\lceil\sqrt{G}\rceil)}+8 .
\]
The group action is used at bit length $\mathsf b$: key generation runs $\mathsf{Setup}(1^{\mathsf b})$.
\item \emph{Two grids.} Let $\varpi_1<\varpi_2<\cdots$ be the primes in increasing order, let $\mathsf r$ be the least integer with $Q=\varpi_1\varpi_2\cdots\varpi_{\mathsf r}\ge2^{14}\mathsf b$, and let $\hat Q_k=\res{(Q/\varpi_k)^{-1}}{\varpi_k}$ for $1\le k\le\mathsf r$. Let $U$ be the least power of two that is at least $4096\sqrt{\mathsf r}$.
\item \emph{Gate polynomials.} $\mathsf c=201$, $W=2\mathsf c\mathsf r\log U$ and $E=W+\lceil\log(\mathsf cU+1)\rceil+20$. Let $g_0=0$ and, for $1\le i\le\mathsf cU$,
\[
\kappa_i=E+1+g_{i-1}\lceil\log(\mathsf b+1)\rceil,\qquad g_i=g_{i-1}+2\varpi_{\mathsf r}\kappa_i ;
\]
the degree bound is $g=g_{\mathsf cU}$.
\item \emph{Dictionary.} $\mathcal I$ is the set of subsets of $\{0,\dots,\mathsf b-1\}$ with at most $g$ elements, ordered first by size and then lexicographically, and $J=|\mathcal I|=\sum_{i\le\min(\mathsf b,g)}\binom{\mathsf b}i$.
\item \emph{Lanes.} $\nu$ is the least power of two that is at least $2^{16}(v^2+1)$. For an integer $\sigma\ge0$, the number of nodes of the circuit that an evaluation computes (its layered form in \Cref{cons:g-levelled}, its gates in any order in \Cref{cons:g-closed}), $\nu_{\mathrm{in}}(\sigma)$ is the least power of two that is at least $2^{16}(v^2+1+\lceil\log(\sigma+2)\rceil)$.
\end{enumerate}
\end{definition}

The next lemma collects what the proofs of Part~II need of the parameters. Part~(b) says that the reductions of the security proof fall in the range of \Cref{asm:g-ddh} for every fixed $\epsA>0$, and parts~(a) and~(c) give the conditions of the lemmas on one transition. We prove it in \Cref{app:g-params}.

\begin{lemma}[Parameters]\label{lem:g-params}\leanref{lem:g-params}
Consider the parameters of \Cref{def:g-params} as functions of $\lambda$.
\begin{enumerate}[label=(\alph*)]
\item For every $\lambda\ge0$, $v^4+8\le\mathsf b\le2^{12v}+8$ and $\log(\mathsf b-8)\ge(\log v)^{3/2}$; $v\ge2$ for $\lambda\ge1$. Moreover, $\log\mathsf b=O((\log v)^{3/2})$.
\item For every constant $c>0$, $\mathsf b^c/v\to\infty$ as $\lambda\to\infty$; in particular $\mathsf b\to\infty$, so $\mathsf b$ exceeds any fixed threshold for all sufficiently large $\lambda$. Hence, for every $\epsA>0$ and every polynomial $\mathsf h$ with $\mathsf h(\lambda)>0$ for all $\lambda$, for all sufficiently large $\lambda$,
\[
\mathsf h(\lambda)\le2^{\mathsf b^{\epsA}},\qquad2^{-\mathsf b^{\epsA}}\le\frac1{\mathsf h(\lambda)},\qquad2^{-\sqrt{\mathsf b}}\le\frac1{\mathsf h(\lambda)}\qquad\text{and}\qquad\mathsf h(\lambda)\cdot2^{-\mathsf b^2}\le\frac1{\mathsf h(\lambda)} .
\]
\item For all sufficiently large $\lambda$: $\log J\le v$; $2^{\mathsf b-1}\ge2^{14}J$; and $2^{-\mathsf b^2}\sum_{k\le\mathsf r}\varpi_k\le0.001$. For every effective group action of prime order, for all sufficiently large $\lambda$ (depending on the action), the bounds of \Cref{def:g-action}(a), (d) and (e) hold at $\mathsf b$.
\end{enumerate}
\end{lemma}

\begin{remark}[Galactic parameters of Part~II]\label{rem:g-galactic}\leanref{rem:g-galactic}
The theorems of Part~II are asymptotic: the scheme has no parameter tests and no branch for small $\lambda$, and its algorithms run as described at every $\lambda$. The explicit conditions of \Cref{lem:g-params}(c) begin to hold at about $\lambda\approx2^{2^{2.9\cdot10^{29}}}$, and they hold at every $\lambda$ from about $2^{2^{2.4\cdot10^{30}}}$ on; the last of them to hold is $J\le2^v$, which fails again on three ranges in between, where the second grid $U$ doubles (\Cref{app:g-params}). The bounds of \Cref{def:g-action} hold from a bit length that depends on the action. The costs are galactic in a second way: for all sufficiently large $\mathsf b$, one evaluation of the action of \Cref{app:g-instance} takes at most $2^{1.4\cdot10^5}(\mathsf b^4+2)^{330}$ bit operations (\Cref{lem:gi-cost}), where $\mathsf b^4$ is the bit length of its field characteristic. The thresholds above were computed by the script \texttt{v3\_threshold.py}, and the counts behind this cost by the script \texttt{v3\_instance.py}, both in the repository \repourl.
\end{remark}

\section{One transition}\label{sec:g-transition}

A transition moves a bit from lanes that are read under one action secret $\mathfrak a'$ to a lane that is read under the next secret $\mathfrak a$. Its public data are the action pairs, which encrypt under $\mathfrak a$ every monomial of degree at most $g$ in the bits of $\mathfrak a'$. Its output is one qubit whose phase is, up to a small error, a public polynomial of the bits of $\mathfrak a'$ plus $\bar\xi\mathfrak a/|\mathbb G|$, for a public header $\bar\xi$; \Cref{sec:g-read} turns it into a lane.

In \Cref{sec:g-pairs} we define the action pairs (\Cref{def:g-pairs}). \Cref{sec:g-labels} defines one trial (\Cref{cons:g-trial}) and shows that it leaves a qubit with a uniform label, which it finds (\Cref{lem:g-estimate,lem:g-label}). \Cref{sec:g-fusion} defines phase sampling and fusion (\Cref{cons:g-phase}) and proves the main lemma of this section, \Cref{lem:g-phase}. Throughout, $\mathsf{pp}$ is a valid description at the bit length $\mathsf b$, with group $\mathbb G$ and set $\mathcal X$.

\subsection{Action pairs}\label{sec:g-pairs}

\begin{definition}[Action pairs]\label{def:g-pairs}\leanref{def:g-pairs}
Let $x\in\mathcal X$ and $\mathfrak a,\mathfrak a'\in\mathbb G$. The \emph{action pairs of $\mathfrak a'$ under $\mathfrak a$ at the origin $x$} are the $J$ pairs of points
\[
(x_I,x'_I)=\big(\mathfrak b_I\star x,\ (\mathfrak b_I+\mathfrak a'[I])\star(\mathfrak a\star x)\big),\qquad I\in\mathcal I,
\]
listed in the order of $\mathcal I$, where the actors $\mathfrak b_I$ are uniform in $\mathbb G$ and independent. The pair of $I$ has the hidden shift $\mathfrak a+\mathfrak a'[I]$.
\end{definition}

The monomials are those of the bits of $\mathfrak a'$ itself; there is no other key. In the levelled scheme, the pairs of level $\iota$ are those of $\mathfrak a_{\iota-1}$ under $\mathfrak a_\iota$ at the origin $x_\iota$ (\Cref{cons:g-levelled}). The definition also allows $\mathfrak a'=\mathfrak a$, which a closed key uses (\Cref{sec:g-cycle}). Anyone who knows $y=\mathfrak a\star x$ and a bit $\beta$ can form a pair with hidden shift $\mathfrak a+\beta$ and a uniform actor, as $(\mathfrak b\star x,(\mathfrak b+\beta)\star y)$ (the public-key encryption of \cite[Section~8.1]{bdklp22}); this is how the schemes encrypt and how the reductions of \Cref{sec:g-levelled} form pairs.

\subsection{Labels}\label{sec:g-labels}

Two-point hidden-shift sampling, the first step of Kuperberg's algorithm for the dihedral hidden subgroup problem \cite[Section~3]{kuperberg05}, of Regev's \cite[Section~2.2]{regev04} and, for isogenies, of Childs, Jao and Soukharev's \cite[Section~5 and Appendix~A]{cjs14}, turns a pair of points with hidden shift $\mathfrak c$ into one qubit whose phase is a multiple of $\mathfrak c/|\mathbb G|$: superpose the two points, act on them by a uniform superposition of actors, and measure the resulting point. The multiple, the label, is usually read by a Fourier transform over $\mathbb G$ applied to the actors. We read it instead by Hadamard tests of translations, following Kitaev's eigenvalue estimation \cite[equations~(16)--(19) and Lemmas~8--10]{kitaev95}: the tests estimate $\cos$ and $\sin$ of $2\pi\cdot2^i\xi/|\mathbb G|$ for $i=0,\dots,\mathsf b$, and the label is found from the doublings, one bit at a time.

\begin{construction}[One trial]\label{cons:g-trial}\leanref{cons:g-trial}
A \emph{trial} on a pair $(x,x')$ of points, given by their encodings, uses fresh qubits and coins and does the following.
\begin{enumerate}
\item \emph{Actor.} Prepare a uniform actor in a group register (\Cref{sec:g-quantum}, operation (i)). If the preparation is exhausted, the trial \emph{fails}.
\item \emph{Point.} Prepare the \emph{trial qubit} in the state $\ket+$. Write $x$ into a fresh point register if the trial qubit is $\ket0$ and $x'$ if it is $\ket1$, by NOT gates at the positions where $x$ has a $1$ and CNOT gates controlled by the trial qubit at the positions where $x$ and $x'$ differ. Apply the coherent action to the group register, the point register and a fresh register of zeros; clear the point register by the same gates as before; measure the third register in the computational basis and discard the outcome.
\item \emph{Tests.} For each $i=0,\dots,\mathsf b$, make $2^{18}(\mathsf b+1)^2$ tests of type $\cos$ and as many of type $\sin$ with the constant $\res{2^i}{|\mathbb G|}$ on the group register (operation (iii)), and let $\hat c_i$ and $\hat s_i$ be the means of their scores. Discard the group register.
\item \emph{Estimate.} For $i\le\mathsf b$, let the \emph{axis} $\tilde\phi_i$ be the element of $(0,1/4,1/2,3/4)$ at which the corresponding element of $(\hat c_i,\hat s_i,-\hat c_i,-\hat s_i)$ is largest, the first one on a tie. Let $\hat\phi_{\mathsf b}=\tilde\phi_{\mathsf b}$, and, for $i=\mathsf b-1,\dots,0$, let $\hat\phi_i$ be the one of $\hat\phi_{i+1}/2$ and $\hat\phi_{i+1}/2+1/2$ that is nearer to $\tilde\phi_i$ in the distance $\circdist{\cdot}$, the first one on a tie. The \emph{estimate} is $\hat\xi=\res{\round{|\mathbb G|\hat\phi_0}}{|\mathbb G|}\in\mathbb G$.
\end{enumerate}
The trial outputs $\hat\xi$ and the trial qubit.
\end{construction}

Every $\hat\phi_i$ lies in $[0,1)$ and has a denominator dividing $2^{\mathsf b+2}$, so step~4 is exact rational arithmetic on $O(\mathsf b)$ bits. Step~4 is a deterministic function of the means; the next lemma says when it returns a given label.

\begin{lemma}[Estimating a label]\label{lem:g-estimate}\leanref{lem:g-estimate}
Let $\xi\in\mathbb G$, and let $\phi_i\in[0,1)$ be congruent to $2^i\xi/|\mathbb G|$ modulo~$1$, for $0\le i\le\mathsf b$. If $|\hat c_i-\cos2\pi\phi_i|<1/32$ and $|\hat s_i-\sin2\pi\phi_i|<1/32$ for every $i\le\mathsf b$, then step~4 of \Cref{cons:g-trial} returns $\hat\xi=\xi$.
\end{lemma}

\begin{proof}
The four numbers $\cos2\pi\phi_i$, $\sin2\pi\phi_i$, $-\cos2\pi\phi_i$ and $-\sin2\pi\phi_i$ are the numbers $\cos2\pi(\phi_i-\tilde\phi)$ for the four quarter turns $\tilde\phi$, and the largest of them is at least $1/\sqrt2$, as $\cos^2+\sin^2=1$. The estimate at the axis $\tilde\phi_i$ is at least the estimate at that quarter turn, which exceeds $1/\sqrt2-1/32$; so $\cos2\pi(\phi_i-\tilde\phi_i)>1/\sqrt2-2/32>1/2$, and hence $\circdist{\phi_i-\tilde\phi_i}<1/6$.

We claim that $\circdist{\hat\phi_i-\phi_i}<2^{i-\mathsf b}/6$ for every $i\le\mathsf b$, by induction downwards from $i=\mathsf b$, where it is the bound on the axis. Let $i<\mathsf b$ and $\hat\phi_{i+1}\equiv\phi_{i+1}+\Delta$ with $|\Delta|<2^{i+1-\mathsf b}/6\le1/6$. Since $2\phi_i\equiv\phi_{i+1}$, the two halves $\phi_{i+1}/2$ and $\phi_{i+1}/2+1/2$ of $\phi_{i+1}$ include $\phi_i$ modulo~$1$, so one of the two candidates for $\hat\phi_i$, call it $h$, satisfies $h\equiv\phi_i+\Delta/2$, and $\circdist{h-\phi_i}<2^{i-\mathsf b}/6\le1/12$. Then $\circdist{h-\tilde\phi_i}<1/12+1/6=1/4$, while the other candidate, half a turn away from $h$, is at distance more than $1/2-1/4=1/4$ from $\tilde\phi_i$. So $\hat\phi_i=h$, which proves the claim. At $i=0$, as $|\mathbb G|<2^{\mathsf b}$, it gives $\circdist{\hat\phi_0-\xi/|\mathbb G|}<1/(6|\mathbb G|)$: the number $|\mathbb G|\hat\phi_0$ lies within $1/6$ of an integer congruent to $\xi$ modulo $|\mathbb G|$, which is therefore its rounding, and $\hat\xi=\xi$.
\end{proof}

The next lemma describes the output of one trial. Its proof expands the actor in the eigenvectors of the translations; the circuit never computes this expansion.

\begin{lemma}[The label of one trial]\label{lem:g-label}\leanref{lem:g-label}
Let $x,x'\in\mathcal X$ have hidden shift $\mathfrak c$, and make a trial on $(x,x')$ with the exact coherent action. The trial fails with probability at most $2^{-\mathsf b^2}$. Given that it does not fail, the joint state of its estimate $\hat\xi$ and its trial qubit is
\[
\sum_{\xi\in\mathbb G}\frac1{|\mathbb G|}\sum_{\hat\xi\in\mathbb G}\mathsf p(\hat\xi\mid\xi)\,\ket{\hat\xi}\!\bra{\hat\xi}\otimes\ket{+_{\xi\mathfrak c/|\mathbb G|}}\!\bra{+_{\xi\mathfrak c/|\mathbb G|}}
\]
for distributions $\mathsf p(\cdot\mid\xi)$ on $\mathbb G$ with $\mathsf p(\xi\mid\xi)\ge1-4(\mathsf b+1)\mathrm e^{-128(\mathsf b+1)^2}$, and all other registers of the trial have been measured or discarded.
\end{lemma}

We call $\xi$ the \emph{label} of the trial. In words: the label is uniform, the trial qubit is $\ket{+_{\xi\mathfrak c/|\mathbb G|}}$ given the label, and the estimate equals the label except with probability at most $4(\mathsf b+1)\mathrm e^{-128(\mathsf b+1)^2}$. A trial uses fresh registers, so the same holds conditionally on everything that happened before it.

\begin{proof}
The preparation of the actor is exhausted with probability at most $2^{-\mathsf b^2}$ (\Cref{sec:g-quantum}); assume that it is not.

\emph{After the point measurement.} Write $x^{(0)}=x$ and $x^{(1)}=x'$. After step~2 up to the measurement, the point register is back to zeros, and the group register, the trial qubit and the third register are in the state
\[
(2|\mathbb G|)^{-1/2}\sum_{\mathfrak g\in\mathbb G}\sum_{\beta\in\{0,1\}}\ket{\mathfrak g}\ket\beta\ket{\mathfrak g\star x^{(\beta)}} .
\] Let $\hat y$ be the measured point. For each $\beta$ exactly one $\mathfrak g_\beta$ has $\mathfrak g_\beta\star x^{(\beta)}=\hat y$; as $\mathfrak g\star x'=(\mathfrak g+\mathfrak c)\star x$, $\mathfrak g_1=\mathfrak g_0-\mathfrak c$. So the group register and the trial qubit are left in $(\ket{\mathfrak g_0}\ket0+\ket{\mathfrak g_0-\mathfrak c}\ket1)/\sqrt2$.

\emph{Eigenvectors.} For $\xi\in\mathbb G$ let $\ket{\upsilon_\xi}=|\mathbb G|^{-1/2}\sum_{\mathfrak g\in\mathbb G}\mathrm e^{2\pi\mathrm i\xi\mathfrak g/|\mathbb G|}\ket{\mathfrak g}$. These vectors are orthonormal, $\ket{\mathfrak g}=|\mathbb G|^{-1/2}\sum_\xi\mathrm e^{-2\pi\mathrm i\xi\mathfrak g/|\mathbb G|}\ket{\upsilon_\xi}$, and the translation $\ket{\mathfrak g}\mapsto\ket{\res{\mathfrak g-\mathfrak c'}{|\mathbb G|}}$ maps $\ket{\upsilon_\xi}$ to $\mathrm e^{2\pi\mathrm i\xi\mathfrak c'/|\mathbb G|}\ket{\upsilon_\xi}$. Expanding both basis states,
\[
\frac{\ket{\mathfrak g_0}\ket0+\ket{\mathfrak g_0-\mathfrak c}\ket1}{\sqrt2}=\frac1{\sqrt{|\mathbb G|}}\sum_{\xi\in\mathbb G}\mathrm e^{-2\pi\mathrm i\xi\mathfrak g_0/|\mathbb G|}\ket{\upsilon_\xi}\otimes\ket{+_{\xi\mathfrak c/|\mathbb G|}} .
\]

\emph{The tests.} A test with constant $\res{2^i}{|\mathbb G|}$ acts on $\ket{\upsilon_\xi}$ and its control as on an eigenvector with phase $\phi_i(\xi)\equiv2^i\xi/|\mathbb G|$ (\Cref{sec:g-quantum}): each outcome multiplies $\ket{\upsilon_\xi}$ by an amplitude whose squared modulus is the probability of that outcome on such an eigenvector, and leaves the trial qubit alone. For a sequence $\mathbf w$ of outcomes of all tests, the unnormalized state is therefore $|\mathbb G|^{-1/2}\sum_\xi\mathrm e^{-2\pi\mathrm i\xi\mathfrak g_0/|\mathbb G|}A_{\mathbf w}(\xi)\ket{\upsilon_\xi}\otimes\ket{+_{\xi\mathfrak c/|\mathbb G|}}$, where $A_{\mathbf w}(\xi)$ is the product of the amplitudes. Discarding the group register removes the cross terms, since the $\ket{\upsilon_\xi}$ are orthonormal; the outcomes and the trial qubit are left in $\sum_{\mathbf w}\sum_\xi|\mathbb G|^{-1}|A_{\mathbf w}(\xi)|^2\ket{\mathbf w}\!\bra{\mathbf w}\otimes\ket{+_{\xi\mathfrak c/|\mathbb G|}}\!\bra{+_{\xi\mathfrak c/|\mathbb G|}}$. Here $|A_{\mathbf w}(\xi)|^2$ is the probability of $\mathbf w$ when the tests are independent and each scores with mean $\cos2\pi\phi_i(\xi)$ or $\sin2\pi\phi_i(\xi)$. As $\hat\xi$ is a function of $\mathbf w$, this is the claimed form, with $\mathsf p(\cdot\mid\xi)$ the law of $\hat\xi$ under these independent tests.

\emph{The estimate.} Under this law, each of the $2(\mathsf b+1)$ means is a mean of $2^{18}(\mathsf b+1)^2$ independent scores in $[-1,1]$, so by \Cref{lem:hoeffding} (with $\mathsf k=2^{18}(\mathsf b+1)^2$, $\mathsf L=2$ and $\mathfrak d=\mathsf k/32$) it differs from its mean by at least $1/32$ with probability at most $2\exp(-\mathsf k/2048)=2\mathrm e^{-128(\mathsf b+1)^2}$. Outside these $2(\mathsf b+1)$ events, $\hat\xi=\xi$ by \Cref{lem:g-estimate}.
\end{proof}

\subsection{Phase sampling and phase fusion}\label{sec:g-fusion}

The CNOT gate and a measurement add or subtract two phases; this is the combination step of Kuperberg's algorithm \cite[Section~3]{kuperberg05}, used here to add the phases of the monomials of a polynomial.

\begin{lemma}[Phase fusion]\label{lem:g-cnot}\leanref{lem:g-cnot}
Let two qubits be in the state $\ket{+_{\phi'}}\otimes\ket{+_\phi}$. Apply a CNOT gate with the first as control and the second as target, and measure the second in the computational basis, with outcome $\mathsf z$. Then $\mathsf z$ is uniform in $\{0,1\}$, and the first qubit is left in the state $\ket{+_{\phi'+(-1)^{\mathsf z}\phi}}$.
\end{lemma}

\begin{proof}
The two qubits are in the state $\frac12\sum_{\beta,\beta'\in\{0,1\}}\mathrm e^{2\pi\mathrm i(\beta\phi'+\beta'\phi)}\ket\beta\ket{\beta'}$, and the CNOT gate maps $\ket\beta\ket{\beta'}$ to $\ket\beta\ket{\beta\oplus\beta'}$. The part with target $\ket0$ is $\frac12(\ket0+\mathrm e^{2\pi\mathrm i(\phi'+\phi)}\ket1)\ket0$, and the part with target $\ket1$ is $\frac12\mathrm e^{2\pi\mathrm i\phi}(\ket0+\mathrm e^{2\pi\mathrm i(\phi'-\phi)}\ket1)\ket1$. Each has squared norm $1/2$, which proves the claim.
\end{proof}

A polynomial with rational coefficients is put into a phase one monomial at a time. For a monomial with coefficient $\psi$, the procedure fuses trials of its pair whose labels move a running sum $\varsigma$ of signed labels towards $|\mathbb G|\psi$: a trial is kept only if adding its label would put $\varsigma/|\mathbb G|$ within a small distance of $\psi$, and its fusion then adds the label with a fair random sign. The term ends when the sign is positive; otherwise the running sum has moved and the next kept trial aims at the remaining distance.

\begin{construction}[Phase sampling and fusion]\label{cons:g-phase}\leanref{cons:g-phase}
The procedure \textbf{Phase} receives a valid description, integers $J\ge1$ and $v\ge2$, a list of $\mathsf m\le J$ pairs $(x_k,x'_k)$ of points, $k=1,\dots,\mathsf m$, and rational numbers $\psi_1,\dots,\psi_{\mathsf m}\in[0,1)$. It outputs an element $\bar\xi\in\mathbb G$, the \emph{header}, and one qubit, the \emph{accumulator}, or it \emph{fails}. It uses fresh qubits and coins, and for each coherent action the circuit $\mathsf V_{\mathfrak r}$ of a fresh uniform tape $\mathfrak r$ (\Cref{lem:g-implement}).
\begin{enumerate}
\item Prepare the accumulator in the state $\ket+$, and set $\bar\xi=0$.
\item For each $k=1,\dots,\mathsf m$ with $\psi_k\ne0$, in this order (the \emph{term} $k$), set the \emph{running sum} $\varsigma=0\in\mathbb G$ and repeat the following steps, at most $2^{21}J(v^2+1)$ times in all for this term; if the term has not ended by then, fail.
\begin{enumerate}[label=(\alph*)]
\item Make a trial on $(x_k,x'_k)$; if it fails, fail. Let $\hat\xi$ be its estimate.
\item \emph{Filter.} If $\circdist{(\varsigma+\hat\xi)/|\mathbb G|-\psi_k}>2^{-14}/J+1/|\mathbb G|$, discard the trial qubit and make the next trial.
\item \emph{Fusion.} Otherwise apply a CNOT gate with the accumulator as control and the trial qubit as target, and measure the trial qubit, with outcome $\mathsf z$. Add $(-1)^{\mathsf z}\hat\xi$ to $\bar\xi$ and to $\varsigma$, in $\mathbb G$. If $\mathsf z=0$, the term ends.
\end{enumerate}
\item Output $\bar\xi$ and the accumulator.
\end{enumerate}
\end{construction}

The filter is decided exactly by integer arithmetic: for $\psi_k=\mathsf n/\mathsf d$ with integers $0\le\mathsf n<\mathsf d$, let $\mathfrak h=\res{\mathsf d(\varsigma+\hat\xi)-|\mathbb G|\mathsf n}{|\mathbb G|\mathsf d}$; the trial passes if and only if $2^{14}J\min(\mathfrak h,|\mathbb G|\mathsf d-\mathfrak h)\le|\mathbb G|\mathsf d+2^{14}J\mathsf d$. If every $\psi_k$ is $0$, \textbf{Phase} returns $\bar\xi=0$ and the accumulator in the state $\ket+$.

\paragraph{Cost.} A run of \textbf{Phase} makes at most $\mathsf m\cdot2^{21}J(v^2+1)\le2^{21}J^2(v^2+1)$ trials. A trial makes at most $\mathsf b^2$ preparations, one coherent action and $2^{19}(\mathsf b+1)^3$ tests, each with a reversible arithmetic circuit of size polynomial in $\mathsf b$, and classical work polynomial in $\mathsf b$; a filter and an update take time polynomial in $\mathsf b$, $\log J$ and the bit length of $\psi_k$. As $\mathsf{Coh}$ runs in time polynomial in $\mathsf b$, a run of \textbf{Phase} takes time polynomial in $\mathsf b$, $J$, $v$ and the bit lengths of the $\psi_k$.

The next lemma follows the phase of the accumulator through a run in which every label is found. It describes the trials through their labels, as \Cref{lem:g-label} allows.

\begin{lemma}[The accumulator]\label{lem:g-accumulator}\leanref{lem:g-accumulator}
Let $\mathfrak a\in\mathbb G$, and consider a run of \textbf{Phase} on $\mathsf m$ pairs, the $k$-th with hidden shift $\mathfrak a+\beta_k$ for a bit $\beta_k$, with the exact coherent action, in which each trial that does not fail has a label $\xi\in\mathbb G$ and its trial qubit in the state $\ket{+_{\xi(\mathfrak a+\beta_k)/|\mathbb G|}}$, in tensor product with all other registers (\Cref{lem:g-label}). Let $\varsigma_k$ be the running sum of term $k$ ($0$ before the term starts, and for $\psi_k=0$). As long as no trial has failed and every estimate equals its label, the accumulator is in the state $\ket{+_\phi}$, in tensor product with all other registers, with $\phi\equiv\bar\xi\mathfrak a/|\mathbb G|+\sum_k\beta_k\varsigma_k/|\mathbb G|\pmod1$, all products in $\Z_{|\mathbb G|}$. If moreover every term ends, then
\[
\phi\equiv\bar\xi\mathfrak a/|\mathbb G|+\sum_{k=1}^{\mathsf m}\psi_k\beta_k+\zeta\pmod1\qquad\text{for some }|\zeta|\le\mathsf m\big(2^{-14}/J+1/|\mathbb G|\big).
\]
\end{lemma}

\begin{proof}
The claim on $\phi$ holds at the start. A fusion in term $k$ of a trial with label $\xi=\hat\xi$ adds $(-1)^{\mathsf z}\xi(\mathfrak a+\beta_k)/|\mathbb G|$ to the phase by \Cref{lem:g-cnot}, and $(-1)^{\mathsf z}\xi$ to $\bar\xi$ and to $\varsigma_k$; since $(-1)^{\mathsf z}\xi(\mathfrak a+\beta_k)=(-1)^{\mathsf z}\xi\mathfrak a+\beta_k(-1)^{\mathsf z}\xi$ in $\Z_{|\mathbb G|}$, the claim persists. A term ends with a kept trial and $\mathsf z=0$, so its final running sum passed the filter: $\varsigma_k/|\mathbb G|\equiv\psi_k+\zeta_k$ with $|\zeta_k|\le2^{-14}/J+1/|\mathbb G|$. If every term ends, the final phase is as claimed with $\zeta=\sum_k\beta_k\zeta_k$, so $|\zeta|\le\mathsf m(2^{-14}/J+1/|\mathbb G|)$.
\end{proof}

\begin{lemma}[Phase sampling and fusion]\label{lem:g-phase}\leanref{lem:g-phase}
Let $J\ge1$ and $v\ge2$ be integers with $J\le2^v$ and $\mathsf b\ge v^4+8$, and suppose that the bound of \Cref{def:g-action}(e) holds at $\mathsf b$. Let $\mathfrak a\in\mathbb G$, and run \textbf{Phase} on $\mathsf m\le J$ pairs, the $k$-th with hidden shift $\mathfrak a+\beta_k$ for a bit $\beta_k$, and on rationals $\psi_k\in[0,1)$. Then the joint state of its output is $(1-\mathsf p)\varrho_0+\mathsf p\varrho_1$, where $\mathsf p\le0.005$, $\varrho_1$ is some state (which includes failure), and $\varrho_0$ is a mixture of states $\ket{\bar\xi}\!\bra{\bar\xi}\otimes\ket{+_\phi}\!\bra{+_\phi}$ with $\bar\xi\in\mathbb G$ and
\[
\phi\equiv\bar\xi\mathfrak a/|\mathbb G|+\sum_{k=1}^{\mathsf m}\psi_k\beta_k+\zeta\pmod1\qquad\text{for some }|\zeta|\le2^{-14}+J/|\mathbb G|,
\]
where $\bar\xi\mathfrak a$ is computed in $\Z_{|\mathbb G|}$. \textbf{Phase} makes at most $2^{21}J^2(v^2+1)$ trials, and it runs in time polynomial in $\mathsf b$, $J$, $v$ and the bit lengths of the $\psi_k$.
\end{lemma}

The probabilities are over the coins and measurements of \textbf{Phase} alone, for fixed pairs and coefficients; so the lemma also holds conditionally on any history that fixes them. Nothing is assumed of the header, which may depend on all the labels.

\begin{proof}
Let $\mathsf M=2^{21}J^2(v^2+1)$; a run makes at most $\mathsf m\cdot2^{21}J(v^2+1)\le\mathsf M$ trials, each with one coherent action. In each trial the coherent action receives a state in the span of \Cref{lem:g-implement}(a), since the group register holds the uniform actor and the point register holds $x_k$ or $x'_k$. By \Cref{lem:g-implement}(b), the output state is $(1-\mathsf p_1)\varrho+\mathsf p_1\varrho'$ with $\mathsf p_1\le\mathsf M\cdot2^{-\mathsf b^2}$, where $\varrho$ is the output state with the exact coherent action. From now on the coherent action is exact.

\emph{Trials through their labels.} By \Cref{lem:g-label}, a trial of term $k$, whose pair has hidden shift $\mathfrak a+\beta_k$, fails with probability at most $2^{-\mathsf b^2}$; otherwise, given everything before it, its label $\xi$ is uniform, its qubit is $\ket{+_{\xi(\mathfrak a+\beta_k)/|\mathbb G|}}$ given $\xi$, and $\hat\xi\ne\xi$ with probability at most $\varepsilon=4(\mathsf b+1)\mathrm e^{-128(\mathsf b+1)^2}$. By linearity, and because each trial acts on fresh registers in tensor product with the rest, the output of the run is the average over an ensemble in which each label is uniform and independent of everything before it: we carry the label of each trial, the index $\xi$ of the decomposition in \Cref{lem:g-label}, as a classical value in an extra register that no operation of \textbf{Phase} touches, and trace these registers out at the end. Call a trial \emph{bad} if it fails or $\hat\xi\ne\xi$, and let $\mathsf B$ be the event, in this extended process, that some trial is bad or some term reaches its cap. Then $\varrho=(1-\mathsf p_2)\varrho_0+\mathsf p_2\varrho'_1$ with $\mathsf p_2=\Pr[\mathsf B]$, where $\varrho_0$ is the output state given the complement of $\mathsf B$. We show that $\varrho_0$ has the claimed form and bound $\mathsf p_2$.

\emph{The phase.} Outside $\mathsf B$ every term ends, so by \Cref{lem:g-accumulator} the accumulator is $\ket{+_\phi}$ with $\phi$ as claimed and $|\zeta|\le\mathsf m(2^{-14}/J+1/|\mathbb G|)\le2^{-14}+J/|\mathbb G|$, as $\mathsf m\le J$.

\emph{The caps.} Couple the run with one in which every estimate equals its label and no trial fails; the two agree up to the first bad trial. In the coupled run, a trial of term $k$ has a uniform label given everything before it; it passes the filter for every label $\xi$ with $(\varsigma+\xi)/|\mathbb G|$ in a closed arc of length $2^{-14}/J+1/|\mathbb G|$ starting at $\psi_k$, that is, for at least $\lfloor|\mathbb G|\cdot2^{-14}/J+1\rfloor\ge|\mathbb G|\cdot2^{-14}/J$ labels, and then $\mathsf z=0$ with probability $1/2$, by \Cref{lem:g-cnot}. So each trial ends the term with probability at least $2^{-15}/J$ given everything before it, and the term reaches its cap with probability at most $(1-2^{-15}/J)^{2^{21}J(v^2+1)}\le\mathrm e^{-64(v^2+1)}$.

\emph{The total.} A union bound over the at most $\mathsf M$ trials and the at most $J$ terms gives $\mathsf p_2\le\mathsf M(2^{-\mathsf b^2}+\varepsilon)+J\mathrm e^{-64(v^2+1)}$. Since $J\le2^v$, $v\ge2$ and $\mathsf b\ge v^4+8$, we have $\mathsf M\le2^{21+2v}(v^2+1)\le2^{21+4v}\le2^{2\mathsf b}$, $\varepsilon\le2^{-\mathsf b^2}$ and $\mathsf b\ge24$; so the output state is $(1-\mathsf p)\varrho_0+\mathsf p\varrho_1$ with $\mathsf p\le\mathsf p_1+\mathsf p_2\le3\cdot2^{2\mathsf b-\mathsf b^2}+2^v\mathrm e^{-64(v^2+1)}<0.005$.

\emph{Cost.} The bounds on the trials and on the time were counted after \Cref{cons:g-phase}.
\end{proof}

\section{The read and the gate}\label{sec:g-read}

A lane is the classical record of one measured qubit, and its read under a key $\mathfrak a$ guesses the bit $\beta$ in a phase $\bar\xi\mathfrak a/|\mathbb G|+\beta/2$. Without rounding, the read would be a threshold of a public linear form in the bits of $\mathfrak a$, of high degree in these bits; we lower the degree of the next gate by the two roundings of \Cref{sec:ov-p2}, a split by the Chinese remainder theorem and a stochastic rounding on a coarse grid.

In \Cref{sec:g-lane} we define lanes and their reads (\Cref{def:g-lane}) and show that a lane formed from the output of \textbf{Phase} is read correctly with probability greater than $0.74$ (\Cref{lem:g-lane}). \Cref{sec:g-gate} writes the top bit, and then the gate, as a polynomial over $\F_2$ (\Cref{lem:g-binary,lem:g-expand}), multiplies by one predicate modulo a prime power (\Cref{lem:g-predicate}), and combines them into the gate polynomial (\Cref{lem:g-gate}). \Cref{sec:g-sizes} bounds the parameters of the two grids and of the gate (\Cref{lem:g-sizes}). The parameters are those of \Cref{def:g-params}, at a bit length $\mathsf b$; $\mathsf{pp}$ is a valid description at $\mathsf b$.

\Cref{tab:g-errors} lists the errors of one transition, those of \Cref{sec:g-transition} and of this section, with the lemma that bounds each and the place where it is absorbed. They meet in one lane, which is read correctly with probability at least $3/4$, less $\pi$ times its mean phase error and the probabilities of failure (\Cref{lem:g-lane}); majorities over lanes then absorb the lanes that are read wrongly (\Cref{sec:g-levelled}). The gate polynomial is where degree, denominators and error have to fit together. Its error is set by the precision $E$: at the $i$-th multiplication by a predicate, the coefficients are rounded to a denominator $\varpi^{\kappa_i}$ large enough for an error of $2^{-E-2}$, the degree grows by up to $2\varpi_{\mathsf r}\kappa_i$, and the next exponent grows with the degree, as the number of monomials does (\Cref{def:g-params}, \Cref{lem:g-gate}). Over the $\mathsf cU$ multiplications, this recursion still gives $\log J\le\mathsf jg=v^{o(1)}$ (\Cref{lem:g-sizes}). The denominators only lengthen the coefficients: neither the fusion error nor the number of trials of \textbf{Phase} depends on them (\Cref{lem:g-phase}).

\begin{table}[htp]
\centering
\footnotesize
\begin{tabular}{@{}p{0.14\textwidth}p{0.4\textwidth}p{0.18\textwidth}p{0.2\textwidth}@{}}
\toprule
Error & Bound & Proved in & Absorbed in\\
\midrule
\raggedright Label estimate & \raggedright $\hat\xi\ne\xi$ with probability at most $4(\mathsf b+1)\mathrm e^{-128(\mathsf b+1)^2}$ in a trial, and $\hat\xi=\xi$ otherwise; with failed trials, the caps and the coherent action, the output of \textbf{Phase} has the form of \Cref{lem:g-phase} except with probability $\mathsf p\le0.005$ & \raggedright \Cref{lem:g-estimate,lem:g-label,lem:g-phase} & \raggedright the lane: $\mathsf p$ is subtracted (\Cref{lem:g-lane}(b))\tabularnewline
\addlinespace[3pt]
\raggedright Fusion error $\zeta$ & \raggedright $|\zeta|\le2^{-14}+J/|\mathbb G|$, which is at most $2^{-13}$ as $|\mathbb G|\ge2^{14}J$ & \raggedright \Cref{lem:g-accumulator,lem:g-phase} & \raggedright the lane: a phase error (\Cref{lem:g-lane}(b))\tabularnewline
\addlinespace[3pt]
\raggedright Square-free grid $Q$ & \raggedright rounding each $\bar\xi_i/|\mathbb G|$ to $\gamma_i/Q$ moves the phase $\bar\xi\mathfrak a/|\mathbb G|$ by at most $\mathsf b/(2Q)\le2^{-15}$; the split into residues modulo the primes $\varpi_k$ is exact & \raggedright \Cref{lem:g-lane}(a) & \raggedright the lane: a phase error\tabularnewline
\addlinespace[3pt]
\raggedright Stochastic rounding & \raggedright on the second grid $U$, mean error at most $\sqrt{\mathsf r}/(2U)\le2^{-13}$; an exhausted draw, which gives the zero lane, has probability at most $2^{-\mathsf b^2}\sum_k\varpi_k\le0.001$ & \raggedright \Cref{lem:g-lane}(a), \Cref{lem:g-sizes}(c) & \raggedright the lane: a phase error, and $0.001$ is subtracted\tabularnewline
\addlinespace[3pt]
\raggedright Top bit & \raggedright none: it is a polynomial over $\F_2$ of degree at most $U/2$ in the bits of the table entries; the gate, a function of $2\mathsf c$ reads, is one of degree at most $\mathsf cU$ in $W$ bits & \raggedright \Cref{lem:g-binary,lem:g-expand} & \raggedright no error; it sets the number $\mathsf cU$ of multiplications\tabularnewline
\addlinespace[3pt]
\raggedright Prime-power lift & \raggedright none modulo $\varpi^\kappa$; rounding the coefficients to the denominator $\varpi^\kappa$ errs by at most $\mathsf m'/(2\varpi^\kappa)$ for $\mathsf m'$ monomials, which is at most $2^{-E-2}$ at the $i$-th multiplication, by the choice of $\kappa_i$ & \raggedright \Cref{lem:g-predicate}; proof of \Cref{lem:g-gate} & \raggedright the gate polynomial: at most $\mathsf cU$ multiplications per monomial\tabularnewline
\addlinespace[3pt]
\raggedright Gate polynomial & \raggedright $\circdist{\mathcal P(\mathfrak a)-F_{\mathrm{gate}}(\mathfrak a)/2}\le2^{-20}$ for every $0\le\mathfrak a<2^{\mathsf b}$, a sum over at most $2^W$ monomials of $\mathcal G$ & \raggedright \Cref{lem:g-gate} & \raggedright the lane: a phase error (\Cref{lem:g-lane}(b))\tabularnewline
\midrule
\raggedright One lane & \raggedright read correctly with probability at least $3/4-289\pi\cdot2^{-20}-0.006>0.74$ & \raggedright \Cref{lem:g-lane}(b) & \raggedright majorities\tabularnewline
\addlinespace[3pt]
\raggedright Majorities & \raggedright $\mathsf c=201$ votes over a bundle with at least $7/10$ correct lanes err with probability less than $10^{-7}$, so, given good operand bundles, a lane of a node is correct with probability greater than $0.73$; at a fixed well-formed key, decryption after evaluation errs with probability at most $2\mathrm e^{-100(v^2+1)}$ & \raggedright \Cref{lem:g-node}(b), \Cref{lem:g-correct}(a) & \raggedright \Cref{lem:g-correct}(b)\tabularnewline
\midrule
\raggedright Degree and denominators & \raggedright degree at most $g=g_{\mathsf cU}$, and a common denominator dividing $2Q^{\kappa_{\mathsf cU}}$; $\mathsf jg=(E+1)(H^{\mathsf cU}-1)$ with $H=1+2\varpi_{\mathsf r}\mathsf j$, and $\log J\le\mathsf jg=v^{o(1)}$ & \raggedright \Cref{lem:g-gate}, \Cref{lem:g-sizes}(b) and~(d) & \raggedright $\log J\le v$ for all sufficiently large $\lambda$ (\Cref{lem:g-params}(c))\tabularnewline
\bottomrule
\end{tabular}
\caption{The errors of one transition of Part~II, under the conditions of \Cref{lem:g-lane}(b), which hold for all sufficiently large $\lambda$ (\Cref{lem:g-params}, \Cref{def:g-action}(b)). Phase errors are in turns, modulo~$1$. A lane is read correctly with probability at least $3/4$ minus $\pi$ times its mean phase error (\Cref{lem:g-lane}(a)); so the bound for one lane subtracts $\pi$ times the four phase errors, of the gate polynomial, the fusion and the two grids, $2^{-20}+2^{-13}+2^{-15}+2^{-13}=289\cdot2^{-20}$, and the two probabilities, $0.001+0.005$.}
\label{tab:g-errors}
\end{table}

\subsection{Two grids and one lane}\label{sec:g-lane}

We round stochastically, as FHEW does when it switches moduli \cite[Section~3]{dm15}: a real number $\mathsf y$ is replaced by $\lfloor\mathsf y\rfloor+1$ with probability $\mathsf y-\lfloor\mathsf y\rfloor$ and by $\lfloor\mathsf y\rfloor$ otherwise, so that the result has mean $\mathsf y$ and the errors of independent roundings cancel on average.

\begin{definition}[Lanes and reads]\label{def:g-lane}\leanref{def:g-lane}
\begin{enumerate}[label=(\alph*)]
\item A \emph{lane} is a tuple
\[
\mathfrak l=\big(\vartheta,\ \hat\beta,\ (\gamma_i)_{0\le i<\mathsf b},\ (R_k(y))_{1\le k\le\mathsf r,\ 0\le y<\varpi_k}\big)
\]
of integers with $\vartheta\in\{0,1,2,3\}$, $\hat\beta\in\{0,1\}$, $0\le\gamma_i<Q$ and $0\le R_k(y)<U$, written with $2$, $1$, $\lceil\log Q\rceil$ and $\log U$ bits respectively, in this order; so a lane has $3+\mathsf b\lceil\log Q\rceil+\log U\sum_{k\le\mathsf r}\varpi_k$ bits. Its \emph{weights} are the $\gamma_i$ and its \emph{tables} the maps $R_k$.
\item The \emph{form} of $\mathfrak l$ is $S_{\mathfrak l}(\mathfrak a)=\sum_{i<\mathsf b}\gamma_i\mathfrak a[i]$, and its \emph{read} at an integer $0\le\mathfrak a<2^{\mathsf b}$ is
\[
\rd_{\mathfrak l}(\mathfrak a)=\hat\beta\oplus\msb_U\Big((1-\vartheta)U/4+\sum_{k=1}^{\mathsf r}R_k\big(\res{S_{\mathfrak l}(\mathfrak a)}{\varpi_k}\big)\Big),
\]
where $\msb_U(\mathsf x)$, for an integer $\mathsf x$, is $1$ if $\res{\mathsf x}U\ge U/2$ and $0$ otherwise. The \emph{zero lane} has all entries $0$ and reads $0$ at every $\mathfrak a$; with $\hat\beta=1$ instead, it reads $1$ at every $\mathfrak a$.
\item A lane is \emph{formed} from a header $\bar\xi\in\mathbb G$ and a qubit as follows. Let $\bar\xi_i=\res{2^i\bar\xi}{|\mathbb G|}$ and $\gamma_i=\res{\round{Q\bar\xi_i/|\mathbb G|}}{Q}$ for $i<\mathsf b$. For each $k\le\mathsf r$ and $y<\varpi_k$, let $R_k(y)$ be the residue modulo $U$ of a stochastic rounding of $U\hat Q_ky/\varpi_k$, with independent coins for all entries: the rounding adds $1$ to $\lfloor U\hat Q_ky/\varpi_k\rfloor$ exactly when a uniform residue modulo $\varpi_k$, drawn by rejection from $\lceil\log\varpi_k\rceil$ fair bits with at most $\mathsf b^2$ attempts, is less than $\res{U\hat Q_ky}{\varpi_k}$; if a draw is exhausted, the result is the zero lane. Draw $\vartheta$ uniform in $\{0,1,2,3\}$, and let $\hat\beta$ be the outcome of the quarter-turn measurement at $\vartheta$ of the qubit (\Cref{sec:g-quantum}).
\end{enumerate}
\end{definition}

Forming a lane is classical except for the one measurement, and it takes time polynomial in $\mathsf b$, $\log Q$ and $U\sum_k\varpi_k$; so does a read. The tables do not depend on the header, only on the coins. The read is a guess for $\beta$ in a phase $\beta/2+\phi_R$ with $\phi_R\equiv\sum_kR_k(\cdot)/U$: the outcome $\hat\beta$ says on which side of the measured axis the phase lies, and the top bit says on which side $\phi_R$ lies. The next lemma bounds the loss from the two roundings, for every header; the losses are measured in turns, and the quarter-turn measurement loses at most $\pi$ times their size.

\begin{lemma}[One lane]\label{lem:g-lane}\leanref{lem:g-lane}
\begin{enumerate}[label=(\alph*)]
\item Let $\mathfrak a,\bar\xi\in\mathbb G$ and $\beta\in\{0,1\}$, and let a qubit be in the state $\ket{+_\phi}$ with $\phi\equiv\bar\xi\mathfrak a/|\mathbb G|+\beta/2+\zeta\pmod1$ for a real number $\zeta$. The lane $\mathfrak l$ formed from $\bar\xi$ and the qubit satisfies
\[
\Pr[\rd_{\mathfrak l}(\mathfrak a)=\beta]\ge\frac34-\pi\cdot\big(|\zeta|+2^{-15}+2^{-13}\big)-2^{-\mathsf b^2}\sum_{k\le\mathsf r}\varpi_k ,
\]
over the coins of the tables and of $\vartheta$ and the measurement.
\item Suppose that the conditions of \Cref{lem:g-phase} hold, that $|\mathbb G|\ge2^{14}J$, and that $2^{-\mathsf b^2}\sum_k\varpi_k\le0.001$. Run \textbf{Phase} as in \Cref{lem:g-phase}, on pairs with hidden shifts $\mathfrak a+\beta_k$ and coefficients $\psi_k$ with $\circdist{\sum_k\psi_k\beta_k-\beta/2}\le2^{-20}$ for a bit $\beta$. Let $\mathfrak l$ be the lane formed from its output, or the zero lane if \textbf{Phase} fails. Then $\Pr[\rd_{\mathfrak l}(\mathfrak a)=\beta]\ge3/4-289\pi\cdot2^{-20}-0.006>0.74$.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{(a)} The weights depend only on $\bar\xi$; let $\mathsf s=S_{\mathfrak l}(\mathfrak a)$ and $y_k=\res{\mathsf s}{\varpi_k}$, which are fixed before the coins are drawn.

\emph{First grid.} As $\mathfrak a=\sum_i2^i\mathfrak a[i]$ and $\bar\xi_i\equiv2^i\bar\xi\pmod{|\mathbb G|}$, $\bar\xi\mathfrak a/|\mathbb G|\equiv\sum_i\bar\xi_i\mathfrak a[i]/|\mathbb G|\pmod1$, and $\circdist{\gamma_i/Q-\bar\xi_i/|\mathbb G|}\le1/(2Q)$ for each $i$. So $\circdist{\mathsf s/Q-\bar\xi\mathfrak a/|\mathbb G|}\le\mathsf b/(2Q)\le2^{-15}$, as $Q\ge2^{14}\mathsf b$.

\emph{The Chinese remainder theorem.} We claim that $\mathsf s/Q\equiv\sum_k\hat Q_ky_k/\varpi_k\pmod1$. Multiplied by $Q$, the right-hand side is the integer $\sum_k\hat Q_k(Q/\varpi_k)y_k$, which is congruent to $\hat Q_j(Q/\varpi_j)y_j\equiv y_j\equiv\mathsf s$ modulo each $\varpi_j$, since $\varpi_j$ divides $Q/\varpi_k$ for $k\ne j$. As the $\varpi_j$ are distinct primes with product $Q$, it is congruent to $\mathsf s$ modulo $Q$, which is the claim.

\emph{Second grid.} Couple the draws with unlimited ones; they differ only if a draw is exhausted, which has probability at most $2^{-\mathsf b^2}\sum_k\varpi_k$, as there are $\sum_k\varpi_k$ draws, each attempt succeeding with probability greater than $1/2$. With unlimited draws, $R_k(y_k)\equiv U\hat Q_ky_k/\varpi_k+e_k\pmod U$, where the $e_k$ are independent, as distinct entries have independent coins, and each has mean $0$ and variance at most $1/4$. So $\phi_R=U^{-1}\sum_kR_k(y_k)$ satisfies $\phi_R\equiv\mathsf s/Q+U^{-1}\sum_ke_k$, and $\mathbb E|\sum_ke_k|\le(\mathbb E(\sum_ke_k)^2)^{1/2}\le\sqrt{\mathsf r}/2$, so $\mathbb E\circdist{\phi_R-\mathsf s/Q}\le\sqrt{\mathsf r}/(2U)\le2^{-13}$.

\emph{The measurement.} Fix the tables, and let $\Delta\equiv\phi-\beta/2-\phi_R$, so that $\mathbb E\circdist\Delta\le|\zeta|+2^{-15}+2^{-13}$ by the three steps. Given $\vartheta$, let $c=\cos2\pi(\phi_R-\vartheta/4)$. As $\msb_U$ depends only on residues modulo $U$, the top bit in the read is $1$ exactly when $\phi_R-\vartheta/4+1/4$ lies in $[1/2,1)$ modulo $1$, that is, when $\phi_R-\vartheta/4$ lies in $[1/4,3/4)$ modulo $1$, where $c\le0$; elsewhere $c\ge0$. If $\Delta=0$, the outcome is $\hat\beta=\beta$ with probability $(1+c)/2$, as $\cos2\pi(\mathsf y+\beta/2)=(-1)^\beta\cos2\pi\mathsf y$; so the read is $\beta$ with probability $(1+|c|)/2$. Averaged over the four values of $\vartheta$, $|c|$ has mean $(|\cos2\pi\phi_R|+|\sin2\pi\phi_R|)/2\ge(\cos^22\pi\phi_R+\sin^22\pi\phi_R)/2=1/2$, so the read is $\beta$ with probability at least $3/4$. For general $\Delta$, each outcome probability changes by at most $\pi\circdist\Delta$, as the cosine is $2\pi$-Lipschitz in turns and has period~$1$. Averaging over the tables and adding the coupling gives (a).

\emph{(b)} By \Cref{lem:g-phase}, the output of \textbf{Phase} is $(1-\mathsf p)\varrho_0+\mathsf p\varrho_1$ with $\mathsf p\le0.005$. Forming a lane acts on each component separately. In each state of the mixture $\varrho_0$, the qubit is $\ket{+_\phi}$ with $\phi\equiv\bar\xi\mathfrak a/|\mathbb G|+\beta/2+\zeta$, where $|\zeta|\le2^{-20}+2^{-14}+J/|\mathbb G|\le2^{-20}+2^{-13}$, since $|\mathbb G|\ge2^{14}J$. By (a), the read is $\beta$ with probability at least $3/4-\pi\cdot\big(2^{-20}+2^{-13}+2^{-15}+2^{-13}\big)-0.001=3/4-289\pi\cdot2^{-20}-0.001$. Subtracting $\mathsf p$ gives the claim, and $289\pi\cdot2^{-20}<0.0009$.
\end{proof}

\subsection{The gate polynomial}\label{sec:g-gate}

A gate of the next level computes a Boolean function of two majorities of $\mathsf c$ reads each. We write it as a polynomial in the bits of the key in two steps. First, the top bit of a sum of table entries is a polynomial over $\F_2$ of low degree in the bits of the entries; this is a standard identity for binomial coefficients modulo $2$ (for bits of weight one, \cite[Lemma~6.3]{dghv10}), which the next lemma states as it is used.

\begin{lemma}[The top bit over $\F_2$]\label{lem:g-binary}\leanref{lem:g-binary}
Let $U\ge2$ be a power of two and $0\le\mathsf c_0<U$ an integer, and let $Y_{k,t}$, for $k$ in a finite set $\mathsf K$ and $0\le t<\log U$, be indeterminates over $\F_2$. Let $\mathcal J\in\F_2[Y]$ be the coefficient of $Z^{U/2}$ in
\[
(1+Z)^{\mathsf c_0}\prod_{k\in\mathsf K}\prod_{t<\log U}\big(1+Y_{k,t}Z^{2^t}\big)\in\F_2[Y][Z].
\]
Then $\mathcal J$ has degree at most $U/2$, and $\mathcal J(Y)=\msb_U\big(\mathsf c_0+\sum_{k,t}2^tY_{k,t}\big)$ for all bits $Y_{k,t}\in\{0,1\}$.
\end{lemma}

\begin{proof}
Let the $Y_{k,t}$ be bits. Over $\F_2$, $(1+Z)^{2^t}=1+Z^{2^t}$, so $1+Y_{k,t}Z^{2^t}=(1+Z)^{2^tY_{k,t}}$, and the product is $(1+Z)^{\mathsf N}$ with $\mathsf N=\mathsf c_0+\sum_{k,t}2^tY_{k,t}$. Writing $\mathsf N=\sum_j\mathsf N_j\cdot2^j$ in binary, $(1+Z)^{\mathsf N}=\prod_j(1+Z^{2^j})^{\mathsf N_j}$, whose coefficient of $Z^{2^j}$ is $\mathsf N_j$, by the uniqueness of binary expansions. For $2^j=U/2$ this is the bit of $\mathsf N$ of value $U/2$, which is $\msb_U(\mathsf N)$. A monomial $\prod_{(k,t)\in\mathsf M}Y_{k,t}$ occurs in $\mathcal J$ only if $\sum_{(k,t)\in\mathsf M}2^t\le U/2$, so $|\mathsf M|\le U/2$.
\end{proof}

Each bit of a table entry is a \emph{predicate} of one residue of a form: a function $\chi(\mathfrak a)=\mathsf q(\res{S(\mathfrak a)}{\varpi})$ for a prime $\varpi$, a map $\mathsf q\colon\{0,\dots,\varpi-1\}\to\{0,1\}$ and integer weights $\gamma_i$, with $S(\mathfrak a)=\sum_{i<\mathsf b}\gamma_i\mathfrak a[i]$. With \Cref{lem:g-binary}, a gate becomes a sum of products of at most $\mathsf cU$ predicates, modulo~$1$.

\begin{lemma}[The gate over $\F_2$]\label{lem:g-expand}\leanref{lem:g-expand}
Let $\mathfrak l_1,\dots,\mathfrak l_{\mathsf c}$ and $\mathfrak l'_1,\dots,\mathfrak l'_{\mathsf c}$ be lanes, not necessarily distinct, let $F\colon\{0,1\}^2\to\{0,1\}$, and let $F_{\mathrm{gate}}(\mathfrak a)=F\big(\Maj_{j\le\mathsf c}\rd_{\mathfrak l_j}(\mathfrak a),\Maj_{j\le\mathsf c}\rd_{\mathfrak l'_j}(\mathfrak a)\big)$ for $0\le\mathfrak a<2^{\mathsf b}$. Number the $2\mathsf c$ lanes, with repetitions, as positions $j\le2\mathsf c$, and for $k\le\mathsf r$ and $t<\log U$ let $Y_{j,k,t}(\mathfrak a)$ be the $t$-th binary digit of $R_k(\res{S_{\mathfrak l}(\mathfrak a)}{\varpi_k})$ for the lane $\mathfrak l$ at position $j$; it is a predicate, with prime $\varpi_k$, the weights of that lane, and $\mathsf q(y)$ the $t$-th digit of $R_k(y)$. There is a multilinear polynomial $\mathcal G\in\F_2[Y]$ in the $W=2\mathsf c\mathsf r\log U$ indeterminates $Y_{j,k,t}$, of degree at most $\mathsf cU$, which a classical algorithm computes from the lanes and $F$ in $O(2^WW)$ operations, such that for every integer $0\le\mathfrak a<2^{\mathsf b}$
\[
F_{\mathrm{gate}}(\mathfrak a)/2\equiv\sum_{\mathsf M}\tfrac12\prod_{(j,k,t)\in\mathsf M}Y_{j,k,t}(\mathfrak a)\pmod1,
\]
the sum over the monomials $\mathsf M$ of $\mathcal G$, of which there are at most $2^W$.
\end{lemma}

\begin{proof}
The map $(\mathsf x_1,\dots,\mathsf x_{2\mathsf c})\mapsto F(\Maj(\mathsf x_1,\dots,\mathsf x_{\mathsf c}),\Maj(\mathsf x_{\mathsf c+1},\dots,\mathsf x_{2\mathsf c}))$ on $\{0,1\}^{2\mathsf c}$ is a multilinear polynomial of degree at most $2\mathsf c$ over $\F_2$, as every function of $2\mathsf c$ bits is. Substitute for $\mathsf x_j$ the polynomial $\hat\beta+\mathcal J$ of \Cref{lem:g-binary} for the lane at position $j$, with $\mathsf c_0=\res{(1-\vartheta)U/4}U$, $\mathsf K=\{1,\dots,\mathsf r\}$ and indeterminates $Y_{j,k,t}$, and reduce modulo $Y^2=Y$. This gives a multilinear $\mathcal G\in\F_2[Y]$ of degree at most $2\mathsf c\cdot U/2=\mathsf cU$, with at most $2^W$ monomials. At the bits $Y_{j,k,t}(\mathfrak a)$, the sum in a read is $\sum_{k,t}2^tY_{j,k,t}(\mathfrak a)$; so \Cref{lem:g-binary} gives $F_{\mathrm{gate}}(\mathfrak a)\equiv\mathcal G(Y(\mathfrak a))\pmod2$. As $\mathsf n/2$ modulo $1$ depends only on $\mathsf n$ modulo $2$ for an integer $\mathsf n$, this is the claimed congruence. The algorithm computes the table of the substituted function on all $2^W$ bit vectors, and from it the coefficients of $\mathcal G$ by summation over subsets in $O(2^WW)$ operations: the coefficient of a monomial over $\F_2$ is the sum of the values at the vectors supported in it.
\end{proof}

Second, a product of predicates is multiplied out one predicate at a time. Each multiplication lifts the predicate to a polynomial that is congruent to it modulo a prime power, by Fermat's little theorem and an amplifying polynomial, and rounds the coefficients of the polynomial so far to the matching denominator. This follows Osaki and Mori's treatment of modular tests by prime-power amplification and coefficient rounding \cite[Lemmas~10 and~11]{osakimori26}, with the modulus-amplifying polynomial of Beigel and Tarui, as described there \cite[the remark before Lemma~10]{osakimori26}. We work with multilinear polynomials in indeterminates $X_0,\dots,X_{\mathsf b-1}$ with rational coefficients, written $\sum_I\psi'_IX_I$ with $X_I=\prod_{i\in I}X_i$; such a polynomial is evaluated at $\mathfrak a$ through its digits, and changing a coefficient by an integer changes every value by an integer. For $\kappa\ge1$ let
\[
\mathrm{Amp}_\kappa(Z)=\sum_{t=\kappa}^{2\kappa-1}\binom{2\kappa-1}tZ^t(1-Z)^{2\kappa-1-t}.
\]

\begin{lemma}[Multiplication by one predicate]\label{lem:g-predicate}\leanref{lem:g-predicate}
Let $\chi(\mathfrak a)=\mathsf q(\res{S(\mathfrak a)}{\varpi})$ be a predicate as above, let $\kappa\ge1$, and let $\mathcal P'$ be a multilinear polynomial with rational coefficients, of degree at most $g'$ and with at most $\mathsf m'$ monomials. Let $\mathcal P''$ be obtained as follows: round each coefficient of $\varpi^\kappa\mathcal P'$ to the nearest integer, giving a polynomial $A$; let $\mathcal Z=\sum_{y<\varpi,\ \mathsf q(y)=1}\big(1-(S(X)-y)^{\varpi-1}\big)$ with $S(X)=\sum_i\gamma_iX_i$; reduce $A\cdot\mathrm{Amp}_\kappa(\mathcal Z)$ modulo the relations $X_i^2=X_i$; and divide it by $\varpi^\kappa$. Then $\mathcal P''$ has degree at most $g'+(2\kappa-1)(\varpi-1)$, its coefficients have denominators dividing $\varpi^\kappa$, and
\[
\circdist{\mathcal P''(\mathfrak a)-\chi(\mathfrak a)\mathcal P'(\mathfrak a)}\le\frac{\mathsf m'}{2\varpi^\kappa}\qquad\text{for every }0\le\mathfrak a<2^{\mathsf b}.
\]
\end{lemma}

\begin{proof}
Fix $\mathfrak a$; all values below are integers. By Fermat's little theorem, $(S(\mathfrak a)-y)^{\varpi-1}\equiv1\pmod\varpi$ unless $S(\mathfrak a)\equiv y$, when it is $\equiv0$; so $\mathcal Z(\mathfrak a)\equiv\mathsf q(\res{S(\mathfrak a)}\varpi)=\chi(\mathfrak a)\pmod\varpi$. For an integer $\mathsf x\equiv0\pmod\varpi$, every term of $\mathrm{Amp}_\kappa(\mathsf x)$ has the factor $\mathsf x^t$ with $t\ge\kappa$, so $\mathrm{Amp}_\kappa(\mathsf x)\equiv0\pmod{\varpi^\kappa}$. For $\mathsf x\equiv1\pmod\varpi$, $1=(\mathsf x+(1-\mathsf x))^{2\kappa-1}$ is $\mathrm{Amp}_\kappa(\mathsf x)$ plus the terms with $t<\kappa$, each of which has the factor $(1-\mathsf x)^{2\kappa-1-t}$ with $2\kappa-1-t\ge\kappa$; so $\mathrm{Amp}_\kappa(\mathsf x)\equiv1\pmod{\varpi^\kappa}$. Hence $\mathrm{Amp}_\kappa(\mathcal Z(\mathfrak a))\equiv\chi(\mathfrak a)\pmod{\varpi^\kappa}$, and $A(\mathfrak a)\mathrm{Amp}_\kappa(\mathcal Z(\mathfrak a))\equiv\chi(\mathfrak a)A(\mathfrak a)\pmod{\varpi^\kappa}$. The reduction modulo $X_i^2=X_i$ does not change values at bits, so $\mathcal P''(\mathfrak a)\equiv\chi(\mathfrak a)A(\mathfrak a)/\varpi^\kappa\pmod1$. Each coefficient of $A/\varpi^\kappa$ differs from that of $\mathcal P'$ by at most $1/(2\varpi^\kappa)$, and each monomial is $0$ or $1$ at $\mathfrak a$, so $|A(\mathfrak a)/\varpi^\kappa-\mathcal P'(\mathfrak a)|\le\mathsf m'/(2\varpi^\kappa)$; multiplying by $\chi(\mathfrak a)\in\{0,1\}$ keeps this bound. The degree bound holds as $\mathcal Z$ has degree at most $\varpi-1$, $\mathrm{Amp}_\kappa$ has degree $2\kappa-1$, and the reduction does not raise the degree.
\end{proof}

\begin{lemma}[The gate polynomial]\label{lem:g-gate}\leanref{lem:g-gate}
Let $\mathfrak l_1,\dots,\mathfrak l_{\mathsf c}$ and $\mathfrak l'_1,\dots,\mathfrak l'_{\mathsf c}$ be lanes, not necessarily distinct, and let $F\colon\{0,1\}^2\to\{0,1\}$. For $0\le\mathfrak a<2^{\mathsf b}$ let
\[
F_{\mathrm{gate}}(\mathfrak a)=F\big(\Maj_{j\le\mathsf c}\rd_{\mathfrak l_j}(\mathfrak a),\ \Maj_{j\le\mathsf c}\rd_{\mathfrak l'_j}(\mathfrak a)\big).
\]
A classical algorithm computes from the lanes and $F$ rationals $\psi_I\in[0,1)$, for $I\in\mathcal I$, with a common denominator dividing $2Q^{\kappa_{\mathsf cU}}$, such that the \emph{gate polynomial} $\mathcal P=\sum_{I\in\mathcal I}\psi_IX_I$ satisfies
\[
\circdist{\mathcal P(\mathfrak a)-F_{\mathrm{gate}}(\mathfrak a)/2}\le2^{-20}\qquad\text{for every integer }0\le\mathfrak a<2^{\mathsf b}.
\]
Its running time is polynomial in $2^W$, $J$, $\mathsf b$, $\varpi_{\mathsf r}$, $U$ and $\kappa_{\mathsf cU}$.
\end{lemma}

A gate of fan-in one or zero is a map $F$ that ignores one or both of its arguments; the lemma covers it, and the lanes may coincide.

\begin{proof}
\emph{The gate over $\F_2$.} By \Cref{lem:g-expand}, $F_{\mathrm{gate}}(\mathfrak a)/2\equiv\sum_{\mathsf M}\frac12\prod_{(j,k,t)\in\mathsf M}Y_{j,k,t}(\mathfrak a)\pmod1$ for every $\mathfrak a$, the sum over the at most $2^W$ monomials $\mathsf M$ of $\mathcal G$, each a product of at most $\mathsf cU$ predicates.

\emph{One term.} Fix a monomial, with predicates $\chi_1,\dots,\chi_h$ in any order, $h\le\mathsf cU$. Let $\mathcal P_0=1/2$ and, for $i=1,\dots,h$, let $\mathcal P_i$ be the polynomial of \Cref{lem:g-predicate} for $\chi_i$, $\kappa=\kappa_i$ and $\mathcal P'=\mathcal P_{i-1}$. By induction, $\mathcal P_i$ has degree at most $g_i$, as $(2\kappa_i-1)(\varpi-1)\le2\varpi_{\mathsf r}\kappa_i$. A multilinear polynomial of degree at most $g_{i-1}$ has at most $(\mathsf b+1)^{g_{i-1}}$ monomials (list the elements of a set of at most $g_{i-1}$ indices, padded with a symbol for none), and $\varpi^{\kappa_i}\ge2^{E+1}(\mathsf b+1)^{g_{i-1}}$ by the definition of $\kappa_i$; so step $i$ errs by at most $2^{-E-2}$ in \Cref{lem:g-predicate}. Since multiplying by a bit does not increase a distance modulo~$1$, induction gives $\circdist{\mathcal P_h(\mathfrak a)-\frac12\chi_1(\mathfrak a)\cdots\chi_h(\mathfrak a)}\le h\cdot2^{-E-2}$ for every $\mathfrak a$.

\emph{The sum.} Let $\mathcal P$ be the sum of the polynomials $\mathcal P_h$ of all monomials of $\mathcal G$, with coefficients reduced modulo~$1$ into $[0,1)$. Its degree is at most $g_{\mathsf cU}=g$, as $g_i$ increases with $i$, so it has the form $\sum_{I\in\mathcal I}\psi_IX_I$; the denominator of $\mathcal P_h$ divides $\varpi^{\kappa_h}$ (or $2$ if $h=0$), so the common denominator divides $2Q^{\kappa_{\mathsf cU}}$. Its error is at most $2^W\mathsf cU\cdot2^{-E-2}\le2^{-22}$, by the definition of $E$.

\emph{Time.} The algorithm computes $\mathcal G$ as in \Cref{lem:g-expand}. For each monomial it performs at most $\mathsf cU$ steps of \Cref{lem:g-predicate} on polynomials of degree at most $g$, so with at most $J$ monomials, and with numerators modulo $\varpi^{\kappa_i}$; a step takes $O(\kappa_i+\varpi_{\mathsf r}^2)$ products of such polynomials, for the powers of $\mathcal Z$ and $1-\mathcal Z$ and for the $\varpi$ terms of $\mathcal Z$, each with at most $J$ monomials since its degree is at most $g_i\le g$. Reducing the numerators modulo $\varpi^{\kappa_i}$ changes $\mathcal P_i$ by a polynomial with integer coefficients, and so each of its values by an integer, which leaves the bounds above unchanged. This is polynomial in the stated quantities.
\end{proof}

\subsection{Sizes}\label{sec:g-sizes}

The last lemma bounds the two grids and the gate polynomials in terms of $\mathsf b$, and then at the bit length of \Cref{def:g-params}. Part~(d) makes the evaluation key and the evaluator polynomial in $\lambda$: every quantity on which the time bounds of \Cref{lem:g-phase,lem:g-gate} depend is $2^{o(v)}$, that is, $\lambda^{o(1)}$.

\begin{lemma}[Sizes]\label{lem:g-sizes}\leanref{lem:g-sizes}
Let $\mathsf b\ge1$, let $\mathsf r$, $\varpi_k$, $Q$, $U$, $W$, $E$, $\kappa_i$, $g_i$, $g$ and $J$ be as in \Cref{def:g-params} (they depend only on $\mathsf b$), and let $\mathsf j=\lceil\log(\mathsf b+1)\rceil$.
\begin{enumerate}[label=(\alph*)]
\item $\mathsf r\le14+\mathsf j$, $\varpi_{\mathsf r}\le32\mathsf r^2$, $\sum_{k\le\mathsf r}\varpi_k\le32\mathsf r^3$, $Q<2^{14}\mathsf b\varpi_{\mathsf r}$ and $4096\sqrt{\mathsf r}\le U<8192\sqrt{\mathsf r}$.
\item With $H=1+2\varpi_{\mathsf r}\mathsf j$, $\kappa_i=(E+1)H^{i-1}$ and $\mathsf jg_i=(E+1)(H^i-1)$ for $1\le i\le\mathsf cU$; and $\log J\le\mathsf jg$.
\item If $\mathsf b\ge24$, then $2^{-\mathsf b^2}\sum_{k\le\mathsf r}\varpi_k\le0.001$.
\item At the bit length $\mathsf b$ of \Cref{def:g-params}, as $\lambda\to\infty$, $\mathsf j=\Theta((\log v)^{3/2})$, $W=O(\mathsf j\log\mathsf j)$ and $\log(\mathsf jg)=O(\sqrt{\mathsf j}\log\mathsf j)=O((\log v)^{3/4}\log\log v)$. Hence $\log J\le\mathsf jg=v^{o(1)}$, and $2^W$, $J$, $\mathsf b$, $Q$, $U$, $\varpi_{\mathsf r}$, $\kappa_{\mathsf cU}$ and $g$ are all $2^{o(v)}$.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{(a)} The product of the first $\mathsf r-1$ primes is less than $2^{14}\mathsf b$, by the choice of $\mathsf r$, and at least $2^{\mathsf r-1}$; so $\mathsf r-1<14+\log\mathsf b<14+\mathsf j$, and $Q<2^{14}\mathsf b\varpi_{\mathsf r}$. For the bound on $\varpi_{\mathsf r}$, let $\mathsf n=16\mathsf r^2$. If a prime power $\mathsf p^{\mathsf e'}$ divides $\binom{2\mathsf n}{\mathsf n}$ exactly, then $\mathsf p^{\mathsf e'}\le2\mathsf n$: by Legendre's formula $\mathsf e'=\sum_{j\ge1}(\lfloor2\mathsf n/\mathsf p^j\rfloor-2\lfloor\mathsf n/\mathsf p^j\rfloor)$, where each term is $0$ or $1$, and $0$ once $\mathsf p^j>2\mathsf n$. So $\binom{2\mathsf n}{\mathsf n}\le(2\mathsf n)^{\mathsf N}$, where $\mathsf N$ is the number of primes up to $2\mathsf n$; and $\binom{2\mathsf n}{\mathsf n}\ge4^{\mathsf n}/(2\mathsf n+1)$, as it is the largest of $2\mathsf n+1$ binomial coefficients with sum $4^{\mathsf n}$. Hence
\[
\mathsf N\ge\frac{2\mathsf n-\log(2\mathsf n+1)}{\log(2\mathsf n)}\ge\frac{\mathsf n}{\log(2\mathsf n)}=\frac{16\mathsf r^2}{5+2\log\mathsf r}\ge\mathsf r,
\]
using $\mathsf n\ge16$ for the second step and $16\mathsf r\ge5+2\log\mathsf r$ for the last; so $\varpi_{\mathsf r}\le2\mathsf n=32\mathsf r^2$. Then $\sum_k\varpi_k\le\mathsf r\varpi_{\mathsf r}\le32\mathsf r^3$, and the bounds on $U$ hold by its definition.

\emph{(b)} By induction on $i$: $\kappa_1=E+1$ and $\mathsf jg_1=2\varpi_{\mathsf r}\mathsf j(E+1)=(E+1)(H-1)$; and if $\mathsf jg_{i-1}=(E+1)(H^{i-1}-1)$, then $\kappa_i=E+1+\mathsf jg_{i-1}=(E+1)H^{i-1}$ and $\mathsf jg_i=\mathsf jg_{i-1}+(H-1)\kappa_i=(E+1)(H^i-1)$. A set in $\mathcal I$ is a list of $g$ symbols from $\{0,\dots,\mathsf b\}$ (its sorted elements, padded with $\mathsf b$), so $J\le(\mathsf b+1)^g$ and $\log J\le\mathsf jg$.

\emph{(c)} For $\mathsf b\ge24$, $\mathsf r\le14+\mathsf j\le2\mathsf b$, so $\sum_k\varpi_k\le256\mathsf b^3$, and $256\mathsf b^3\cdot2^{-\mathsf b^2}\le0.001$ since $\mathsf b^2\ge18+3\log\mathsf b$.

\emph{(d)} By \Cref{lem:g-params}(a), $\log\mathsf b=\Theta((\log v)^{3/2})$, so $\mathsf j=\Theta((\log v)^{3/2})$. By (a), $\mathsf r=O(\mathsf j)$, $\log U=O(\log\mathsf j)$ and $\varpi_{\mathsf r}=O(\mathsf j^2)$, so $W=2\mathsf c\mathsf r\log U=O(\mathsf j\log\mathsf j)$ and $E=O(\mathsf j\log\mathsf j)$. By (b), $\log(\mathsf jg)\le\log(E+1)+\mathsf cU\log H$, with $\mathsf cU=O(\sqrt{\mathsf j})$ and $\log H=O(\log\mathsf j)$; so $\log(\mathsf jg)=O(\sqrt{\mathsf j}\log\mathsf j)=O((\log v)^{3/4}\log\log v)$, which is $o(\log v)$, and $\mathsf jg=v^{o(1)}$. Then $\log J\le\mathsf jg=o(v)$; $\kappa_{\mathsf cU}\le\mathsf jg_{\mathsf cU}$ and $g\le\mathsf jg$ are $v^{o(1)}$ by (b); $W$, $\log\mathsf b$, $\log Q\le14+\log\mathsf b+\log\varpi_{\mathsf r}$, $\log U$ and $\log\varpi_{\mathsf r}$ are $O(\mathsf j\log\mathsf j)=o(v)$.
\end{proof}

\providecommand{\rd}{\mathrm{rd}}
\providecommand{\Maj}{\mathrm{Maj}}
\providecommand{\nuin}{\nu_{\mathrm{in}}}

\section{The levelled scheme with a quantum evaluator}\label{sec:g-levelled}

This section assembles the levelled scheme of Part~II and proves \Cref{thm:g-levelled}. The evaluator works through the circuit level by level, and holds a wire at level $\iota$ as a bundle of classical lanes, each read at the bits of the action secret $\mathfrak a_\iota$. The action pairs of level $\iota+1$ encrypt, under $\mathfrak a_{\iota+1}$, the monomials of the bits of $\mathfrak a_\iota$. A lane of a gate at level $\iota+1$ is made from them by phase sampling and fusion, with the coefficients of a gate polynomial that takes votes over lanes of the operands, followed by the two grids and one measurement (\Cref{sec:g-transition,sec:g-read}); it is read at the bits of $\mathfrak a_{\iota+1}$. As in Part~I, majorities absorb the lanes that fail. Security follows by hybrids backwards along the chain of action secrets, one Diffie--Hellman instance per step.

By \Cref{prop:g-instance}, the action of \Cref{app:g-instance}, built from oriented supersingular elliptic curves, is an effective group action of prime order; so \Cref{thm:g-levelled} holds for it if it satisfies \Cref{asm:g-ddh} with some exponent $\epsA>0$, which \Cref{sec:g-assumption} discusses. The theorem is asymptotic: \Cref{rem:g-galactic} says from which security parameter on the explicit conditions of its proof hold, and what the action of the instance costs.

In \Cref{sec:g-scheme} we give the scheme (\Cref{cons:g-levelled}) and its lengths and running times (\Cref{lem:g-efficiency}). \Cref{sec:g-correct} shows that each lane of a node is correct with probability above $0.73$ (\Cref{lem:g-node}) and, through \Cref{lem:lane-votes-generic}, that decryption after evaluation is correct (\Cref{lem:g-correct}). \Cref{sec:g-security} gives the hybrids (\Cref{lem:g-hybrid}) and proves security (\Cref{lem:g-secure}), and \Cref{sec:g-main} completes the proof of \Cref{thm:g-levelled}.

\subsection{The scheme}\label{sec:g-scheme}

\paragraph{Setup.} The parameters are those of \Cref{def:g-params}: the bit length $\mathsf b$ of the group; the grids of the lanes; the number $\mathsf c=201$ of votes per majority and the degree bound $g$ of the gate polynomials; the dictionary $\mathcal I$ of the sets of at most $g$ indices in $\{0,\dots,\mathsf b-1\}$, in its fixed order, and its size $J$; and the lane counts $\nu$ and $\nuin(\sigma)$. All of them are functions of $\lambda$, except $\nuin(\sigma)$, which also depends on the number $\sigma$ of nodes of a circuit; none depends on $\epsA$. The dictionary is given by $\mathsf b$ and $g$, and its sets are listed in its fixed order in time $J\cdot\poly(\mathsf b)$. The other parameters, apart from $\nuin(\sigma)$, are computed from $\lambda$ in time polynomial in $\mathsf b$: $v$, $G$, $\mathsf b$, $W$, $E$ and $U$ by integer arithmetic and comparisons (of $U^2$ with $4096^2\mathsf r$ for $U$); the $\mathsf r\le14+\lceil\log(\mathsf b+1)\rceil$ primes $\varpi_k\le32\mathsf r^2$ by trial division, and each $\hat Q_k$ by search (\Cref{lem:g-sizes}(a)); the $\mathsf cU$ terms of the recurrence for $\kappa_i$ and $g_i$, which have at most $1+\log(E+1)+\mathsf cU\log(1+2\varpi_{\mathsf r}\lceil\log(\mathsf b+1)\rceil)$ bits, a polynomial in $\log\mathsf b$ (\Cref{lem:g-sizes}(b)); and $J$ by Pascal's rule, on at most $\mathsf b$ rows of numbers below $2^{\mathsf b}$. We use the bits $\mathfrak a[i]$ and the monomials $\mathfrak a[I]$ of an integer $0\le\mathfrak a<2^{\mathsf b}$, and the hidden shift of a pair of points, as in \Cref{sec:g-action-use}; $\rd_{\mathfrak l}(\mathfrak a)$ is the read of a lane $\mathfrak l$ at $\mathfrak a$ (\Cref{def:g-lane}). Circuits have fan-in-two $\NAND$ gates (\Cref{sec:prelims-conv}).

Uniform elements of $\mathbb G$ are drawn by rejection from $\mathsf b$ fair bits, with at most $\mathsf b^2$ attempts, and a draw whose attempts all fail returns $0$; a uniform point of $\mathcal X$ is $\mathfrak g\star\tilde x$ for a uniform $\mathfrak g\in\mathbb G$ (\Cref{sec:g-action-use}). A draw fails with probability at most $2^{-\mathsf b^2}$, as $|\mathbb G|\ge2^{\mathsf b-1}$, and otherwise its output is uniform. Every action in $\KeyGen$ and $\Enc$ is computed by $\mathsf{Act}$ (\Cref{def:g-action}); where its output is not a string of the length of an encoding, the algorithm uses $\tilde x$ instead. Uniform indices into lists of power-of-two length are drawn exactly from fair coins.

\begin{construction}[The levelled scheme of Part~II]\label{cons:g-levelled}\leanref{cons:g-levelled}
Fix an effective group action of prime order (\Cref{def:g-action}) and the parameters of \Cref{def:g-params}. Every algorithm receives $1^\lambda$ and first computes $v$ and the parameters other than $\nuin(\sigma)$.

\textbf{KeyGen.} On input $1^\lambda$ and $1^L$:
\begin{enumerate}
\item Run $\mathsf{Setup}(1^{\mathsf b})$. If it outputs $\bot$, output $\pk=\evk=\bot$ and the string $\sk$ of $\mathsf b$ zeros, and stop. Otherwise let $\mathsf{pp}$ be its output, with group $\mathbb G$, set $\mathcal X$ and base point $\tilde x$.
\item For $\iota=0,\dots,L$, draw the action secret $\mathfrak a_\iota$ and an element $\mathfrak g_\iota$ uniform in $\mathbb G$, and let $x_\iota=\mathfrak g_\iota\star\tilde x$ and $y_\iota=\mathfrak a_\iota\star x_\iota$; $\mathfrak g_\iota$ is not used again.
\item For $\iota=1,\dots,L$, form the action pairs of $\mathfrak a_{\iota-1}$ under $\mathfrak a_\iota$ at the origin $x_\iota$ (\Cref{def:g-pairs}), with fresh actors:
\[
(x_{\iota,I},x'_{\iota,I})=\big(\mathfrak b_{\iota,I}\star x_\iota,\ (\mathfrak b_{\iota,I}+\mathfrak a_{\iota-1}[I])\star y_\iota\big),\qquad I\in\mathcal I,
\]
with $\mathfrak b_{\iota,I}$ uniform in $\mathbb G$.
\item Output $\pk=(\mathsf{pp},x_0,y_0)$; $\evk=(\mathsf{pp},L,(x_\iota,y_\iota)_{\iota\le L},(x_{\iota,I},x'_{\iota,I})_{1\le\iota\le L,\,I\in\mathcal I})$; and $\sk=\mathfrak a_L$, written with $\mathsf b$ bits.
\end{enumerate}

\textbf{Enc.} On input $\pk=(\mathsf{pp},x_0,y_0)$ and a bit $\mu$, draw $\mathfrak b$ uniform in $\mathbb G$ and output $(\mathfrak b\star x_0,(\mathfrak b+\mu)\star y_0)$. On input $\pk=\bot$, output $\bot$.

\textbf{Eval.} On input $\evk$, a circuit $C$ with $\ell$ inputs and depth at most $L$, and ciphertexts $c_1,\dots,c_\ell$. (If $\evk$ is $\bot$ or does not have the format of an output of $\KeyGen$ at $\lambda$, that is, the number and the lengths of its parts, or if $C$ is not a circuit, has depth greater than the $L$ of $\evk$ or has a number of inputs other than the number of given ciphertexts, $\Eval$ outputs $\nu$ zero lanes. A ciphertext that is not a pair of strings of the length of an encoding is replaced by $(x_0,x_0)$.)
\begin{enumerate}
\item \emph{Levelize.} Delete every gate and every input wire of $C$ from which no path leads to the output. Give every remaining input wire the level $0$, and every remaining gate the largest number of gates on a path from an input wire to it, a level between $1$ and $L$. Form the circuit $C'$ with levels $0,\dots,L$: its nodes are the remaining input wires and gates of $C$, now called $\NAND$ nodes, and identity nodes. For every node $u$ that has a consumer more than one level above it, add one chain of identity nodes from $u$, with one node at each level strictly between $u$ and its highest consumer, and let each consumer read the node one level below it on that chain. Extend the output of $C$ by a chain of identity nodes up to level $L$; the top of the chain is the \emph{output node} $u_{\mathrm{out}}$. In $C'$, every node at a level $\iota+1\ge1$ is a $\NAND$ or identity node whose operands lie at level $\iota$. Let $\sigma$ be the number of nodes of $C'$.
\item \emph{Input bundles.} For every input wire $i$ of $C'$, compute $\nuin(\sigma)$ lanes independently, each as follows: run \textbf{Phase} (\Cref{cons:g-phase}) on the one pair $c_i$ with the coefficient $1/2$, and form a lane from the header and the qubit that it outputs (\Cref{def:g-lane}).
\item \emph{Levels.} For $\iota=0,\dots,L-1$ and every node $u$ at level $\iota+1$, compute $\nuin(\sigma)$ lanes independently, each as follows. From each operand bundle of $u$, select $\mathsf c$ lanes uniformly and independently, with replacement: $\mathfrak l_1,\dots,\mathfrak l_{\mathsf c}$ from the first and, for a $\NAND$ node, $\mathfrak l'_1,\dots,\mathfrak l'_{\mathsf c}$ from the second, also when both operands are the same node; for an identity node, let $\mathfrak l'_j=\mathfrak l_j$. Let $F_u(\mathfrak a)=F\big(\Maj_j\rd_{\mathfrak l_j}(\mathfrak a),\Maj_j\rd_{\mathfrak l'_j}(\mathfrak a)\big)$ for $0\le\mathfrak a<2^{\mathsf b}$, with $F=\NAND$ for a $\NAND$ node and $F(\beta,\beta')=\beta$ for an identity node, and compute the coefficients $\psi_I$, $I\in\mathcal I$, of its gate polynomial $\mathcal P_u(\mathfrak a)=\sum_{I\in\mathcal I}\psi_I\,\mathfrak a[I]$ (\Cref{lem:g-gate}). Run \textbf{Phase} on the action pairs $(x_{\iota+1,I},x'_{\iota+1,I})$, $I\in\mathcal I$, with the coefficients $\psi_I$, and form a lane from the header and the qubit that it outputs.
\item \emph{Output.} Draw $\nu$ lanes from the bundle of $u_{\mathrm{out}}$, uniformly and independently, with replacement, and output them in the order drawn.
\end{enumerate}
\textbf{Phase} runs with the description in $\evk$ and the integers $J$ and $v$ of \Cref{def:g-params}, and $v\ge2$ for every $\lambda\ge1$ (at $\lambda=0$, where nothing is claimed, it runs as described with $v=1$); when it fails, the lane that it was to give is the zero lane (\Cref{def:g-lane}).

\textbf{Dec.} On input $\sk=\mathfrak a$ and a list of $\nu$ lanes $\mathfrak l$, output the majority of their reads $\rd_{\mathfrak l}(\mathfrak a)$, with ties going to $0$; on any other input, output $0$.
\end{construction}

Keys and ciphertexts are classical strings, and $\KeyGen$, $\Enc$ and $\Dec$ are classical algorithms. No algorithm tests whether a string encodes a point of $\mathcal X$: the properties we prove concern keys and ciphertexts that the scheme computes, whose points are valid. $\Eval$, as described, applies gates, computational-basis measurements and the circuits $\mathsf V_{\mathfrak r}$ of the coherent action (\Cref{lem:g-implement}) to fresh qubits, under classical control. Its quantum steps are the runs of \textbf{Phase} and the quarter-turn measurement that ends each lane, and no quantum state passes from one lane to another. It is a quantum algorithm with classical input and output (\Cref{sec:prelims-conv}): a classical algorithm computes from its input one quantum circuit that carries out all its steps. The classical steps become reversible circuits over the gate set: each gate of a Boolean circuit for a classical step becomes a Toffoli or CNOT gate onto a fresh ancilla qubit; the NOT gate is $\mathsf H\mathsf T^4\mathsf H$, and the Toffoli gate has an exact circuit over the gate set \cite[Figure~13]{ammr13} (\Cref{sec:g-quantum}). The fair coins become measurements of qubits prepared by a Hadamard gate, and each choice that depends on outcomes becomes an operation conditioned on one bit, which gates compute from the outcomes and which is then measured (\Cref{sec:prelims-conv}), with each run of \textbf{Phase} unrolled to its cap. In particular, for each application of the coherent action, the circuit measures fresh coins as the tape $\mathfrak r$, computes the gate list of $\mathsf V_{\mathfrak r}$ from it by a reversible circuit for $\mathsf{Coh}$, and applies that list slot by slot: for each possible gate of a slot, it applies that gate conditioned on a measured bit that says whether the computed entry is that gate. The evaluation key is a classical string, used only to prepare fresh states, so it can be copied and serves any number of evaluations.

\begin{lemma}[Lengths and running times]\label{lem:g-efficiency}\leanref{lem:g-efficiency}
There is a polynomial $\pi$ such that, for all $\lambda$, $L$ and every circuit $C$: $\KeyGen$ runs in time $(L+1)\pi(\lambda)$, and outputs a public key of at most $\pi(\lambda)$ bits, an evaluation key of at most $(L+1)\pi(\lambda)$ bits and a secret key of $\mathsf b$ bits; $\Enc$ and $\Dec$ run in time $\pi(\lambda)$; and $\Eval$, as a quantum algorithm, runs in time at most $\pi(\lambda+L+|C|)$. Every output of $\Eval$ consists of $\nu$ lanes, and has $(\log\lambda)^{O(\sqrt{\log\log\lambda})}$ bits, for every depth bound, circuit and number of inputs. The running times of the classical algorithms are word-RAM bounds (\Cref{sec:prelims-conv}).
\end{lemma}

\begin{proof}
\emph{Reduction to large $\lambda$.} At each of finitely many values of $\lambda$, the quantities below that depend on $\lambda$ alone are constants; so it suffices to prove the bounds for all sufficiently large $\lambda$, and then to enlarge $\pi$. For such $\lambda$, \Cref{lem:g-params}(c) gives $J\le2^v\le2(\lambda+2)$, and $\mathsf b$, a description and an encoding have length at most polynomial in $\lambda$ (\Cref{def:g-action}, \Cref{lem:g-params}(a)). The parameters other than $\nuin(\sigma)$ and the dictionary are computed from $\lambda$ in time polynomial in $\mathsf b$, and the sets of the dictionary are listed in its fixed order in time $J\cdot\poly(\mathsf b)$, both as said before \Cref{cons:g-levelled}; by the bounds above, this is polynomial in $\lambda$.

\emph{KeyGen, Enc and Dec.} $\KeyGen$ runs $\mathsf{Setup}$ once, makes $2(L+1)+LJ$ draws and $2(L+1)+2LJ$ calls of $\mathsf{Act}$, each in time polynomial in $\mathsf b$ (\Cref{def:g-action}), and computes each monomial $\mathfrak a_{\iota-1}[I]$ with at most $\mathsf b$ products. Its keys hold a description, $L$ and $2(L+1)+2LJ$ encodings. $\Enc$ makes one draw and two calls of $\mathsf{Act}$. $\Dec$ computes $\nu\le2^{17}(v^2+1)$ reads, each by integer arithmetic on the lane and the $\mathsf b$ bits of the key, in time polynomial in $\mathsf b$ (\Cref{def:g-lane,lem:g-sizes}).

\emph{Eval.} The levelization has $\sigma\le(L+1)|C|$ nodes: a chain from a node to a consumer lies strictly between two levels, so it has at most $L-1$ nodes; the output of $C$ has no consumer after the deletion, so it starts only its extension, of at most $L$ nodes; hence $\sigma\le|C|+(|C|-1)(L-1)+L\le(L+1)|C|$ (for $L=0$, $C'$ is one input wire). It is computed in time polynomial in $L$ and $|C|$. Each node has $\nuin(\sigma)\le2^{17}(v^2+1+\lceil\log(\sigma+2)\rceil)$ lanes. For one lane, the $2\mathsf c$ selections are uniform indices into bundles of $\nuin(\sigma)$ lanes, a power of two; reading the selected lanes, and in the circuit a multiplexer over the $\nuin(\sigma)$ stored lanes for each selection, cost time and size polynomial in $\lambda$ and $\log(\sigma+2)$. The gate polynomial takes time polynomial in $2^W$, $J$, $\mathsf b$, $\varpi_{\mathsf r}$, $U$ and $\kappa_{\mathsf cU}$ (\Cref{lem:g-gate}); its coefficients have the common denominator $2Q^{\kappa_{\mathsf cU}}$, so each has at most $2(1+\kappa_{\mathsf cU}\lceil\log Q\rceil)$ bits; the run of \textbf{Phase} takes time polynomial in $\mathsf b$, $J$, $v$ and that length (\Cref{lem:g-phase}), with circuits $\mathsf V_{\mathfrak r}$ computed in time polynomial in $\mathsf b$ (\Cref{def:g-action}(e)); and forming the lane takes time polynomial in $\mathsf b$, $Q$, $U$ and $\sum_k\varpi_k$ (\Cref{def:g-lane}). All these quantities are $2^{o(v)}$ (\Cref{lem:g-sizes}(d)). So one lane takes the classical algorithm time polynomial in $\lambda$ and $\log(\sigma+2)$ to write, and its part of the circuit has size polynomial in the same, the classical steps written as reversible circuits of size polynomial in their running time. Summing over at most $\sigma\nuin(\sigma)$ lanes, with $\sigma\le(L+1)|C|$, and the $\nu$ final draws gives a bound polynomial in $\lambda+L+|C|$.

\emph{Length.} An output of $\Eval$ is $\nu$ lanes of $3+\mathsf b\lceil\log Q\rceil+\log U\sum_k\varpi_k$ bits each (\Cref{def:g-lane}). By \Cref{lem:g-sizes}(a), $\log Q$, $\log U$ and $\sum_k\varpi_k$ are at most a polynomial in $\log\mathsf b$, so a lane has $O(\mathsf b\log\mathsf b)$ bits, and $\nu=O(v^2)$. By \Cref{lem:g-params}(a), $\log\mathsf b=O((\log v)^{3/2})$. So an output has $2^{O((\log v)^{3/2})}=v^{O(\sqrt{\log v})}=(\log\lambda)^{O(\sqrt{\log\log\lambda})}$ bits, for every depth bound, circuit and number of inputs.
\end{proof}

\subsection{Correctness}\label{sec:g-correct}

Correctness has three tiers, as in Part~I. Inside one lane, phase sampling and fusion, the two grids and the measurement give the right bit with probability above $0.74$, at every key (\Cref{lem:g-lane}). Across the lanes of a node, $\mathsf c$-vote majorities over good operand bundles keep this above $0.73$ (\Cref{lem:g-node}). Across the nodes of a circuit, \Cref{lem:lane-votes-generic} keeps the bundles good, with $\nuin(\sigma)=\Theta(\log^2\lambda+\log\sigma)$ lanes inside the circuit and $\nu=\Theta(\log^2\lambda)$ at the output (\Cref{lem:g-correct}). These bounds hold for every fixed key of the right form, over the coins and measurement outcomes of $\Eval$; the coins of $\KeyGen$ and $\Enc$ enter only through the probability that a capped computation fails.

\paragraph{Setting.} Let $\lambda$ be large enough that the conditions of \Cref{lem:g-params}(c) hold, and let $L\ge0$. A \emph{well-formed key of depth $L$} consists of a valid description $\mathsf{pp}$ of bit length $\mathsf b$, elements $\mathfrak a_0,\dots,\mathfrak a_L$ of $\mathbb G$, points $x_\iota$ and $y_\iota=\mathfrak a_\iota\star x_\iota$ of $\mathcal X$ for $\iota\le L$, and, for $1\le\iota\le L$ and $I\in\mathcal I$, a pair $(x_{\iota,I},x'_{\iota,I})$ of points with hidden shift $\mathfrak a_\iota+\mathfrak a_{\iota-1}[I]$; its keys $\pk$, $\evk$ and $\sk=\mathfrak a_L$ are formed as in $\KeyGen$. With exact uniform draws and exact actions, $\KeyGen$ outputs a well-formed key whenever $\mathsf{Setup}$ succeeds (\Cref{def:g-pairs}), and $\Enc(\pk,\mu)$ is a pair with hidden shift $\mathfrak a_0+\mu$. Fix a well-formed key, a circuit $C$ with $\ell$ inputs and depth at most $L$, its levelization $C'$ in $\Eval$, bits $\boldsymbol\mu\in\{0,1\}^\ell$, and pairs $c_1,\dots,c_\ell$ of points, where $c_i$ has hidden shift $\mathfrak a_0+\mu_i$. The \emph{value} $\mu_u$ of a node $u$ of $C'$ is the bit that $u$ computes on the input $\boldsymbol\mu$. A lane $\mathfrak l$ of a node $u$ at level $\iota$ is \emph{correct} if $\rd_{\mathfrak l}(\mathfrak a_\iota)=\mu_u$, and the bundle of $u$ is \emph{good} if at least $7/10$ of its lanes are correct. The \emph{history} of a node is everything that $\Eval$ has computed before it, in its order: its coins and measurement outcomes so far, and the bundles of the earlier nodes.

\begin{lemma}[One lane of a node]\label{lem:g-node}\leanref{lem:g-node}
In this setting, the following hold over the coins and measurement outcomes of $\Eval$.
\begin{enumerate}[label=(\alph*)]
\item Let $u$ be an input wire of $C'$, and condition on any value of positive probability of its history. Then the lanes of $u$ are independent, and each is correct with probability greater than $0.74$.
\item Let $u$ be a node at level $\iota+1$, and condition on any value of positive probability of its history at which the bundles of the operands of $u$ are good. Then the lanes of $u$ are independent, and each is correct with probability greater than $0.73$.
\end{enumerate}
\end{lemma}

\begin{proof}
Given the history, a lane of $u$ is computed from the key, the ciphertexts and the bundles that the history fixes, and from its own coins and measurement outcomes, on fresh qubits that it measures or discards before it ends. These are independent across the lanes of $u$, so the lanes are independent.

\emph{(a)} Let $u$ be the input wire $i$. A lane of $u$ is formed from a run of \textbf{Phase} on the one pair $c_i$, whose hidden shift is $\mathfrak a_0+\mu_i$, with the coefficient $1/2$; the coefficient times the bit is $\mu_i/2$ exactly. By \Cref{lem:g-lane}(b), whose conditions hold by \Cref{lem:g-params}(a) and~(c) and \Cref{def:g-action}(b), and as $v\ge2$ for $\lambda\ge1$, with $\beta_1=\beta=\mu_i$, the lane reads $\mu_i=\mu_u$ at $\mathfrak a_0$ with probability greater than $0.74$, whatever the history.

\emph{(b)} Consider an operand of $u$, whose bundle is good for its value $\mu'$. Each of the $\mathsf c=201$ lanes selected from it is, independently, correct with probability at least $7/10$. Their majority differs from $\mu'$ only if at most $100$ of them are correct, that is, if at least $101$ are not, which exceeds the mean number of lanes that are not correct, at most $60.3$, by at least $40.7$; by \Cref{lem:hoeffding}, this has probability at most $\exp(-2\cdot40.7^2/201)<10^{-7}$. So, outside an event $\mathcal E$ of probability less than $2\cdot10^{-7}$, the majorities in $F_u$ at $\mathfrak a_\iota$ are the values of the operands, and $F_u(\mathfrak a_\iota)=\mu_u$.

Now condition also on the selections, which fix $F_u$ and the coefficients $\psi_I$. By \Cref{lem:g-gate}, $\circdist{\mathcal P_u(\mathfrak a)-F_u(\mathfrak a)/2}\le2^{-20}$ for every $0\le\mathfrak a<2^{\mathsf b}$, so in particular at $\mathfrak a_\iota$, whatever the history. The pairs of level $\iota+1$ have the hidden shifts $\mathfrak a_{\iota+1}+\mathfrak a_\iota[I]$, and $\sum_I\psi_I\,\mathfrak a_\iota[I]=\mathcal P_u(\mathfrak a_\iota)$. By \Cref{lem:g-lane}(b), with $\beta_I=\mathfrak a_\iota[I]$ and $\beta=F_u(\mathfrak a_\iota)$, the lane reads $F_u(\mathfrak a_\iota)$ at $\mathfrak a_{\iota+1}$ with probability greater than $0.74$. Averaging over the selections, the lane is correct with probability greater than $0.74(1-\Pr[\mathcal E])>0.74(1-2\cdot10^{-7})>0.73$.
\end{proof}

We use \Cref{lem:lane-votes-generic} through the following circuit $C''$, in which the input bundles are gates of their own. The input wires of $C''$ are those of $C$, with the one-lane bundles $(c_i)$; each input wire $i$ of $C'$ is a gate of $C''$ whose single operand is the input wire $i$ of $C''$ and whose bundle is the input bundle of $i$; every other node of $C'$ is a gate of $C''$ with its operands in $C'$; and the gates are taken in the order of $\Eval$, which lists operands first, with the values of $C'$. In \Cref{lem:lane-votes-generic}, correctness is a property of a lane and a bit, while here it depends on the level; so we tag each lane with the level of its node. A lane $\mathfrak l$ of a node at level $\iota$ enters $C''$ as $(\iota,\mathfrak l)$, which is correct for a bit $\mu'$ if $\rd_{\mathfrak l}(\mathfrak a_\iota)=\mu'$; and $c_i$ enters as $(*,c_i)$, which is correct for $\mu'$ if $c_i$ has hidden shift $\mathfrak a_0+\mu'$.

\begin{claim}\label{cl:g-tagged}\leanref{cl:g-tagged}
In the setting above, $\Eval$'s computation of the bundles, read through $C''$ and the tagged lanes, is a process as in the setting of \Cref{lem:lane-votes-generic}, with $\mathsf a=0.70$, whose given bundles $((*,c_i))$ are good for their values $\mu_i$; and the bundle of a node of $C'$ is good exactly when its tagged bundle is good for the value of the node.
\end{claim}

\begin{proof}
As the key is fixed, whether a tagged lane is correct for a bit is a fixed property of the two: it depends only on the read of the lane at the fixed $\mathfrak a_\iota$, or on the hidden shift of $c_i$. A tagged lane $(\iota,\mathfrak l)$ of a node is correct for the value of the node exactly when $\mathfrak l$ is correct, so the tagged bundle is good for that value exactly when the bundle is good. A given bundle $((*,c_i))$ has one lane, which is correct for $\mu_i$ as $c_i$ has hidden shift $\mathfrak a_0+\mu_i$; so it is good for $\mu_i$. Last, $\Eval$'s computation of the bundles is a process as in \Cref{lem:lane-votes-generic}: its lane counts $1$ and $\nuin(\sigma)$ are fixed by $C$ and $L$; it makes finitely many random choices, each from a finite set, as every run of \textbf{Phase} and every draw has a cap; and the history of a gate of $C''$ is that of its node.
\end{proof}

\begin{lemma}[Correctness]\label{lem:g-correct}\leanref{lem:g-correct}
Let $\lambda$ be large enough that the conditions of \Cref{lem:g-params}(c) hold, let $L\ge0$, let $C$ be a circuit with $\ell$ inputs and depth at most $L$, and let $\boldsymbol\mu\in\{0,1\}^\ell$.
\begin{enumerate}[label=(\alph*)]
\item For every well-formed key of depth $L$ and all pairs $c_1,\dots,c_\ell$ of points, where $c_i$ has hidden shift $\mathfrak a_0+\mu_i$, over the coins and measurement outcomes of $\Eval$,
\[
\Pr\big[\Dec\big(\mathfrak a_L,\Eval(\evk,C,c_1,\dots,c_\ell)\big)\ne C(\boldsymbol\mu)\big]\le2\mathrm e^{-100(v^2+1)} .
\]
\item Over all coins of $\KeyGen$, $\Enc$ and $\Eval$ and the measurement outcomes of $\Eval$, the probability that $\Dec\big(\sk,\Eval(\evk,C,\Enc(\pk,\mu_1),\dots,\Enc(\pk,\mu_\ell))\big)\ne C(\boldsymbol\mu)$ is at most
\[
2^{-\sqrt{\mathsf b}}+4\big((L+1)(J+1)+\ell\big)2^{-\mathsf b^2}+2\mathrm e^{-100(v^2+1)} .
\]
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{(a)} By \Cref{cl:g-tagged}, we may apply \Cref{lem:lane-votes-generic} with $\mathsf a=0.70$ and $\mathsf p=0.27$, so that $1-\mathsf a-\mathsf p=0.03$, to the circuit $C''$ and the tagged lanes. Its hypothesis holds with $1-\mathsf p=0.73$, conditional on any value of the history of a gate at which its operand bundles are good: for the gates of the input wires of $C'$ by \Cref{lem:g-node}(a), and for the other gates by \Cref{lem:g-node}(b). The gates of $C''$ are the $\sigma$ nodes of $C'$, each with $\nuin(\sigma)\ge2^{16}(v^2+1+\lceil\log(\sigma+2)\rceil)$ lanes (\Cref{def:g-params}), and $2\cdot0.03^2\cdot2^{16}>117$. By \Cref{lem:lane-votes-generic}(b), some gate in the output cone of $u_{\mathrm{out}}$ is not good with probability at most
\[
\sigma\,\mathrm e^{-117(v^2+1)-117\log(\sigma+2)}\le\mathrm e^{-117(v^2+1)}\,\sigma\,(\sigma+2)^{-117}\le\mathrm e^{-100(v^2+1)},
\]
using $\log\ge\ln$ on $[1,\infty)$.

Otherwise the bundle of $u_{\mathrm{out}}$, a node at level $L$, is good for $\mu_{u_{\mathrm{out}}}=C(\boldsymbol\mu)$. Given it, the $\nu$ lanes that $\Eval$ draws from it are independent, and each is correct, that is, reads $C(\boldsymbol\mu)$ at $\mathfrak a_L$, with probability at least $7/10$. $\Dec$, the majority of their reads at $\mathfrak a_L$ with ties going to $0$, differs from $C(\boldsymbol\mu)$ only if at most half of them are correct, which by \Cref{lem:hoeffding} has probability at most $\exp(-2\nu(7/10-1/2)^2)=\mathrm e^{-0.08\nu}\le\mathrm e^{-5242(v^2+1)}$, as $\nu\ge2^{16}(v^2+1)$. The two bounds add up to at most $2\mathrm e^{-100(v^2+1)}$.

\emph{(b)} Couple $\KeyGen$ and the $\ell$ calls of $\Enc$, on the same coins, with the same algorithms in which every draw is replaced by an exact uniform draw and every call of $\mathsf{Act}$ by the exact action, and run $\Eval$ on the same coins in both. Decryption after evaluation errs only if $\mathsf{Setup}$ outputs $\bot$, which has probability at most $2^{-\sqrt{\mathsf b}}$; or the two runs disagree, which needs a failed draw or a call of $\mathsf{Act}$ that errs on its input, which is valid as long as the runs agree (\Cref{def:g-action}, at $\mathsf b$ by \Cref{lem:g-params}(c)); or the event of (a) occurs in the exact run. $\KeyGen$ and $\Enc$ make at most $2(L+1)+LJ+\ell$ draws and $2(L+1)+2LJ+2\ell$ calls, together at most $4((L+1)(J+1)+\ell)$, each failing with probability at most $2^{-\mathsf b^2}$. In the exact run with a valid description, the key is well-formed and $\Enc(\pk,\mu_i)$ has hidden shift $\mathfrak a_0+\mu_i$ (the setting above), so (a) bounds the probability of the last event by $2\mathrm e^{-100(v^2+1)}$, whatever the key and the ciphertexts.
\end{proof}

The bound of \Cref{lem:g-correct}(a) does not depend on the size of $C$ or on its number of inputs: the internal lane count grows with $\log\sigma$, which keeps the union bound over the nodes below $\mathrm e^{-100(v^2+1)}$, and only the final bundle, through $\nu$ lanes drawn from it, enters the output.

\subsection{Security}\label{sec:g-security}

The proof is a hybrid argument backwards along the chain of action secrets. The plaintext is hidden by $\mathfrak a_0$, and the bits of $\mathfrak a_\iota$, through the action pairs of level $\iota+1$, by $\mathfrak a_{\iota+1}$, up to $\mathfrak a_L=\sk$, which the adversary does not see. Each step replaces one action pair, or the challenge, by two uniform points, using one instance of \Cref{asm:g-ddh}. As in every reduction of Part~II (\Cref{sec:prelims-conv}), each reduction holds the advice state of the adversary as its own advice and runs the adversary once on it, on a classical input; it copies no quantum state and does not rewind.

\paragraph{Setup.} Throughout, $L=L(\lambda)$ is a polynomial, and $\mathcal A=(\mathcal A_\lambda,\varrho_\lambda)_\lambda$ is an adversary of polynomial size, a non-uniform quantum circuit with quantum advice (\Cref{sec:prelims-conv}); we write $\mathcal A(\mathfrak w)$ for the output of $\mathcal A_\lambda$ on its advice state $\varrho_\lambda$ and a classical input $\mathfrak w$. Let $\mathsf{View}_\mu=(\pk,\evk,\Enc(\pk,\mu))$, with $(\pk,\evk,\sk)\gets\KeyGen(1^\lambda,1^L)$; the adversary receives the description $\mathsf{pp}$ as part of $\pk$. If $\mathsf{Setup}$ outputs $\bot$, $\mathsf{View}_0$ and $\mathsf{View}_1$ are both $(\bot,\bot,\bot)$. So the advantage of $\mathcal A$ is at most its advantage conditional on $\mathsf{pp}\ne\bot$, and we condition on this event from now on. Then $\mathsf{pp}$ has the law of \Cref{asm:g-ddh}.

\paragraph{Exact draws.} $\KeyGen$ and $\Enc$ make at most $\Xi=4((L+1)(J+1)+1)$ draws and calls of $\mathsf{Act}$. Let $\overline{\mathsf{View}}_\mu$ be $\mathsf{View}_\mu$ with exact uniform draws and exact actions in their place. Coupling them as in the proof of \Cref{lem:g-correct}(b), $\mathsf{View}_\mu$ and $\overline{\mathsf{View}}_\mu$ are within statistical distance $\Delta_{\mathrm{smp}}=\Xi\,2^{-\mathsf b^2}$, for all sufficiently large $\lambda$. The reductions below also make at most $\Xi$ draws and calls of $\mathsf{Act}$ (proof of \Cref{lem:g-hybrid}), which changes their acceptance probability by at most $\Delta_{\mathrm{smp}}$.

\paragraph{Hybrids.} The \emph{steps} are, in this order: for $\iota=L,L-1,\dots,1$, the action pairs $(x_{\iota,I},x'_{\iota,I})$ of level $\iota$, for $I\in\mathcal I$ in the order of $\mathcal I$; and last the challenge. There are $K=LJ+1$ steps. Let $\mathsf{Hyb}^\mu_0=\overline{\mathsf{View}}_\mu$, and let $\mathsf{Hyb}^\mu_k$ be $\mathsf{Hyb}^\mu_{k-1}$ with the object of the $k$-th step replaced by two independent uniform points $\mathfrak g\star\tilde x$ and $\mathfrak g'\star\tilde x$, for fresh uniform $\mathfrak g,\mathfrak g'\in\mathbb G$. In $\mathsf{Hyb}^\mu_K$ nothing depends on $\mu$, so $\mathsf{Hyb}^0_K$ and $\mathsf{Hyb}^1_K$ have the same law, and
\begin{equation}\label{eq:g-hybrid-sum}
\begin{split}
&\big|\Pr[\mathcal A(\mathsf{View}_0)=1]-\Pr[\mathcal A(\mathsf{View}_1)=1]\big|\\
&\qquad\le2\Delta_{\mathrm{smp}}+\sum_{\mu\in\{0,1\}}\sum_{k=1}^K\big|\Pr[\mathcal A(\mathsf{Hyb}^\mu_{k-1})=1]-\Pr[\mathcal A(\mathsf{Hyb}^\mu_k)=1]\big| .
\end{split}
\end{equation}
The order of the steps makes each secret enter $\mathsf{Hyb}^\mu_{k-1}$ only where the step needs it:
\begin{enumerate}[label=(\roman*)]
\item at a step of level $\iota$, the secret $\mathfrak a_\iota$ enters only through $y_\iota$ and the pairs of level $\iota$ not yet replaced: its bits enter only the pairs of level $\iota+1$, which earlier steps have replaced if $\iota<L$, and $\mathfrak a_L=\sk$ is not part of the view;
\item at the challenge step, $\mathfrak a_0$ enters only through $y_0$ and the challenge, since the pairs of level $1$ have been replaced.
\end{enumerate}

\begin{lemma}[One Diffie--Hellman step]\label{lem:g-hybrid}\leanref{lem:g-hybrid}
For all sufficiently large $\lambda$, the following holds. Let $\mu\in\{0,1\}$ and $1\le k\le K$. There is a quantum circuit $\mathcal B$, of size at most the size of $\mathcal A_\lambda$ plus $\pi(\lambda)$ for a polynomial $\pi$ that depends only on $L$ and the action, which holds the advice state $\varrho_\lambda$ of $\mathcal A_\lambda$ as its own advice, receives a tuple $(\mathsf{pp},x,y,x',y')$ as its classical input, and runs $\mathcal A_\lambda$ once, on $\varrho_\lambda$ and a classical input, with the following property. Let $\mathsf{pp}$ be any valid description, let $x$ be uniform in $\mathcal X$ and $\mathfrak a,\mathfrak b,\mathfrak u$ uniform in $\mathbb G$, all independent, and let $y=\mathfrak a\star x$ and $x'=\mathfrak b\star x$. If $y'=(\mathfrak a+\mathfrak b)\star x$, then $\mathcal B$ accepts with probability within $\Delta_{\mathrm{smp}}$ of $\Pr[\mathcal A(\mathsf{Hyb}^\mu_{k-1})=1]$; if $y'=\mathfrak u\star x$, within $\Delta_{\mathrm{smp}}$ of $\Pr[\mathcal A(\mathsf{Hyb}^\mu_k)=1]$; here both probabilities of $\mathcal A$ are conditioned on the description $\mathsf{pp}$.
\end{lemma}

\begin{proof}
\emph{A step of level $\iota$, at the pair of $I$.} The circuit $\mathcal B$ takes $x$ as $x_\iota$, $y$ as $y_\iota$, and $(x',\mathfrak a_{\iota-1}[I]\star y')$ as the pair of $I$ at level $\iota$, where $\mathcal B$ draws $\mathfrak a_{\iota-1}$ itself. It samples every other part of $\mathsf{Hyb}^\mu_{k-1}$ with fresh coins, by draws and $\mathsf{Act}$ on $\mathsf{pp}$: the secrets, origins and translates of the other levels as $\KeyGen$ does; the pairs that earlier steps replaced, of the levels above $\iota$ and of level $\iota$ before $I$, as two uniform points each; each pair of level $\iota$ after $I$, of a set $I'$, as $(\mathfrak b'\star x,(\mathfrak b'+\mathfrak a_{\iota-1}[I'])\star y)$ with a fresh uniform $\mathfrak b'$ (\Cref{def:g-pairs}); the pairs of the levels below $\iota$ as $\KeyGen$ does; and the challenge as $\Enc(\pk,\mu)$. By (i), nothing else needs $\mathfrak a_\iota$, which is $\mathfrak a$. If $y'=(\mathfrak a+\mathfrak b)\star x$, the pair of $I$ is $(\mathfrak b\star x_\iota,(\mathfrak b+\mathfrak a_{\iota-1}[I])\star y_\iota)$ with $\mathfrak b$ uniform, and the pairs after $I$ are action pairs under $\mathfrak a_\iota$ with uniform actors; $x_\iota$ and $\mathfrak a_\iota$ are uniform, as $\KeyGen$ draws them; so with exact draws and actions the input of $\mathcal A_\lambda$ has the law of $\mathsf{Hyb}^\mu_{k-1}$. If $y'=\mathfrak u\star x$, then $\mathfrak a_{\iota-1}[I]\star y'=(\mathfrak u+\mathfrak a_{\iota-1}[I])\star x$ and $x'=\mathfrak b\star x$ are uniform and independent of each other and of the rest, which is the law of $\mathsf{Hyb}^\mu_k$.

\emph{The challenge step.} $\mathcal B$ takes $\pk=(\mathsf{pp},x,y)$ and the challenge $(x',\mu\star y')$, and samples the rest of $\mathsf{Hyb}^\mu_{K-1}$: the secrets, origins and translates of the levels $1,\dots,L$, and every pair as two uniform points. By (ii), nothing else needs $\mathfrak a_0$, which is $\mathfrak a$. If $y'=(\mathfrak a+\mathfrak b)\star x$, the challenge is $(\mathfrak b\star x_0,(\mathfrak b+\mu)\star y_0)$, the output of $\Enc(\pk,\mu)$ with the actor $\mathfrak b$ and exact actions; if $y'=\mathfrak u\star x$, its two points are uniform and independent of each other and of the rest.

In both cases $\mathcal B$ runs $\mathcal A_\lambda$ once, on its advice state $\varrho_\lambda$ and the classical string that it has written, and outputs the output of $\mathcal A_\lambda$; the bit $\mu$ and the index $k$ are fixed in $\mathcal B$. A replaced pair costs two draws and two calls of $\mathsf{Act}$, any other sampled pair or the challenge one draw and two calls, each level other than $\iota$ two draws and two calls, and the pair formed from $y'$ one call; so $\mathcal B$ makes at most $4L+1+4(LJ-1)+3\le4L+4LJ$ draws and calls at a step of level $\iota$, and at most $4L+4LJ+1$ at the challenge step, both at most $\Xi$. For all sufficiently large $\lambda$, each fails with probability at most $2^{-\mathsf b^2}$ (\Cref{lem:g-params}(c)), so they cost at most $\Delta_{\mathrm{smp}}$. Apart from $\mathcal A_\lambda$, $\mathcal B$ samples and writes a view, which a circuit of size polynomial in $\lambda$ does, as $L$ is a fixed polynomial (\Cref{lem:g-efficiency}).
\end{proof}

\begin{lemma}[Security]\label{lem:g-secure}\leanref{lem:g-secure}
Let $\epsA>0$, and let the action satisfy \Cref{asm:g-ddh} with exponent $\epsA$. Then the scheme of \Cref{cons:g-levelled} is IND-CPA secure with the evaluation key public, against non-uniform quantum circuits with quantum advice: for every polynomial $L=L(\lambda)$ and every such adversary $\mathcal A$ of polynomial size,
\[
\big|\Pr[\mathcal A(\pk,\evk,\Enc(\pk,0))=1]-\Pr[\mathcal A(\pk,\evk,\Enc(\pk,1))=1]\big|\le\negl(\lambda),
\]
where $(\pk,\evk,\sk)\gets\KeyGen(1^\lambda,1^L)$. More precisely, for all sufficiently large $\lambda$ the left-hand side is at most $2\Delta_{\mathrm{smp}}+2(LJ+1)(2^{-\mathsf b^{\epsA}}+2\Delta_{\mathrm{smp}})$. The proof uses only \Cref{asm:g-ddh}, along an acyclic chain of secrets, and each of its reductions runs $\mathcal A_\lambda$ once, on its advice state.
\end{lemma}

\begin{proof}
For $\mu\in\{0,1\}$ and $1\le k\le K$, let $\mathcal B_{\mu,k}$ be the circuit of \Cref{lem:g-hybrid}. Averaging over the description, its advantage in the game of \Cref{asm:g-ddh} at $\mathsf b$ is at least the term of $\mu$ and $k$ in \eqref{eq:g-hybrid-sum} minus $2\Delta_{\mathrm{smp}}$. Its size is at most the size of $\mathcal A_\lambda$ plus $\pi(\lambda)$, a polynomial in $\lambda$ that does not depend on $\mu$ or $k$, and its advice is $\varrho_\lambda$, which the size of $\mathcal A_\lambda$ counts. By \Cref{lem:g-params}(b), for all sufficiently large $\lambda$, $\mathsf b$ is beyond the threshold of \Cref{asm:g-ddh}, every $\mathcal B_{\mu,k}$ has size at most $2^{\mathsf b^{\epsA}}$, and the assumption bounds its advantage by $2^{-\mathsf b^{\epsA}}$. (The assumption has one threshold for all circuits within its size bound, so no argument across bit lengths is needed.) Each term of \eqref{eq:g-hybrid-sum} is then at most $2^{-\mathsf b^{\epsA}}+2\Delta_{\mathrm{smp}}$, which gives the stated bound.

The bound is negligible. By \Cref{lem:g-params}(c), $J\le2^v\le2(\lambda+2)$ for all sufficiently large $\lambda$, so $K=LJ+1$ and $\Xi$ are at most a polynomial $\pi_1(\lambda)$. Given a polynomial $\pi_0$, \Cref{lem:g-params}(b), applied to the polynomial $8\pi_0\pi_1$, gives $2^{-\mathsf b^{\epsA}}\le1/(8\pi_0\pi_1)$ and $\Xi\,2^{-\mathsf b^2}\le1/(8\pi_0\pi_1)$ for all sufficiently large $\lambda$, and then the bound is at most $1/\pi_0(\lambda)$.
\end{proof}

The secrets of the scheme form a chain: the plaintext is hidden by $\mathfrak a_0$, and the bits of $\mathfrak a_\iota$ by $\mathfrak a_{\iota+1}$. Facts (i) and (ii) say that each secret is used, apart from hiding its own data, only to form the data that the next secret in the chain hides. So the graph of the paragraph on circular security in \Cref{sec:prelims-he} is a path from the plaintext to $\mathfrak a_L$, and the proof uses no circular-security assumption. \Cref{lem:g-hybrid} holds for every fixed valid description, which \Cref{rem:g-published-pp} uses. \Cref{sec:g-cycle} closes the chain into a cycle.

\subsection{Proof of \texorpdfstring{\Cref{thm:g-levelled}}{Theorem 3}}\label{sec:g-main}

We prove \Cref{thm:g-levelled}, stated in \Cref{sec:intro-qe}.

\begin{proof}[Proof of \Cref{thm:g-levelled}]
Let $\epsA>0$, and let the action be as in \Cref{thm:g-levelled}. Consider the scheme of \Cref{cons:g-levelled} at the parameters of \Cref{def:g-params}, which do not depend on $\epsA$. Its keys and ciphertexts are classical strings; $\KeyGen$, $\Enc$ and $\Dec$ are classical, and $\KeyGen$ runs the sampler, with no public setup; and $\Eval$ is a quantum algorithm with classical input and output, that is, a uniform family of quantum circuits over the gate set of \Cref{sec:prelims-conv} (the paragraph after \Cref{cons:g-levelled}).

\emph{Correctness.} Let $L$ and $\ell$ be polynomials. By \Cref{lem:g-correct}(b), for all sufficiently large $\lambda$, every circuit $C$ with $\ell$ inputs and depth at most $L$ and all $\boldsymbol\mu\in\{0,1\}^\ell$, decryption after evaluation errs with probability at most $2^{-\sqrt{\mathsf b}}+4((L+1)(J+1)+\ell)2^{-\mathsf b^2}+2\mathrm e^{-100(v^2+1)}$. This is negligible: $(L+1)(J+1)+\ell$ is at most a polynomial in $\lambda$, as $J\le2^v\le2(\lambda+2)$ (\Cref{lem:g-params}(c)); $2^{-\sqrt{\mathsf b}}$ and the product of a polynomial with $2^{-\mathsf b^2}$ are below every inverse polynomial for all sufficiently large $\lambda$ (\Cref{lem:g-params}(b)); and $\mathrm e^{-100v^2}\le2^{-v^2}\le\lambda^{-\log\lambda}$. The bound depends only on $\lambda$, $L$ and $\ell$, so it holds uniformly over the circuits and inputs.

\emph{Security} is \Cref{lem:g-secure}. \emph{Compactness and efficiency} are \Cref{lem:g-efficiency}: evaluated ciphertexts have $(\log\lambda)^{O(\sqrt{\log\log\lambda})}$ bits for every depth bound, circuit and number of inputs; since this length, $\nu$ lanes of the length of \Cref{def:g-lane}, depends on $\lambda$ alone and is $\lambda^{o(1)}$, one polynomial bounds it at every $\lambda$, as \Cref{def:lhe}(ii) asks; $\KeyGen$ runs in time $(L+1)\pi(\lambda)$, $\Enc$ and $\Dec$ in time $\pi(\lambda)$, and $\Eval$ in time $\pi(\lambda+L+|C|)$, for one polynomial $\pi$. \emph{Strict form.} $\Dec$ uses only $1^\lambda$, $\sk=\mathfrak a_L$, of $\mathsf b$ bits, and parameters that depend on $\lambda$ alone, so it is one algorithm for all $L$, and the length of $\sk$ does not depend on $L$.
\end{proof}

\subsection{Quantum circuits}\label{sec:g-qfhe}

The compiler of Gupte and Vaikuntanathan \cite[Theorem~2]{gv24} turns a levelled homomorphic encryption scheme whose decryption has logarithmic depth, together with a family of dual-mode trapdoor functions, into levelled quantum homomorphic encryption with classical key generation. Applied to the scheme of \Cref{thm:g-levelled} and to the dual-mode trapdoor functions that they build from the extended linear hidden-shift (ELHS) assumption on group actions \cite[Section~7]{gv24}, it gives \Cref{cor:g-qfhe}, which \Cref{app:g-qfhe} proves, adapting the compiler to an evaluator that is quantum and correct for one hop.

The group action of ELHS may differ from that of \Cref{thm:g-levelled}, and its group need not be cyclic; we ask that the structure of the group be known.

\begin{definition}[Effective group-action family]\label{def:g-ega}\leanref{def:g-ega}
An \emph{effective group-action family} consists of three classical algorithms $\mathsf{Setup}$, $\mathsf{Act}$ and $\mathsf{Coh}$ with the properties (a) and (c)--(e) of \Cref{def:g-action}, for a finite abelian group $\mathbb H$ in place of $\mathbb G$, a set $\mathcal Y$ with a base point $\tilde y$ in place of $\mathcal X$ and $\tilde x$, and an action $\diamond$ in place of $\star$, with an element of $\mathbb H$ given, in (d) and in the group register of (e), by its list of residues of (b$'$) in place of a string of $\mathsf b$ bits, and with property~(b) replaced by the following.
\begin{enumerate}[label=(b$'$)]
\item \emph{The group, of known structure.} A valid description $\mathsf{pp}$ fixes a group $\mathbb H$ that is a product of cyclic groups, each of order at least $2$, whose number and orders it gives, computed from $\mathsf{pp}$ in time polynomial in $\mathsf b$, and $2^{\mathsf b-1}\le|\mathbb H|<2^{\mathsf b}$. An element of $\mathbb H$ is given by the list of its residues, each written with as many bits as the order of its factor has.
\end{enumerate}
\end{definition}

An effective group action of prime order (\Cref{def:g-action}) is an effective group-action family with one cyclic factor. Uniform elements of $\mathbb H$ are drawn by rejection, factor by factor, as after \Cref{def:g-action}. The effective group actions of \cite[Definition~14]{gv24} need not have a known structure, and they also have membership tests for the group and the set, which we do not use (\Cref{lem:g-qfhe-dtf-alg}).

\begin{assumption}[Single-copy extended linear hidden shift]\label{asm:g-elhs}\leanref{asm:g-elhs}
Fix an effective group-action family (\Cref{def:g-ega}) and functions $\mathsf b_{\mathbb H}(\lambda)\ge1$ and $n_{\mathbb H}(\lambda)\ge1$ of the security parameter, both at most a polynomial in $\lambda$, such that $\Pr[\mathsf{Setup}(1^{\mathsf b_{\mathbb H}(\lambda)})\ne\bot]>0$ for all sufficiently large $\lambda$, and write $n_{\mathbb H}$ for $n_{\mathbb H}(\lambda)$. For all sufficiently large $\lambda$, let $\mathsf{pp}_{\mathbb H}$ be the output of $\mathsf{Setup}(1^{\mathsf b_{\mathbb H}(\lambda)})$ conditioned on $\mathsf{pp}_{\mathbb H}\ne\bot$, with group $\mathbb H$ and set $\mathcal Y$. The action $\diamond$ of a vector in $\mathbb H^{n_{\mathbb H}}$ on a vector in $\mathcal Y^{n_{\mathbb H}}$ is taken entry by entry; for $\mathbf W\in\mathbb H^{n_{\mathbb H}\times n_{\mathbb H}}$ and $\mathbf k\in\{0,1\}^{n_{\mathbb H}}$, let $\mathbf W\mathbf k$ be the sum of the columns $j$ of $\mathbf W$ with $k_j=1$; and for $\mathbf h\in\mathbb H^{n_{\mathbb H}}$, let $\mathbf h\odot\mathbf k$ have the entries $k_ih_i$. Given $\mathsf{pp}_{\mathbb H}$, let $\mathbf W$, $\mathbf h$, $\mathbf t$, $\mathbf k$ and $\mathbf p_0$ be uniform in $\mathbb H^{n_{\mathbb H}\times n_{\mathbb H}}$, $\mathbb H^{n_{\mathbb H}}$, $\mathbb H^{n_{\mathbb H}}$, $\{0,1\}^{n_{\mathbb H}}$ and $\mathcal Y^{n_{\mathbb H}}$, let $\bar{\mathbf p}_1$ and $\bar{\mathbf p}'_1$ be uniform in $\mathcal Y^{n_{\mathbb H}}$, all independent, and let
\[
\mathbf p'_0=\mathbf t\diamond\mathbf p_0,\qquad\mathbf p_1=(\mathbf W\mathbf k)\diamond\mathbf p_0,\qquad\mathbf p'_1=(\mathbf W\mathbf k+\mathbf h\odot\mathbf k)\diamond\mathbf p'_0 .
\]
The family satisfies the assumption at $(\mathsf b_{\mathbb H},n_{\mathbb H})$ if, for every adversary $\mathcal A$ of polynomial size, a non-uniform quantum circuit with quantum advice (\Cref{sec:prelims-conv}),
\[
\big|\Pr[\mathcal A(\mathsf{pp}_{\mathbb H},\mathbf W,\mathbf h,\mathbf p_0,\mathbf p'_0,\mathbf p_1,\mathbf p'_1)=1]-\Pr[\mathcal A(\mathsf{pp}_{\mathbb H},\mathbf W,\mathbf h,\mathbf p_0,\mathbf p'_0,\bar{\mathbf p}_1,\bar{\mathbf p}'_1)=1]\big|
\]
is negligible in $\lambda$, where the probabilities are over $\mathsf{pp}_{\mathbb H}$, the vectors and the measurements of $\mathcal A$, and where elements of $\mathbb H$ are given by their residues and points by their encodings.
\end{assumption}

This is the assumption of \cite[Definition~15]{gv24}, with $\mathbf W$, $\mathbf h$, $\mathbf k$, $\mathbf t$, $\mathbf p_0$, $\mathbf p'_0$, $\mathbf p_1$, $\mathbf p'_1$ for their $M$, $m$, $s$, $t$, $x_0$, $y_0$, $x_1$, $y_1$: in their distribution $D_0$ all four vectors of points are uniform, and $\mathbf p'_0$ is uniform and independent of $\mathbf p_0$ already, as $\mathbf t$ is. It is the case of one sample of the extended linear hidden-shift assumption of Alamati, Malavolta and Rahimi \cite[Definition~4]{amr22}. As in \Cref{asm:g-ddh}, the adversary and its advice are fixed before the description is drawn, the description is part of the instance, and the assumption is averaged over the sampler; for a family whose sampler has one output at each bit length, the description is in effect public, as in the form of \cite{gv24}. The differences from \cite{gv24} go both ways. Stated against non-uniform quantum circuits with quantum advice that also receive $\mathsf{pp}_{\mathbb H}$, \Cref{asm:g-elhs} is at least as strong an assumption as their form against quantum polynomial-time adversaries, on a family with one description at each bit length. Asking for the structure of the group (\Cref{def:g-ega}) is a stronger demand on the family than their \cite[Definition~14]{gv24}; dropping its membership tests and allowing an action that errs with a small probability are weaker ones. They state the assumption for dimensions $n\ge\log|\mathbb H|+\Omega(\poly(\lambda))$, and our proofs need only that $n_{\mathbb H}$ is at most a polynomial in $\lambda$; when $|\mathbb H|$ is super-polynomial, as under the hypotheses of \Cref{cor:g-qfhe}, the assumption needs $n_{\mathbb H}=\omega(\log\lambda)$, since for $n_{\mathbb H}=O(\log\lambda)$ trying every $\mathbf k\in\{0,1\}^{n_{\mathbb H}}$ against $\mathbf p_1=(\mathbf W\mathbf k)\diamond\mathbf p_0$ breaks it (already the first entry of a uniform $\bar{\mathbf p}_1$ matches that of $(\mathbf W\mathbf k)\diamond\mathbf p_0$ for some $\mathbf k$ with probability at most $2^{n_{\mathbb H}}/|\mathbb H|$). The assumption also needs $\mathsf b_{\mathbb H}$ to grow faster than $\log^2\lambda$: with the coherent action, Kuperberg's algorithm finds the hidden shift between two points in time $2^{O(\sqrt{\mathsf b_{\mathbb H}})}$, a published upper bound \cite[Theorems~1.1 and~7.1]{kuperberg05}, polynomial in $\lambda$ when $\mathsf b_{\mathbb H}=O(\log^2\lambda)$; entry by entry it gives $\mathbf W\mathbf k$ and $\mathbf W\mathbf k+\mathbf h\odot\mathbf k$, every entry of their difference is then $0$ or the matching entry of $\mathbf h$, and for $\mathbf h$ and uniform $\bar{\mathbf p}_1,\bar{\mathbf p}'_1$ this holds with probability at most $(3/4)^{n_{\mathbb H}}$. Unlike \Cref{asm:g-ddh}, \Cref{asm:g-elhs} bounds adversaries of polynomial size and asks for negligible advantage. ELHS is assumed at polynomial hardness, so its bit length can be taken polynomial in $\lambda$.

The quantum circuits of the corollary have the gates $\mathsf H$, $\mathsf S$, $\mathrm{CNOT}$ and $\mathsf T$, where $\mathsf T$ is the $\pi/8$ gate of \Cref{sec:prelims-conv} and $\mathsf S=\mathsf T^2$ is the phase gate (\Cref{sec:g-quantum}), counted as a Clifford gate. The \emph{T-depth} of a circuit is the largest number of $\mathsf T$ gates on a path through it, a sequence of gates in which each gate acts, later in the circuit, on a qubit of the previous one. A circuit acts on qubits that carry its input, including any ancilla qubits in the state $\ket0$, which the encryptor prepares.

\begin{corollary}[Levelled quantum homomorphic encryption]\label{cor:g-qfhe}\leanref{cor:g-qfhe}
Let $\epsA>0$, and let an effective group action of prime order (\Cref{def:g-action}) satisfy \Cref{asm:g-ddh} with exponent $\epsA$, as in \Cref{thm:g-levelled}. In addition, let an effective group-action family (\Cref{def:g-ega}) satisfy \Cref{asm:g-elhs} at bit lengths $\mathsf b_{\mathbb H}(\lambda)$ and dimensions $n_{\mathbb H}(\lambda)$, both at most a polynomial in $\lambda$ and computable from $1^\lambda$ in time polynomial in $\lambda$, and let the groups $\mathbb H$ of the valid descriptions at the bit lengths $\mathsf b_{\mathbb H}(\lambda)$ either all be cyclic, with $\mathsf b_{\mathbb H}(\lambda)/\log\lambda\to\infty$, or all satisfy \cite[Assumption~1]{gv24} with one bound: the largest prime factor of each is at least $f(\lambda)$, for one function $f(\lambda)=\lambda^{\omega(1)}$ that serves all of them. (The second family may be the first one, used at the bit lengths $\mathsf b_{\mathbb H}(\lambda)$.) Then there is a compact levelled quantum homomorphic encryption scheme for quantum circuits of bounded T-depth, in the sense of \cite[Definitions~4 and~5]{gv24}, with the following properties.
\begin{enumerate}[label=(\roman*)]
\item \emph{Classical keys, no setup.} Key generation, on input $1^\lambda$ and a bound $L$ on the T-depth in unary, is a classical algorithm that runs in time $\poly(\lambda,L)$ and runs the samplers of both families itself, so that there is no public setup; the public key, the evaluation key and the secret key are classical strings.
\item \emph{Correctness.} For every polynomial $L=L(\lambda)$, every family of quantum circuits of polynomial size and T-depth at most $L$, and every input state of its qubits, ancilla qubits included, jointly with any reference system, decryption after evaluation gives a state within trace distance negligible in $\lambda$ of the output of the circuit on that input, averaged over all coins and measurement outcomes.
\item \emph{Classical inputs and outputs.} On a classical input, encryption is a classical algorithm and its output is a classical string; when the outputs of the circuit are measured in the computational basis, decryption is a classical algorithm. So a client with classical inputs and outputs is classical. A quantum input needs a quantum encryptor, which applies a quantum one-time pad.
\item \emph{Compactness and efficiency.} Decryption does not depend on the circuit: for each output qubit, it removes a Pauli one-time pad whose bits it obtains by decrypting at most two evaluated ciphertexts of the scheme of \Cref{thm:g-levelled}, each of $(\log\lambda)^{O(\sqrt{\log\log\lambda})}$ bits. Encryption runs in time polynomial in $\lambda$ and in the number of qubits, and evaluation, whose input is quantum when the input of the circuit is, is a quantum algorithm in the sense of \Cref{sec:prelims-conv} extended to quantum input and output, with operations conditioned on earlier outcomes and the classical steps between quantum steps carried out inside the circuit (\Cref{app:g-qfhe-setup}), which runs in time $\poly(\lambda,L,|\mathcal Q|)$ on a circuit $\mathcal Q$.
\item \emph{Security.} The scheme is quantum IND-CPA secure with the evaluation key public \cite[Definitions~6 and~7]{gv24}, against non-uniform quantum circuits of polynomial size with quantum advice, which receive the descriptions of both families in the keys; these include the quantum polynomial-time adversaries of \cite[Definition~7]{gv24}.
\end{enumerate}
\end{corollary}

Key generation runs the classical samplers of both families, as in \Cref{thm:g-levelled}; no description is published in advance. Gupte and Vaikuntanathan instantiate the classical scheme from group actions through sub-exponentially secure post-quantum indistinguishability obfuscation, with perfectly re-randomizable encryption from group actions \cite[Section~6.1 and Informal Theorem~3]{gv24}; \Cref{cor:g-qfhe} uses the scheme of \Cref{thm:g-levelled} instead, and so no obfuscation. Unlevelled quantum fully homomorphic encryption does not follow in the same way from \Cref{thm:g-fhe}: with a single key, the gadget keys of the compiler encode that key in the modes of dual-mode trapdoor functions whose trapdoors are encrypted under it, so it would need a new joint circular assumption that covers the key cycle of \Cref{asm:g-cycle} together with these gadget keys and encrypted trapdoors, as the lattice-based schemes need a circular assumption different from the one for classical fully homomorphic encryption \cite[footnote~1, p.~3]{gv24}.

\providecommand{\rd}{\mathrm{rd}}%
\providecommand{\Maj}{\mathrm{Maj}}%
\providecommand{\nuin}{\nu_{\mathrm{in}}}%
\providecommand{\Setup}{\mathsf{Setup}}%
\providecommand{\Coh}{\mathsf{Coh}}%
\providecommand{\GCYC}{\mathsf{GCYC}}%

\section{Unbounded depth from a key cycle of one action secret}\label{sec:g-cycle}

In the levelled scheme of \Cref{sec:g-levelled} the depth bound enters key generation only through the number of levels. In this section we close the chain into a loop at one action secret $\mathfrak a$, whose evaluation key encrypts under $\mathfrak a$ the monomials of its own bits. A gate then maps lanes read at $\mathfrak a$ to lanes read at $\mathfrak a$, so one evaluation key serves circuits of every depth, and outputs can be evaluated again. We prove \Cref{thm:g-fhe} under a key-cycle assumption that we introduce here (\Cref{asm:g-cycle}).

\Cref{sec:g-cycle-scheme} defines the closed scheme and bounds its costs; \Cref{sec:g-cycle-correct} proves correctness over many hops (\Cref{lem:g-multihop}); \Cref{sec:g-cycle-security} states the key-cycle assumption and shows that it is the security of the scheme (\Cref{lem:g-cycle-game}) and that the view without the pairs is secure under group-action Diffie--Hellman (\Cref{prop:g-acyclic-part}); and \Cref{sec:g-cycle-main} proves \Cref{thm:g-fhe}.

\subsection{Closed keys and the closed scheme}\label{sec:g-cycle-scheme}

\paragraph{Setup.} Throughout this section we fix an effective group action of prime order (\Cref{def:g-action}), with its algorithms $\Setup$, $\mathsf{Act}$ and $\Coh$, and the parameters of \Cref{def:g-params}. They depend on $\lambda$ only, except the number $\nuin(\sigma)$ of lanes inside an evaluation of $\sigma$ gates; there is no depth bound. No hardness assumption is made in this subsection and the next. We use the bits $\mathfrak a[i]$ and the monomials $\mathfrak a[I]$ of an integer $0\le\mathfrak a<2^{\mathsf b}$, and the hidden shift of a pair of points, which is unique as the action is free, as in \Cref{sec:g-action-use}. Uniform elements of $\mathbb G$ are drawn as in \Cref{sec:g-scheme}: a draw fails with probability at most $2^{-\mathsf b^2}$, returns $0$ when it fails, and otherwise returns a uniform element. We write $\mathsf f$ for the probability that $\Setup(1^{\mathsf b})$ outputs $\bot$; for all sufficiently large $\lambda$, $\mathsf f\le2^{-\sqrt{\mathsf b}}$ (\Cref{def:g-action}(a), \Cref{lem:g-params}(c)).

\paragraph{The action with a tape.} For a valid description $\mathsf{pp}$ and a tape $\mathfrak r$, the circuit $\mathsf V_{\mathfrak r}=\Coh(\mathsf{pp},\mathfrak r)$ of \Cref{def:g-action}(e) consists of NOT, CNOT and Toffoli gates, so it can be run on bits as a Boolean circuit. For $\mathfrak g\in\mathbb G$ and a point $w$, the \emph{action with the tape $\mathfrak r$} runs $\mathsf V_{\mathfrak r}$ on $(\mathfrak g,w,0,0)$ and returns the content of its target register. It takes time polynomial in $\mathsf b$, and if $\mathfrak r$ is good it returns the encoding of $\mathfrak g\star w$, for every $\mathfrak g\in\mathbb G$ and every $w\in\mathcal X$ at once. The closed scheme computes every action of its key generation, encryption and decryption in this way, with one tape that key generation draws and publishes. Every algorithm that receives the tape then computes the same circuit: $\Coh$ is deterministic given $(\mathsf{pp},\mathfrak r)$, and the length of the tape is computed from $\mathsf{pp}$ (\Cref{def:g-action}(e)); so one good tape makes every one of these computations exact. (The classical action $\mathsf{Act}$ errs on each call with probability at most $2^{-\mathsf b^2}$; summed over the unboundedly many encryptions that \Cref{def:multihop} allows, these errors would have no bound. With a good public tape, every encryption and decryption is exact.)

\begin{definition}[Closed key]\label{def:g-closed-key}\leanref{def:g-closed-key}
Let $\mathsf{pp}$ be a valid description at the bit length $\mathsf b$, which fixes $\mathbb G$, $\mathcal X$ and the base point $\tilde x$. A \emph{closed key} for $\mathsf{pp}$ consists of an action secret $\mathfrak a\in\mathbb G$; an origin $x\in\mathcal X$ and a point $y\in\mathcal X$; for each $I\in\mathcal I$, a pair $(x_I,x'_I)$ of points of $\mathcal X$; and a tape $\mathfrak r$ of the length that $\mathsf{pp}$ fixes for $\Coh$. Its \emph{public key} is $\pk=(\mathsf{pp},\mathfrak r,x,y)$, its \emph{evaluation key} is $\evk=(\mathsf{pp},x,y,(x_I,x'_I)_{I\in\mathcal I})$, with the pairs in the order of $\mathcal I$ (\Cref{def:g-params}), and its \emph{secret key} is $\sk=(\mathsf{pp},\mathfrak r,\mathfrak a)$. The closed key is \emph{good} if the following hold.
\begin{enumerate}[label=(\alph*)]
\item $y=\mathfrak a\star x$.
\item For every $I\in\mathcal I$, the pair $(x_I,x'_I)$ has the hidden shift $\mathfrak a+\mathfrak a[I]$.
\item The tape $\mathfrak r$ is good (\Cref{def:g-action}(e)).
\end{enumerate}
\end{definition}

In a good closed key, the pair of $I$ is an encryption of the monomial $\mathfrak a[I]$ under $\mathfrak a$, in the form in which the scheme encrypts a bit: it is $(\mathfrak b\star x,(\mathfrak b+\mathfrak a[I])\star y)$ for the element $\mathfrak b$ with $x_I=\mathfrak b\star x$. Key generation forms the action pairs of $\mathfrak a$ under $\mathfrak a$ at $x$ (\Cref{def:g-pairs}, with the same secret in both roles). The pair of the empty set encrypts $\mathfrak a[\emptyset]=1$, and the pairs of the sets $\{i\}$ encrypt the bits of $\mathfrak a$. The tape is a uniform string, independent of $\mathfrak a$.

Every ciphertext begins with one bit, its \emph{tag}: $0$ for a pair of points (a fresh ciphertext) and $1$ for a list of $\nu$ lanes (an evaluated one). A lane $\mathfrak l$ is \emph{read at} $\mathfrak a$ by $\rd_{\mathfrak l}(\mathfrak a)$ (\Cref{def:g-lane}).

\begin{construction}[The closed scheme]\label{cons:g-closed}\leanref{cons:g-closed}
Every algorithm receives $1^\lambda$ and first computes $v$ and the parameters of \Cref{def:g-params}. Elements of $\mathbb G$ are drawn as in \Cref{sec:g-scheme}, and every action in $\KeyGen$, $\Enc$ and $\Dec$ is computed with the tape $\mathfrak r$ of the key.

\textbf{KeyGen.} On input $1^\lambda$:
\begin{enumerate}
\item Run $\Setup(1^{\mathsf b})$. If it outputs $\bot$, output $\pk=\evk=\sk=\bot$, a fixed failure string, and stop. Otherwise let $\mathsf{pp}$ be its output, as in \Cref{cons:g-levelled}.
\item Draw a uniform tape $\mathfrak r$ of the length that $\mathsf{pp}$ fixes, and compute $\mathsf V_{\mathfrak r}=\Coh(\mathsf{pp},\mathfrak r)$.
\item Draw $\mathfrak g$ uniform in $\mathbb G$, and let the origin be $x=\mathfrak g\star\tilde x$; $\mathfrak g$ is not used again.
\item Draw $\mathfrak a$ uniform in $\mathbb G$, and let $y=\mathfrak a\star x$.
\item For each $I\in\mathcal I$, in the order of $\mathcal I$, draw $\mathfrak b_I$ uniform in $\mathbb G$, and let $(x_I,x'_I)=(\mathfrak b_I\star x,(\mathfrak b_I+\mathfrak a[I])\star y)$.
\item Output $\pk$, $\evk$ and $\sk$ as in \Cref{def:g-closed-key}.
\end{enumerate}

\textbf{Enc.} On input $\pk$ and a bit $\mu$: if $\pk=\bot$, output $\bot$. Otherwise draw $\mathfrak b$ uniform in $\mathbb G$, and output the tag $0$ and the pair $(\mathfrak b\star x,(\mathfrak b+\mu)\star y)$.

\textbf{Eval.} On input $\evk$, a circuit $C$ with $\ell$ inputs and ciphertexts $c_1,\dots,c_\ell$. (If $\evk$ is $\bot$ or does not have the format of an output of $\KeyGen$ at $\lambda$, or $C$ is not a circuit or has a number of inputs other than $\ell$, output the tag $1$ followed by $\nu$ zero lanes. Every $c_i$ that is neither the tag $0$ with two strings of the length of an encoding nor the tag $1$ with $\nu$ strings of the length of a lane is replaced by the tag $0$ with the pair $(x,y)$. In every $c_i$ with the tag $1$, each weight field, an integer below $2^{\lceil\log Q\rceil}$, is replaced by its residue modulo $Q$. The other fields of a string of the length of a lane are always in range (the tables because $U$ is a power of two), so the $\nu$ strings are then lanes (\Cref{def:g-lane}(a)), and the formula of a read gives the same value before and after, since the reduction changes the form by a multiple of $Q$, and the formula uses the form only modulo the primes $\varpi_k$, which divide $Q$.)
\begin{enumerate}
\item \emph{Gates.} Append an identity gate to the output wire of $C$, which may be an input wire. The \emph{gates of the evaluation} are: an \emph{initial gate} for every input wire $i$ from which a path leads to the new output and whose $c_i$ has the tag $0$, with the single operand $c_i$; the NAND gates of $C$ from which a path leads to the new output; and the appended identity gate. In the NAND gates and the identity gate, an operand that is an input wire $i$ stands for the initial gate of $i$ if $c_i$ has the tag $0$, and for the list of lanes of $c_i$ otherwise. Number the gates of the evaluation $1,\dots,\sigma$ in a topological order, the appended gate last; then $1\le\sigma\le|C|+1$.
\item \emph{Bundles.} For $u=1,\dots,\sigma$, compute the bundle of gate $u$: $\nuin(\sigma)$ lanes if $u<\sigma$ and $\nu$ lanes if $u=\sigma$, each computed independently, as follows.
\begin{itemize}
\item For an initial gate whose operand $c_i$ is the tag $0$ with a pair $(w,w')$: run \textbf{Phase} (\Cref{cons:g-phase}), with the parameters $J$ and $v$, on the one pair $(w,w')$ with the coefficient $1/2$, and form a lane from its output (\Cref{def:g-lane}(c)), as for the inputs in \Cref{cons:g-levelled}.
\item For a NAND gate or the identity gate: select $\mathsf c=201$ lanes $\mathfrak l_1,\dots,\mathfrak l_{\mathsf c}$ uniformly and independently, with replacement, from the bundle of the first operand, and $\mathfrak l'_1,\dots,\mathfrak l'_{\mathsf c}$ likewise from the bundle of the second (for the identity gate, $\mathfrak l'_j=\mathfrak l_j$). Let $F=\NAND$, or $F(\beta,\beta')=\beta$ for the identity gate, and let $F_{\mathrm{gate}}(\mathfrak a')=F\big(\Maj_j\rd_{\mathfrak l_j}(\mathfrak a'),\Maj_j\rd_{\mathfrak l'_j}(\mathfrak a')\big)$ for $0\le\mathfrak a'<2^{\mathsf b}$. Compute the coefficients $\psi_I$, $I\in\mathcal I$, of the gate polynomial of $F_{\mathrm{gate}}$ (\Cref{lem:g-gate}). Run \textbf{Phase}, with the parameters $J$ and $v$, on the $J$ pairs $(x_I,x'_I)$ of $\evk$ with the coefficients $\psi_I$, and form a lane from its output.
\end{itemize}
If \textbf{Phase} fails, the lane is the zero lane (\Cref{def:g-lane}(b),(c)).
\item \emph{Output} the tag $1$ followed by the bundle of gate $\sigma$.
\end{enumerate}

\textbf{Dec.} On input $\sk$ and a ciphertext: if $\sk=\bot$, output $0$. On the tag $1$ with $\nu$ lanes $\mathfrak l_1,\dots,\mathfrak l_\nu$, output the majority of $\rd_{\mathfrak l_1}(\mathfrak a),\dots,\rd_{\mathfrak l_\nu}(\mathfrak a)$, with ties going to $0$. On the tag $0$ with two strings $w,w'$ of the length of an encoding, compute $(\mathfrak a+1)\star w$ with the tape $\mathfrak r$, and output $1$ if it is $w'$ and $0$ otherwise. On any other input, output $0$.
\end{construction}

Compared with \Cref{cons:g-levelled}, the closed scheme has one action secret, one origin and one set of $J$ pairs, through which every lane of every NAND or identity gate, in every call to $\Eval$, goes. The circuit is not levelized: every bundle is read at $\mathfrak a$, so the gates can be processed in any topological order, no identity chains are needed, and outputs of earlier calls, lists of $\nu$ lanes read at $\mathfrak a$, are operands like any other bundle. Fresh ciphertexts enter through initial gates, as the inputs do in \Cref{cons:g-levelled}. The number $\nuin(\sigma)$ of internal lanes depends on the number $\sigma$ of gates, as it depends on the number of nodes in \Cref{cons:g-levelled}, so no key depends on a depth. As for \Cref{cons:g-levelled}, $\KeyGen$, $\Enc$ and $\Dec$ are classical, $\Eval$ is a quantum algorithm with classical input and output, and the evaluation key is a classical string, used only to prepare fresh states, which serves any number of evaluations.

The next lemma gives the lengths and running times of the closed scheme; it is the counterpart of \Cref{lem:g-efficiency}.

\begin{lemma}[Lengths and running times of the closed scheme]\label{lem:g-closed-efficiency}\leanref{lem:g-closed-efficiency}
There is a polynomial $\pi$ such that, for all $\lambda$ and every circuit $C$: $\KeyGen$, $\Enc$ and $\Dec$ run in time $\pi(\lambda)$, and the keys have at most $\pi(\lambda)$ bits; $\Eval$, as a quantum algorithm, runs in time at most $\pi(\lambda+|C|)$; and every output of $\Eval$ has $1+\nu(3+\mathsf b\lceil\log Q\rceil+\log U\sum_k\varpi_k)$ bits, which is $(\log\lambda)^{O(\sqrt{\log\log\lambda})}$, for every circuit, number of inputs and number of earlier hops. No key depends on a circuit or a depth.
\end{lemma}

\begin{proof}
As in the first step of the proof of \Cref{lem:g-efficiency}, finitely many $\lambda$ are absorbed into the polynomial, so we may take $\lambda$ large enough for the conditions of \Cref{lem:g-params}(c), and use the bounds of that proof.

\emph{KeyGen, Enc and Dec.} $\KeyGen$ runs $\Setup(1^{\mathsf b})$ and $\Coh$ once each, makes $J+2$ draws and runs $\mathsf V_{\mathfrak r}$ $2J+2$ times, each in time polynomial in $\mathsf b$, and computes the $J\le2(\lambda+2)$ bits $\mathfrak a[I]$, each a product of at most $\mathsf b$ bits of $\mathfrak a$; its keys hold a description, a tape and $2J+2$ encodings. As $\mathsf b$ is at most a polynomial in $\lambda$ (\Cref{lem:g-params}(a)), this is polynomial in $\lambda$. $\Enc$ makes one draw and runs $\Coh$ once and $\mathsf V_{\mathfrak r}$ twice. $\Dec$ computes $\nu$ reads, or runs $\Coh$ and $\mathsf V_{\mathfrak r}$ once. None of them receives a circuit or a depth.

\emph{Eval.} $\Eval$ reads its input, reduces modulo $Q$ the weights of its input ciphertexts with the tag $1$, finds the gates from which a path leads to the output and orders them, in time polynomial in $\lambda$ and $|C|$, which counts the input wires. It processes $\sigma\le|C|+1$ gates, each with at most $\nuin(\sigma)<2^{17}(v^2+2+\log(\sigma+2))$ lanes. As in the proof of \Cref{lem:g-efficiency}, one lane, with its $2\mathsf c$ selections, its gate polynomial and its run of \textbf{Phase}, takes the classical algorithm time polynomial in $\lambda$ and $\log(\sigma+2)$ to write, and its part of the quantum circuit has size polynomial in the same. So $\Eval$ runs in time $\poly(\lambda,|C|)$, for one polynomial.

\emph{Length.} An output of $\Eval$ is the tag $1$ followed by $\nu$ lanes of the format of \Cref{def:g-lane}, which gives the stated number of bits; by the length step of the proof of \Cref{lem:g-efficiency}, $\nu$ such lanes have $(\log\lambda)^{O(\sqrt{\log\log\lambda})}$ bits.
\end{proof}

\subsection{Correctness}\label{sec:g-cycle-correct}

Phase sampling and fusion (\Cref{lem:g-phase}), the lane and its read (\Cref{def:g-lane,lem:g-lane}) and the gate polynomial (\Cref{lem:g-gate}) are stated for an arbitrary element $\mathfrak a$ of $\mathbb G$, arbitrary pairs with hidden shifts $\mathfrak a+\beta_k$ for arbitrary bits $\beta_k$, and every integer $0\le\mathfrak a<2^{\mathsf b}$ at which a lane is read: none of them has a condition on the key, or a relation between the bits $\beta_k$ and $\mathfrak a$. So they apply with $\beta_I=\mathfrak a[I]$, the monomials of the secret whose translate the pairs use, and we prove only what is specific to the closed scheme.

The proof has three tiers. Inside one lane, \Cref{lem:g-lane,lem:g-gate} apply with the same secret on both sides of the gate (\Cref{lem:g-closed-lane}). Across the gates of one evaluation, \Cref{lem:lane-votes-generic}, with the number of gates in place of a depth, keeps the bundles good (\Cref{lem:g-closed-correct}). Across calls, the failure probabilities add (\Cref{lem:g-multihop}). Every bound holds for every good closed key, over the coins and measurement outcomes of $\Eval$, and \Cref{lem:g-closed-good} bounds the probability that key generation gives a closed key that is not good. No computational assumption is used. Throughout, $\lambda$ is large enough for the conditions of \Cref{lem:g-params}(c); the statements are asymptotic, and \Cref{rem:g-galactic} says from which $\lambda$ on the explicit conditions among them hold.

\paragraph{Good ciphertexts.} Fix a closed key. A ciphertext is \emph{good for} a bit $\mu$ if it is the tag $0$ with a pair of points of $\mathcal X$ whose hidden shift is $\mathfrak a+\mu$, or the tag $1$ with a list of $\nu$ lanes of which at least $7/10$ have read $\mu$ at $\mathfrak a$. On a good closed key, every output of $\Enc(\pk,\mu)$ is good for $\mu$: the tape is good, so $\Enc$ computes $\mathfrak b\star x$ and $(\mathfrak b+\mu)\star y$ exactly, whatever element $\mathfrak b$ the draw returns, and $(\mathfrak b+\mu)\star y=(\mathfrak a+\mu)\star(\mathfrak b\star x)$ by (a) of \Cref{def:g-closed-key}. On a good closed key, $\Dec$ returns $\mu$ on every ciphertext that is good for $\mu$: on a list of lanes since $7/10>1/2$; and on a pair $(w,w')$ with $w'=(\mathfrak a+\mu)\star w$ since, with the good tape, $\Dec$ computes $(\mathfrak a+1)\star w$, which equals $w'$ exactly when $\mu=1$, as the action is free, encodings are unique and $1\ne0$ in $\mathbb G$. $\Dec$ uses no coins.

\paragraph{The levelled evaluator on a closed key.} A good closed key, with its secret, origin, translate and pairs repeated at every level, is a well-formed key of every depth $L$ in the sense of \Cref{sec:g-correct}: $\mathfrak a_\iota=\mathfrak a$, $x_\iota=x$ and $y_\iota=y=\mathfrak a\star x$ for $\iota\le L$, by (a) of \Cref{def:g-closed-key}, and the pairs of every level have the hidden shifts $\mathfrak a_\iota+\mathfrak a_{\iota-1}[I]=\mathfrak a+\mathfrak a[I]$, by (b); and a fresh ciphertext that is good for $\mu$ is a pair with the hidden shift $\mathfrak a_0+\mu$. So \Cref{lem:g-correct}(a) applies: the evaluator of \Cref{cons:g-levelled}, given these repeated pairs, evaluates a circuit of any depth on fresh ciphertexts, and decryption at $\mathfrak a$ is correct except with probability at most $2\mathrm e^{-100(v^2+1)}$. That is one hop. The closed evaluator must do more, which \Cref{lem:g-correct}(a) does not state: its inputs may be outputs of earlier calls, lists of lanes rather than pairs; and its output must be good for its value, not only decrypt to it, so that it can be evaluated again. We therefore prove its correctness directly, with the argument of \Cref{lem:g-node,lem:g-correct}, in \Cref{lem:g-closed-lane,lem:g-closed-correct}.

\begin{lemma}[Good closed keys]\label{lem:g-closed-good}\leanref{lem:g-closed-good}
The closed key that $\KeyGen$ generates is good except with probability at most
\[
\varepsilon_{\mathrm{key}}=\mathsf f+2^{-\mathsf b^2},
\]
where the failure string $\bot$ counts as a closed key that is not good.
\end{lemma}

\begin{proof}
$\Setup(1^{\mathsf b})$ outputs $\bot$ with probability $\mathsf f$. Otherwise $\mathsf{pp}$ is valid, and the uniform tape $\mathfrak r$ is good except with probability at most $2^{-\mathsf b^2}$, by \Cref{def:g-action}(e) (its bound holds at $\mathsf b$ by \Cref{lem:g-params}(c)); this is (c). With a good tape, every action that $\KeyGen$ computes is exact, as its inputs are elements of $\mathbb G$ and points of $\mathcal X$: $x=\mathfrak g\star\tilde x$ lies in $\mathcal X$, $y=\mathfrak a\star x$, and $x'_I=(\mathfrak b_I+\mathfrak a[I])\star(\mathfrak a\star x)=(\mathfrak a+\mathfrak a[I])\star x_I$ for every $I\in\mathcal I$, whatever elements of $\mathbb G$ the draws return, also when they fail. So (a) and (b) hold whenever (c) does, and adding the two bounds proves the lemma.
\end{proof}

\begin{lemma}[One closed lane]\label{lem:g-closed-lane}\leanref{lem:g-closed-lane}
Fix a good closed key, and condition on any value of everything that $\Eval$ has computed before a lane, in particular the operand bundles of its gate.
\begin{enumerate}[label=(\alph*)]
\item If the gate is an initial gate whose operand is a pair with the hidden shift $\mathfrak a+\beta$, where $\beta\in\{0,1\}$, the lane has read $\beta$ at $\mathfrak a$ with probability greater than $0.74$.
\item If the gate is a NAND gate, and at least $7/10$ of the lanes of the bundle of its first operand have read $\mu$ at $\mathfrak a$ and at least $7/10$ of those of its second have read $\mu'$, then the lane has read $\NAND(\mu,\mu')$ at $\mathfrak a$ with probability greater than $0.73$. If the gate is the identity gate and at least $7/10$ of the lanes of its operand bundle have read $\mu$ at $\mathfrak a$, the lane has read $\mu$ with probability greater than $0.73$.
\end{enumerate}
Both probabilities are over the coins and measurement outcomes of the lane.
\end{lemma}

The proof is that of \Cref{lem:g-node}, with one secret on both sides of the gate.

\begin{proof}
The conditions of \Cref{lem:g-phase} and of \Cref{lem:g-lane}(b) hold, by \Cref{lem:g-params}(a) and~(c) and \Cref{def:g-action}(b) (and $v\ge2$, as $\lambda\ge1$). Both lemmas fix an arbitrary $\mathfrak a\in\mathbb G$ and pairs with hidden shifts $\mathfrak a+\beta_k$ for arbitrary bits $\beta_k$, and they hold for any fixed pairs and coefficients, so conditional on anything that fixes them. By \Cref{lem:g-lane}(b), if the coefficients $\psi_k$ of a run of \textbf{Phase} satisfy $\circdist{\sum_k\psi_k\beta_k-\beta/2}\le2^{-20}$ for a bit $\beta$, the lane formed from its output has read $\beta$ at $\mathfrak a$ with probability greater than $0.74$.

\emph{(a)} \textbf{Phase} runs on one pair, with hidden shift $\mathfrak a+\beta$, and the coefficient $1/2$; so $\sum_k\psi_k\beta_k=\beta/2$, and the lane has read $\beta$ with probability greater than $0.74$.

\emph{(b)} Condition also on the selections, which fix $F_{\mathrm{gate}}$ and its coefficients $\psi_I$. By \Cref{lem:g-gate} at the integer $\mathfrak a$, $\circdist{\sum_{I\in\mathcal I}\psi_I\mathfrak a[I]-F_{\mathrm{gate}}(\mathfrak a)/2}\le2^{-20}$. By (b) of \Cref{def:g-closed-key}, the pair of $I$ has the hidden shift $\mathfrak a+\mathfrak a[I]$, so \textbf{Phase} runs on pairs with $\beta_I=\mathfrak a[I]$, and the lane has read $F_{\mathrm{gate}}(\mathfrak a)$ with probability greater than $0.74$, conditional on any selections. It remains to bound the probability that $F_{\mathrm{gate}}(\mathfrak a)$ is not the value of the gate. Each lane selected from an operand bundle whose bit is $\mu''$ has read $\mu''$ at $\mathfrak a$ with probability at least $7/10$, independently; the majority of the $201$ selected reads is not $\mu''$ only if at most $100$ of them are $\mu''$, which by \Cref{lem:hoeffding}, applied to the indicators of the other reads, has probability at most $\exp(-2\cdot40.7^2/201)<10^{-7}$. Outside these events for the two lists (one list for the identity gate), $F_{\mathrm{gate}}(\mathfrak a)$ is $\NAND(\mu,\mu')$, respectively $\mu$. So the read is the value of the gate with probability greater than $0.74-2\cdot10^{-7}>0.73$.
\end{proof}

\Cref{lem:lane-votes-generic} turns these bounds into a bound for a whole evaluation, by looking at the first gate whose bundle is not good. Its bound involves only the gates from which a path leads to the output, and $\Eval$ processes no others; with $\Theta(v^2+\log\sigma)$ lanes per gate the bound does not depend on the circuit.

\begin{lemma}[Correctness of one evaluation]\label{lem:g-closed-correct}\leanref{lem:g-closed-correct}
Fix a good closed key, a circuit $C$ with $\ell$ inputs, and ciphertexts $c_1,\dots,c_\ell$ that are good for bits $\mu_1,\dots,\mu_\ell$. Then, over the coins and measurement outcomes of $\Eval$,
\[
\Pr\big[\Eval(\evk,C,c_1,\dots,c_\ell)\text{ is not good for }C(\mu_1,\dots,\mu_\ell)\big]\le2\mathrm e^{-117(v^2+1)}.
\]
The bound holds for every circuit, whatever its size, its depth and its number of inputs.
\end{lemma}

\begin{proof}
Number the gates of the evaluation $1,\dots,\sigma$ as in $\Eval$. The evaluation key of a closed key has the format of an output of $\KeyGen$, and good ciphertexts have formats that $\Eval$ accepts, so none is replaced by $(x,y)$, and the reduction modulo $Q$ leaves their lanes unchanged, as the weights of a lane are below $Q$. The \emph{value} of a gate is the bit it computes on $(\mu_1,\dots,\mu_\ell)$: $\mu_i$ for the initial gate of the input wire $i$, and $C(\mu_1,\dots,\mu_\ell)$ for gate $\sigma$. We apply \Cref{lem:lane-votes-generic} with $\mathsf a=7/10$ and $\mathsf p=0.27$ to the computation of the bundles of gates $1,\dots,\sigma$, for the circuit whose input wires are those of $C$ and whose gates are these, in this order, with the operands of step~1 of $\Eval$. The bundle of the input wire $i$ is the one-element list $(c_i)$ if $c_i$ has the tag $0$, and the list of lanes of $c_i$ otherwise. We tag the elements of bundles: a lane $\mathfrak l$ enters as $(1,\mathfrak l)$, which is \emph{correct} for a bit if $\rd_{\mathfrak l}(\mathfrak a)$ is that bit, and a ciphertext $c_i=(0,w,w')$ with the tag $0$ enters as itself, which is correct for $\beta$ if $(w,w')$ has the hidden shift $\mathfrak a+\beta$; for the fixed key, these are fixed properties of a tagged element and a bit. So the bundles of the input wires are good for their values, and a list of lanes is good in the sense of \Cref{lem:lane-votes-generic} exactly when it is good for its value. Every gate has at most two operands, and gates $1,\dots,\sigma$ form the output cone of gate $\sigma$, since $\Eval$ keeps only the gates from which a path leads to its output. The lane counts are fixed by $C$ and the tags of the $c_i$, and every random choice of $\Eval$ is from a finite set, as every run of \textbf{Phase} and every draw has a cap.

\emph{The hypothesis.} Fix a gate $u$, and condition on everything computed before it, at a value at which the operand bundles of $u$ are good for their values. Each lane of $u$ is a function of the key, of the operand bundles and of its own coins and measurement outcomes, on its own fresh qubits; so the lanes of $u$ are independent. By \Cref{lem:g-closed-lane}, each is correct for the value of $u$ with probability greater than $0.73=1-\mathsf p$.

\emph{The numbers.} As $2(1-\mathsf a-\mathsf p)^2=2\cdot0.03^2=0.0018$, \Cref{lem:lane-votes-generic}(b) bounds the probability that the bundle of some gate is not good for its value by
\[
(\sigma-1)\,\mathrm e^{-0.0018\,\nuin(\sigma)}+\mathrm e^{-0.0018\,\nu}.
\]
We have $\nuin(\sigma)\ge2^{16}(v^2+1+\lceil\log(\sigma+2)\rceil)$, $\nu\ge2^{16}(v^2+1)$ (\Cref{def:g-params}) and $0.0018\cdot2^{16}>117$. Since $\lceil\log(\sigma+2)\rceil\ge\ln(\sigma+2)$ and $\sigma-1<(\sigma+2)^{117}$, the first term is at most $\mathrm e^{-117(v^2+1)}$, and so is the second. The output of $\Eval$ is the tag $1$ with the bundle of gate $\sigma$, which proves the bound.
\end{proof}

We now let evaluated ciphertexts be evaluated again, with the strategies and values of \Cref{def:multihop}, in the form of \Cref{def:qfhe}: a strategy may be unbounded, may see $\sk$ and all measurement outcomes, and chooses each request to $\Enc$ or $\Eval$ adaptively, on ciphertexts produced earlier.

\begin{lemma}[Multi-hop correctness]\label{lem:g-multihop}\leanref{lem:g-multihop}
Let $\mathsf t\ge0$. For every strategy that stops after finitely many requests, at most $\mathsf t$ of them to $\Eval$, the probability over the coins of $\KeyGen$, $\Enc$ and $\Eval$ and the measurement outcomes of $\Eval$ that the closed key is not good or some produced ciphertext is not good for its value is at most $\varepsilon_{\mathrm{key}}+2\mathsf t\,\mathrm e^{-117(v^2+1)}$, with $\varepsilon_{\mathrm{key}}$ as in \Cref{lem:g-closed-good}. Outside this event, $\Dec$ returns the value of every produced ciphertext. The bound does not depend on the circuits, on the number of requests to $\Enc$, or on the order of the requests.
\end{lemma}

\begin{proof}
By \Cref{lem:g-closed-good}, the closed key is not good with probability at most $\varepsilon_{\mathrm{key}}$. Fix a good closed key. Every ciphertext produced by a request $\Enc(\pk,\mu)$ is good for its value $\mu$, whatever the coins of $\Enc$ (paragraph on good ciphertexts). Suppose that some produced ciphertext is not good for its value, and consider the first one. It is the output of a request to $\Eval$ whose inputs were produced earlier, and are therefore good for their values; by \Cref{def:multihop}, the value of the output is the circuit of the request applied to these values.

For $j\ge1$, let $\mathcal T_j$ be everything before the $j$-th request to $\Eval$: the coins of the earlier requests and the measurement outcomes of the earlier requests to $\Eval$, which the strategy sees, and so the requests themselves, which are functions of these and of the keys. Given $\mathcal T_j$, the $j$-th request to $\Eval$, if it is made, runs $\Eval$ with fresh coins and on fresh qubits, on the classical evaluation key and inputs that $\mathcal T_j$ fixes. So, by \Cref{lem:g-closed-correct}, conditional on any value of $\mathcal T_j$ at which its inputs are good for their values, its output is not good for its value with probability at most $2\mathrm e^{-117(v^2+1)}$. Taking the expectation over $\mathcal T_j$ and a union bound over the at most $\mathsf t$ requests to $\Eval$, some produced ciphertext is not good with probability at most $2\mathsf t\,\mathrm e^{-117(v^2+1)}$ for a good closed key. Finally, on a good closed key, $\Dec$ returns $\mu$ on every ciphertext that is good for $\mu$ (paragraph on good ciphertexts).
\end{proof}

Only the failure probability accumulates over hops, linearly in the number of calls to $\Eval$. The phase error does not: every lane starts from fresh phase samples of the pairs in the evaluation key, and an operand lane enters it only through its read, a function of the bits of $\mathfrak a$ that the gate polynomial approximates.

\subsection{The key-cycle assumption}\label{sec:g-cycle-security}

In the IND-CPA game of the closed scheme the adversary sees the public key, the $J$ action pairs, which encrypt under $\mathfrak a$ the monomials of degree at most $g$ in the bits of $\mathfrak a$, and a fresh encryption of the challenge bit under $\mathfrak a$. The secret hides data about itself, so the hybrids of \Cref{sec:g-security} cannot start. The key-cycle assumption says that this view hides the challenge bit. We state it with exact draws and exact actions, as a game for the parameters of \Cref{def:g-params}, against the adversaries of Part~II (\Cref{sec:prelims-conv}); \Cref{lem:g-cycle-game} shows that the failures of the draws and of the tape change the advantage by a negligible amount only.

\begin{assumption}[Key cycle of one action secret]\label{asm:g-cycle}\leanref{asm:g-cycle}
The assumption has as parameter an effective group action of prime order (\Cref{def:g-action}), and it uses the parameters $\mathsf b$, $g$, $\mathcal I$ and $J$ of \Cref{def:g-params}, which are functions of $\lambda$. For $\mu\in\{0,1\}$ and every $\lambda$ at which $\Setup(1^{\mathsf b})$ outputs a valid description with positive probability, the game $\GCYC_\mu(\lambda)$ is as follows; every draw other than that of $\mathsf{pp}$ is uniform, and all draws are independent.
\begin{enumerate}
\item Draw $\mathsf{pp}$ from the law of the output of $\Setup(1^{\mathsf b})$ conditioned on $\mathsf{pp}\ne\bot$; it fixes $\mathbb G$ and $\mathcal X$.
\item Draw $x\in\mathcal X$ and $\mathfrak a\in\mathbb G$, and set $y=\mathfrak a\star x$.
\item For each $I\in\mathcal I$, draw $\mathfrak b_I\in\mathbb G$ and set $(x_I,x'_I)=(\mathfrak b_I\star x,(\mathfrak b_I+\mathfrak a[I])\star y)$, where $\mathfrak a[I]=\prod_{i\in I}\mathfrak a[i]$ is a monomial in the bits of the integer $0\le\mathfrak a<|\mathbb G|$, $\mathfrak a[\emptyset]=1$, read as $0$ or $1$ in $\mathbb G$.
\item Draw $\mathfrak b^*\in\mathbb G$ and set $c^*=(\mathfrak b^*\star x,(\mathfrak b^*+\mu)\star y)$.
\end{enumerate}
The output of the game is $(\mathsf{pp},x,y,(x_I,x'_I)_{I\in\mathcal I},c^*)$, where every point of $\mathcal X$ is written as its encoding and the pairs are listed in the order of $\mathcal I$, first by size and then lexicographically. The \emph{advantage} of a quantum circuit $\mathcal A$ at $\lambda$, run on its advice, is
\[
\Adv_{\GCYC}(\mathcal A)=\big|\Pr[\mathcal A(\GCYC_1(\lambda))=1]-\Pr[\mathcal A(\GCYC_0(\lambda))=1]\big|
\]
at every $\lambda$ at which the game is defined, and $0$ at the others. The \emph{key-cycle assumption} for the action states that, for every adversary $(\mathcal A_\lambda,\varrho_\lambda)_\lambda$ of polynomial size, a non-uniform family of quantum circuits with quantum advice (\Cref{sec:prelims-conv}), the advantage $\Adv_{\GCYC}(\mathcal A_\lambda)$ is negligible in $\lambda$.
\end{assumption}

Steps~1, 2 and~4 give the public key, without its tape, and a fresh encryption of $\mu$; step~3 gives the action pairs, which encrypt under $\mathfrak a$ the monomials of degree at most $g$ in its own bits. So the assumption is a circular variant of group-action Diffie--Hellman: the encryption $(\mathfrak b\star x,(\mathfrak b+\mu)\star y)$ under $\mathfrak a$, which group-action Diffie--Hellman makes secure (\Cref{prop:g-acyclic-part}), is asked to stay secure when the evaluation key also encrypts the functions $\mathfrak a\mapsto\mathfrak a[I]$ of the key, for $|I|\le g$. It is a self-loop: one secret encrypts the monomials of its own bits. As in Part~I (\Cref{rem:acyclic-part}), the view without the monomial encryptions is secure under the assumption of the levelled scheme (\Cref{prop:g-acyclic-part}); unlike the key cycle of Part~I, which joins the modulus and the masks, this one has a single secret. The output has $J+1$ pairs, with the challenge, and two further points, with $J\le2^v\le2(\lambda+2)$ for all sufficiently large $\lambda$ (\Cref{lem:g-params}(c)); the assumption asks for polynomial hardness only, against quantum circuits with quantum advice. We know of no study of it. \Cref{sec:g-assumption} discusses the group action.

\begin{lemma}[The key-cycle game and the IND-CPA experiment]\label{lem:g-cycle-game}\leanref{lem:g-cycle-game}
Let $\Pi$ be the randomized map that draws a uniform tape $\mathfrak r$ of the length that $\mathsf{pp}$ fixes for $\Coh$ and writes an output of the game of \Cref{asm:g-cycle} as
\[
\Pi\colon\big(\mathsf{pp},x,y,(x_I,x'_I)_{I\in\mathcal I},c^*\big)\longmapsto\big((\mathsf{pp},\mathfrak r,x,y),\ (\mathsf{pp},x,y,(x_I,x'_I)_{I\in\mathcal I}),\ (0,c^*)\big),
\]
in the format of $(\pk,\evk,\Enc(\pk,\mu))$ in \Cref{cons:g-closed}, and let $\varepsilon_{\mathrm{cyc}}=(J+4)\,2^{-\mathsf b^2}$. Let $\lambda$ be large enough for the conditions of \Cref{lem:g-params}(c), and let $\mathcal A$ be an adversary of any size; write $\Adv(\mathcal A)$ for its advantage in the IND-CPA experiment of \Cref{cons:g-closed} with the evaluation key public (\Cref{def:fhe}(iv)). There is a number $\mathfrak A$ with
\[
\Adv(\mathcal A)=(1-\mathsf f)\,\mathfrak A\qquad\text{and}\qquad\big|\mathfrak A-\Adv_{\GCYC}(\mathcal A\circ\Pi)\big|\le2\varepsilon_{\mathrm{cyc}}.
\]
In particular, \Cref{cons:g-closed} is IND-CPA secure with the evaluation key public, against non-uniform quantum circuits of polynomial size with quantum advice, if and only if the action satisfies \Cref{asm:g-cycle}.
\end{lemma}

\begin{proof}
Fix $\mu$. In the IND-CPA experiment the adversary receives $(\pk,\evk,\Enc(\pk,\mu))$, computed by $\KeyGen$ and $\Enc$. If $\Setup$ outputs $\bot$, an event of probability $\mathsf f$, this view is $(\bot,\bot,\bot)$ for both values of $\mu$, so the event contributes equally to both acceptance probabilities, and
\[
\Adv(\mathcal A)=(1-\mathsf f)\,\mathfrak A,\qquad\mathfrak A=\big|\Pr[\mathcal A(\mathsf W_1)=1]-\Pr[\mathcal A(\mathsf W_0)=1]\big|,
\]
where $\mathsf W_\mu$ is the view conditional on a valid description, which has positive probability as $\mathsf f\le2^{-\sqrt{\mathsf b}}<1$. Conditional on it, $\mathsf{pp}$ has the law of step~1 of the game. We compare $\mathsf W_\mu$ with $\Pi(\GCYC_\mu(\lambda))$, and draw the game with the same draws as $\KeyGen$ and $\Enc$, which does not change its law: $x=\mathfrak g\star\tilde x$ with $\mathfrak g$ uniform in $\mathbb G$ is uniform in $\mathcal X$, as the action is free and transitive. Let $\Pi$ draw the tape that $\KeyGen$ draws. Couple each draw with an exact uniform draw that equals it unless the draw fails. With a good tape, every action of $\KeyGen$ and $\Enc$ is exact, and all other values are the same functions of the draws in both; so $\mathsf W_\mu=\Pi(\GCYC_\mu(\lambda))$ unless the tape is bad or one of the $J+3$ draws fails ($\mathfrak g$, $\mathfrak a$, the $J$ actors of the pairs and the actor of $\Enc$). By \Cref{def:g-action}(e) and the bound on a draw, this has probability at most $\varepsilon_{\mathrm{cyc}}$. So $\mathsf W_\mu$ and $\Pi(\GCYC_\mu(\lambda))$ are within statistical distance $\varepsilon_{\mathrm{cyc}}$ for each $\mu$, and $|\mathfrak A-\Adv_{\GCYC}(\mathcal A\circ\Pi)|\le2\varepsilon_{\mathrm{cyc}}$.

For the last sentence, note that $\varepsilon_{\mathrm{cyc}}$ is negligible by \Cref{lem:g-params}(b), as $J+4<2(\lambda+4)$, and that $\mathsf f\le2^{-\sqrt{\mathsf b}}\le1/2$ for all sufficiently large $\lambda$. An adversary $\mathcal A$ in the IND-CPA experiment gives the adversary $\mathcal A\circ\Pi$ in the game, and $\Adv(\mathcal A)\le\Adv_{\GCYC}(\mathcal A\circ\Pi)+2\varepsilon_{\mathrm{cyc}}$. An adversary $\mathcal B$ in the game gives the adversary $\mathcal B\circ\Pi'$ in the IND-CPA experiment, where $\Pi'$ removes the tape, the tag and the second copies of $\mathsf{pp}$, $x$ and $y$, so that $\Pi'\circ\Pi$ is the identity, and maps the view $(\bot,\bot,\bot)$ to a fixed string; the argument above, with $\mathcal B\circ\Pi'$ in place of $\mathcal A$, gives $\Adv_{\GCYC}(\mathcal B)\le\Adv(\mathcal B\circ\Pi')/(1-\mathsf f)+2\varepsilon_{\mathrm{cyc}}\le2\Adv(\mathcal B\circ\Pi')+2\varepsilon_{\mathrm{cyc}}$. The maps $\Pi$ and $\Pi'$ are classical circuits of size polynomial in $\lambda$, as $J\le2(\lambda+2)$, and $\Pi$ draws its tape from fair coins, which a quantum circuit makes by measuring qubits prepared by a Hadamard gate. A quantum circuit applies one of them to its classical input and then runs the given adversary once, on that adversary's advice state, which it holds as its own advice. So the two advantages are negligible for the same adversaries of polynomial size.
\end{proof}

\Cref{thm:g-fhe} uses the key-cycle assumption alone. The next proposition shows that group-action Diffie--Hellman gives the part of the view without the pairs; what the key-cycle assumption adds is the pairs, the encryptions of the monomials of the bits of $\mathfrak a$ under $\mathfrak a$.

\begin{proposition}[The acyclic part]\label{prop:g-acyclic-part}\leanref{prop:g-acyclic-part}
Remove the pairs from the output of the game of \Cref{asm:g-cycle}, keeping $(\mathsf{pp},x,y,c^*)$. If the action satisfies \Cref{asm:g-ddh} with some exponent $\epsA>0$, then no adversary of polynomial size (a non-uniform quantum circuit with quantum advice) distinguishes this view for $\mu=0$ from this view for $\mu=1$ with non-negligible advantage: the view is one Diffie--Hellman challenge.
\end{proposition}

\begin{proof}
Fix an adversary $(\mathcal A_\lambda,\varrho_\lambda)_\lambda$ of polynomial size, and $\mu\in\{0,1\}$. Let $\mathcal B_\mu$ be the following quantum circuit. It holds the advice state $\varrho_\lambda$ as its own advice, and it receives a tuple $(\mathsf{pp},x,y,x',y')$ of the game of \Cref{asm:g-ddh} at $\mathsf b$: $\mathsf{pp}$ from $\Setup(1^{\mathsf b})$ conditioned on $\mathsf{pp}\ne\bot$, $x$ uniform in $\mathcal X$, $y=\mathfrak a\star x$, $x'=\mathfrak b\star x$, and $y'=(\mathfrak a+\mathfrak b)\star x$ or $y'=\mathfrak u\star x$, with $\mathfrak a,\mathfrak b,\mathfrak u$ uniform in $\mathbb G$. It computes $y''=\mu\star y'$, with $\mathsf{Act}$ if $\mu=1$ (and $y''=y'$ if $\mu=0$), as a circuit of size polynomial in $\mathsf b$ whose coins are qubits prepared by a Hadamard gate and measured; it then runs $\mathcal A_\lambda$ once, on $\varrho_\lambda$ and the classical input $(\mathsf{pp},x,y,(x',y''))$, and outputs its output.

With an exact action: if $y'=(\mathfrak a+\mathfrak b)\star x$, then $(x',y'')=(\mathfrak b\star x,(\mathfrak b+\mu)\star y)$, with $x$, $\mathfrak a$ and $\mathfrak b$ uniform and independent, so the input of $\mathcal A_\lambda$ is the view of the proposition for $\mu$, with $\mathfrak b^*=\mathfrak b$. If $y'=\mathfrak u\star x$, then $y''=(\mathfrak u+\mu)\star x$ is uniform in $\mathcal X$ and independent of everything else, so this input $\mathsf R$ has the same law for $\mu=0$ and $\mu=1$. For all sufficiently large $\lambda$, the one call of $\mathsf{Act}$ errs with probability at most $2^{-\mathsf b^2}$ (\Cref{def:g-action}(d), \Cref{lem:g-params}(c)). So, with $\mathsf W_\mu$ the view of the proposition and $\Adv_{\mathrm{DDH}}$ the advantage in the game of \Cref{asm:g-ddh},
\begin{align*}
&\big|\Pr[\mathcal A_\lambda(\mathsf W_1)=1]-\Pr[\mathcal A_\lambda(\mathsf W_0)=1]\big|\\
&\qquad\le\sum_{\mu\in\{0,1\}}\big|\Pr[\mathcal A_\lambda(\mathsf W_\mu)=1]-\Pr[\mathcal A_\lambda(\mathsf R)=1]\big|\tag*{(triangle inequality)}\\
&\qquad\le\sum_{\mu\in\{0,1\}}\big(\Adv_{\mathrm{DDH}}(\mathcal B_\mu)+2\cdot2^{-\mathsf b^2}\big).\tag*{(\Cref{asm:g-ddh} game through $\mathcal B_\mu$; one call of $\mathsf{Act}$)}
\end{align*}
The size of $\mathcal B_\mu$ is that of $\mathcal A_\lambda$, which counts its advice, plus that of one run of $\mathsf{Act}$, so at most a polynomial $\pi(\lambda)$ (\Cref{def:g-action}(d), \Cref{lem:g-params}(a)). By \Cref{lem:g-params}(b), for all sufficiently large $\lambda$, $\mathsf b$ is beyond the threshold of \Cref{asm:g-ddh}, $\pi(\lambda)\le2^{\mathsf b^{\epsA}}$, and \Cref{asm:g-ddh} bounds each $\Adv_{\mathrm{DDH}}(\mathcal B_\mu)$ by $2^{-\mathsf b^{\epsA}}$. The advantage of $\mathcal A_\lambda$ is therefore at most $2\cdot2^{-\mathsf b^{\epsA}}+4\cdot2^{-\mathsf b^2}$, which is negligible by \Cref{lem:g-params}(b).
\end{proof}

The same holds when the pair of the empty monomial is kept: it has the law of a fresh encryption of $1$, which $\mathcal B_\mu$ forms as $(\mathfrak b'\star x,(\mathfrak b'+1)\star y)$ with a fresh uniform $\mathfrak b'$. The pairs of the sets $\{i\}$ encrypt the bits of $\mathfrak a$ under $\mathfrak a$, and this reduction cannot form them, as it does not know those bits. We do not know whether this degree-one part, the pairs of the empty set and of the singletons, follows from group-action Diffie--Hellman; the key-dependent-message results we know of concern other schemes, such as the symmetric scheme of \cite[Section~5.1]{admp20}, whose key is a bit vector and which is secure for the projections of its key under the linear hidden-shift assumption \cite[Lemma~5.6]{admp20}.

\subsection{The fully homomorphic scheme}\label{sec:g-cycle-main}

We prove \Cref{thm:g-fhe}, stated in \Cref{sec:intro-qe}.

By \Cref{prop:g-instance}, the action of \Cref{app:g-instance} is an effective group action of prime order, so \Cref{thm:g-fhe} holds for it if it satisfies \Cref{asm:g-cycle}. As for \Cref{thm:g-levelled}, the statement is asymptotic: \Cref{rem:g-galactic} says from which security parameter on the explicit conditions of the proof hold.

\begin{proof}[Proof of \Cref{thm:g-fhe}]
We claim that \Cref{cons:g-closed} has the stated properties. Claims (i) and (ii) are asymptotic, so for them we may take $\lambda$ large enough for the conditions of \Cref{lem:g-params}(c), so that $\mathsf f\le2^{-\sqrt{\mathsf b}}$. Then $\varepsilon_{\mathrm{key}}\le2^{-\sqrt{\mathsf b}}+2^{-\mathsf b^2}$ is negligible, by \Cref{lem:g-params}(b).

\emph{Syntax.} $\KeyGen$ takes only $1^\lambda$ and runs the sampler, $\Enc$ encrypts one bit using only $\pk$, and $\Eval$ accepts every circuit with any number of inputs (\Cref{def:fhe}). Keys and ciphertexts are classical strings; $\KeyGen$, $\Enc$ and $\Dec$ are classical, and $\Eval$ is a quantum algorithm with classical input and output, for the reasons given after \Cref{cons:g-levelled}: a classical algorithm computes from its input one quantum circuit over the fixed gate set that carries out all its steps, each run of \textbf{Phase} unrolled to its cap.

\emph{Correctness and multi-hop correctness.} For a circuit applied to fresh encryptions, \Cref{lem:g-multihop} with $\mathsf t=1$ bounds the probability of a wrong output by $\varepsilon_{\mathrm{key}}+2\mathrm e^{-117(v^2+1)}$, for every circuit. For every strategy with at most a polynomial number $\mathsf t(\lambda)$ of requests to $\Eval$, any finite number of requests to $\Enc$, and access to $\sk$ and to all measurement outcomes, it gives $\varepsilon_{\mathrm{key}}+2\mathsf t(\lambda)\mathrm e^{-117(v^2+1)}$. Both are negligible, as $\mathrm e^{-117v^2}\le2^{-v^2}\le2^{-\log^2\lambda}$; the second is multi-hop correctness (\Cref{def:qfhe}).

\emph{Compactness and efficiency} are \Cref{lem:g-closed-efficiency}, which holds at every $\lambda$.

\emph{Security.} Let $\mathcal A$ be an adversary of polynomial size, a non-uniform quantum circuit with quantum advice. By \Cref{lem:g-cycle-game}, its advantage in the IND-CPA experiment is at most $\Adv_{\GCYC}(\mathcal A_\lambda\circ\Pi)+2\varepsilon_{\mathrm{cyc}}$. The adversary $\mathcal A\circ\Pi$ has polynomial size, and it holds the advice state of $\mathcal A_\lambda$ as its own and runs $\mathcal A_\lambda$ once on it, on a classical input; so under \Cref{asm:g-cycle} its advantage is negligible, and so is $\varepsilon_{\mathrm{cyc}}$.
\end{proof}

\providecommand{\Cl}{\operatorname{Cl}}
\section{The group-action assumption}\label{sec:g-assumption}

This section discusses \Cref{asm:g-ddh}: what it asks (\Cref{sec:g-assumption-asks}), the instance of \Cref{app:g-instance} and what is known about it (\Cref{sec:g-assumption-inst}), and the published attacks on Diffie--Hellman for class-group actions that we know of (\Cref{sec:g-assumption-attacks}). No theorem uses this section. Its comparisons with attacks are heuristic, and for each number we say whether it is a published upper bound (a theorem about an algorithm, under the heuristics it states, if any), a published estimate, or our evaluation, at the sizes of the instance, of a published bound or algorithm; none is our extrapolation.

\subsection{What the assumption asks}\label{sec:g-assumption-asks}

\Cref{asm:g-ddh} fixes an exponent $\epsA>0$ and asks that, for all sufficiently large bit lengths $\mathsf b$, no quantum circuit of size at most $2^{\mathsf b^{\epsA}}$, with any quantum advice counted in its size, tells a Diffie--Hellman tuple $(x,\mathfrak a\star x,\mathfrak b\star x,(\mathfrak a+\mathfrak b)\star x)$ from $(x,\mathfrak a\star x,\mathfrak b\star x,\mathfrak u\star x)$ with advantage above $2^{-\mathsf b^{\epsA}}$. The origin $x$ is uniform in $\mathcal X$, there is one instance and no oracle, and the probability is over the description drawn by $\mathsf{Setup}$, conditioned on success. Up to a statistical distance of at most $2/|\mathbb G|$ this is the case of two samples of the weak pseudorandomness of Alamati, De Feo, Montgomery and Patranabis \cite[Definition~3.7]{admp20}.

Part~II uses the assumption at the bit length $\mathsf b$ of \Cref{def:g-params}, which grows faster than every power of $\log\lambda$ and is $\lambda^{o(1)}$. So, for every fixed $\epsA>0$, the bound $2^{\mathsf b^{\epsA}}$ exceeds every polynomial in $\lambda$ for all sufficiently large $\lambda$ (\Cref{lem:g-params}): the assumption covers every adversary of polynomial size and every reduction of \Cref{sec:g-levelled}, and bounds their advantages below every inverse polynomial. \Cref{thm:g-levelled} needs the assumption for one fixed $\epsA>0$, however small, and its scheme does not depend on $\epsA$.

The assumption cannot hold for every exponent. For an action that has a coherent action of cost polynomial in $\mathsf b$ (\Cref{def:g-action}(e)), Kuperberg's algorithm (below) recovers $\mathfrak a$ from $(x,\mathfrak a\star x)$ in time $2^{O(\sqrt{\mathsf b})}$, a published upper bound whose constant is not specified; so \Cref{asm:g-ddh} fails for every $\epsA>1/2$. The theorems ask for less: an exponent $\epsA$ as small as we like.

\subsection{The instance and its standing}\label{sec:g-assumption-inst}

\Cref{prop:g-instance} shows that the action of \Cref{app:g-instance} is an effective group action of prime order. Its set $\mathcal X$ consists of $|\mathbb G|$ supersingular elliptic curves over $\F_{\mathfrak p^2}$, each with an endomorphism that orients it by the order $\mathcal O=\Z+\mathfrak f\Z[(1+\sqrt{-7})/2]$ of prime conductor $\mathfrak f$; the conductor has $\mathsf b^2$ bits and the characteristic $\mathfrak p$ has $\mathsf b^4$ bits. The group is a subgroup of prime order $|\mathbb G|$ of the class group $\Cl(\mathcal O)$, and it acts through the class-group action on oriented curves (\Cref{lem:gi-classgroup}). Actions of class groups of orders of a large prime conductor in an imaginary quadratic field of class number one are those of SCALLOP \cite{scallop23}, as described in \cite[Section~3.2]{klapoti25}. KLaPoTi computes such actions in heuristic polynomial time with the algorithm Clapoti of Page and Robert \cite{pr24}, for orders of discriminant $-\mathfrak f^2d_0$ with $d_0$ a prime congruent to $3$ modulo $4$ and $h(-d_0)=1$ \cite[Section~5]{klapoti25}, and the order of its acting group can be chosen, within constraints, during parameter generation \cite[abstract and Section~6.1]{klapoti25}. Our instance belongs to this family, with $d_0=7$. It differs in two ways: the group acting is a subgroup of prime order of the class group, not the whole class group; and the action is computed without heuristics, in dimension~$32$, at a cost that is polynomial only in a formal sense (\Cref{lem:gi-cost}).

\paragraph{The class number is even.} By \Cref{lem:gi-classgroup}(a), $\Cl(\mathcal O)$ contains a copy of $\F_{\mathfrak f}^*$, so its order is a multiple of $\mathfrak f-1$ and is even. So decisional Diffie--Hellman on the whole class group falls to the character attacks of \Cref{sec:g-assumption-attacks}. The acting group $\mathbb G$, of odd prime order, lies in the kernel of every homomorphism from $\Cl(\mathcal O)$ to $\{\pm1\}$: on $\mathbb G$, the values of such a homomorphism have order dividing both $2$ and $|\mathbb G|$, so they are $1$. The game of \Cref{asm:g-ddh} uses only points of the orbit $\mathcal X$ of $\mathbb G$, so every character of order two takes the value $1$ on the class relating any two points the adversary sees.

\paragraph{No membership test.} We know of no efficient algorithm that decides whether a given string encodes a point of $\mathcal X$. The canonical encoding does not give one: a string can be the encoding of an oriented curve that lies outside the orbit of $\mathbb G$ in the larger set on which $\Cl(\mathcal O)$ acts. (Membership in the group $\mathbb G\subset\F_{\mathfrak f}^*$ is easy, by raising to the power $|\mathbb G|$, but the elements of $\mathcal X$ are curves, not group elements.) \Cref{def:g-action} asks for no such test, and the schemes and the assumption only use points that the schemes produce. The effective group actions of Alamati, De Feo, Montgomery and Patranabis include a membership test \cite[Definition~3.4]{admp20}; our interface is weaker in this respect, and constructions from the literature that rely on the test do not apply to it without one.

\paragraph{Standing of the instance.} The instance is less standard than CSIDH \cite{clmpr18}, the most studied isogeny-based group action, and we know of no published study of Diffie--Hellman on a subgroup of prime order of the class group of such an order, at these sizes. Galbraith, Gilchrist and Robert note that the original parameters of SCALLOP, whose fundamental discriminant has constant size, as here, do not fall to their classical attack on SCALLOP-type orders, which needs a large smooth factor of the fundamental discriminant \cite[Section~6 and Example~6.1]{ggr25}.

\paragraph{Other features of the instance.} We record two features of the instance. Every curve of $\mathcal X$ has an endomorphism of degree $2\mathfrak f^2<2(2\mathfrak p)^{2/\mathsf b^2}$, far smaller than $\mathfrak p$, and is joined to the curve of $j$-invariant $-3375$ by an isogeny of degree $\mathfrak f$. Love and Boneh compute, under GRH and a heuristic assumption of theirs, the endomorphism rings of supersingular curves with a non-scalar endomorphism of degree at most $M$, and isogenies between two such curves, in time polynomial in $M$ and $\log\mathfrak p$, a published upper bound \cite[Section~7]{lb20}; here $M=2\mathfrak f^2$, with $\mathfrak f$ of $\mathsf b^2$ bits, and the first step of their Algorithm~1 reaches the class polynomial of $\mathcal O$, of degree $\mathfrak f-1$, so the time is $2^{\Theta(\mathsf b^2)}$ (our evaluation), far above that of the generic attacks on $\mathbb G$ of \Cref{sec:g-assumption-attacks}. And the sampler makes $|\mathbb G|$ divide the order of $\mathfrak p$ modulo $\mathfrak f$ (\Cref{lem:gi-congruences}(b)); as the Frobenius of $\F_{\mathfrak p^2}$ acts on the $\mathfrak f$-torsion as $-\mathfrak p$, the points of order $\mathfrak f$ are then defined only over extensions of $\F_{\mathfrak p^2}$ of degree divisible by $|\mathbb G|$. Against the computation of characters, SCALLOP proposes acting by squares or, as another way, that all prime factors $m$ of the discriminant be large and that the points of order $m$ lie in a large extension \cite[Section~4, p.~15]{scallop23}; the instance acts by a group of odd order, which lies in the squares, and the second feature gives the latter for the prime $\mathfrak f$. No proof in this paper uses the second feature.

\subsection{Published attacks}\label{sec:g-assumption-attacks}

\paragraph{Generic hidden-shift algorithms.} The coherent action of an effective group action (\Cref{def:g-action}(e)) gives quantum access to the map $\mathfrak c\mapsto\mathfrak c\star x$, and recovering $\mathfrak a$ from $x$ and $\mathfrak a\star x$ is then an abelian hidden-shift problem, whose solution breaks \Cref{asm:g-ddh}. Kuperberg's algorithm solves it in time $2^{O(\sqrt{\log|\mathbb G|})}$ \cite[Theorems~1.1 and~7.1]{kuperberg05}, Regev's variant in polynomial space and time $2^{O(\sqrt{\log|\mathbb G|\log\log|\mathbb G|})}$ \cite[p.~2]{regev04}; Kuperberg gave a second algorithm \cite[Proposition~4.5]{kuperberg13}, and Peikert's collimation sieve applies to every cyclic group \cite[Section~3]{peikert20}. These running times are published upper bounds. Bonnetain et al.\ state $2^{\sqrt{2\log|\mathbb G|}}$ as the best known cost, when classical and quantum time count alike \cite[Section~5.1]{bonnetain26}, a published estimate. With $\log|\mathbb G|<\mathsf b$, the fastest of them run in time $2^{O(\sqrt{\mathsf b})}$ times the cost of the coherent action, while for $\epsA<1/2$ the assumption concerns circuits of size $2^{\mathsf b^{\epsA}}=2^{o(\sqrt{\mathsf b})}$. Classically, the meet-in-the-middle attack takes time $O(\sqrt{|\mathbb G|})$ \cite[p.~10]{admp20}, a published upper bound.

\paragraph{Characters.} Castryck, Sotáková and Vercauteren show that any non-trivial character of the class group that can be computed from the curves distinguishes the Diffie--Hellman tuples \cite[Section~5.1]{csv22}. Genus theory gives such characters, the assigned characters, and for oriented curves Castryck, Houben, Vercauteren and Wesolowski compute the same characters through the Weil pairing \cite[Theorem~1]{chvw22}; with them, decisional Diffie--Hellman for an orientation whose class number is even ``should be considered broken'' \cite[p.~3]{chvw22}. These characters have order two, so they are trivial on $\mathbb G$ (\Cref{sec:g-assumption-inst}). The countermeasures both works propose are an acting group of odd order, or one inside the kernel of all characters that can be computed \cite[Section~4.1]{chvw22}, \cite[Section~5.3]{csv22}; the instance takes the first.

\paragraph{Self-pairings.} Castryck, Houben, Merz, Mula, van Buuren and Vercauteren recover the secret of a class-group action in time polynomial in the logarithm of the field size and in a smoothness bound $B$, a published upper bound \cite[Proposition~6.3]{selfpair23}, when the secret isogeny has a known $B$-powersmooth degree and the order satisfies further conditions; for decisional Diffie--Hellman their method gives nothing beyond the quadratic characters above \cite[Section~6.2]{selfpair23}. The schemes of Part~II publish no degree of any isogeny. Every secret and every actor is a uniform element of $\mathbb G$, given as an integer, and every point is given by its canonical encoding, which depends only on the oriented curve and not on the isogenies computed to reach it (\Cref{lem:gi-encoding,lem:gi-output}). (KLaPoTi notes that a non-canonical representation of the orientation could reveal information on the degree of the isogeny used \cite[Section~6.1]{klapoti25}.) For SCALLOP, whose discriminants are $\mathfrak f^2$ times a factor that is square-free away from $4$, Castryck et al.\ note that their method could use a point of order $\mathfrak f^2$ to recover an isogeny of degree at most $\mathfrak f^2$, but that seeing the $\mathfrak f$-torsion needs an extension of degree $O(\mathfrak f)$ \cite[Section~6.1, p.~26]{selfpair23}. On the instance, the only square factor of $-7\mathfrak f^2$ other than $1$ is $\mathfrak f^2$, and by the second feature of \Cref{sec:g-assumption-inst} its points of order $\mathfrak f$ lie only in extensions of degree divisible by $|\mathbb G|$.

\paragraph{Frobenius conjugation.} Raising the coefficients of an oriented curve to the power $\mathfrak p$, and conjugating its orientation, intertwines the action of an ideal class with that of the conjugate class, which is its inverse; KLaPoTi state this following Wesolowski \cite[Section~6.3]{klapoti25}. On the instance this map is computed from encodings, maps $\mathcal X$ to itself, and satisfies $(\mathfrak g\star x)^{\mathrm t}=(-\mathfrak g)\star x^{\mathrm t}$ for all $\mathfrak g$ and $x$, with $x^{\mathrm t}$ as in \Cref{rem:gi-twist}. Applied to the four points of a tuple, it maps the Diffie--Hellman distribution of \Cref{asm:g-ddh} to itself (the origin stays uniform, and the secrets are negated) and the uniform distribution to itself. So it turns the game into the same game and gives no advantage by itself.

\paragraph{A contested claim.} Simon claims a polynomial-time quantum algorithm for the dihedral coset problem \cite{simon26}. If it were correct, it would also solve LWE, as that paper states, and it would break \Cref{asm:g-ddh}: after the point measurement, a trial of the evaluator holds a dihedral coset state for the hidden shift (proof of \Cref{lem:g-label}). Gupte, Ragavan and Zhandry argue that the algorithm does not solve the problem \cite{grz26-eprint}, and prove that no algorithm of its form, which discards a super-logarithmic number of bits of each Fourier label, can \cite[Theorem~1.1 and Section~2.4]{grz26-barrier}. Simon has since revised the paper, among other things to answer them \cite{simon26}. At the time of writing the claim is contested. Its outcome bears on lattice-based cryptography as much as on \Cref{asm:g-ddh}.

\bibliographystyle{alpha}
\bibliography{refs}

@phdthesis{gentry09thesis,
  author = {Craig Gentry},
  title  = {A Fully Homomorphic Encryption Scheme},
  school = {Stanford University},
  year   = {2009},
  note   = {\url{https://crypto.stanford.edu/craig/craig-thesis.pdf}}
}

@inproceedings{bv11,
  author    = {Zvika Brakerski and Vinod Vaikuntanathan},
  title     = {Efficient Fully Homomorphic Encryption from (Standard) {LWE}},
  booktitle = {52nd Annual IEEE Symposium on Foundations of Computer Science (FOCS 2011)},
  year      = {2011},
  note      = {Full version: ECCC TR11-109 and Cryptology ePrint Archive, Paper 2011/344; numbering of the ECCC version}
}

@inproceedings{mm26,
  author    = {Giulio Malavolta and Zayd Maradni},
  title     = {Fully-Homomorphic Encryption from Subset Sum},
  booktitle = {Theory of Cryptography -- TCC 2026},
  series    = {Lecture Notes in Computer Science},
  volume    = {17194},
  publisher = {Springer},
  pages     = {529--554},
  year      = {2026},
  doi       = {10.1007/978-3-032-43630-6_17}
}

@inproceedings{chkv25,
  author    = {Henry Corrigan-Gibbs and Alexandra Henzinger and Yael Tauman Kalai and Vinod Vaikuntanathan},
  title     = {Somewhat Homomorphic Encryption from Linear Homomorphism and Sparse {LPN}},
  booktitle = {Advances in Cryptology -- EUROCRYPT 2025},
  series    = {Lecture Notes in Computer Science},
  volume    = {15602},
  publisher = {Springer},
  pages     = {3--33},
  year      = {2025},
  doi       = {10.1007/978-3-031-91124-8_1},
  note      = {Full version: Cryptology ePrint Archive, Paper 2024/1760; page numbers follow the ePrint version of 24 May 2025}
}

@misc{henzinger25talk,
  author       = {Alexandra Henzinger},
  title        = {Somewhat Homomorphic Encryption from Sparse {LPN} and Linear Homomorphism},
  howpublished = {Talk at the Simons Institute, workshop on obfuscation, 27 June 2025; joint work with H.~Corrigan-Gibbs, Y.~T.~Kalai and V.~Vaikuntanathan},
  year         = {2025}
}

@article{mic25,
  author  = {Daniele Micciancio},
  title   = {Fully Composable Homomorphic Encryption},
  journal = {IACR Communications in Cryptology},
  volume  = {2},
  number  = {1},
  year    = {2025},
  doi     = {10.62056/ak5wl86bm},
  note    = {Cryptology ePrint Archive, Paper 2024/1545; numbering of the ePrint version of 2 October 2024}
}

@misc{bl11,
  author       = {Andrej Bogdanov and Chin Ho Lee},
  title        = {Homomorphic Encryption from Codes},
  howpublished = {arXiv:1111.4301 and Cryptology ePrint Archive, Paper 2011/622},
  year         = {2011}
}

@inproceedings{mahdavi25,
  author    = {Mahdi Mahdavi and Ehsan Meamari and Emad {Heydari Beni} and Maryam Sheikhi},
  title     = {Leveled Homomorphic Encryption over Composite Groups},
  booktitle = {Progress in Cryptology -- AFRICACRYPT 2025},
  series    = {Lecture Notes in Computer Science},
  volume    = {15651},
  publisher = {Springer},
  pages     = {25--50},
  year      = {2025},
  doi       = {10.1007/978-3-031-97260-7_2},
  note      = {Full version: Cryptology ePrint Archive, Paper 2025/882}
}

@misc{llwz26,
  author       = {Zeyu Liu and Xianhui Lu and Ruida Wang and Xinxuan Zhang},
  title        = {Homomorphism in Expectation: Leveled Homomorphic Encryption with Range-Relative Correctness},
  howpublished = {Cryptology ePrint Archive, Paper 2026/2854},
  year         = {2026}
}

@inproceedings{cltv15,
  author    = {Ran Canetti and Huijia Lin and Stefano Tessaro and Vinod Vaikuntanathan},
  title     = {Obfuscation of Probabilistic Circuits and Applications},
  booktitle = {Theory of Cryptography -- TCC 2015},
  series    = {Lecture Notes in Computer Science},
  volume    = {9015},
  publisher = {Springer},
  pages     = {468--497},
  year      = {2015},
  note      = {Full version: Cryptology ePrint Archive, Paper 2014/882; numbering of this version}
}

@inproceedings{jls21,
  author    = {Aayush Jain and Huijia Lin and Amit Sahai},
  title     = {Indistinguishability Obfuscation from Well-Founded Assumptions},
  booktitle = {53rd Annual ACM Symposium on Theory of Computing (STOC 2021)},
  pages     = {60--73},
  year      = {2021},
  note      = {Full version: Cryptology ePrint Archive, Paper 2020/1003 (version of 12 November 2020); numbering of this version, whose Theorem~1.1 assumes SXDH; in the proceedings Theorem~1.1 assumes DLIN on symmetric bilinear groups}
}

@inproceedings{jls22,
  author    = {Aayush Jain and Huijia Lin and Amit Sahai},
  title     = {Indistinguishability Obfuscation from {LPN} over $\mathbb{F}_p$, {DLIN}, and {PRGs} in {NC}$^0$},
  booktitle = {Advances in Cryptology -- EUROCRYPT 2022},
  series    = {Lecture Notes in Computer Science},
  volume    = {13275},
  publisher = {Springer},
  pages     = {670--699},
  year      = {2022},
  note      = {Full version: Cryptology ePrint Archive, Paper 2021/1334; numbering of this version}
}

@inproceedings{rvv24,
  author    = {Seyoon Ragavan and Neekon Vafa and Vinod Vaikuntanathan},
  title     = {Indistinguishability Obfuscation from Bilinear Maps and {LPN} Variants},
  booktitle = {Theory of Cryptography -- TCC 2024},
  series    = {Lecture Notes in Computer Science},
  volume    = {15367},
  publisher = {Springer},
  pages     = {3--36},
  year      = {2024},
  note      = {Full version: Cryptology ePrint Archive, Paper 2024/856}
}

@inproceedings{bs23,
  author    = {Nir Bitansky and Tomer Solomon},
  title     = {Bootstrapping Homomorphic Encryption via Functional Encryption},
  booktitle = {14th Innovations in Theoretical Computer Science Conference (ITCS 2023)},
  series    = {LIPIcs},
  volume    = {251},
  pages     = {17:1--17:23},
  year      = {2023}
}

@inproceedings{gp21,
  author    = {Romain Gay and Rafael Pass},
  title     = {Indistinguishability Obfuscation from Circular Security},
  booktitle = {53rd Annual ACM Symposium on Theory of Computing (STOC 2021)},
  publisher = {ACM},
  pages     = {736--749},
  year      = {2021},
  doi       = {10.1145/3406325.3451070},
  note      = {Full version: Cryptology ePrint Archive, Paper 2020/1010; numbering of the ePrint version of 8 December 2020 (Definitions~2.9 and~3.3 there are Definitions~2.4 and~2.8 in the proceedings; Theorems~1.1 and~1.2 have the same numbers in both)}
}

@inproceedings{hjl21,
  author    = {Sam Hopkins and Aayush Jain and Huijia Lin},
  title     = {Counterexamples to New Circular Security Assumptions Underlying {iO}},
  booktitle = {Advances in Cryptology -- CRYPTO 2021},
  series    = {Lecture Notes in Computer Science},
  volume    = {12826},
  publisher = {Springer},
  pages     = {673--700},
  year      = {2021},
  note      = {Full version: Cryptology ePrint Archive, Paper 2021/889}
}

@inproceedings{bdgm19,
  author    = {Zvika Brakerski and Nico D{\"o}ttling and Sanjam Garg and Giulio Malavolta},
  title     = {Leveraging Linear Decryption: Rate-1 Fully-Homomorphic Encryption and Time-Lock Puzzles},
  booktitle = {Theory of Cryptography -- TCC 2019, Part II},
  series    = {Lecture Notes in Computer Science},
  volume    = {11892},
  publisher = {Springer},
  pages     = {407--437},
  year      = {2019},
  doi       = {10.1007/978-3-030-36033-7_16},
  note      = {Full version: Cryptology ePrint Archive, Paper 2019/720; numbering and pages of the proceedings (Definition~9 in the proceedings is Definition~2.9 in this version), except where the full version is named: then numbering of its version of 18 June 2019, whose Section~4.5 is not in the proceedings}
}

@inproceedings{bdgm20,
  author    = {Zvika Brakerski and Nico D{\"o}ttling and Sanjam Garg and Giulio Malavolta},
  title     = {Candidate {iO} from Homomorphic Encryption Schemes},
  booktitle = {Advances in Cryptology -- EUROCRYPT 2020, Part I},
  series    = {Lecture Notes in Computer Science},
  volume    = {12105},
  publisher = {Springer},
  pages     = {79--109},
  year      = {2020},
  doi       = {10.1007/978-3-030-45721-1_4},
  note      = {Full version: Cryptology ePrint Archive, Paper 2020/394; numbering of the proceedings (Definition~11 in the proceedings is Definition~3.9 in this version)}
}

@inproceedings{bdgm22,
  author    = {Zvika Brakerski and Nico D{\"o}ttling and Sanjam Garg and Giulio Malavolta},
  title     = {Factoring and Pairings Are Not Necessary for {IO}: Circular-Secure {LWE} Suffices},
  booktitle = {49th International Colloquium on Automata, Languages, and Programming (ICALP 2022)},
  series    = {LIPIcs},
  volume    = {229},
  pages     = {28:1--28:20},
  year      = {2022},
  doi       = {10.4230/LIPIcs.ICALP.2022.28},
  note      = {Full version: Cryptology ePrint Archive, Paper 2020/1024; numbering of the proceedings (Definition~7 in the proceedings is Definition~3 in this version)}
}

@inproceedings{gh11,
  author    = {Craig Gentry and Shai Halevi},
  title     = {Fully Homomorphic Encryption without Squashing Using Depth-3 Arithmetic Circuits},
  booktitle = {52nd Annual IEEE Symposium on Foundations of Computer Science (FOCS 2011)},
  publisher = {IEEE},
  pages     = {107--109},
  year      = {2011},
  doi       = {10.1109/FOCS.2011.94},
  note      = {Extended abstract. Full version: Cryptology ePrint Archive, Paper 2011/279; numbering and pages of the full version of 14 September 2011}
}

@inproceedings{dm15,
  author    = {L{\'e}o Ducas and Daniele Micciancio},
  title     = {{FHEW}: Bootstrapping Homomorphic Encryption in Less Than a Second},
  booktitle = {Advances in Cryptology -- EUROCRYPT 2015, Part I},
  series    = {Lecture Notes in Computer Science},
  volume    = {9056},
  publisher = {Springer},
  pages     = {617--640},
  year      = {2015},
  doi       = {10.1007/978-3-662-46800-5_24},
  note      = {Full version: Cryptology ePrint Archive, Paper 2014/816; numbering and pages of the proceedings}
}

@inproceedings{bgi16,
  author    = {Elette Boyle and Niv Gilboa and Yuval Ishai},
  title     = {Breaking the Circuit Size Barrier for Secure Computation Under {DDH}},
  booktitle = {Advances in Cryptology -- CRYPTO 2016},
  series    = {Lecture Notes in Computer Science},
  volume    = {9814},
  publisher = {Springer},
  pages     = {509--539},
  year      = {2016},
  note      = {Full version: Cryptology ePrint Archive, Paper 2016/585}
}

@inproceedings{fgjs17,
  author    = {Nelly Fazio and Rosario Gennaro and Tahereh Jafarikhah and {Skeith III}, William E.},
  title     = {Homomorphic Secret Sharing from {Paillier} Encryption},
  booktitle = {Provable Security -- ProvSec 2017},
  series    = {Lecture Notes in Computer Science},
  volume    = {10592},
  publisher = {Springer},
  pages     = {381--399},
  year      = {2017},
  doi       = {10.1007/978-3-319-68637-0_23}
}

@inproceedings{osy21,
  author    = {Claudio Orlandi and Peter Scholl and Sophia Yakoubov},
  title     = {The Rise of {Paillier}: Homomorphic Secret Sharing and Public-Key Silent {OT}},
  booktitle = {Advances in Cryptology -- EUROCRYPT 2021},
  series    = {Lecture Notes in Computer Science},
  volume    = {12696},
  publisher = {Springer},
  pages     = {678--708},
  year      = {2021},
  note      = {Full version: Cryptology ePrint Archive, Paper 2021/262; numbering of the proceedings (the KDM statement is Theorem~4.3 in the proceedings and Theorem~4.4 in this version)}
}

@inproceedings{rs21,
  author    = {Lawrence Roy and Jaspal Singh},
  title     = {Large Message Homomorphic Secret Sharing from {DCR} and Applications},
  booktitle = {Advances in Cryptology -- CRYPTO 2021},
  series    = {Lecture Notes in Computer Science},
  volume    = {12827},
  publisher = {Springer},
  pages     = {687--717},
  year      = {2021},
  note      = {Full version: Cryptology ePrint Archive, Paper 2021/274}
}

@inproceedings{cky25,
  author    = {Geoffroy Couteau and Naman Kumar and Xiaxi Ye},
  title     = {Multiparty Homomorphic Secret Sharing and More from {LPN} and {MQ}},
  booktitle = {Theory of Cryptography -- TCC 2025},
  series    = {Lecture Notes in Computer Science},
  volume    = {16269},
  publisher = {Springer},
  pages     = {498--530},
  year      = {2025},
  note      = {Full version: Cryptology ePrint Archive, Paper 2025/966}
}

@inproceedings{dijl23,
  author    = {Quang Dao and Yuval Ishai and Aayush Jain and Huijia Lin},
  title     = {Multi-party Homomorphic Secret Sharing and Sublinear {MPC} from Sparse {LPN}},
  booktitle = {Advances in Cryptology -- CRYPTO 2023},
  series    = {Lecture Notes in Computer Science},
  volume    = {14082},
  publisher = {Springer},
  pages     = {315--348},
  year      = {2023},
  note      = {Full version: Cryptology ePrint Archive, Paper 2023/1593; lemma numbers of this version}
}

@inproceedings{bcgiks19,
  author    = {Elette Boyle and Geoffroy Couteau and Niv Gilboa and Yuval Ishai and Lisa Kohl and Peter Scholl},
  title     = {Efficient Pseudorandom Correlation Generators: Silent {OT} Extension and More},
  booktitle = {Advances in Cryptology -- CRYPTO 2019},
  series    = {Lecture Notes in Computer Science},
  volume    = {11694},
  publisher = {Springer},
  pages     = {489--518},
  year      = {2019},
  note      = {Full version: Cryptology ePrint Archive, Paper 2019/448}
}

@inproceedings{bcm23,
  author    = {Elette Boyle and Geoffroy Couteau and Pierre Meyer},
  title     = {Sublinear-Communication Secure Multiparty Computation Does Not Require {FHE}},
  booktitle = {Advances in Cryptology -- EUROCRYPT 2023},
  series    = {Lecture Notes in Computer Science},
  volume    = {14005},
  publisher = {Springer},
  pages     = {159--189},
  year      = {2023},
  note      = {Full version: Cryptology ePrint Archive, Paper 2023/1802}
}

@inproceedings{scooby22,
  author    = {Ilaria Chillotti and Emmanuela Orsini and Peter Scholl and Nigel Paul Smart and Barry {Van Leeuwen}},
  title     = {Scooby: Improved Multi-Party Homomorphic Secret Sharing Based on {FHE}},
  booktitle = {Security and Cryptography for Networks -- SCN 2022},
  series    = {Lecture Notes in Computer Science},
  volume    = {13409},
  publisher = {Springer},
  pages     = {540--563},
  year      = {2022},
  note      = {Cryptology ePrint Archive, Paper 2022/862}
}

@inproceedings{ck24,
  author    = {Geoffroy Couteau and Naman Kumar},
  title     = {10-Party Sublinear Secure Computation from Standard Assumptions},
  booktitle = {Advances in Cryptology -- CRYPTO 2024},
  series    = {Lecture Notes in Computer Science},
  volume    = {14928},
  publisher = {Springer},
  pages     = {39--73},
  year      = {2024},
  note      = {Full version: Cryptology ePrint Archive, Paper 2025/269; numbering of this version}
}

@inproceedings{ip07,
  author    = {Yuval Ishai and Anat Paskin},
  title     = {Evaluating Branching Programs on Encrypted Data},
  booktitle = {Theory of Cryptography -- TCC 2007},
  series    = {Lecture Notes in Computer Science},
  volume    = {4392},
  publisher = {Springer},
  pages     = {575--594},
  year      = {2007}
}

@inproceedings{paillier99,
  author    = {Pascal Paillier},
  title     = {Public-Key Cryptosystems Based on Composite Degree Residuosity Classes},
  booktitle = {Advances in Cryptology -- EUROCRYPT '99},
  series    = {Lecture Notes in Computer Science},
  volume    = {1592},
  publisher = {Springer},
  pages     = {223--238},
  year      = {1999},
  note      = {Pointers refer to the author's manuscript, \url{https://www.cs.tau.ac.il/~fiat/crypt07/papers/Pai99pai.pdf}}
}

@inproceedings{dj01,
  author    = {Ivan Damg{\aa}rd and Mads Jurik},
  title     = {A Generalisation, a Simplification and Some Applications of {Paillier's} Probabilistic Public-Key System},
  booktitle = {Public Key Cryptography -- PKC 2001},
  series    = {Lecture Notes in Computer Science},
  volume    = {1992},
  publisher = {Springer},
  pages     = {119--136},
  year      = {2001},
  note      = {Also BRICS Report Series RS-00-45}
}

@article{bch86,
  author  = {Paul W. Beame and Stephen A. Cook and H. James Hoover},
  title   = {Log Depth Circuits for Division and Related Problems},
  journal = {SIAM Journal on Computing},
  volume  = {15},
  number  = {4},
  pages   = {994--1003},
  year    = {1986}
}

@article{mc87,
  author  = {Pierre McKenzie and Stephen A. Cook},
  title   = {The Parallel Complexity of {Abelian} Permutation Group Problems},
  journal = {SIAM Journal on Computing},
  volume  = {16},
  number  = {5},
  pages   = {880--909},
  year    = {1987},
  doi     = {10.1137/0216058}
}

@techreport{ab00,
  author      = {Eric Allender and David A. Mix Barrington},
  title       = {Uniform Circuits for Division: Consequences and Problems},
  institution = {Electronic Colloquium on Computational Complexity},
  type        = {Report},
  number      = {TR00-065},
  year        = {2000}
}

@article{hab02,
  author  = {William Hesse and Eric Allender and David A. Mix Barrington},
  title   = {Uniform Constant-Depth Threshold Circuits for Division and Iterated Multiplication},
  journal = {Journal of Computer and System Sciences},
  volume  = {65},
  number  = {4},
  pages   = {695--716},
  year    = {2002}
}

@inproceedings{behz16,
  author    = {Jean-Claude Bajard and Julien Eynard and M. Anwar Hasan and Vincent Zucca},
  title     = {A Full {RNS} Variant of {FV} Like Somewhat Homomorphic Encryption Schemes},
  booktitle = {Selected Areas in Cryptography -- SAC 2016},
  series    = {Lecture Notes in Computer Science},
  volume    = {10532},
  publisher = {Springer},
  pages     = {423--442},
  year      = {2016},
  note      = {Proceedings published 2017. Full version: Cryptology ePrint Archive, Paper 2016/510}
}

@inproceedings{sri13,
  author    = {Srikanth Srinivasan},
  title     = {On Improved Degree Lower Bounds for Polynomial Approximation},
  booktitle = {IARCS Annual Conference on Foundations of Software Technology and Theoretical Computer Science (FSTTCS 2013)},
  series    = {LIPIcs},
  volume    = {24},
  pages     = {201--212},
  year      = {2013}
}

@inproceedings{aw15,
  author    = {Josh Alman and Ryan Williams},
  title     = {Probabilistic Polynomials and {Hamming} Nearest Neighbors},
  booktitle = {56th Annual IEEE Symposium on Foundations of Computer Science (FOCS 2015)},
  year      = {2015},
  note      = {Full version: arXiv:1507.05106}
}

@inproceedings{bra12,
  author    = {Zvika Brakerski},
  title     = {Fully Homomorphic Encryption without Modulus Switching from Classical {GapSVP}},
  booktitle = {Advances in Cryptology -- CRYPTO 2012},
  series    = {Lecture Notes in Computer Science},
  volume    = {7417},
  publisher = {Springer},
  pages     = {868--886},
  year      = {2012},
  note      = {Full version: Cryptology ePrint Archive, Paper 2012/078}
}

@inproceedings{bra13,
  author    = {Zvika Brakerski},
  title     = {When Homomorphism Becomes a Liability},
  booktitle = {Theory of Cryptography -- TCC 2013},
  series    = {Lecture Notes in Computer Science},
  volume    = {7785},
  publisher = {Springer},
  pages     = {143--161},
  year      = {2013},
  note      = {Full version: Cryptology ePrint Archive, Paper 2012/225}
}

@incollection{vn56,
  author    = {John von Neumann},
  title     = {Probabilistic Logics and the Synthesis of Reliable Organisms from Unreliable Components},
  booktitle = {Automata Studies},
  editor    = {Claude E. Shannon and John McCarthy},
  publisher = {Princeton University Press},
  pages     = {43--98},
  year      = {1956}
}

@inproceedings{bfkl93,
  author    = {Avrim Blum and Merrick Furst and Michael Kearns and Richard J. Lipton},
  title     = {Cryptographic Primitives Based on Hard Learning Problems},
  booktitle = {Advances in Cryptology -- CRYPTO '93},
  series    = {Lecture Notes in Computer Science},
  volume    = {773},
  publisher = {Springer},
  pages     = {278--291},
  year      = {1994}
}

@article{kss10,
  author  = {Jonathan Katz and Ji Sun Shin and Adam Smith},
  title   = {Parallel and Concurrent Security of the {HB} and {HB}$^+$ Protocols},
  journal = {Journal of Cryptology},
  volume  = {23},
  number  = {3},
  pages   = {402--421},
  year    = {2010},
  note    = {Earlier version by J.~Katz and J.~S.~Shin: Cryptology ePrint Archive, Paper 2005/461}
}

@article{aik09,
  author  = {Benny Applebaum and Yuval Ishai and Eyal Kushilevitz},
  title   = {Cryptography with Constant Input Locality},
  journal = {Journal of Cryptology},
  volume  = {22},
  number  = {4},
  pages   = {429--469},
  year    = {2009}
}

@inproceedings{mm11,
  author    = {Daniele Micciancio and Petros Mol},
  title     = {Pseudorandom Knapsacks and the Sample Complexity of {LWE} Search-to-Decision Reductions},
  booktitle = {Advances in Cryptology -- CRYPTO 2011},
  series    = {Lecture Notes in Computer Science},
  volume    = {6841},
  publisher = {Springer},
  pages     = {465--484},
  year      = {2011},
  note      = {Full version: Cryptology ePrint Archive, Paper 2011/521; numbering of this version}
}

@inproceedings{dottling15,
  author    = {Nico D{\"o}ttling},
  title     = {Low Noise {LPN}: {KDM} Secure Public Key Encryption and Sample Amplification},
  booktitle = {Public-Key Cryptography -- PKC 2015},
  series    = {Lecture Notes in Computer Science},
  volume    = {9020},
  publisher = {Springer},
  pages     = {604--626},
  year      = {2015},
  note      = {Full version: Cryptology ePrint Archive, Paper 2015/013; numbering of this version}
}

@inproceedings{fs96,
  author    = {Jean-Bernard Fischer and Jacques Stern},
  title     = {An Efficient Pseudo-Random Generator Provably as Secure as Syndrome Decoding},
  booktitle = {Advances in Cryptology -- EUROCRYPT '96},
  series    = {Lecture Notes in Computer Science},
  volume    = {1070},
  publisher = {Springer},
  pages     = {245--255},
  year      = {1996}
}

@inproceedings{lwyy24,
  author    = {Hanlin Liu and Xiao Wang and Kang Yang and Yu Yu},
  title     = {The Hardness of {LPN} over Any Integer Ring and Field for {PCG} Applications},
  booktitle = {Advances in Cryptology -- EUROCRYPT 2024},
  series    = {Lecture Notes in Computer Science},
  volume    = {14656},
  publisher = {Springer},
  pages     = {149--179},
  year      = {2024},
  note      = {Full version: Cryptology ePrint Archive, Paper 2022/712 (version of 26 February 2024); page and appendix numbers of this version}
}

@inproceedings{beww26,
  author    = {Marshall Ball and Saroja Erabelli and Mingyuan Wang and Zhiheng Wang},
  title     = {Field Switching in Learning Parity with Noise},
  booktitle = {Theory of Cryptography -- TCC 2026},
  series    = {Lecture Notes in Computer Science},
  volume    = {17191},
  publisher = {Springer},
  pages     = {393--428},
  year      = {2026},
  doi       = {10.1007/978-3-032-43588-0_14}
}

@inproceedings{ekm17,
  author    = {Andre Esser and Robert K{\"u}bler and Alexander May},
  title     = {{LPN} Decoded},
  booktitle = {Advances in Cryptology -- CRYPTO 2017},
  series    = {Lecture Notes in Computer Science},
  volume    = {10402},
  publisher = {Springer},
  pages     = {486--514},
  year      = {2017},
  note      = {Full version: Cryptology ePrint Archive, Paper 2017/078}
}

@article{bkw03,
  author  = {Avrim Blum and Adam Kalai and Hal Wasserman},
  title   = {Noise-Tolerant Learning, the Parity Problem, and the Statistical Query Model},
  journal = {Journal of the ACM},
  volume  = {50},
  number  = {4},
  pages   = {506--519},
  year    = {2003},
  note    = {Also arXiv:cs/0010022}
}

@inproceedings{ag11,
  author    = {Sanjeev Arora and Rong Ge},
  title     = {New Algorithms for Learning in Presence of Errors},
  booktitle = {Automata, Languages and Programming -- ICALP 2011},
  series    = {Lecture Notes in Computer Science},
  volume    = {6755},
  publisher = {Springer},
  pages     = {403--415},
  year      = {2011}
}

@inproceedings{cts16,
  author    = {Rodolfo {Canto Torres} and Nicolas Sendrier},
  title     = {Analysis of Information Set Decoding for a Sub-linear Error Weight},
  booktitle = {Post-Quantum Cryptography -- PQCrypto 2016},
  series    = {Lecture Notes in Computer Science},
  volume    = {9606},
  publisher = {Springer},
  pages     = {144--161},
  year      = {2016},
  doi       = {10.1007/978-3-319-29360-8_10}
}

@inproceedings{cdmt22,
  author    = {K{\'e}vin Carrier and Thomas Debris-Alazard and Charles Meyer-Hilfiger and Jean-Pierre Tillich},
  title     = {Statistical Decoding 2.0: Reducing Decoding to {LPN}},
  booktitle = {Advances in Cryptology -- ASIACRYPT 2022},
  series    = {Lecture Notes in Computer Science},
  volume    = {13794},
  publisher = {Springer},
  pages     = {477--507},
  year      = {2022},
  doi       = {10.1007/978-3-031-22972-5_17},
  note      = {Full version: Cryptology ePrint Archive, Paper 2022/1000 (version of 17 October 2022); section numbers of this version}
}

@inproceedings{cht23,
  author    = {Kevin Carrier and Val{\'e}rian Hatey and Jean-Pierre Tillich},
  title     = {Projective Space {Stern} Decoding and Application to {SDitH}},
  booktitle = {Applied Cryptography and Network Security Workshops -- ACNS 2024, Part II},
  series    = {Lecture Notes in Computer Science},
  volume    = {14587},
  publisher = {Springer},
  pages     = {29--52},
  year      = {2024},
  doi       = {10.1007/978-3-031-61489-7_3},
  note      = {Also Cryptology ePrint Archive, Paper 2023/1865}
}

@misc{es25,
  author       = {Freja Elbro and Paolo Santini},
  title        = {Decoupling Support Enumeration and Value Discovery in Non-Binary {ISD}},
  howpublished = {Cryptology ePrint Archive, Paper 2025/1523},
  year         = {2025},
  note         = {Version of 25 August 2025}
}

@misc{ew25,
  author       = {Freja Elbro and Violetta Weger},
  title        = {Can we Speed up Information Set Decoding by Using Extension Field Structure?},
  howpublished = {Cryptology ePrint Archive, Paper 2025/1402},
  year         = {2025},
  note         = {Version of 1 August 2025}
}

@inproceedings{csz25,
  author    = {Xue Chen and Wenxuan Shu and Zhaienhe Zhou},
  title     = {Algorithms for Sparse {LPN} and {LSPN} Against Low-noise},
  booktitle = {Proceedings of Thirty Eighth Conference on Learning Theory (COLT 2025)},
  series    = {Proceedings of Machine Learning Research},
  volume    = {291},
  pages     = {1091--1093},
  year      = {2025},
  note      = {Extended abstract. Full version: arXiv:2407.19215 (version~8, 2 June 2025); section and theorem numbers of this version}
}

@inproceedings{bl14,
  author    = {Daniel J. Bernstein and Tanja Lange},
  title     = {Batch {NFS}},
  booktitle = {Selected Areas in Cryptography -- SAC 2014},
  series    = {Lecture Notes in Computer Science},
  volume    = {8781},
  publisher = {Springer},
  pages     = {38--58},
  year      = {2014},
  note      = {Also Cryptology ePrint Archive, Paper 2014/921; section and table numbers of the authors' version of 9 November 2014}
}

@misc{suth25,
  author       = {Andrew Sutherland},
  title        = {Index Calculus, Smooth Numbers, and Factoring Integers},
  howpublished = {Lecture~10 of 18.783 Elliptic Curves, Massachusetts Institute of Technology, Fall 2025, \url{https://math.mit.edu/classes/18.783/2025/LectureNotes10.pdf}},
  year         = {2025},
  note         = {Version of 9 December 2025}
}

@inproceedings{bhho08,
  author    = {Dan Boneh and Shai Halevi and Mike Hamburg and Rafail Ostrovsky},
  title     = {Circular-Secure Encryption from Decision {Diffie-Hellman}},
  booktitle = {Advances in Cryptology -- CRYPTO 2008},
  series    = {Lecture Notes in Computer Science},
  volume    = {5157},
  publisher = {Springer},
  pages     = {108--125},
  year      = {2008}
}

@inproceedings{acps09,
  author    = {Benny Applebaum and David Cash and Chris Peikert and Amit Sahai},
  title     = {Fast Cryptographic Primitives and Circular-Secure Encryption Based on Hard Learning Problems},
  booktitle = {Advances in Cryptology -- CRYPTO 2009},
  series    = {Lecture Notes in Computer Science},
  volume    = {5677},
  publisher = {Springer},
  pages     = {595--618},
  year      = {2009}
}

@inproceedings{bg10,
  author    = {Zvika Brakerski and Shafi Goldwasser},
  title     = {Circular and Leakage Resilient Public-Key Encryption under Subgroup Indistinguishability (or: Quadratic Residuosity Strikes Back)},
  booktitle = {Advances in Cryptology -- CRYPTO 2010},
  series    = {Lecture Notes in Computer Science},
  volume    = {6223},
  publisher = {Springer},
  pages     = {1--20},
  year      = {2010},
  note      = {Full version: Cryptology ePrint Archive, Paper 2010/226; numbering of this version (appendix~B exists only in this version)}
}

@inproceedings{mty11,
  author    = {Tal Malkin and Isamu Teranishi and Moti Yung},
  title     = {Efficient Circuit-Size Independent Public Key Encryption with {KDM} Security},
  booktitle = {Advances in Cryptology -- EUROCRYPT 2011},
  series    = {Lecture Notes in Computer Science},
  volume    = {6632},
  publisher = {Springer},
  pages     = {507--526},
  year      = {2011}
}

@inproceedings{km20,
  author    = {Fuyuki Kitagawa and Takahiro Matsuda},
  title     = {Circular Security Is Complete for {KDM} Security},
  booktitle = {Advances in Cryptology -- ASIACRYPT 2020},
  series    = {Lecture Notes in Computer Science},
  volume    = {12491},
  publisher = {Springer},
  pages     = {253--285},
  year      = {2020},
  note      = {Full version: Cryptology ePrint Archive, Paper 2020/1060}
}

@inproceedings{cgh12,
  author    = {David Cash and Matthew Green and Susan Hohenberger},
  title     = {New Definitions and Separations for Circular Security},
  booktitle = {Public Key Cryptography -- PKC 2012},
  series    = {Lecture Notes in Computer Science},
  volume    = {7293},
  publisher = {Springer},
  pages     = {540--557},
  year      = {2012},
  note      = {Full version: Cryptology ePrint Archive, Paper 2010/144 (version of 9 May 2012); numbering of this version}
}

@inproceedings{abbc10,
  author    = {Tolga Acar and Mira Belenkiy and Mihir Bellare and David Cash},
  title     = {Cryptographic Agility and Its Relation to Circular Encryption},
  booktitle = {Advances in Cryptology -- EUROCRYPT 2010},
  series    = {Lecture Notes in Computer Science},
  volume    = {6110},
  publisher = {Springer},
  pages     = {403--422},
  year      = {2010},
  note      = {Full version: Cryptology ePrint Archive, Paper 2010/117; numbering of this version}
}

@article{bk82,
  author  = {Richard P. Brent and H. T. Kung},
  title   = {A Regular Layout for Parallel Adders},
  journal = {IEEE Transactions on Computers},
  volume  = {C-31},
  number  = {3},
  pages   = {260--264},
  year    = {1982},
  note    = {Pointers refer to the authors' version, \url{https://maths-people.anu.edu.au/~brent/pd/rpb060.pdf}}
}

@article{hoeffding63,
  author  = {Wassily Hoeffding},
  title   = {Probability Inequalities for Sums of Bounded Random Variables},
  journal = {Journal of the American Statistical Association},
  volume  = {58},
  number  = {301},
  pages   = {13--30},
  year    = {1963}
}

@book{mu05,
  author    = {Michael Mitzenmacher and Eli Upfal},
  title     = {Probability and Computing: Randomized Algorithms and Probabilistic Analysis},
  publisher = {Cambridge University Press},
  year      = {2005}
}

@article{aks04,
  author  = {Manindra Agrawal and Neeraj Kayal and Nitin Saxena},
  title   = {{PRIMES} is in {P}},
  journal = {Annals of Mathematics},
  volume  = {160},
  number  = {2},
  pages   = {781--793},
  year    = {2004}
}

@article{lp92,
  author  = {{Lenstra, Jr.}, Hendrik W. and Carl Pomerance},
  title   = {A Rigorous Time Bound for Factoring Integers},
  journal = {Journal of the American Mathematical Society},
  volume  = {5},
  number  = {3},
  pages   = {483--516},
  year    = {1992}
}

@article{shor97,
  author  = {Peter W. Shor},
  title   = {Polynomial-Time Algorithms for Prime Factorization and Discrete Logarithms on a Quantum Computer},
  journal = {SIAM Journal on Computing},
  volume  = {26},
  number  = {5},
  pages   = {1484--1509},
  year    = {1997}
}

@article{ns94,
  author  = {Noam Nisan and Mario Szegedy},
  title   = {On the Degree of {Boolean} Functions as Real Polynomials},
  journal = {Computational Complexity},
  volume  = {4},
  number  = {4},
  pages   = {301--313},
  year    = {1994}
}

@article{erdos32,
  author  = {Paul Erd{\H{o}}s},
  title   = {Beweis eines {S}atzes von {T}schebyschef},
  journal = {Acta Litterarum ac Scientiarum Regiae Universitatis Hungaricae Francisco-Josephinae, Sectio Scientiarum Mathematicarum},
  volume  = {5},
  pages   = {194--198},
  year    = {1932}
}

@inproceedings{yzwgl19,
  author    = {Yu Yu and Jiang Zhang and Jian Weng and Chun Guo and Xiangxue Li},
  title     = {Collision Resistant Hashing from Sub-exponential Learning Parity with Noise},
  booktitle = {Advances in Cryptology -- ASIACRYPT 2019, Part II},
  series    = {Lecture Notes in Computer Science},
  volume    = {11922},
  publisher = {Springer},
  pages     = {3--24},
  year      = {2019},
  doi       = {10.1007/978-3-030-34621-8_1},
  note      = {Full version: Cryptology ePrint Archive, Paper 2017/1260 (version of 8 September 2019); numbering of this version}
}

@inproceedings{ys16,
  author    = {Yu Yu and John Steinberger},
  title     = {Pseudorandom Functions in Almost Constant Depth from Low-Noise {LPN}},
  booktitle = {Advances in Cryptology -- EUROCRYPT 2016, Part II},
  series    = {Lecture Notes in Computer Science},
  volume    = {9666},
  publisher = {Springer},
  pages     = {154--183},
  year      = {2016},
  doi       = {10.1007/978-3-662-49896-5_6},
  note      = {Full version: Cryptology ePrint Archive, Paper 2016/151}
}

@inproceedings{rothblum13,
  author    = {Ron D. Rothblum},
  title     = {On the Circular Security of Bit-Encryption},
  booktitle = {Theory of Cryptography -- TCC 2013},
  series    = {Lecture Notes in Computer Science},
  volume    = {7785},
  publisher = {Springer},
  pages     = {579--598},
  year      = {2013},
  doi       = {10.1007/978-3-642-36594-2_32},
  note      = {Full version: Cryptology ePrint Archive, Paper 2012/102}
}

@inproceedings{krw15,
  author    = {Venkata Koppula and Kim Ramchen and Brent Waters},
  title     = {Separations in Circular Security for Arbitrary Length Key Cycles},
  booktitle = {Theory of Cryptography -- TCC 2015, Part II},
  series    = {Lecture Notes in Computer Science},
  volume    = {9015},
  publisher = {Springer},
  pages     = {378--400},
  year      = {2015},
  doi       = {10.1007/978-3-662-46497-7_15},
  note      = {Full version: Cryptology ePrint Archive, Paper 2013/683}
}

@inproceedings{bhw15,
  author    = {Allison Bishop and Susan Hohenberger and Brent Waters},
  title     = {New Circular Security Counterexamples from Decision Linear and Learning with Errors},
  booktitle = {Advances in Cryptology -- ASIACRYPT 2015, Part II},
  series    = {Lecture Notes in Computer Science},
  volume    = {9453},
  publisher = {Springer},
  pages     = {776--800},
  year      = {2015},
  doi       = {10.1007/978-3-662-48800-3_32},
  note      = {Full version: Cryptology ePrint Archive, Paper 2015/715}
}

@inproceedings{mo14,
  author    = {Antonio Marcedone and Claudio Orlandi},
  title     = {Obfuscation $\Rightarrow$ ({IND-CPA} Security $\not\Rightarrow$ Circular Security)},
  booktitle = {Security and Cryptography for Networks -- SCN 2014},
  series    = {Lecture Notes in Computer Science},
  volume    = {8642},
  publisher = {Springer},
  pages     = {77--90},
  year      = {2014},
  doi       = {10.1007/978-3-319-10879-7_5},
  note      = {Full version: Cryptology ePrint Archive, Paper 2013/690}
}

@inproceedings{ap16,
  author    = {Navid Alamati and Chris Peikert},
  title     = {Three's Compromised Too: Circular Insecurity for Any Cycle Length from ({Ring-}){LWE}},
  booktitle = {Advances in Cryptology -- CRYPTO 2016, Part II},
  series    = {Lecture Notes in Computer Science},
  volume    = {9815},
  publisher = {Springer},
  pages     = {659--680},
  year      = {2016},
  doi       = {10.1007/978-3-662-53008-5_23},
  note      = {Full version: Cryptology ePrint Archive, Paper 2016/110}
}

@inproceedings{gkw17,
  author    = {Rishab Goyal and Venkata Koppula and Brent Waters},
  title     = {Separating Semantic and Circular Security for Symmetric-Key Bit Encryption from the Learning with Errors Assumption},
  booktitle = {Advances in Cryptology -- EUROCRYPT 2017, Part II},
  series    = {Lecture Notes in Computer Science},
  volume    = {10211},
  publisher = {Springer},
  pages     = {528--557},
  year      = {2017},
  doi       = {10.1007/978-3-319-56614-6_18},
  note      = {Full version: Cryptology ePrint Archive, Paper 2017/120}
}

@inproceedings{wz17,
  author    = {Daniel Wichs and Giorgos Zirdelis},
  title     = {Obfuscating Compute-and-Compare Programs under {LWE}},
  booktitle = {58th IEEE Annual Symposium on Foundations of Computer Science -- FOCS 2017},
  publisher = {IEEE Computer Society},
  pages     = {600--611},
  year      = {2017},
  doi       = {10.1109/FOCS.2017.61},
  note      = {Full version: Cryptology ePrint Archive, Paper 2017/276; numbering of this version}
}

@inproceedings{mv24,
  author    = {Daniele Micciancio and Vinod Vaikuntanathan},
  title     = {{SoK}: Learning with Errors, Circular Security, and Fully Homomorphic Encryption},
  booktitle = {Public-Key Cryptography -- PKC 2024},
  series    = {Lecture Notes in Computer Science},
  volume    = {14604},
  publisher = {Springer},
  pages     = {291--321},
  year      = {2024},
  doi       = {10.1007/978-3-031-57728-4_10}
}

@inproceedings{admp20,
  author    = {Navid Alamati and Luca {De Feo} and Hart Montgomery and Sikhar Patranabis},
  title     = {Cryptographic Group Actions and Applications},
  booktitle = {Advances in Cryptology -- ASIACRYPT 2020, Part II},
  series    = {Lecture Notes in Computer Science},
  volume    = {12492},
  publisher = {Springer},
  pages     = {411--439},
  year      = {2020},
  doi       = {10.1007/978-3-030-64834-3_14},
  note      = {Full version: Cryptology ePrint Archive, Paper 2020/1188; numbering of this version}
}

@inproceedings{cs03,
  author    = {Jan Camenisch and Victor Shoup},
  title     = {Practical Verifiable Encryption and Decryption of Discrete Logarithms},
  booktitle = {Advances in Cryptology -- CRYPTO 2003},
  series    = {Lecture Notes in Computer Science},
  volume    = {2729},
  publisher = {Springer},
  pages     = {126--144},
  year      = {2003},
  doi       = {10.1007/978-3-540-45146-4_8},
  note      = {Full version: Cryptology ePrint Archive, Paper 2002/161; numbering of this version}
}

@inproceedings{bcp03,
  author    = {Emmanuel Bresson and Dario Catalano and David Pointcheval},
  title     = {A Simple Public-Key Cryptosystem with a Double Trapdoor Decryption Mechanism and Its Applications},
  booktitle = {Advances in Cryptology -- ASIACRYPT 2003},
  series    = {Lecture Notes in Computer Science},
  volume    = {2894},
  publisher = {Springer},
  pages     = {37--54},
  year      = {2003},
  doi       = {10.1007/978-3-540-40061-5_3}
}

@inproceedings{bgv12,
  author    = {Zvika Brakerski and Craig Gentry and Vinod Vaikuntanathan},
  title     = {({Leveled}) Fully Homomorphic Encryption without Bootstrapping},
  booktitle = {Innovations in Theoretical Computer Science -- ITCS 2012},
  publisher = {ACM},
  pages     = {309--325},
  year      = {2012},
  doi       = {10.1145/2090236.2090262},
  note      = {Full version: Cryptology ePrint Archive, Paper 2011/277 (version of 11 August 2011); numbering of this version. Journal version: ACM Trans. Comput. Theory 6(3):13, 2014}
}

@inproceedings{gsw13,
  author    = {Craig Gentry and Amit Sahai and Brent Waters},
  title     = {Homomorphic Encryption from Learning with Errors: Conceptually-Simpler, Asymptotically-Faster, Attribute-Based},
  booktitle = {Advances in Cryptology -- CRYPTO 2013, Part I},
  series    = {Lecture Notes in Computer Science},
  volume    = {8042},
  publisher = {Springer},
  pages     = {75--92},
  year      = {2013},
  doi       = {10.1007/978-3-642-40041-4_5},
  note      = {Full version: Cryptology ePrint Archive, Paper 2013/340}
}

@inproceedings{bgn05,
  author    = {Dan Boneh and Eu-Jin Goh and Kobbi Nissim},
  title     = {Evaluating 2-{DNF} Formulas on Ciphertexts},
  booktitle = {Theory of Cryptography -- TCC 2005},
  series    = {Lecture Notes in Computer Science},
  volume    = {3378},
  publisher = {Springer},
  pages     = {325--341},
  year      = {2005},
  doi       = {10.1007/978-3-540-30576-7_18}
}

@inproceedings{ghv10,
  author    = {Craig Gentry and Shai Halevi and Vinod Vaikuntanathan},
  title     = {{$i$}-Hop Homomorphic Encryption and Rerandomizable {Yao} Circuits},
  booktitle = {Advances in Cryptology -- CRYPTO 2010},
  series    = {Lecture Notes in Computer Science},
  volume    = {6223},
  publisher = {Springer},
  pages     = {155--172},
  year      = {2010},
  doi       = {10.1007/978-3-642-14623-7_9},
  note      = {Full version: Cryptology ePrint Archive, Paper 2010/145 (revision of 15 June 2022); numbering of this version}
}

@article{regev09,
  author  = {Oded Regev},
  title   = {On Lattices, Learning with Errors, Random Linear Codes, and Cryptography},
  journal = {Journal of the ACM},
  volume  = {56},
  number  = {6},
  pages   = {34:1--34:40},
  year    = {2009},
  doi     = {10.1145/1568318.1568324}
}

@article{peikert16,
  author  = {Chris Peikert},
  title   = {A Decade of Lattice Cryptography},
  journal = {Foundations and Trends in Theoretical Computer Science},
  volume  = {10},
  number  = {4},
  pages   = {283--424},
  year    = {2016},
  doi     = {10.1561/0400000074},
  note    = {Also Cryptology ePrint Archive, Paper 2015/939; section numbering of the ePrint version}
}

@inproceedings{blvw19,
  author    = {Zvika Brakerski and Vadim Lyubashevsky and Vinod Vaikuntanathan and Daniel Wichs},
  title     = {Worst-Case Hardness for {LPN} and Cryptographic Hashing via Code Smoothing},
  booktitle = {Advances in Cryptology -- EUROCRYPT 2019, Part III},
  series    = {Lecture Notes in Computer Science},
  volume    = {11478},
  publisher = {Springer},
  pages     = {619--635},
  year      = {2019},
  doi       = {10.1007/978-3-030-17659-4_21},
  note      = {Full version: Cryptology ePrint Archive, Paper 2018/279}
}

@inproceedings{dfknt06,
  author    = {Ivan Damg{\aa}rd and Matthias Fitzi and Eike Kiltz and Jesper Buus Nielsen and Tomas Toft},
  title     = {Unconditionally Secure Constant-Rounds Multi-party Computation for Equality, Comparison, Bits and Exponentiation},
  booktitle = {Theory of Cryptography Conference (TCC 2006)},
  series    = {Lecture Notes in Computer Science},
  volume    = {3876},
  publisher = {Springer},
  pages     = {285--304},
  year      = {2006},
  doi       = {10.1007/11681878_15}
}

@inproceedings{mahadev18,
  author    = {Urmila Mahadev},
  title     = {Classical Homomorphic Encryption for Quantum Circuits},
  booktitle = {59th IEEE Annual Symposium on Foundations of Computer Science (FOCS 2018)},
  pages     = {332--338},
  publisher = {IEEE},
  year      = {2018},
  doi       = {10.1109/FOCS.2018.00039},
  note      = {Journal version: SIAM J. Comput. 52(6):FOCS18-189--FOCS18-215, doi:10.1137/18M1231055. Full version arXiv:1708.02130v5; Theorem~1.1 (p.~4), Section~2.5 (p.~9), p.~20 (footnote~5) and Scheme~6.1 (p.~22) follow it}
}

@inproceedings{brakerski18,
  author    = {Zvika Brakerski},
  title     = {Quantum {FHE} (Almost) As Secure As Classical},
  booktitle = {Advances in Cryptology -- CRYPTO 2018},
  series    = {Lecture Notes in Computer Science},
  volume    = {10993},
  pages     = {67--95},
  publisher = {Springer},
  year      = {2018},
  doi       = {10.1007/978-3-319-96878-0_3},
  note      = {Full version: Cryptology ePrint Archive, Paper 2018/338 (revised 22 April 2019); Section~4 and p.~17 follow it}
}

@inproceedings{gv24,
  author    = {Aparna Gupte and Vinod Vaikuntanathan},
  title     = {How to Construct Quantum {FHE}, Generically},
  booktitle = {Advances in Cryptology -- CRYPTO 2024},
  series    = {Lecture Notes in Computer Science},
  volume    = {14922},
  pages     = {246--279},
  publisher = {Springer},
  year      = {2024},
  doi       = {10.1007/978-3-031-68382-4_8},
  note      = {Full version arXiv:2406.03379v1, the same text as Cryptology ePrint Archive, Paper 2024/893; numbering and pages of this version (in the proceedings, Theorem~2 is Theorem~1, Definitions~11--15 are Definitions~8--12, and Appendix~A is only in the full version)}
}

@inproceedings{dss16,
  author    = {Yfke Dulek and Christian Schaffner and Florian Speelman},
  title     = {Quantum Homomorphic Encryption for Polynomial-Sized Circuits},
  booktitle = {Advances in Cryptology -- CRYPTO 2016, Part III},
  series    = {Lecture Notes in Computer Science},
  volume    = {9816},
  publisher = {Springer},
  pages     = {3--32},
  year      = {2016},
  note      = {Full version arXiv:1603.09717v2; numbering and pages of this version. Journal version doi:10.4086/toc.2018.v014a007}
}

@inproceedings{bj15,
  author    = {Anne Broadbent and Stacey Jeffery},
  title     = {Quantum Homomorphic Encryption for Circuits of Low {$T$}-gate Complexity},
  booktitle = {Advances in Cryptology -- CRYPTO 2015, Part II},
  series    = {Lecture Notes in Computer Science},
  volume    = {9216},
  publisher = {Springer},
  pages     = {609--629},
  year      = {2015},
  doi       = {10.1007/978-3-662-48000-7_30},
  note      = {arXiv:1412.8766}
}

@inproceedings{barrington86,
  author    = {David A. Barrington},
  title     = {Bounded-Width Polynomial-Size Branching Programs Recognize Exactly Those Languages in {NC}$^1$},
  booktitle = {Proceedings of the Eighteenth Annual ACM Symposium on Theory of Computing (STOC 1986)},
  pages     = {1--5},
  year      = {1986},
  note      = {Journal version in J. Comput. Syst. Sci., 1989}
}

@inproceedings{amr22,
  author    = {Navid Alamati and Giulio Malavolta and Ahmadreza Rahimi},
  title     = {Candidate Trapdoor Claw-Free Functions from Group Actions with Applications to Quantum Protocols},
  booktitle = {Theory of Cryptography -- TCC 2022},
  series    = {Lecture Notes in Computer Science},
  volume    = {13747},
  publisher = {Springer},
  pages     = {266--293},
  year      = {2022},
  doi       = {10.1007/978-3-031-22318-1_10},
  note      = {Definition~4 (p.~275)}
}

@article{kuperberg05,
  author  = {Greg Kuperberg},
  title   = {A Subexponential-Time Quantum Algorithm for the Dihedral Hidden Subgroup Problem},
  journal = {SIAM Journal on Computing},
  volume  = {35},
  number  = {1},
  pages   = {170--188},
  year    = {2005},
  doi     = {10.1137/S0097539703436345},
  note    = {arXiv:quant-ph/0302112v2; Theorem~1.1 (p.~1), Section~3 (pp.~2--3), Theorem~7.1 (p.~7) follow it}
}

@article{bdklp22,
  author  = {Ward Beullens and Samuel Dobson and Shuichi Katsumata and Yi-Fu Lai and Federico Pintore},
  title   = {Group signatures and more from isogenies and lattices: generic, simple, and efficient},
  journal = {Designs, Codes and Cryptography},
  volume  = {91},
  number  = {6},
  pages   = {2141--2200},
  year    = {2023},
  doi     = {10.1007/s10623-023-01192-x},
  note    = {Conference version EUROCRYPT 2022, LNCS 13276, pp.~95--126, doi:10.1007/978-3-031-07085-3\_4; ePrint 2021/1366. Section~8.1 of the journal version}
}

@inproceedings{dghv10,
  author    = {Marten van Dijk and Craig Gentry and Shai Halevi and Vinod Vaikuntanathan},
  title     = {Fully Homomorphic Encryption over the Integers},
  booktitle = {Advances in Cryptology -- EUROCRYPT 2010},
  series    = {Lecture Notes in Computer Science},
  volume    = {6110},
  pages     = {24--43},
  publisher = {Springer},
  year      = {2010},
  doi       = {10.1007/978-3-642-13190-5_2},
  note      = {Full version: ePrint 2009/616 (8 June 2010); Section~6 (6.1, pp.~15--16), Lemma~6.3 (pp.~18--19) follow it}
}

@misc{defeo20,
  author       = {De Feo, Luca},
  title        = {Tools for designing protocols based on isogenies},
  howpublished = {Lecture notes, Isogeny-based Cryptography School 2020, \url{https://defeo.lu/docet/assets/misc/2021-08-02-isogeny-school.pdf}},
  year         = {2021},
  note         = {Section~12, Problem~33, p.~20}
}

@article{dawson-nielsen,
  author  = {Christopher M. Dawson and Michael A. Nielsen},
  title   = {The {S}olovay--{K}itaev algorithm},
  journal = {Quantum Information and Computation},
  volume  = {6},
  number  = {1},
  pages   = {81--95},
  year    = {2006},
  doi     = {10.26421/QIC6.1-6},
  note    = {arXiv:quant-ph/0505030v2; Definition~1 (p.~3), Theorem~1 (p.~4)}
}

@misc{regev04,
  author       = {Oded Regev},
  title        = {A Subexponential Time Algorithm for the Dihedral Hidden Subgroup Problem with Polynomial Space},
  howpublished = {arXiv:quant-ph/0406151},
  year         = {2004},
  note         = {Running time p.~2; Section~2.2, pp.~3--4}
}

@article{cjs14,
  author  = {Andrew M. Childs and David Jao and Vladimir Soukharev},
  title   = {Constructing elliptic curve isogenies in quantum subexponential time},
  journal = {Journal of Mathematical Cryptology},
  volume  = {8},
  number  = {1},
  pages   = {1--29},
  year    = {2014},
  doi     = {10.1515/jmc-2012-0016},
  note    = {arXiv:1012.4019v3; Section~5 (Lemma~5.1, p.~9; proof of Theorem~5.4, p.~11), Appendix~A}
}

@inproceedings{bfk09,
  author    = {Anne Broadbent and Joseph Fitzsimons and Elham Kashefi},
  title     = {Universal Blind Quantum Computation},
  booktitle = {50th IEEE Annual Symposium on Foundations of Computer Science (FOCS 2009)},
  pages     = {517--526},
  publisher = {IEEE},
  year      = {2009},
  doi       = {10.1109/FOCS.2009.36},
  note      = {arXiv:0807.4154v3; Protocol~1 (printed p.~5)}
}

@inproceedings{cl15,
  author    = {Guilhem Castagnos and Fabien Laguillaumie},
  title     = {Linearly Homomorphic Encryption from {DDH}},
  booktitle = {Topics in Cryptology -- CT-RSA 2015},
  series    = {Lecture Notes in Computer Science},
  volume    = {9048},
  pages     = {487--505},
  publisher = {Springer},
  year      = {2015},
  doi       = {10.1007/978-3-319-16715-2_26},
  note      = {Full version: ePrint 2015/047; Theorem~4 (p.~10), Section~3.2 (p.~11)}
}

@inproceedings{bmm25,
  author    = {Pedro Branco and Giulio Malavolta and Zayd Maradni},
  title     = {Fully-Homomorphic Encryption from Lattice Isomorphism},
  booktitle = {Theory of Cryptography -- TCC 2025},
  series    = {Lecture Notes in Computer Science},
  volume    = {16268},
  pages     = {220--252},
  publisher = {Springer},
  year      = {2025},
  doi       = {10.1007/978-3-032-12287-2_8},
  note      = {ePrint 2025/993 (version of July 2025); Theorems~1 and~2 (informal), p.~3}
}

@inproceedings{blsd26,
  author    = {Huck Bennett and Zhengnan Lai and Noah Stephens-Davidowitz},
  title     = {Advanced Cryptography from Lattice Isomorphism---New Constructions of {IBE} and {FHE}},
  booktitle = {Advances in Cryptology -- CRYPTO 2026},
  series    = {Lecture Notes in Computer Science},
  volume    = {16800},
  pages     = {446--476},
  publisher = {Springer},
  year      = {2026},
  doi       = {10.1007/978-3-032-35367-2_15},
  note      = {ePrint 2026/465 (version of 5 March 2026); Theorem~6.5 (pp.~33--34)}
}

@inproceedings{ap22,
  author    = {Navid Alamati and Sikhar Patranabis},
  title     = {Cryptographic Primitives with Hinting Property},
  booktitle = {Advances in Cryptology -- ASIACRYPT 2022},
  series    = {Lecture Notes in Computer Science},
  volume    = {13791},
  pages     = {33--62},
  publisher = {Springer},
  year      = {2022},
  doi       = {10.1007/978-3-031-22963-3_2},
  note      = {ePrint 2022/1770 (numbering of this version); journal version J. Cryptol. 37(3), art.~21, 2024}
}

@misc{abp26,
  author       = {Shweta Agrawal and Andrea Basso and Sikhar Patranabis},
  title        = {{IBE} and {PIR} from Isogenies},
  howpublished = {Cryptology ePrint Archive, Paper 2026/1457},
  year         = {2026},
  note         = {Preprint, version of 1 October 2026; Corollary~2, p.~45}
}

@misc{bonnetain26,
  author       = {Xavier Bonnetain and Max Duparc and Dania Lazzarini and Luciano Maino and Chloe Martindale and Christophe Petit and Sina Schaeffler and Andr{\'e} Schrottenloher and Alessandro Sferlazza},
  title        = {Quantum security analysis of unrestricted isogeny-based group actions},
  howpublished = {Cryptology ePrint Archive, Paper 2026/2215},
  year         = {2026},
  note         = {Preprint (28 September 2026); Section~5.1, p.~26}
}

@article{chvw22,
  author  = {Wouter Castryck and Marc Houben and Frederik Vercauteren and Benjamin Wesolowski},
  title   = {On the decisional {D}iffie--{H}ellman problem for class group actions on oriented elliptic curves},
  journal = {Research in Number Theory},
  volume  = {8},
  number  = {4},
  pages   = {99},
  year    = {2022},
  doi     = {10.1007/s40993-022-00399-6},
  note    = {arXiv:2210.01160v1 (Theorem~1 and p.~3); Section~4.1 in journal numbering}
}

@article{csv22,
  author  = {Wouter Castryck and Jana Sot{\'a}kov{\'a} and Frederik Vercauteren},
  title   = {Breaking the Decisional {D}iffie--{H}ellman Problem for Class Group Actions Using Genus Theory: Extended Version},
  journal = {Journal of Cryptology},
  volume  = {35},
  number  = {4},
  pages   = {24},
  year    = {2022},
  doi     = {10.1007/s00145-022-09435-1},
  note    = {CRYPTO 2020, pp.~92--120, doi:10.1007/978-3-030-56880-1\_4; ePrint 2020/151 (20 July 2022): Section~5.1 (p.~17), Section~5.3 (p.~19)}
}

@misc{grz26-barrier,
  author       = {Aparna Gupte and Seyoon Ragavan and Mark Zhandry},
  title        = {A Fourier-Label Information-Loss Barrier for Dihedral Coset Algorithms},
  howpublished = {arXiv:2609.40062},
  year         = {2026},
  note         = {v1, 30 September 2026; Theorem~1.1, Section~2.4}
}

@misc{grz26-eprint,
  author       = {Aparna Gupte and Seyoon Ragavan and Mark Zhandry},
  title        = {The {ePrint:2026/1591} Quantum Algorithm Does Not Solve {DCP}},
  howpublished = {Cryptology ePrint Archive, Paper 2026/1693},
  year         = {2026},
  note         = {Preprint, revised 1 September 2026}
}

@inproceedings{kuperberg13,
  author    = {Greg Kuperberg},
  title     = {Another Subexponential-time Quantum Algorithm for the Dihedral Hidden Subgroup Problem},
  booktitle = {8th Conference on the Theory of Quantum Computation, Communication and Cryptography (TQC 2013)},
  editor    = {Simone Severini and Fernando Brandao},
  series    = {LIPIcs},
  volume    = {22},
  pages     = {20--34},
  publisher = {Schloss Dagstuhl},
  year      = {2013},
  doi       = {10.4230/LIPIcs.TQC.2013.20},
  note      = {arXiv:1112.3333v1: Proposition~4.5 (Section~4.6) is in this version only}
}

@inproceedings{peikert20,
  author    = {Chris Peikert},
  title     = {He Gives {C}-Sieves on the {CSIDH}},
  booktitle = {Advances in Cryptology -- EUROCRYPT 2020},
  series    = {Lecture Notes in Computer Science},
  volume    = {12106},
  pages     = {463--492},
  publisher = {Springer},
  year      = {2020},
  doi       = {10.1007/978-3-030-45724-2_16},
  note      = {ePrint 2019/725; Section~3}
}

@inproceedings{selfpair23,
  author    = {Wouter Castryck and Marc Houben and Simon-Philipp Merz and Marzio Mula and Sam van Buuren and Frederik Vercauteren},
  title     = {Weak Instances of Class Group Action Based Cryptography via Self-pairings},
  booktitle = {Advances in Cryptology -- CRYPTO 2023},
  series    = {Lecture Notes in Computer Science},
  volume    = {14083},
  pages     = {762--792},
  publisher = {Springer},
  year      = {2023},
  doi       = {10.1007/978-3-031-38548-3_25},
  note      = {ePrint 2023/549; Proposition~6.3 (pp.~22--23), Section~6.2 (pp.~27--28)}
}

@misc{simon26,
  author       = {Daniel R. Simon},
  title        = {A Polynomial-Time Quantum Algorithm for the Dihedral Coset Problem},
  howpublished = {Cryptology ePrint Archive, Paper 2026/1591},
  year         = {2026},
  note         = {Preprint; 7 revisions, last 3 November 2026}
}

@article{bmprv00,
  author  = {P. Oscar Boykin and Tal Mor and Matthew Pulver and Vwani Roychowdhury and Farrokh Vatan},
  title   = {A New Universal and Fault-Tolerant Quantum Basis},
  journal = {Information Processing Letters},
  volume  = {75},
  number  = {3},
  pages   = {101--107},
  year    = {2000},
  doi     = {10.1016/S0020-0190(00)00084-3},
  note    = {FOCS 1999 version: doi:10.1109/SFFCS.1999.814621; arXiv:quant-ph/9906054, Section~3 follows it}
}

@article{ammr13,
  author  = {Matthew Amy and Dmitri Maslov and Michele Mosca and Martin Roetteler},
  title   = {A Meet-in-the-Middle Algorithm for Fast Synthesis of Depth-Optimal Quantum Circuits},
  journal = {IEEE Transactions on Computer-Aided Design of Integrated Circuits and Systems},
  volume  = {32},
  number  = {6},
  pages   = {818--830},
  year    = {2013},
  doi     = {10.1109/TCAD.2013.2244643},
  note    = {arXiv:1206.0758v3; Figure~13 (p.~18) follows it}
}

@incollection{pol93,
  author    = {John M. Pollard},
  title     = {Factoring with Cubic Integers},
  booktitle = {The Development of the Number Field Sieve},
  editor    = {Arjen K. Lenstra and Lenstra, Jr., Hendrik W.},
  series    = {Lecture Notes in Mathematics},
  volume    = {1554},
  pages     = {4--10},
  publisher = {Springer},
  address   = {Berlin, Heidelberg},
  year      = {1993}
}

@inproceedings{llmp90,
  author    = {Arjen K. Lenstra and Lenstra, Jr., Hendrik W. and Mark S. Manasse and John M. Pollard},
  title     = {The Number Field Sieve},
  booktitle = {Proceedings of the 22nd Annual ACM Symposium on Theory of Computing (STOC)},
  editor    = {Harriet Ortiz},
  pages     = {564--572},
  publisher = {ACM},
  year      = {1990}
}

@incollection{blp93,
  author    = {Joe P. Buhler and Lenstra, Jr., Hendrik W. and Carl Pomerance},
  title     = {Factoring Integers with the Number Field Sieve},
  booktitle = {The Development of the Number Field Sieve},
  editor    = {Arjen K. Lenstra and Lenstra, Jr., Hendrik W.},
  series    = {Lecture Notes in Mathematics},
  volume    = {1554},
  pages     = {50--94},
  publisher = {Springer},
  address   = {Berlin, Heidelberg},
  year      = {1993}
}

@misc{kitaev95,
  author       = {A. Yu. Kitaev},
  title        = {Quantum measurements and the {A}belian Stabilizer Problem},
  howpublished = {arXiv:quant-ph/9511026v1},
  year         = {1995}
}

@misc{osakimori26,
  author       = {Shuhei Osaki and Ryuhei Mori},
  title        = {Low-Degree Torus Approximations of the {AND} Function and {ACC}$^0$ Circuits},
  howpublished = {arXiv:2611.32163v1 [cs.CC]},
  year         = {2026}
}

@misc{milne08,
  author       = {J. S. Milne},
  title        = {Abelian Varieties},
  howpublished = {Course notes, version 2.00, \url{https://www.jmilne.org/math/CourseNotes/AV.pdf}},
  year         = {2008},
  note         = {Version 2.0 of 16 March 2008; cited by chapter and item}
}

@misc{tz21,
  author       = {Jesse Thorner and Asif Zaman},
  title        = {Refinements to the Prime Number Theorem for Arithmetic Progressions},
  howpublished = {arXiv:2108.10878v2},
  year         = {2021},
  note         = {Version of 21 September 2021}
}

@article{pt18,
  author  = {Paul Pollack and Enrique Trevi{\~n}o},
  title   = {Finding the Four Squares in {L}agrange's Theorem},
  journal = {Integers},
  volume  = {18A},
  pages   = {Paper A15},
  year    = {2018},
  doi     = {10.5281/zenodo.10581444},
  note    = {Special volume in honor of Jeffrey Shallit on the occasion of his 60th birthday}
}

@misc{pr24,
  author       = {Aurel Page and Damien Robert},
  title        = {Introducing {C}lapoti(s): Evaluating the isogeny class group action in polynomial time},
  howpublished = {Note, \url{https://www.math.u-bordeaux.fr/~damienrobert/pro/publications/articles/clapotis.pdf}},
  year         = {2024},
  note         = {Version of 29 March 2024}
}

@misc{robert24,
  author       = {Damien Robert},
  title        = {On the efficient representation of isogenies (a survey for {NuTMiC} 2024)},
  howpublished = {Survey, \url{https://www.math.u-bordeaux.fr/~damienrobert/pro/publications/articles/isogeny_survey.pdf}},
  year         = {2024},
  note         = {Version of 8 November 2024}
}

@article{klapoti25,
  author  = {Lorenz Panny and Christophe Petit and Miha Stopar},
  title   = {{KLaPoTi}: An asymptotically efficient isogeny group action from 2-dimensional isogenies},
  journal = {IACR Communications in Cryptology},
  volume  = {2},
  number  = {3},
  year    = {2025},
  doi     = {10.62056/ahp2wakrz}
}

@inproceedings{clmpr18,
  author    = {Wouter Castryck and Tanja Lange and Chloe Martindale and Lorenz Panny and Joost Renes},
  title     = {{CSIDH}: An Efficient Post-Quantum Commutative Group Action},
  booktitle = {Advances in Cryptology -- ASIACRYPT 2018, Part III},
  series    = {Lecture Notes in Computer Science},
  volume    = {11274},
  pages     = {395--427},
  publisher = {Springer},
  year      = {2018}
}

@inproceedings{scallop23,
  author    = {Luca {De Feo} and Tako Boris Fouotsa and P{\'e}ter Kutas and Antonin Leroux and Simon-Philipp Merz and Lorenz Panny and Benjamin Wesolowski},
  title     = {{SCALLOP}: Scaling the {CSI-FiSh}},
  booktitle = {Public-Key Cryptography -- PKC 2023, Part I},
  series    = {Lecture Notes in Computer Science},
  volume    = {13940},
  pages     = {345--375},
  publisher = {Springer},
  year      = {2023},
  doi       = {10.1007/978-3-031-31368-4_13},
  note      = {Also Cryptology ePrint Archive, Paper 2023/058, revision of 23 October 2023; section and page numbers of that version}
}

@inproceedings{lb20,
  author    = {Jonathan Love and Dan Boneh},
  title     = {Supersingular curves with small noninteger endomorphisms},
  booktitle = {ANTS XIV: Proceedings of the Fourteenth Algorithmic Number Theory Symposium},
  series    = {The Open Book Series},
  volume    = {4},
  pages     = {7--22},
  publisher = {Mathematical Sciences Publishers},
  year      = {2020},
  doi       = {10.2140/obs.2020.4.7}
}

@inproceedings{ggr25,
  author    = {Steven D. Galbraith and Valerie Gilchrist and Damien Robert},
  title     = {Improved algorithms for ascending isogeny volcanoes, and applications},
  booktitle = {Progress in Cryptology -- LATINCRYPT 2025},
  series    = {Lecture Notes in Computer Science},
  volume    = {16129},
  pages     = {174--208},
  publisher = {Springer},
  year      = {2025},
  doi       = {10.1007/978-3-032-06754-8_7},
  note      = {Volume dated 2026; first online 2 October 2025. Also Cryptology ePrint Archive, Paper 2025/1243. Example numbers of the authors' version of 15 August 2025, \url{https://www.math.u-bordeaux.fr/~damienrobert/pro/publications/articles/climbing_volcanoes.pdf}}
}

@book{vershynin18,
  author    = {Roman Vershynin},
  title     = {High-Dimensional Probability: An Introduction with Applications in Data Science},
  series    = {Cambridge Series in Statistical and Probabilistic Mathematics},
  volume    = {47},
  publisher = {Cambridge University Press},
  year      = {2018},
  note      = {Theorem numbers of the author's copy of the first edition, \url{https://www.math.uci.edu/~rvershyn/papers/HDP-book/HDP-1.pdf}}
}

@misc{goemans15,
  author       = {Michel X. Goemans},
  title        = {Chernoff bounds, and some applications},
  howpublished = {Lecture notes for 18.310, Massachusetts Institute of Technology, 21 February 2015, \url{https://math.mit.edu/~goemans/18310S15/chernoff-notes.pdf}},
  year         = {2015}
}

@inproceedings{cfs25,
  author    = {Cl{\'e}mence Chevignard and Pierre-Alain Fouque and Andr{\'e} Schrottenloher},
  title     = {Reducing the Number of Qubits in Quantum Factoring},
  booktitle = {Advances in Cryptology -- CRYPTO 2025, Part II},
  series    = {Lecture Notes in Computer Science},
  volume    = {16001},
  publisher = {Springer},
  pages     = {384--415},
  year      = {2025},
  doi       = {10.1007/978-3-032-01878-6_13},
  note      = {Full version: Cryptology ePrint Archive, Paper 2024/222; numbering and pages of the full version of 31 December 2025}
}

@misc{gidney25,
  author       = {Craig Gidney},
  title        = {How to factor 2048 bit {RSA} integers with less than a million noisy qubits},
  howpublished = {arXiv:2505.15917v1 [quant-ph]},
  year         = {2025}
}

@inproceedings{stv19,
  author    = {Srikanth Srinivasan and Utkarsh Tripathi and S. Venkitesh},
  title     = {On the Probabilistic Degrees of Symmetric {Boolean} Functions},
  booktitle = {39th IARCS Annual Conference on Foundations of Software Technology and Theoretical Computer Science (FSTTCS 2019)},
  series    = {LIPIcs},
  volume    = {150},
  pages     = {28:1--28:14},
  year      = {2019},
  doi       = {10.4230/LIPIcs.FSTTCS.2019.28},
  note      = {Full version: arXiv:1910.02465; numbering of the proceedings}
}

@inproceedings{gentry09,
  author    = {Craig Gentry},
  title     = {Fully Homomorphic Encryption Using Ideal Lattices},
  booktitle = {Proceedings of the 41st Annual {ACM} Symposium on Theory of Computing (STOC 2009)},
  publisher = {ACM},
  pages     = {169--178},
  year      = {2009},
  doi       = {10.1145/1536414.1536440}
}

@inproceedings{bv14,
  author    = {Zvika Brakerski and Vinod Vaikuntanathan},
  title     = {Lattice-Based {FHE} as Secure as {PKE}},
  booktitle = {Innovations in Theoretical Computer Science -- ITCS 2014},
  publisher = {ACM},
  pages     = {1--12},
  year      = {2014},
  doi       = {10.1145/2554797.2554799}
}

@inproceedings{ap14,
  author    = {Jacob {Alperin-Sheriff} and Chris Peikert},
  title     = {Faster Bootstrapping with Polynomial Error},
  booktitle = {Advances in Cryptology -- CRYPTO 2014, Part I},
  series    = {Lecture Notes in Computer Science},
  volume    = {8616},
  publisher = {Springer},
  pages     = {297--314},
  year      = {2014},
  doi       = {10.1007/978-3-662-44371-2_17}
}
\appendix
\section{Primes and samplers}\label{app:primes}

The scheme looks for primes in three places: Paillier primes of $t$ bits, the CRT primes of $\Pset$ in $[\mathsf y,2\mathsf y)$, and the small odd primes of $\Rset$ below $2\mathsf y'$. One elementary lower bound on the product of the primes in an interval $(\mathsf x,2\mathsf x]$ covers all three (\Cref{lem:dyadic-primes,lem:prime-counts}). It comes from Erd\H{o}s's proof of Bertrand's postulate \cite{erdos32}. \Cref{lem:samplers} then describes the samplers through which the algorithms draw their randomness, and bounds how often they fail. Finally, we describe how the reductions of \Cref{sec:p1-security,app:amplification} draw their randomness.

\begin{lemma}[Products of small primes]\label{lem:primorial}\leanref{lem:primorial}
For every integer $\mathsf x\ge1$, the product of the primes at most $\mathsf x$ is at most $4^{\mathsf x-1}$.
\end{lemma}

\begin{proof}
By strong induction on $\mathsf x$. For $\mathsf x=1$ the product is empty, and for $\mathsf x=2$ it is $2\le4$. For even $\mathsf x\ge4$, $\mathsf x$ is not prime and the claim follows from the case $\mathsf x-1$. For $\mathsf x=2\mathsf x'+1\ge3$, every prime $r$ with $\mathsf x'+1<r\le2\mathsf x'+1$ divides $\binom{2\mathsf x'+1}{\mathsf x'}$ (it divides the numerator of $(2\mathsf x'+1)!/(\mathsf x'!\,(\mathsf x'+1)!)$ but not the denominator), so their product, of distinct primes, divides it too and is at most $\binom{2\mathsf x'+1}{\mathsf x'}$; and $\binom{2\mathsf x'+1}{\mathsf x'}\le4^{\mathsf x'}$ (it and the equal term $\binom{2\mathsf x'+1}{\mathsf x'+1}$ together are at most $2^{2\mathsf x'+1}$). With the case $\mathsf x'+1<\mathsf x$, the product is at most $4^{\mathsf x'}\cdot4^{\mathsf x'}=4^{\mathsf x-1}$.
\end{proof}

\begin{lemma}[Primes in dyadic intervals]\label{lem:dyadic-primes}\leanref{lem:dyadic-primes}
For every integer $\mathsf x\ge3$, the product of the primes in $(\mathsf x,2\mathsf x]$ is at least $2^{2\mathsf x/3}/(2\mathsf x)^{\sqrt{2\mathsf x}+1}$.
\end{lemma}

\begin{proof}
Erd\H{o}s \cite[Section~3, inequality~(6), p.~197]{erdos32} shows, for every integer $\mathsf x\ge3$, by bounding $\binom{2\mathsf x}{\mathsf x}$ from below by $4^{\mathsf x}/(2\mathsf x)$ and from above prime by prime through Legendre's formula, that
\[
4^{\mathsf x}<(2\mathsf x)^{1+\sqrt{2\mathsf x}}\prod_{\sqrt{2\mathsf x}<r\le2\mathsf x/3}r\prod_{\mathsf x<r\le2\mathsf x}r ,
\]
the products being over primes $r$. By \Cref{lem:primorial} for $\lfloor2\mathsf x/3\rfloor\ge2$, the first product is at most $4^{2\mathsf x/3}$, and dividing gives the claim, since $4^{\mathsf x-2\mathsf x/3}=2^{2\mathsf x/3}$.
\end{proof}

In logarithms, the bound says that the product of the primes in $(\mathsf x,2\mathsf x]$ has logarithm at least $2\mathsf x/3-(\sqrt{2\mathsf x}+1)\log(2\mathsf x)$. This is the form we use.

\begin{lemma}[The prime searches]\label{lem:prime-counts}\leanref{lem:prime-counts}
Let $t\ge64$, and let $\Pset$, $\Rset$, $K_*$ and $T$ be given by items (2) and (3) of \Cref{def:params}, which depend on $\lambda$ only through $t$.
\begin{enumerate}[label=(\alph*)]
\item The interval $[2^{t-1},2^t)$ contains more than $2^{t-1}/(2t)$ primes.
\item The product of the primes of $\Pset$ exceeds $2^{4t(4t+\lceil\log(K_*+1)\rceil)}$; moreover $K<K_*$, and every $P\in\Pset$ is less than $K_*$.
\item The product of the primes of $\Rset$ exceeds $T$, and every $r\in\Rset$ is less than $65\log T$.
\end{enumerate}
In particular, test (3) of \Cref{def:setup-tests} passes whenever test (1) does.
\end{lemma}

\begin{proof}
\emph{(a)} Let $\mathsf x=2^{t-1}$. As $2^{t-1}$ and $2^t$ are not prime, the primes in $[2^{t-1},2^t)$ are those in $(\mathsf x,2\mathsf x]$; each is less than $2^t$, so by \Cref{lem:dyadic-primes} there are at least $\frac1t\big(\frac{2^t}3-(2^{t/2}+1)t\big)=\frac{2^t}{3t}-2^{t/2}-1$ of them. This exceeds $2^t/(4t)$, because $2^{t/2}\ge24t$ for $t\ge64$, so that $2^t/(12t)\ge2\cdot2^{t/2}>2^{t/2}+1$.

\emph{(b)} By definition $\mathsf y$ is a power of two with $4096t^2\le\mathsf y<8192t^2$, so $\sqrt{2\mathsf y}<128t$ and $\log(2\mathsf y)<14+2\log t\le t/2$ (as $t\ge64$). By \Cref{lem:dyadic-primes}, the primes in $[\mathsf y,2\mathsf y)$, which are those in $(\mathsf y,2\mathsf y]$, have a product whose logarithm is at least $2730t^2-(128t+1)t/2>2600t^2$. Since $K_*+1\le2^{15}t^2$, $\lceil\log(K_*+1)\rceil\le16+2\log t\le t/2$, so $4t(4t+\lceil\log(K_*+1)\rceil)\le18t^2$. So the search for $\Pset$ stops with a product above $2^{4t(4t+\lceil\log(K_*+1)\rceil)}$; every $P\in\Pset$ is less than $2\mathsf y<2^{14}t^2=K_*$, and $K\le\mathsf y<K_*$.

\emph{(c)} The number $T=4t(2\mathsf y-2)$ is non-decreasing in $t$, and at $t=64$ it is $2^{33}-512$; so $\log T>32$, and $T<8t\mathsf y<2^{16}t^3$. Let $\mathsf x=\lceil32\log T\rceil$, so that $64\log T\le2\mathsf x<64\log T+2$ and $2\mathsf x>2048$. The function $\mathsf z\mapsto(\sqrt{\mathsf z}+1)\log\mathsf z/\mathsf z=\log\mathsf z/\sqrt{\mathsf z}+\log\mathsf z/\mathsf z$ is decreasing for $\mathsf z\ge\mathrm e^2$ (both terms have negative derivative there), and at $\mathsf z=2048$ it is less than $46.26\cdot11/2048<1/4$; so $(\sqrt{2\mathsf x}+1)\log(2\mathsf x)<2\mathsf x/4$. By \Cref{lem:dyadic-primes}, the primes in $(\mathsf x,2\mathsf x]$, all odd, have a product whose logarithm is at least $2\mathsf x/3-2\mathsf x/4=2\mathsf x/12>\log T$. These primes are below $2\mathsf y'$, since $2\mathsf x<64\log T+2<128\log^2T\le\mathsf y'$; so the search for $\Rset$ stops with a product above $T$ at a prime at most $2\mathsf x<65\log T$.
\end{proof}

\paragraph{Samplers.} The algorithms draw their randomness from fair coins, through the samplers below. Each \emph{capped} sampler repeats a draw until it succeeds, but at most a fixed number of times, and then is \emph{exhausted}. We couple it with the \emph{exact} sampler that continues the same sequence of draws until it succeeds: the two return the same value unless the capped one is exhausted.

\begin{lemma}[Samplers]\label{lem:samplers}\leanref{lem:samplers}
Let $t\ge64$.
\begin{enumerate}[label=(\alph*)]
\item \emph{Paillier primes.} The prime sampler draws integers uniform in $[2^{t-1},2^t)$, at most $32t\lceil\log(\lambda+2)\rceil^2$ times, and returns the first one that the deterministic primality test of Agrawal, Kayal and Saxena \cite[Theorems~4.1 and~5.1]{aks04} accepts; for the second prime of a modulus it also rejects the first prime. Each draw succeeds with probability at least $1/(4t)$, so the sampler is exhausted with probability at most $\mathrm e^{-8\lceil\log(\lambda+2)\rceil^2}$. If neither sampler of a modulus $N=pq$ is exhausted, $(p,q)$ is uniform among ordered pairs of distinct primes in $[2^{t-1},2^t)$, as in \Cref{asm:dcr}.
\item \emph{Units.} The unit sampler for a modulus $N$ draws $4t$ fair bits, at most $128t^2$ times, and returns the first integer that is below $N^2$ and coprime to $N$; if exhausted, it returns $1$. Each draw succeeds with probability at least $1/64$, so it is exhausted with probability at most $\mathrm e^{-2t^2}$. It always returns a unit, and if not exhausted, a uniform one.
\item \emph{Field elements and lift coins.} For a prime $r<2^t$, the field sampler draws $\lceil\log r\rceil$ fair bits, at most $t^2$ times, and returns the first integer below $r$; if exhausted, it returns $0$. Each draw succeeds with probability greater than $1/2$, so it is exhausted with probability less than $2^{-t^2}$. Every $r\in\Rset$ is less than $2^t$, so the field sampler serves the entries of the matrices $\bA_r$, the uniform branch of $\Drep_{\tau_r}$, and the coins of the lifted reads.
\item \emph{Exact draws.} If test (6) holds, then $\tau_r$ is a power of two at most $1/16$, and the branch of $\Drep_{\tau_r}$ is drawn exactly from $\log(1/\tau_r)$ fair bits. Every bundle that the scheme produces has a power of two of lanes, so a uniform lane of it is selected exactly from fair bits.
\item \emph{Invertible matrices.} For an odd prime $r$ and $\mathsf r\ge1$, a uniform matrix in $\F_r^{\mathsf r\times{\mathsf r}}$ is invertible with probability greater than $1/2$; so a sampler that draws uniform matrices until one is invertible, at most $\mathsf N\ge1$ times, is exhausted with probability less than $2^{-\mathsf N}$.
\item \emph{Coupling.} Couple each capped sampler with its exact sampler as above. A run of an algorithm that makes at most $\mathsf m$ capped draws, each exhausted with probability at most $\mathfrak e$ conditional on everything computed before it, equals its run with exact draws except with probability at most $\mathsf m\mathfrak e$; so the two outputs are within statistical distance $\mathsf m\mathfrak e$.
\end{enumerate}
Consequently $\KeyGen(1^\lambda,1^L)$ of \Cref{cons:levelled} exhausts a prime sampler with probability at most $2(L+1)(\Gamma+1)\mathrm e^{-8\lceil\log(\lambda+2)\rceil^2}$.
\end{lemma}

\begin{proof}
\emph{(a)} By \Cref{lem:prime-counts}(a), an integer uniform in $[2^{t-1},2^t)$, drawn from $t-1$ fair bits, is a prime other than a given prime with probability greater than $1/(2t)-2^{1-t}\ge1/(4t)$; so $32tv^2$ draws all fail with probability at most $(1-1/(4t))^{32tv^2}\le\mathrm e^{-8v^2}$. The test of \cite[Theorem~4.1]{aks04} is exact, so an accepted draw is uniform among the eligible primes.

\emph{(b)} As $N\ge2^{2t-2}$, a draw is below $N^2$ with probability at least $1/16$, and is then uniform in $[0,N^2)$, where a fraction $(1-1/p)(1-1/q)\ge1/2$ is coprime to $N$; and $(63/64)^{128t^2}\le\mathrm e^{-2t^2}$.

\emph{(c)} A draw succeeds with probability $r/2^{\lceil\log r\rceil}>1/2$. By \Cref{lem:prime-counts}(c) and $t\ge64$, every $r\in\Rset$ is less than $65\log T<65(16+3\log t)<2^t$.

\emph{(d)} By definition $\tau_r$ is a power of two, at most $1/16$ by test (6), and the bundle sizes $1$, $\nu_L$ and $\nu$ are powers of two.

\emph{(e)} The $i$-th row of a uniform matrix lies in the span of the previous rows with probability at most $r^{i-1-\mathsf r}$, and $\sum_{i\le{\mathsf r}}r^{i-1-\mathsf r}<1/(r-1)\le1/2$.

\emph{(f)} By a union bound over the capped draws, in the order in which the run makes them and each conditional on everything before it, some draw is exhausted with probability at most $\mathsf m\mathfrak e$; outside this event the two runs coincide, and two random variables that coincide outside an event are within statistical distance its probability.

Finally, $\KeyGen$ samples $L+1+L\Gamma\le(L+1)(\Gamma+1)$ moduli, with two primes each.
\end{proof}

Part (e) bounds the rejection sampling of invertible matrices, which the security proof implements as in the next paragraph; the capped samplers enter it through (f), as a statistical distance bounded by the probabilities of exhaustion.

\paragraph{Sampling in reductions.}\phantomsection\label{app:sampling} The reductions of \Cref{sec:p1-security,app:amplification} are circuits with uniform random bits, for a dimension $n\ge16$. We describe them as drawing uniform elements of finite sets and biased coins, implemented as follows. A \emph{scalar draw}, of a uniform element of a set of $\mathfrak m\ge2$ elements (an element of $\F_r$ or of $\F_r\setminus\{0\}$, or an index), proposes $\lceil\log\mathfrak m\rceil$ fair bits and accepts if they encode a number below $\mathfrak m$, which happens with probability greater than $1/2$. A \emph{matrix draw}, of a uniform $\mathsf r\times{\mathsf r'}$ matrix of rank $\mathsf r$ with $\mathsf r\le{\mathsf r'}\le3n+1$, proposes a matrix whose entries are scalar draws and accepts if it has rank $\mathsf r$; with exact entries a proposal fails with probability at most $\sum_{i<\mathsf r}r^{i-\mathsf r'}<1/(r-1)\le1/2$, as in \Cref{lem:syndrome}(d). After $4n$ failed proposals a draw returns a fixed element. A \emph{biased coin} compares $n$ fair bits, read as an integer, with an integer cutoff below $2^n$ given by hardwired integers; its bias is the exact one rounded down to a multiple of $2^{-n}$. Couple each draw and coin with its exact version. A scalar draw differs from it only if all $4n$ proposals fail, with probability below $2^{-4n}$; a matrix draw only if this happens to one of its at most $4n(3n+1)^2$ entry draws or to its own proposals, with probability at most $(1+4n(3n+1)^2)2^{-4n}\le2^{-n}$, as $1+4n(3n+1)^2<2^{3n}$ for $n\ge16$; and a coin with probability at most $2^{-n}$. Each draw and each coin uses gates of its own (its comparisons), so a circuit $\mathcal C$ makes at most $|\mathcal C|$ draws, not counting the entry draws inside a matrix draw, and at most $|\mathcal C|$ coins. By a union bound over them, in the order in which they are made, its output is within statistical distance $2|\mathcal C|\cdot2^{-n}$ of its output with exact draws and coins. We analyse every reduction with exact draws and add this term at the end. Finally, the signed difference of the two acceptance probabilities of a circuit with random coins is the average, over its coins, of the signed differences with the coins fixed; so fixing the coins to a suitable value, with at most three more gates (for the constants), gives a deterministic circuit whose difference is at least as large in absolute value.

\section{The Boolean decryption circuit}\label{app:circuit}

This appendix proves \Cref{lem:dec-circuit}(b). The circuit decrypts each selected operand as Paillier decryption does, but over the integers: it selects the public numbers $c_i$ by the private bits, multiplies them, reduces the product modulo $N^2$ by a weighted sum, and compares the result with two public bounds. We build it from schoolbook multiplications, carry-lookahead additions and comparisons with public constants (\Cref{lem:adder,lem:multiplier}), count the decoder (\Cref{lem:decoder}) and a majority of $33$ bits (\Cref{lem:majority}), and arrange the result in levels as \Cref{def:slot} requires (\Cref{lem:levelize}). The numbers of levels and gates of \Cref{def:params}, $\Gamma=9\mathfrak f^3+1$ and $H=1201\,t\Lambda^3\Gamma$ with $\mathfrak f=\lceil\log(64(t+1))\rceil$, are the bounds that these counts give.

\paragraph{Setup.} In this appendix, apart from the circuits with levels of \Cref{def:slot}, the circuits are \emph{gadget circuits}: a gadget circuit $\mathcal C$ has input wires, two constant wires carrying $0$ and $1$, and $\NAND$ gates of fan-in two; its depth is the largest number of gates on any path, from an input or constant wire to any gate, and its \emph{gate count} $\mathrm{gc}(\mathcal C)$ is its number of gates, as for circuits with levels (\Cref{sec:p1-levelled-scheme}). With the constant wires counted as inputs, this depth is at least that of \Cref{sec:prelims}, which counts only the paths to the output, and equal to it for a gadget circuit with one output and a path from every gate to the output. A public bit is represented by the constant wire that carries it. A number $\mathfrak p\in[0,2^{\mathsf u})$ is represented by $\mathsf u$ wires carrying its bits $\mathfrak p_0,\dots,\mathfrak p_{\mathsf u-1}$, with $\mathfrak p=\sum_i\mathfrak p_i2^i$. We use the gadgets $\neg{\mathsf W}=\NAND(\mathsf W,\mathsf W)$ (one gate, depth $1$), $\mathsf W\wedge{\mathsf W}'=\neg\NAND(\mathsf W,\mathsf W')$ (two gates, depth $2$), $\mathsf W\vee{\mathsf W}'=\NAND(\neg{\mathsf W},\neg{\mathsf W}')$ (three gates, depth $2$) and $\mathsf W\oplus{\mathsf W}'=\NAND(\NAND(\mathsf W,\mathsf W''),\NAND(\mathsf W',\mathsf W''))$ with $\mathsf W''=\NAND(\mathsf W,\mathsf W')$ (four gates, depth $3$). Let $\Lambda=16t^2+1$; it will be the width of the decoder's product (\Cref{lem:decoder}).

\begin{lemma}[Levelling]\label{lem:levelize}\leanref{lem:levelize}
Let $\Gamma'\ge2$. A gadget circuit $\mathcal C_0$ with $\mathfrak n$ inputs, one output and depth at most $\Gamma'-1$ computes the same function as a circuit with $\Gamma'$ levels in the sense of \Cref{def:slot}, with $\mathfrak n$ inputs and gate count at most $(\mathrm{gc}(\mathcal C_0)+\mathfrak n+2)\Gamma'$, and such a circuit is computable from $\mathcal C_0$ and $\Gamma'$ in time polynomial in $\mathrm{gc}(\mathcal C_0)$, $\mathfrak n$ and $\Gamma'$.
\end{lemma}

\begin{proof}
First delete every gate from which there is no path to the output, as $\Eval$ does (\Cref{cons:levelled}). This changes neither the function nor the bounds on the depth and the gate count, and afterwards every gate other than the output is read by a gate. Place the inputs at level $0$, their identities and two constant gates for $0$ and $1$ at level $1$, and each gate one level above the highest of its inputs, between $2$ and $\Gamma'$, since its level is one more than the largest number of gates on a path to it; then copy each wire by a chain of at most $\Gamma'-1$ identity gates up to the level just below each gate that reads it (to level $\Gamma'$ for the output), which gives at most $(\mathfrak n+2)+\mathrm{gc}(\mathcal C_0)+(\Gamma'-1)(\mathrm{gc}(\mathcal C_0)+\mathfrak n+2)=(\mathrm{gc}(\mathcal C_0)+\mathfrak n+2)\Gamma'$ gates. The output, at the top of its chain, is the only wire at level $\Gamma'$: the wires at levels $0$ and $1$ lie below $\Gamma'\ge2$, every other gate lies below a gate that reads it, and every other chain ends below a gate that reads its wire. The construction is explicit (the deletion is a backward search from the output, the levels are computed in topological order, and the chains are written wire by wire), so the circuit is computable in time polynomial in $\mathrm{gc}(\mathcal C_0)$, $\mathfrak n$ and $\Gamma'$.
\end{proof}

\begin{lemma}[Addition and comparison]\label{lem:adder}\leanref{lem:adder}
Let $\mathsf u\ge1$.
\begin{enumerate}[label=(\alph*)]
\item There is a gadget circuit with inputs $\mathfrak p,\mathfrak q\in[0,2^{\mathsf u})$ that outputs the $\mathsf u+1$ bits of $\mathfrak p+\mathfrak q$, with gate count at most $3\mathsf u^2+10\mathsf u$ and depth at most $2\lceil\log\mathsf u\rceil+6$, and such a circuit is computable from $\mathsf u$ in time polynomial in $\mathsf u$.
\item For every integer $\mathsf{th}$ with $1\le\mathsf{th}\le2^{\mathsf u}$, there is a gadget circuit with input $\mathfrak p\in[0,2^{\mathsf u})$ that outputs $[\mathfrak p\ge\mathsf{th}]$, with the same bounds, and such a circuit is computable from $\mathsf u$ and $\mathsf{th}$ in time polynomial in $\mathsf u$.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{(a)} We use carry lookahead. Let $\mathsf g_i=\mathfrak p_i\wedge\mathfrak q_i$ and $\mathsf j_i=\mathfrak p_i\oplus\mathfrak q_i$ for $i<\mathsf u$, let $\mathsf c_0=0$ and $\mathsf c_{i+1}=\mathsf g_i\vee(\mathsf j_i\wedge\mathsf c_i)$, and let $\mathsf s_i=\mathsf j_i\oplus\mathsf c_i$. By \cite[Section~3, eq.~(1), and Section~4, Lemmas~1 and~2]{bk82}, $\mathfrak p+\mathfrak q=\sum_{i<\mathsf u}\mathsf s_i2^i+\mathsf c_{\mathsf u}2^{\mathsf u}$, and $\mathsf c_i$ is the first coordinate of $(\mathsf g_{i-1},\mathsf j_{i-1})\circ\dots\circ(\mathsf g_0,\mathsf j_0)$ for $1\le i\le\mathsf u$, where $(\mathsf G,\mathsf P)\circ(\mathsf G',\mathsf P')=(\mathsf G\vee(\mathsf P\wedge\mathsf G'),\,\mathsf P\wedge\mathsf P')$ is associative. By associativity, a balanced binary tree of $i-1$ applications of $\circ$ computes this product, with at most $\lceil\log i\rceil$ applications on every path (split the ordered list of the $i$ factors into its first $\lceil i/2\rceil$ and its last $\lfloor i/2\rfloor$ factors, and recurse). One application costs five gates and depth $2$: $\mathsf G\vee(\mathsf P\wedge\mathsf G')=\NAND(\neg\mathsf G,\NAND(\mathsf P,\mathsf G'))$, and $\mathsf P\wedge\mathsf P'$.

The circuit computes $\mathsf g_i,\mathsf j_i$ ($6\mathsf u$ gates, depth $3$), each carry $\mathsf c_1,\dots,\mathsf c_{\mathsf u}$ by its own tree (at most $5\sum_{i\le\mathsf u}(i-1)\le5\mathsf u^2/2$ gates, depth at most $2\lceil\log\mathsf u\rceil$), and $\mathsf s_0=\mathsf j_0$ and $\mathsf s_1,\dots,\mathsf s_{\mathsf u-1}$ ($4(\mathsf u-1)$ gates, depth $3$). This is at most $3\mathsf u^2+10\mathsf u$ gates and depth $2\lceil\log\mathsf u\rceil+6$.

\emph{(b)} Let $\mathfrak q=2^{\mathsf u}-\mathsf{th}\in[0,2^{\mathsf u})$, given by constant wires. Since $\mathfrak p+\mathfrak q<2^{\mathsf u+1}$, the top bit $\mathsf c_{\mathsf u}$ of $\mathfrak p+\mathfrak q$ is $[\mathfrak p+\mathfrak q\ge2^{\mathsf u}]=[\mathfrak p\ge\mathsf{th}]$. So the part of the circuit of (a) that computes $\mathsf c_{\mathsf u}$ suffices.

Both constructions are explicit (the gates of (a) are listed by loops over $i\le\mathsf u$ and over the nodes of the trees, and the constant wires of (b) carry the bits of $2^{\mathsf u}-\mathsf{th}$), so both circuits are computable in time polynomial in $\mathsf u$.
\end{proof}

\begin{lemma}[Multiplication]\label{lem:multiplier}\leanref{lem:multiplier}
Let $\mathsf u\ge8$. There is a gadget circuit with inputs $\mathfrak p,\mathfrak q\in[0,2^{\mathsf u})$ that outputs $\mathfrak p\mathfrak q\bmod2^{\mathsf u}$, with gate count at most $4\mathsf u^3$ and depth at most $2+\lceil\log\mathsf u\rceil(2\lceil\log\mathsf u\rceil+6)$, and such a circuit is computable from $\mathsf u$ in time polynomial in $\mathsf u$.
\end{lemma}

\begin{proof}
For $i<\mathsf u$, the row $\mathfrak y_i=\mathfrak p_i\mathfrak q2^i\bmod2^{\mathsf u}$ has as its bit $\mathfrak k$ the constant $0$ if $\mathfrak k<i$ and the conjunction $\mathfrak p_i\wedge\mathfrak q_{\mathfrak k-i}$ if $\mathfrak k\ge i$, at most $\mathsf u(\mathsf u+1)/2$ of them, of depth $2$. Since $\mathfrak p\mathfrak q\equiv\sum_{i<\mathsf u}\mathfrak y_i\pmod{2^{\mathsf u}}$, a balanced binary tree of $\mathsf u-1$ adders of \Cref{lem:adder}(a), each keeping the low $\mathsf u$ bits, outputs $\mathfrak p\mathfrak q\bmod2^{\mathsf u}$. Every path meets at most $\lceil\log\mathsf u\rceil$ adders, and the gate count is at most $\mathsf u(\mathsf u+1)+(\mathsf u-1)(3\mathsf u^2+10\mathsf u)\le4\mathsf u^3$, as $\mathsf u\ge8$. The construction is explicit, so it is computable in time polynomial in $\mathsf u$.
\end{proof}

\begin{lemma}[The decoder]\label{lem:decoder}\leanref{lem:decoder}
Let $t\ge64$, let $N$ be a modulus and $\mathbf c\in[0,N^2)^{4t}$. There is a gadget circuit with $4t$ inputs that computes $\mathrm{dec}_{N,\mathbf c}$ (\Cref{lem:dec-circuit}), with depth at most $8\lceil\log(64(t+1))\rceil^3$ and gate count at most $17t\Lambda^3$. It can be computed from $N$ and $\mathbf c$ in time polynomial in $t$.
\end{lemma}

\begin{proof}
Write $\mathfrak f=\lceil\log(64(t+1))\rceil$ and $\mathsf u_{\mathsf R}=4t+\lceil\log\Lambda\rceil$ in this proof, and let $\bx$ be the input. The circuit has four stages.

\emph{Selection.} For $i<4t$ let $\mathfrak s_i=c_i$ if $x_i=1$ and $\mathfrak s_i=1$ otherwise, as a number of $\Lambda$ bits. Its bit $\mathfrak k$ is the constant $0$ for $\mathfrak k\ge4t$, since $c_i<N^2<2^{4t}$; for $1\le\mathfrak k<4t$ it is $x_i$ or the constant $0$, according to bit $\mathfrak k$ of $c_i$; and bit $0$ is the constant $1$ or $\neg x_i$, according to bit $0$ of $c_i$. This takes at most $4t$ gates and depth $1$.

\emph{Product.} Multiply $\mathfrak s_0,\dots,\mathfrak s_{4t-1}$ by a balanced binary tree of $4t-1$ multipliers of width $\Lambda$ (\Cref{lem:multiplier}); every path meets at most $\lceil\log(4t)\rceil$ of them. Each node of the tree outputs the product of the $\mathfrak s_i$ below it modulo $2^\Lambda$. That product is less than $2^{4t\cdot4t}<2^\Lambda$, since there are at most $4t$ factors, each less than $2^{4t}$; so every node outputs the exact product, and the root outputs $X=\prod_ic_i^{x_i}$.

\emph{Reduction.} Let $\mathsf R=\sum_{\mathfrak k<\Lambda}X_{\mathfrak k}\res{2^{\mathfrak k}}{N^2}$, where $X_{\mathfrak k}$ is bit $\mathfrak k$ of $X$. The bits of the summand of $\mathfrak k$ are $X_{\mathfrak k}$ or the constant $0$, according to the bits of $\res{2^{\mathfrak k}}{N^2}$, so the summands need no gates. Since $\mathsf R\le\Lambda(N^2-1)<2^{\mathsf u_{\mathsf R}}$, a balanced binary tree of $\Lambda-1$ adders of \Cref{lem:adder}(a) of width $\mathsf u_{\mathsf R}$, each keeping $\mathsf u_{\mathsf R}$ bits, computes $\mathsf R$ exactly. Moreover $\mathsf R\equiv\sum_{\mathfrak k}X_{\mathfrak k}2^{\mathfrak k}=X\pmod{N^2}$.

\emph{Test.} For $\mathfrak z<\Lambda$ let $\mathrm{lo}_{\mathfrak z}=\mathfrak zN^2+1+N\lceil N/4\rceil$ and $\mathrm{hi}_{\mathfrak z}=\mathfrak zN^2+1+N\lfloor3N/4\rfloor$; both lie in $[1,2^{\mathsf u_{\mathsf R}})$ and $\mathrm{hi}_{\mathfrak z}+1\le\Lambda N^2\le2^{\mathsf u_{\mathsf R}}$. Compute $[\mathsf R\ge\mathrm{lo}_{\mathfrak z}]$ and $[\mathsf R\ge\mathrm{hi}_{\mathfrak z}+1]$ by \Cref{lem:adder}(b), then $\mathsf H_{\mathfrak z}=[\mathsf R\ge\mathrm{lo}_{\mathfrak z}]\wedge\neg[\mathsf R\ge\mathrm{hi}_{\mathfrak z}+1]$, and output the disjunction of $\mathsf H_0,\dots,\mathsf H_{\Lambda-1}$ by a balanced binary tree of $\Lambda-1$ disjunctions.

We claim that the output is $\mathrm{dec}_{N,\mathbf c}(\bx)$. It is $1$ if and only if $\mathrm{lo}_{\mathfrak z}\le\mathsf R\le\mathrm{hi}_{\mathfrak z}$ for some $\mathfrak z<\Lambda$. Since $1+N\lfloor3N/4\rfloor<N^2$, the interval $[\mathrm{lo}_{\mathfrak z},\mathrm{hi}_{\mathfrak z}]$ lies in $[\mathfrak zN^2,(\mathfrak z+1)N^2)$; so $\mathsf R$ lies in it only for $\mathfrak z=\lfloor\mathsf R/N^2\rfloor$, which is less than $\Lambda$, and then exactly when $1+N\lceil N/4\rceil\le\res{\mathsf R}{N^2}\le1+N\lfloor3N/4\rfloor$. As $\res{\mathsf R}{N^2}=\res{X}{N^2}$, this is the definition of $\mathrm{dec}_{N,\mathbf c}(\bx)$.

\emph{Depth and gate count.} Since $64(t+1)\le2^{\mathfrak f}$ and $2\mathfrak f\le t$ for $t\ge64$, we have $\Lambda\le16(t+1)^2\le2^{2\mathfrak f-8}$, $4t<2^{\mathfrak f-4}$ and $10\le\mathsf u_{\mathsf R}\le4t+2\mathfrak f\le5t<2^{\mathfrak f-3}$. So a multiplier of width $\Lambda$ has depth at most $2+(2\mathfrak f-8)(4\mathfrak f-10)\le8\mathfrak f^2$, and an adder or comparison of width $\mathsf u_{\mathsf R}$ has depth at most $2\mathfrak f$ and at most $4\mathsf u_{\mathsf R}^2\le100t^2$ gates (\Cref{lem:adder,lem:multiplier}). The four stages have depth at most $1$, $8\mathfrak f^2(\mathfrak f-4)$, $2\mathfrak f(2\mathfrak f-8)$ and $2\mathfrak f+3+2(2\mathfrak f-8)$, in total at most $8\mathfrak f^3$, and at most $4t$, $(4t-1)\cdot4\Lambda^3$, $(\Lambda-1)\cdot100t^2$ and $200t^2\Lambda+6\Lambda$ gates, in total at most $17t\Lambda^3$, as $\Lambda^2\ge256t^4$. All constants are computed from $N$ and $\mathbf c$, and the components by \Cref{lem:adder,lem:multiplier}, in time polynomial in $t$.
\end{proof}

\begin{lemma}[Majority of $33$ bits]\label{lem:majority}\leanref{lem:majority}
There is a gadget circuit with $33$ inputs that outputs their majority, with gate count at most $5544$ and depth at most $84$.
\end{lemma}

\begin{proof}
Read each input as a number of $6$ bits, padded with constant zeros. Add the $33$ numbers by a balanced binary tree of $32$ adders of \Cref{lem:adder}(a) of width $6$, keeping $6$ bits (every partial sum is at most $33<64$); every path meets at most $\lceil\log33\rceil=6$ of them. Then compare the sum with $17$ by \Cref{lem:adder}(b); the majority of $33$ bits is $1$ exactly when the sum is at least $17$. Each of the $33$ adders and comparisons has at most $3\cdot36+60=168$ gates and depth at most $2\lceil\log6\rceil+6=12$, so the gate count is at most $5544$ and the depth at most $7\cdot12=84$.
\end{proof}

\begin{proof}[Proof of \Cref{lem:dec-circuit}(b)]
Write $\mathfrak f=\lceil\log(64(t+1))\rceil$, as in \Cref{def:params}, so that $\Gamma=9\mathfrak f^3+1$, and note $\mathfrak f\ge13$ for $t\ge64$. For the NAND type, let $\mathcal C_0$ be the gadget circuit made of the $66$ decoders of \Cref{lem:decoder} for $\mathbf c^{(1)},\dots,\mathbf c^{(66)}$ on the same $4t$ inputs, the circuit of \Cref{lem:majority} on the outputs of the first $33$ decoders and another on those of the last $33$, and one $\NAND$ gate on the two majorities. It computes the function in the statement, has depth at most $8\mathfrak f^3+84+1\le9\mathfrak f^3=\Gamma-1$, and gate count
\[
\mathrm{gc}(\mathcal C_0)\le66\cdot17t\Lambda^3+2\cdot5544+1\le1200\,t\Lambda^3 .
\]
For the identity type, take $33$ decoders and one majority; the same bounds hold. By \Cref{lem:levelize} with $\Gamma'=\Gamma$ and $\mathfrak n=4t$, there is a circuit with $\Gamma$ levels and $4t$ inputs that computes the same function, with gate count at most
\[
(\mathrm{gc}(\mathcal C_0)+4t+2)\,\Gamma\le1201\,t\Lambda^3\,\Gamma=H .
\]
The construction takes time polynomial in $t$: the decoders by \Cref{lem:decoder}, the fixed circuits of \Cref{lem:majority} in constant time, and the levelling by \Cref{lem:levelize}, since $\mathrm{gc}(\mathcal C_0)$, $4t$ and $\Gamma$ are polynomial in $t$.
\end{proof}

\section{Parameters and running time}\label{app:params}

This appendix proves \Cref{lem:param-asymptotics}, which shows by orders of growth that the parameter tests fail for only finitely many $\lambda$, and then the running-time bounds of \Cref{lem:slot-cost,lem:efficiency,lem:closed-efficiency}. As in \Cref{def:params}, $v=\lceil\log(\lambda+2)\rceil$, so that $v=\Theta(\log\lambda)$ and $\log v=\Theta(\log\log\lambda)$; all parameters depend on $\lambda$ only through $v$.

\begin{proof}[Proof of \Cref{lem:param-asymptotics}]
All bounds are for $\lambda\to\infty$ and uniform in $r\in\Rset$; as in the statement, the constants implicit in $O$, $\Theta$ and $o$, and the values of $\lambda$ beyond which the bounds hold, depend on the template, but not on $\lambda$ or $r$. We take $\lambda$ so large that $t\ge64$.

\emph{(a)} By definition $v^\theta\le t\le v^\theta+1$. Since $T<2^{16}t^3$, \Cref{lem:prime-counts}(c) gives $r<65\log T=O(\log v)$ for every $r\in\Rset$, and $|\Rset|$ is at most the largest $r$. By definition $2\lceil v^\alpha\rceil\le n_*<4\lceil v^\alpha\rceil$, and $n_r=n_*+i$ with $i<|\Rset|$, so $n_r=\Theta(v^\alpha)$. By definition $\frac r{r-1}n_r^{-\delta'}\le\tau_r<\frac{2r}{r-1}n_r^{-\delta'}\le3n_r^{-\delta'}$, so $d_r\tau_r=\Theta(n_r^{1-\delta'})=\Theta(v^{\alpha(1-\delta')})$; and $w_r$, which lies between $\frac43d_r\tau_r$ and $2d_r\tau_r+1$, has the same order. Next, $V\le|\Rset|\cdot\max_rd_r\cdot\max_rr=O(v^\alpha\log^2v)$. The numbers $K_*$, $B_0$ and $H$ are polynomial in $t$, so $\lceil\log\Xi\rceil=O(\log v)$ and $\log(B_0+1)=O(\log v)$, while $\Gamma=9\lceil\log(64(t+1))\rceil^3+1=O(\log^3v)$. Hence $W_r=O(r\sqrt{w_r\log v})=O(v^{\alpha(1-\delta')/2}\log^{3/2}v)$, and $g_r\le4W_r$.

\emph{(b)} Test (5) holds for every $\lambda$: since $\alpha\ge\theta$ and $v\ge1$, we have $2n_r+1\ge2n_*+1\ge4\lceil v^\alpha\rceil+1>4\lceil v^\theta\rceil=4t$. Test (3) holds whenever test (1) does, by \Cref{lem:prime-counts}. The other tests hold for all sufficiently large $\lambda$, by (a):
\begin{itemize}
\item (1), (2) and (8): $t\ge v$ tends to infinity, while $K_*=2^{14}t^2$ is polynomial in $t$, and $2^{t-1}$ and $N_*^2=2^{4t-4}$ are exponential in $t$;
\item (4): $|\Rset|=O(\log v)$, while $n_*\ge2v^\alpha$;
\item (6): $\tau_r<3n_r^{-\delta'}=O(v^{-\alpha\delta'})$ tends to $0$, because $\delta'>0$;
\item (7): each of the $|\Rset|=O(\log v)$ terms is at most $g_r\lceil\log(3d_r(r-1))\rceil=O(v^{\alpha(1-\delta')/2}\log^{5/2}v)$, so the left side is $O(v^{\alpha(1-\delta')/2}\log^{7/2}v)=o(v)$, because $\alpha(1-\delta')<2$;
\item (9): $K_*<N_*$ eventually. When test (7) holds, $J\le2^v$ (the first claim of \Cref{lem:admissible} and test (7)), so $\lceil\log(J+K_*^2+2)\rceil\le v+O(\log v)$; with $(\Gamma+1)\lceil\log(B_0+1)\rceil=O(\log^4v)$, the left side of test (9) is at most $v+O(\log^4v)$, which is less than $2v-2\le2t-2$ eventually;
\item (10): $3HK_*V=2^{O(\log v)}$, while $2^{t^2}\ge2^{v^2}$.
\end{itemize}

\emph{(c)} For $v\ge2$ we have $2t-2\ge2v^\theta-2\ge v^\theta$, so $(2t-2)^{\epsD}\ge v^{\theta\epsD}$, and $\theta\epsD>1$. Next $n_r\ge2v^\alpha$ and $n_r^{\epsL}\ge v^{\alpha\epsL}$, with $\alpha>1$ (since $\alpha(1-\delta)>1$) and $\alpha\epsL>1$. Finally $d_r\tau_r\ge4n_r\cdot\frac r{r-1}n_r^{-\delta'}\ge4n_r^{1-\delta'}\ge4v^{\alpha(1-\delta')}$, and $\alpha(1-\delta')\ge\alpha(1-\delta)>1$. So each of the four ratios is at least a power of $\log\lambda$ greater than $1$, divided by $\log\lambda$, and tends to infinity. Moreover $r=O(\log v)$ while $\log^2n_r\ge(\alpha\log v)^2$, so $r\le\log^2n_r$ for all sufficiently large $\lambda$.
\end{proof}

\paragraph{Running time.} We prove the two running-time lemmas of \Cref{sec:p1-levelled-correct}, and then \Cref{lem:closed-efficiency}. Two facts about the dictionary keep the computation small. Every subset of a set in $\mathcal I$ is in $\mathcal I$ (the remark after \Cref{def:dictionary}), so for $I\in\mathcal I$ the $2^{|I|}$ subsets of $I$ are distinct elements of $\mathcal I$, and $2^{|I|}\le J$. And the coefficients of a product at the sets of $\mathcal I$ are computed from those of its factors at the sets of $\mathcal I$ (\Cref{lem:poly}(c)); so the evaluator never forms coefficients outside $\mathcal I$. In the rest of this appendix, a number is \emph{small} if it is at most a polynomial in $v$ that depends only on the template.

\paragraph{Sizes.} Let the parameter tests pass at $\lambda$. By \Cref{def:params}, $t\le v^\theta+1$, $K\le K_*$, $T$, $|\Rset|$, every $r\in\Rset$ (below $2\mathsf y'$), every $d_r$, $V$, every $w_r$ (at most $2d_r+1$, as $\tau_r<1/8$) and every $W_r$ are small. The moduli and $Q$ are not small, but their bit lengths are: $\log N,\log N'<2t$ and $\log Q<K\log K_*$. Finally $J\le2^v<2(\lambda+2)$ (\Cref{lem:admissible}), and every set of $\mathcal I$ has at most $\sum_rg_r\le v$ elements, by test (7).

\begin{lemma}[Bit lengths in a slot]\label{lem:slot-bits}\leanref{lem:slot-bits}
Let the parameter tests pass at $\lambda$, and fix a transition key from $N$ to $N'$ and a slot (\Cref{def:slot}), with any lift coins. Every coefficient that the slot computes, at the sets of $\mathcal I$ (\Cref{lem:poly}(c)), is an integer of bit length at most a polynomial in $v$ that depends only on the template, except those of $\Psi$, which are such integers divided by $2N^4$.
\end{lemma}

\begin{proof}
We use the paragraph on sizes. The values of $\chi_{r,s}$ that it uses have small bit length: they are taken at integers $\mathfrak v$ with $|\mathfrak v|\le(r-1)(1+d_r(r-1))$, where $|\chi_{r,s}(\mathfrak v)|\le(2W_r+1)2^{2W_r}(|\mathfrak v|+3W_r)^{2W_r}$ (the paragraph after \Cref{lem:residue-poly}). Möbius inversion over at most $2^{|I|}\le J\le2^v$ points adds at most $v$ bits; so the coefficients of the residue polynomials have small bit length. A product of two polynomials whose coefficients have bit lengths at most $\mathsf B_1$ and $\mathsf B_2$ has, at each set of $\mathcal I$, a sum of at most $J^2$ products, of bit length at most $\mathsf B_1+\mathsf B_2+2v+2$. So each term $\mathrm{tab}_P(s)\prod_{r\in\Rset}\chi_{r,\res sr}(Y_{P,r})$ of \Cref{def:decryption-poly}, a product of $|\Rset|$ residue polynomials and an integer below $N^2<2^{4t}$, has coefficients of small bit length; $\Phi_c$, the sum of $K(T+1)$ such terms and one integer below $N^2$, adds at most $\lceil\log(K(T+1)+1)\rceil$ bits. Finally, $2N^4\Psi$ has integer coefficients of small bit length: it is $N^4-4\Phi_{c_1}\Phi_{c_2}$ for a NAND slot, which takes one more product, $2N^2\Phi_c$ for an identity slot, and $N^4b$ for a constant slot.
\end{proof}

\begin{proof}[Proof of \Cref{lem:slot-cost}]
The coefficients at the sets of $\mathcal I$ of the residue polynomials of a lifted read cost the same for every $\bomega\in\F_r^{4t}$, and for $\bomega=\bomega_P\bmod r$ they are part of the computation of the coefficients at the sets of $\mathcal I$ of a decryption polynomial (\Cref{def:decryption-poly}), which are part of the computation of a slot; so it suffices to bound a slot. By \Cref{lem:poly}(c), the slot computes every product with the coefficients at the sets of $\mathcal I$ only.

\emph{Operations.} For each operand the slot computes the $4t$ powers $c_i$ modulo $N^2$, the representatives of \Cref{lem:rep} (at most $K+1$ candidates for each, each tested against the $K$ primes of $\Pset$) and the checksum weights; for each $P\in\Pset$ a generator, the logarithm table of $\F_P^*$ and the $T+1$ table entries, which are integers below $N^2$; this takes time polynomial in $v$. It draws (or reads) its lift coins, each with at most $t^2$ draws of $\lceil\log r\rceil$ fair bits. It forms at most $2K\sum_{r\in\Rset}r$ residue polynomials, each with at most $J$ coefficients, each from at most $J$ values of some $\chi_{r,s}$ by Möbius inversion, so at most $J^2\le4(\lambda+2)^2$ values, each of which takes $O(W_r^2)$ operations on integers of small bit length by the defining formula; and from them at most $2K(T+1)|\Rset|+1$ products and $2K(T+2)$ sums of polynomials (\Cref{def:decryption-poly,def:slot}). Each product takes at most $J^2$ multiplications of coefficients and unions of sets of at most $v$ indicator variables, a test of each union for membership in $\mathcal I$, and $O(J^2\log J)$ comparisons to collect equal sets. Finally, for each of the $J$ sets $I\in\mathcal I$, it rounds $N'\psi_I$ to the nearest integer by one division of integers, reduces it modulo $N'$, and raises $\Enc_{N'}(z_I)$ to this exponent below $N'<2^{2t}$ modulo $N'^2$ by repeated squaring. Every step is an operation on integers of small bit length (\Cref{lem:slot-bits} and the paragraph on sizes), and there are at most a polynomial in $\lambda$ of them; so the slot takes time polynomial in $\lambda$, for a polynomial that depends only on the template.
\end{proof}

\begin{lemma}[Computing the parameters]\label{lem:param-cost}\leanref{lem:param-cost}
Fix a template. The integers $t$, $K_*$, $T$, $\mathsf y$, $\mathsf y'$, $|\Rset|$, every $r\in\Rset$, $n_*$, every $n_r$, $d_r$, $w_r$ and $W_r$, $V$, $\Gamma$, $H$, $B_0$ and $\nu$ are at most a polynomial in $v$, and $\nu_L\le8192(L+v^2+1)$ for every $L$. Given $1^v$, the parameter tests and every parameter except $\nu_L$ and the dictionary $\mathcal I$ itself (but not its size $J$, which is computed) can be computed in time polynomial in $v$.
\end{lemma}

\begin{proof}
The bounds are immediate from \Cref{def:params}: $t\le v^\theta+1$, every prime of $\Rset$ is below $2\mathsf y'$, $\tau_r\le2$ (as $\frac r{r-1}n_r^{-\delta'}\le\frac32$) and so $w_r\le4d_r+1$, and every other quantity is a polynomial or a power of two rounded up from one.

Computing $\lceil v^\theta\rceil$ and $\lceil v^\alpha\rceil$ for rational exponents takes integer powers and roots; $\tau_r$ takes integer comparisons, $W_r$ an integer square root, and $\Pset$ and $\Rset$ an enumeration of the integers below $2\mathsf y$ and $2\mathsf y'$. The number $J$ is the product over $r\in\Rset$ of $\sum_{j\le g_r}\binom{d_r}j(r-1)^j$ (\Cref{lem:dictionary-count}), each a sum of at most $d_r+1$ terms that counts a subset of $\F_r^{d_r}$, so of at most $d_r\lceil\log r\rceil+1$ bits. Each test is then a comparison of integers of polynomial bit length, after clearing denominators (test (10) after multiplication by $2^{t^2}$), or of ceilings of logarithms of rational numbers of polynomial bit length (test (7)). All of this takes time polynomial in $v$, and so does fixing a generator and the logarithm table of $\F_P^*$ for every $P\in\Pset$ by enumeration.
\end{proof}

\begin{lemma}[Cost of one lane]\label{lem:lane-cost}\leanref{lem:lane-cost}
Let the parameter tests pass at $\lambda$. In $\Eval$ of \Cref{cons:levelled}, on an evaluation key of a well-formed key, one run of the procedure \textbf{Lane} takes time polynomial in $\lambda$, for a polynomial that depends only on the template.
\end{lemma}

\begin{proof}
A lane selects at most $66$ lanes, each uniform among the lanes of an operand bundle, whose number is $1$ or $\nu_L$, a power of two. The input of $\Eval$ contains $1^\lambda$ and the $L+1$ boundary moduli, so $\log\nu_L\le\log(8192(L+v^2+1))$ is at most a constant times the word length, and each selection reads a bounded number of words of fair bits (\Cref{sec:prelims}). The lane then computes $4t$ squarings for each of its at most $66$ selected units, builds $\mathcal L$ in time polynomial in $t$ (\Cref{lem:dec-circuit}), and runs at most $H$ slots, each in time polynomial in $\lambda$ (\Cref{lem:slot-cost}, with the capped field sampler of \Cref{lem:samplers}(c)).
\end{proof}

\begin{proof}[Proof of \Cref{lem:efficiency}]
By \Cref{lem:param-cost}, the integers listed there are at most a polynomial in $v$, $\nu_L\le8192(L+v^2+1)$, and given $1^v$, the parameter tests and all parameters except $\nu_L$ and $\mathcal I$ take time polynomial in $v$; every algorithm obtains $v$ by reading $1^\lambda$, in time $O(\lambda)$. On the ordinary branch, moreover, $J<2(\lambda+2)$ (\Cref{lem:admissible}).

\emph{KeyGen, Enc, Dec.} $\KeyGen$ samples $L+1+L\Gamma$ moduli, each with at most $2\cdot32tv^2$ primality tests in time polynomial in $t$ \cite[Theorem~5.1]{aks04}; it computes $4tL$ encrypted key bits; and each of its $L\Gamma$ transition keys has $|\Rset|$ matrices and vectors of at most $4t(d_r+1)\lceil\log r\rceil$ bits and $J$ encryptions of $4t$ bits, each computed with at most $128t^2$ unit draws. It enumerates $\mathcal I$, choosing for each $r$ a set of at most $g_r$ coordinates and a non-zero element of $\F_r$ for each, in time polynomial in $J$ and $v$, and each $z_I(\bff)$ is a product of at most $v$ indicator bits. So $\KeyGen$ takes time, and $\evk$ has length, at most $(L+1)$ times a polynomial in $\lambda$. $\Enc$ computes one encryption, and $\Dec$ computes $D_N$ and $\nu$ exponentiations modulo $N^2$; with the reading of $1^\lambda$, each takes time polynomial in $\lambda$.

\emph{Eval.} $\Eval$ reads at most the first $4t$ bits of each input word, whose length is given (\Cref{sec:prelims}), in time $O(t)$ per word, so $O(|C|t)$ in all. On the clear branch and with a dummy key, $\Eval$ does not read $L$ (\Cref{cons:levelled}): it evaluates $C$ in the clear on the first bits of its input words, or writes $4t\nu$ zeros, in time at most $|C|$ times a polynomial in $\lambda$, with the reading of $1^\lambda$ and $C$. Otherwise the evaluation key is that of a well-formed key. Then $\Eval$ keeps the first $4t$ bits of each input word and reduces them modulo $M_0^2$, $C'$ has at most $(L+1)|C|$ nodes, since every input wire and gate of $C$ gets one chain of at most $L$ identity nodes, and every node has at most $\nu_L$ lanes. Each lane takes time polynomial in $\lambda$ (\Cref{lem:lane-cost}). Reading $\evk$, which has at most $(L+1)\pi_3(\lambda)$ bits, and $C$, pruning $C$ by a backward search from its output and computing the layers and chains of $C'$ take time at most $(L+1)|C|$ times a polynomial in $\lambda$. Hence $\Eval$ takes time at most $(L+1)|C|\cdot8192(L+v^2+1)\le(L+1)^2|C|\cdot8192(v^2+1)$ times a polynomial in $\lambda$.
\end{proof}

\begin{proof}[Proof of \Cref{lem:closed-efficiency}]
At every $\lambda$, each algorithm first reads $1^\lambda$, in time $O(\lambda)$, and computes the parameters and the parameter tests. These are the parameters and tests of \Cref{def:params,def:setup-tests}, and apart from $\nu_{L_\sigma}$, which only $\Eval$ uses, and the dictionary $\mathcal I$, which $\KeyGen$ and $\Eval$ enumerate once the tests pass, they take time polynomial in $v$ (\Cref{lem:efficiency}). On the clear branch, $\KeyGen$, $\Enc$ and $\Dec$ then take time $O(1)$, and $\Eval$ reads $C$ and the first bit of each input word and evaluates $C$, in time $O(|C|)$. On the ordinary branch, $\KeyGen$ draws its two primes with at most $2\cdot32tv^2$ primality tests of $t$-bit integers (\Cref{lem:samplers}(a)), each in time polynomial in $t$ \cite[Theorem~5.1]{aks04}, and at most $(4t+1)V$ field elements, each with at most $t^2$ attempts (\Cref{lem:samplers}(c)), and the branch bits of the masks (\Cref{lem:samplers}(d)); it computes $\bx$, with one inverse modulo $N$, and the vectors $\by_r$. Only then, after the tests have passed, does it enumerate $\mathcal I$, which has $J\le2^v<2(\lambda+2)$ elements (\Cref{lem:admissible}), by choosing for each $r$ at most $g_r$ coordinates and a non-zero value for each, in time polynomial in $J$ and $v$; it computes each $z_I(\bff)$, a product of at most $\sum_rg_r$ indicator bits, and $J$ encryptions, each with at most $128t^2$ unit draws (\Cref{lem:samplers}(b)). $\Enc$ computes one encryption; $\Dec$ reads at most $4t\nu+1$ bits of its input, tests at most $\nu$ entries for being units, computes $D_N$ and makes at most $\nu$ exponentiations modulo $N^2$; with dummy keys, $\Enc$, $\Eval$ and $\Dec$ output $4t$ zeros, $4t\nu$ zeros and $0$. Powers modulo $N^2$ take polynomially many steps by repeated squaring, and inverses modulo $N$ by Euclid's algorithm. So all three run in time $\poly(\lambda)$. If $\KeyGen$ did not output dummy keys, $\evk$ has $4t+\sum_r4t(d_r+1)\lceil\log r\rceil+4tJ=\poly(\lambda)$ bits; a dummy $\evk$ is $0$. None of these depends on a circuit or a depth: the scheme has no depth parameter. $\Eval$ reads $\evk$, of $\poly(\lambda)$ bits, the circuit $C$, in $O(|C|)$ steps (\Cref{sec:prelims}), and at most $4t\nu+1$ bits of each of its $\ell\le|C|$ input words, where $|C|$ counts gates and input wires; it checks these words in time $|C|\poly(\lambda)$. A depth-first search from the output wire along the wires that gates read visits exactly the gates on which the output depends, and its postorder, followed by the appended gate, is a topological order; so finding and numbering the $\sigma\le|C|+1$ gates takes time $O(|C|)$, and $\nu_{L_\sigma}$ is then computed in time polynomial in $\log|C|$ and $v$. Each gate has at most $\nu_{L_\sigma}=O(\log|C|+\log^2\lambda)$ lanes. A lane prepares at most $66$ operands, computes $4t$ derived encryptions and runs at most $H$ slots. Preparing an operand (computing $\res{Q^{-1}}{N}$, one exponentiation and $4t$ squarings modulo $N^2$) and building the circuit (\Cref{lem:dec-circuit}(b)) take time polynomial in $t$; one read and one slot take time $\poly(\lambda)$ (\Cref{lem:slot-cost}), and so does a derived encryption, which is one read followed by a product of at most $J$ powers. So $\Eval$ runs in time $\poly(\lambda,|C|)$, for one polynomial.
\end{proof}

\providecommand{\acc}{\mathrm{acc}}

\section{LPN with constant advantage suffices}\label{app:amplification}

In this appendix we prove \Cref{lem:mask-hybrid} under \Cref{asm:lpn} as stated, whose advantage bound is the constant $1/2$. As in the proof under \Cref{asm:lpn-strong} in \Cref{sec:p1-sec-hybrids}, we reduce to LPN in its syndrome form; but now an adversary with an inverse-polynomial gap must be turned into one with advantage above $1/2$, from one batch of $\poly(n)$ samples. The parameters, the facts \ref{it:sec-tests}-\ref{it:sec-ratios} and the replacement noise are those of \Cref{sec:p1-sec-setup}. \Cref{app:amp-prefix} defines the prefix experiment, states the prefix lemma (\Cref{lem:prefix}) and derives \Cref{lem:mask-hybrid} from it; \Cref{app:amp-proof} proves the prefix lemma.

\subsection{The prefix experiment}\label{app:amp-prefix}

In this appendix we fix one prime $r$, drop the index $r$, and write $n$, $d=4n+1$, $d_0=2n+1$ and $\tau$, with $0\le\tau\le1$, and $\bar\tau=(1-1/r)\tau$. Vectors and matrices are over $\F_r$.

\paragraph{The prefix experiment.} Let $\bB$ be uniform in $\F_r^{d_0\times d}$, $\bu$ uniform in $\F_r^{d_0}$ and $\bff$ of law $\Drep_\tau^d$, all independent. Let $\mathcal A$ be a circuit with random coins that maps $\F_r^{d_0\times d}\times\F_r^{d_0}$ to $\{0,1\}$. Write
\[
\acc_*=\Pr[\mathcal A(\bB,\bu)=1],\qquad\acc(\bff)=\Pr[\mathcal A(\bB,\bB\bff)=1]\ \ \text{for a fixed }\bff\in\F_r^d,
\]
where the probabilities are over $\bB$, $\bu$ and the coins of $\mathcal A$. The \emph{gap} of $\mathcal A$ is $|\mathbb E_{\bff\sim\Drep_\tau^d}\acc(\bff)-\acc_*|$, the advantage with which it tells $(\bB,\bB\bff)$ from $(\bB,\bu)$. The pair $(\bB,\bB\bff)$ is LPN in its syndrome form, with $\bff$ in the role of the noise. In their \emph{ideal unclipped law}, that is, with exact draws and without the weight cap $w_r$ of \Cref{cons:levelled}, the masked exponents of the scheme have the law of its first $4t$ rows, translated by $\bx$, since $4t\le d_0$. With the cap and exact draws they have this law except on the event that the weight of the mask exceeds $w_r$, where the cap replaces the mask by $\mathbf 0$; this event has negligible probability by \Cref{lem:weight-cap}. For $\varepsilon\in(0,1]$, a word $\bff\in\F_r^d$ is \emph{revealing} if $|\acc(\bff)-\acc_*|\ge{\varepsilon}/2$, and \emph{light} if $\wt(\bff)\le d/4$. For a matrix $\mathbf X$ with $d$ columns and $i\in\{1,\dots,d\}$, $\mathbf X^{(i)}$ denotes $\mathbf X$ with its $i$-th column replaced by an independent uniform column, and $\acc_i(\bff)=\Pr[\mathcal A(\bB^{(i)},\bB\bff)=1]$.

\begin{lemma}[Prefix lemma]\label{lem:prefix}\leanref{lem:prefix}
Let $(\alpha,\theta,\delta')$ be a template for $(\epsD,\delta,\epsL)$, and assume \Cref{asm:lpn} with time exponent $\epsL$ and noise exponent $\delta$. For each $\lambda$ at which the parameter tests pass, let $r_\lambda\in\Rset$, with the parameters $n=n_{r_\lambda}$, $d=d_{r_\lambda}$, $d_0=2n+1$ and $\tau=\tau_{r_\lambda}$, and let $\mathcal A_\lambda$ be a circuit with random coins, of size polynomial in $\lambda$, that maps $\F_{r_\lambda}^{d_0\times d}\times\F_{r_\lambda}^{d_0}$ to $\{0,1\}$. Let the gap of $\mathcal A_\lambda$ in the prefix experiment,
\[
\big|\Pr[\mathcal A_\lambda(\bB,\bB\bff)=1]-\Pr[\mathcal A_\lambda(\bB,\bu)=1]\big|,
\]
be defined as $0$ at every $\lambda$ at which a parameter test fails. Then the gap is negligible in $\lambda$.
\end{lemma}

\begin{proof}[Proof of \Cref{lem:mask-hybrid} under \Cref{asm:lpn}]
Let the parameter tests pass at $\lambda$ (elsewhere the difference is $0$). Write $d=d_r$, $\tau=\tau_r$ and $d_0=2n_r+1$; by the parameter test $4t\le2n_r+1$, $4t\le d_0$. Let $\bff$ have law $\Drep_\tau^d$, so that the vector $\bff_r$ of the lemma equals $\bff$ unless $\wt(\bff)>w_r$. The last claim of the lemma, about this event, is \Cref{lem:weight-cap}, which uses no assumption.

Let $\mathcal A'_\lambda$ be the following circuit for the prefix experiment at $r$. On input $(\bB,\mathbf o')$, it runs $\mathsf{Sim}_\lambda$ to get $(\mathsf{aux},\bx)$, lets $\bA$ and $\mathbf o''$ be the first $4t$ rows of $\bB$ and of $\mathbf o'$, and outputs $\mathcal A_\lambda(\mathsf{aux},\bA,\mathbf o''+\bx)$. If $(\bB,\mathbf o')=(\bB,\bB\bff)$, then $(\bA,\mathbf o'')=(\bA,\bA\bff)$ with $\bA$ uniform in $\F_r^{4t\times d}$, so $\mathcal A'_\lambda$ runs $\mathcal A_\lambda$ on $(\mathsf{aux},\bA,\bA\bff+\bx)$. If $(\bB,\mathbf o')=(\bB,\bu')$ with $\bu'$ uniform, then $\mathbf o''+\bx$ is uniform and independent of $(\mathsf{aux},\bA)$, so $\mathcal A'_\lambda$ runs $\mathcal A_\lambda$ on an input with the law of $(\mathsf{aux},\bA_r,\bu)$. Hence the difference in the lemma is at most the gap of $\mathcal A'_\lambda$ plus $\Pr[\wt(\bff)>w_r]$. The circuits $\mathcal A'_\lambda$ have size polynomial in $\lambda$, so their gap, $0$ where a parameter test fails, is negligible by \Cref{lem:prefix}.
\end{proof}

\subsection{Proof of the prefix lemma}\label{app:amp-proof}

We prove the prefix lemma by contradiction: from a circuit with gap at least $\varepsilon=1/\pi_1(\lambda)$ in the prefix experiment, for a fixed polynomial $\pi_1$, we build a circuit $\mathcal B$ that tells one batch of $m=(2n)^8$ LPN samples from uniform with advantage above $1/2$ (\Cref{cons:amplifier,lem:amplification}). The circuit runs about $16/\varepsilon$ trials on the same batch, since $1/\varepsilon$ can be super-polynomial in $n$ while the assumption gives only $\poly(n)$ samples. Each trial turns $d$ samples into one syndrome of their noise (\Cref{lem:syndrome}), reads off the noise when it is a revealing and light word (\Cref{lem:column-test,lem:support-test}), and solves for a candidate secret, which is accepted only if it explains half of the batch, which uniform labels allow only with probability at most $r^n\mathrm e^{-m/18}$ (\Cref{lem:validation}). Two different averages enter, with different independence arguments: the support test averages over random compressions of one syndrome, whose variance \Cref{lem:compression-variance} bounds; and the trials draw their samples from one batch, which costs at most a constant factor in the probability of each noise word (\Cref{lem:batch-reuse}). We give the column test and the support test with its variance bound first, then the reuse of the batch and the validation, and finally the amplifier and the proof of \Cref{lem:prefix}.

The test of one coordinate goes back to Blum, Furst, Kearns and Lipton \cite{bfkl93}; the amplification is related to the reductions of \cite{aik09,kss10,mm11}.

\paragraph{How the proof uses the one batch.} \Cref{tab:amp-batch} lists, for each step of the amplifier (\Cref{cons:amplifier}), what it reads of the batch $(\bA,\mathbf o)$, what the proof of \Cref{lem:amplification} conditions on when it analyses the step, and which independence it uses. \Cref{lem:column-test,lem:compression-variance} concern the prefix experiment and uniform matrices, and read no samples. The events are those of the proof of \Cref{lem:amplification}: $\mathcal E_{\mathrm{emp}}$, that the noise $\be'$ of the batch after the top-up has weight within $\bar\tau m/(16d)$ of its mean $\bar\tau m$; $\mathcal E_{\mathrm{ref}}$, that the estimate $\widehat\acc_*$ of the reference step is within $\varepsilon/16$ of $\acc_*$; and $\mathcal G_{\mathfrak t}$, that the word of trial $\mathfrak t$, the noise of its $d$ samples times its multipliers, is revealing and light. Different trials may read the same samples. The only independence between trials that the proof uses is that of their words given $\be'$ (third row); every other bound holds for one trial at a time, and a union bound over the $\mathsf T$ trials combines them. All probabilities are with exact draws; the implemented ones change each acceptance probability of $\mathcal B$ by at most $2|\mathcal B|2^{-n}$ (\Cref{lem:amplifier-size}).

\begin{table}[htp]
\centering
\small
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}p{0.14\textwidth}p{0.19\textwidth}p{0.22\textwidth}p{0.39\textwidth}@{}}
\toprule
\raggedright Step & \raggedright Reads of the batch & \raggedright Conditioned on & \raggedright Independence used \tabularnewline
\midrule
\raggedright Top-up & \raggedright every label $o_i$ & \raggedright nothing & \raggedright the added noise is fresh, so $\mathbf o'=\bA\bs+\be'$ with $\be'$ of law $\Drep_\tau^m$, independent of $\bA$ and $\bs$; a uniform $\mathbf o$ gives a uniform $\mathbf o'$, independent of $\bA$ (\Cref{sec:p1-sec-setup}) \tabularnewline\addlinespace
\raggedright Reference & \raggedright nothing & \raggedright nothing & \raggedright its $\mathsf K$ pairs $(\bB,\bu)$ are drawn by $\mathcal B$, so $\mathcal E_{\mathrm{ref}}$ depends on its own coins only (\Cref{lem:hoeffding}) \tabularnewline\addlinespace
\raggedright Trial $\mathfrak t$: its word & \raggedright depends on the noise $e'_i$ at the $d$ indices of its tuple & \raggedright $\be'$, on $\mathcal E_{\mathrm{emp}}$ & \raggedright given $\be'$, the words of different trials are independent, as each trial draws its own tuple and multipliers, and each word takes every value with at least $3/4$ of its probability under $\Drep_\tau^d$ (\Cref{lem:batch-reuse}); so some $\mathcal G_{\mathfrak t}$ occurs except with probability at most $\mathrm e^{-4}$ (claim (1)) \tabularnewline\addlinespace
\raggedright Trial $\mathfrak t$: syndrome and support test & \raggedright the rows $\mathbf a_i$ and labels $o'_i$ at its tuple, as $(\widetilde\bA,\tilde{\mathbf o})$ & \raggedright $\be'$, $\bs$, the coins of the reference step, and the tuple and multipliers of trial $\mathfrak t$, on $\mathcal G_{\mathfrak t}$ and $\mathcal E_{\mathrm{ref}}$ & \raggedright its rows are distinct rows of $\bA$, which is independent of the conditioning, so $\widetilde\bA$ is uniform and $\tilde{\mathbf o}=\widetilde\bA\bs+\bff^{(\mathfrak t)}$; a fresh invertible matrix makes $\bG$ uniform of rank $3n+1$ (\Cref{lem:syndrome}); the experiments of the support test draw fresh matrices $\bM$, columns and coins, and share $\bG$, over which \Cref{lem:compression-variance} bounds the variance of their acceptance probabilities; given $\bG$ they are independent (claim (2), \Cref{lem:support-test}) \tabularnewline\addlinespace
\raggedright Validation & \raggedright every sample $(\mathbf a_i,o'_i)$ & \raggedright samples with noise: $\mathcal E_{\mathrm{emp}}$ & \raggedright samples with noise: on $\mathcal E_{\mathrm{emp}}$, $\bs$ passes, with no further probability (claim (3)); uniform samples: $\mathbf o'$ is uniform and independent of $\bA$, and \Cref{lem:validation} takes a union bound over all $r^n$ vectors, so the candidates may depend on the whole batch \tabularnewline
\bottomrule
\end{tabular}
\caption{The one batch $(\bA,\mathbf o)$ of $m=(2n)^8$ samples in the proof of \Cref{lem:amplification}: for each step of \Cref{cons:amplifier}, what it reads of the batch, what the analysis of the step conditions on, and which independence it uses. The events $\mathcal E_{\mathrm{emp}}$, $\mathcal E_{\mathrm{ref}}$ and $\mathcal G_{\mathfrak t}$ are defined in that proof; the claims are those of its part on samples with noise.}
\label{tab:amp-batch}
\end{table}

\begin{lemma}[Column test]\label{lem:column-test}\leanref{lem:column-test}
Let $\mathcal A$ be as in the prefix experiment and $\varepsilon\in(0,1]$.
\begin{enumerate}[label=(\alph*)]
\item For every $\bff\in\F_r^d$ and $i\in\{1,\dots,d\}$: $\acc_i(\bff)=\acc(\bff)$ if $f_i=0$, and $\acc_i(\bff)=\acc_*$ if $f_i\ne0$.
\item If the gap of $\mathcal A$ is at least $\varepsilon$, then a word of law $\Drep_\tau^d$ is revealing with probability at least $\varepsilon/2$, and, if moreover $\tau\le1/8$, revealing and light with probability at least $\varepsilon/2-\mathrm e^{-d/32}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) If $f_i=0$, the replaced column does not enter $\bB\bff=\bB^{(i)}\bff$, so the pair $(\bB^{(i)},\bB\bff)$ has the law of $(\bB,\bB\bff)$; if $f_i\ne0$, the term $f_i\mathbf b_i$, with $\mathbf b_i$ the replaced column, makes $\bB\bff$ uniform and independent of $\bB^{(i)}$.

(b) Let $\bff$ have law $\Drep_\tau^d$. Since $|\acc(\bff)-\acc_*|\le1$ always and $<\varepsilon/2$ unless $\bff$ is revealing, $\varepsilon\le\mathbb E|\acc(\bff)-\acc_*|\le\Pr[\bff\text{ is revealing}]+\varepsilon/2$; so $\Pr[\bff\text{ is revealing}]\ge{\varepsilon}/2$. The weight of $\bff$ is a sum of $d$ independent indicators with mean $\bar\tau d\le d/8$. By \Cref{lem:hoeffding} with $\mathsf k=d$ variables in intervals of length $\mathsf L=1$, it exceeds $d/4$ with probability at most $\exp(-2(d/8)^2/d)=\mathrm e^{-d/32}$, so $\bff$ is revealing and light with probability at least $\varepsilon/2-\mathrm e^{-d/32}$.
\end{proof}

A trial turns $d$ samples $(\widetilde\bA,\widetilde\bA\bs+\bff)$ into a syndrome $(\bG,\bG\bff)$ of their noise $\bff$, by \Cref{lem:syndrome}. The support test estimates the numbers $\acc_i(\bff)$ from one syndrome and compares them with an estimate of $\acc_*$. For a revealing word, by \Cref{lem:column-test}(a), the coordinates where $\acc_i(\bff)$ is far from $\acc_*$ are exactly the zero coordinates, so the test finds the support of $\bff$. Its estimates average over random compressions of the syndrome, whose variance \Cref{lem:compression-variance} below bounds.

\begin{lemma}[Support test]\label{lem:support-test}\leanref{lem:support-test}
Let $r$ be an odd prime, let $\mathcal A$ have gap at least $\varepsilon\in(0,1]$ in the prefix experiment, let $\bff\in\F_r^d$ be revealing and light, and let $\bG$ be uniform among the $(3n+1)\times d$ matrices of rank $3n+1$. Let $\mathsf K\ge1$, and let $\widehat\acc_*$ be a number with $|\widehat\acc_*-\acc_*|\le{\varepsilon}/16$. On input $(\bG,\bG\bff,\widehat\acc_*)$, the following procedure outputs $\bff$ except with probability at most $(64d\varepsilon^{-2}+1)r^{-n}+2d\,\mathrm e^{-\mathsf K\varepsilon^2/128}$, over $\bG$ and its coins.

For each $i\in\{1,\dots,d\}$, run $\mathsf K$ independent experiments, each of which draws $\bM$ uniform among the $d_0\times(3n+1)$ matrices of rank $d_0$ and runs $\mathcal A$ on $\big((\bM\bG)^{(i)},\bM(\bG\bff)\big)$; let $\widehat\acc_i$ be the fraction of experiments in which $\mathcal A$ outputs $1$. Let $\widehat{\mathrm{Supp}}=\{i:|\widehat\acc_i-\widehat\acc_*|\le{\varepsilon}/4\}$. If $|\widehat{\mathrm{Supp}}|\le d/4$, the columns of $\bG$ indexed by $\widehat{\mathrm{Supp}}$ are linearly independent, and $\bG\bff$ lies in their span, output the unique $\bff'$ supported on $\widehat{\mathrm{Supp}}$ with $\bG\bff'=\bG\bff$; otherwise output $\bot$.
\end{lemma}

\begin{proof}
For $i\in\{1,\dots,d\}$ and $\mathbf X\in\F_r^{d_0\times d}$ let $\mathsf F_i(\mathbf X)=\Pr[\mathcal A(\mathbf X^{(i)},\mathbf X\bff)=1]$, over the new column and the coins of $\mathcal A$. For uniform $\mathbf X$, $\mathbb E\mathsf F_i(\mathbf X)=\acc_i(\bff)$ by definition. Since $\bM(\bG\bff)=(\bM\bG)\bff$, an experiment for $i$ outputs $1$, given $\bG$, with probability $\bar {\mathsf F}_i(\bG)=\mathbb E_{\bM}\mathsf F_i(\bM\bG)$. We claim that, except with the stated probability,
\begin{enumerate}[label=(\roman*)]
\item $|\bar {\mathsf F}_i(\bG)-\acc_i(\bff)|\le{\varepsilon}/16$ for every $i$;
\item the columns of $\bG$ indexed by the support of $\bff$ are linearly independent;
\item $|\widehat\acc_i-\bar {\mathsf F}_i(\bG)|\le{\varepsilon}/16$ for every $i$.
\end{enumerate}
For (i) and (ii), let first $\bG'$ be uniform in $\F_r^{(3n+1)\times d}$. By \Cref{lem:compression-variance} with $\mathsf r=d_0$, $\mathsf r'=3n+1$ and $\mathsf F=\mathsf F_i$ (its orbit sum runs over the subspaces $\mathcal V$ with $1\le\dim\mathcal V\le\min(d_0,d)=d_0$), $\bar {\mathsf F}_i(\bG')$ has mean $\acc_i(\bff)$ and variance at most $r^{-n}\mathrm{Var}\mathsf F_i\le r^{-n}/4$, as $\mathsf F_i$ takes values in $[0,1]$. By Chebyshev's inequality it differs from its mean by more than $\varepsilon/16$ with probability at most $64r^{-n}\varepsilon^{-2}$, and by a union bound (i) fails for $\bG'$ with probability at most $64dr^{-n}\varepsilon^{-2}$. The at most $n$ columns of $\bG'$ on the support of $\bff$ (as $d/4<n+1$) are independent uniform vectors in $\F_r^{3n+1}$, dependent with probability at most $r^{-2n-1}/(r-1)\le r^{-2n}/2$ by \Cref{lem:syndrome}(d) (if the support is empty, (ii) holds trivially). By \Cref{lem:syndrome}(c), as $r\ge3$, $\bG$ is within statistical distance $r^{-n}/2$ of $\bG'$, so (i) or (ii) fails with probability at most $64dr^{-n}\varepsilon^{-2}+r^{-2n}/2+r^{-n}/2$. For (iii): given $\bG$, the $\mathsf K\ge1$ experiments for $i$ are independent and output $1$ with probability $\bar {\mathsf F}_i(\bG)$, so by \Cref{lem:hoeffding} with $\mathsf k=\mathsf K$ indicators ($\mathsf L=1$) (iii) fails for $i$ with probability at most $2\exp(-2\mathsf K(\varepsilon/16)^2)=2\mathrm e^{-\mathsf K\varepsilon^2/128}$; we take a union bound over $i$.

Assume (i)--(iii). With $|\widehat\acc_*-\acc_*|\le{\varepsilon}/16$, the number $|\widehat\acc_i-\widehat\acc_*|$ is within $3\varepsilon/16$ of $|\acc_i(\bff)-\acc_*|$. By \Cref{lem:column-test}(a) the latter is $|\acc(\bff)-\acc_*|\ge{\varepsilon}/2$ if $f_i=0$, since $\bff$ is revealing, and $0$ if $f_i\ne0$. So $|\widehat\acc_i-\widehat\acc_*|\ge5\varepsilon/16>\varepsilon/4$ if $f_i=0$, and $|\widehat\acc_i-\widehat\acc_*|\le3\varepsilon/16<\varepsilon/4$ if $f_i\ne0$: the set $\widehat{\mathrm{Supp}}$ is the support of $\bff$. It has at most $d/4$ elements, as $\bff$ is light, its columns are independent by (ii), and $\bG\bff$ lies in their span. So the procedure outputs the unique word supported on $\widehat{\mathrm{Supp}}$ with syndrome $\bG\bff$, which is $\bff$.
\end{proof}

The support test holds one syndrome: a matrix $\bG$ with $3n+1$ rows and the vector $\bG\bff$, for an unknown word $\bff$. To test the coordinates of $\bff$ it needs many pairs $(\mathbf X,\mathbf X\bff)$, and it obtains them as $\mathbf X=\bM\bG$ for random matrices $\bM$ with $d_0=2n+1$ rows, since $\bM(\bG\bff)=(\bM\bG)\bff$. These pairs are not independent. The next lemma shows that averages over $\bM$ still concentrate around averages over uniform $\mathbf X$: the variance drops by the factor $r^{-n}$, one factor $r^{-1}$ for each of the $n$ rows of slack. The lemma holds for every prime $r$ and every number $d$ of columns; we state it for the $r$ and $d$ fixed above.

\begin{lemma}[Compression variance]\label{lem:compression-variance}\leanref{lem:compression-variance}
Let $\mathsf r\le\mathsf r'$ be positive integers and let $\mathsf F:\F_r^{\mathsf r\times d}\to[0,1]$. Let $\bG$ be uniform in $\F_r^{\mathsf r'\times d}$, let $\mathbf X$ be uniform in $\F_r^{\mathsf r\times d}$, and let $\bM$ be uniform among the $\mathsf r\times\mathsf r'$ matrices of rank $\mathsf r$, independent of $\bG$. Let $\bar {\mathsf F}(\bG)=\mathbb E_{\bM}\mathsf F(\bM\bG)$. Then
\[
\mathbb E_{\bG}\bar {\mathsf F}(\bG)=\mathbb E_{\mathbf X}\mathsf F(\mathbf X)\qquad\text{and}\qquad\mathrm{Var}_{\bG}\bar {\mathsf F}(\bG)\le r^{-(\mathsf r'-\mathsf r)}\,\mathrm{Var}_{\mathbf X}\mathsf F(\mathbf X).
\]
\end{lemma}

\begin{proof}
We use Fourier analysis on the additive groups $\F_r^{\mathsf A\times d}$, $\mathsf A\in\{\mathsf r,\mathsf r'\}$, which turns the average over $\bM$ into an average over frequencies. Let $\mathfrak w_r=\mathrm e^{2\pi\sqrt{-1}/r}$, and for matrices $\mathbf Z,\mathbf X$ of the same shape let $\langle\mathbf Z,\mathbf X\rangle=\mathrm{tr}(\mathbf Z^\top\mathbf X)\in\F_r$. For $\mathsf f:\F_r^{\mathsf A\times d}\to\mathbb C$ let $\hat{\mathsf f}(\mathbf Z)=\mathbb E_{\mathbf X}\mathsf f(\mathbf X)\,\mathfrak w_r^{-\langle\mathbf Z,\mathbf X\rangle}$, with $\mathbf X$ uniform. The functions $\mathfrak w_r^{\langle\mathbf Z,\cdot\rangle}$ are orthonormal for the inner product $\mathbb E_{\mathbf X}\mathsf f(\mathbf X)\overline{\mathsf f'(\mathbf X)}$ (for $\mathbf Z\ne\mathbf Z'$, average over an entry of $\mathbf X$ at which $\mathbf Z-\mathbf Z'$ is non-zero), and there are as many of them as points, so $\mathsf f=\sum_{\mathbf Z}\hat{\mathsf f}(\mathbf Z)\,\mathfrak w_r^{\langle\mathbf Z,\cdot\rangle}$, $\mathbb E\mathsf f=\hat{\mathsf f}(\mathbf 0)$, and $\mathrm{Var}\,\mathsf f=\sum_{\mathbf Z\ne\mathbf 0}|\hat{\mathsf f}(\mathbf Z)|^2$ (Parseval).

Since $\langle\mathbf Z,\bM\bG\rangle=\langle\bM^\top\mathbf Z,\bG\rangle$, expanding $\mathsf F$ gives $\bar {\mathsf F}=\sum_{\mathbf Z}\hat {\mathsf F}(\mathbf Z)\,\mathbb E_{\bM}\mathfrak w_r^{\langle\bM^\top\mathbf Z,\cdot\rangle}$, so for every $\mathbf Y\in\F_r^{\mathsf r'\times d}$
\begin{equation}\label{eq:compression-fourier}
\hat{\bar {\mathsf F}}(\mathbf Y)=\sum_{\mathbf Z\in\F_r^{\mathsf r\times d}}\hat {\mathsf F}(\mathbf Z)\Pr_{\bM}[\bM^\top\mathbf Z=\mathbf Y].
\end{equation}
For a subspace $\mathcal V$ of $\F_r^{1\times d}$ and $\mathsf A\ge1$, let $\mathcal O_{\mathsf A}(\mathcal V)$ be the set of $\mathsf A\times d$ matrices with row space $\mathcal V$. If $\mathbf Z$ has row space $\mathcal V$, then $\bM^\top\mathbf Z$ is uniform on $\mathcal O_{\mathsf r'}(\mathcal V)$: it lies there because $\bM^\top$ is injective, and its law is invariant under $\mathrm{GL}_{\mathsf r'}(\F_r)$, which acts transitively on $\mathcal O_{\mathsf r'}(\mathcal V)$, the set of products $\mathbf C\mathbf E$ with the rows of $\mathbf E$ a fixed basis of $\mathcal V$ and $\mathbf C$ of full column rank.

By \eqref{eq:compression-fourier}, $\hat{\bar {\mathsf F}}(\mathbf 0)=\hat {\mathsf F}(\mathbf 0)$, which is the claim about the means. Now let $\mathbf Y\ne\mathbf 0$ have row space $\mathcal V$, so $\dim\mathcal V\ge1$. A term of \eqref{eq:compression-fourier} is non-zero only if $\mathbf Z$ has row space $\mathcal V$, which needs $\dim\mathcal V\le\mathsf r$; so $\hat{\bar {\mathsf F}}(\mathbf Y)=0$ if $\dim\mathcal V>\mathsf r$. Let now $1\le\dim\mathcal V\le\min(\mathsf r,d)$. Then $\mathcal O_{\mathsf r}(\mathcal V)$ and $\mathcal O_{\mathsf r'}(\mathcal V)$ are non-empty, as $\dim\mathcal V\le\mathsf r\le\mathsf r'$, and by the uniformity above $\hat{\bar {\mathsf F}}$ is constant on $\mathcal O_{\mathsf r'}(\mathcal V)$, where it equals $|\mathcal O_{\mathsf r'}(\mathcal V)|^{-1}\sum_{\mathbf Z\in\mathcal O_{\mathsf r}(\mathcal V)}\hat {\mathsf F}(\mathbf Z)$. By Cauchy--Schwarz,
\[
\sum_{\mathbf Y\in\mathcal O_{\mathsf r'}(\mathcal V)}|\hat{\bar {\mathsf F}}(\mathbf Y)|^2=\frac{\big|\sum_{\mathbf Z\in\mathcal O_{\mathsf r}(\mathcal V)}\hat {\mathsf F}(\mathbf Z)\big|^2}{|\mathcal O_{\mathsf r'}(\mathcal V)|}\le\frac{|\mathcal O_{\mathsf r}(\mathcal V)|}{|\mathcal O_{\mathsf r'}(\mathcal V)|}\sum_{\mathbf Z\in\mathcal O_{\mathsf r}(\mathcal V)}|\hat {\mathsf F}(\mathbf Z)|^2 .
\]
Counting the matrices $\mathbf C$ of full column rank, $|\mathcal O_{\mathsf A}(\mathcal V)|=\prod_{i=0}^{\dim\mathcal V-1}(r^{\mathsf A}-r^i)$ for $\mathsf A\in\{\mathsf r,\mathsf r'\}$, which is positive as $\dim\mathcal V\le{\mathsf A}$. So the ratio is $\prod_{i<\dim\mathcal V}(r^{\mathsf r}-r^i)/(r^{\mathsf r'}-r^i)\le(r^{\mathsf r}-1)/(r^{\mathsf r'}-1)\le r^{-(\mathsf r'-\mathsf r)}$: every factor is at most $1$, and the factor $i=0$ exists as $\dim\mathcal V\ge1$. Finally, every non-zero $\mathbf Z\in\F_r^{\mathsf r\times d}$ lies in $\mathcal O_{\mathsf r}(\mathcal V)$ for exactly one $\mathcal V$, with $1\le\dim\mathcal V\le\min(\mathsf r,d)$, and every non-zero $\mathbf Y$ at which $\hat{\bar {\mathsf F}}$ does not vanish lies in $\mathcal O_{\mathsf r'}(\mathcal V)$ for such a $\mathcal V$. Summing the last display over these $\mathcal V$ only, and using Parseval for $\bar {\mathsf F}$ and for $\mathsf F$, gives $\mathrm{Var}\,\bar {\mathsf F}\le r^{-(\mathsf r'-\mathsf r)}\mathrm{Var}\mathsf F$.
\end{proof}

The trials of the reduction select their $d$ samples from one batch. The next lemma compares the word that a trial sees with a fresh word of law $\Drep_\tau^d$, for a fixed batch whose noise has about the expected weight.

\begin{lemma}[Reuse of one batch]\label{lem:batch-reuse}\leanref{lem:batch-reuse}
Let $0<\tau\le1/8$, let $d\ge1$, and let $m\ge16d^2/\bar\tau$. Let $\be\in\F_r^m$ satisfy $|\wt(\be)-\bar\tau m|\le\bar\tau m/(16d)$. Draw an ordered tuple $(i_1,\dots,i_d)$ of distinct indices in $\{1,\dots,m\}$, uniform among all such tuples, and $\varpi_1,\dots,\varpi_d$ uniform in $\F_r\setminus\{0\}$, such that the tuple, as one random variable, and the $d$ multipliers $\varpi_{\mathfrak i}$ are mutually independent; let $\bff=(\varpi_{\mathfrak i}e_{i_{\mathfrak i}})_{1\le\mathfrak i\le d}$. Then for every $\bff_0\in\F_r^d$,
\[
\Pr[\bff=\bff_0]\ge\tfrac34\Pr_{\Drep_\tau^d}[\bff_0].
\]
Moreover, if $\be$ has law $\Drep_\tau^m$, then $\be$ violates the hypothesis on $\wt(\be)$ with probability at most $2\exp(-\bar\tau m/(768d^2))$.
\end{lemma}

\begin{proof}
Under $\Drep_\tau$ a coordinate is $0$ with probability $1-\bar\tau$ and equals each non-zero element with probability $\bar\tau/(r-1)$, so $\Pr_{\Drep_\tau^d}[\bff_0]=\prod_{\mathfrak i}\bar\tau^{[f_{0,\mathfrak i}\ne0]}(1-\bar\tau)^{1-[f_{0,\mathfrak i}\ne0]}\cdot(r-1)^{-\wt(\bff_0)}$. On the other side, $\bff=\bff_0$ if and only if the zero patterns match, $[e_{i_{\mathfrak i}}\ne0]=[f_{0,\mathfrak i}\ne0]$ for every $\mathfrak i$, and $\varpi_{\mathfrak i}e_{i_{\mathfrak i}}=f_{0,\mathfrak i}$ whenever $f_{0,\mathfrak i}\ne0$. Given a value of the tuple at which the zero patterns do not match, $\bff=\bff_0$ has probability $0$. Given a value at which they match, it has probability $(r-1)^{-\wt(\bff_0)}$: the multipliers are independent of the tuple and of each other, and each $\varpi_{\mathfrak i}e_{i_{\mathfrak i}}$ with $f_{0,\mathfrak i}\ne0$, hence $e_{i_{\mathfrak i}}\ne0$, is uniform in $\F_r\setminus\{0\}$. So it suffices to show $\Pr\big[[e_{i_{\mathfrak i}}\ne0]=[f_{0,\mathfrak i}\ne0]\text{ for all }\mathfrak i\big]\ge\frac34\prod_{\mathfrak i}\bar\tau^{[f_{0,\mathfrak i}\ne0]}(1-\bar\tau)^{1-[f_{0,\mathfrak i}\ne0]}$.

We look at the indices one at a time. For a uniform ordered tuple of distinct indices, whatever the first $\mathfrak i-1$ indices, the $\mathfrak i$-th is uniform among the $m-\mathfrak i+1$ others, of which at least $\wt(\be)-d$ have $e_i\ne0$ and at least $m-\wt(\be)-d$ have $e_i=0$. From $m\ge16d^2/\bar\tau$ we get $d/m\le\bar\tau/(16d)$, so
\begin{align*}
\frac{\wt(\be)-d}{m}&\ge\bar\tau-\frac{\bar\tau}{16d}-\frac{\bar\tau}{16d}\ge\bar\tau\Big(1-\frac1{4d}\Big),\\
\frac{m-\wt(\be)-d}{m}&\ge1-\bar\tau-\frac{\bar\tau}{8d}\ge(1-\bar\tau)\Big(1-\frac1{4d}\Big). &&(\bar\tau\le2(1-\bar\tau))
\end{align*}
Multiplying over $\mathfrak i$ gives the claim with the factor $(1-1/(4d))^d\ge3/4$ (Bernoulli's inequality).

If $\be$ has law $\Drep_\tau^m$, then $\wt(\be)$ is a sum of $m$ independent indicators with mean $\bar\tau m$, and \Cref{lem:chernoff}(b) with deviation $\bar\tau m/(16d)<\bar\tau m$ gives the bound
\[
2\exp\big(-(\bar\tau m/(16d))^2/(3\bar\tau m)\big)=2\exp\big(-\bar\tau m/(768d^2)\big).
\]
\end{proof}

\begin{lemma}[Validation]\label{lem:validation}\leanref{lem:validation}
Let $r\ge3$, let $\bA$ be uniform in $\F_r^{m\times n}$ with rows $\mathbf a_1^\top,\dots,\mathbf a_m^\top$, and let $\mathbf o$ be uniform in $\F_r^m$, independent of $\bA$. The probability that some $\bs'\in\F_r^n$ satisfies $\langle\mathbf a_i,\bs'\rangle=o_i$ for at least $m/2$ indices $i$ is at most $r^n\mathrm e^{-m/18}$.
\end{lemma}

\begin{proof}
Fix $\bs'$. The events $\langle\mathbf a_i,\bs'\rangle=o_i$ are independent and have probability $1/r\le1/3$ each, since $o_i$ is uniform and independent of everything else. By \Cref{lem:hoeffding} with $\mathsf k=m$ indicators ($\mathsf L=1$) and deviation at least $m/2-m/3>0$, at least $m/2$ of them occur with probability at most $\exp(-2m(1/2-1/3)^2)=\mathrm e^{-m/18}$. A union bound over the $r^n$ vectors $\bs'$ covers every candidate, however it is computed from $(\bA,\mathbf o)$.
\end{proof}

\begin{construction}[The amplifier]\label{cons:amplifier}\leanref{cons:amplifier}
Let $r$ be an odd prime and $n\ge16$, with $d=4n+1$ and $d_0=2n+1$; let $\tau_\eta\le\tau<1$ be replacement rates, $\varepsilon\in(0,1]$, and $\mathcal A$ a circuit as in the prefix experiment. Let $m=(2n)^8$, $\mathsf T=\lceil16/\varepsilon\rceil$ and
\[
\mathsf K=\Big\lceil128\varepsilon^{-2}\ln\big(64(d+1)\mathsf T\big)\Big\rceil .
\]
The circuit $\mathcal B$ has hardwired $r$, $n$, the circuit $\mathcal A$, and the integers $m$, $\mathsf K$, $\mathsf T$, $\lfloor\mathsf K\varepsilon/4\rfloor$ and $\lfloor2^n(\tau-\tau_\eta)/(1-\tau_\eta)\rfloor$; the real numbers $\tau_\eta$, $\tau$ and $\varepsilon$ enter it only through these integers. It draws uniform elements and biased coins as in \Cref{app:sampling}. The input of $\mathcal B$ is a matrix $\bA\in\F_r^{m\times n}$, with rows $\mathbf a_1^\top,\dots,\mathbf a_m^\top$, and a vector $\mathbf o\in\F_r^m$.

\textbf{Top-up.} Add to every entry of $\mathbf o$ independent noise of law $\Drep_{(\tau-\tau_\eta)/(1-\tau_\eta)}$, implemented as a coin with the last hardwired integer as its cutoff (its bias rounded down to a multiple of $2^{-n}$, as in \Cref{app:sampling}) and, if it comes up $1$, a uniform element of $\F_r$. Call the result $\mathbf o'$.

\textbf{Reference.} Run $\mathcal A$ on $\mathsf K$ independent uniform pairs $(\bB,\bu)$, drawn by $\mathcal B$ itself, and let $\widehat\acc_*$ be the fraction of runs that output $1$.

\textbf{Trials.} Run $\mathsf T$ trials, each with fresh coins. A trial draws an ordered tuple $(i_1,\dots,i_d)$ of distinct indices in $\{1,\dots,m\}$, uniform among all such tuples (its $\mathfrak i$-th entry as a uniform element of the $m-\mathfrak i+1$ indices not drawn before), and $\varpi_1,\dots,\varpi_d$ uniform in $\F_r\setminus\{0\}$, the tuple and the multipliers independent. It forms the matrix $\widetilde\bA\in\F_r^{d\times n}$ with rows $\varpi_{\mathfrak i}\mathbf a_{i_{\mathfrak i}}^\top$ and the vector $\tilde{\mathbf o}\in\F_r^d$ with entries $\varpi_{\mathfrak i}o'_{i_{\mathfrak i}}$. If $\mathrm{rank}\,\widetilde\bA<n$, the trial ends. Otherwise it computes a basis of the left kernel of $\widetilde\bA$ by Gaussian elimination and multiplies it on the left by a uniform invertible $(3n+1)\times(3n+1)$ matrix, which gives a uniformly random ordered basis $\bG\in\F_r^{(3n+1)\times d}$, and it runs the support test of \Cref{lem:support-test} on $(\bG,\bG\tilde{\mathbf o},\widehat\acc_*)$, with $\mathsf K$ experiments for each coordinate. There $\mathsf K\widehat\acc_i$ and $\mathsf K\widehat\acc_*$ are integers, so the test $|\widehat\acc_i-\widehat\acc_*|\le{\varepsilon}/4$ is the comparison $|\mathsf K\widehat\acc_i-\mathsf K\widehat\acc_*|\le\lfloor\mathsf K\varepsilon/4\rfloor$ of integers. If the support test outputs a word $\bff'$ and the system $\widetilde\bA\bs'=\tilde{\mathbf o}-\bff'$ has a solution (it has at most one), the trial records the solution $\bs'$ as a \emph{candidate}.

\textbf{Validation.} Output $1$ if some candidate $\bs'$ satisfies $\langle\mathbf a_i,\bs'\rangle=o'_i$ for at least $m/2$ indices $i$, and $0$ otherwise.
\end{construction}

The next lemma bounds the size of $\mathcal B$ and the effect of its implemented draws; \Cref{lem:amplification} then analyses $\mathcal B$ with exact draws.

\begin{lemma}[Size of the amplifier]\label{lem:amplifier-size}\leanref{lem:amplifier-size}
In \Cref{cons:amplifier}, let $r\le n$ and $\mathrm e^{-d/32}\le{\varepsilon}/8$. Then $|\mathcal B|\le\pi_0(n)\varepsilon^{-4}(|\mathcal A|+1)$ for a polynomial $\pi_0$ that does not depend on $r,\tau,\tau_\eta,\varepsilon$ or $\mathcal A$; and on every input, each acceptance probability of $\mathcal B$ is within $2|\mathcal B|2^{-n}$ of its value with exact draws and coins.
\end{lemma}

\begin{proof}
\emph{Counts.} As $\ln\mathsf x\le\mathsf x$ and $\mathsf T\le17/\varepsilon$, we have $\mathsf K\le128\varepsilon^{-2}(\ln(1088(d+1))+\varepsilon^{-1})+1\le{\varepsilon}^{-3}(128\ln(1088(d+1))+129)$, and $1+d\mathsf T\le(17d+1)/\varepsilon$. So $\mathcal B$ runs $\mathcal A$
\[
\mathsf K(1+d\mathsf T)\le{\varepsilon}^{-4}(17d+1)\big(128\ln(1088(d+1))+129\big)
\]
times, which is $\varepsilon^{-4}$ times a polynomial in $n$. From $\mathrm e^{-d/32}\le{\varepsilon}/8$ we get $\ln(1/\varepsilon)\le d/32-\ln8$, so $\mathsf K$ and $\mathsf T$, and hence all the hardwired integers and all counts of runs, have $O(n)$ bits; the cutoff has $n$ bits.

\emph{Gates.} Field elements have $\lceil\log r\rceil\le\log n+1$ bits and indices $\lceil\log m\rceil=O(\log n)$ bits. Each of the following takes a number of gates polynomial in $n$: a scalar draw, a coin, and a matrix draw with its at most $4n$ proposals (\Cref{app:sampling}); the rank of $\widetilde\bA$, pivot searches and Gaussian elimination for a kernel basis, a matrix product such as $\bM\bG$, the rank and span checks of the support test and one linear system; the validation of one candidate, which takes $mn$ products; and the update of a count or its comparison with a hardwired integer. The reference step draws $d_0(d+1)$ field elements per run of $\mathcal A$; an experiment of the support test draws $\bM$ and the $d_0$ entries of the new column; a trial makes $2d$ scalar draws and one draw of an invertible matrix; the top-up makes $m$ coins and at most $m$ draws. So the number of these operations is at most a polynomial in $n$ times $\mathsf K(1+d\mathsf T)+\mathsf T+m$, and $|\mathcal B|\le\pi_0(n)\varepsilon^{-4}(|\mathcal A|+1)$, with $\pi_0$ depending on none of $r,\tau,\tau_\eta,\varepsilon,\mathcal A$.

\emph{Draws.} The matrix draws of $\mathcal B$ are of $d_0\times(3n+1)$ matrices of rank $d_0$ (the matrices $\bM$) and of invertible $(3n+1)\times(3n+1)$ matrices, and its only biased coins are those of the top-up, whose cutoff is hardwired. So the paragraph on sampling in reductions (\Cref{app:sampling}) applies and gives the last claim.
\end{proof}

\begin{lemma}[Amplification with one batch]\label{lem:amplification}\leanref{lem:amplification}
Let $r$ be an odd prime and $n\ge16$ with $r\le\log^2n$, let $\tau_\eta\le\tau\le1/8$ with $\bar\tau\ge1/n$, and let $\varepsilon\in(0,1]$ with $\mathrm e^{-d/32}\le{\varepsilon}/8$. Let $\mathcal A$ have gap at least $\varepsilon$ in the prefix experiment, and let $\mathcal B$ be the circuit of \Cref{cons:amplifier}. Let $\bA$ be uniform in $\F_r^{m\times n}$, $\bs$ uniform in $\F_r^n$, $\be$ of law $\Drep_{\tau_\eta}^m$ and $\bu$ uniform in $\F_r^m$, all independent. Then $|\mathcal B|\le\pi_0(n)\varepsilon^{-4}(|\mathcal A|+1)$ for a polynomial $\pi_0$ that does not depend on $r,\tau,\tau_\eta,\varepsilon$ or $\mathcal A$, and, with probabilities over all the variables named and the coins of $\mathcal B$,
\begin{gather*}
\Pr[\mathcal B(\bA,\bA\bs+\be)=1]-\Pr[\mathcal B(\bA,\bu)=1]\ge0.95-\Delta_{\mathrm{amp}},\qquad\text{where}\\
\Delta_{\mathrm{amp}}=2\mathrm e^{-n^5/75}+1105\,d\,r^{-n}\varepsilon^{-3}+\mathrm e^{-n^8}+4|\mathcal B|2^{-n}.
\end{gather*}
\end{lemma}

\begin{proof}
\emph{Size.} As $r\le\log^2n\le n$ for $n\ge16$, the bound on $|\mathcal B|$ is \Cref{lem:amplifier-size}. Below we analyse $\mathcal B$ with exact draws and coins.

\emph{Samples with noise.} Let the input be $(\bA,\bA\bs+\be)$. After the top-up, $\mathbf o'=\bA\bs+\be'$, where $\be'$ has law $\Drep_\tau^m$ and is independent of $\bA$ and $\bs$ (\Cref{sec:p1-sec-setup}). Consider the events
\begin{itemize}
\item $\mathcal E_{\mathrm{emp}}$: $|\wt(\be')-\bar\tau m|\le\bar\tau m/(16d)$;
\item $\mathcal E_{\mathrm{ref}}$: $|\widehat\acc_*-\acc_*|\le{\varepsilon}/16$;
\item $\mathcal G_{\mathfrak t}$, for the $\mathfrak t$-th trial: its word $\bff^{(\mathfrak t)}=(\varpi_{\mathfrak i}e'_{i_{\mathfrak i}})_{1\le\mathfrak i\le d}$ is revealing and light.
\end{itemize}
By \Cref{lem:batch-reuse}, $\Pr[\neg\mathcal E_{\mathrm{emp}}]\le2\exp(-\bar\tau m/(768d^2))\le2\mathrm e^{-n^5/75}$, since $\bar\tau\ge1/n$, $m=(2n)^8$ and $d\le5n$. By \Cref{lem:hoeffding} with $\mathsf k=\mathsf K$ indicators ($\mathsf L=1$), $\Pr[\neg\mathcal E_{\mathrm{ref}}]\le2\mathrm e^{-\mathsf K\varepsilon^2/128}$. We claim three things.

(1) On $\mathcal E_{\mathrm{emp}}$, no $\mathcal G_{\mathfrak t}$ occurs with conditional probability at most $\mathrm e^{-4}$, given $\be'$. Indeed, given $\be'$ the words of the trials are independent, since each trial draws its own tuple of indices and its own multipliers, and each word has the law of $\bff$ in \Cref{lem:batch-reuse}. As $m\ge16d^2/\bar\tau$ (because $\bar\tau\ge1/n$ and $d\le5n$), \Cref{lem:batch-reuse} and \Cref{lem:column-test}(b) show that each is revealing and light with probability at least $\frac34(\varepsilon/2-\varepsilon/8)\ge{\varepsilon}/4$, and all fail with probability at most $(1-\varepsilon/4)^{\mathsf T}\le\mathrm e^{-4}$.

(2) For each $\mathfrak t$, the probability that $\mathcal G_{\mathfrak t}$ and $\mathcal E_{\mathrm{ref}}$ occur and trial $\mathfrak t$ records no candidate equal to $\bs$ is at most $65dr^{-n}\varepsilon^{-2}+2d\mathrm e^{-\mathsf K\varepsilon^2/128}$. Indeed, condition on $\be'$, $\bs$, the coins of the reference step, and the tuple of indices and the multipliers of trial $\mathfrak t$, such that $\mathcal G_{\mathfrak t}$ and $\mathcal E_{\mathrm{ref}}$ hold. The rows $\mathbf a_{i_1},\dots,\mathbf a_{i_d}$ are distinct rows of $\bA$, which is independent of everything conditioned on; so $\widetilde\bA$ is uniform in $\F_r^{d\times n}$, and $\tilde{\mathbf o}=\widetilde\bA\bs+\bff^{(\mathfrak t)}$. By \Cref{lem:syndrome}, $\widetilde\bA$ has rank below $n$ with probability at most $r^{-3n}$; otherwise $\bG$ is uniform of rank $3n+1$ and $\bG\tilde{\mathbf o}=\bG\bff^{(\mathfrak t)}$. Then \Cref{lem:support-test} outputs $\bff^{(\mathfrak t)}$ except with probability $(64d\varepsilon^{-2}+1)r^{-n}+2d\mathrm e^{-\mathsf K\varepsilon^2/128}$, and the system $\widetilde\bA\bs'=\tilde{\mathbf o}-\bff^{(\mathfrak t)}=\widetilde\bA\bs$ has the solution $\bs$. Finally $r^{-3n}+(64d\varepsilon^{-2}+1)r^{-n}\le65dr^{-n}\varepsilon^{-2}$.

(3) On $\mathcal E_{\mathrm{emp}}$, $\bs$ passes the validation: $o'_i\ne\langle\mathbf a_i,\bs\rangle$ exactly when $e'_i\ne0$, which happens for $\wt(\be')\le\frac{17}{16}\bar\tau m\le\frac{17}{128}m<m/2$ indices.

So $\mathcal B$ outputs $1$ unless $\neg\mathcal E_{\mathrm{emp}}$, or $\neg\mathcal E_{\mathrm{ref}}$, or $\mathcal E_{\mathrm{emp}}$ holds and no $\mathcal G_{\mathfrak t}$ occurs, or some $\mathcal G_{\mathfrak t}\wedge\mathcal E_{\mathrm{ref}}$ holds with trial $\mathfrak t$ failing. By (1) and (2), the probability of this is at most
\begin{align*}
&2\mathrm e^{-n^5/75}+2\big(1+d\mathsf T\big)\mathrm e^{-\mathsf K\varepsilon^2/128}+\mathrm e^{-4}+\mathsf T\cdot65dr^{-n}\varepsilon^{-2}\\
&\qquad\le2\mathrm e^{-n^5/75}+\tfrac1{32}+\mathrm e^{-4}+1105\,dr^{-n}\varepsilon^{-3} . &&(\text{choice of }\mathsf K;\ \mathsf T\le17/\varepsilon)
\end{align*}

\emph{Uniform samples.} If the input is $(\bA,\bu)$, then $\mathbf o'$ is uniform and independent of $\bA$, and $\mathcal B$ outputs $1$ only if some $\bs'$ agrees with at least $m/2$ labels. By \Cref{lem:validation} this has probability at most $r^n\mathrm e^{-m/18}\le\mathrm e^{-n^8}$, since $r\le n$ and $m=256n^8$.

\emph{Conclusion.} With exact draws, the difference of the two probabilities is at least $1-\mathrm e^{-4}-1/32-2\mathrm e^{-n^5/75}-1105\,dr^{-n}\varepsilon^{-3}-\mathrm e^{-n^8}$, and the implemented draws and coins change each probability by at most $2|\mathcal B|2^{-n}$ (\Cref{lem:amplifier-size}). As $1-\mathrm e^{-4}-1/32\ge0.95$, the difference is at least $0.95-\Delta_{\mathrm{amp}}$.
\end{proof}

We can now prove the prefix lemma.

\begin{proof}[Proof of \Cref{lem:prefix}]
Suppose not. Then there is a polynomial $\pi_1$ such that the gap is at least $\varepsilon_\lambda=1/\pi_1(\lambda)$ for infinitely many $\lambda$; the parameter tests pass at each of them, since the gap is $0$ elsewhere. Fix an integer $\varkappa\ge1$, which depends only on the family $(\mathcal A_\lambda)_\lambda$ and on $\pi_1$, such that $|\mathcal A_\lambda|+1\le\lambda^\varkappa$ and $\pi_1(\lambda)\le\lambda^\varkappa$ for all $\lambda\ge2$. For each such $\lambda$ let $r=r_\lambda$, let $\tau_\eta=rn^{-\delta}/(r-1)$, the replacement rate of the noise of \Cref{asm:lpn} in the form $\Drep_{\tau_\eta}$, and let $\mathcal B_\lambda$ be the circuit of \Cref{cons:amplifier} for $\mathcal A_\lambda$ and $\varepsilon_\lambda$. We claim that for all sufficiently large such $\lambda$ the hypotheses of \Cref{lem:amplification} hold, $|\mathcal B_\lambda|+3\le2^{n^{\epsL}}$, and $\Delta_{\mathrm{amp}}<0.45$. Fixing the coins of $\mathcal B_\lambda$ (\Cref{app:sampling}) then gives a circuit of size at most $2^{n^{\epsL}}$ that tells $(2n)^8$ samples of \Cref{asm:lpn} in dimension $n$ over $\F_r$ from uniform with advantage above $1/2$. Since $n\ge2\log^\alpha\lambda$ grows with $\lambda$ and $r\le\log^2n$, this contradicts \Cref{asm:lpn} for the polynomial $m(n)=(2n)^8$.

\emph{Hypotheses.} By \ref{it:sec-ratios}, $r\le\log^2n$, and $n/\log\lambda\to\infty$; so $n\ge16$, $r\le n$ and $\mathrm e^{-d/32}\le\mathrm e^{-n/8}\le1/(8\pi_1(\lambda))$ for all sufficiently large $\lambda$. By \ref{it:sec-tau} and $\delta'\le\delta$, $\tau\ge\frac r{r-1}n^{-\delta'}\ge\frac r{r-1}n^{-\delta}=\tau_\eta$, and $\tau\le1/8$ (so $\tau_\eta<1/8$ gives $n^{-\delta}\le1-1/r$, and the noise of \Cref{asm:lpn} has law $\Drep_{\tau_\eta}$ by the remark after \Cref{def:replacement-noise}); also $\bar\tau\ge(1-1/r)\tau_\eta=n^{-\delta}\ge1/n$.

\emph{Size and advantage.} By \Cref{lem:amplification}, $|\mathcal B_\lambda|\le\pi_0(n)\pi_1(\lambda)^4(|\mathcal A_\lambda|+1)\le\pi_0(n)\lambda^{5\varkappa}$. By \ref{it:sec-sizes}, $n$ is at most a power of $\log\lambda$, so $\pi_0(n)\le\lambda$ and $|\mathcal B_\lambda|+3\le\lambda^{5\varkappa+2}$ for all sufficiently large $\lambda$; and by \ref{it:sec-ratios}, $n^{\epsL}\ge(5\varkappa+2)\log\lambda$ for all sufficiently large $\lambda$. So $|\mathcal B_\lambda|+3\le2^{n^{\epsL}}$. Each term of $\Delta_{\mathrm{amp}}$ in \Cref{lem:amplification} tends to $0$: $2\mathrm e^{-n^5/75}$ and $\mathrm e^{-n^8}$ since $n\to\infty$; and, as $d\le5n$ and $r\ge2$, $1105\,dr^{-n}\varepsilon_\lambda^{-3}\le5525\,n\lambda^{3\varkappa}2^{-n}$ and $4|\mathcal B_\lambda|2^{-n}\le4\lambda^{5\varkappa+2}2^{-n}$, which tend to $0$ since $n/\log\lambda\to\infty$ by \ref{it:sec-ratios}.
\end{proof}

The proof applies \Cref{asm:lpn} only at the pairs $(n,r)$ of \Cref{def:params}, each time to one batch of $(2n)^8$ samples; this is why the form of \Cref{asm:lpn} in \Cref{rem:lpn-forms}, restricted to one prime per dimension, suffices. The proof of \Cref{lem:mask-hybrid} under \Cref{asm:lpn-strong} in \Cref{sec:p1-sec-hybrids} uses the assumption at the same pairs, with $4n+1$ samples.

\section{Exponent-bit circular security}\label{app:kdm}

This appendix shows that the key-cycle assumption implies a form of circular security of Paillier encryption for the bits of a decryption exponent (\Cref{rem:implies-kdm}). The proof of \Cref{thm:p1-fhe} does not use it. The notation is that of \Cref{sec:p1-cycle}, and the game $\mathsf{CYC}_b$ and the advantage $\Adv_{\mathsf{CYC}}$ are those of \Cref{asm:cycle}.

\begin{proposition}[Exponent-bit circular security]\label{rem:implies-kdm}\leanref{rem:implies-kdm}
The following two Paillier-based constructions of homomorphic secret sharing assume that Paillier encryption stays secure when the adversary also holds Paillier encryptions that involve the bits or digits of a decryption exponent. Fazio, Gennaro, Jafarikhah and Skeith assume the circular security of Paillier encryption for such ciphertexts \cite[Theorem~1]{fgjs17}, and Orlandi, Scholl and Yakoubov assume key-dependent message security for functions of the digits of the exponent \cite[Theorem~4.3]{osy21}. Their exponent is $\equiv0\pmod{\varphi(N)}$ and $\equiv1\pmod N$. The key-cycle assumption implies a game of this kind for the exponent $D^{(Q)}_N$. For $b\in\{0,1\}$, let $\mathsf{EXB}_b(\lambda)$ output $(N,(\mathfrak g_i)_{i<4t},c^*)$, where $N$, $\bx$ and $c^*$ are sampled as in steps~1 and~4 of \Cref{asm:cycle}, and $\mathfrak g_i=(1+N)^{x_i}\rho_i^N\bmod N^2$ with $\rho_i$ uniform in $\Z_{N^2}^*$ given $N$, independent of each other and of $c^*$ given $N$. Let $\Xi=2^{14}HK_*|\Rset|$ be as in \Cref{def:params}, and
\[
\Delta_{\mathrm{kdm}}(\lambda)=\frac{8t}{\Xi}+4tV\cdot2^{-t^2}+4t\mathrm e^{-2t^2}.
\]
Then at every $\lambda$ at which the parameter tests pass, for every circuit $\mathcal A_{\mathsf{EXB}}$ there is a circuit $\mathcal A_{\mathsf{CYC}}$ of size at most $|\mathcal A_{\mathsf{EXB}}|+\pi_4(\lambda)$, for a polynomial $\pi_4$ that does not depend on $\mathcal A_{\mathsf{EXB}}$, such that
\begin{multline*}
\big|\Pr[\mathcal A_{\mathsf{EXB}}(\mathsf{EXB}_1(\lambda))=1]-\Pr[\mathcal A_{\mathsf{EXB}}(\mathsf{EXB}_0(\lambda))=1]\big|\\
\le\big|\Pr[\mathcal A_{\mathsf{CYC}}(\mathsf{CYC}_1(\lambda))=1]-\Pr[\mathcal A_{\mathsf{CYC}}(\mathsf{CYC}_0(\lambda))=1]\big|+2\Delta_{\mathrm{kdm}}(\lambda) .
\end{multline*}
Write $\Adv_{\mathsf{EXB}}(\mathcal A_{\mathsf{EXB}})$ for the left-hand side. The additive loss $2\Delta_{\mathrm{kdm}}(\lambda)$, at most $17t/\Xi$ for all sufficiently large $\lambda$, is only an inverse polylogarithm in $\lambda$, but it can be traded for a square: enlarging $\pi_4$ if necessary, for every circuit $\mathcal A_{\mathsf{EXB}}$ there is also a circuit $\mathcal A'_{\mathsf{CYC}}$ of size at most $2|\mathcal A_{\mathsf{EXB}}|+\pi_4(\lambda)$ such that
\[
\Big(1-\frac{8t}\Xi\Big)\,\Adv_{\mathsf{EXB}}(\mathcal A_{\mathsf{EXB}})^2\le\Adv_{\mathsf{CYC}}(\mathcal A'_{\mathsf{CYC}})+2\Delta'_{\mathrm{kdm}}(\lambda),\qquad\Delta'_{\mathrm{kdm}}(\lambda)=4tV\cdot2^{-t^2}+(4t+1)\mathrm e^{-2t^2}.
\]
Hence, under \Cref{asm:cycle}, every family of circuits of polynomial size distinguishes $\mathsf{EXB}_1$ from $\mathsf{EXB}_0$ with negligible advantage. Encryptions of digits in base $2^{\mathfrak x}$ follow from those of the bits by \Cref{lem:paillier}(d), for every width $\mathfrak x\ge1$ with $2^{\mathfrak x}\le N$, for instance every $\mathfrak x\le2t-2$ (as $N>2^{2t-2}$). For every $j$ with $0\le{\mathfrak x}j<4t$, the unit $\prod_{k<\mathfrak x,\,\mathfrak xj+k<4t}\mathfrak g_{\mathfrak xj+k}^{2^k}\bmod N^2$ has plaintext $\res{\sum_k2^kx_{\mathfrak xj+k}}{N}$, which is the $j$-th digit of $D^{(Q)}_N$ in base $2^{\mathfrak x}$, since that digit is less than $2^{\mathfrak x}\le N$. Given $N$, its randomizer $\prod_k\rho_{\mathfrak xj+k}^{2^k}$ is uniform and independent over $j$, because the factors $\rho_{\mathfrak xj}$ (with $k=0$) are uniform and independent of each other and of the other $\rho_i$ given $N$. We do not know whether encryptions of the bits of $D^{(Q)}_N$ yield encryptions of the bits of $D_N$, or conversely; so $\mathsf{EXB}$ is a game of the kind of \cite{fgjs17,osy21}, not their game.
\end{proposition}

Both proofs below re-randomize derived encryptions as follows.

\begin{claim}[Re-randomized derived encryptions]\label{cl:kdm-rerandomize}\leanref{cl:kdm-rerandomize}
Let the parameter tests pass at $\lambda$, fix a closed key with modulus $N$, and let $\bx$ be the bits of $D^{(Q)}_N$. For each $i<4t$, let $\hat c_i$ be the derived encryption of $x_i$ (\Cref{lem:derived-bits}) with exact uniform lift coins, let $\upsilon_i$ be uniform in $\Z^*_{N^2}$, all independent, and let $\mathfrak g'_i=\res{\hat c_i^{\,N-2}\upsilon_i^N}{N^2}$. Let $\mathcal E_{\mathrm{der}}$ be the event that all $4t$ derived reads satisfy their interval events.
\begin{enumerate}[label=(\alph*)]
\item $\Pr[\mathcal E_{\mathrm{der}}]\ge1-8t/\Xi$.
\item Fix the lift coins. Over the $\upsilon_i$, the units $\mathfrak g'_i$ for the $i$ whose derived read satisfies its interval event are independent, and each is $\res{(1+N)^{x_i}\rho_i^N}{N^2}$ for a uniform unit $\rho_i$ of $\Z^*_{N^2}$.
\end{enumerate}
\end{claim}

\begin{proof}
(a) Each derived read violates its interval event with probability less than $2/\Xi$, conditional on everything before it (\Cref{lem:derived-bits}(c)); a union bound over the $4t$ reads gives $8t/\Xi$.

(b) If the $i$-th derived read satisfies its interval event, then $\hat c_i$ has plaintext $\lfloor N/2\rfloor x_i=\frac{N-1}2x_i$ (\Cref{lem:derived-bits}(b)), so $\hat c_i^{\,N-2}$ has plaintext $\res{(N-2)\frac{N-1}2x_i}{N}=x_i$ by \Cref{lem:paillier}(d), as $(N-2)\frac{N-1}2=1+N\frac{N-3}2$ for odd $N$. By \Cref{lem:paillier}(b), $\hat c_i^{\,N-2}\equiv(1+N)^{x_i}\hat\rho_i^N$ for a unit $\hat\rho_i$ (say the least one), a function of the key and the lift coins; so $\mathfrak g'_i\equiv(1+N)^{x_i}(\hat\rho_i\upsilon_i)^N\pmod{N^2}$, and $\rho_i=\res{\hat\rho_i\upsilon_i}{N^2}$ is a uniform unit, independent over $i$, because the $\upsilon_i$ are.
\end{proof}

\begin{proof}[Proof of the linear bound]\emergencystretch=1em%
\emph{The circuit $\mathcal A_{\mathsf{CYC}}$.} On an output $(N,(\bA_r,\by_r)_r,(\Enc_N(z_I))_I,c^*)$ of $\mathsf{CYC}_b(\lambda)$, $\mathcal A_{\mathsf{CYC}}$ computes, for each $i<4t$, the derived encryption $\hat c_i$ of $x_i$ (\Cref{lem:derived-bits}), with fresh lift coins from the field sampler of \Cref{lem:samplers}(c), and a unit $\upsilon_i$ from the unit sampler of \Cref{lem:samplers}(b). It sets $\mathfrak g'_i=\res{\hat c_i^{\,N-2}\upsilon_i^N}{N^2}$ and outputs $\mathcal A_{\mathsf{EXB}}(N,(\mathfrak g'_i)_{i<4t},c^*)$. A derived encryption, one read (\Cref{lem:slot-cost}) followed by a product of at most $J$ powers, takes time $\poly(\lambda)$, which gives the size bound. The output of $\mathsf{CYC}_b$ without $c^*$ is a closed key: step~2 caps the weight of every mask $\bff_r$ at $w_r$, and step~3 gives units with plaintexts $z_I(\bff)$ for every $I\in\mathcal I$. So \Cref{lem:derived-bits} applies.

\emph{Failures.} Let $\mathcal F$ be the event that some derived read of $\mathcal A_{\mathsf{CYC}}$ violates its interval event or some sampler of $\mathcal A_{\mathsf{CYC}}$ is exhausted. We claim that $\Pr[\mathcal F]\le\Delta_{\mathrm{kdm}}(\lambda)$. The $4t$ derived reads draw $4t\cdot2d_3\le4tV$ lift coins, each exhausted with probability below $2^{-t^2}$, and each of the $4t$ unit draws is exhausted with probability at most $\mathrm e^{-2t^2}$. Couple every capped draw with an exact one (\Cref{lem:samplers}(f)); outside the event that some capped draw is exhausted the two runs coincide, so $\mathcal F$ is contained in that event together with the event that some derived read of the exact run violates its interval event. The latter has probability at most $8t/\Xi$ by \Cref{cl:kdm-rerandomize}(a), for every value of the closed key that steps~1 to~3 output. This proves the claim.

\emph{An exact simulation.} Let $\mathsf{Hyb}'_b$ run $\mathsf{CYC}_b$ and $\mathcal A_{\mathsf{CYC}}$ with exact draws, except that for each $i$ whose derived read violates its interval event it replaces $\mathfrak g'_i$ by $(1+N)^{x_i}\rho_i'^N\bmod N^2$ with a fresh uniform unit $\rho'_i$. We claim that the input of $\mathcal A_{\mathsf{EXB}}$ in $\mathsf{Hyb}'_b$ has the law of $\mathsf{EXB}_b(\lambda)$. Fix the values of steps~1 to~4 of the game and all lift coins. The units $\upsilon_i$ and $\rho'_i$ are drawn after $N$, with fresh coins, so given these values they are independent and uniform in $\Z^*_{N^2}$ (they are not independent of $N$, which fixes their range). By \Cref{cl:kdm-rerandomize}(b), over the $\upsilon_i$, the $\mathfrak g'_i$ for the $i$ whose derived read satisfies its interval event are independent encryptions of the $x_i$ with uniform randomizers; the others have this form by definition, with the randomizers $\rho'_i$. So, given the fixed values, the $\mathfrak g'_i$ are independent encryptions of the $x_i$ with uniform randomizers in $\Z^*_{N^2}$, a conditional law that depends on the fixed values only through $N$. Hence, given $N$, the $\mathfrak g'_i$ are independent of $c^*$ and have the law of the $\mathfrak g_i$ in $\mathsf{EXB}_b$ given $N$; and $N$, and $c^*$ given $N$, have the laws of steps~1 and~4. This proves the claim.

\emph{Conclusion.} Under the coupling, $\mathcal A_{\mathsf{CYC}}$ and $\mathsf{Hyb}'_b$ give $\mathcal A_{\mathsf{EXB}}$ the same input outside $\mathcal F$, so
\[
\big|\Pr[\mathcal A_{\mathsf{CYC}}(\mathsf{CYC}_b(\lambda))=1]-\Pr[\mathcal A_{\mathsf{EXB}}(\mathsf{EXB}_b(\lambda))=1]\big|\le\Delta_{\mathrm{kdm}}(\lambda)\qquad\text{for each }b,
\]
and the triangle inequality gives the linear bound. Fixing the coins of $\mathcal A_{\mathsf{CYC}}$ to their best value adds at most three gates (for the constants), which $\pi_4$ absorbs, and does not decrease its advantage. Finally, $\Xi$ and $V$ are polynomial in $t$ (\Cref{def:params}; \Cref{lem:param-asymptotics}); so $4tV\cdot2^{-t^2}+4t\mathrm e^{-2t^2}\le t/(2\Xi)$ for all sufficiently large $\lambda$, and $2\Delta_{\mathrm{kdm}}(\lambda)\le16t/\Xi+t/\Xi=17t/\Xi$.
\end{proof}

\begin{proof}[Proof of the quadratic bound]
Let $\mathcal A'_{\mathsf{CYC}}$ compute $U=(N,(\mathfrak g'_i)_{i<4t})$ as $\mathcal A_{\mathsf{CYC}}$ does, draw a fair bit $b'$ and a unit $\upsilon$ from the unit sampler, set $\tilde c=\res{(1+N)^{\lfloor N/2\rfloor b'}\upsilon^N}{N^2}$, and output $\mathcal A_{\mathsf{EXB}}(U,c^*)$ if $\mathcal A_{\mathsf{EXB}}(U,\tilde c)=b'$, and $1-\mathcal A_{\mathsf{EXB}}(U,c^*)$ otherwise. It contains two copies of $\mathcal A_{\mathsf{EXB}}$. First let all draws of $\mathcal A'_{\mathsf{CYC}}$ be exact. For each value of $U$ and $\mathsf o\in\{0,1\}$, let $\mathsf Q_{\mathsf o}(U)=\Pr[\mathcal A_{\mathsf{EXB}}(U,\tilde c_{\mathsf o})=1]$, where $\tilde c_{\mathsf o}=\res{(1+N)^{\lfloor N/2\rfloor\mathsf o}\rho_{\mathsf o}^N}{N^2}$ with $\rho_{\mathsf o}$ uniform in $\Z_{N^2}^*$, and let $\Delta(U)=\mathsf Q_1(U)-\mathsf Q_0(U)$: one function of $U$, whichever game produces $U$. In $\mathsf{CYC}_b$, $U$ is computed from steps~1 to~3 and from coins of $\mathcal A'_{\mathsf{CYC}}$ other than those of $b'$ and $\upsilon$, so its law does not depend on $b$. We condition on $U$, which contains $N$. Given steps~1 to~3 and the coins that compute $U$, the bit $b'$ is fair, $\upsilon$ and the randomizer $\rho$ of $c^*$ are uniform in $\Z^*_{N^2}$, and the three are independent, since they are drawn after $N$ with fresh coins; this conditional law depends only on $N$, so the same holds given $U$. So, given $U$, the event $\mathcal A_{\mathsf{EXB}}(U,\tilde c)=b'$ has probability $\frac12(\mathsf Q_1+1-\mathsf Q_0)=\frac{1+\Delta}2$ and is independent of $\mathcal A_{\mathsf{EXB}}(U,c^*)$, which is $1$ with probability $\mathsf Q_b$. Hence
\[
\Pr[\mathcal A'_{\mathsf{CYC}}=1\mid U]=\tfrac{1+\Delta(U)}2\,\mathsf Q_b(U)+\tfrac{1-\Delta(U)}2\,\big(1-\mathsf Q_b(U)\big),
\]
whose value at $b=1$ minus its value at $b=0$ is $\Delta(U)^2$. So $\Pr[\mathcal A'_{\mathsf{CYC}}(\mathsf{CYC}_1)=1]-\Pr[\mathcal A'_{\mathsf{CYC}}(\mathsf{CYC}_0)=1]=\mathbb E[\Delta(U)^2]$, over $U$ as computed in the game.

Fix the output of steps~1 to~3, a closed key with modulus $N$, and let $\mathcal E_{\mathrm{der}}$ be the event that all $4t$ derived reads satisfy their interval events. By \Cref{cl:kdm-rerandomize}(a), $\Pr[\mathcal E_{\mathrm{der}}\mid\text{key}]\ge1-8t/\Xi$. By \Cref{cl:kdm-rerandomize}(b), given the lift coins, on $\mathcal E_{\mathrm{der}}$ the $\mathfrak g'_i$ are independent encryptions of the $x_i$ with uniform randomizers; so, given $\mathcal E_{\mathrm{der}}$, $U$ has the law of $(N,(\mathfrak g_i)_{i<4t})$ in $\mathsf{EXB}_b$ given $N$. As $\Delta^2\ge0$, $\mathbb E[\Delta(U)^2\mid\text{key}]\ge(1-8t/\Xi)\,\mathbb E_{\mathsf{EXB}}[\Delta(U)^2\mid N]$. In both games $N$ has the law of step~1, so averaging over the key gives $\mathbb E[\Delta(U)^2]\ge(1-8t/\Xi)\,\mathbb E_{\mathsf{EXB}}[\Delta(U)^2]$. In $\mathsf{EXB}_b$, given $(N,(\mathfrak g_i)_i)$, $c^*$ has the law of $\tilde c_b$; so $\mathbb E_{\mathsf{EXB}}[\Delta(U)]=\Pr[\mathcal A_{\mathsf{EXB}}(\mathsf{EXB}_1)=1]-\Pr[\mathcal A_{\mathsf{EXB}}(\mathsf{EXB}_0)=1]$, and $\mathbb E_{\mathsf{EXB}}[\Delta(U)^2]\ge\mathbb E_{\mathsf{EXB}}[\Delta(U)]^2=\Adv_{\mathsf{EXB}}(\mathcal A_{\mathsf{EXB}})^2$.

With capped draws, $\mathcal A'_{\mathsf{CYC}}$ differs from the exact one only if one of its $4t\cdot2d_3\le4tV$ lift coins or $4t+1$ units is exhausted, which has probability at most $\Delta'_{\mathrm{kdm}}(\lambda)$ (\Cref{lem:samplers}(f)); this changes each $\Pr[\mathcal A'_{\mathsf{CYC}}(\mathsf{CYC}_b)=1]$ by at most $\Delta'_{\mathrm{kdm}}(\lambda)$. The signed gap is an average over the coins of $\mathcal A'_{\mathsf{CYC}}$, so fixing them to their best value does not decrease it. This proves the quadratic bound. Finally, $(4t+1)\mathrm e^{-2t^2}\le2^{-t^2}$ as $t\ge64$, so $\Delta'_{\mathrm{kdm}}(\lambda)\le(4t+1)V\cdot2^{-t^2}\le2^{-(\log^2\lambda)/2}$ for all sufficiently large $\lambda$, as $V$ is polynomial in $t$ and $t\ge\log\lambda$ (\Cref{def:params}; \Cref{lem:param-asymptotics}). As $1-8t/\Xi\ge\frac12$, $\Adv_{\mathsf{EXB}}(\mathcal A_{\mathsf{EXB}})\le(2\,\Adv_{\mathsf{CYC}}(\mathcal A'_{\mathsf{CYC}})+4\Delta'_{\mathrm{kdm}}(\lambda))^{1/2}$, and the square root of a negligible function is negligible.
\end{proof}

\providecommand{\Fr}{\mathrm{Fr}}
\providecommand{\enc}{\mathrm{enc}}
\providecommand{\Nm}{\mathrm{Nm}}
\providecommand{\End}{\operatorname{End}}
\providecommand{\Pic}{\operatorname{Pic}}
\providecommand{\Cl}{\operatorname{Cl}}
\providecommand{\OK}{\mathcal O_K}

\section{The group action of the instance}\label{app:g-instance}

This appendix constructs an effective group action of prime order (\Cref{def:g-action}) and proves that it has the properties the definition asks for (\Cref{prop:g-instance}). The set acted on is a set of supersingular elliptic curves over $\F_{\mathfrak p^2}$, each with an endomorphism that orients it by an order of conductor a prime $\mathfrak f$ in $\mathbb Q(\sqrt{-7})$; the group is a subgroup of prime order of the class group of that order. Such class-group actions on oriented curves with a large prime conductor in a field of class number one are those of SCALLOP, as described in \cite[Section~3.2]{klapoti25}. We compute the action by embedding an isogeny of elliptic curves into an isogeny of smooth degree between products of $32$ curves: a variant in dimension~$32$, with commuting Kronecker products of quaternion matrices instead of metacommutation, of the dimension-$8$ embedding of the algorithm Clapoti of Page and Robert \cite[Proposition~2.7 and Remark~2.11]{pr24} and of Robert's splitting of isogenies \cite[Proposition~6.11]{robert24}. We compute that isogeny one prime at a time by linear algebra on torsion points. As in KLaPoTi \cite[Sections~6.1 and~6.3]{klapoti25}, a point is encoded by the images of a fixed basis of $2$-power torsion under its orienting endomorphism, and the first curve is the quotient by an eigenline of Frobenius. Every step is proved here or in the cited sources: no heuristic, no unproved hypothesis on primes and no advice is used. Hardness of Diffie--Hellman for this action is not claimed; \Cref{sec:g-assumption} discusses it. The letters introduced in this appendix are local to it.

Its algorithms are polynomial in a formal sense only (\Cref{lem:gi-cost}; \Cref{app:g-params} gives the numbers). At the parameters of Part~II the field characteristic has about $2^{128}$ bits at $\lambda=2^{128}$.

\paragraph{Plan.} \Cref{sec:gi-setup} fixes the notation and states \Cref{prop:g-instance}. \Cref{sec:gi-sampler} gives the sampler and proves that it rarely fails. \Cref{sec:gi-map} defines the action as a map of oriented curves, and \Cref{sec:gi-encoding} its canonical encodings. \Cref{sec:gi-split,sec:gi-quotient,sec:gi-recover} compute it: an isogeny of smooth degree in dimension~$32$ that contains the wanted isogeny, its computation one prime at a time, and the recovery of the wanted curve and its orientation. \Cref{sec:gi-cost} bounds the resources and proves \Cref{prop:g-instance}.

\subsection{Statement and notation}\label{sec:gi-setup}

\paragraph{Notation.} We write $\mathsf b_{\mathfrak f}=\mathsf b^2$ and $\mathsf b_{\mathfrak p}=\mathsf b^4$, the bit lengths of the primes $\mathfrak f$ and $\mathfrak p$ that $\mathsf{Setup}$ draws (\Cref{sec:gi-sampler}), and $\mathsf D=2^{32\mathsf b_{\mathfrak f}}$. $\Bbbk=\F_{\mathfrak p^2}$ is the field with $\mathfrak p^2$ elements, and $\Bbbk_n$ is its extension of degree $n$. For an abelian variety $A$ and an integer $n$, $A[n]$ is the kernel of $[n]\colon A\to A$ on points over an algebraic closure. For an isogeny $f$ of elliptic curves, $\hat f$ is the dual isogeny: $\hat ff=[\deg f]$, $f\hat f=[\deg f]$, $f\mapsto\hat f$ is additive, and $f+\hat f=[\operatorname{tr}f]$ for an endomorphism $f$. (It is the Rosati adjoint of $f$ for the principal polarizations of the curves \cite[I, \S14]{milne08}; $\hat ff=[\deg f]$ since $f$ pulls back the principal polarization to $\deg f$ times the principal polarization \cite[I, 13.9]{milne08}, and the last identity follows from the characteristic polynomial $X^2-(\operatorname{tr}f)X+\deg f$ \cite[I, 10.9]{milne08}.) For a matrix $(f_{ij})$ of homomorphisms between products of elliptic curves, $(f_{ij})^\dagger=(\hat f_{ji})$ is its adjoint for the product principal polarizations. We cite Milne's notes by chapter and item, as \cite[I, 8.12]{milne08}.

\begin{proposition}[The instance]\label{prop:g-instance}\leanref{prop:g-instance}
The algorithms $\mathsf{Setup}$, $\mathsf{Act}$ and $\mathsf{Coh}$ of this appendix form an effective group action of prime order (\Cref{def:g-action}). Its encodings have $10\mathsf b^4+2$ bits. For all sufficiently large $\mathsf b$, $\mathsf{Setup}(1^{\mathsf b})$ outputs $\bot$ with probability at most $2^{-\sqrt{\mathsf b}}$, one run of $\mathsf{Act}$ on a valid input fails with probability at most $\mathrm e^{-\mathsf b^4/2}$, and a tape of $\mathsf{Coh}$ is good except with probability at most $|\mathbb G|^2\mathrm e^{-\mathsf b^4/2}$.
\end{proposition}

The proof is at the end of \Cref{sec:gi-cost}.

\subsection{The sampler}\label{sec:gi-sampler}

$\mathsf{Setup}(1^{\mathsf b})$ outputs $\bot$ if $\mathsf b<24$. Otherwise it runs the following stages and outputs $\bot$ as soon as one of them fails. A \emph{prime search} of bit length $j$ in a residue class $c$ modulo $m$ makes at most $j^4$ trials; a trial draws an integer uniform among those in $[2^{j-1},2^j)$ congruent to $c$ modulo $m$, from fair bits by rejection with at most $\mathsf b_{\mathfrak p}^2$ attempts, and tests it with the deterministic primality test of Agrawal, Kayal and Saxena \cite[Theorems~4.1 and~5.1]{aks04}; the search returns the first prime and fails if none is found.
\begin{enumerate}
\item A prime search of bit length $\mathsf b$ in the class $1$ modulo $2$ gives $|\mathbb G|$.
\item A prime search of bit length $\mathsf b_{\mathfrak f}$ in the class modulo $28|\mathbb G|$ of the integers congruent to $1$ modulo $7|\mathbb G|$ and to $3$ modulo $4$ gives $\mathfrak f$.
\item Up to $\mathsf b_{\mathfrak p}^2$ uniform draws from $\F_{\mathfrak f}^*$ give the first $\mathfrak n$ with $\mathfrak n^{(\mathfrak f-1)/2}=-1$ and $\mathfrak n^{(\mathfrak f-1)/|\mathbb G|}\ne1$.
\item A prime search of bit length $\mathsf b_{\mathfrak p}$, in the class modulo $m_{\mathfrak p}=2^{64\mathsf b_{\mathfrak f}}\cdot7\cdot9\cdot11\cdot\mathfrak f$ of the integers congruent to $\mathfrak n$ modulo $\mathfrak f$, to $-1$ modulo $2^{64\mathsf b_{\mathfrak f}}$, to $3$ modulo $7$, to $2$ modulo $9$ and to $1$ modulo $11$, gives $\mathfrak p$.
\item Up to $\mathsf b_{\mathfrak p}^2$ uniform draws $u\in\F_{\mathfrak f}^*$ give the first $\alpha_{\mathbb G}=u^{(\mathfrak f-1)/|\mathbb G|}\ne1$.
\item The algorithm of \Cref{sec:gi-split,sec:gi-quotient,sec:gi-recover} computes the encoding $\tilde x$ of the base point (\Cref{def:gi-instance}).
\end{enumerate}
The description is $\mathsf{pp}=(|\mathbb G|,\mathfrak f,\mathfrak p,\alpha_{\mathbb G},\tilde x)$. The congruences of stages~2--4 are chosen for the following consequences.

\begin{lemma}[Congruences]\label{lem:gi-congruences}\leanref{lem:gi-congruences}
Let $\mathsf b\ge24$ and suppose that stages~1--4 succeed. Then $2^{\mathsf b_{\mathfrak f}-1}\le\mathfrak f<2^{\mathsf b_{\mathfrak f}}$ and $2^{\mathsf b_{\mathfrak p}-1}\le\mathfrak p<2^{\mathsf b_{\mathfrak p}}$, and:
\begin{enumerate}[label=(\alph*)]
\item $-7$ is a non-zero square modulo $\mathfrak f$ and a non-square modulo $\mathfrak p$;
\item $-\mathfrak p$ is a square modulo $\mathfrak f$, and $|\mathbb G|$ divides the order of $\mathfrak p$ modulo $\mathfrak f$;
\item $\mathfrak p\equiv3\pmod4$, $2^{64\mathsf b_{\mathfrak f}}$ divides $\mathfrak p+1$, and $3$ divides $\mathfrak p^2-1$ exactly once;
\item $2+\sqrt{-7}$ is a non-square in $\Bbbk=\F_{\mathfrak p}(\sqrt{-7})$.
\end{enumerate}
\end{lemma}

\begin{proof}
The bounds on $\mathfrak f$ and $\mathfrak p$ are their bit lengths. (a) Since $-7\equiv1\pmod4$, quadratic reciprocity gives $\big(\frac{-7}{\mathfrak f}\big)=\big(\frac{\mathfrak f}7\big)=1$, as $\mathfrak f\equiv1\pmod7$, and $\big(\frac{-7}{\mathfrak p}\big)=\big(\frac{\mathfrak p}7\big)=\big(\frac37\big)=-1$. (b) Since $\mathfrak f\equiv3\pmod4$, $-1$ is a non-square modulo $\mathfrak f$, and so is $\mathfrak p\equiv\mathfrak n$; so $-\mathfrak p$ is a square. If $|\mathbb G|$ did not divide the order of $\mathfrak n$, that order would divide $(\mathfrak f-1)/|\mathbb G|$, against $\mathfrak n^{(\mathfrak f-1)/|\mathbb G|}\ne1$. (c) The first two claims are the congruence modulo $2^{64\mathsf b_{\mathfrak f}}$; and $\mathfrak p\equiv2\pmod9$ gives $\mathfrak p^2-1\equiv3\pmod9$. (d) The norm of $2+\sqrt{-7}$ to $\F_{\mathfrak p}$ is $11$, and an element of $\Bbbk^*$ is a square if and only if its norm is a square in $\F_{\mathfrak p}^*$ (both mean that its $(\mathfrak p^2-1)/2$-th power is $1$). As $\mathfrak p\equiv11\equiv3\pmod4$ and $\mathfrak p\equiv1\pmod{11}$, $\big(\frac{11}{\mathfrak p}\big)=-\big(\frac{\mathfrak p}{11}\big)=-1$.
\end{proof}

Stages~2 and~4 draw primes in arithmetic progressions whose modulus is itself random and large, and the next lemma shows that they succeed without any hypothesis on the zeros of $L$-functions. Only a real zero very close to~$1$ (an exceptional zero) could make a progression poor in primes; we use the theorem of Thorner and Zaman, which accounts for such a zero exactly, and show that at most one value of the random modulus can carry one. For a modulus $m\ge2$, call $m$ \emph{exceptional} if some real Dirichlet character modulo $m$ has an $L$-function with a real zero $\sigma_0$ such that $1-\sigma_0<\delta_m$, where $\delta_m=1/(13\ln(3\cdot4^{U_m}))$; here $U_m=\mathsf b+6$ for the moduli $28|\mathbb G|$ of stage~2 and $U_m=65\mathsf b_{\mathfrak f}+11$ for the moduli $m_{\mathfrak p}$ of stage~4, so that $m<2^{U_m}$. For the modulus $2$ of stage~1 we put $U_m=1$, so that $m\le2^{U_m}$; this modulus has no non-principal character and so is not exceptional.

\begin{lemma}[Primes in the progressions]\label{lem:gi-primes}\leanref{lem:gi-primes}
For all sufficiently large $\mathsf b$ the following hold.
\begin{enumerate}[label=(\alph*)]
\item At most one prime $|\mathbb G|$ of $\mathsf b$ bits makes the modulus of stage~2 exceptional, and, for every $|\mathbb G|$, at most one prime $\mathfrak f$ makes the modulus of stage~4 exceptional.
\item In each of stages~1, 2 and~4, if the modulus $m$ is not exceptional, a trial of bit length $j$ finds a prime with probability at least $1/(4j)$; and the interval contains at least $2^j/(4j\varphi(m))$ primes of the class.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{(a)} Suppose that two values of the random prime give exceptional moduli $m\ne m'$, with real characters $\chi,\chi'$ and zeros $\sigma_0,\sigma'_0$. Both moduli divide $m''=\mathrm{lcm}(m,m')<4^{U_m}$, and the characters $\chi'',\chi'''$ modulo $m''$ induced by $\chi,\chi'$ have $L$-functions that differ from those of $\chi,\chi'$ by finitely many factors $1-\chi(\mathfrak q)\mathfrak q^{-s}$ with $\chi(\mathfrak q)=\pm1$, which do not vanish for real $s>0$; so $\sigma_0$ and $\sigma'_0$ are zeros of $L(s,\chi'')$ and $L(s,\chi''')$. By the zero-free region of McCurley \cite[p.~1]{tz21}, the product of the $L$-functions of all characters modulo $m''$ has at most one zero $s$ with $\mathrm{Re}\,s\ge1-1/(13\ln(m''(|\mathrm{Im}\,s|+3)))$, and such a zero is a simple real zero of a unique non-trivial real character; in particular it has at most one real zero in $[1-1/(13\ln(3m'')),1]$, an interval that contains $[1-\delta_m,1]$. Hence $\chi''=\chi'''$, and $\chi$ and $\chi'$ are induced by one primitive real character $\chi^*$, whose conductor divides $\gcd(m,m')$, that is $28$ at stage~2 and $2^{64\mathsf b_{\mathfrak f}}\cdot693$ at stage~4. A real character modulo $2^e$ factors through $(\Z/8\Z)^*$ (the units congruent to $1$ modulo $8$ are squares), and a real character modulo an odd prime power factors through the prime; so the conductor of $\chi^*$ divides $8\cdot3\cdot7\cdot11$, and $\sigma_0$ is a zero of $L(s,\chi^*)$. There are finitely many such characters, and none of their $L$-functions vanishes on $[1-\mathsf g_0,1]$ for some absolute $\mathsf g_0>0$ (a real zero is either outside McCurley's region for the modulus $1848$, or its exceptional zero, which is bounded away from $1$ by Siegel's bound \cite[Remark~1.2, (1.2)]{tz21}; that $L(1,\chi^*)\ne0$ and continuity would also do). Once $\delta_m<\mathsf g_0$, this contradicts $1-\sigma_0<\delta_m$.

\emph{(b)} Let $c$ be the class, and $\Sigma(x)=\sum\ln\mathfrak q$ over the primes $\mathfrak q\le x$ with $\mathfrak q\equiv c\pmod m$. By \cite[Corollary~1.4 and Remark~1.5]{tz21}, for $x\ge m^{12}$, $\Sigma(x)=\Delta_xx(1+\mathsf E_x)/\varphi(m)$, where $|\mathsf E_x|\le A_{\mathrm{TZ}}(\mathrm e^{-a_{\mathrm{TZ}}\ln x/\ln m}+\mathrm e^{-a_{\mathrm{TZ}}(\ln x)^{3/5}(\ln\ln x)^{-1/5}})$ with absolute $a_{\mathrm{TZ}},A_{\mathrm{TZ}}>0$, and $\Delta_x=1$, or $\Delta_x=1-\chi_1(c)x^{\sigma_1-1}/\sigma_1$ if the modulus has an exceptional zero $\sigma_1$, of the character $\chi_1$, in McCurley's sense (at stage~1, $m=2$ has no non-principal character). If $m$ is not exceptional, $1-\sigma_1\ge\delta_m$ and $\sigma_1>1/2$, so $|\Delta_x-1|\le2\mathrm e^{-\delta_m(j-1)\ln2}$ for $x\ge2^{j-1}$. As $j/U_m\to\infty$, for all sufficiently large $\mathsf b$ we have $j-1\ge12U_m$, so $x=2^j,2^{j-1}$ are at least $m^{12}$, and $|\Delta_x-1|,|\mathsf E_x|\le1/20$. Then $\Sigma(2^j)-\Sigma(2^{j-1})\ge((19/20)^2-(21/20)^2/2)2^j/\varphi(m)=281\cdot2^j/(800\varphi(m))$. Each prime of $(2^{j-1},2^j]$ contributes less than $j$, so the class has more than $281\cdot2^j/(800j\varphi(m))>2^j/(4j\varphi(m))$ primes there, which gives the count; and it has at most $2^{j-1}/m+1\le2^j/m$ integers in $[2^{j-1},2^j)$. A draw fails with probability at most $2^{-\mathsf b_{\mathfrak p}^2}\le1/4$, as each of its attempts succeeds with probability at least $1/2$, and if it succeeds, its output is uniform in the class. So a trial finds a prime with probability at least $(1-2^{-\mathsf b_{\mathfrak p}^2})\cdot281m/(800j\varphi(m))\ge(3/4)\cdot281/(800j)=843/(3200j)>1/(4j)$.
\end{proof}

\begin{lemma}[Stages 1--5]\label{lem:gi-sampler}\leanref{lem:gi-sampler}
For all sufficiently large $\mathsf b$, stages~1--5 of $\mathsf{Setup}(1^{\mathsf b})$ fail with probability at most $2^{-\sqrt{\mathsf b}}/2$. If they succeed, $\alpha_{\mathbb G}$ has order $|\mathbb G|$ in $\F_{\mathfrak f}^*$.
\end{lemma}

\begin{proof}
A draw fails with probability at most $2^{-\mathsf b_{\mathfrak p}^2}$, since each attempt succeeds with probability at least $1/2$. A primality test is exact, so a prime search that succeeds returns a prime uniform among the primes of its interval and class. By \Cref{lem:gi-primes}(b), stage~1 fails with probability at most $(1-1/(4\mathsf b))^{\mathsf b^4}\le\mathrm e^{-\mathsf b^3/4}$, and $|\mathbb G|$ is the exceptional value of \Cref{lem:gi-primes}(a) with probability at most $4\mathsf b\varphi(2)/2^{\mathsf b}$. If it is not, stage~2 fails with probability at most $\mathrm e^{-\mathsf b_{\mathfrak f}^3/4}$, and $\mathfrak f$ is exceptional with probability at most $4\mathsf b_{\mathfrak f}\varphi(28|\mathbb G|)/2^{\mathsf b_{\mathfrak f}}\le112\mathsf b_{\mathfrak f}\cdot2^{\mathsf b-\mathsf b_{\mathfrak f}}$; if it is not, stage~4 fails with probability at most $\mathrm e^{-\mathsf b_{\mathfrak p}^3/4}$. A uniform $\mathfrak n\in\F_{\mathfrak f}^*$ is a non-square with probability $1/2$ and a $|\mathbb G|$-th power with probability $1/|\mathbb G|$, so stage~3 fails with probability at most $(1/2+1/|\mathbb G|)^{\mathsf b_{\mathfrak p}^2}$; and $u^{(\mathfrak f-1)/|\mathbb G|}=1$ with probability $1/|\mathbb G|$, so stage~5 fails with probability at most $|\mathbb G|^{-\mathsf b_{\mathfrak p}^2}$. The sum of these bounds, with at most $3\mathsf b_{\mathfrak p}^4+2\mathsf b_{\mathfrak p}^2$ draws, is at most $2^{-\sqrt{\mathsf b}}/2$ for all sufficiently large $\mathsf b$. Finally $\alpha_{\mathbb G}^{|\mathbb G|}=u^{\mathfrak f-1}=1$ and $\alpha_{\mathbb G}\ne1$, so its order is the prime $|\mathbb G|$.
\end{proof}

\subsection{The action as a map}\label{sec:gi-map}

\paragraph{The orders.} Let $K=\mathbb Q(\sqrt{-7})$, $\theta=(1+\sqrt{-7})/2$, so $\theta^2-\theta+2=0$; $\OK=\Z[\theta]$ is the ring of integers of $K$, with units $\pm1$, and $\mathcal O=\Z+\mathfrak f\OK$ is the order of conductor $\mathfrak f$. The polynomial $X^2-X+2$ has two distinct roots $r_1<r_2$ in $\{0,\dots,\mathfrak f-1\}$ modulo $\mathfrak f$ (its discriminant $-7$ is a non-zero square, \Cref{lem:gi-congruences}(a)), so $\theta\mapsto(r_1,r_2)$ identifies $\OK/\mathfrak f\OK$ with $\F_{\mathfrak f}\times\F_{\mathfrak f}$. Complex conjugation exchanges the two factors ($r_1+r_2\equiv1\pmod{\mathfrak f}$); the norm of $\beta\in\OK$ reduces to $\beta_1\beta_2$ if $\beta$ reduces to $(\beta_1,\beta_2)$; and $\beta\in\mathcal O$ if and only if $\beta_1=\beta_2$.

\paragraph{The starting curve.} Let $E_0\colon y^2=x^3-35x-98$, with $j$-invariant $-3375$, over $\F_{\mathfrak p}\subset\Bbbk$. Its $2$-torsion points have abscissae $7$, $c_1=(-7+\sqrt{-7})/2$ and $\bar c_1$. Let $a_4=3c_1^2-35=(-7-21\sqrt{-7})/2$, and define, with $\theta=(1+\sqrt{-7})/2\in\Bbbk$ in the denominators,
\[
\theta(x,y)=\Big(\frac{x+a_4/(x-c_1)}{\theta^2},\ \frac{y\,(1-a_4/(x-c_1)^2)}{\theta^3}\Big),\qquad \theta(c_1,0)=\theta(\infty)=\infty .
\]
Let $\Fr\in\End(E_0)$ be the $\mathfrak p$-power Frobenius $(x,y)\mapsto(x^{\mathfrak p},y^{\mathfrak p})$, and let $m_0$ be the least non-negative integer with $m_0^2\equiv-\mathfrak p\pmod{\mathfrak f}$ (\Cref{lem:gi-congruences}(b)).

\begin{lemma}[The starting curve]\label{lem:gi-curve}\leanref{lem:gi-curve}
\begin{enumerate}[label=(\alph*)]
\item The map $\theta$ is an endomorphism of $E_0$ of degree $2$ with $\theta^2-\theta+2=0$ in $\End(E_0)$; it acts on the invariant differential as multiplication by $(1+\sqrt{-7})/2$. So $\Z[\theta]\cong\OK$ inside $\End(E_0)$.
\item $\Fr\,\theta=(1-\theta)\Fr$ and $\Fr^2=[-\mathfrak p]$. So $E_0$ is supersingular, the Frobenius of $\Bbbk$ acts on $E_0$ as $[-\mathfrak p]$, and $E_0(\Bbbk)=E_0[\mathfrak p+1]$.
\item The centralizer of $\theta$ in $\End(E_0)\otimes\mathbb Q$ is $\mathbb Q(\theta)\cong K$, and in $\End(E_0)$ it is $\Z[\theta]$.
\end{enumerate}
\end{lemma}

\begin{proof}
We use three facts. The differential $\delta(f)\in\Bbbk$ of an endomorphism $f$ (its action on the invariant differential) is additive \cite[I, p.~33]{milne08} and multiplicative. If $\delta(f)=0$, then $f$ is not étale, hence not separable \cite[I, 8.12]{milne08}, so $f=0$ or $\mathfrak p$ divides $\deg f$. And the degree is a positive definite quadratic form on $\End(E_0)$ (\cite[I, 14.3]{milne08}: $\operatorname{tr}(f\hat f)=2\deg f$), so $\deg(f+f')\le(\sqrt{\deg f}+\sqrt{\deg f'})^2$.

(a) The map is the composite of the translation $x\mapsto x+c_1$, which gives $y^2=x^3+3c_1x^2+a_4x$, the isogeny $(x,y)\mapsto(x+3c_1+a_4/x,\,y(1-a_4/x^2))$ of degree~$2$ onto $Y^2=X^3-6c_1X^2+(9c_1^2-4a_4)X$, the translation $X\mapsto X+2c_1$, which gives $Y^2=X^3-35\theta^4X-98\theta^6$, and the scaling $(X,Y)\mapsto(X/\theta^2,Y/\theta^3)$ back to $E_0$; each identity is a direct computation in $\mathbb Q(\sqrt{-7})$. It fixes the origin, so it is a homomorphism \cite[I, 1.2]{milne08}, of degree~$2$. Near the origin $x/y\mapsto\theta\,x/y+\dots$, so $\delta(\theta)=(1+\sqrt{-7})/2$. By \cite[I, 10.9 and 10.20]{milne08}, the characteristic polynomial of $\theta$ is $X^2-tX+2$ with $t\in\Z$, and $\theta$ satisfies it, since $\End(E_0)$ embeds in the endomorphisms of a Tate module \cite[I, 10.15]{milne08}; positivity gives $t^2\le8$. Applying $\delta$, $(1-t)(1+\sqrt{-7})/2=0$ in $\Bbbk$, so $t\equiv1\pmod{\mathfrak p}$ and $t=1$.

(b) As $E_0$ is defined over $\F_{\mathfrak p}$, $\Fr\,\theta=\theta'\Fr$, where $\theta'$ is $\theta$ with its coefficients raised to the power $\mathfrak p$. As $\mathfrak p$ is inert (\Cref{lem:gi-congruences}(a)), $\delta(\theta')=\delta(\theta)^{\mathfrak p}=1-\delta(\theta)$, so $\theta'-(1-\theta)$ has differential $0$ and degree at most $(\sqrt2+\sqrt2)^2=8<\mathfrak p$; hence $\theta'=1-\theta$. So $2\theta-1$ anticommutes with $\Fr$, and $\Fr$ is conjugate to $-\Fr$ in $\End(E_0)\otimes\mathbb Q$; their characteristic polynomials agree, the trace of $\Fr$ is $0$, and $\Fr^2=[-\mathfrak p]$. Then $[\mathfrak p]=-\Fr^2$ is purely inseparable, so $E_0[\mathfrak p]=0$; the Frobenius of $\Bbbk$ is $\Fr^2=[-\mathfrak p]$, which fixes exactly $E_0[\mathfrak p+1]$.

(c) The endomorphism algebra embeds in $\End(V_{\mathfrak q}E_0)\cong M_2(\mathbb Q_{\mathfrak q})$ for a prime $\mathfrak q\ne\mathfrak p$ \cite[I, 10.15]{milne08}, where $\theta$ has distinct eigenvalues; its centralizer there has dimension~$2$, so the centralizer in $\End(E_0)\otimes\mathbb Q$ is $\mathbb Q(\theta)$. Its elements in $\End(E_0)$ are integral over $\Z$ \cite[I, 10.9]{milne08}, so they lie in $\OK=\Z[\theta]$.
\end{proof}

\paragraph{Lines and oriented curves.} The group $E_0[\mathfrak f]$ is a plane over $\F_{\mathfrak f}$ \cite[I, 7.3]{milne08}, on which $\OK$ acts through $\OK/\mathfrak f\OK$; $\theta$ acts with the eigenvalues $r_1\ne r_2$, on eigenlines $\mathcal E_1,\mathcal E_2$. For $\beta\in\OK$ reducing to $(\beta_1,\beta_2)$, $\beta$ acts on $\mathcal E_i$ as $\beta_i$; for $\alpha\in\F_{\mathfrak f}^*$ we write $[\alpha,1]$ for the automorphism of $E_0[\mathfrak f]$ that is $\alpha$ on $\mathcal E_1$ and $1$ on $\mathcal E_2$. A line $V\subset E_0[\mathfrak f]$ is \emph{admissible} if $V\ne\mathcal E_1,\mathcal E_2$. With generators $Q_i$ of $\mathcal E_i$, the admissible lines are the $\mathfrak f-1$ lines $\langle Q_1+cQ_2\rangle$, $c\in\F_{\mathfrak f}^*$, and $[\alpha,1]\langle Q_1+cQ_2\rangle=\langle Q_1+(c/\alpha)Q_2\rangle$; so $\F_{\mathfrak f}^*$ acts simply transitively on the admissible lines. The Frobenius of $\Bbbk$ acts on $E_0[\mathfrak f]$ as the scalar $-\mathfrak p$, so every line is stable under it. For an admissible line $V$, let $\psi_V\colon E_0\to E_V=E_0/V$ be the quotient isogeny, defined over $\Bbbk$ \cite[I, 8.12 and III, 1.13]{milne08}, and
\[
\tau_V=\psi_V\theta\hat\psi_V\in\End(E_V),\qquad [n+k\mathfrak f\theta]_V=[n]+[k]\tau_V\quad(n,k\in\Z).
\]
Since $\tau_V^2=\mathfrak f\psi_V\theta^2\hat\psi_V=\mathfrak f\tau_V-2\mathfrak f^2$, $c\mapsto[c]_V$ is a ring homomorphism $\mathcal O\to\End(E_V)$, and $\tau_V\psi_V=\psi_V\mathfrak f\theta$ gives $[c]_V\psi_V=\psi_Vc$ for $c\in\mathcal O$. An \emph{oriented curve} is a pair $(E,\tau)$ of an elliptic curve and an endomorphism; $(E,\tau)\cong(E',\tau')$ if there is an isomorphism $\iota\colon E\to E'$ with $\iota\tau=\tau'\iota$. Finally, $V_0=E_0[\mathfrak f]\cap\ker(\Fr+[m_0])$.

\begin{lemma}[Lines]\label{lem:gi-lines}\leanref{lem:gi-lines}
Let $V,V'$ be admissible lines.
\begin{enumerate}[label=(\alph*)]
\item The Frobenius of $\Bbbk$ acts on $E_V$ as $[-\mathfrak p]$, so $E_V(\Bbbk)=E_V[\mathfrak p+1]\supseteq E_V[2^{64\mathsf b_{\mathfrak f}}]$.
\item If $(E_V,\tau_V)\cong(E_{V'},\tau_{V'})$, then $V=V'$.
\item $V_0$ is an admissible line.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) As $\psi_V$ is defined over $\Bbbk$, the Frobenius $\Phi$ of $\Bbbk$ on $E_V$ satisfies $\Phi\psi_V=\psi_V[-\mathfrak p]=[-\mathfrak p]\psi_V$, and $\psi_V$ is surjective. The rest is \Cref{lem:gi-congruences}(c).

(b) Let $\iota$ be such an isomorphism and $\varepsilon=\hat\psi_{V'}\iota\psi_V\in\End(E_0)$, of degree $\mathfrak f^2$. Then $\mathfrak f\varepsilon\theta=\hat\psi_{V'}\iota\tau_V\psi_V=\hat\psi_{V'}\tau_{V'}\iota\psi_V=\mathfrak f\theta\varepsilon$, so $\varepsilon$ commutes with $\theta$, and $\varepsilon\in\OK$ by \Cref{lem:gi-curve}(c). Its kernel contains $V=\langle Q_1+cQ_2\rangle$ with $c\ne0$, so both components of its reduction vanish and $\varepsilon\in\mathfrak f\OK$; as its norm is $\mathfrak f^2$, $\varepsilon=\pm\mathfrak f$. Then $\psi_{V'}\varepsilon=\pm\mathfrak f\psi_{V'}$ and $\psi_{V'}\hat\psi_{V'}\iota\psi_V=\mathfrak f\iota\psi_V$, so $\iota\psi_V=\pm\psi_{V'}$, and $V=\ker\psi_V=\ker\psi_{V'}=V'$.

(c) On $E_0[\mathfrak f]$, $\Fr^2=-\mathfrak p=m_0^2$. If $\Fr$ were a scalar there, $\Fr\theta=(1-\theta)\Fr$ would give $2\theta=1$ on $E_0[\mathfrak f]$, against $r_1\ne r_2$. So $E_0[\mathfrak f]$ is the sum of the lines $\ker(\Fr\mp[m_0])$, and $2\theta-1$, which anticommutes with $\Fr$, exchanges them. An eigenline of $\theta$ is stable under $2\theta-1$, so $V_0$ is not one.
\end{proof}

\begin{lemma}[Horizontal isogenies]\label{lem:gi-horizontal}\leanref{lem:gi-horizontal}
Let $V$ be admissible, $\alpha\in\F_{\mathfrak f}^*$, $V'=[\alpha,1]V$, and $\beta\in\OK$ reducing to $(\alpha,1)$ with $\mathfrak p\nmid\Nm\beta$. There is a unique isogeny $f_\beta\colon E_V\to E_{V'}$ with $f_\beta\psi_V=\psi_{V'}\beta$; it has degree $\Nm\beta$, and $\tau_{V'}f_\beta=f_\beta\tau_V$. If $\beta'$ is another such element, then $\bar\beta'\beta\in\mathcal O$ and $\hat f_{\beta'}f_\beta=[\bar\beta'\beta]_V$.
\end{lemma}

\begin{proof}
Since $\beta$ acts on $E_0[\mathfrak f]$ as $[\alpha,1]$, $V\subseteq\ker(\psi_{V'}\beta)$ and $\psi_{V'}\beta$ factors uniquely as $f_\beta\psi_V$ \cite[I, 8.12]{milne08}; comparing degrees, $\mathfrak f\deg f_\beta=\mathfrak f\Nm\beta$. Next, $\tau_{V'}f_\beta\psi_V=\tau_{V'}\psi_{V'}\beta=\psi_{V'}\mathfrak f\theta\beta=f_\beta\psi_V\mathfrak f\theta=f_\beta\tau_V\psi_V$, and $\psi_V$ is surjective. The element $\bar\beta'\beta$ reduces to $(1,\alpha)(\alpha,1)=(\alpha,\alpha)$, so it lies in $\mathcal O$. We claim $\hat f_{\beta'}\psi_{V'}=\psi_V\bar\beta'$: composing the difference with $f_{\beta'}$ gives $\psi_{V'}\beta'\bar\beta'-[\Nm\beta']\psi_{V'}=0$, and an isogeny composed with a non-zero homomorphism is non-zero. Then $\hat f_{\beta'}f_\beta\psi_V=\hat f_{\beta'}\psi_{V'}\beta=\psi_V\bar\beta'\beta=[\bar\beta'\beta]_V\psi_V$.
\end{proof}

The action of $\F_{\mathfrak f}^*$ on lines is the action of a class group, which \Cref{sec:g-assumption} uses. For $\alpha\in\F_{\mathfrak f}^*$, let $I(\alpha)\subset\OK$ be the set of elements whose reduction lies on the line through $(\alpha,1)$ in $\F_{\mathfrak f}^2$.

\begin{lemma}[The class group]\label{lem:gi-classgroup}\leanref{lem:gi-classgroup}
\begin{enumerate}[label=(\alph*)]
\item Each $I(\alpha)$ is an invertible ideal of $\mathcal O$, $I(\alpha)I(\alpha')=I(\alpha\alpha')$, and $I(\alpha)$ is principal only if $\alpha=1$. So $\alpha\mapsto[I(\alpha)]$ embeds $\F_{\mathfrak f}^*$ in the class group $\Cl(\mathcal O)$, whose order is even, and every homomorphism $\Cl(\mathcal O)\to\{\pm1\}$ is trivial on the image of the subgroup of order $|\mathbb G|$.
\item In \Cref{lem:gi-horizontal}, the ideal $\beta I(\alpha^{-1})$ of $\mathcal O$ lies in the class of $I(\alpha^{-1})$, and $\ker f_\beta=\{P\in E_V:[c]_VP=0\text{ for all }c\in\beta I(\alpha^{-1})\}$. So $[\alpha,1]$ acts on the curves $E_V$ as the class $[I(\alpha^{-1})]$ acts on $\mathcal O$-oriented curves.
\item The orientation $c\mapsto[c]_V$ is primitive: it does not extend to $\OK$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let $\beta_\alpha\in\OK$ reduce to $(\alpha,1)$, a unit of $\OK\otimes\Z_{\mathfrak f}$. The lattice $\beta_\alpha(\mathcal O\otimes\Z_{\mathfrak f})$ contains $\mathfrak f(\OK\otimes\Z_{\mathfrak f})$ and reduces to the line through $(\alpha,1)$, so it equals $I(\alpha)\otimes\Z_{\mathfrak f}$; at primes other than $\mathfrak f$, $I(\alpha)$ and $\mathcal O$ both become the maximal order. So $I(\alpha)$ is locally principal, hence invertible, and the products agree locally everywhere, hence globally. If $I(\alpha)=c\mathcal O$, then $c\OK=I(\alpha)\OK=\OK$, so $c=\pm1$ and the line is that of $(1,1)$. The order of $\Cl(\mathcal O)$ is then a multiple of $\mathfrak f-1$, which is even; and a homomorphism to $\{\pm1\}$ is trivial on a group of odd order.

(b) $\beta I(\alpha^{-1})\subseteq\mathcal O$ since its elements reduce to multiples of $(\alpha,1)(\alpha^{-1},1)$. It contains $\Nm\beta=\beta\bar\beta$ (as $\bar\beta$ reduces to $(1,\alpha)\in\F_{\mathfrak f}(\alpha^{-1},1)$) and $\mathfrak f\beta$. If $\beta Q=0$, then for every $c'\in I(\alpha^{-1})$, $[\beta c']_V\psi_VQ=\psi_Vc'\beta Q=0$, so $\psi_V(\ker\beta)$ lies in the common kernel. Conversely, let $P$ be in the common kernel. As $\Nm\beta$ is in the ideal, $P\in E_V[\Nm\beta]$; as $\mathfrak f\nmid\Nm\beta$, $\psi_V$ maps $E_0[\Nm\beta]$ bijectively onto $E_V[\Nm\beta]$, so $P=\psi_VQ$ with $Q\in E_0[\Nm\beta]$. As $\mathfrak f\beta$ is in the ideal, $\psi_V\mathfrak f\beta Q=[\mathfrak f\beta]_VP=0$, so $\mathfrak f\beta Q\in V$. Also $\beta Q\in E_0[\Nm\beta]$, so $\mathfrak f\beta Q\in V\cap E_0[\Nm\beta]=0$, and $\beta Q\in E_0[\mathfrak f]\cap E_0[\Nm\beta]=0$. Finally $\ker f_\beta=\psi_V(\ker\psi_{V'}\beta)=\psi_V(\ker\beta)$, since $\ker\psi_{V'}\beta=\ker\beta+V$.

(c) If $\tau_V=\mathfrak f\theta_V$ for some $\theta_V\in\End(E_V)$, then $\psi_V\theta\mathfrak f=\tau_V\psi_V=\mathfrak f\theta_V\psi_V$, so $\psi_V\theta=\theta_V\psi_V$ vanishes on $V$ and $\theta V=V$, against admissibility.
\end{proof}

\subsection{Canonical encodings}\label{sec:gi-encoding}

Let $E$ be an elliptic curve over $\Bbbk$ whose $\Bbbk$-Frobenius is $[-\mathfrak p]$, with $j=j(E)\notin\{0,1728\}$, and let $\tau\in\End(E)$. Let $c_j=j/(1728-j)$; the two curves
\[
E_{j,w}\colon y^2=x^3+3c_jw^2x+2c_jw^3,\qquad w\in\{1,\ 2+\sqrt{-7}\},
\]
have $j$-invariant $j$ and are quadratic twists of each other by a non-square (\Cref{lem:gi-congruences}(d)); the \emph{canonical model} $E_{\mathrm{can}}$ is the one whose $\Bbbk$-Frobenius is $[-\mathfrak p]$. On it, order the roots $e_1,e_2,e_3$ of the cubic by their integer coordinates in the basis $1,\sqrt{-7}$, let $P_1=(e_1,0)$ and $P_2=(e_2,0)$, and halve each $32\mathsf b_{\mathfrak f}-1$ times, taking at each step the first half in the same order. This gives the \emph{canonical basis} $(P_1,P_2)$ of $E_{\mathrm{can}}[\mathsf D]$. For an isomorphism $\iota\colon E\to E_{\mathrm{can}}$, the \emph{encoding} $\enc(E,\tau)$ is the string of $j$ and of the two points $\iota\tau\iota^{-1}(P_i)$: each element of $\Bbbk$ in the basis $1,\sqrt{-7}$ with $2\mathsf b_{\mathfrak p}$ bits, and each point with one bit that marks infinity, $10\mathsf b_{\mathfrak p}+2$ bits in all.

The halving rule is classical. If $y^2=(x-e_1)(x-e_2)(x-e_3)$ and $(x_0,y_0)\ne\infty$, choose square roots $\sigma_i$ of $x_0-e_i$ with $\sigma_1\sigma_2\sigma_3=-y_0$, and let $s=\sigma_1\sigma_2+\sigma_1\sigma_3+\sigma_2\sigma_3$. Then $(x_0+s,\,-y_0-s(\sigma_1+\sigma_2+\sigma_3))$ lies on the curve and doubles to $(x_0,y_0)$: one checks it by substitution, using $x_0+s-e_i=(\sigma_i+\sigma_{i'})(\sigma_i+\sigma_{i''})$ for $\{i,i',i''\}=\{1,2,3\}$ and the slope $-(\sigma_1+\sigma_2+\sigma_3)$ of the tangent. Conversely, if $(x_0,y_0)$ has a half over $\Bbbk$, every $x_0-e_i$ is a square in $\Bbbk$, by the duplication formula.

\begin{lemma}[Canonical encodings]\label{lem:gi-encoding}\leanref{lem:gi-encoding}
Let $(E,\tau)\cong(E_V,\tau_V)$ for an admissible line $V$.
\begin{enumerate}[label=(\alph*)]
\item The automorphisms of $E$ are $\pm1$, and $j(E)\notin\{0,1728\}$.
\item $\enc(E,\tau)$ is well defined: it depends neither on $\iota$ nor on the choice of $(E,\tau)$ in its isomorphism class.
\item If $(E',\tau')$ also satisfies the hypothesis and $\enc(E',\tau')=\enc(E,\tau)$, then $(E',\tau')\cong(E,\tau)$.
\item Given a Weierstrass model of $E$ and the values of $\tau$ on a basis of $E[\mathsf D]$, $\enc(E,\tau)$ is computed by a deterministic algorithm in time polynomial in $\mathsf b_{\mathfrak p}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) For an automorphism $u$ of $E$, $u\tau u^{-1}-\tau$ has differential $0$ and degree at most $(\sqrt{2\mathfrak f^2}+\sqrt{2\mathfrak f^2})^2=8\mathfrak f^2<\mathfrak p$, so it is $0$, as in the proof of \Cref{lem:gi-curve}(b). So $u$ commutes with $\tau$, whose characteristic polynomial $X^2-\mathfrak fX+2\mathfrak f^2$ has distinct roots; as in \Cref{lem:gi-curve}(c), $u\in\mathbb Q(\tau)\cong K$, a root of unity, so $u=\pm1$. Curves with $j=1728$ or $j=0$ have the automorphisms $(x,y)\mapsto(-x,iy)$ of $y^2=x^3+ax$ or $(x,y)\mapsto(\zeta_3x,y)$ of $y^2=x^3+b$.

(b) The curves $E$ and $E_{\mathrm{can}}$ have the same $j$-invariant, so they are isomorphic over an algebraic closure; an isomorphism commutes with the Frobenius $[-\mathfrak p]$ of both, hence is defined over $\Bbbk$, and any two differ by $\pm1$, which commutes with $\tau$. The canonical basis depends only on $j$. An isomorphism of oriented curves composed with $\iota$ is another choice of $\iota$.

(c) Equal encodings give the same $j$, and the two orientations transported to $E_{\mathrm{can}}$ agree on $P_1,P_2$, hence on $E_{\mathrm{can}}[\mathsf D]$. Their difference vanishes on $\mathsf D^2$ points, so it is $0$ or of degree at least $\mathsf D^2=2^{64\mathsf b_{\mathfrak f}}$; its degree is at most $8\mathfrak f^2<2^{2\mathsf b_{\mathfrak f}+3}$, so it is $0$.

(d) The canonical model is fixed by $j$ and by the twist; the right twist is the one on which $(e_1,0)$ has a half: on it $E_{\mathrm{can}}(\Bbbk)=E_{\mathrm{can}}[\mathfrak p+1]\supseteq E_{\mathrm{can}}[2^{64\mathsf b_{\mathfrak f}}]$ (\Cref{lem:gi-congruences}(c)), while on the other twist the Frobenius is $[\mathfrak p]$, the rational points form $E[\mathfrak p-1]$ and $4\nmid\mathfrak p-1$. An isomorphism of short Weierstrass models with coefficients $(A,C)$ and $(A',C')$ is $(x,y)\mapsto(h^2x,h^3y)$ with $h^2=(C'/C)/(A'/A)$. The roots of the cubic lie in $\Bbbk$ and are found by Cardano's formulas, with cube roots by powering (as $3$ divides $\mathfrak p^2-1$ once, raising to the inverse of $3$ modulo $(\mathfrak p^2-1)/3$ gives a cube root of every cube) and square roots by the Tonelli--Shanks method with the known non-square $2+\sqrt{-7}$. Halving needs the same square roots. The transported values $\iota\tau\iota^{-1}$ on the canonical basis follow by expressing the canonical basis in the given one: in the group $E[\mathsf D]\cong(\Z/\mathsf D\Z)^2$, the coordinates are found two bits at a time from the top, by four comparisons after multiplying by powers of~$2$.
\end{proof}

\begin{definition}[The instance]\label{def:gi-instance}\leanref{def:gi-instance}
For a description $\mathsf{pp}=(|\mathbb G|,\mathfrak f,\mathfrak p,\alpha_{\mathbb G},\tilde x)$ output by $\mathsf{Setup}$: $\mathbb G=\Z_{|\mathbb G|}$; for an admissible line $V$, $x_V=\enc(E_V,\tau_V)$; $\mathcal X=\{x_V:V=[\alpha_{\mathbb G}^{\mathfrak g},1]V_0,\ \mathfrak g\in\mathbb G\}$; $\mathfrak g\star x_V=x_{[\alpha_{\mathbb G}^{\mathfrak g},1]V}$; and $\tilde x=x_{V_0}$.
\end{definition}

By \Cref{lem:gi-lines}(b) and \Cref{lem:gi-encoding}(c), $x_V$ determines $V$, so $\star$ is well defined. Since $\F_{\mathfrak f}^*$ acts simply transitively on the admissible lines and $\alpha_{\mathbb G}$ has order $|\mathbb G|$ (\Cref{lem:gi-sampler}), $\mathcal X$ has exactly $|\mathbb G|$ elements and $\mathbb G$ acts on it freely and transitively. By \Cref{lem:gi-classgroup}, this is the action of a subgroup of order $|\mathbb G|$ of $\Cl(\mathcal O)$ on primitively $\mathcal O$-oriented curves. It remains to compute $x_{V'}$ from $x_V$ and $V'=[\alpha,1]V$, and to compute $x_{V_0}$.

The \emph{twist} of an oriented curve $(E,\tau)$ is $(E^{(\mathfrak p)},\allowbreak\Fr\hat\tau\Fr^{-1})$, where $E^{(\mathfrak p)}$ has the coefficients of $E$ raised to the power $\mathfrak p$ and $\Fr\colon E\to E^{(\mathfrak p)}$ is the $\mathfrak p$-power Frobenius isogeny; it intertwines the action of an ideal class with that of the conjugate class, as KLaPoTi state following Wesolowski \cite[Section~6.3]{klapoti25}.

\begin{proposition}[Frobenius conjugation]\label{rem:gi-twist}\leanref{rem:gi-twist}
On the instance, the twist of $(E_V,\tau_V)$ is $(E_{\Fr(V)},\allowbreak\tau_{\Fr(V)})$, and $(\mathfrak g\star\tilde x)^{\mathrm t}=(-\mathfrak g)\star\tilde x$ for every $\mathfrak g\in\mathbb G$, where $x^{\mathrm t}$ is the encoding of the twist of the oriented curve that $x$ encodes. So $x\mapsto x^{\mathrm t}$ maps $\mathcal X$ to itself and satisfies $(\mathfrak g\star x)^{\mathrm t}=(-\mathfrak g)\star x^{\mathrm t}$ for all $\mathfrak g\in\mathbb G$ and $x\in\mathcal X$; it is computed from encodings.
\end{proposition}

\begin{proof}
As $E_0$ is defined over $\F_{\mathfrak p}$, $E_V^{(\mathfrak p)}=E_0/\Fr(V)$, and $\Fr\hat\tau_V\Fr^{-1}$ is $\hat\tau_V=[\mathfrak f]-\tau_V$ with its coefficients raised to the power $\mathfrak p$, which is $\mathfrak f-\psi_{\Fr(V)}(1-\theta)\hat\psi_{\Fr(V)}=\tau_{\Fr(V)}$ by the proof of \Cref{lem:gi-curve}(b). The relation $\Fr\theta=(1-\theta)\Fr$ shows that $\Fr$ exchanges $\mathcal E_1$ and $\mathcal E_2$, so $\Fr\circ[\alpha,1]=[1,\alpha]\circ\Fr$, and $[1,\alpha]$ and $[\alpha^{-1},1]$ act alike on lines; and $\Fr(V_0)=V_0$. Hence the twist maps $\mathfrak g\star\tilde x$ to $(-\mathfrak g)\star\tilde x$ for every $\mathfrak g\in\mathbb G$: it maps $\mathcal X$ to itself and satisfies $(\mathfrak g\star x)^{\mathrm t}=(-\mathfrak g)\star x^{\mathrm t}$. It is computed from encodings: the values of the twisted orientation on the basis $\Fr(P_1),\Fr(P_2)$ are the values $\mathfrak fP_i-\tau(P_i)$ with their coordinates raised to the power $\mathfrak p$, which \Cref{lem:gi-encoding}(d) makes canonical.
\end{proof}

\subsection{An isogeny of smooth degree}\label{sec:gi-split}

The wanted isogeny ($\psi_{V_0}$ at setup, $f_\beta$ for the action) has a large degree without small factors. We embed it into an isogeny of products of curves whose degree is $S^{32}$, where $S$ is a product of small primes, and whose kernel is known explicitly; \Cref{sec:gi-quotient} computes that isogeny one prime at a time.

\begin{lemma}[Embedding]\label{lem:gi-split}\leanref{lem:gi-split}
Let $E$ be an elliptic curve over $\Bbbk$ and $\gamma\in\End(E)$ an endomorphism defined over $\Bbbk$, of degree $d_1d_2$, with $d_1,d_2$ odd, coprime to each other and to $\mathfrak p$. Let $S$ be coprime to $\mathfrak pd_1d_2$, and let $u_1,u_2>0$ satisfy $u_1d_1+u_2d_2=S$ and $\gcd(u_1,u_2)=1$. For $i=1,2$ let $\mathbf X_i$ be the matrix of left multiplication by an integral quaternion of norm $u_i$ on the coordinates $1,\mathbf i,\mathbf j,\mathbf k$, so $\mathbf X_i^\top\mathbf X_i=\mathbf X_i\mathbf X_i^\top=u_i\mathbf I_4$, and let $\mathbf X=\mathbf X_1\otimes\mathbf I_4$ and $\mathbf Y=\mathbf I_4\otimes\mathbf X_2$. Let $f_i\colon E\to E_i=E/\ker(\gamma)[d_i]$ be the quotients, of degrees $d_1$ and $d_2$, and let $h_1\colon E\to E_1$ and $h_2\colon E\to E_2$ be the isogenies with $\gamma=\hat h_1f_1=\hat h_2f_2$. Then
\[
\Psi=\begin{pmatrix}\mathbf Xf_1&\mathbf Yh_1\\-\mathbf Y^\top f_2&\mathbf X^\top h_2\end{pmatrix}\colon E^{32}\to E_1^{16}\times E_2^{16}
\]
satisfies $\Psi^\dagger\Psi=[S]$; it is an isogeny of degree $S^{32}$ defined over $\Bbbk$, and
\[
\ker\Psi=\big\{\big(-(u_1d_1)^{-1}\mathbf X^\top\mathbf Y\hat\gamma(Z),\,Z\big):Z\in E[S]^{16}\big\},
\]
with $(u_1d_1)^{-1}$ the inverse modulo $S$. In particular $\ker\Psi\cong(\Z/S\Z)^{32}$.
\end{lemma}

\begin{proof}
Since $\ker f_1\subseteq\ker\gamma$, $\gamma=gf_1$ for an isogeny $g\colon E_1\to E$ of degree $d_2$ \cite[I, 8.12]{milne08}, and $h_1=\hat g$; likewise for $h_2$, of degree $d_1$. As $\gamma$ is defined over $\Bbbk$, its kernel and the kernels of $f_1,f_2$ are stable under the Frobenius of $\Bbbk$, so all four isogenies are defined over $\Bbbk$ \cite[I, 8.12 and III, 1.13]{milne08}. Integer matrices commute with isogenies acting diagonally, and $\hat f_1h_1=\hat f_2h_2=\hat\gamma$. So the blocks of $\Psi^\dagger\Psi$ are
\[
\mathbf X^\top\mathbf X\,\hat f_1f_1+\mathbf Y\mathbf Y^\top\hat f_2f_2=(u_1d_1+u_2d_2)\mathbf I=S\mathbf I,\qquad \mathbf X^\top\mathbf Y\,\hat f_1h_1-\mathbf Y\mathbf X^\top\hat f_2h_2=(\mathbf X^\top\mathbf Y-\mathbf Y\mathbf X^\top)\hat\gamma=0
\]
on the diagonal and above it (with $\mathbf X^\top\mathbf Y=\mathbf X_1^\top\otimes\mathbf X_2=\mathbf Y\mathbf X^\top$), and the same on the other diagonal block, with $u_2d_2+u_1d_1$; the lower block is the adjoint of the upper one. As $\deg\Psi^\dagger=\deg\Psi$ and $\deg[S]=S^{64}$ on $E^{32}$ \cite[I, 7.2]{milne08}, $\deg\Psi=S^{32}$, coprime to $\mathfrak p$; so $\Psi$ is separable, $|\ker\Psi|=S^{32}$, and $\ker\Psi\subseteq E^{32}[S]$. For $(W,Z)\in\ker\Psi$, applying $(\mathbf Xf_1)^\dagger=\mathbf X^\top\hat f_1$ to the first block row gives $u_1d_1W+\mathbf X^\top\mathbf Y\hat\gamma(Z)=0$. Since $\gcd(u_1,u_2)=1$ and $\gcd(d_1d_2,S)=1$, a prime dividing $S$ and $u_1d_1$ would divide $u_1$ and $u_2d_2$, hence $u_2$; so $u_1d_1$ is invertible modulo $S$, and $(W,Z)$ lies in the displayed set, which has $|E[S]^{16}|=S^{32}$ elements. So the two sets are equal.
\end{proof}

The $\dagger$-relation says that $\Psi$ pulls back the product principal polarization of $E_1^{16}\times E_2^{16}$ to $S$ times that of $E^{32}$. We use the embedding in two settings.

\begin{lemma}[The two embeddings]\label{lem:gi-split-params}\leanref{lem:gi-split-params}
Let $\mathsf b\ge24$ and suppose that stages~1--5 of $\mathsf{Setup}$ succeed.
\begin{enumerate}[label=(\alph*)]
\item \emph{Setup.} Of the two even integers in $[0,4\mathfrak f)$ congruent to $m_0$ modulo $\mathfrak f$, let $m'_0$ be the smaller one with $\mathfrak f^2\nmid\mathfrak p+m_0'^2$. Let $E=E_0$, $\gamma=\Fr+[m'_0]$, $d_1=\mathfrak f$ and $d_2=(\mathfrak p+m_0'^2)/\mathfrak f$. Then $\gamma$ satisfies the hypotheses of \Cref{lem:gi-split}, $\ker(\gamma)[\mathfrak f]=V_0$ and $\hat\gamma=-\Fr+[m'_0]$. Let $S_0$ be the product of the odd primes not dividing $\mathfrak pd_1d_2$, taken in increasing order until the product exceeds $8d_1d_2$; they are fewer than $\mathsf b_{\mathfrak p}$, and all less than $32\mathsf b_{\mathfrak p}$.
\item \emph{Action.} Let $V$ be admissible and $\alpha\in\F_{\mathfrak f}^*\setminus\{1\}$. Let $\beta_1=x_1+y_1\theta$ with $x_1,y_1\in[0,4\mathfrak f)$, $\beta_1$ reducing to $(\alpha,1)$ and $\beta_1\equiv1\pmod{4\OK}$, and $d_1=\Nm\beta_1$; let $\beta_2=x_2+y_2\theta$ with $x_2,y_2\in[0,4d_1\mathfrak f)$, reducing to $(\alpha,1)$, with $\beta_2\equiv1\pmod{4d_1\OK}$, and $d_2=\Nm\beta_2$. Let $E=E_V$ and $\gamma=[\bar\beta_2\beta_1]_V$, and $S_0=\mathsf D$. Then $\gamma$ satisfies the hypotheses of \Cref{lem:gi-split}, with $f_1=f_{\beta_1}$ and $h_1=f_{\beta_2}$ up to an isomorphism $E_1\cong E_{[\alpha,1]V}$, $d_1\equiv d_2\equiv1\pmod4$, $d_1d_2<2^{32\mathsf b_{\mathfrak f}-3}$, and $\hat\gamma=[\beta_2\bar\beta_1]_V$.
\item In both cases, let $u_1\in[1,4d_2]$ be the integer with $u_1\equiv3\pmod4$ and $u_1d_1\equiv S_0\pmod{d_2}$, let $u_2=(S_0-u_1d_1)/d_2$ and $\mathsf g=\gcd(u_1,u_2)$, and replace $u_1,u_2$ by $u_1/\mathsf g,u_2/\mathsf g$ and let $S=S_0/\mathsf g$. Then $u_1,u_2,S$ satisfy the hypotheses of \Cref{lem:gi-split}. In case~(b), $\mathsf g=1$, $u_1\equiv3$ and $u_2\equiv1\pmod4$; in case~(a), $u_1$ is odd, $u_2$ is even, and $S$ is a product of distinct primes less than $32\mathsf b_{\mathfrak p}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The endomorphism $\gamma=\Fr+[m'_0]$ is defined over $\F_{\mathfrak p}\subset\Bbbk$, as $E_0$ and $\Fr$ are. The characteristic polynomial of $\Fr$ is $X^2+\mathfrak p$ (\Cref{lem:gi-curve}(b)), so $\deg\gamma=\mathfrak p+m_0'^2=d_1d_2$, which is odd and divisible by $\mathfrak f$. If both even candidates $m$ and $m+2\mathfrak f$ had $\mathfrak f^2\mid\mathfrak p+m^2$, then $\mathfrak f^2$ would divide $4\mathfrak f(m+\mathfrak f)$, so $\mathfrak f\mid m$ and $\mathfrak f\mid\mathfrak p$; so $m'_0$ exists and $\gcd(d_1,d_2)=1$. As $0<m'_0<4\mathfrak f<\mathfrak p$, $\mathfrak p\nmid d_1d_2$. On $E_0[\mathfrak f]$, the eigenvalues of $\Fr$ are $\pm m_0$ (proof of \Cref{lem:gi-lines}(c)), so the kernel of $\gamma$ there is $V_0$, and $\ker(\gamma)[\mathfrak f]$ has order $\mathfrak f$. As $\Fr+\hat\Fr=[0]$, $\hat\gamma=-\Fr+[m'_0]$. Next, $d_1d_2<2^{\mathsf b_{\mathfrak p}}+16\mathfrak f^2<2^{\mathsf b_{\mathfrak p}+1}$ and $\mathfrak pd_1d_2<2^{2\mathsf b_{\mathfrak p}+1}$. By \Cref{lem:dyadic-primes} with $\mathsf x=16\mathsf b_{\mathfrak p}$, the primes in $(16\mathsf b_{\mathfrak p},32\mathsf b_{\mathfrak p}]$ have product at least $2^{32\mathsf b_{\mathfrak p}/3-(\sqrt{32\mathsf b_{\mathfrak p}}+1)\log(32\mathsf b_{\mathfrak p})}>2^{3\mathsf b_{\mathfrak p}+6}$ for $\mathsf b_{\mathfrak p}\ge24^4$, so those of them that do not divide $\mathfrak pd_1d_2$ have product greater than $2^{\mathsf b_{\mathfrak p}+5}>8d_1d_2$; the search therefore stops below $32\mathsf b_{\mathfrak p}$, and after fewer than $(\mathsf b_{\mathfrak p}+4)/\log3+1<\mathsf b_{\mathfrak p}$ primes, each at least~$3$.

(b) The coefficients exist and are unique by the Chinese remainder theorem ($r_1\ne r_2$), and $\Nm(x+y\theta)=x^2+xy+2y^2$ gives $d_1<64\mathfrak f^2$ and $d_2<64d_1^2\mathfrak f^2$, so $d_1d_2<2^{24}\mathfrak f^8<2^{32\mathsf b_{\mathfrak f}-3}<\mathfrak p$. Since $\beta_1\equiv1\pmod4$ and $\beta_2\equiv1\pmod{4d_1}$, $d_1\equiv1\pmod4$ and $d_2\equiv1\pmod{4d_1}$, so both are odd and coprime. By \Cref{lem:gi-horizontal}, $\gamma=\hat f_{\beta_2}f_{\beta_1}$ has degree $d_1d_2$, and $\ker(\gamma)[d_1]=\ker f_{\beta_1}$, as the first contains the second and both have order $d_1$. It is defined over $\Bbbk$, as it is built from $\psi_V$, $\theta$ and $\hat\psi_V$, all defined over $\Bbbk$; equivalently, it commutes with the Frobenius of $\Bbbk$ on $E_V$, which is the central $[-\mathfrak p]$ (\Cref{lem:gi-lines}(a)). The dual of $[c]_V$ is $[\bar c]_V$, as their sum is $[c+\bar c]$.

(c) As $d_1$ is invertible modulo the odd $d_2$, $u_1$ exists. Then $d_2\mid S_0-u_1d_1$, and $S_0-u_1d_1\ge S_0-4d_1d_2>S_0/2>0$, as $S_0>8d_1d_2$ in both cases. The integer $\mathsf g$ is odd and divides $S_0$. In case~(b), $S_0$ is a power of~$2$, so $\mathsf g=1$, and $S_0\equiv0$, $d_1\equiv d_2\equiv1$, $u_1\equiv3\pmod 4$ give $u_2\equiv1\pmod4$. In case~(a), $S_0$ is a product of distinct primes, and $u_2d_2=S_0-u_1d_1$ is even with $d_2$ odd. Division by the odd $\mathsf g$ keeps parities, and afterwards $\gcd(u_1,u_2)=1$ and $u_1d_1+u_2d_2=S$, which is coprime to $\mathfrak pd_1d_2$.
\end{proof}

The quaternions of norms $u_1$ and $u_2$ are found by the unconditional randomized algorithm of Pollack and Treviño \cite[Section~4]{pt18}, which takes an expected $O((\log u)^2/\log\log u)$ operations on integers of $O(\log u)$ bits for an input $u$; its output is checked. The proof of \Cref{lem:gi-split} uses that $u_1d_1$ is coprime to $u_2d_2$, that is, to $S$; this needs $\gcd(u_1,u_2)=1$ as well as $S$ coprime to $d_1d_2$. Part~(c) of \Cref{lem:gi-split-params} makes $u_1$ and $u_2$ coprime by dividing by $\mathsf g$, which passes to a divisor of $S_0$, as Page and Robert do in the proof of \cite[Theorem~2.9]{pr24}.

\paragraph{Torsion over extensions.} At setup, a prime $l\mid S$ needs a basis of $E_0[l]$. As the Frobenius of $\Bbbk$ is $[-\mathfrak p]$ and $(-\mathfrak p)^{l-1}\equiv1\pmod l$, $E_0[l]\subseteq E_0(\Bbbk_{l-1})=E_0[\mathfrak p^{l-1}-1]$. A uniform monic polynomial of degree $n=l-1$ over $\Bbbk$ is irreducible with probability at least $1/(2n)$, and irreducibility is tested by $\gcd(X^{|\Bbbk|^i}-X,\cdot)=1$ for $1\le i\le n/2$. A uniform point of $E_0(\Bbbk_n)$ is drawn by a uniform abscissa (with one extra value for $\infty$) and a sign, where a point with $y=0$, and $\infty$, are accepted for one sign only, so that every point has the same probability; a draw is accepted with probability at least $1/4$, with square roots computed from a sampled non-square; multiplied by $(\mathfrak p^n-1)/l$, it is uniform in $E_0[l]$, and two such points form a basis with probability at least $(1-l^{-2})(1-l^{-1})\ge3/8$, which is checked by listing their $l^2$ combinations. Each of these searches makes at most $\mathsf b_{\mathfrak p}^{10}$ trials. In the action, $S=\mathsf D$ and $E_V[\mathsf D]\subseteq E_V(\Bbbk)$ (\Cref{lem:gi-lines}(a)), and no extension or search is needed.

\subsection{Quotients one prime at a time}\label{sec:gi-quotient}

We compute $\Psi$ as a chain of quotients by subgroups of prime exponent, each between principally polarized abelian varieties of dimension~$32$ given by projective coordinates. One step needs three things: coordinates in which sections of powers of the polarization are polynomials (\Cref{lem:gi-coords}); enough known points to pin down any such polynomial (\Cref{lem:gi-interp}); and the linear algebra of the quotient itself (\Cref{lem:gi-step,lem:gi-descent}). \Cref{lem:gi-chain} gives the points along the chain.

\paragraph{Setting.} Let $(A,\Lambda)$ be a principally polarized abelian variety of dimension~$32$ over $\Bbbk$ whose $\Bbbk$-Frobenius is $[-\mathfrak p]$, let $\mathcal M$ be a symmetric line bundle with $\Lambda_{\mathcal M}=\Lambda$, where $\Lambda_{\mathcal M}(a)=t_a^*\mathcal M\otimes\mathcal M^{-1}$ \cite[I, \S8]{milne08}, let $\mathcal N\in\Pic^0(A)$, and $\mathcal L=\mathcal M^{66}\otimes\mathcal N$. The \emph{coordinates} of $A$ are a basis of $H^0(A,\mathcal L)$. Let $M$ be the least power of two with $M\ge2^{1024}(\mathsf b_{\mathfrak p}+2)^2$; for $\mathsf b\ge24$, $M\le2^{32\mathsf b_{\mathfrak f}}$, $M^{1/16}>132^2+1$ and $M^2>2\max(2,32\mathsf b_{\mathfrak p})\cdot32!\cdot132^{32}$ (as $\log(32!\cdot132^{32})<344$), and $A[M]\subseteq A(\Bbbk)$.

\begin{lemma}[Coordinates]\label{lem:gi-coords}\leanref{lem:gi-coords}
\begin{enumerate}[label=(\alph*)]
\item For $j\ge1$, $H^i(A,\mathcal L^j)=0$ for $i>0$, and $\dim H^0(A,\mathcal L^j)=(66j)^{32}$.
\item For $j\ge1$, $H^0(A,\mathcal L^j)$ is spanned by the products of $j$ sections of $\mathcal L$.
\item The coordinates define a closed embedding of $A$ in $\mathbb P^{66^{32}-1}$, of degree $32!\cdot66^{32}$.
\item If $A=E'_1\times\dots\times E'_{32}$ with the product polarization, $\mathcal M$ is the exterior product of the bundles of the origins and $\mathcal N$ is trivial, the coordinates are the products of one function from each of the bases $\{x^a:2a\le66\}\cup\{x^ay:2a+3\le66\}$, for Weierstrass models of the $E'_i$, of the functions on $E'_i$ with poles only at the origin, of order at most~$66$. The same holds with $132$ in place of $66$, for the sections of $\mathcal M^{132}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) By \cite[I, 8.14]{milne08}, $\mathcal N\cong t_z^*\mathcal M^{66}\otimes\mathcal M^{-66}$ for some $z\in A$, so $\mathcal L\cong t_z^*\mathcal M^{66}$, and translation changes none of the claims; so let $\mathcal N$ be trivial. Let $k\ge1$. For $n$ coprime to $\mathfrak p$, $[n]^*\mathcal M^k\cong\mathcal M^{kn^2}$ as $\mathcal M$ is symmetric \cite[I, 5.4]{milne08}, and $[n]$ is finite étale of degree $n^{64}$ \cite[I, 7.2]{milne08}; a sheaf $\mathcal F$ is a direct summand of $[n]_*[n]^*\mathcal F$ (by the trace divided by $n^{64}$), so $H^i(A,\mathcal F)$ injects into $H^i(A,[n]^*\mathcal F)$. Choose $n$ with $\mathcal M^{kn^2}$ very ample ($\mathcal M$ is ample). It then has a non-zero section, and as $\dim K(\mathcal M^{kn^2})=0$ \cite[I, 8.1]{milne08}, its only non-zero cohomology group is $H^0$ \cite[I, 11.1(c)]{milne08}. So $H^i(A,\mathcal M^k)=0$ for $i>0$, and $\dim H^0(A,\mathcal M^k)=\chi(\mathcal M^k)\ge0$ with $\chi(\mathcal M^k)^2=\deg(k\Lambda)=k^{64}$ \cite[I, 11.1(a) and 7.2]{milne08}. Take $k=66j$.

(b) Let $\mathcal H=\mathcal M^2$; by (a), $\mathcal M$ has a non-zero section, with divisor $D$. By the theorem of the square \cite[I, 5.5 and 5.7]{milne08}, $(D+z)+(D-z)$ is the divisor of a section of $\mathcal H$ for every $z$, and $z$ can be chosen to avoid any given point; so $\mathcal H$ is generated by its sections. Over an algebraic closure choose $s_0,\dots,s_{32}\in H^0(\mathcal H)$, each not vanishing identically on any irreducible component of the common zeros of the previous ones; they have no common zero. Their Koszul complex is exact, and tensored with $\mathcal H^{k+1}$ its terms are sums of copies of $\mathcal H^{k+1-i}$, $0\le i\le33$, without higher cohomology by (a) when $k\ge33$. Splitting the complex into short exact sequences shows that $H^0(\mathcal H^k)\otimes H^0(\mathcal H)\to H^0(\mathcal H^{k+1})$ is onto for $k\ge33$. Iterating from $k=33$ and grouping the new factors $33$ at a time, $H^0(\mathcal H^{33})^{\otimes j}\to H^0(\mathcal H^{33j})$ is onto; and $\mathcal L=\mathcal H^{33}$. (This is why the power is $66=2\cdot33$.)

(c) Some power $\mathcal L^j$ is very ample, and by (b) the map it defines is the map defined by $\mathcal L$, followed by a Veronese map and a linear map; so the map defined by $\mathcal L$ is a closed embedding. Its degree is $(\mathcal L^{32})=66^{32}(\mathcal M^{32})=66^{32}\cdot32!$, as $\chi(\mathcal M)=1$ \cite[I, 11.1(b)]{milne08}.

(d) Sections of an exterior product are tensor products of sections, and by Riemann--Roch on an elliptic curve \cite[Introduction, pp.~1--2]{milne08} the $34+32=66$ functions listed are a basis of the functions with poles only at the origin, of order at most $66$; likewise the $67+65=132$ functions $x^a$ ($2a\le132$) and $x^ay$ ($2a+3\le132$) for $132$.
\end{proof}

\begin{lemma}[Interpolation]\label{lem:gi-interp}\leanref{lem:gi-interp}
Let $A$ be embedded by its coordinates, and $j\ge1$ with $M^2>j\cdot32!\cdot66^{32}$. A homogeneous form of degree $j$ in the coordinates that vanishes at every point of $A[M]$ vanishes on $A$. Consequently, from the coordinates of the points of $A[M]$ one finds, for $k=2,\dots,j$ in turn, a basis of $H^0(A,\mathcal L^k)$ made of monomials of degree $k$: multiply the monomials of the basis for $k-1$ by the coordinates, and keep a maximal subset whose vectors of values on $A[M]$ are linearly independent.
\end{lemma}

\begin{proof}
Suppose the form $F$ does not vanish on $A$; its restriction is a non-zero section of $\mathcal L^j$, with divisor $D_F$. Let $H_1,\dots,H_{31}$ be divisors of sections of $\mathcal L$ that vanish at the origin, so each $[M]^*H_i$ contains $A[M]$; numerically $[M]^*H_i\equiv M^2H_i$ \cite[I, 5.4 and 8.5]{milne08}. The linear system of the divisors $[M]^*H$, for $H$ through the origin, has base locus $[M]^{-1}(0)=A[M]$, which is finite, since the hyperplanes through a point of an embedded variety have no other common point on it. So the $H_i$ can be chosen one at a time so that each $[M]^*H_i$ contains no component of positive dimension of the intersection so far, and $D_F\cap[M]^*H_1\cap\dots\cap[M]^*H_{31}$ is finite, of length $j\,M^{62}(\mathcal L^{32})=jM^{62}\cdot32!\cdot66^{32}$. If $D_F$ contains $A[M]$, the $M^{64}$ points of $A[M]$ lie in this intersection, which contradicts $M^2>j\cdot32!\cdot66^{32}$. For the consequence: by \Cref{lem:gi-coords}(b), the products span $H^0(A,\mathcal L^k)$, and by the first part, a linear combination of monomials of degree $k\le j$ vanishes on $A$ exactly when it vanishes on $A[M]$.
\end{proof}

For a prime $l$ and $P\in A$, let $\mathbf v(P)$ be the vector of the values at $P$ of a basis of $H^0(A,\mathcal L^l)$ made of monomials of degree $l$ (\Cref{lem:gi-interp}); it has $(66l)^{32}$ entries, and $P\mapsto\mathbf v(P)$ is the complete embedding by $\mathcal L^l$. A section of $\mathcal L^l$ is a row vector $\mathbf w^\top$, with value $\mathbf w^\top\mathbf v(P)$.

\begin{lemma}[One step]\label{lem:gi-step}\leanref{lem:gi-step}
In the setting above, let $l\ne\mathfrak p$ be a prime with $M^2>2l\cdot32!\cdot66^{32}$, let $\mathcal N\in\Pic^0(A)[2]$, trivial if $l$ is odd, and let $C\subset A[l]$ be a subgroup of order $l^{32}$, stable under the Frobenius of $\Bbbk$ and isotropic for the Weil pairing $e^\Lambda_l$ of $\Lambda$ \cite[I, \S13]{milne08}, with generators $c_1,\dots,c_{32}$ over an extension $\Bbbk'$ of $\Bbbk$. Let $\Gamma\colon A\to A'=A/C$ be the quotient.
\begin{enumerate}[label=(\alph*)]
\item $A'$ has a principal polarization $\Lambda'$ with $\Gamma^*\Lambda'=l\Lambda$, its $\Bbbk$-Frobenius is $[-\mathfrak p]$, and $\Gamma^*(\mathcal M'^{66})\cong\mathcal L^l$ for every symmetric $\mathcal M'$ with $\Lambda_{\mathcal M'}=\Lambda'$.
\item For $c\in C$, the matrices $\mathbf R$ with $\mathbf R\mathbf v(P)\in\Bbbk'\mathbf v(P+c)$ for all $P\in A[M]$ form a line; so do the matrices $\mathbf J$ with $\mathbf J\mathbf v(P)\in\Bbbk'\mathbf v(-P)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The polarization $l\Lambda$ has kernel $A[l]\supseteq C$, and its pairing on $C$ (defined before \cite[I, 13.8]{milne08}) is $e_l(c,\Lambda(c'))=e^\Lambda_l(c,c')$, which is trivial. So $l\Lambda=\Gamma^*\Lambda'$ for a polarization $\Lambda'$ over an algebraic closure of $\Bbbk$ \cite[I, 13.8]{milne08}, of degree $\deg(l\Lambda)/\deg(\Gamma)^2=l^{64}/l^{64}=1$ \cite[I, 13.9]{milne08}. $\Gamma$ is defined over $\Bbbk$ \cite[I, 8.12 and III, 1.13]{milne08}, so the Frobenius of $A'$ is $[-\mathfrak p]$, as in \Cref{lem:gi-lines}(a). We show that $\Lambda'$ is defined over $\Bbbk$ too. Let $\sigma$ be the automorphism $x\mapsto x^{\mathfrak p^2}$ of the algebraic closure, acting on homomorphisms through their coefficients. As $\Gamma$ and $\Lambda$ are defined over $\Bbbk$, $\Gamma^*(\sigma\Lambda')=\sigma(\Gamma^*\Lambda')=l\Lambda=\Gamma^*\Lambda'$, that is, $\Gamma^\vee(\sigma\Lambda'-\Lambda')\Gamma=0$. As $C\subseteq A[l]$, $[l]=\tilde\Gamma\Gamma$ for an isogeny $\tilde\Gamma\colon A'\to A$ \cite[I, 8.12]{milne08}, and $\Gamma\tilde\Gamma=[l]$ as $\Gamma$ is surjective; so $l^2(\sigma\Lambda'-\Lambda')=\tilde\Gamma^\vee\Gamma^\vee(\sigma\Lambda'-\Lambda')\Gamma\tilde\Gamma=0$, and $\sigma\Lambda'=\Lambda'$, as $\mathrm{Hom}(A',A'^\vee)$ is torsion-free \cite[I, 10.15]{milne08}. Now $\Lambda'$ is defined over a finite extension of $\Bbbk$, whose Galois group $\sigma$ generates; as $\sigma$ fixes $\Lambda'$, it respects the canonical descent data of $A'$ and $A'^\vee$, so it comes from a homomorphism over $\Bbbk$ \cite[III, 1.13]{milne08}. That homomorphism is a polarization, as it becomes one over the algebraic closure \cite[I, \S11]{milne08}, and it has degree~$1$. The bundles $\Gamma^*\mathcal M'$ and $\mathcal M^l$ are symmetric with the same polarization, so they differ by a symmetric element of $\Pic^0(A)$ \cite[I, 8.4]{milne08}, which is $2$-torsion since $[-1]^*$ inverts $\Pic^0$ \cite[I, 8.5]{milne08}. Hence $\Gamma^*\mathcal M'^{66}\cong\mathcal M^{66l}\cong\mathcal L^l$, as $\mathcal N^l$ is trivial.

(b) $C\subseteq A[66l]=K(\mathcal L^l)$, so $t_c^*\mathcal L^l\cong\mathcal L^l$ \cite[I, \S8, p.~34]{milne08}, and translation by $c$ acts on $H^0(\mathcal L^l)$: there is $\mathbf R^*$ with $\mathbf v(P+c)\in\Bbbk'\mathbf R^*\mathbf v(P)$ for all $P$. If $\mathbf R$ is a solution, $\mathbf R'=\mathbf R^{*-1}\mathbf R$ maps each $\mathbf v(P)$, $P\in A[M]$, into its own line. The $2\times2$ minors of $(\mathbf R'\mathbf v(P),\mathbf v(P))$ are forms of degree $2l$ in the coordinates of $P$; they vanish on $A[M]$, hence on $A$ (\Cref{lem:gi-interp}). So the embedded $A$ lies in the union of the eigenspaces of $\mathbf R'$ (the kernel included); being irreducible, it lies in one of them, and as it spans the whole space, $\mathbf R'$ is a scalar. The same argument applies to $[-1]$, as $\mathcal L^l$ is symmetric.
\end{proof}

The quotient map is computed from the matrices of \Cref{lem:gi-step}(b), normalized so that they describe the descent data of a line bundle on $A'$.

\begin{lemma}[New coordinates]\label{lem:gi-descent}\leanref{lem:gi-descent}
In the setting of \Cref{lem:gi-step}:
\begin{enumerate}[label=(\alph*)]
\item If $l$ is odd, let $\mathbf R_i$ be a matrix of \Cref{lem:gi-step}(b) for $c_i$, with $\mathbf R_i^l=d'_i\mathbf I$ and $\mathbf J\mathbf R_i\mathbf J^{-1}\mathbf R_i=c'_i\mathbf I$, multiplied by $c_i'^{(l-1)/2}/d'_i$. The rows $\mathbf w^\top$ with $\mathbf w^\top\mathbf R_i=\mathbf w^\top$ for all $i$ form a space of dimension $66^{32}$ with a basis over $\Bbbk$, and if $\mathbf W$ is the matrix of such a basis, $P\mapsto\mathbf W\mathbf v(P)$ is the complete embedding of $A'$ by $\mathcal M'^{66}$, at $\Gamma(P)$.
\item If $l=2$, then $C\subseteq A(\Bbbk)$, the $\mathbf R_i$ can be taken over $\Bbbk$, $\mathbf R_i^2=s_i^2\mathbf I$ with $s_i\in\Bbbk$, and every non-zero joint left eigenspace of the $\mathbf R_i$ has dimension $66^{32}$ and a basis over $\Bbbk$; for the matrix $\mathbf W$ of such a basis, $P\mapsto\mathbf W\mathbf v(P)$ is the complete embedding of $A'$ by $\mathcal M'^{66}\otimes\mathcal N'$, at $\Gamma(P)$, for some $\mathcal N'\in\Pic^0(A')[2]$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The quotient is by a free action of $C$, so sections of $\mathcal M'^{66}$ are the sections of $\Gamma^*\mathcal M'^{66}$ invariant under the descent data \cite[I, 8.13]{milne08}. Through $\Gamma^*\mathcal M'^{66}\cong\mathcal L^l$, the descent data are lifts $\tilde{\mathbf R}_c$ of the translations, with $\tilde{\mathbf R}_c^l=\tilde{\mathbf R}_{lc}=\mathbf I$, and an isomorphism $[-1]^*\mathcal M'\cong\mathcal M'$ gives a lift $\tilde{\mathbf J}$ of $[-1]$ with $\tilde{\mathbf J}\tilde{\mathbf R}_c\tilde{\mathbf J}^{-1}=\tilde{\mathbf R}_{-c}$ (both are pulled back from $A'$, where $\Gamma(c)=0$). By \Cref{lem:gi-step}(b), $\mathbf R_i=s_i\tilde{\mathbf R}_{c_i}$ and $\mathbf J=s'\tilde{\mathbf J}$ for scalars $s_i,s'$, so $d'_i=s_i^l$ and $c'_i=s_i^2$, and the factor $c_i'^{(l-1)/2}/d'_i=1/s_i$ restores $\tilde{\mathbf R}_{c_i}$. The invariant rows are the pullbacks of the sections of $\mathcal M'^{66}$, a space of dimension $66^{32}$ (\Cref{lem:gi-coords}(a) on $A'$), and $\mathbf W\mathbf v(P)$ is the vector of their values at $\Gamma(P)$, an embedding by \Cref{lem:gi-coords}(c). The Frobenius of $\Bbbk$ permutes $C$ and maps normalized lifts to normalized lifts (a scalar $\epsilon$ with $\epsilon^l=\epsilon^2=1$ is $1$), so the invariant space is stable under it, and its reduced row echelon basis, being unique, has entries in $\Bbbk$.

(b) The Frobenius $[-\mathfrak p]$ is the identity on $A[2]$, so $C$ and the points $P+c$ are rational, and the line of \Cref{lem:gi-step}(b) has a generator over $\Bbbk$. Let $\tilde{\mathbf R}_c$ be the lifts of (a); now $\tilde{\mathbf R}_c^2=\mathbf I$, and $\mathbf R_i=s_i\tilde{\mathbf R}_{c_i}$. The space $W_1$ of pullbacks of sections of $\mathcal M'^{66}$ does not depend on the symmetric $\mathcal M'$ (two differ by an element of $\Pic^0(A')[2]$, and $66$ is even), so it is stable under the Frobenius; $\mathbf R_i$ acts on it as $s_i$, so $s_i\in\Bbbk$. The group $C\cong(\Z/2\Z)^{32}$ acts through $\tilde{\mathbf R}$, and $H^0(\mathcal L^2)$ is the sum of the spaces $W_\chi$ on which $\tilde{\mathbf R}_c$ is $\chi(c)$, for the characters $\chi$ of $C$; these are the joint eigenspaces of the $\mathbf R_i$, with eigenvalues $\pm s_i\in\Bbbk$. By \cite[I, 8.13]{milne08}, $W_\chi$ is the space of pullbacks of sections of $\mathcal M'^{66}\otimes\mathcal N_\chi$, where $\mathcal N_\chi$ descends the trivial bundle with the linearization $\chi$; then $\mathcal N_\chi^2$ descends the trivial linearization and is trivial, so $\Lambda_{\mathcal N_\chi}$ is killed by $2$ in the torsion-free group $\mathrm{Hom}(A',A'^\vee)$ \cite[I, 10.15]{milne08}, and $\mathcal N_\chi\in\Pic^0(A')[2]$. The rest follows as in (a), with \Cref{lem:gi-coords} for the twisted bundle.
\end{proof}

\begin{lemma}[The chain]\label{lem:gi-chain}\leanref{lem:gi-chain}
Let $\Psi\colon E^{32}\to E_1^{16}\times E_2^{16}$ be as in \Cref{lem:gi-split} with \Cref{lem:gi-split-params}, write $S=l_1\cdots l_s$ with primes in a fixed order, let $\mathsf h_i=l_1\cdots l_i$, $K_i=(\ker\Psi)[\mathsf h_i]$, $A_0=E^{32}$ with the product polarization, and $A_i=E^{32}/K_i$, with $\Gamma_i\colon A_{i-1}\to A_i$ the induced isogenies and $\Gamma_{\le i}=\Gamma_i\cdots\Gamma_1$.
\begin{enumerate}[label=(\alph*)]
\item $\Gamma_i$ is the quotient of $A_{i-1}$ by $C_i=\Gamma_{\le i-1}(K_i)$, which satisfies the hypotheses of \Cref{lem:gi-step} for the polarization $\Lambda_{i-1}$ that $A_{i-1}$ receives from the previous steps; and $A_s\cong E_1^{16}\times E_2^{16}$ as polarized varieties, with $\Psi$ equal to $\Gamma_{\le s}$ followed by this isomorphism.
\item Generators of $C_i$ are the images of the points $(-(u_1d_1)^{-1}\mathbf X^\top\mathbf Y\hat\gamma(Z),Z)$ for $Z$ running over a basis of $E[l_i^{e+1}]^{16}$, where $l_i^e$ is the exact power of $l_i$ dividing $\mathsf h_{i-1}$.
\item Let $1\le i\le s+1$ (so that $A_{i-1}$ may also be $A_s$). If $l_1,\dots,l_{i-1}$ are odd, $\Gamma_{\le i-1}$ maps $E^{32}[M]$ onto $A_{i-1}[M]$. If they are all $2$, let $\kappa'_1,\dots,\kappa'_{32}\in E^{32}$ satisfy $M\kappa'_k=g_k$ for generators $g_k$ of $K_{i-1}$; then $A_{i-1}[M]$ is the image of the sums of a point of $E^{32}[M]$ and of $\sum_kn_k\kappa'_k$ with $0\le n_k<M$. All these points are rational over $\Bbbk$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) By \Cref{lem:gi-split}, $\ker\Psi\cong(\Z/S\Z)^{32}$, so $K_i=(S/\mathsf h_i)\ker\Psi\cong(\Z/\mathsf h_i\Z)^{32}$ and $l_iK_i\subseteq K_{i-1}$. By induction and \cite[I, 8.12]{milne08}, $\Gamma_{\le i-1}$ has kernel $K_{i-1}$, so $C_i\cong K_i/K_{i-1}$ has order $l_i^{32}$ and lies in $A_{i-1}[l_i]$; it is stable under the Frobenius, as $\Psi$ is defined over $\Bbbk$. By induction with \Cref{lem:gi-step}(a), $\Gamma_{\le i-1}^*\Lambda_{i-1}=\mathsf h_{i-1}\Lambda_0$. Let $\Psi=\Psi_{\ge i}\Gamma_{\le i-1}$ and $S'=S/\mathsf h_{i-1}$. Then $\Gamma_{\le i-1}^*(\Psi_{\ge i}^*\Lambda_T)=S\Lambda_0=\Gamma_{\le i-1}^*(S'\Lambda_{i-1})$ for the product polarization $\Lambda_T$ of the target, and pullback by an isogeny is injective (as in the proof of \Cref{lem:gi-step}(a)), so $\Psi_{\ge i}^*\Lambda_T=S'\Lambda_{i-1}$. By \cite[I, 13.8]{milne08}, the pairing of $S'\Lambda_{i-1}$ is trivial on $\ker\Psi_{\ge i}=\Gamma_{\le i-1}(\ker\Psi)\cong(\Z/S'\Z)^{32}$. Now $C_i=(S'/l_i)\ker\Psi_{\ge i}$, and for $c=(S'/l_i)a$, $c'=(S'/l_i)a'$, \cite[I, 13.1]{milne08} gives $e^{\Lambda_{i-1}}_{l_i}(c,c')=e_{S'}(a,\Lambda_{i-1}a')^{S'/l_i}=1$. At $i=s$, $K_s=\ker\Psi$, so $\Psi$ factors as an isomorphism after $\Gamma_{\le s}$ \cite[I, 8.12]{milne08}, and it respects the polarizations by injectivity of pullback.

(b) The displayed points with $Z\in E[\mathsf h_i]^{16}$ form $K_i$, and their images form $C_i$; the part of order prime to $l_i$, and the part killed by $l_i^e$, lie in $K_{i-1}$ and map to $0$.

(c) If the $l_k$ are odd, $\Gamma_{\le i-1}$ has odd degree, so it is injective on $E^{32}[M]$, and both groups have $M^{64}$ elements. If they are $2$, let $y\in A_{i-1}[M]$ and $x$ a preimage; then $Mx\in K_{i-1}$, say $Mx=\sum n_kg_k$, so $x-\sum n_k\kappa'_k\in E^{32}[M]$; and $\Gamma_{\le i-1}(\kappa'_k)\in A_{i-1}[M]$, so only $n_k$ modulo $M$ matters. As $M\mathsf h_{i-1}\le2^{64\mathsf b_{\mathfrak f}}$, all these points lie in $E^{32}[2^{64\mathsf b_{\mathfrak f}}]\subseteq E^{32}(\Bbbk)$ (\Cref{lem:gi-lines}(a)); and $A_{i-1}[M]\subseteq A_{i-1}(\Bbbk)$ as its Frobenius is $[-\mathfrak p]$.
\end{proof}

The lifts $\kappa'_k$ are found from a basis of $E[2^{64\mathsf b_{\mathfrak f}}]$, obtained by halving as in \Cref{sec:gi-encoding}: the coordinates of $Z$ and of $-(u_1d_1)^{-1}\mathbf X^\top\mathbf Y\hat\gamma(Z)\in E[\mathsf D]^{16}$ in that basis are divided by $M$, which needs $\hat\gamma$ only on $E[\mathsf D]$. A point of $A_{i-1}$ is computed from a preimage in $E^{32}$, given by its coordinates of \Cref{lem:gi-coords}(d), by applying the maps $P\mapsto\mathbf W\mathbf v(P)$ of the earlier steps in turn. So every step can evaluate its translates $P+c_k$ from preimages, over $\Bbbk_{l_i-1}$ at setup; and since each step is defined over $\Bbbk$, the extensions are used one at a time.

\subsection{Recovering the curve and its orientation}\label{sec:gi-recover}

After the last step, the coordinates of $A_s$ are the embedding by $\mathcal M_s^{66}\otimes\mathcal N'$ with $\mathcal N'\in\Pic^0[2]$. Their products of degree two, reduced to a basis by \Cref{lem:gi-interp}, give the embedding by $\mathcal M_s^{132}$, without twist. As $A_s\cong E_1^{16}\times E_2^{16}=E'_1\times\dots\times E'_{32}$ with the product polarization, and the exterior product $\mathcal M_T$ of the bundles of the origins is symmetric for it, $\mathcal M_s^{132}$ corresponds to $\mathcal M_T^{132}$ (they differ by the $132$-nd power of an element of $\Pic^0[2]$). So the final coordinates are, up to an unknown invertible linear map, the products of one coordinate from each embedding $E'_i\to\mathbb P^{131}$ by the functions with poles only at the origin of order at most $132$ (\Cref{lem:gi-coords}(d)). We know these vectors for all points of $A_s[M]$, with their group law.

\begin{lemma}[The factors]\label{lem:gi-factors}\leanref{lem:gi-factors}
\begin{enumerate}[label=(\alph*)]
\item A subgroup $H\cong(\Z/M\Z)^2$ of $A_s[M]$ has vectors spanning a space of dimension exactly $132$ if and only if $H$ is $E'_i[M]$, in the $i$-th factor, for some $i$.
\item From these $32$ subgroups one computes, for every point $P$ of $A_s$ given by its vector, its projections $P_i\in E'_i$, each as a point of an embedding of $E'_i$ in $\mathbb P^{131}$ by the functions with poles only at the origin of order at most $132$, in coordinates that depend only on choices among the points of $A_s[M]$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Write $\mathbf v(P)=\bigotimes_iv_i(P_i)$ up to the unknown linear map, with $v_i$ the embedding of $E'_i$. The vectors of $E'_i[M]$ are $v_i(y)$ tensored with the fixed vectors of the origins, so they span at most $132$ dimensions; and at least $132$, since a hyperplane meets the embedded curve, of degree $132$, in at most $132$ points, and $M^2>132$. Conversely, let $H$ pass the test. As $H\subseteq\prod_i\mathrm{pr}_i(H)$, some $i$ has $|\mathrm{pr}_i(H)|\ge M^{2/32}>132^2+1$. Choose $h_1,\dots,h_{132}\in H$ whose projections give a basis $u_1,\dots,u_{132}$ of $v_i$'s space, and $h_0\in H$ whose $u_0=v_i(\mathrm{pr}_ih_0)$ has all coordinates non-zero in this basis (each coordinate hyperplane contains at most $132$ points of the curve). Write $\mathbf v(h_k)=u_k\otimes w_k$, with $w_k$ the product of the other factors. The vectors $\mathbf v(h_k)$, $k\ge1$, are independent, so they span the $132$-dimensional span of $H$, and $u_0\otimes w_0=\sum_kc_ku_k\otimes w_k$. With $u_0=\sum_k\alpha_ku_k$, all $\alpha_k\ne0$, comparing coefficients gives $\alpha_kw_0=c_kw_k$, so every $w_k$ is proportional to $w_0$ and the span is $\{u\otimes w_0\}$. Then every $h\in H$ has $w(h)$ proportional to $w_0$, so all elements of $H$ have the same projections to the other factors as $0\in H$; hence $H\subseteq E'_i[M]$, with equality by counting.

(b) For each $i$, choose in a fixed order points $y_{i,1},\dots,y_{i,132}\in E'_i[M]$ with independent vectors, and $y_{i,0}$ whose coordinates in their basis are all non-zero. The vectors of the $132^{32}$ points $\sum_iy_{i,k_i}$, $1\le k_i\le132$, are, up to separate scalars, the image under the unknown map of a tensor product basis; scale them so that the point $\sum_iy_{i,0}$ has all coordinates $1$. If $y_{i,0}=\sum_k\alpha_{i,k}v_i(y_{i,k})$, the scaled basis is the image of $\bigotimes_i\alpha_{i,k_i}v_i(y_{i,k_i})$, up to one common scalar. In it, the vector of any point is the tensor product of the coordinates of its projections in the bases $(\alpha_{i,k}v_i(y_{i,k}))_k$, and fixing all indices but the $i$-th, at values where the coordinates of the other projections are non-zero, gives the $i$-th factor up to a scalar.
\end{proof}

\begin{lemma}[Equations]\label{lem:gi-weierstrass}\leanref{lem:gi-weierstrass}
Let $E'$ be an elliptic curve over $\Bbbk$, embedded in $\mathbb P^{131}$ by the functions with poles only at the origin of order at most $132$, in coordinates known up to an invertible linear map, and suppose the points of $E'[M]$ are known. Then a short Weierstrass model of $E'$, and the isomorphism from the embedded curve to it that maps the origin to $\infty$, are computed by linear algebra over $\Bbbk$ in time polynomial in $M$ and $\mathsf b_{\mathfrak p}$.
\end{lemma}

\begin{proof}
A quadric that does not contain the curve meets it in at most $264<M^2$ points, so the quadrics through the curve are those through $E'[M]$. Let $f_n$, $n\in\{0,2,3,\dots,132\}$, be functions with poles only at the origin of exact order $n$ (Riemann--Roch). Every $n\in\{0,2,3,\dots,262\}$ is a sum of two elements of $\{0,2,3,\dots,131\}$ ($n=n+0$ for $n\le131$, $132=130+2$, and $n=131+(n-131)$ above), so the products $f_af_b$ with $a,b\le131$ span the functions of pole order at most $262$, by elimination of leading terms. In the coordinates $X_n$ given by the $f_n$, for each $a\le130$ there is therefore a quadric $X_aX_{132}-\sum_{b,c\le131}\mathsf a_{bc}X_bX_c$ through the curve. In the chart $X_{132}=1$ around the origin, where the other coordinates vanish, its differential at the origin is $dX_a$; so the differentials at the origin of the quadrics through the curve have rank $130$, a property that does not depend on the coordinates. In a chart around the origin in the known coordinates, take as local parameter an affine coordinate that vanishes at the origin and not along its tangent line. The expansions of the other coordinates through order $132$ are then fixed order by order: at each order the linear parts of the quadrics, of full rank on the normal directions, determine the new coefficients, and the curve gives a solution. The expansions give the linear combinations of coordinates that vanish at the origin to orders exactly $132$, $130$ and $129$; the quotients of the last two by the first are functions $x,y$ with poles of orders $2$ and $3$ at the origin only. The functions $1,x,y,x^2,xy,x^3$ have distinct pole orders and span the $6$-dimensional space of functions with pole order at most $6$; so there is one linear relation among them and $y^2$, up to a scalar, with non-zero coefficients on $y^2$ and $x^3$. A non-zero function of pole order at most $6$ has at most $6$ zeros, so the relation is the one that holds at the more than $6$ known points of $E'[M]\setminus\{0\}$. Completing the square and translating $x$ ($\mathfrak p>3$) gives a short Weierstrass model, and $(x,y)$ is the isomorphism defined by the functions of pole order at most $3$ \cite[Introduction, pp.~1--2]{milne08}.
\end{proof}

\begin{lemma}[The output]\label{lem:gi-output}\leanref{lem:gi-output}
In the setting of \Cref{lem:gi-split-params}, with the factors $E'_r$ and their models from \Cref{lem:gi-factors,lem:gi-weierstrass}, let $T\in E[2]$ be non-zero, and for $1\le k\le16$ let $T_k\in E^{32}$ be $T$ in position $k$ and $0$ elsewhere.
\begin{enumerate}[label=(\alph*)]
\item The number of $k$ for which the projection of $\Psi(T_k)$ to $E'_r$ is not $0$ is congruent to $u_1$ modulo $4$ if $E'_r$ is a factor of the first block, and to $u_2$ otherwise. So the first-block factors are those with count $3$ in case~(b), and with odd count in case~(a).
\item For a first-block factor $E'_r$ and a $k$ that the count in (a) includes, the map $Z\colon P\mapsto$ (the projection to $E'_r$ of $\Psi(P$ in position $k)$) is $\iota_r\circ[\mathsf x]\circ f_1$ for an isomorphism $\iota_r\colon E_1\to E'_r$ and an odd integer $\mathsf x$; it maps $E[\mathsf D]$ bijectively onto $E'_r[\mathsf D]$.
\item Define $\tau'$ on $E'_r[\mathsf D]$ by $\tau'(Z(P))=[\mathfrak f]Z(\theta P)$ in case~(a) and $\tau'(Z(P))=Z(\tau_VP)$ in case~(b), for $P\in E[\mathsf D]$. Then $\tau'$ is the restriction of an endomorphism of $E'_r$, and $\enc(E'_r,\tau')=x_{V_0}$ in case~(a) and $x_{[\alpha,1]V}$ in case~(b); it is computed from these values by \Cref{lem:gi-encoding}(d).
\end{enumerate}
The output does not depend on any choice made in \Cref{sec:gi-split,sec:gi-quotient,sec:gi-recover}.
\end{lemma}

\begin{proof}
(a) On the $r$-th factor of the first block, $\Psi(T_k)$ projects to $\mathbf X_{rk}f_1(T)$, and $f_1(T)$ has order $2$ as $d_1$ is odd; so the projection is non-zero exactly when $\mathbf X_{rk}$ is odd. A row of $\mathbf X=\mathbf X_1\otimes\mathbf I_4$ holds the entries of a row of $\mathbf X_1$, which are the four coordinates of the quaternion up to order and sign; a square is $\equiv1$ or $0\pmod4$ according to its parity, so the number of odd coordinates is $\equiv u_1\pmod4$. On the second block the projection is $-(\mathbf Y^\top)_{rk}f_2(T)$, and a row of $\mathbf Y^\top=\mathbf I_4\otimes\mathbf X_2^\top$ holds a column of $\mathbf X_2$, again the coordinates up to order and sign. \Cref{lem:gi-split-params}(c) gives the counts. The test works even if $E_1\cong E_2$.

(b) The projection is $\mathbf X_{rk}f_1(P)$ transported to the model, and $\mathbf X_{rk}$ is odd. (The matrix entry must be odd; being non-zero is not enough: an even multiple of $f_1$ is not injective on $E[\mathsf D]$.) The degree of $Z$ is $\mathsf x^2d_1$, which is odd.

(c) In case~(a), $f_1=\iota\psi_{V_0}$ for an isomorphism $\iota\colon E_{V_0}\to E_1$ (\Cref{lem:gi-split-params}(a)), and $\tau_{V_0}\psi_{V_0}=\psi_{V_0}\mathfrak f\theta$; so the transport $\tau''$ of $\tau_{V_0}$ to $E'_r$ by $\iota_r\iota$ satisfies $\tau''Z=[\mathsf x]\iota_r\iota\tau_{V_0}\psi_{V_0}=[\mathsf x]\iota_r\iota\psi_{V_0}\mathfrak f\theta=[\mathfrak f]Z\theta$. In case~(b), $\tau_{[\alpha,1]V}f_{\beta_1}=f_{\beta_1}\tau_V$ (\Cref{lem:gi-horizontal}) gives $\tau''Z=Z\tau_V$. As $Z$ is a bijection on $\mathsf D$-torsion, $\tau'=\tau''$ on $E'_r[\mathsf D]$, which is all that the encoding uses; and $(E'_r,\tau'')\cong(E_{V_0},\tau_{V_0})$, respectively $(E_{[\alpha,1]V},\tau_{[\alpha,1]V})$, so \Cref{lem:gi-encoding}(b) gives the claim. The last sentence follows, since the output is the encoding of a curve that depends only on $V$ and $\alpha$.
\end{proof}

\subsection{The algorithms, their resources, and the proof of \texorpdfstring{\Cref{prop:g-instance}}{the proposition}}\label{sec:gi-cost}

\paragraph{The algorithms.} Stage~6 of $\mathsf{Setup}$ applies \Cref{lem:gi-split-params}(a): it computes $\Psi$ by the steps of \Cref{lem:gi-step} and \Cref{lem:gi-descent}(a) along the chain of \Cref{lem:gi-chain}, the factors by \Cref{lem:gi-factors,lem:gi-weierstrass}, and $\tilde x=x_{V_0}$ by \Cref{lem:gi-output}. $\mathsf{Act}(\mathsf{pp},\mathfrak g,x)$ checks that its inputs have the right lengths and that $\mathfrak g<|\mathbb G|$, and outputs $x$ if $\mathfrak g=0$; otherwise it computes $\alpha=\alpha_{\mathbb G}^{\mathfrak g}$, reads the canonical model and the values of the orientation on its canonical basis from $x$ (for $x=x_V$ this oriented curve is isomorphic to $(E_V,\tau_V)$, by \Cref{lem:gi-encoding}(b), and the lemmas apply through the isomorphism), and proceeds in the same way with \Cref{lem:gi-split-params}(b) and \Cref{lem:gi-descent}(b), $32\mathsf b_{\mathfrak f}$ steps with $l_i=2$, each an isogeny of degree $2^{32}$ given by coordinate forms of degree~$2$. Every search and every loop runs to a cap that depends only on $\mathsf b$, also on malformed inputs, and the algorithms output $\bot$ when a cap is reached or a check fails. $\mathsf{Coh}(\mathsf{pp},\mathfrak r)$ fixes the coins of $\mathsf{Act}$ to the tape $\mathfrak r$, writes the resulting deterministic computation as a Boolean circuit of size polynomial in its running time, and makes it reversible: each gate writes its value into a fresh work bit by a Toffoli, CNOT or NOT gate; then the output bits are added to the target register by CNOT gates, and the gates are undone in reverse order, which returns the work bits to $0$ on every input.

\begin{lemma}[Resources]\label{lem:gi-cost}\leanref{lem:gi-cost}
\begin{enumerate}[label=(\alph*)]
\item For all sufficiently large $\mathsf b$, stage~6 of $\mathsf{Setup}$ fails with probability at most $\mathrm e^{-\mathsf b_{\mathfrak p}/2}$, and $\mathsf{Act}$ fails on a valid input with probability at most $\mathrm e^{-\mathsf b_{\mathfrak p}/2}$; when they do not fail, their outputs are those of \Cref{lem:gi-output}.
\item On every input and for all coins, $\mathsf{Setup}$, $\mathsf{Act}$ and $\mathsf{Coh}$ stop within a time polynomial in $\mathsf b$; for all sufficiently large $\mathsf b$, $\mathsf{Setup}$ and $\mathsf{Act}$ stop within $2^{1.4\cdot10^5}(\mathsf b_{\mathfrak p}+2)^{330}$ bit operations.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The searches are those for extension fields, non-squares, points and bases (\Cref{sec:gi-split}), each with at most $\mathsf b_{\mathfrak p}^{10}$ trials of success probability at least $1/(64\mathsf b_{\mathfrak p})$, so each fails with probability at most $\mathrm e^{-\mathsf b_{\mathfrak p}^9/64}\le\mathrm e^{-\mathsf b_{\mathfrak p}}$; uniform draws, each failing with probability at most $2^{-\mathsf b_{\mathfrak p}^2}$; and the four-square algorithm, run up to $\mathsf b_{\mathfrak p}^2$ times with $\mathsf b_{\mathfrak p}^{10}$ bit operations each. Its expected cost is $O(\mathsf b_{\mathfrak p}^2)$ operations on integers of $O(\mathsf b_{\mathfrak p})$ bits \cite[Section~4]{pt18}, so $O(\mathsf b_{\mathfrak p}^4)$ bit operations, so by Markov's inequality each run exceeds its cap with probability at most $1/2$, and all runs fail with probability at most $2^{-\mathsf b_{\mathfrak p}^2}$. There are polynomially many searches in $\mathsf b_{\mathfrak p}$, so the failures sum to at most $\mathrm e^{-\mathsf b_{\mathfrak p}/2}$. All other steps are deterministic and correct by the lemmas above. ($\mathsf{Act}$ needs only the four-square algorithm and draws: square roots in $\Bbbk$ use the known non-square.)

(b) Count operations in the field of a step: an operation in $\Bbbk$ costs at most $2^{10}(\mathsf b_{\mathfrak p}+2)^2$ bit operations, and one in an extension of degree less than $32\mathsf b_{\mathfrak p}$ over $\Bbbk$ at most $2^{20}(\mathsf b_{\mathfrak p}+2)^4$ (schoolbook arithmetic). A step of prime $l$ has $\mathsf n=(66l)^{32}\le(2112(\mathsf b_{\mathfrak p}+2))^{32}$ monomials in $\mathbf v$; there are at most $\mathsf b_{\mathfrak p}$ steps ($32\mathsf b_{\mathfrak f}$ in $\mathsf{Act}$), and $M\le2^{1025}(\mathsf b_{\mathfrak p}+2)^2$. Per step:
\begin{itemize}
\item points: at most $M^{96}$ combinations and $32M^{64}$ translates, each mapped through at most $\mathsf b_{\mathfrak p}$ earlier steps of at most $2\cdot66^{32}\mathsf n$ operations;
\item monomial bases (\Cref{lem:gi-interp}): at most $l\cdot66^{32}\mathsf n^2M^{64}$ operations;
\item translation matrices: $33$ linear systems with $\mathsf n^2$ unknowns and at most $M^{64}\mathsf n^2$ equations, at most $33M^{64}\mathsf n^6$ operations by Gaussian elimination;
\item normalization and invariant rows: at most $33(2\log l+40)\mathsf n^3$ operations.
\end{itemize}
Once: the final products ($66^{64}$ candidates on $M^{64}$ points), and the test of \Cref{lem:gi-factors}, at most $M^{128}$ ordered pairs, each with $M^2$ vectors of $132^{32}$ coordinates, at most $M^{130}\cdot132^{64}$ operations in $\Bbbk$. Primality tests \cite[Theorem~5.1]{aks04}, searches, four squares, canonical models and equations add a polynomial in $\mathsf b_{\mathfrak p}$ of degree below $40$. Summed, $\mathsf{Setup}$ takes at most $2^{133714}(\mathsf b_{\mathfrak p}+2)^{325}$ bit operations and $\mathsf{Act}$ at most $2^{133714}(\mathsf b_{\mathfrak p}+2)^{262}$, plus the lower-order part. Counting all monomials of degree $l$ instead, at most $(l+1)^{66^{32}}$ of them, gives at most the cruder bound of \Cref{app:g-params}. Every count above is a polynomial in $\mathsf b$, for every $\mathsf b$, since every search and loop is capped. The circuit of $\mathsf{Coh}$ has size polynomial in the running time of $\mathsf{Act}$, and its gates are written down in that time.
\end{proof}

\begin{proof}[Proof of \Cref{prop:g-instance}]
We check \Cref{def:g-action}(a)--(e) for all sufficiently large $\mathsf b$, with $\mathsf b_{\mathfrak p}=\mathsf b^4$. The description $\mathsf{pp}$ is written with $\mathsf b$, $\mathsf b_{\mathfrak f}$, $\mathsf b_{\mathfrak p}$, $\mathsf b_{\mathfrak f}$ and $10\mathsf b_{\mathfrak p}+2$ bits for its five entries (fixed widths, padded with leading zeros), so its length, $11\mathsf b^4+2\mathsf b^2+\mathsf b+2$, depends only on $\mathsf b$ and determines it; $|\mathbb G|$ is its first entry and $\tilde x$ its last; the length of a tape is the cap on the coins of $\mathsf{Act}$, a function of $\mathsf b$ computed in time polynomial in $\mathsf b$; and $\mathsf{Coh}$ is deterministic.

(a) $\mathsf{Setup}$ runs in time polynomial in $\mathsf b$ by \Cref{lem:gi-cost}(b), and outputs $\bot$ with probability at most $2^{-\sqrt{\mathsf b}}/2+\mathrm e^{-\mathsf b_{\mathfrak p}/2}\le2^{-\sqrt{\mathsf b}}$ by \Cref{lem:gi-sampler} and \Cref{lem:gi-cost}(a).

(b) A valid description contains the prime $|\mathbb G|$ of $\mathsf b$ bits, so $2^{\mathsf b-1}\le|\mathbb G|<2^{\mathsf b}$, and $\mathbb G=\Z_{|\mathbb G|}$ with generator $1$, which corresponds to $\alpha_{\mathbb G}$.

(c) By \Cref{def:gi-instance} and the paragraph after it, $\mathcal X$ is a set of $|\mathbb G|$ strings of $10\mathsf b_{\mathfrak p}+2$ bits, each the encoding of exactly one point (\Cref{lem:gi-lines}(b), \Cref{lem:gi-encoding}(c)), $\star$ is a free and transitive action, and $\tilde x=x_{V_0}\in\mathcal X$ is part of $\mathsf{pp}$ (if stage~6 succeeds, it outputs $x_{V_0}$, by \Cref{lem:gi-cost}(a)).

(d) $\mathsf{Act}$ stops within the bound of \Cref{lem:gi-cost}(b) on every input. On a valid input it outputs $x_{[\alpha_{\mathbb G}^{\mathfrak g},1]V}=\mathfrak g\star x_V$ except with probability at most $\mathrm e^{-\mathsf b^4/2}\le2^{-\mathsf b^2}$ (\Cref{lem:gi-output,lem:gi-cost}).

(e) The tape $\mathfrak r$ has the length of the coins of $\mathsf{Act}$, which $\mathsf{pp}$ fixes through $\mathsf b$. On a tape for which $\mathsf{Act}(\mathsf{pp},\mathfrak g,x;\mathfrak r)$ outputs $\mathfrak g\star x$ for all $|\mathbb G|^2$ valid pairs, the circuit $\mathsf V_{\mathfrak r}$ maps $(\mathfrak g,x,\mathfrak w,0)$ to $(\mathfrak g,x,\mathfrak w\oplus(\mathfrak g\star x),0)$ for all of them, by construction. By the union bound, a tape fails this for some pair with probability at most $|\mathbb G|^2\mathrm e^{-\mathsf b^4/2}\le2^{2\mathsf b}\mathrm e^{-\mathsf b^4/2}\le2^{-\mathsf b^2}$.
\end{proof}

\providecommand{\QKeyGen}{\mathsf{QKeyGen}}
\providecommand{\QEnc}{\mathsf{QEnc}}
\providecommand{\QEval}{\mathsf{QEval}}
\providecommand{\QDec}{\mathsf{QDec}}
\providecommand{\Gen}{\mathsf{Gen}}
\providecommand{\dk}{\mathsf{dk}}
\providecommand{\td}{\mathsf{td}}
\providecommand{\Pad}{\mathsf{Pad}}
\providecommand{\Upd}{\mathsf{Upd}}
\providecommand{\msb}{\mathrm{msb}}
\providecommand{\rd}{\mathrm{rd}}
\section{Quantum circuits through the compiler of Gupte and Vaikuntanathan}\label{app:g-qfhe}

This appendix proves \Cref{cor:g-qfhe}. Gupte and Vaikuntanathan \cite{gv24} encrypt a qubit by a quantum one-time pad and keep its pad bits encrypted under a classical levelled scheme. A $\mathsf T$ gate on a padded qubit leaves an error that depends on a pad bit. It is corrected by teleporting the qubit through a gadget of Dulek, Schaffner and Speelman \cite[Sections~3 and~5.1]{dss16}, which decrypts the encrypted pad bit by a branching program wired into Bell pairs; Gupte and Vaikuntanathan let the evaluator prepare this gadget itself, from classical keys of dual-mode trapdoor functions whose modes are the bits of the secret key \cite[Sections~4 and~5]{gv24}. Their Theorem~2 assumes a classical evaluator, and their evaluator computes on its own outputs within each level, while the evaluator of \Cref{thm:g-levelled} is quantum and its correctness is for one hop. The letters that this appendix introduces are local to it, also where they have other meanings elsewhere: $p$ for probabilities, $r$ for the challenge bit and for the pad bits $r_0,r_1,r_2$ of \cite{gv24}, and $t$ for an index. Its quantum states are written $\varrho$ with decorations, as in Part~II: $\varrho$, $\varrho_{\mathrm{in}}$ (an input state), $\varrho_j$, $\varrho_{\mathfrak o}$ and $\varrho'_{\mathfrak o,\mathfrak v}$; and $\mathrm{Id}$ is an identity operator.

\Cref{app:g-qfhe-setup} fixes what we use of \cite{gv24}. \Cref{app:g-qfhe-dtf} obtains the dual-mode trapdoor functions from \Cref{asm:g-elhs} (\Cref{lem:g-qfhe-dtf,lem:g-qfhe-dtf-alg}), with \Cref{lem:g-qfhe-orders} in place of their Assumption~1 for cyclic groups. \Cref{app:g-qfhe-he} shows that the compiler uses the evaluator only on classical inputs and outputs (\Cref{lem:g-qfhe-quantum-eval}), and that decryption of evaluated ciphertexts, a majority of reads of lanes, has small depth (\Cref{lem:g-qfhe-select,lem:g-qfhe-read-depth,lem:g-qfhe-dec-depth}). \Cref{app:g-qfhe-scheme} gives an evaluator that calls $\Eval$ once for each pad bit and level, on fresh ciphertexts, and proves its correctness (\Cref{lem:g-qfhe-one-hop,lem:g-qfhe-correct}) and the depth that it needs (\Cref{lem:g-qfhe-depth}). \Cref{app:g-qfhe-security} proves security, with a completed sequence of hybrids (\Cref{lem:g-qfhe-twirl,lem:g-qfhe-security}), and then \Cref{cor:g-qfhe}.

\subsection{Setup}\label{app:g-qfhe-setup}

\paragraph{Sources and letters.} Numbers of definitions, lemmas, sections and pages of \cite{gv24} refer to its arXiv version~1, arXiv:2406.03379v1, which has the same text as Cryptology ePrint Archive, Paper 2024/893; those of \cite{dss16} refer to its arXiv version~2, arXiv:1603.09717v2. The letters of the preliminaries and of Part~II that the appendix uses without introducing them keep their meanings. Throughout, $\epsA$, the two families and $(\mathsf b_{\mathbb H},n_{\mathbb H})$ are as in \Cref{cor:g-qfhe}. We write $\mathsf{Setup}_{\mathbb H}$, $\mathsf{Act}_{\mathbb H}$ and $\mathsf{Coh}_{\mathbb H}$ for the algorithms of the second family, $\mathsf b_{\mathbb H}$ for $\mathsf b_{\mathbb H}(\lambda)$, and $\mathsf{pp}_{\mathbb H}$ for a valid description at $\mathsf b_{\mathbb H}$, with group $\mathbb H$, set $\mathcal Y$, base point $\tilde y$ and action $\diamond$. The \emph{classical scheme} is the scheme of \Cref{cons:g-levelled}, with the algorithms $\KeyGen$, $\Enc$, $\Eval$ and $\Dec$, used at a depth bound $\mathsf D$ that \Cref{cons:g-qfhe} fixes; each run of its $\KeyGen$ samples its own description of the first family, and its secret keys are action secrets $0\le\mathfrak a<2^{\mathsf b}$, given by their $\mathsf b$ bits $\mathfrak a[i]$. As for \Cref{thm:g-levelled}, the scheme of \Cref{cons:g-qfhe} runs as described at every $\lambda$, and our statements are asymptotic. An \emph{evaluated ciphertext} is an output of $\Eval$, a list of $\nu$ lanes (\Cref{lem:g-efficiency}), each of $3+\mathsf b\lceil\log Q\rceil+\log U\sum_{k\le\mathsf r}\varpi_k$ bits (\Cref{def:g-lane}).

\paragraph{Gates and pads.} We write $\mathsf X$, $\mathsf Z$, $\mathsf H$, $\mathsf S=\mathrm{diag}(1,\mathrm i)$ and $\mathsf T=\mathrm{diag}(1,\mathrm e^{\mathrm i\pi/4})$ for the Pauli, Hadamard, phase and $\pi/8$ gates (\cite{gv24,dss16} write $\mathrm P$ for $\mathsf S$), so that $\mathsf S=\mathsf T^2$, and $\mathrm{CNOT}$ for the controlled-NOT gate; all are products of the gates of \Cref{sec:prelims-conv}, as $\mathsf Z=\mathsf T^4$ and $\mathsf X=\mathsf H\mathsf T^4\mathsf H$ (\Cref{sec:g-quantum}). For $\mathfrak x,\mathfrak z\in\{0,1\}^{\mathfrak n}$, $\mathsf X^{\mathfrak x}$ applies $\mathsf X^{\mathfrak x_{\mathfrak i}}$ to qubit $\mathfrak i$ for every $\mathfrak i\in[\mathfrak n]$, and $\mathsf Z^{\mathfrak z}$ likewise. The state \emph{with pad} $(\mathfrak x,\mathfrak z)$ of a state $\varrho$ of $\mathfrak n$ qubits and a reference system is $(\mathsf X^{\mathfrak x}\mathsf Z^{\mathfrak z}\otimes \mathrm{Id})\varrho(\mathsf Z^{\mathfrak z}\mathsf X^{\mathfrak x}\otimes \mathrm{Id})$, its quantum one-time pad. For a Clifford circuit $\mathcal C$, a circuit of $\mathsf H$, $\mathsf S$ and $\mathrm{CNOT}$ gates, there is an $\F_2$-linear map $\Lambda_{\mathcal C}$ on $\F_2^{2\mathfrak n}$ such that $\mathcal C\mathsf X^{\mathfrak x}\mathsf Z^{\mathfrak z}$ equals $\mathsf X^{\mathfrak x'}\mathsf Z^{\mathfrak z'}\mathcal C$ up to a global phase, with $(\mathfrak x',\mathfrak z')=\Lambda_{\mathcal C}(\mathfrak x,\mathfrak z)$ \cite[p.~26]{gv24}, \cite[Appendix~A.1]{dss16}: up to phases, $\mathsf H\mathsf X=\mathsf Z\mathsf H$, $\mathsf H\mathsf Z=\mathsf X\mathsf H$, $\mathsf S\mathsf X=\mathsf X\mathsf Z\mathsf S$ and $\mathsf S\mathsf Z=\mathsf Z\mathsf S$, and $\mathrm{CNOT}$ with control $\mathfrak i$ and target $\mathfrak i'$ maps $\mathsf X_{\mathfrak i}$ to $\mathsf X_{\mathfrak i}\mathsf X_{\mathfrak i'}$ and $\mathsf Z_{\mathfrak i'}$ to $\mathsf Z_{\mathfrak i}\mathsf Z_{\mathfrak i'}$ and fixes $\mathsf X_{\mathfrak i'}$ and $\mathsf Z_{\mathfrak i}$; $\Lambda_{\mathcal C}$ composes these maps. So $\mathcal C$, applied to the state with pad $(\mathfrak x,\mathfrak z)$ of $\varrho$, gives the state with pad $\Lambda_{\mathcal C}(\mathfrak x,\mathfrak z)$ of $\mathcal C\varrho\mathcal C^\dagger$. For bits $a,a'$, $\mathsf T\mathsf X^a\mathsf Z^{a'}$ equals $\mathsf S^a\mathsf X^a\mathsf Z^{a'}\mathsf T$ up to a global phase \cite[p.~5]{gv24}: a $\mathsf T$ gate on a padded qubit leaves the error $\mathsf S^a$.

\paragraph{Circuits of bounded T-depth.} The circuits of \Cref{cor:g-qfhe} act on $\mathfrak n$ qubits. For $\mathcal S\subseteq[\mathfrak n]$, $\mathsf T^{\mathcal S}$ applies $\mathsf T$ to every qubit of $\mathcal S$. A circuit $\mathcal Q$ of T-depth at most $L$ (\Cref{sec:g-qfhe}) can be written as
\[
\mathcal Q=\mathcal C_L\,\mathsf T^{\mathcal S_L}\,\mathcal C_{L-1}\cdots\mathcal C_1\,\mathsf T^{\mathcal S_1}\,\mathcal C_0,
\]
with Clifford circuits $\mathcal C_j$ and sets $\mathcal S_j\subseteq[\mathfrak n]$. Indeed, give each gate the largest number of $\mathsf T$ gates on a path that ends at it, and list, for $k=0,1,\dots,L$, first the $\mathsf T$ gates and then the other gates with the number $k$, each group in its order in $\mathcal Q$. Of two gates that share a qubit, the later one has a number at least as large, and a larger one if it is a $\mathsf T$ gate; so the new order keeps the order of every two gates that share a qubit, which leaves the unitary of the circuit unchanged, and $\mathsf T$ gates with the same number act on distinct qubits. This takes time polynomial in the size of $\mathcal Q$. An input is a state of the $\mathfrak n$ qubits, jointly with a reference system; ancilla qubits that a circuit needs in the state $\ket0$ are part of its input, prepared by the encryptor. A classical input $\mathfrak w\in\{0,1\}^{\mathfrak n}$ is the state $\ket{\mathfrak w}$. The output is the state of some of the qubits or, for a \emph{classical output}, the outcomes of measuring some of them in the computational basis.

\paragraph{Levelled quantum homomorphic encryption.} We use the definitions of \cite[Definitions~4 and~5]{gv24}. A scheme has a classical key generator $\QKeyGen(1^\lambda,1^L)$ that outputs classical keys $\pk$, $\evk$ and $\sk$; an encryption $\QEnc(\pk,\cdot)$ of states; an evaluation $\QEval(\evk,\mathcal Q,\cdot)$; and a decryption $\QDec(\sk,\cdot)$. It is \emph{levelled} (levelled fully homomorphic, in their terms) if, for every polynomial $L$, every family of quantum circuits $\mathcal Q=\mathcal Q_\lambda$ of polynomial size and T-depth at most $L$, and every input state $\varrho_{\mathrm{in}}$, jointly with a reference system, the state $\QDec(\sk,\QEval(\evk,\mathcal Q,\QEnc(\pk,\varrho_{\mathrm{in}})))$ is within trace distance $\negl(\lambda)$ of the output of $\mathcal Q$ on $\varrho_{\mathrm{in}}$, with the reference system untouched. We read this state as averaged over the coins of all algorithms and the outcomes of all measurements. The scheme is \emph{compact} if $\QDec$ does not depend on the evaluated circuit. Security is the quantum IND-CPA game \cite[Definitions~6 and~7]{gv24}: an adversary $\mathcal A_1$ receives $(\pk,\evk)$ and prepares a message register and a side register; a uniform bit $r$ is drawn, and the challenge is $\QEnc(\pk,\ket0\!\bra0)$, with $\ket0$ of the length of the message register, if $r=0$, and $\QEnc$ applied to the message register if $r=1$; an adversary $\mathcal A_2$ receives the challenge and the side register and outputs a bit $r'$. The scheme is secure if, for every polynomial $L$, $\Pr[r'=r]\le1/2+\negl(\lambda)$ for every adversary $\mathcal A=(\mathcal A_1,\mathcal A_2)$. Gupte and Vaikuntanathan consider quantum polynomial-time adversaries. We take, as in Part~II, non-uniform quantum circuits with quantum advice, in two stages: $\mathcal A=(\mathcal A_{1,\lambda},\mathcal A_{2,\lambda},\varrho_\lambda)_\lambda$, where $\mathcal A_{1,\lambda}$ starts with its classical input $(\pk,\evk)$ on its input qubits and the advice $\varrho_\lambda$ on its advice qubits and designates the message register and the side register, and $\mathcal A_{2,\lambda}$ acts on the challenge and the side register and has one output measurement. Its size is the sum of the two sizes, counting the advice qubits; the length of the message register is fixed by $\mathcal A_{1,\lambda}$ and is at most this size. Advice for $\mathcal A_{2,\lambda}$ is passed in the side register, which loses no generality. Evaluation, whose input may be quantum, is a quantum algorithm in the sense of \Cref{sec:prelims-conv} extended to quantum input and output: a classical algorithm computes, from the classical part of its input, a quantum circuit that acts on the quantum part and on fresh qubits; each of its operations may be conditioned on one earlier outcome, computed as in the paragraph after \Cref{cons:g-levelled}, and the classical steps between quantum steps, such as writing the circuits of the calls of $\Eval$, are carried out inside the circuit.

\paragraph{Dual-mode trapdoor functions.} A family of dual-mode trapdoor functions \cite[Definition~11]{gv24} has a key generator $\Gen(1^\lambda,\mathfrak m)$, which outputs a key $\dk$ and a trapdoor $\td$ of \emph{mode} $\mathfrak m\in\{0,1\}$, and two functions $f_{\dk,0}$, $f_{\dk,1}$ on a finite domain for each key, with a distribution on the domain for each (here always the uniform distribution). The functions can be evaluated, and the uniform superposition over the domain prepared. With the trapdoor, \emph{partial inversion} gives, for an image $\mathfrak y$, the bits $\beta$ such that $\mathfrak y$ has a preimage under $f_{\dk,\beta}$, and \emph{phase computation} gives, for $\mathfrak y$ and a string $\mathfrak d$, the two sums $\sum(-1)^{\mathfrak d\cdot\mathbf r}$ over the preimages $\mathbf r$ of $\mathfrak y$ under $f_{\dk,0}$ and under $f_{\dk,1}$, up to a common factor. For all but a negligible fraction of keys: in mode $0$ the images of the two functions are disjoint; and in mode $1$, for a uniform bit $\beta$, a uniform input $\mathbf r$ and $\mathfrak y=f_{\dk,\beta}(\mathbf r)$, the two sums are equal or opposite for every $\mathfrak d$, with a sign that may depend on $\mathfrak d$, except with probability $\epsilon_{\mathrm c}$, the \emph{correctness error}. Keys of the two modes are computationally indistinguishable. The family is \emph{injective and invertible} if each function is injective on the support of its distribution, the trapdoor also gives the preimages, and two inputs with the same image have the same probability under their distributions \cite[Definition~12]{gv24}; the last condition holds for uniform distributions. A \emph{4-to-2} family \cite[Definition~13]{gv24} has four functions $f_{\dk,\beta_1,\beta_2}$ for each key; \cite[Lemma~4]{gv24} builds it from a pair of keys of modes $\mathfrak m$ and $1-\mathfrak m$, and \cite[Lemma~5]{gv24} turns an injective and invertible family with correctness error $\epsilon_{\mathrm c}$ into one with error $\epsilon_{\mathrm c}^\lambda$, by $\lambda$ copies of the input under the same key. We use the definitions of \cite[Definitions~11--13]{gv24} with the following conventions, under which \cite[Lemmas~4--6]{gv24} hold, as their proofs show: the sums of phase computation run over the preimages of $\mathfrak y$ only, as above; the sign that relates the two sums in mode~$1$ may depend on $\mathfrak d$; and in \cite[Lemma~5]{gv24} the function applied to the last copy has the index $\beta'_\lambda=\beta\oplus\beta'_1\oplus\cdots\oplus\beta'_{\lambda-1}$, where $\beta$ is the index of the amplified function and $\beta'_1,\dots,\beta'_{\lambda-1}$, part of its input, are those of the other copies.

\paragraph{The compiler.} The scheme of \cite[Section~5]{gv24} uses $L+1$ key triples $(\pk_j,\evk_j,\sk_j)$ of a classical levelled scheme. For $j<L$ its evaluation key holds a \emph{gadget key} \cite[Section~4.3, p.~24]{gv24}, made of a key $\dk_{j,i}$ of mode $\sk_j[i]$ of a 4-to-2 family for each bit $\sk_j[i]$ of $\sk_j$ and of encryptions under $\pk_{j+1}$ of their trapdoors, and an encryption of $\sk_j$ under $\pk_{j+1}$ \cite[p.~25]{gv24}. A state is encrypted with a pad, whose bits are encrypted under $\pk_0$ \cite[pp.~25--26]{gv24}. Clifford gates are applied to the padded qubits, and the encrypted pads are updated by $\Lambda$ \cite[p.~26]{gv24}. For a $\mathsf T$ gate on a qubit whose pad is encrypted under $\pk_j$, the evaluator applies $\mathsf T$, prepares a gadget from the keys $\dk_{j,i}$ \cite[Lemma~7]{gv24}, and teleports the qubit through it by Bell measurements that the bits of the ciphertext $c$ of its $\mathsf X$-pad select \cite[pp.~20, 26--27, and Appendix~A]{gv24}. The gadget is that of Dulek, Schaffner and Speelman \cite[Sections~3.1 and~3.4]{dss16}: it wires the decryption circuit of the classical scheme, as a branching program of width~$5$ obtained by Barrington's theorem \cite{barrington86}, \cite[Theorem~4]{dss16}, into Bell pairs whose pairing depends on the bits of $\sk_j$ \cite[Theorem~5]{dss16}, \cite[Appendix~A, p.~39]{gv24}, so that the teleportation applies $(\mathsf S^\dagger)^{\Dec(\sk_j,c)}$. The new pads are computed homomorphically under $\pk_{j+1}$ \cite[Appendix~A.2]{dss16}, and all pads are recrypted under $\pk_{j+1}$ \cite[Section~3.4]{dss16}, \cite[p.~27]{gv24}. Decryption decrypts the pads with $\sk_L$ and removes them \cite[p.~27]{gv24}.

\subsection{Dual-mode trapdoor functions from ELHS}\label{app:g-qfhe-dtf}

Gupte and Vaikuntanathan build an injective and invertible family with a polynomially small correctness error from ELHS \cite[Lemma~10]{gv24} and amplify it \cite[Corollary~1]{gv24}. Their proof uses their Assumption~1 only through their Lemma~11 and the super-polynomial order of the group \cite[p.~35]{gv24}: by Lemma~11, a uniform group element has order at least a given polynomial, except with negligible probability. For cyclic groups of super-polynomial order this holds without Assumption~1.

\begin{lemma}[Orders in a cyclic group]\label{lem:g-qfhe-orders}\leanref{lem:g-qfhe-orders}
Let $\mathbb H$ be a cyclic group and $\mathsf B\ge1$ an integer. Fewer than $\mathsf B^2/2$ elements of $\mathbb H$ have order less than $\mathsf B$; so a uniform element of $\mathbb H$ has order less than $\mathsf B$ with probability less than $\mathsf B^2/(2|\mathbb H|)$. If $|\mathbb H|$ is prime and $\mathsf B\le|\mathbb H|$, only the identity has order less than $\mathsf B$.
\end{lemma}

\begin{proof}
Identify $\mathbb H$ with $\Z_{|\mathbb H|}$ through a generator. The order of an element $\mathfrak j$ is $|\mathbb H|/\gcd(\mathfrak j,|\mathbb H|)$. So, for a divisor $\mathfrak t$ of $|\mathbb H|$, the elements of order $\mathfrak t$ are the multiples $\mathfrak s|\mathbb H|/\mathfrak t$ with $0\le\mathfrak s<\mathfrak t$ and $\gcd(\mathfrak s,\mathfrak t)=1$: one for $\mathfrak t=1$, and $\varphi(\mathfrak t)\le\mathfrak t-1$ for $\mathfrak t\ge2$. For $\mathsf B\ge2$, at most $1+\sum_{\mathfrak t=2}^{\mathsf B-1}(\mathfrak t-1)=1+(\mathsf B-1)(\mathsf B-2)/2$ elements have order less than $\mathsf B$, which is less than $\mathsf B^2/2$ as $3\mathsf B>4$; for $\mathsf B=1$, none. If $|\mathbb H|$ is prime, every element other than the identity has order $|\mathbb H|\ge\mathsf B$.
\end{proof}

In the cyclic case of \Cref{cor:g-qfhe}, $|\mathbb H|\ge2^{\mathsf b_{\mathbb H}-1}$ and $\mathsf b_{\mathbb H}/\log\lambda\to\infty$, so $\mathsf B^2/(2|\mathbb H|)$ is negligible for every polynomial $\mathsf B$. In the other case, the proof of \cite[Lemma~11]{gv24} shows that a uniform element of $\mathbb H$ has order less than $\mathsf B$ with probability at most $1/\mathsf P$ if $\mathsf B\le\mathsf P$, where $\mathsf P$ is the largest prime factor of $|\mathbb H|$; this is negligible, with one bound for all valid descriptions, as $\mathsf P$ is at least a function of $\lambda$ that is $\lambda^{\omega(1)}$. Assumption~1 of \cite{gv24} fails for some cyclic groups of super-polynomial order, for instance for those of order $2^{\mathsf b_{\mathbb H}-1}$, to which \Cref{lem:g-qfhe-orders} applies. In both cases $|\mathbb H|$ is super-polynomial (in the second, it is at least $\mathsf P$, and valid descriptions at $\mathsf b_{\mathbb H}$ exist for all sufficiently large $\lambda$, as \Cref{asm:g-elhs} asks that $\mathsf{Setup}_{\mathbb H}(1^{\mathsf b_{\mathbb H}})$ outputs one with positive probability), and $\mathsf b_{\mathbb H}/\log\lambda\to\infty$, as $|\mathbb H|<2^{\mathsf b_{\mathbb H}}$. So, for all sufficiently large $\lambda$, the bounds of \Cref{def:g-action}(a), (d) and~(e) hold for the second family at $\mathsf b_{\mathbb H}$, and $\pi(\lambda)\cdot2^{-\mathsf b_{\mathbb H}^2}$ is negligible for every polynomial $\pi$.

\begin{construction}[The family of Gupte and Vaikuntanathan]\label{cons:g-qfhe-dtf}\leanref{cons:g-qfhe-dtf}
Let $\mathsf B$ be the least power of two that is at least $2n_{\mathbb H}$, where $n_{\mathbb H}=n_{\mathbb H}(\lambda)$ is computed from $1^\lambda$ (\Cref{cor:g-qfhe}), and use the notation of \Cref{asm:g-elhs}. The algorithms below receive a valid description $\mathsf{pp}_{\mathbb H}$ at the bit length $\mathsf b_{\mathbb H}$. Elements of $\mathbb H$ are drawn by rejection, factor by factor, with at most $\mathsf b_{\mathbb H}^2$ attempts for each factor and the residue $0$ if all fail; as $\mathbb H$ has fewer than $\mathsf b_{\mathbb H}$ factors, each of order at least $2$ (\Cref{def:g-ega}), and each attempt succeeds with probability at least $1/2$, a draw is \emph{exhausted} with probability at most $\mathsf b_{\mathbb H}\cdot2^{-\mathsf b_{\mathbb H}^2}$. Actions are computed by $\mathsf{Act}_{\mathbb H}$; where its output is not a string of the length of an encoding, $\tilde y$ is used instead. $\Gen(1^\lambda,\mathfrak m)$ draws $\mathbf W$, $\mathbf h$, $\mathbf t$, $\mathbf k$, $\mathbf g$, $\mathbf g'$ and $\mathbf d$ uniform in $\mathbb H^{n_{\mathbb H}\times n_{\mathbb H}}$, $\mathbb H^{n_{\mathbb H}}$, $\mathbb H^{n_{\mathbb H}}$, $\{0,1\}^{n_{\mathbb H}}$ and $\mathbb H^{n_{\mathbb H}}$ (the last three), lets $\mathbf p_0$ have the entries $d_i\diamond\tilde y$, and sets
\[
\mathbf p'_0=\mathbf t\diamond\mathbf p_0,\qquad\mathbf p_1=\big(\mathbf W\mathbf k+(1-\mathfrak m)\mathbf g\big)\diamond\mathbf p_0,\qquad\mathbf p'_1=\big(\mathbf W\mathbf k+\mathbf h\odot\mathbf k+(1-\mathfrak m)\mathbf g'\big)\diamond\mathbf p'_0 .
\]
It outputs $\dk=(\mathbf W,\mathbf h,\mathbf p_0,\mathbf p'_0,\mathbf p_1,\mathbf p'_1)$ and $\td=(\mathbf k,\mathbf t,(1-\mathfrak m)(\mathbf g-\mathbf g'))$. For $\beta\in\{0,1\}$ and $\mathbf r\in\{0,\dots,\mathsf B-1\}^{n_{\mathbb H}}$,
\[
f_{\dk,\beta}(\mathbf r)=\big((\mathbf W\mathbf r)\diamond\mathbf p_\beta,\ (\mathbf W\mathbf r+\mathbf h\odot\mathbf r)\diamond\mathbf p'_\beta\big),
\]
where $\mathbf W\mathbf r=\sum_jr_j\mathbf W_{\cdot j}$ and $\mathbf h\odot\mathbf r$ has the entries $r_ih_i$; the distribution on the domain is uniform. A key is \emph{good} if no draw of $\Gen$ was exhausted and no call of $\mathsf{Act}_{\mathbb H}$ in it erred (so that its points are the encodings that the formulas give), every entry of $\mathbf h$ has order at least $\mathsf B$, and, in mode $0$, the images of $f_{\dk,0}$ and $f_{\dk,1}$ are disjoint. The \emph{4-to-2 family} is obtained by \cite[Lemma~5]{gv24} with $\lambda$ copies and then \cite[Lemma~4]{gv24}, with the conventions of \Cref{app:g-qfhe-setup}: its key of mode $\mathfrak m$ is a pair of keys of modes $\mathfrak m$ and $1-\mathfrak m$, and it is good if both are.
\end{construction}

This is the construction in the proof of \cite[Lemma~10, p.~34]{gv24}, with $\mathbf g$, $\mathbf g'$ for their $u$, $v$, the domain $\{0,\dots,\mathsf B-1\}$ for their $[B]$, and a smaller $\mathsf B$ than their $B>2n^2$; the error bound $n_{\mathbb H}/\mathsf B$ that we use is proved in \Cref{lem:g-qfhe-dtf}(b). We derive the inversion relation \eqref{eq:g-qfhe-invert} below directly from the definitions.

\begin{lemma}[Dual-mode trapdoor functions from ELHS]\label{lem:g-qfhe-dtf}\leanref{lem:g-qfhe-dtf}
Under the hypotheses of \Cref{cor:g-qfhe} on the second family, \Cref{cons:g-qfhe-dtf} has the following properties.
\begin{enumerate}[label=(\alph*)]
\item $\Gen$ is a classical algorithm that receives $\mathsf{pp}_{\mathbb H}$ and runs in time polynomial in $\lambda$. For all sufficiently large $\lambda$, its key is good except with probability at most a negligible function of $\lambda$, the same for every valid description.
\item For a good key, $f_{\dk,0}$ and $f_{\dk,1}$ are injective, the trapdoor gives their preimages, and in mode $1$ the image of a uniform input of a uniform one of the two functions has a preimage under both, except with probability at most $n_{\mathbb H}/\mathsf B\le1/2$. So, on good keys and with the exact action, the functions have the key-wise properties of \cite[Definitions~11--13]{gv24}, with the conventions of \Cref{app:g-qfhe-setup}, that \cite[Lemmas~4--7]{gv24} use (mode indistinguishability is part~(c)), with correctness error at most $1/2$, and the 4-to-2 family has correctness error at most $2^{-\lambda}$ \cite[Lemmas~4 and~5]{gv24}. With $\mathsf{Act}_{\mathbb H}$, which may err, the algorithms are those of \Cref{lem:g-qfhe-dtf-alg}.
\item For every valid description $\mathsf{pp}_{\mathbb H}$, keys of mode $1$ and of mode $0$ are within statistical distance $\varepsilon_{\Gen}=(n_{\mathbb H}^2+9n_{\mathbb H})\mathsf b_{\mathbb H}\cdot2^{-\mathsf b_{\mathbb H}^2}$ of the first and the second distribution of \Cref{asm:g-elhs} given $\mathsf{pp}_{\mathbb H}$, for all sufficiently large $\lambda$. So, with $\mathsf{pp}_{\mathbb H}$ drawn as in \Cref{asm:g-elhs} and given to the adversary, under that assumption no adversary of polynomial size tells keys of the two modes apart with non-negligible advantage.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{(a)} $\Gen$ makes operations on residues, $n_{\mathbb H}^2+5n_{\mathbb H}$ draws in $\mathbb H$, and $4n_{\mathbb H}$ calls of $\mathsf{Act}_{\mathbb H}$, each of which, if no earlier call has erred, receives a valid input and errs with probability at most $2^{-\mathsf b_{\mathbb H}^2}$ (\Cref{def:g-action}(d)). So $\Gen$ runs in polynomial time, and some draw is exhausted or some call errs with probability at most $\varepsilon_{\Gen}$, which is negligible, as is the probability that some entry of $\mathbf h$ has order less than $\mathsf B$ (the paragraph after \Cref{lem:g-qfhe-orders}, and a union bound). In mode $0$, if $f_{\dk,0}(\mathbf r)$ and $f_{\dk,1}(\mathbf r')$ have the same first point, then $\mathbf g=\mathbf W(\mathbf r-\mathbf r'-\mathbf k)$, as the action is free. The right side takes at most $(2\mathsf B)^{n_{\mathbb H}}$ values, and $\mathbf g$ is uniform and independent of $\mathbf W$ and $\mathbf k$; so this happens with probability at most $(2\mathsf B/|\mathbb H|)^{n_{\mathbb H}}\le2\mathsf B/|\mathbb H|$ for all sufficiently large $\lambda$, which is negligible \cite[p.~35]{gv24}. None of these bounds depends on the description.

\emph{(b)} Let the key be good. If $f_{\dk,\beta}(\mathbf r)=f_{\dk,\beta}(\mathbf r')$, freeness on the first points gives $\mathbf W\mathbf r=\mathbf W\mathbf r'$, and then on the second points $(r_i-r'_i)h_i=0$ for every $i$; as $|r_i-r'_i|<\mathsf B$ and $h_i$ has order at least $\mathsf B$, $\mathbf r=\mathbf r'$. If $(\mathfrak y,\mathfrak y')=f_{\dk,\beta}(\mathbf r)$, the definitions give
\begin{equation}\label{eq:g-qfhe-invert}
\big(-\mathbf t+\beta(1-\mathfrak m)(\mathbf g-\mathbf g')\big)\diamond\mathfrak y'=\big(\mathbf h\odot(\mathbf r+\beta\mathbf k)\big)\diamond\mathfrak y .
\end{equation}
For $\beta=0,1$, the trapdoor algorithm computes the left side of \eqref{eq:g-qfhe-invert} and, for each $i$, the $\mathfrak j\in\{\beta k_i,\dots,\beta k_i+\mathsf B-1\}$ with $(\mathfrak jh_i)\diamond\mathfrak y_i$ equal to entry $i$ of the left side, if any; there is at most one, as two such $\mathfrak j$ differ by less than the order of $h_i$. It sets $r_i=\mathfrak j-\beta k_i$, and keeps $(\beta,\mathbf r)$ if $f_{\dk,\beta}(\mathbf r)=(\mathfrak y,\mathfrak y')$. By \eqref{eq:g-qfhe-invert} this finds every preimage, which gives partial inversion and inversion; phase computation follows, as each function has at most one preimage and the distribution is uniform. In mode $1$, $f_{\dk,1}(\mathbf r)=f_{\dk,0}(\mathbf r+\mathbf k)$; so the image of a uniform input of $f_{\dk,\beta}$ has a preimage under $f_{\dk,1-\beta}$ unless an entry of $\mathbf r+\mathbf k$ (for $\beta=1$) or of $\mathbf r-\mathbf k$ (for $\beta=0$) leaves $\{0,\dots,\mathsf B-1\}$, which has probability at most $n_{\mathbb H}/\mathsf B$, and then the two sums are equal up to sign for each $\mathfrak d$, by injectivity and uniformity \cite[p.~35]{gv24}. \cite[Lemmas~5 and~4]{gv24} then give the error $2^{-\lambda}$.

\emph{(c)} With exact draws and actions, $\mathbf p_0$ is uniform, as $\mathbf d$ is and the action is free and transitive. So a key of mode $1$ is $(\mathbf W,\mathbf h,\mathbf p_0,\mathbf p'_0,\mathbf p_1,\mathbf p'_1)$ as in \Cref{asm:g-elhs}; in mode $0$, $\mathbf p_1$ and $\mathbf p'_1$ are uniform and independent of each other and of the rest, as $\mathbf g$ and $\mathbf g'$ are, the second distribution of \Cref{asm:g-elhs} ($D_0$ of \cite[Definition~15]{gv24}). Exhausted draws and calls that err change the law of a key by at most $\varepsilon_{\Gen}$, by (a).
\end{proof}

\begin{lemma}[The algorithms of the family]\label{lem:g-qfhe-dtf-alg}\leanref{lem:g-qfhe-dtf-alg}
In \Cref{cons:g-qfhe-dtf}, for all sufficiently large $\lambda$, the following hold.
\begin{enumerate}[label=(\alph*)]
\item Partial inversion and phase computation of the 4-to-2 family, and inversion of the family of \Cref{cons:g-qfhe-dtf}, with every action computed by $\mathsf{Act}_{\mathbb H}$, are computed, on inputs of each length that occurs, by circuits of size polynomial in $\lambda$ that take the coins of $\mathsf{Act}_{\mathbb H}$ as a further input, and a classical algorithm writes these circuits in time polynomial in $\lambda$. On a good key and every input whose points are encodings of points of $\mathcal Y$, they are correct except with probability at most $8\lambda n_{\mathbb H}(\mathsf B+3)2^{-\mathsf b_{\mathbb H}^2}$ over uniform coins.
\item On a good key, the evaluation of the functions of the 4-to-2 family in superposition, as \cite[Lemma~6, p.~22]{gv24} uses it, consists of reversible circuits for the arithmetic of residues, which are exact, and $4\lambda n_{\mathbb H}$ applications of the coherent action $U_\diamond$ of the second family (\Cref{sec:g-quantum}, read with $\mathbb H$, $\mathcal Y$ and $\diamond$). When all of them are exact, each application receives a state supported, jointly with all other registers, on the span of the states $\ket{\mathfrak g}\ket x\ket{\mathfrak w}$ with $\mathfrak g\in\mathbb H$ and $x\in\mathcal Y$. A classical algorithm writes these circuits from $\mathsf{pp}_{\mathbb H}$ and the key in time polynomial in $\lambda$.
\item The algorithms of the family and the proof of \Cref{lem:g-qfhe-dtf} use draws and arithmetic in $\mathbb H$, the action, and the comparison of points by their encodings, but no membership test \cite[Definition~14, items~1(a) and~2(a)]{gv24}.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{(a)} Gupte and Vaikuntanathan take these algorithms to be deterministic \cite[Definition~11, items~2 and~4]{gv24}. Here $\mathsf{Act}_{\mathbb H}$ stops within a time polynomial in $\mathsf b_{\mathbb H}$ on every input and for every sequence of coins (\Cref{def:g-action}(d)), and arithmetic in $\mathbb H$ is arithmetic of residues; so each algorithm of the proof of \Cref{lem:g-qfhe-dtf}(b), with given coins for $\mathsf{Act}_{\mathbb H}$, runs in time polynomial in $\lambda$, and on inputs of a fixed length it is computed by a circuit of size polynomial in that time, which a classical algorithm writes (simulate it on a Turing machine with polynomial overhead, \Cref{sec:prelims-conv}, write the computation of the machine as a circuit, and rewrite it over $\NAND$, at a constant factor in size and depth). For one key and one image, it calls $\mathsf{Act}_{\mathbb H}$, for each $\beta$, $n_{\mathbb H}$ times for the left side of \eqref{eq:g-qfhe-invert}, $n_{\mathbb H}\mathsf B$ times for the search and $2n_{\mathbb H}$ times for the check. A key of the 4-to-2 family is two keys, and its functions take $\lambda$ inputs under each; so its partial inversion and phase computation, which invert the $\lambda$ images under each key, make at most $8\lambda n_{\mathbb H}(\mathsf B+3)$ calls. On a good key and an input whose points are encodings, each call acts on an element of $\mathbb H$ and on a point of the input or of the key, a valid input, and errs with probability at most $2^{-\mathsf b_{\mathbb H}^2}$ over its coins (\Cref{def:g-action}(d)); if none errs, the output is correct.

\emph{(b)} The evaluation in superposition \cite[p.~22]{gv24} maps a function index and an input, in superposition, to their image. For one key of \Cref{cons:g-qfhe-dtf}, compute $\mathbf W\mathbf r$ and $\mathbf W\mathbf r+\mathbf h\odot\mathbf r$ into fresh group registers by reversible circuits for the arithmetic of residues (\Cref{sec:g-quantum}); copy the encodings of $\mathbf p_\beta$ and $\mathbf p'_\beta$ into point registers, controlled by $\beta$; apply $U_\diamond$ to each of the $2n_{\mathbb H}$ entries, writing the image into the output register; and clear the other registers by the same circuits. The group registers hold lists of residues of elements of $\mathbb H$, and on a good key the point registers hold encodings of points of $\mathcal Y$, in every branch of the superposition; this gives the support condition. The functions of the 4-to-2 family consist of $2\lambda$ such functions and of reversible computations of bits, which gives $4\lambda n_{\mathbb H}$ applications.

\emph{(c)} This is visible in \Cref{cons:g-qfhe-dtf}, in the proof of \Cref{lem:g-qfhe-dtf} and in (a) and (b). In \cite{gv24} the membership tests appear only in Definition~14 (pp.~32--33): the proof of Lemma~10 (pp.~34--35) uses group operations and the action for evaluation, a search over the entries of the input for inversion, regularity for the dual mode, and the definition of the keys for mode indistinguishability; Lemma~11 uses the structure of the group; and Lemmas~4 to~6 use the family only through Definitions~11 to~13.
\end{proof}

\subsection{The classical scheme inside the compiler}\label{app:g-qfhe-he}

Gupte and Vaikuntanathan define a classical homomorphic encryption scheme as a tuple of probabilistic polynomial-time algorithms, whose evaluation may be deterministic or probabilistic \cite[Definition~2, p.~8]{gv24}. The evaluator of \Cref{thm:g-levelled} is a quantum algorithm with classical input and output (\Cref{sec:prelims-conv}), which measures internally. The next lemma shows that this makes no difference to the compiler.

\begin{lemma}[Classical calls]\label{lem:g-qfhe-quantum-eval}\leanref{lem:g-qfhe-quantum-eval}
\begin{enumerate}[label=(\alph*)]
\item In \Cref{cons:g-qfhe}, every call of an algorithm of the classical scheme receives classical strings, and its output is used only as a classical string: as a constant of a later circuit or an input of a later call, to select Bell measurements, or as an output. No algorithm of the classical scheme acts on a quantum register of the evaluator or runs coherently.
\item Consider a procedure on a classical record and on quantum registers, jointly with a reference system, and a step that runs a quantum algorithm with classical input and output on a string $\mathfrak w(\mathfrak o)$ that the record $\mathfrak o$ determines and appends its output to the record. If, before the step, the state is $\sum_{\mathfrak o}p_{\mathfrak o}\ket{\mathfrak o}\!\bra{\mathfrak o}\otimes\varrho_{\mathfrak o}$, with $\varrho_{\mathfrak o}$ the state of the registers and the reference, then afterwards it is $\sum_{\mathfrak o,\mathfrak v}p_{\mathfrak o}\Pr[\mathfrak v\mid\mathfrak w(\mathfrak o)]\ket{\mathfrak o,\mathfrak v}\!\bra{\mathfrak o,\mathfrak v}\otimes\varrho_{\mathfrak o}$, where $\Pr[\mathfrak v\mid\mathfrak w]$ is the probability that the algorithm outputs $\mathfrak v$ on the input $\mathfrak w$.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{(a)} $\QKeyGen$ runs $\KeyGen$ and $\Enc$ on classical inputs, and uses the outputs of $\KeyGen$ as inputs of later calls: $\sk_j$ as the modes of $\Gen$ and as plaintexts of $\Enc$, and $\pk_j$ in $\Enc$. $\QEnc$ runs $\Enc$ on the pad bits, and $\QDec$ runs $\Dec$ on classical ciphertexts. $\QEval$ calls $\Eval$ only at the end of each level, after all its quantum steps, on fresh ciphertexts and on circuits whose constants are classical records, keys $\dk$ and ciphertexts; the outputs become constants of the circuits of the next level, select the Bell measurements of the next level, or are output. The quantum operations of the evaluator, namely the gates on padded qubits, the evaluation of the dual-mode functions in superposition and the Hadamard-basis and Bell measurements, act on registers that no algorithm of the classical scheme reads.

\emph{(b)} By \Cref{sec:prelims-conv}, the step runs, on fresh qubits in the state $\ket0$, a circuit $\mathcal Q_{\mathfrak w(\mathfrak o)}$ that a classical algorithm computes from $\mathfrak w(\mathfrak o)$, and returns the outcomes $\mathfrak v$ of its output measurements; its other qubits are discarded. Given $\mathfrak o$, its operations act only on its own qubits, which start in a product state with the registers and the reference. So, given $\mathfrak o$, the joint state of $\mathfrak v$, of its qubits, and of the registers and the reference is $\sum_{\mathfrak v}\Pr[\mathfrak v\mid\mathfrak w(\mathfrak o)]\ket{\mathfrak v}\!\bra{\mathfrak v}\otimes\varrho'_{\mathfrak o,\mathfrak v}\otimes\varrho_{\mathfrak o}$ for some states $\varrho'_{\mathfrak o,\mathfrak v}$ of its qubits, and discarding these gives the claim.
\end{proof}

\begin{remark}[The calls in the scheme of Gupte and Vaikuntanathan]\label{rem:g-qfhe-gv-calls}\leanref{rem:g-qfhe-gv-calls}
The calls in the scheme of \cite[Section~5]{gv24} as written, with the procedures of \cite[Sections~4.2 and~4.3]{gv24}, are classical in the same way: each receives classical strings, and its output is used only as an input of later calls, to select Bell measurements, or as an output. \emph{Key generation} \cite[p.~25]{gv24} runs $\KeyGen$ $L+1$ times, and $\Enc$ on the trapdoors of the gadget keys \cite[p.~24, step~2]{gv24} and on $\sk_j$ \cite[p.~25]{gv24}, on classical inputs. \emph{Encryption} \cite[p.~26]{gv24} runs $\Enc$ on the pad bits, which are classical. \emph{Gadget preparation} \cite[pp.~23--24]{gv24}: the procedure initialises the encrypted pads with encryptions of $0$ (step~3); in \cite[Lemma~6]{gv24} the new pads are computed homomorphically from the encrypted trapdoor after the image and the Hadamard-basis outcome have been measured \cite[p.~23]{gv24}, so on classical outcomes and ciphertexts; steps~5 and~6 replace and update encrypted pads. \emph{Clifford gates} \cite[p.~26]{gv24}: the gate acts on the padded qubits, and $\Eval$ updates the encrypted pads by a linear map. \emph{T gates and recryption} \cite[pp.~26--27]{gv24}: the Bell measurements are selected by a function of the bits of the classical ciphertext of the pad \cite[p.~20]{gv24}; decryption is not run, but wired into the gadget \cite[Appendix~A, p.~39]{gv24}; the recryption and the new pads are computed by $\Eval$ from the measurement outcomes, the encrypted pads of the gadget and the encryption of $\sk_j$, all classical. \emph{Decryption} \cite[p.~27]{gv24} runs $\Dec$ on the pads. \emph{Their proof of security} \cite[Lemma~8, pp.~27--28]{gv24} runs $\KeyGen$ and $\Enc$ in its reductions. The quantum operations of the evaluator act on registers that no algorithm of the classical scheme reads. So, by \Cref{lem:g-qfhe-quantum-eval}(b), an evaluation algorithm that is quantum with classical input and output acts in their scheme as a classical probabilistic algorithm with the same laws of outputs. This alone does not let us apply \cite[Theorem~2]{gv24} as it stands: their evaluator applies $\Eval$ to outputs of $\Eval$ (\Cref{app:g-qfhe-scheme}), whereas \Cref{thm:g-levelled} guarantees correctness for one hop, which \Cref{cons:g-qfhe} is arranged to need.
\end{remark}

\Cref{thm:g-levelled} assumes nothing about the depth of decryption. \cite[Theorem~2]{gv24} asks for decryption by fan-in-two circuits of depth $O(\log\lambda)$. In our scheme this holds for evaluated ciphertexts, which are the only ones that our evaluator lets a gadget or the client decrypt (\Cref{cons:g-qfhe}). A read (\Cref{def:g-lane}) needs the form $S_{\mathfrak l}(\mathfrak a)$, an iterated sum; its residues modulo the small primes $\varpi_k$; the table entries $R_k$ at these residues; and a sum modulo $U$. Sums are made by the adders of \Cref{lem:adder}. A table entry at a computed index is chosen by the following selection circuit, in the gadget circuits of \Cref{app:circuit}.

\begin{lemma}[Selection]\label{lem:g-qfhe-select}\leanref{lem:g-qfhe-select}
Let $\mathsf u\ge1$. There is a gadget circuit with inputs $\mathfrak p\in[0,2^{\mathsf u})$ and bits $\mathfrak w_0,\dots,\mathfrak w_{2^{\mathsf u}-1}$ that outputs $\mathfrak w_{\mathfrak p}$, with gate count at most $3\cdot2^{\mathsf u}+\mathsf u$, in which every path from an input to the output has at most $2\mathsf u+1$ gates; a classical algorithm writes it in time polynomial in $2^{\mathsf u}$.
\end{lemma}

\begin{proof}
For bits $\mathfrak s,\mathfrak q,\mathfrak q'$, the three gates $\NAND(\NAND(\mathfrak s,\mathfrak q),\NAND(\neg\mathfrak s,\mathfrak q'))$, a \emph{selector} with control $\mathfrak s$, output $\mathfrak q$ if $\mathfrak s=1$ and $\mathfrak q'$ if $\mathfrak s=0$. The circuit computes $\neg\mathfrak p_h$ for $h<\mathsf u$ ($\mathsf u$ gates) and a balanced binary tree of $2^{\mathsf u}-1$ selectors. Its node of height $0$ and index $t<2^{\mathsf u}$ is the input $\mathfrak w_t$; its node of height $h\ge1$ and index $\mathfrak e<2^{\mathsf u-h}$ is a selector with control $\mathfrak p_{h-1}$, which chooses the node of height $h-1$ and index $2\mathfrak e+1$ if $\mathfrak p_{h-1}=1$, and that of index $2\mathfrak e$ otherwise. By induction on $h$, this node outputs $\mathfrak w_t$ for $t=2^h\mathfrak e+\res{\mathfrak p}{2^h}$; at the root, $h=\mathsf u$ and $\mathfrak e=0$, this is $\mathfrak w_{\mathfrak p}$. A path from an input $\mathfrak w_t$ passes two gates in each selector, at most $2\mathsf u$ in all; a path from $\mathfrak p_{h-1}$ passes at most three gates in a selector of height $h$, counting the negation, and two in each above it, at most $2\mathsf u+1$ in all. The gate count is $3(2^{\mathsf u}-1)+\mathsf u$, and the tree is written by a loop over its nodes.
\end{proof}

\begin{lemma}[One read in small depth]\label{lem:g-qfhe-read-depth}\leanref{lem:g-qfhe-read-depth}
Let $\mathsf w_1=\lceil\log(\mathsf bQ)\rceil$ and $\mathsf w_2=\lceil\log(\mathsf w_1\varpi_{\mathsf r})\rceil$. There is a gadget circuit whose inputs are the $\mathsf b$ bits of an integer $0\le\mathfrak a<2^{\mathsf b}$ and the bits of a lane $\mathfrak l$, which outputs $\rd_{\mathfrak l}(\mathfrak a)$ for every such $\mathfrak a$ and $\mathfrak l$, of depth at most
\[
\mathsf D_{\mathrm{rd}}=\lceil\log\mathsf b\rceil(2\lceil\log\mathsf w_1\rceil+6)+\lceil\log\mathsf w_1\rceil(2\lceil\log\mathsf w_2\rceil+6)+2\mathsf w_2+\lceil\log(\mathsf r+1)\rceil(2\lceil\log\log U\rceil+6)+6
\]
and with a gate count polynomial in $\mathsf b$; a classical algorithm writes it in time polynomial in $\mathsf b$.
\end{lemma}

\begin{proof}
We use the gadgets for $\neg$, $\wedge$ and $\oplus$ of \Cref{app:circuit}, of depths $1$, $2$ and $3$, the adders of \Cref{lem:adder}(a), and the selection of \Cref{lem:g-qfhe-select}. Write the lane as $(\vartheta,\hat\beta,(\gamma_i)_i,(R_k(y))_{k,y})$ (\Cref{def:g-lane}), with $\vartheta=\vartheta_0+2\vartheta_1$ in binary. The circuit computes four things.
\begin{enumerate}
\item The form $S=S_{\mathfrak l}(\mathfrak a)=\sum_{i<\mathsf b}\gamma_i\mathfrak a[i]$: the bits of the summand of $i$ are those of $\gamma_i$, each $\wedge$ $\mathfrak a[i]$ (depth $2$), and, as $S\le\mathsf b(Q-1)<2^{\mathsf w_1}$, a balanced tree of $\mathsf b-1$ adders of width $\mathsf w_1$, each keeping the low $\mathsf w_1$ bits, computes $S$, at depth $\lceil\log\mathsf b\rceil(2\lceil\log\mathsf w_1\rceil+6)$ more.
\item For each $k\le\mathsf r$, the integer $T_k=\sum_{j<\mathsf w_1}S_j\res{2^j}{\varpi_k}$, where $S_j$ is bit $j$ of $S$, so that $T_k\equiv S\pmod{\varpi_k}$ and $T_k<\mathsf w_1\varpi_{\mathsf r}\le2^{\mathsf w_2}$. The bits of the summand of $j$ are $S_j$ or the constant $0$, according to the bits of $\res{2^j}{\varpi_k}$, so the summands need no gates, as in the proof of \Cref{lem:decoder}; a balanced tree of $\mathsf w_1-1$ adders of width $\mathsf w_2$ computes $T_k$, at depth $\lceil\log\mathsf w_1\rceil(2\lceil\log\mathsf w_2\rceil+6)$ more.
\item For each $k\le\mathsf r$, the entry $R_k(\res S{\varpi_k})=R_k(\res{T_k}{\varpi_k})$: for each of its $\log U$ bits, the selection of \Cref{lem:g-qfhe-select} with $\mathsf u=\mathsf w_2$, the index $T_k$, and, as the input of index $t<2^{\mathsf w_2}$, that bit of the table entry $R_k(\res t{\varpi_k})$, at depth $2\mathsf w_2+1$ more.
\item The read. The residue $\mathsf c_0=\res{(1-\vartheta)U/4}U$ has the bit $\vartheta_1$ of value $U/2$, the bit $\neg\vartheta_0$ of value $U/4$ and no other (as $U\ge4$; depth $1$). A balanced tree of $\mathsf r$ adders of width $\log U$, each keeping the low $\log U$ bits, computes the residue modulo $U$ of $\mathsf c_0+\sum_kR_k(\res S{\varpi_k})$, at depth $\lceil\log(\mathsf r+1)\rceil(2\lceil\log\log U\rceil+6)$ more; its bit of value $U/2$ is the top bit $\msb_U$ of \Cref{def:g-lane}(b); and the read is the $\oplus$ of $\hat\beta$ and this bit (depth $3$).
\end{enumerate}
With $2$, $1$ and $3$ for the products, the selection and the $\oplus$, the depths add up to $\mathsf D_{\mathrm{rd}}$. The circuit has $\mathsf b\lceil\log Q\rceil$ conjunctions; $\mathsf b-1+\mathsf r\mathsf w_1$ adders, of widths $\mathsf w_1$, $\mathsf w_2$ and $\log U$, each with at most $3\mathsf u^2+10\mathsf u$ gates for its width $\mathsf u$; $\mathsf r\log U$ selections of at most $3\cdot2^{\mathsf w_2}+\mathsf w_2$ gates each, where $2^{\mathsf w_2}<2\mathsf w_1\varpi_{\mathsf r}$; and five gates for $\neg\vartheta_0$ and the last $\oplus$. By \Cref{lem:g-sizes}(a), this is polynomial in $\mathsf b$. Its constants $\res{2^j}{\varpi_k}$ and the parameters are computed in time polynomial in $\mathsf b$, and the rest is written by loops.
\end{proof}

\begin{lemma}[Decryption in small depth]\label{lem:g-qfhe-dec-depth}\leanref{lem:g-qfhe-dec-depth}
There is a circuit whose inputs are the $\mathsf b$ bits of an integer $0\le\mathfrak a<2^{\mathsf b}$ and the bits of a list $c$ of $\nu$ lanes, which outputs $\Dec(\mathfrak a,c)$ for every such $\mathfrak a$ and $c$, in particular for every evaluated ciphertext $c$, of depth at most
\[
\mathsf D_{\mathrm{dec}}=\mathsf D_{\mathrm{rd}}+(\log\nu+1)\big(2\lceil\log(\log\nu+1)\rceil+6\big)+3,
\]
with $\mathsf D_{\mathrm{rd}}$ as in \Cref{lem:g-qfhe-read-depth}, which is $O((\log\log\lambda)^{3/2}\log\log\log\lambda)$, and so at most $\log\lambda$ for all sufficiently large $\lambda$, and of size polynomial in $\lambda$; a classical algorithm writes it in time polynomial in $\lambda$. It is the same at every depth bound. A fresh ciphertext, a pair of points, is not of the evaluated format.
\end{lemma}

\begin{proof}
The circuit computes the read of each of the $\nu$ lanes at $\mathfrak a$ by the circuit of \Cref{lem:g-qfhe-read-depth}, and outputs $1$ exactly when at least $\nu/2+1$ reads are $1$: a balanced tree of $\nu-1$ adders of \Cref{lem:adder}(a) of width $\log\nu+1$ ($\nu$ is a power of two, so every partial sum is less than $2^{\log\nu+1}$), of depth $\log\nu\,(2\lceil\log(\log\nu+1)\rceil+6)$, and a comparison of \Cref{lem:adder}(b) with the threshold $\nu/2+1$, of depth $2\lceil\log(\log\nu+1)\rceil+6$. Replacing each constant by $1$, the $\NAND$ of an input wire and its negation, or by $0=\NAND(1,1)$ adds at most $3$ to the depth, which gives $\mathsf D_{\mathrm{dec}}$ and a circuit in the sense of \Cref{sec:prelims-conv}. This is $\Dec$ on lists of $\nu$ lanes: the majority of their reads at $\mathfrak a$, with ties going to $0$ (\Cref{cons:g-levelled}); every evaluated ciphertext is such a list (\Cref{lem:g-efficiency}).

By \Cref{lem:g-params}(a) and \Cref{lem:g-sizes}(a),~(d), $\log\mathsf b=\Theta((\log v)^{3/2})$, $\mathsf r=O(\log\mathsf b)$, $\log Q=O(\log\mathsf b)$, $\varpi_{\mathsf r}=O(\log^2\mathsf b)$ and $\log U=O(\log\log\mathsf b)$; so $\mathsf w_1=O(\log\mathsf b)$ and $\mathsf w_2=O(\log\log\mathsf b)$, and $\nu=\Theta(v^2)$. Hence $\mathsf D_{\mathrm{dec}}=O(\log\mathsf b\cdot\log\log\mathsf b+\log v\cdot\log\log v)=O((\log v)^{3/2}\log\log v)$, which is $o(v)$, and so at most $\log\lambda$ for large $\lambda$, as $v=\lceil\log(\lambda+2)\rceil$. The size is $\nu$ times a polynomial in $\mathsf b$, plus $O(\nu\log^2\nu)$, which is polynomial in $\lambda$, as $\mathsf b\le2^{12v}+8$ (\Cref{lem:g-params}(a)). $\Dec$, $\mathsf b$, $\nu$ and the length of a lane do not depend on the depth bound (\Cref{thm:g-levelled}, strict form). A fresh ciphertext is a pair of encodings of points (\Cref{cons:g-levelled}), not a list of $\nu$ lanes, so it is not of the evaluated format, and $\Dec$ need not decrypt it correctly.
\end{proof}

\subsection{The evaluator}\label{app:g-qfhe-scheme}

We first state, for pad bits that are not encrypted, what one $\mathsf T$ gate of the compiler does to a padded qubit; the classical scheme enters only through the decryption circuit that the gadget wires in. The gadget is built, as in \cite[Theorem~5]{dss16} and \cite[Appendix~A]{gv24}, from the circuit of \Cref{lem:g-qfhe-dec-depth} through Barrington's theorem \cite{barrington86}, \cite[Theorem~4]{dss16}. That circuit has depth at most $\log\lambda$ for large $\lambda$, so the branching program has length at most $4^{\log\lambda}=\lambda^2$ \cite[Theorem~4]{dss16}; it has at most $2\lambda^2$ instructions after the alternation, for which dummy instructions are inserted so that the instructions alternate \cite[footnote~9]{dss16}, \cite[Appendix~A]{gv24}; and the gadget has $10$ registers for each instruction \cite[proof of Theorem~5, p.~24]{dss16}, polynomially many in all. Each register of the first part of the gadget forms a Bell pair with one of two registers of the second part, and one bit of $\sk$ chooses which \cite[pp.~20--21]{gv24}; the evaluator prepares this \emph{hidden} pair by \cite[Lemma~6]{gv24}, on these three registers. Where the two registers of the second part coincide, as for the dummy instructions on bits of $\sk$, the pair is \emph{public}, and the evaluator prepares it directly. Its register $\mathfrak e$ of the first part is then still in the state $\ket+$, and its partner $\mathfrak e'$, which by the injectivity of the pairing \cite[p.~25]{gv24} is in no pair yet, is in the state $\ket+$ up to a gate $\mathsf Z$ that its pad records. The evaluator applies $\mathsf H$ to $\mathfrak e$ and then $\mathrm{CNOT}$ with control $\mathfrak e'$ and target $\mathfrak e$; as $\mathsf H\ket+=\ket0$ and $\mathsf Z$ on the control commutes with $\mathrm{CNOT}$, this gives the Bell pair $(\ket{00}+\ket{11})/\sqrt2$ on $\mathfrak e'$ and $\mathfrak e$, with the same pad on $\mathfrak e'$, which the pads of the gadget keep. This step is exact, uses no key, and leaves both registers in the form that the proof of \cite[Lemma~7]{gv24} asks of the registers of later hidden pairs. The next lemma restates \cite[Lemmas~6 and~7]{gv24} and \cite[Sections~3.1 and~3.4, Theorem~5 and Appendix~A]{dss16} with unencrypted pads; only the bound $\Delta_{\mathrm T}$ and the handling of the coins of $\mathsf{Act}_{\mathbb H}$ are ours, and the public pairs are prepared as above.

\begin{lemma}[One T gate, with unencrypted pads {\cite[Lemmas~6 and~7]{gv24}}, {\cite[Theorem~5 and Appendix~A.2]{dss16}}]\label{lem:g-qfhe-tgate}\leanref{lem:g-qfhe-tgate}
There are functions $\Pad$ and $\Upd$ with the following property. Let $0\le\sk<2^{\mathsf b}$, with bits $\sk[i]$, and, for each $i<\mathsf b$, let $\dk_i$ be a good key of mode $\sk[i]$ of the 4-to-2 family of \Cref{cons:g-qfhe-dtf}, with trapdoor $\td_i$. Let $c$ be a list of $\nu$ lanes and $a,a'$ bits with $\Dec(\sk,c)=a$, and let a qubit and a reference system be in the state with pad $(a,a')$ of a state $\varrho$. Apply $\mathsf T$ to the qubit; prepare a gadget for $\sk$ from $\dk_0,\dots,\dk_{\mathsf b-1}$ by the procedure of \cite[Section~4.3]{gv24}, with the quantum steps of \cite[Lemma~6]{gv24} and the exact evaluation of the functions in superposition for the hidden pairs, and with the public pairs prepared directly (the paragraph before the lemma); and teleport the qubit through the gadget by the Bell measurements that $c$ selects \cite[Section~3.1 and Theorem~5]{dss16}. Let $\mathfrak o$ be the record of all outcomes, and
\[
(a_1,a'_1)=\Upd\big(\sk,c,a,a',\Pad(\dk_0,\td_0,\dots,\dk_{\mathsf b-1},\td_{\mathsf b-1},\mathfrak o),\mathfrak o\big).
\]
Then the joint state of $\mathfrak o$, of the qubit in the output register of the gadget and of the reference system is within trace distance $\Delta_{\mathrm T}$ of the state in which $\mathfrak o$ has the same law and, given each value of $\mathfrak o$, the qubit and the reference are in the state with pad $(a_1,a'_1)$ of $(\mathsf T\otimes \mathrm{Id})\varrho(\mathsf T^\dagger\otimes \mathrm{Id})$. Here $\Delta_{\mathrm T}$ is at most the number of registers of the gadget times $2^{-\lambda}$, which is negligible, whatever $\sk$, $c$, $a$, $a'$ and $\varrho$. $\Upd$ and a function $\widehat{\Pad}$ are computed by circuits of $\NAND$ gates of size polynomial in $\lambda$, which a classical algorithm writes in time polynomial in $\lambda$. $\widehat{\Pad}$ takes the inputs of $\Pad$ and, as a further input, coins for $\mathsf{Act}_{\mathbb H}$, and it uses at most twice as many circuits of \Cref{lem:g-qfhe-dtf-alg}(a) as the gadget has registers, each with its own coins. For all sufficiently large $\lambda$, on good keys and on every record whose measured images are encodings of points of $\mathcal Y$, as in the procedure above, its output differs from that of $\Pad$ with probability at most the number of these circuits times $8\lambda n_{\mathbb H}(\mathsf B+3)2^{-\mathsf b_{\mathbb H}^2}$ over uniform coins.
\end{lemma}

\begin{proof}[Proof sketch]
\emph{Hidden Bell pairs.} From a key of mode $\mathfrak m$ and three registers, \cite[Lemma~6, pp.~21--23]{gv24} prepares the state of their equation~(4), a Bell pair between their registers $2$ and $\mathfrak m$, with pad bits $r_0,r_1,r_2$ that the evaluator computes from the key, the trapdoor, the measured image and the Hadamard-basis outcome, by partial inversion and phase computation, and from the incoming pads by $\oplus$ \cite[p.~23]{gv24}. With exact operations this holds exactly whenever the measured image has preimages under the functions that the mode pairs, which for a good key fails with probability at most $2^{-\lambda}$ (\Cref{lem:g-qfhe-dtf}(b)), an event that the record determines. \emph{The gadget.} The proof of \cite[Lemma~7, pp.~24--25]{gv24}, with the paragraph before \Cref{lem:g-qfhe-tgate} for the public pairs, shows that running this for the hidden pairs of the first part of the gadget, with the public pairs prepared exactly in between, gives the gadget state of \cite[equation~(5)]{gv24}, that of \cite[Section~3.1]{dss16}, for $\sk$. Its pads are obtained from the values $r_0,r_1,r_2$ of all hidden Bell pairs by $\oplus$ operations that the public structure of the gadget fixes, and then updated for the inverse phase gates of step~6 of \cite[p.~24]{gv24} by the rule $\mathsf S^\dagger\mathsf X^a\mathsf Z^{a'}=\mathsf X^a\mathsf Z^{a\oplus a'}\mathsf S^\dagger$, up to a phase. $\Pad$ is this function, with the exact action in its trapdoor algorithms. \emph{Teleportation.} By \cite[Theorem~5 and its proof, pp.~23--24]{dss16}, the Bell measurements that $c$ selects teleport the qubit along a path through the gadget that passes an inverse phase gate exactly when $\Dec(\sk,c)=1$, and that ends in a fixed register. So the gadget applies $(\mathsf S^\dagger)^a$, which cancels the error $\mathsf S^a$ of $\mathsf T\mathsf X^a\mathsf Z^{a'}=\mathsf S^a\mathsf X^a\mathsf Z^{a'}\mathsf T$ \cite[Section~3.1, p.~12]{dss16}. The new pad is computed by the algorithm of \cite[Appendix~A.2]{dss16}, which follows the path, fixed by $\sk$ and $c$, and composes $(a,a')$ with the Pauli corrections of the outcomes and of the pads on the path; $\Upd$ is this algorithm, which \cite[p.~27]{gv24} run homomorphically. \emph{Sizes.} For each hidden Bell pair, $\Pad$ makes one partial inversion and one phase computation, and then $\oplus$ operations, and for a public pair none; $\widehat{\Pad}$ makes the same steps with the circuits of \Cref{lem:g-qfhe-dtf-alg}(a), each with its own coins. $\Upd$ makes one step for each pair of registers of the gadget \cite[Appendix~A.2]{dss16}. Both $\widehat{\Pad}$ and $\Upd$ run in time polynomial in $\lambda$, and so are computed by circuits of polynomial size, rewritten over $\NAND$ at a constant factor in size and depth, as in the proof of \Cref{lem:g-qfhe-dtf-alg}(a). On good keys and a record whose measured images are encodings of points, each of these circuits errs with probability at most $8\lambda n_{\mathbb H}(\mathsf B+3)2^{-\mathsf b_{\mathbb H}^2}$ (\Cref{lem:g-qfhe-dtf-alg}(a)), and if none errs, $\widehat{\Pad}$ and $\Pad$ agree; a union bound gives the bound. \emph{The bound.} The record has the law of the procedure itself; given each value of it at which no hidden Bell pair fails, the state is the claimed one. So the trace distance is at most the probability of a failure, at most one for each register, which gives $\Delta_{\mathrm T}$.
\end{proof}

The scheme is that of \cite[Section~5]{gv24}, with the classical scheme of \Cref{thm:g-levelled}, the dual-mode trapdoor functions of \Cref{cons:g-qfhe-dtf}, and the homomorphic computations of each level regrouped.

\begin{construction}[The compiled scheme]\label{cons:g-qfhe}\leanref{cons:g-qfhe}
Let $\pi_{\mathsf D}$ be the polynomial of \Cref{lem:g-qfhe-depth} and $\mathsf D=\pi_{\mathsf D}(\lambda)+\lambda$. The classical scheme is used at the depth bound $\mathsf D$, and the dual-mode trapdoor functions are the 4-to-2 family of \Cref{cons:g-qfhe-dtf}. For a secret key $\sk_j$ of the classical scheme, $\sk_j[i]$ is its bit $i$, for $i<\mathsf b$.

\textbf{QKeyGen.} On input $1^\lambda$ and $1^L$:
\begin{enumerate}
\item For $j=0,\dots,L$, draw $(\pk_j,\evk_j,\sk_j)\gets\KeyGen(1^\lambda,1^{\mathsf D})$, independently.
\item Compute $\mathsf b_{\mathbb H}$ and $n_{\mathbb H}$ from $1^\lambda$, and run $\mathsf{Setup}_{\mathbb H}(1^{\mathsf b_{\mathbb H}})$ up to $\lambda$ times, until it outputs a valid description $\mathsf{pp}_{\mathbb H}$. If all $\lambda$ runs output $\bot$, output $\bot$ as each of the three keys, and stop; every algorithm below outputs $\bot$ on the key $\bot$.
\item For $j=0,\dots,L-1$ and $i<\mathsf b$, draw $(\dk_{j,i},\td_{j,i})\gets\Gen(1^\lambda,\sk_j[i])$, with $\mathsf{pp}_{\mathbb H}$. Let $\mathfrak s_j$ be the string of the bits of $\sk_j$ and of $\td_{j,0},\dots,\td_{j,\mathsf b-1}$, and $c^{\mathfrak s}_j$ the list of encryptions $\Enc(\pk_{j+1},\cdot)$ of its bits, with fresh coins.
\item Output $\pk=(\pk_j)_{j\le L}$, $\evk=\big(\mathsf{pp}_{\mathbb H},(\dk_{j,i})_{j<L,i<\mathsf b},(c^{\mathfrak s}_j)_{j<L},(\evk_j)_{j\le L}\big)$ and $\sk=\sk_L$.
\end{enumerate}
\textbf{QEnc.} On input $\pk$ and a state of $\mathfrak n$ qubits, draw $\mathfrak x,\mathfrak z$ uniform in $\{0,1\}^{\mathfrak n}$, and output the state with pad $(\mathfrak x,\mathfrak z)$, with $c^{\mathfrak x}_{\mathfrak i}=\Enc(\pk_0,\mathfrak x_{\mathfrak i})$ and $c^{\mathfrak z}_{\mathfrak i}=\Enc(\pk_0,\mathfrak z_{\mathfrak i})$ for $\mathfrak i\in[\mathfrak n]$. On a classical input $\mathfrak w\in\{0,1\}^{\mathfrak n}$ the padded state is $\ket{\mathfrak w\oplus\mathfrak x}$ up to a global phase, and $\QEnc$ outputs the string $\mathfrak w\oplus\mathfrak x$ in its place.

\textbf{QEval.} On input $\evk$, a circuit $\mathcal Q$ of T-depth at most $L$ on $\mathfrak n$ qubits and a ciphertext as above, write $\mathcal Q=\mathcal C_L\mathsf T^{\mathcal S_L}\cdots\mathsf T^{\mathcal S_1}\mathcal C_0$ (\Cref{app:g-qfhe-setup}), prepare the padded register (from the string $\mathfrak w\oplus\mathfrak x$, for a classical input), and proceed by levels. After level $j$ it holds the register and ciphertexts $c^{\mathfrak x}_{j,\mathfrak i}$, $c^{\mathfrak z}_{j,\mathfrak i}$ under $\pk_j$, for $\mathfrak i\in[\mathfrak n]$.
\begin{enumerate}
\item \emph{Level $0$.} Apply $\mathcal C_0$ to the register. For each $\mathfrak i$, let $C^{\mathfrak x}_{0,\mathfrak i}$ be the circuit with the $2\mathfrak n$ inputs $(\mathfrak x,\mathfrak z)$ that outputs coordinate $\mathfrak i$ of the $\mathfrak x$-part of $\Lambda_{\mathcal C_0}(\mathfrak x,\mathfrak z)$, and let $c^{\mathfrak x}_{0,\mathfrak i}=\Eval\big(\evk_0,C^{\mathfrak x}_{0,\mathfrak i},(c^{\mathfrak x}_{\mathfrak i'})_{\mathfrak i'},(c^{\mathfrak z}_{\mathfrak i'})_{\mathfrak i'}\big)$; likewise for $\mathfrak z$.
\item \emph{Level $j+1$}, for $j=0,\dots,L-1$. \emph{Quantum steps:} for each $\mathfrak i\in\mathcal S_{j+1}$, apply $\mathsf T$ to qubit $\mathfrak i$, prepare a gadget for $\sk_j$ from $\dk_{j,0},\dots,\dk_{j,\mathsf b-1}$, with the public pairs prepared directly, and teleport qubit $\mathfrak i$ through it by the Bell measurements that $c^{\mathfrak x}_{j,\mathfrak i}$ selects, as in \Cref{lem:g-qfhe-tgate}, with each application of the coherent action of the second family implemented by the circuit $\mathsf V_{\mathfrak r}$ that $\mathsf{Coh}_{\mathbb H}$ computes from a fresh tape, as in \Cref{lem:g-implement}; the output register of the gadget becomes qubit $\mathfrak i$. Then apply $\mathcal C_{j+1}$. Let $\mathfrak o_{j+1}$ be the record of all outcomes, together with fresh uniform coins for the calls of $\mathsf{Act}_{\mathbb H}$ in the circuits $\widehat{\Pad}$ (\Cref{lem:g-qfhe-tgate}). \emph{Classical steps:} for each $\mathfrak i$, let $C^{\mathfrak x}_{j+1,\mathfrak i}$ be the circuit that, on input $\mathfrak s_j$, with the keys $\dk_{j,i}$, the ciphertexts of level $j$ and $\mathfrak o_{j+1}$ as constants, computes the pads $\mathfrak x_{\mathfrak i'}=\Dec(\sk_j,c^{\mathfrak x}_{j,\mathfrak i'})$ and $\mathfrak z_{\mathfrak i'}=\Dec(\sk_j,c^{\mathfrak z}_{j,\mathfrak i'})$ for every $\mathfrak i'$ (\Cref{lem:g-qfhe-dec-depth}); the new pads $(\mathfrak x'_{\mathfrak i'},\mathfrak z'_{\mathfrak i'})=\Upd(\sk_j,c^{\mathfrak x}_{j,\mathfrak i'},\mathfrak x_{\mathfrak i'},\mathfrak z_{\mathfrak i'},\widehat{\Pad}(\dk_{j,0},\td_{j,0},\dots,\dk_{j,\mathsf b-1},\td_{j,\mathsf b-1},\mathfrak o_{j+1}),\mathfrak o_{j+1})$ for $\mathfrak i'\in\mathcal S_{j+1}$, with the gadget and the outcomes of qubit $\mathfrak i'$, and $(\mathfrak x'_{\mathfrak i'},\mathfrak z'_{\mathfrak i'})=(\mathfrak x_{\mathfrak i'},\mathfrak z_{\mathfrak i'})$ for the other $\mathfrak i'$; and outputs coordinate $\mathfrak i$ of the $\mathfrak x$-part of $\Lambda_{\mathcal C_{j+1}}(\mathfrak x',\mathfrak z')$. Let $c^{\mathfrak x}_{j+1,\mathfrak i}=\Eval(\evk_{j+1},C^{\mathfrak x}_{j+1,\mathfrak i},c^{\mathfrak s}_j)$; likewise for $\mathfrak z$.
\item \emph{Output} the register and the ciphertexts $c^{\mathfrak x}_{L,\mathfrak i}$, $c^{\mathfrak z}_{L,\mathfrak i}$ of its output qubits. For a classical output, measure the output qubits in the computational basis instead, and output their outcomes $\mathfrak v_{\mathfrak i}$ and the ciphertexts $c^{\mathfrak x}_{L,\mathfrak i}$.
\end{enumerate}
\textbf{QDec.} On input $\sk=\sk_L$, compute $\mathfrak x_{\mathfrak i}=\Dec(\sk_L,c^{\mathfrak x}_{L,\mathfrak i})$ and $\mathfrak z_{\mathfrak i}=\Dec(\sk_L,c^{\mathfrak z}_{L,\mathfrak i})$ for every output qubit $\mathfrak i$, and apply $\mathsf X^{\mathfrak x_{\mathfrak i}}\mathsf Z^{\mathfrak z_{\mathfrak i}}$ to it; for a classical output, output $\mathfrak v_{\mathfrak i}\oplus\mathfrak x_{\mathfrak i}$ instead.
\end{construction}

\paragraph{Relation to the evaluator of \cite{gv24}.} Their key generation also outputs $\sk_0,\dots,\sk_{L-1}$ as part of the secret key; decryption uses only $\sk_L$. Their evaluator updates the encrypted pads after every gate, inside the preparation of a gadget and after each $\mathsf T$ gate, and recrypts at each level \cite[pp.~24, 26--27]{gv24}; so it applies $\Eval$ to outputs of $\Eval$. Our classical scheme is correct for one hop (\Cref{def:lhe,def:qlhe}), so our evaluator makes all quantum steps of a level first. None of them reads a ciphertext under $\pk_{j+1}$: the gadgets are prepared from the classical keys $\dk_{j,i}$, and the Bell measurements are selected by the ciphertexts of level $j$. It then computes each pad bit by one call of $\Eval$, on the fresh ciphertexts $c^{\mathfrak s}_j$ and on constants. The client's fresh ciphertexts enter only the calls of level $0$, whose circuit is the identity on one input when $\mathcal C_0$ has no gate on that qubit. So every ciphertext that selects Bell measurements, that a circuit decrypts as a constant, or that $\QDec$ decrypts is an output of $\Eval$, and no gadget and no client decrypts a fresh ciphertext, which is not of the evaluated format (\Cref{lem:g-qfhe-dec-depth}). This is the evaluation of the identity first, allowed after \Cref{def:lhe}, placed inside the evaluator, so that encryption of classical inputs stays classical.

\paragraph{Setting.} For \Cref{lem:g-qfhe-one-hop,lem:g-qfhe-correct}, fix a polynomial $L$, a family $\mathcal Q=\mathcal Q_\lambda$ of quantum circuits of polynomial size and T-depth at most $L$, on $\mathfrak n=\mathfrak n(\lambda)$ qubits, and an input state $\varrho_{\mathrm{in}}$, jointly with a reference system. Let $\lambda$ be so large that $3\lceil\log(2\mathfrak n)\rceil+3\le\lambda$, that the conditions of \Cref{lem:g-params}(c) hold, and that the bounds of \Cref{def:g-action}(a), (d) and~(e) hold for the second family at $\mathsf b_{\mathbb H}$; then every circuit of $\QEval$ has depth at most $\mathsf D$ (\Cref{lem:g-qfhe-depth}). Condition on $\mathsf{pp}_{\mathbb H}\ne\bot$, an event independent of the classical keys. By \Cref{lem:g-qfhe-quantum-eval}(b), each call of $\Eval$ acts on the record only. Let $\ell_{\mathfrak s}$ be the length of $\mathfrak s_j$, a polynomial in $\lambda$ (\Cref{cons:g-qfhe-dtf}).

\begin{lemma}[One hop per call]\label{lem:g-qfhe-one-hop}\leanref{lem:g-qfhe-one-hop}
In this setting, every call of $\Eval$ in $\QEval$ on $\QEnc(\pk,\varrho_{\mathrm{in}})$ returns a ciphertext that $\Dec$, under the secret key of its level, decrypts to the value of its circuit on its plaintexts, except with probability at most
\[
2\mathfrak n(L+1)\big(2^{-\sqrt{\mathsf b}}+4\big((\mathsf D+1)(J+1)+\ell_{\mathfrak s}+2\mathfrak n\big)2^{-\mathsf b^2}+2\mathrm e^{-100(v^2+1)}\big),
\]
which is negligible. This holds whatever implementations of the coherent action of the second family $\QEval$ uses.
\end{lemma}

\begin{proof}
Fix a call, at level $j$, with circuit $C$ and plaintexts $\mu$ (the client's pads for $j=0$, the string $\mathfrak s_{j-1}$ otherwise). At level $j$, all quantum steps come before every call of $\Eval(\evk_j,\cdot)$, and they read only $\mathsf{pp}_{\mathbb H}$, keys $\dk$ and ciphertexts of level $j-1$ (\Cref{cons:g-qfhe}). So $(C,\mu)$ is a function of the keys, coins and outcomes of the lower levels, of $\mathsf{pp}_{\mathbb H}$, of the pads and of the quantum steps of level $j$, and it is independent of the coins of $\KeyGen$ for $(\pk_j,\evk_j,\sk_j)$, of $\Enc$ in the inputs of the call, and of the call itself. Given $(C,\mu)$, the call is therefore the experiment of \Cref{lem:g-correct}(b) at the depth bound $\mathsf D$, with at most $\ell_{\mathfrak s}+2\mathfrak n$ inputs, which errs with probability at most the term in parentheses. A union bound over the $2\mathfrak n(L+1)$ calls gives the bound. It is negligible as in the proof of \Cref{thm:g-levelled}: $\mathsf D$, $\mathfrak n$, $L$ and $\ell_{\mathfrak s}$ are polynomials in $\lambda$, $J\le2(\lambda+2)$, and \Cref{lem:g-params}(b) applies.
\end{proof}

\paragraph{Ideal run.} The proof of \Cref{lem:g-qfhe-correct} compares $\QEval$ with the \emph{ideal run}, in which (i) every evaluation of the dual-mode functions in superposition applies the exact coherent action $U_\diamond$ of the second family (\Cref{sec:g-quantum}, read with $\mathbb H$, $\mathcal Y$ and $\diamond$, and extended as the identity to the basis states that are not valid inputs); (ii) the keys $\dk$ are conditioned on being good; and (iii) the output of each call of $\Eval$ that does not decrypt to the \emph{exact} value of its circuit, its value with $\widehat{\Pad}$ replaced by $\Pad$, that is, with every call of $\mathsf{Act}_{\mathbb H}$ replaced by the exact action, is replaced by $\nu$ copies of the zero lane with $\hat\beta$ that value, which reads that value at every key (\Cref{def:g-lane}(b)). With (i) and (ii), every image that a gadget measures is an encoding of points, so the exact values are defined.

\begin{lemma}[Correctness]\label{lem:g-qfhe-correct}\leanref{lem:g-qfhe-correct}
In this setting, the output of $\QDec$ after $\QEval$ on $\QEnc(\pk,\varrho_{\mathrm{in}})$, averaged over all coins and outcomes, is within negligible trace distance of the output of $\mathcal Q$ on $\varrho_{\mathrm{in}}$, with the reference untouched. For a classical output, the bits $\mathfrak v_{\mathfrak i}\oplus\mathfrak x_{\mathfrak i}$ are within negligible statistical distance of the outcomes of measuring the output qubits of $\mathcal Q$ on $\varrho_{\mathrm{in}}$.
\end{lemma}

\begin{proof}
\emph{From $\QEval$ to the ideal run.} Let $\mathsf M$ be $4\lambda n_{\mathbb H}$ times the number of hidden Bell pairs, a polynomial in $\lambda$. Conditioning on good keys, which $\QKeyGen$ draws before encryption and evaluation, moves the final state of $\QEval$ by at most the probability that some key is not good, which is negligible (\Cref{lem:g-qfhe-dtf}(a)). On good keys, change (i) moves it by at most $\mathsf M\cdot2^{-\mathsf b_{\mathbb H}^2}$, by \Cref{lem:g-qfhe-dtf-alg}(b) and the argument of the proof of \Cref{lem:g-implement}(b), read with $\mathbb H$, $\mathcal Y$, $\diamond$ and $\mathsf{Coh}_{\mathbb H}$: drawn in advance, all tapes are good except with that probability, and with good tapes each application acts as $U_\diamond$ on the state it receives. That argument uses only the support condition and linearity, so it holds for $\QEval$, which also acts on input registers and a reference system and runs quantum algorithms with classical input and output on the record. On good keys, the runs with (i) and with (i) and (iii) agree until the first replaced call. A replacement needs a call that errs, which has probability at most twice the bound of \Cref{lem:g-qfhe-one-hop} given good keys (that lemma holds in the run with (i), and keys are good with probability at least $1/2$ for large $\lambda$), or a circuit $\widehat{\Pad}$ whose output differs from that of $\Pad$, which has probability at most $\poly(\lambda)\cdot2^{-\mathsf b_{\mathbb H}^2}$ by \Cref{lem:g-qfhe-tgate}, as its coins are fresh and, with (i), the measured images are encodings of points. So the final states of $\QEval$ and of the ideal run are within negligible trace distance.

\emph{The ideal run.} We claim that after level $j$ the joint state is within trace distance $j\mathfrak n\Delta_{\mathrm T}$ of one in which, given the record, the register and the reference are in the state with pad $(\mathfrak x^j,\mathfrak z^j)$ of $\varrho_j$, the state that $\mathcal C_j\mathsf T^{\mathcal S_j}\cdots\mathsf T^{\mathcal S_1}\mathcal C_0$ makes from $\varrho_{\mathrm{in}}$; here $\mathfrak x^j_{\mathfrak i}=\Dec(\sk_j,c^{\mathfrak x}_{j,\mathfrak i})$ and $\mathfrak z^j_{\mathfrak i}=\Dec(\sk_j,c^{\mathfrak z}_{j,\mathfrak i})$. For $j=0$ this holds exactly, by the rule for $\Lambda_{\mathcal C_0}$, as the calls are correct. Given the claim for $j$, apply \Cref{lem:g-qfhe-tgate} to each qubit of $\mathcal S_{j+1}$ in turn, with the other qubits and the record in the reference system; each application adds $\Delta_{\mathrm T}$. Then $\mathcal C_{j+1}$ applies $\Lambda_{\mathcal C_{j+1}}$, and the calls of level $j+1$ return ciphertexts that decrypt to the exact values of their circuits, which are these pads. Later steps do not increase trace distance. At the end, $\QDec$ removes the pads of the output qubits, which leaves $\varrho_L$, the output of $\mathcal Q$ on $\varrho_{\mathrm{in}}$. For a classical output, measuring the state with pad $(\mathfrak x,\mathfrak z)$ in the computational basis gives the outcomes for $\varrho_L$ flipped by $\mathfrak x$, as $\mathsf Z$ does not change them. The total distance $L\mathfrak n\Delta_{\mathrm T}$ is negligible.
\end{proof}

The depth that the classical scheme needs at each level comes from four computations: decryption for the recryption of the pads of the previous level, the trapdoor algorithms that give the pads of the gadgets, the updates of the pads by the gadgets, and the Clifford updates.

\begin{lemma}[Depth per level]\label{lem:g-qfhe-depth}\leanref{lem:g-qfhe-depth}
There is a polynomial $\pi_{\mathsf D}$, which depends only on the two families, on $\mathsf b_{\mathbb H}$ and on $n_{\mathbb H}$, such that for every $\lambda$, every circuit $\mathcal Q$ on $\mathfrak n$ qubits, every level $j$ and every $\mathfrak i$, the circuits $C^{\mathfrak x}_{j,\mathfrak i}$ and $C^{\mathfrak z}_{j,\mathfrak i}$ of $\QEval$ have depth at most $\pi_{\mathsf D}(\lambda)+3\lceil\log(2\mathfrak n)\rceil+3$ and size polynomial in $\lambda$ and $\mathfrak n$. They do not depend on $\mathsf D$. So, with $\mathsf D=\pi_{\mathsf D}(\lambda)+\lambda$, their depth is at most $\mathsf D$ whenever $3\lceil\log(2\mathfrak n)\rceil+3\le\lambda$, and each call of $\Eval$ in $\QEval$ runs in time polynomial in $\lambda$ and $\mathfrak n$.
\end{lemma}

\begin{proof}
The circuits do not depend on $\mathsf D$, as $\Dec$, the length $\mathsf b$ of a secret key and the length of an evaluated ciphertext do not (\Cref{thm:g-levelled}, strict form), and neither do the keys $\dk$ nor the gadgets. Constants are formed at depth at most $3$, as in the proof of \Cref{lem:g-qfhe-dec-depth}. A coordinate of $\Lambda_{\mathcal C}$ is the $\oplus$ of at most $2\mathfrak n$ bits, computed by a balanced tree of $\oplus$ gadgets of depth at most $3\lceil\log(2\mathfrak n)\rceil$; this is all of $C^{\mathfrak x}_{0,\mathfrak i}$ and $C^{\mathfrak z}_{0,\mathfrak i}$. A circuit of level $j+1$ computes, in parallel, the $2\mathfrak n$ old pads, by the circuits of \Cref{lem:g-qfhe-dec-depth}, of depth at most $\mathsf D_{\mathrm{dec}}$, and the pads of the at most $\mathfrak n$ gadgets of the level, by the circuits $\widehat{\Pad}$ of \Cref{lem:g-qfhe-tgate}, of size and so of depth at most a polynomial $\pi_1(\lambda)$; then, for each qubit of $\mathcal S_{j+1}$, its new pads, by the circuit for $\Upd$, of depth at most a polynomial $\pi_2(\lambda)$; and then the coordinate of $\Lambda_{\mathcal C_{j+1}}$. With a polynomial $\pi_{\mathsf D}\ge\mathsf D_{\mathrm{dec}}+\pi_1+\pi_2$, which exists as $\mathsf D_{\mathrm{dec}}\le\log\lambda$ for all sufficiently large $\lambda$ (\Cref{lem:g-qfhe-dec-depth}), the depth is at most $\pi_{\mathsf D}(\lambda)+3\lceil\log(2\mathfrak n)\rceil+3$. The size is at most $2\mathfrak n$ circuits for $\Dec$, $\mathfrak n$ circuits $\widehat{\Pad}$ and $\mathfrak n$ for $\Upd$, and a tree of at most $2\mathfrak n$ gadgets, which is polynomial in $\lambda$ and $\mathfrak n$. The polynomials $\pi_1$ and $\pi_2$ depend only on the gadget and on the family of \Cref{cons:g-qfhe-dtf}, so only on the families, $\mathsf b_{\mathbb H}$ and $n_{\mathbb H}$. Last, $\Eval$ runs in time $\pi(\lambda+\mathsf D+|C|)$ on a circuit $C$ (\Cref{lem:g-efficiency}); its internal lane count grows with the number of nodes of the levelled circuit, at most $(\mathsf D+1)|C|$, but $|C|$ is polynomial in $\lambda$ and $\mathfrak n$ and $\mathsf D$ in $\lambda$.
\end{proof}

So each instance of the classical scheme must support a fixed polynomial depth $\mathsf D$, with circuits of polynomial size, which \Cref{thm:g-levelled} allows, as it holds at every polynomial depth bound and number of inputs and runs in time polynomial in the size of the circuit.

\subsection{Security, and the proof of \texorpdfstring{\Cref{cor:g-qfhe}}{the corollary}}\label{app:g-qfhe-security}

The proof of security follows \cite[Lemma~8]{gv24}, which goes down the levels and replaces, at each level, the encrypted trapdoors by encryptions of zeros, by the security of the classical scheme, and then the gadget keys by gadget keys of $0^{|\sk|}$, by mode indistinguishability, and ends at the scheme of Broadbent and Jeffery \cite{bj15}. The evaluation key also contains the encryptions $\mathrm{HE.Enc}_{\pk_{j+1}}(\sk_j)$ \cite[p.~25]{gv24}. We replace each of them by an encryption of zeros in the same step as the trapdoors encrypted under $\pk_{j+1}$, so that every step uses the security of the classical scheme under a public key whose secret key no longer appears in the hybrid; this needs no further assumption. The order of the hybrids is then: for $j=L-1,\dots,0$, first every ciphertext under $\pk_{j+1}$ in the evaluation key, then the keys $\dk_{j,i}$; and last the encrypted pads of the challenge. The reductions in the proof choose a uniform step among the replacements of ciphertexts, or among those of keys, and the numbers of steps must not depend on a description or a secret. An element of $\mathbb H$ is written with fewer than $2\mathsf b_{\mathbb H}$ bits, as $\mathbb H$ has fewer than $\mathsf b_{\mathbb H}$ factors and $|\mathbb H|<2^{\mathsf b_{\mathbb H}}$ (\Cref{def:g-ega}); so, under every valid description, a trapdoor of the 4-to-2 family has fewer than $2n_{\mathbb H}(1+4\mathsf b_{\mathbb H})$ bits, and $\mathfrak s_j$ has at most $\mathsf b(1+2n_{\mathbb H}(1+4\mathsf b_{\mathbb H}))$ bits. Let $\mathfrak n$ be the length of the message register, $K_1$ the least power of two that is at least $L\mathsf b(1+2n_{\mathbb H}(1+4\mathsf b_{\mathbb H}))+2\mathfrak n$, and $K_2$ the least power of two that is at least $\mathsf bL$. The replacements of ciphertexts, one bit at a time, have fixed places among $K_1$ steps: for $j=L-1,\dots,0$, a block of $\mathsf b(1+2n_{\mathbb H}(1+4\mathsf b_{\mathbb H}))$ steps, whose first ones replace the bits of $\mathfrak s_j$ in order, and then $2\mathfrak n$ steps for the pads of the challenge. The replacements of keys have the first $\mathsf bL$ of $K_2$ steps, one for each key $\dk_{j,i}$, in the order of the hybrids, as exactly one key of each pair changes its mode. Every other step is \emph{empty}: it changes nothing, and in it a reduction ignores its input. So $K_1$, $K_2$ and the place of each replacement depend only on $\lambda$, $L$ and $\mathfrak n$, which the game and the circuit $\mathcal A_{1,\lambda}$ fix, and not on any description or secret, and a uniform choice among $K_1$ or $K_2$ steps is exact.

\paragraph{Hybrids.} The games below are played by an adversary $\mathcal A=(\mathcal A_1,\mathcal A_2)$ as in \Cref{app:g-qfhe-setup}, and $p(\mathsf G)$ is the probability that it guesses $r$ in a game $\mathsf G$. Let $\mathsf G_L$ be the game of the definition conditioned on $\mathsf{pp}_{\mathbb H}\ne\bot$, in which $\mathsf{pp}_{\mathbb H}$ has the law of \Cref{asm:g-elhs}. For $j=L-1,\dots,0$, let $\mathsf G'_j$ be $\mathsf G_{j+1}$ with every ciphertext of $c^{\mathfrak s}_j$ replaced by an encryption of $0$ under $\pk_{j+1}$, and $\mathsf G_j$ be $\mathsf G'_j$ with each key $\dk_{j,i}$ replaced by a pair of keys of \Cref{cons:g-qfhe-dtf} of mode $0$. Let $\mathsf G_\ast$ be $\mathsf G_0$ with the encrypted pads of the challenge replaced by encryptions of $0$ under $\pk_0$.

The last step of the hybrids is information-theoretic. We prove it directly, for every state of the side register, and so for every advice state, instead of appealing to the security theorem of Broadbent and Jeffery, which concerns quantum polynomial-time adversaries.

\begin{lemma}[Pauli twirl]\label{lem:g-qfhe-twirl}\leanref{lem:g-qfhe-twirl}
Let $\mathfrak x,\mathfrak z$ be uniform in $\{0,1\}^{\mathfrak n}$. For every operator $A$ on $\mathfrak n$ qubits and a further system, the average of $(\mathsf X^{\mathfrak x}\mathsf Z^{\mathfrak z}\otimes \mathrm{Id})A(\mathsf Z^{\mathfrak z}\mathsf X^{\mathfrak x}\otimes \mathrm{Id})$ over $\mathfrak x$ and $\mathfrak z$ is $(\mathrm{Id}/2^{\mathfrak n})\otimes\mathrm{tr}_1A$, where $\mathrm{tr}_1$ traces out the $\mathfrak n$ qubits.
\end{lemma}

\begin{proof}
Both sides are linear in $A$, and the average factors over the qubits, so it suffices to take one qubit and $A=\ket\beta\!\bra{\beta'}\otimes B$ for bits $\beta,\beta'$ and an operator $B$ on the further system. Averaging $\mathsf X^{\mathfrak x}\mathsf Z^{\mathfrak z}\ket\beta\!\bra{\beta'}\mathsf Z^{\mathfrak z}\mathsf X^{\mathfrak x}$ over a uniform bit $\mathfrak z$ gives $[\beta=\beta']\mathsf X^{\mathfrak x}\ket\beta\!\bra\beta\mathsf X^{\mathfrak x}=[\beta=\beta']\ket{\beta\oplus\mathfrak x}\!\bra{\beta\oplus\mathfrak x}$, and then over a uniform bit $\mathfrak x$ gives $[\beta=\beta']\mathrm{Id}/2$, which is $(\mathrm{Id}/2)\,\mathrm{tr}\ket\beta\!\bra{\beta'}$.
\end{proof}

\begin{lemma}[Security]\label{lem:g-qfhe-security}\leanref{lem:g-qfhe-security}
Under the hypotheses of \Cref{cor:g-qfhe}, \Cref{cons:g-qfhe} is quantum IND-CPA secure with the evaluation key public, against non-uniform quantum circuits of polynomial size with quantum advice.
\end{lemma}

\begin{proof}
Fix $\mathcal A$. When $\QKeyGen$ outputs $\bot$, so does $\QEnc$, for both values of $r$, and $\mathcal A$ guesses $r$ with probability $1/2$; as this event is independent of $r$, it suffices to bound $|p(\mathsf G_L)-1/2|$.

\emph{The last game.} In $\mathsf G_\ast$ the pads enter only the padded challenge, so by \Cref{lem:g-qfhe-twirl} the challenge and side registers are, for $r=0$ and for $r=1$, in the product of the maximally mixed state of $\mathfrak n$ qubits, $\mathfrak n$ the length of the message register, with the state of the side register; hence $p(\mathsf G_\ast)=1/2$.

\emph{Where the secrets enter.} In $\mathsf G_{j+1}$, $\sk_{j+1}$ enters only $(\pk_{j+1},\evk_{j+1})$: its other uses, in $c^{\mathfrak s}_{j+1}$ and in the modes of the keys $\dk_{j+1,i}$, are replaced in $\mathsf G'_{j+1}$ and $\mathsf G_{j+1}$, and for $j+1=L$ there are none. Likewise $\sk_0$ enters only $(\pk_0,\evk_0)$ in $\mathsf G_0$, and the trapdoors $\td_{j,i}$ enter nothing in $\mathsf G'_j$.

\emph{Reductions.} Split the replacements into the $K_1$ and $K_2$ steps fixed before \Cref{lem:g-qfhe-twirl}, which replace the encryption of one bit by an encryption of $0$, or change the mode of one key of \Cref{cons:g-qfhe-dtf} from $1$ to $0$ (a pair of modes $(1,0)$ or $(0,1)$ becomes $(0,0)$), or are empty. Then $p(\mathsf G_L)-p(\mathsf G_\ast)$ is the sum of the differences over the steps. Let $\mathcal B_1$ choose a uniform one of the $K_1$ steps, say under $\pk_{j'}$; receive keys $(\pk,\evk)$ of the classical scheme at the depth bound $\mathsf D$, used as $(\pk_{j'},\evk_{j'})$, and a challenge $\Enc(\pk,\beta^*)$; draw everything else, $r$ included, as the game before the step prescribes, which needs no $\sk_{j'}$; use the challenge for the bit of the step if that bit is $1$, and an encryption of $0$ otherwise; run $\mathcal A_1$ and $\mathcal A_2$ once, on the advice of $\mathcal A$; and output $1$ if $r'=r$. For $\beta^*=1$ it plays the game before its step, and for $\beta^*=0$ the game after it, except that it draws $\mathsf{pp}_{\mathbb H}$ by at most $\lambda$ runs of $\mathsf{Setup}_{\mathbb H}$ and outputs $0$ if all fail, which changes each acceptance probability by at most $2^{-\lambda}$. Likewise $\mathcal B_2$ chooses a uniform one of the $K_2$ steps and receives $\mathsf{pp}_{\mathbb H}$, drawn as in \Cref{asm:g-elhs}, and a key of unknown mode under it, of mode $1$ before the step and $0$ after it, which it embeds; it draws every other key, under $\mathsf{pp}_{\mathbb H}$ or with $\KeyGen$, which needs no trapdoor of the embedded key. So
\[
|p(\mathsf G_L)-1/2|\le K_1\big(\Adv_{\mathcal B_1}+2^{1-\lambda}\big)+K_2\Adv_{\mathcal B_2},
\]
with the advantages in the IND-CPA game of \Cref{def:qlhe}(iv) and in telling keys of the two modes apart. $K_1$ and $K_2$ are polynomial in $\lambda$, as $L$, $\mathsf b$, $n_{\mathbb H}$ and $\mathsf b_{\mathbb H}$ are and $\mathfrak n$ is at most the size of $\mathcal A$, and $\mathcal B_1$, $\mathcal B_2$ are non-uniform quantum circuits of polynomial size that run $\mathcal A$ once on its advice. By \Cref{lem:g-secure} at the polynomial depth bound $\mathsf D$, and by \Cref{lem:g-qfhe-dtf}(c) with \Cref{asm:g-elhs}, both advantages are negligible.
\end{proof}

The lemmas of this appendix give \Cref{cor:g-qfhe}.
\begin{proof}[Proof of \Cref{cor:g-qfhe}]
We claim that \Cref{cons:g-qfhe} has the stated properties.

\emph{(i) Classical keys.} $\QKeyGen$ runs $\KeyGen$ $L+1$ times at the depth bound $\mathsf D$, polynomial in $\lambda$, each in time $(\mathsf D+1)\pi(\lambda)$ (\Cref{lem:g-efficiency}), and so the sampler of the first family; $\mathsf{Setup}_{\mathbb H}$ at most $\lambda$ times; $\Gen$ $2\mathsf bL$ times (\Cref{lem:g-qfhe-dtf}(a)); and $\Enc$ on the bits of $\mathfrak s_0,\dots,\mathfrak s_{L-1}$. All are classical algorithms, so $\QKeyGen$ is classical, needs no public setup, runs in time $\poly(\lambda,L)$, and outputs strings.

\emph{(ii) Correctness} is \Cref{lem:g-qfhe-correct}, with the probability at most $2^{-\lambda}$ that $\QKeyGen$ outputs $\bot$: for all sufficiently large $\lambda$ each run of $\mathsf{Setup}_{\mathbb H}$ outputs $\bot$ with probability at most $2^{-\sqrt{\mathsf b_{\mathbb H}}}\le1/2$. The decryption that the gadgets wire in is that of \Cref{lem:g-qfhe-dec-depth}, of depth $O(\log\lambda)$ as \cite[Theorem~2]{gv24} asks, and it is applied only to evaluated ciphertexts.

\emph{(iii) Classical inputs and outputs.} On a classical input, $\QEnc$ outputs the string $\mathfrak w\oplus\mathfrak x$ and $2\mathfrak n$ outputs of $\Enc$, a classical computation. For a classical output, $\QDec$ computes $\mathfrak v_{\mathfrak i}\oplus\Dec(\sk_L,c^{\mathfrak x}_{L,\mathfrak i})$. A quantum input must be padded by $\mathsf X^{\mathfrak x}\mathsf Z^{\mathfrak z}$, a quantum operation \cite[p.~26]{gv24}.

\emph{(iv) Compactness and efficiency.} $\QDec$ runs $\Dec$ twice for each output qubit, on evaluated ciphertexts of $(\log\lambda)^{O(\sqrt{\log\log\lambda})}$ bits (\Cref{lem:g-efficiency}), and applies Pauli gates; nothing in it depends on $\mathcal Q$. $\QEnc$ runs $\Enc$ $2\mathfrak n$ times. $\QEval$ writes $\mathcal Q$ in layers, prepares at most $\mathfrak n$ gadgets at each level, each with polynomially many registers (\Cref{app:g-qfhe-scheme}, the paragraph before \Cref{lem:g-qfhe-tgate}), and makes $2\mathfrak n(L+1)$ calls of $\Eval$, each in time polynomial in $\lambda$ and $\mathfrak n$ (\Cref{lem:g-qfhe-depth}); as $\mathfrak n\le|\mathcal Q|$, it runs in time $\poly(\lambda,L,|\mathcal Q|)$.

\emph{(v) Security} is \Cref{lem:g-qfhe-security}. A quantum polynomial-time adversary is, for each $\lambda$, a quantum circuit of polynomial size, without advice.
\end{proof}

\IfFileExists{sections/app_g_params.tex}{\section{Parameters of Part~II}\label{app:g-params}

This appendix proves \Cref{lem:g-params} and explains the threshold stated in \Cref{rem:g-galactic}. Throughout, the parameters are those of \Cref{def:g-params}, and $\mathsf j=\lceil\log(\mathsf b+1)\rceil$ as in \Cref{lem:g-sizes}. Part~(a) of \Cref{lem:g-params} is used in the proof of \Cref{lem:g-sizes}(d), and part~(c) uses \Cref{lem:g-sizes}; there is no circularity, as the proof of part~(a) uses neither.

\begin{proof}[Proof of \Cref{lem:g-params}]
\emph{(a)} At $\lambda=0$, $v=1$, $G=0$ and $\mathsf b=9=v^4+8$, and all claims hold. Let $\lambda\ge1$, so that $\lambda+2>2$ and $v\ge2$, and so $G\ge1$, $\log v\le G<\log v+1$ and $2^{G-1}<v$. The exponent $G\max(4,\lceil\sqrt{G}\rceil)$ of $\mathsf b-8$ is at least $4G\ge4\log v$, so $\mathsf b\ge v^4+8$, and at least $G^{3/2}\ge(\log v)^{3/2}$. It is at most $4G^2$, as $\lceil\sqrt{G}\rceil\le G$; and $G^2\le3\cdot2^{G-1}$ for every $G\ge1$ (check $G\le3$, and use $(G+1)^2\le2G^2$ for $G\ge3$), so the exponent is less than $12v$ and $\mathsf b\le2^{12v}+8$. It is also at most $G(\sqrt{G}+4)=O((\log v)^{3/2})$, and $\log\mathsf b\le\log(\mathsf b-8)+1$ since $\mathsf b-8\ge16$; so $\log\mathsf b=O((\log v)^{3/2})$.

\emph{(b)} Let $c>0$. By (a), $\mathsf b^c\ge2^{c(\log v)^{3/2}}=v^{c\sqrt{\log v}}$, which is at least $v^2$ once $c\sqrt{\log v}\ge2$; then $\mathsf b^c/v\ge v$, which tends to infinity, and so does $\mathsf b$. Let $\mathsf h$ be a polynomial with positive values, and fix an integer $\varkappa\ge1$ with $\mathsf h(\lambda)\le(\lambda+2)^\varkappa\le2^{\varkappa v}$ for all sufficiently large $\lambda$. By the first claim, for $c=\epsA$, $c=1/2$ and $c=2$, for all sufficiently large $\lambda$ we have $\mathsf b^{\epsA}\ge\varkappa v$, $\sqrt{\mathsf b}\ge\varkappa v$ and $\mathsf b^2\ge2\varkappa v$. Then $\mathsf h(\lambda)\le2^{\varkappa v}\le2^{\mathsf b^{\epsA}}$, $2^{-\mathsf b^{\epsA}}\le2^{-\varkappa v}\le1/\mathsf h(\lambda)$, $2^{-\sqrt{\mathsf b}}\le1/\mathsf h(\lambda)$, and $\mathsf h(\lambda)\cdot2^{-\mathsf b^2}\le2^{\varkappa v-2\varkappa v}\le1/\mathsf h(\lambda)$.

\emph{(c)} By \Cref{lem:g-sizes}(b) and~(d), $\log J\le\mathsf jg=v^{o(1)}$, so $\log J\le v$ for all sufficiently large $\lambda$. Then, for $\lambda\ge1$, $\mathsf b-1\ge v^4+7\ge v+14\ge\log J+14$ by (a), which is $2^{\mathsf b-1}\ge2^{14}J$. As $\mathsf b\ge v^4+8\ge24$ for $\lambda\ge1$, \Cref{lem:g-sizes}(c) gives the bound on $\sum_k\varpi_k$. Finally, fix an effective group action of prime order. The bounds of \Cref{def:g-action}(a), (d) and~(e) hold for it from some bit length on, and $\mathsf b\ge v^4+8$ tends to infinity with $\lambda$; so they hold at $\mathsf b$ for all sufficiently large $\lambda$, from a point that depends on the action.
\end{proof}

\paragraph{The threshold.} The explicit conditions of \Cref{lem:g-params}(c) are
\[
\text{(C1)}\ \log J\le v,\qquad\text{(C2)}\ 2^{\mathsf b-1}\ge2^{14}J,\qquad\text{(C3)}\ 2^{-\mathsf b^2}\textstyle\sum_k\varpi_k\le0.001,
\]
together with $v\ge2$ (\Cref{lem:g-params}(a)), which \Cref{lem:g-phase} also needs. All parameters in (C1)--(C3) except $v$ depend on $\lambda$ only through $G=\lceil\log v\rceil$, so we examine one \emph{block} $2^{G-1}<v\le2^{G}$ at a time, by a computer calculation: the script \texttt{v3\_threshold.py} in the repository \repourl, which gives the numbers of this paragraph and the next. It brackets $\log J$ between $g\log(\mathsf b/g)$ (as $J\ge\binom{\mathsf b}g\ge(\mathsf b/g)^g$ when $g\le\mathsf b$) and $\mathsf jg$ (\Cref{lem:g-sizes}(b)), with $\mathsf jg=(E+1)(H^{\mathsf cU}-1)$ computed in logarithms. So (C1) holds for every $v$ of the block if $\mathsf jg\le2^{G-1}$, and fails for every $v$ of the block if $g\log(\mathsf b/g)>2^{G}$; near the threshold the two bounds agree in their first nine digits on the doubly logarithmic scale. The primes of the first grid are found exactly as long as $2^{14}\mathsf b$ is below the product of the primes up to $4\cdot10^6$, and estimated beyond, by $\sum_{\varpi\le\mathsf x}\ln\varpi\approx\mathsf x$ for $\varpi_{\mathsf r}$ and $\mathsf x/(\ln\mathsf x-1)$ for the number of primes up to $\mathsf x$; at the threshold, moving the estimate of $\mathsf r$ by $10$ per cent leaves $U$, the only quantity whose change could move the threshold visibly, the same power of two.

Condition~(C3) holds as soon as $\mathsf b\ge24$, that is from $v=2$ on (\Cref{lem:g-sizes}(c)). Condition~(C2) holds for every block from $G\approx4.8\cdot10^9$ on. Condition~(C1) is the last: it fails on every block with $G<2.85784\cdot10^{29}$ and first holds at $G\approx2.86\cdot10^{29}$, that is at $\lambda\approx2^{2^{2.9\cdot10^{29}}}$. There $\log\mathsf b\approx1.53\cdot10^{44}$, $\mathsf r\approx1.06\cdot10^{42}$, $\varpi_{\mathsf r}\approx1.06\cdot10^{44}$, $U=2^{82}$, $W\approx3.5\cdot10^{46}$ and $\log(\mathsf jg)\approx2.86\cdot10^{29}$. The condition is not monotone in $\lambda$: each time $U$ doubles, so does $\log(\mathsf jg)$, and (C1) fails again on the blocks with $G$ in about $[3.45\cdot10^{29},5.77\cdot10^{29})$, $[8.77\cdot10^{29},1.17\cdot10^{30})$ and $[2.23\cdot10^{30},2.36\cdot10^{30})$, where $U$ is $2^{83}$, $2^{84}$ and $2^{85}$. It holds on every block from $G\approx2.36\cdot10^{30}$ on, that is from $\lambda\approx2^{2^{2.4\cdot10^{30}}}$: a scan of the blocks up to $G\approx2.9\cdot10^{41}$ finds no further failure, and from $G\approx6.3\cdot10^{35}$ on the bounds of \Cref{lem:g-sizes}(a) and~(b) alone, $\mathsf r\le14+\mathsf j$, $\varpi_{\mathsf r}\le32\mathsf r^2$ and $U<8192\sqrt{\mathsf r}$ with no estimate of primes, give $\log(\mathsf jg)<G-1$; they bound $\log(\mathsf jg)$ by an increasing function of $G$ that grows like $G^{3/4}\log G$.

\paragraph{The cost of the action.} For all sufficiently large $\mathsf b$, one evaluation of the action of \Cref{app:g-instance} takes at most $2^{1.4\cdot10^5}(\mathsf b^4+2)^{330}$ bit operations (\Cref{lem:gi-cost}), where $\mathsf b^4$ is the bit length of the characteristic. A cruder count gives $(2^{4096}(\mathsf b^4+2))^{10^7(66^{32}+1)}$, a polynomial of degree $10^7(66^{32}+1)\approx1.7\cdot10^{65}$ in $\mathsf b^4+2$, with a constant factor of $2^{4096\cdot10^7(66^{32}+1)}\approx2^{6.9\cdot10^{68}}$. Both are galactic. The counts in the proof of \Cref{lem:gi-cost}, and this cruder count, were computed by the script \texttt{v3\_instance.py} in the repository \repourl.

}{}
\end{document}